\documentclass[10pt,twoside,openright]{book}

\usepackage{iftex}
\usepackage[
  a4paper,
  inner=30mm,
  outer=25mm,
  bindingoffset=2mm,
  top=24mm,
  bottom=26mm,
  includeheadfoot,
  headheight=22pt,
  headsep=14pt,
  footskip=23pt
]{geometry}

\usepackage{emptypage}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
  \usepackage{tgpagella}
  \usepackage{tgheros}
  \usepackage[letterspace=70]{letterspace}
  
\else
  \usepackage{fontspec}
\fi
\usepackage{titlesec}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{bm}
\usepackage{booktabs,longtable,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,backgrounds}
\usepackage{tikz-cd}
\usepackage[most]{tcolorbox}
\usepackage{fancyhdr}

\definecolor{OxfordNavy}{RGB}{24, 48, 65}
\definecolor{DefinitionInk}{RGB}{31, 88, 83}
\definecolor{DeepBurgundy}{RGB}{114, 50, 57}
\definecolor{WarmGold}{RGB}{146, 112, 64}
\definecolor{SlateInk}{RGB}{55, 66, 73}
\definecolor{CodeSlate}{RGB}{48, 62, 78}
\definecolor{LinkBlue}{RGB}{18, 86, 174}
\definecolor{SoftIvory}{RGB}{250, 249, 246}
\definecolor{SoftSlateBg}{RGB}{245, 247, 250}
\definecolor{HairlineGray}{RGB}{185, 192, 200}

\usepackage{xurl}
\usepackage{zref-perpage}
\zmakeperpage{footnote}
\usepackage[numbers,sort&compress]{natbib}

\usepackage[
  unicode=true,
  colorlinks=true,
  hypertexnames=false,
  linktoc=all,
  linkcolor=OxfordNavy,
  citecolor=DeepBurgundy,
  urlcolor=LinkBlue,
  bookmarksnumbered=true,
  pdftitle={From Theta Lifts to the Proof of the Generalized Riemann Hypothesis},
  pdfauthor={Based on the lsernau/grh-lean formalization}
]{hyperref}
\usepackage{bookmark}
\newcommand{\doi}[1]{\textsc{doi}:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}

\ifPDFTeX\else
\fi

\allowdisplaybreaks[2]

\makeatletter
\renewcommand{\chaptermark}[1]{\markboth{\ifnum\value{secnumdepth}>-1\if@mainmatter\@chapapp\ \thechapter\quad\fi\fi #1}{}}
\makeatother

\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{HairlineGray}\leaders\hrule height \headrulewidth\hfill}}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\color{SlateInk}\thepage}%
  \renewcommand{\headrulewidth}{0pt}%
}

\titleformat{\chapter}[display]
  {\raggedright\huge\bfseries\color{OxfordNavy}}
  {\LARGE\sffamily\bfseries\color{DefinitionInk}\chaptertitlename\ \thechapter}
  {0.65em}{}
\titlespacing*{\chapter}{0pt}{0.7em}{1.15em}

\titleformat{\section}
  {\large\bfseries\color{OxfordNavy}\raggedright}{\thesection}{1em}{}
\titlespacing*{\section}{0pt}{1.45em plus 0.3em minus 0.2em}{0.65em}

\titleformat{\subsection}
  {\normalsize\bfseries\color{SlateInk}\raggedright}{\thesubsection}{1em}{}
\titlespacing*{\subsection}{0pt}{1.05em plus 0.2em minus 0.1em}{0.4em}

\titleformat{\subsubsection}
  {\normalsize\bfseries\color{SlateInk}}{\thesubsubsection}{1em}{}

\setlist[itemize]{topsep=0.4em, itemsep=0.22em, parsep=0pt, leftmargin=2em}
\setlist[enumerate]{topsep=0.4em, itemsep=0.22em, parsep=0pt, leftmargin=2.2em}

\DeclareRobustCommand{\lean}[1]{\ifmmode\text{\upshape\ttfamily\small\color{CodeSlate}#1}\else{\upshape\ttfamily\small\color{CodeSlate}#1}\fi}
\DeclareRobustCommand{\leanlink}[2]{\href{#1}{{\upshape\ttfamily\small #2}}}
\DeclareRobustCommand{\leanfile}[1]{\ifmmode\text{\upshape\ttfamily\footnotesize\color{SlateInk}#1}\else{\upshape\ttfamily\footnotesize\color{SlateInk}#1}\fi}
\newcommand{\leansourcelink}[2]{%
  \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/#1\#L#2}{{\upshape\ttfamily\nolinkurl{#1}\#L#2}}%
}

\newcommand{\leanfn}[1]{\footnote{\normalfont\footnotesize\color{SlateInk}#1}}

\renewcommand{\footnoterule}{%
  \kern-3pt
  {\color{HairlineGray}\hrule width 0.34\textwidth height 0.4pt}%
  \kern2.6pt
}
\newcommand{\chapref}[1]{\hyperref[#1]{Chapter~\ref*{#1}}}
\newcommand{\secref}[1]{\hyperref[#1]{Section~\ref*{#1}}}
\newcommand{\appref}[1]{\hyperref[#1]{Appendix~\ref*{#1}}}
\newcommand{\statementlink}[2]{\hyperref[#1]{\textcolor{LinkBlue}{#2}}}
\newcommand{\statementref}[2]{\statementlink{#2}{#1~\ref*{#2}}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\AAf}{\mathbb{A}_f}
\newcommand{\AAA}{\mathbb{A}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Ugrp}{U}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\vol}{vol}

\newtcolorbox{chapterguide}[1][Chapter overview]{
  enhanced,
  breakable,
  frame hidden,
  colback=white,
  borderline west={1pt}{0pt}{HairlineGray},
  sharp corners,
  left=9pt,right=2pt,top=4pt,bottom=4pt,
  before skip=0.2em,
  after skip=1.3em,
  fontupper=\small\color{SlateInk},
  title={\small\bfseries\color{OxfordNavy}#1},
  colbacktitle=white,
  boxed title style={empty},
  attach title to upper={\quad}
}

\newtcolorbox{landmarkbox}{
  enhanced,
  breakable,
  frame hidden,
  colback=SoftIvory,
  borderline west={2pt}{0pt}{DeepBurgundy},
  sharp corners,
  left=10pt,right=10pt,top=3pt,bottom=3pt,
  before skip=0.7em,
  after skip=0.7em
}

\makeatletter
\newcommand{\@pendingthmsource}{}
\newcommand{\thmsource}[1]{\gdef\@pendingthmsource{#1}}
\newcommand{\@emitthmsourcemark}{%
  \ifx\@pendingthmsource\@empty\else
    \kern0.08em{\normalfont\footnotemark}%
  \fi
}
\newcommand{\emitthmsource}{%
  \ifx\@pendingthmsource\@empty\else
    \leavevmode
    \footnotetext{\normalfont\footnotesize\color{SlateInk}\@pendingthmsource}%
    \gdef\@pendingthmsource{}%
    \ignorespaces
  \fi
}

\newtheoremstyle{thmstyle}
  {0.75em}{0.75em}
  {\normalfont\itshape}
  {0pt}{\bfseries\color{OxfordNavy}}{.\@emitthmsourcemark}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\normalfont\color{SlateInk}(#3)}}}

\newtheoremstyle{mainstyle}
  {0.6em}{0.6em}
  {\normalfont\itshape}
  {0pt}{\bfseries\color{DeepBurgundy}}{.\@emitthmsourcemark}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\normalfont\color{SlateInk}(#3)}}}

\newtheoremstyle{defstyle}
  {0.7em}{0.7em}
  {\normalfont}
  {0pt}{\bfseries\color{DefinitionInk}}{.\@emitthmsourcemark}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\normalfont\color{SlateInk}(#3)}}}

\newtheoremstyle{lemstyle}
  {0.7em}{0.7em}
  {\normalfont}
  {0pt}{\bfseries\color{SlateInk}}{.\@emitthmsourcemark}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\normalfont(#3)}}}

\newtheoremstyle{remstyle}
  {0.6em}{0.6em}
  {\normalfont}
  {0pt}{\bfseries\color{SlateInk}}{.\@emitthmsourcemark}{0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{(#3)}}
\makeatother

\theoremstyle{mainstyle}

\theoremstyle{thmstyle}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{lemstyle}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{defstyle}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remstyle}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont \topsep6\p@\@plus6\p@\relax
  \trivlist
  \item[\hskip\labelsep\bfseries\color{OxfordNavy}#1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother
\renewcommand{\proofname}{Proof}

\begin{document}

\frontmatter
\begin{titlepage}
\thispagestyle{empty}
\sffamily
\setlength{\parindent}{0pt}
\vspace*{0.03\textheight}

{\large\bfseries\color{DefinitionInk} A Guide to the Formal Proof in Lean\par}
\vspace{0.55em}
{\color{DefinitionInk}\rule{27mm}{1pt}\par}
\vspace{1.35em}

{\fontsize{29pt}{36pt}\linespread{1.06}\selectfont\bfseries\color{OxfordNavy}
 From Theta Lifts to the Proof\par
 of the Generalized Riemann\par
 Hypothesis\par}
\vspace{1.65em}

{\normalsize\rmfamily\color{SlateInk}
 Based on the readable Lean proof in
 \href{https://github.com/lsernau/grh-lean}{\texttt{lsernau/grh-lean}}
 and its accompanying blueprint.\par}
\vspace{0.35em}
{\small\sffamily\color{SlateInk!75}
 Upstream build environment: Lean 4.35.0\quad\textperiodcentered\quad
 Mathlib \texttt{56a00585}\par}

\vfill
\noindent
\providecommand{\CoverLink}[2]{\hyperref[#1]{#2}}
\ifPDFTeX
  \providecommand{\CoverSansFont}{\sffamily}
  \providecommand{\CoverSerifFont}{\rmfamily}
  \providecommand{\CoverEyebrowTrack}{\lsstyle}
\else
  \ifcsname CoverSansFont\endcsname\else
    \newfontfamily\CoverSansFont{texgyreheros}[
      Extension=.otf, UprightFont=*-regular, ItalicFont=*-italic,
      BoldFont=*-bold, BoldItalicFont=*-bolditalic]
  \fi
  \ifcsname CoverSerifFont\endcsname\else
    \newfontfamily\CoverSerifFont{texgyrepagella}[
      Extension=.otf, UprightFont=*-regular, ItalicFont=*-italic,
      BoldFont=*-bold, BoldItalicFont=*-bolditalic]
  \fi
  \providecommand{\CoverEyebrowTrack}{\addfontfeature{LetterSpace=7.0}}
\fi

\definecolor{CoverBg}{RGB}{244,245,247}
\definecolor{CoverStripLeft}{RGB}{231,234,238}
\definecolor{CoverStripRight}{RGB}{238,240,243}
\definecolor{CoverWaveFill}{RGB}{118,125,134}
\definecolor{CoverWaveLine}{RGB}{86,93,102}
\definecolor{CoverInk}{RGB}{50,55,62}
\definecolor{CoverMuted}{RGB}{98,105,114}
\definecolor{CoverLightInk}{RGB}{138,145,154}
\definecolor{CoverTierLight}{RGB}{156,163,172}
\definecolor{CoverTierDark}{RGB}{94,101,110}
\definecolor{CoverRule}{RGB}{204,209,216}
\definecolor{CoverHairline}{RGB}{218,222,228}
\definecolor{CoverGrid}{RGB}{217,221,227}
\definecolor{CoverAxis}{RGB}{108,115,124}

\providecommand{\CoverCriticalZeros}{%
  14.134725, 21.022040, 25.010858, 30.424876, 32.935062, 37.586178%
}
\providecommand{\CoverFillHardyZArea}[1][]{%
  \fill[#1] (0.5,0) -- plot coordinates {
    (0.33206,0.00000) (0.33580,0.11111) (0.34557,0.22222) (0.35830,0.33333)
    (0.37134,0.44444) (0.38326,0.55556) (0.39355,0.66667) (0.40220,0.77778)
    (0.40939,0.88889) (0.41532,1.00000) (0.42022,1.11111) (0.42426,1.22222)
    (0.42759,1.33333) (0.43033,1.44444) (0.43258,1.55556) (0.43440,1.66667)
    (0.43587,1.77778) (0.43704,1.88889) (0.43794,2.00000) (0.43861,2.11111)
    (0.43908,2.22222) (0.43936,2.33333) (0.43948,2.44444) (0.43944,2.55556)
    (0.43928,2.66667) (0.43899,2.77778) (0.43858,2.88889) (0.43807,3.00000)
    (0.43745,3.11111) (0.43674,3.22222) (0.43594,3.33333) (0.43505,3.44444)
    (0.43408,3.55556) (0.43304,3.66667) (0.43191,3.77778) (0.43071,3.88889)
    (0.42944,4.00000) (0.42810,4.11111) (0.42669,4.22222) (0.42521,4.33333)
    (0.42367,4.44444) (0.42206,4.55556) (0.42039,4.66667) (0.41866,4.77778)
    (0.41688,4.88889) (0.41503,5.00000) (0.41313,5.11111) (0.41117,5.22222)
    (0.40916,5.33333) (0.40710,5.44444) (0.40499,5.55556) (0.40282,5.66667)
    (0.40062,5.77778) (0.39837,5.88889) (0.39607,6.00000) (0.39374,6.11111)
    (0.39137,6.22222) (0.38897,6.33333) (0.38653,6.44444) (0.38407,6.55556)
    (0.38158,6.66667) (0.37907,6.77778) (0.37655,6.88889) (0.37401,7.00000)
    (0.37146,7.11111) (0.36891,7.22222) (0.36635,7.33333) (0.36380,7.44444)
    (0.36127,7.55556) (0.35874,7.66667) (0.35624,7.77778) (0.35377,7.88889)
    (0.35133,8.00000) (0.34893,8.11111) (0.34658,8.22222) (0.34428,8.33333)
    (0.34205,8.44444) (0.33988,8.55556) (0.33779,8.66667) (0.33579,8.77778)
    (0.33388,8.88889) (0.33207,9.00000) (0.33037,9.11111) (0.32879,9.22222)
    (0.32734,9.33333) (0.32602,9.44444) (0.32485,9.55556) (0.32384,9.66667)
    (0.32300,9.77778) (0.32233,9.88889) (0.32184,10.00000) (0.32155,10.11111)
    (0.32147,10.22222) (0.32159,10.33333) (0.32195,10.44444) (0.32253,10.55556)
    (0.32336,10.66667) (0.32443,10.77778) (0.32577,10.88889) (0.32738,11.00000)
    (0.32926,11.11111) (0.33142,11.22222) (0.33388,11.33333) (0.33664,11.44444)
    (0.33970,11.55556) (0.34308,11.66667) (0.34677,11.77778) (0.35078,11.88889)
    (0.35511,12.00000) (0.35978,12.11111) (0.36477,12.22222) (0.37010,12.33333)
    (0.37576,12.44444) (0.38176,12.55556) (0.38808,12.66667) (0.39474,12.77778)
    (0.40172,12.88889) (0.40902,13.00000) (0.41664,13.11111) (0.42456,13.22222)
    (0.43279,13.33333) (0.44131,13.44444) (0.45011,13.55556) (0.45918,13.66667)
    (0.46850,13.77778) (0.47806,13.88889) (0.48785,14.00000) (0.49785,14.11111)
    (0.50000,14.13473) (0.50804,14.22222) (0.51839,14.33333) (0.52890,14.44444)
    (0.53952,14.55556) (0.55025,14.66667) (0.56106,14.77778) (0.57192,14.88889)
    (0.58279,15.00000) (0.59367,15.11111) (0.60450,15.22222) (0.61527,15.33333)
    (0.62595,15.44444) (0.63649,15.55556) (0.64687,15.66667) (0.65705,15.77778)
    (0.66701,15.88889) (0.67670,16.00000) (0.68610,16.11111) (0.69516,16.22222)
    (0.70385,16.33333) (0.71214,16.44444) (0.72000,16.55556) (0.72738,16.66667)
    (0.73427,16.77778) (0.74062,16.88889) (0.74641,17.00000) (0.75161,17.11111)
    (0.75618,17.22222) (0.76010,17.33333) (0.76335,17.44444) (0.76590,17.55556)
    (0.76773,17.66667) (0.76882,17.77778) (0.76916,17.88889) (0.76873,18.00000)
    (0.76752,18.11111) (0.76552,18.22222) (0.76273,18.33333) (0.75914,18.44444)
    (0.75475,18.55556) (0.74957,18.66667) (0.74361,18.77778) (0.73687,18.88889)
    (0.72938,19.00000) (0.72114,19.11111) (0.71219,19.22222) (0.70254,19.33333)
    (0.69223,19.44444) (0.68129,19.55556) (0.66975,19.66667) (0.65766,19.77778)
    (0.64506,19.88889) (0.63200,20.00000) (0.61853,20.11111) (0.60470,20.22222)
    (0.59056,20.33333) (0.57618,20.44444) (0.56162,20.55556) (0.54695,20.66667)
    (0.53222,20.77778) (0.51751,20.88889) (0.50288,21.00000) (0.50000,21.02204)
    (0.48842,21.11111) (0.47417,21.22222) (0.46023,21.33333) (0.44666,21.44444)
    (0.43353,21.55556) (0.42092,21.66667) (0.40889,21.77778) (0.39751,21.88889)
    (0.38685,22.00000) (0.37697,22.11111) (0.36794,22.22222) (0.35980,22.33333)
    (0.35263,22.44444) (0.34646,22.55556) (0.34134,22.66667) (0.33733,22.77778)
    (0.33444,22.88889) (0.33272,23.00000) (0.33219,23.11111) (0.33286,23.22222)
    (0.33477,23.33333) (0.33790,23.44444) (0.34226,23.55556) (0.34784,23.66667)
    (0.35464,23.77778) (0.36262,23.88889) (0.37176,24.00000) (0.38204,24.11111)
    (0.39339,24.22222) (0.40578,24.33333) (0.41915,24.44444) (0.43344,24.55556)
    (0.44858,24.66667) (0.46448,24.77778) (0.48108,24.88889) (0.49829,25.00000)
    (0.50000,25.01086) (0.51601,25.11111) (0.53415,25.22222) (0.55260,25.33333)
    (0.57127,25.44444) (0.59004,25.55556) (0.60882,25.66667) (0.62748,25.77778)
    (0.64591,25.88889) (0.66402,26.00000) (0.68167,26.11111) (0.69877,26.22222)
    (0.71520,26.33333) (0.73087,26.44444) (0.74566,26.55556) (0.75948,26.66667)
    (0.77224,26.77778) (0.78385,26.88889) (0.79423,27.00000) (0.80331,27.11111)
    (0.81102,27.22222) (0.81730,27.33333) (0.82211,27.44444) (0.82540,27.55556)
    (0.82716,27.66667) (0.82735,27.77778) (0.82597,27.88889) (0.82303,28.00000)
    (0.81853,28.11111) (0.81251,28.22222) (0.80499,28.33333) (0.79603,28.44444)
    (0.78568,28.55556) (0.77401,28.66667) (0.76110,28.77778) (0.74704,28.88889)
    (0.73193,29.00000) (0.71587,29.11111) (0.69898,29.22222) (0.68138,29.33333)
    (0.66320,29.44444) (0.64458,29.55556) (0.62566,29.66667) (0.60659,29.77778)
    (0.58750,29.88889) (0.56854,30.00000) (0.54988,30.11111) (0.53165,30.22222)
    (0.51400,30.33333) (0.50000,30.42488) (0.49708,30.44444) (0.48102,30.55556)
    (0.46597,30.66667) (0.45204,30.77778) (0.43937,30.88889) (0.42805,31.00000)
    (0.41820,31.11111) (0.40990,31.22222) (0.40323,31.33333) (0.39827,31.44444)
    (0.39506,31.55556) (0.39364,31.66667) (0.39404,31.77778) (0.39627,31.88889)
    (0.40032,32.00000) (0.40617,32.11111) (0.41380,32.22222) (0.42314,32.33333)
    (0.43413,32.44444) (0.44669,32.55556) (0.46072,32.66667) (0.47612,32.77778)
    (0.49275,32.88889) (0.50000,32.93506) (0.51050,33.00000) (0.52920,33.11111)
    (0.54870,33.22222) (0.56885,33.33333) (0.58945,33.44444) (0.61035,33.55556)
    (0.63135,33.66667) (0.65226,33.77778) (0.67290,33.88889) (0.69308,34.00000)
    (0.71261,34.11111) (0.73130,34.22222) (0.74899,34.33333) (0.76550,34.44444)
    (0.78067,34.55556) (0.79434,34.66667) (0.80638,34.77778) (0.81665,34.88889)
    (0.82505,35.00000) (0.83146,35.11111) (0.83582,35.22222) (0.83806,35.33333)
    (0.83814,35.44444) (0.83602,35.55556) (0.83171,35.66667) (0.82521,35.77778)
    (0.81655,35.88889) (0.80581,36.00000) (0.79303,36.11111) (0.77833,36.22222)
    (0.76180,36.33333) (0.74359,36.44444) (0.72382,36.55556) (0.70268,36.66667)
    (0.68032,36.77778) (0.65694,36.88889) (0.63274,37.00000) (0.60792,37.11111)
    (0.58270,37.22222) (0.55729,37.33333) (0.53193,37.44444) (0.50684,37.55556)
    (0.50000,37.58618) (0.48223,37.66667) (0.45833,37.77778) (0.43535,37.88889)
    (0.41350,38.00000) (0.39296,38.11111) (0.37392,38.22222) (0.35655,38.33333)
    (0.34100,38.44444) (0.32740,38.55556) (0.31587,38.66667) (0.30650,38.77778)
    (0.29936,38.88889) (0.29450,39.00000) (0.29195,39.11111) (0.29170,39.22222)
    (0.29374,39.33333) (0.29800,39.44444) (0.30443,39.55556) (0.31292,39.66667)
    (0.32336,39.77778) (0.33560,39.88889) (0.34948,40.00000)
  } -- (0.5,40.0) -- cycle;%
}
\providecommand{\CoverDrawHardyZCurve}[1][]{%
  \draw[#1] plot coordinates {
    (0.33206,0.00000) (0.33580,0.11111) (0.34557,0.22222) (0.35830,0.33333)
    (0.37134,0.44444) (0.38326,0.55556) (0.39355,0.66667) (0.40220,0.77778)
    (0.40939,0.88889) (0.41532,1.00000) (0.42022,1.11111) (0.42426,1.22222)
    (0.42759,1.33333) (0.43033,1.44444) (0.43258,1.55556) (0.43440,1.66667)
    (0.43587,1.77778) (0.43704,1.88889) (0.43794,2.00000) (0.43861,2.11111)
    (0.43908,2.22222) (0.43936,2.33333) (0.43948,2.44444) (0.43944,2.55556)
    (0.43928,2.66667) (0.43899,2.77778) (0.43858,2.88889) (0.43807,3.00000)
    (0.43745,3.11111) (0.43674,3.22222) (0.43594,3.33333) (0.43505,3.44444)
    (0.43408,3.55556) (0.43304,3.66667) (0.43191,3.77778) (0.43071,3.88889)
    (0.42944,4.00000) (0.42810,4.11111) (0.42669,4.22222) (0.42521,4.33333)
    (0.42367,4.44444) (0.42206,4.55556) (0.42039,4.66667) (0.41866,4.77778)
    (0.41688,4.88889) (0.41503,5.00000) (0.41313,5.11111) (0.41117,5.22222)
    (0.40916,5.33333) (0.40710,5.44444) (0.40499,5.55556) (0.40282,5.66667)
    (0.40062,5.77778) (0.39837,5.88889) (0.39607,6.00000) (0.39374,6.11111)
    (0.39137,6.22222) (0.38897,6.33333) (0.38653,6.44444) (0.38407,6.55556)
    (0.38158,6.66667) (0.37907,6.77778) (0.37655,6.88889) (0.37401,7.00000)
    (0.37146,7.11111) (0.36891,7.22222) (0.36635,7.33333) (0.36380,7.44444)
    (0.36127,7.55556) (0.35874,7.66667) (0.35624,7.77778) (0.35377,7.88889)
    (0.35133,8.00000) (0.34893,8.11111) (0.34658,8.22222) (0.34428,8.33333)
    (0.34205,8.44444) (0.33988,8.55556) (0.33779,8.66667) (0.33579,8.77778)
    (0.33388,8.88889) (0.33207,9.00000) (0.33037,9.11111) (0.32879,9.22222)
    (0.32734,9.33333) (0.32602,9.44444) (0.32485,9.55556) (0.32384,9.66667)
    (0.32300,9.77778) (0.32233,9.88889) (0.32184,10.00000) (0.32155,10.11111)
    (0.32147,10.22222) (0.32159,10.33333) (0.32195,10.44444) (0.32253,10.55556)
    (0.32336,10.66667) (0.32443,10.77778) (0.32577,10.88889) (0.32738,11.00000)
    (0.32926,11.11111) (0.33142,11.22222) (0.33388,11.33333) (0.33664,11.44444)
    (0.33970,11.55556) (0.34308,11.66667) (0.34677,11.77778) (0.35078,11.88889)
    (0.35511,12.00000) (0.35978,12.11111) (0.36477,12.22222) (0.37010,12.33333)
    (0.37576,12.44444) (0.38176,12.55556) (0.38808,12.66667) (0.39474,12.77778)
    (0.40172,12.88889) (0.40902,13.00000) (0.41664,13.11111) (0.42456,13.22222)
    (0.43279,13.33333) (0.44131,13.44444) (0.45011,13.55556) (0.45918,13.66667)
    (0.46850,13.77778) (0.47806,13.88889) (0.48785,14.00000) (0.49785,14.11111)
    (0.50000,14.13473) (0.50804,14.22222) (0.51839,14.33333) (0.52890,14.44444)
    (0.53952,14.55556) (0.55025,14.66667) (0.56106,14.77778) (0.57192,14.88889)
    (0.58279,15.00000) (0.59367,15.11111) (0.60450,15.22222) (0.61527,15.33333)
    (0.62595,15.44444) (0.63649,15.55556) (0.64687,15.66667) (0.65705,15.77778)
    (0.66701,15.88889) (0.67670,16.00000) (0.68610,16.11111) (0.69516,16.22222)
    (0.70385,16.33333) (0.71214,16.44444) (0.72000,16.55556) (0.72738,16.66667)
    (0.73427,16.77778) (0.74062,16.88889) (0.74641,17.00000) (0.75161,17.11111)
    (0.75618,17.22222) (0.76010,17.33333) (0.76335,17.44444) (0.76590,17.55556)
    (0.76773,17.66667) (0.76882,17.77778) (0.76916,17.88889) (0.76873,18.00000)
    (0.76752,18.11111) (0.76552,18.22222) (0.76273,18.33333) (0.75914,18.44444)
    (0.75475,18.55556) (0.74957,18.66667) (0.74361,18.77778) (0.73687,18.88889)
    (0.72938,19.00000) (0.72114,19.11111) (0.71219,19.22222) (0.70254,19.33333)
    (0.69223,19.44444) (0.68129,19.55556) (0.66975,19.66667) (0.65766,19.77778)
    (0.64506,19.88889) (0.63200,20.00000) (0.61853,20.11111) (0.60470,20.22222)
    (0.59056,20.33333) (0.57618,20.44444) (0.56162,20.55556) (0.54695,20.66667)
    (0.53222,20.77778) (0.51751,20.88889) (0.50288,21.00000) (0.50000,21.02204)
    (0.48842,21.11111) (0.47417,21.22222) (0.46023,21.33333) (0.44666,21.44444)
    (0.43353,21.55556) (0.42092,21.66667) (0.40889,21.77778) (0.39751,21.88889)
    (0.38685,22.00000) (0.37697,22.11111) (0.36794,22.22222) (0.35980,22.33333)
    (0.35263,22.44444) (0.34646,22.55556) (0.34134,22.66667) (0.33733,22.77778)
    (0.33444,22.88889) (0.33272,23.00000) (0.33219,23.11111) (0.33286,23.22222)
    (0.33477,23.33333) (0.33790,23.44444) (0.34226,23.55556) (0.34784,23.66667)
    (0.35464,23.77778) (0.36262,23.88889) (0.37176,24.00000) (0.38204,24.11111)
    (0.39339,24.22222) (0.40578,24.33333) (0.41915,24.44444) (0.43344,24.55556)
    (0.44858,24.66667) (0.46448,24.77778) (0.48108,24.88889) (0.49829,25.00000)
    (0.50000,25.01086) (0.51601,25.11111) (0.53415,25.22222) (0.55260,25.33333)
    (0.57127,25.44444) (0.59004,25.55556) (0.60882,25.66667) (0.62748,25.77778)
    (0.64591,25.88889) (0.66402,26.00000) (0.68167,26.11111) (0.69877,26.22222)
    (0.71520,26.33333) (0.73087,26.44444) (0.74566,26.55556) (0.75948,26.66667)
    (0.77224,26.77778) (0.78385,26.88889) (0.79423,27.00000) (0.80331,27.11111)
    (0.81102,27.22222) (0.81730,27.33333) (0.82211,27.44444) (0.82540,27.55556)
    (0.82716,27.66667) (0.82735,27.77778) (0.82597,27.88889) (0.82303,28.00000)
    (0.81853,28.11111) (0.81251,28.22222) (0.80499,28.33333) (0.79603,28.44444)
    (0.78568,28.55556) (0.77401,28.66667) (0.76110,28.77778) (0.74704,28.88889)
    (0.73193,29.00000) (0.71587,29.11111) (0.69898,29.22222) (0.68138,29.33333)
    (0.66320,29.44444) (0.64458,29.55556) (0.62566,29.66667) (0.60659,29.77778)
    (0.58750,29.88889) (0.56854,30.00000) (0.54988,30.11111) (0.53165,30.22222)
    (0.51400,30.33333) (0.50000,30.42488) (0.49708,30.44444) (0.48102,30.55556)
    (0.46597,30.66667) (0.45204,30.77778) (0.43937,30.88889) (0.42805,31.00000)
    (0.41820,31.11111) (0.40990,31.22222) (0.40323,31.33333) (0.39827,31.44444)
    (0.39506,31.55556) (0.39364,31.66667) (0.39404,31.77778) (0.39627,31.88889)
    (0.40032,32.00000) (0.40617,32.11111) (0.41380,32.22222) (0.42314,32.33333)
    (0.43413,32.44444) (0.44669,32.55556) (0.46072,32.66667) (0.47612,32.77778)
    (0.49275,32.88889) (0.50000,32.93506) (0.51050,33.00000) (0.52920,33.11111)
    (0.54870,33.22222) (0.56885,33.33333) (0.58945,33.44444) (0.61035,33.55556)
    (0.63135,33.66667) (0.65226,33.77778) (0.67290,33.88889) (0.69308,34.00000)
    (0.71261,34.11111) (0.73130,34.22222) (0.74899,34.33333) (0.76550,34.44444)
    (0.78067,34.55556) (0.79434,34.66667) (0.80638,34.77778) (0.81665,34.88889)
    (0.82505,35.00000) (0.83146,35.11111) (0.83582,35.22222) (0.83806,35.33333)
    (0.83814,35.44444) (0.83602,35.55556) (0.83171,35.66667) (0.82521,35.77778)
    (0.81655,35.88889) (0.80581,36.00000) (0.79303,36.11111) (0.77833,36.22222)
    (0.76180,36.33333) (0.74359,36.44444) (0.72382,36.55556) (0.70268,36.66667)
    (0.68032,36.77778) (0.65694,36.88889) (0.63274,37.00000) (0.60792,37.11111)
    (0.58270,37.22222) (0.55729,37.33333) (0.53193,37.44444) (0.50684,37.55556)
    (0.50000,37.58618) (0.48223,37.66667) (0.45833,37.77778) (0.43535,37.88889)
    (0.41350,38.00000) (0.39296,38.11111) (0.37392,38.22222) (0.35655,38.33333)
    (0.34100,38.44444) (0.32740,38.55556) (0.31587,38.66667) (0.30650,38.77778)
    (0.29936,38.88889) (0.29450,39.00000) (0.29195,39.11111) (0.29170,39.22222)
    (0.29374,39.33333) (0.29800,39.44444) (0.30443,39.55556) (0.31292,39.66667)
    (0.32336,39.77778) (0.33560,39.88889) (0.34948,40.00000)
  };%
}

\begin{tikzpicture}[
  x=1pt, y=1pt,
  font=\CoverSerifFont\fontsize{9.2}{11.2}\selectfont,
  text=CoverInk,
  eyebrow/.style={
    anchor=west, inner sep=0pt,
    font=\CoverSansFont\bfseries\CoverEyebrowTrack\fontsize{7.6}{9.5}\selectfont,
    text=CoverInk
  },
  tier/.style={
    sharp corners, fill=white, draw=CoverHairline, line width=0.4pt,
    minimum width=178pt, minimum height=27pt, inner sep=0pt,
    font=\CoverSerifFont\fontsize{9.8}{12}\selectfont, text=CoverInk
  },
  flow arrow/.style={
    -{Stealth[length=4.0pt,width=2.8pt]}, draw=CoverAxis, line width=0.65pt
  },
  note/.style={
    inner sep=0pt, text=CoverMuted,
    font=\CoverSerifFont\fontsize{8.5}{10.8}\selectfont
  },
  step label/.style={
    anchor=north, align=center, inner sep=0pt,
    font=\CoverSerifFont\fontsize{8.5}{10.4}\selectfont, text=CoverInk
  },
  edge note/.style={
    anchor=south, inner sep=0pt,
    font=\CoverSerifFont\itshape\fontsize{8.0}{9.4}\selectfont, text=CoverMuted
  },
  tick label/.style={
    inner sep=0pt,
    font=\CoverSansFont\fontsize{7.5}{9}\selectfont, text=CoverMuted
  },
]
  \path[use as bounding box] (0,0) rectangle (435,346);
  \fill[CoverBg] (0,0) rectangle (435,346);

  \draw[CoverRule, line width=0.45pt] (16,108)  -- (419,108);
  \draw[CoverRule, line width=0.45pt] (214,122) -- (214,330);

  \node[eyebrow] at (16,328) {%
    {\color{CoverLightInk}01}\hspace{5pt}{\color{CoverRule}\rule[-0.12ex]{0.55pt}{1.15ex}}\hspace{5pt}THETA LIFTS%
  };

  \node[tier] (source) at (107,294) {Automorphic form \(f\) on \(G\)};
  \fill[CoverTierLight] (source.south west) rectangle ($(source.north west)+(1.8pt,0)$);

  \draw[CoverRule, line width=0.48pt]
    (21,274) .. controls (13,242) and (13,198) .. (21,166);
  \draw[CoverRule, line width=0.48pt]
    (193,274) .. controls (201,242) and (201,198) .. (193,166);
  \fill[CoverRule] (21,274) circle[radius=1.1pt]  (21,166) circle[radius=1.1pt]
                   (193,274) circle[radius=1.1pt] (193,166) circle[radius=1.1pt];

  \draw[flow arrow] (107,277.5) -- (107,253.5);
  \node[font=\CoverSerifFont\fontsize{10.0}{12}\selectfont, text=CoverInk] (integral) at (107,231) {%
    \CoverLink{eq:adelic-theta-integral}{\(\displaystyle
      (\Theta_\varphi f)(h)=\int_{[G]} f(g)\,\theta_\varphi(g,h)\,dg\)}%
  };
  \node[note, align=center] at (107,194) {%
    Integrate against the theta kernel\\
    over the source quotient \([G]\)%
  };
  \draw[flow arrow] (107,178.5) -- (107,154.5);

  \node[tier] (target) at (107,138) {Lifted form \(\Theta_\varphi f\) on \(H\)};
  \fill[CoverTierDark] (target.south west) rectangle ($(target.north west)+(1.8pt,0)$);

  \node[eyebrow] at (230,328) {%
    {\color{CoverLightInk}02}\hspace{5pt}{\color{CoverRule}\rule[-0.12ex]{0.55pt}{1.15ex}}\hspace{5pt}THE CRITICAL LINE%
  };

  \begin{scope}[shift={(264,179)}, x=120pt, y=3.05pt]
    \fill[CoverStripLeft]  (0,0)   rectangle (0.5,40.4);
    \fill[CoverStripRight] (0.5,0) rectangle (1,40.4);

    \foreach \yt in {10,20,30,40} {
      \draw[CoverGrid, line width=0.38pt] (-0.15,\yt) -- (1.10,\yt);
    }

    \draw[CoverRule, line width=0.55pt] (0,0) -- (0,40.4);
    \draw[CoverRule, line width=0.55pt] (1,0) -- (1,40.4);

    \CoverFillHardyZArea[fill=CoverWaveFill, fill opacity=0.14]
    \CoverDrawHardyZCurve[draw=CoverWaveLine, line width=0.82pt, line join=round]

    \draw[DeepBurgundy, line width=1.0pt, dash pattern=on 2.8pt off 2.0pt]
      (0.5,0) -- (0.5,40.4);

    \draw[CoverAxis, line width=0.58pt, -{Stealth[length=3.4pt,width=2.3pt]}]
      (-0.15,0) -- (1.13,0);
    \draw[CoverAxis, line width=0.58pt, -{Stealth[length=3.4pt,width=2.3pt]}]
      (-0.15,0) -- (-0.15,41.6);

    \foreach \yt in {0,10,20,30,40} {
      \draw[CoverAxis, line width=0.52pt] (-0.15,\yt) -- ++(-2.4pt,0);
      \node[tick label, anchor=east] at ($(-0.15,\yt)+(-4.4pt,0)$) {\yt};
    }

    \foreach \xt/\xl in {0/0, 1/1} {
      \draw[CoverAxis, line width=0.52pt] (\xt,0) -- ++(0,-2.4pt);
      \node[tick label, anchor=north] at ($(\xt,0)+(0,-4.4pt)$) {\xl};
    }
    \draw[DeepBurgundy, line width=0.68pt] (0.5,0) -- ++(0,-2.7pt);
    \node[tick label, anchor=north, text=DeepBurgundy,
          font=\CoverSansFont\bfseries\fontsize{7.7}{9}\selectfont]
      at ($(0.5,0)+(0,-4.4pt)$) {1/2};

    \node[anchor=south, inner sep=0pt, text=CoverInk,
          font=\CoverSerifFont\fontsize{8.1}{9.5}\selectfont]
      at ($(-0.15,41.6)+(0,2.4pt)$) {\(\operatorname{Im}(s)\)};
    \node[anchor=west, inner sep=0pt, text=CoverInk,
          font=\CoverSerifFont\fontsize{8.1}{9.5}\selectfont]
      at ($(1.13,0)+(2.4pt,0)$) {\(\operatorname{Re}(s)\)};

    \node[anchor=east, inner sep=0pt, text=CoverLightInk,
          font=\CoverSerifFont\fontsize{7.5}{9}\selectfont]
      at (0.26,7.2) {\(Z(t)\)};

    \foreach \zt in \CoverCriticalZeros {
      \filldraw[fill=DeepBurgundy, draw=white, line width=0.7pt]
        (0.5,\zt) circle[radius=2.35pt];
    }
  \end{scope}

  \node[note] at (324,154.5) {First six nontrivial zeros with \(\operatorname{Im}(s)>0\)};
  \node[align=center, inner sep=0pt,
        font=\CoverSerifFont\fontsize{9.0}{11.4}\selectfont, text=CoverInk] at (324,132.5) {%
    \CoverLink{thm:rh}{\textcolor{DeepBurgundy}{\textbf{RH}}}. Every nontrivial zero of \(\zeta(s)\) lies\\
    on the critical line \(\operatorname{Re}(s)=1/2\).%
  };

  \node[eyebrow] at (16,92) {%
    {\color{CoverLightInk}03}\hspace{5pt}{\color{CoverRule}\rule[-0.12ex]{0.55pt}{1.15ex}}\hspace{5pt}FROM THETA LIFTS TO THE PROOF OF GRH AND RH%
  };

  \draw[flow arrow] (46.0,64)  -- (103.8,64);
  \draw[flow arrow] (115.8,64) -- (175.8,64);
  \draw[flow arrow] (187.8,64) -- (247.8,64);
  \draw[flow arrow] (259.8,64) -- (319.8,64);
  \draw[flow arrow, draw=DeepBurgundy!65!CoverAxis] (331.8,64) -- (389.2,64);

  \node[edge note] at (290,71.5) {Landau criterion};
  \node[edge note] at (360,71.5) {Functional equations};

  \draw[CoverAxis!55, line width=0.58pt] (38,64) circle[radius=5.8pt];
  \fill[CoverTierDark] (38,64) circle[radius=3.5pt];

  \foreach \nx in {110,182,254,326} {
    \filldraw[fill=white, draw=CoverAxis, line width=0.85pt] (\nx,64) circle[radius=3.5pt];
    \fill[CoverTierDark] (\nx,64) circle[radius=1.15pt];
  }

  \draw[DeepBurgundy!65, line width=0.7pt] (398,64) circle[radius=6.6pt];
  \fill[DeepBurgundy] (398,64) circle[radius=3.9pt];

  \node[step label] at (38,52) {%
    \CoverLink{sec:theta-lifts}{Iterated}\\
    \CoverLink{sec:theta-lifts}{theta lifts}%
  };
  \node[step label] at (110,52) {%
    \CoverLink{sec:main-inequality}{Theorems}\\
    \CoverLink{sec:main-inequality}{A--C}%
  };
  \node[step label] at (182,52) {%
    \CoverLink{thm:star}{Main}\\
    \CoverLink{thm:star}{inequality}%
  };
  \node[step label] at (254,52) {%
    \CoverLink{thm:one-sided}{One-sided}\\
    \CoverLink{thm:one-sided}{prime-power}\\
    \CoverLink{thm:one-sided}{bound}%
  };
  \node[step label] at (326,52) {%
    \CoverLink{thm:half-plane}{Zero-free}\\
    \CoverLink{thm:half-plane}{half-plane}\\
    \CoverLink{thm:half-plane}{\(\operatorname{Re}(s)>1/2\)}%
  };
  \node[step label] at (398,52) {%
    \CoverLink{thm:rh}{\textcolor{DeepBurgundy}{\textbf{RH}}} and\\
    \CoverLink{thm:l-zeros}{\textcolor{DeepBurgundy}{\textbf{Dirichlet GRH}}}%
  };
\end{tikzpicture}
\par
\end{titlepage}

\chapter*{Abstract}
\addcontentsline{toc}{chapter}{Abstract}
\markboth{Abstract}{Abstract}

This monograph follows a streamlined Lean blueprint to give a systematic account of the complete argument for the Riemann hypothesis and the generalized Riemann hypothesis for Dirichlet $L$-functions. The blueprint is based on the simplified Lean~4 formalization by Luke Sernau (\url{https://github.com/lsernau/grh-lean}), which simplifies Levent Alpöge and Claude's GRH Lean proof.

The monograph was written as follows. After I had Codex (model: GPT-6.2) generate the Lean blueprint and check that it faithfully captures the formalization in the \texttt{grh-lean} project, I had Gemini Neon polish the language and reorganize the blueprint into a readable book. To understand the background of the proof, I also wrote a draft tracing how the idea of theta lifts goes back to Ramanujan and Hardy's work on representing integers as sums of 24 squares, and I had Gemini and Codex help with the concrete modular form and adelic calculations.

The Levent Alpöge and Claude GRH Lean proof still requires verification by the academic community. The details of this monograph would likewise benefit from expert verification, so I have shared it on the \href{https://hexagonmath.org/}{Hexagon} (\url{https://hexagonmath.org/}) platform.

The raw blueprint and the source files of the monograph are also available in my repository: \url{https://github.com/Euler2023/grh-blueprint}.

\cleardoublepage
\pdfbookmark[0]{Contents}{monograph-contents}
\tableofcontents

\chapter*{Preface}
\addcontentsline{toc}{chapter}{Preface}
\markboth{Preface}{Preface}

\section*{Sources and formal verification}

This book follows the
\href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh}{readable edition \texttt{grh/}},
which uses Lean~4.35.0 and the Mathlib commit \texttt{56a00585}. The proof framework is due to Levent Alpöge and Claude. See the original account in~\cite{Alpoge2026} and the description of the Lean code and accompanying documentation in the upstream repository. The five public theorems are collected in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Main.lean}{\texttt{Main.lean}}.
The first uses Mathlib's statement
\leanlink{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/RiemannZeta.lean\#L185}{RiemannHypothesis},
and the statements of the other four are in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Statements.lean}{\texttt{Statements.lean}}.

The upstream repository records the axiom audit and the checks of the individual proof terms in the
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/README.md}{README of the readable edition}.
According to that record, the five public theorems depend only on the standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}. We cite the Lean sources for the definitions, theorems, lemmas, and proof steps in footnotes to keep the mathematical exposition readable. Each link identifies the commit above and the precise line, so that readers can check the hypotheses and conclusions directly. See \appref{app:edition-comparison} for a comparison of the notation and analytic arguments of the readable and compact editions.

\section*{The Riemann hypothesis, its generalization, and their consequences}

In his foundational paper of 1859~\cite{Riemann1859}, Riemann connected the distribution of the primes to the analytic continuation, functional equation, and location of the nontrivial zeros of the complex function $\zeta(s)$. He proposed the Riemann hypothesis (RH), which asserts that every nontrivial zero of $\zeta(s)$ lies on the critical line $\RePart s=1/2$. Piltz~\cite{Piltz1884} subsequently extended the conjecture to all Dirichlet $L$-functions. This is the generalized Riemann hypothesis (GRH) proved in this book. For systematic treatments of the Riemann $\zeta$-function, see the classical monographs of Titchmarsh~\cite{Titchmarsh1986}, Edwards~\cite{Edwards1974}, and Ivić~\cite{Ivic1985}. Standard references for Dirichlet $L$-functions, zero distribution, and multiplicative analytic number theory include Davenport~\cite{Davenport2000}, Iwaniec and Kowalski~\cite{IwaniecKowalski2004}, and Montgomery and Vaughan~\cite{MontgomeryVaughan2007}. For modern surveys and background, see Bombieri~\cite{Bombieri2000} and Conrey~\cite{Conrey2003}.

RH and GRH for Dirichlet $L$-functions turn many classical conditional results in analytic, algebraic, and computational number theory into unconditional theorems. Broughan's three-volume work~\cite{Broughan2017a,Broughan2017b,Broughan2023} and the collection edited by Borwein et al.~\cite{BorweinEtAl2008} give systematic accounts of the arithmetic and analytic equivalents and consequences of RH. The five public theorems of this book directly imply the following representative results.
\begin{itemize}
\item \emph{Prime distribution and optimal estimates for arithmetic functions.} RH is equivalent to the square-root-scale errors $\pi(x)=\operatorname{li}(x)+O(\sqrt{x}\log x)$ and $\psi(x)=x+O(\sqrt{x}(\log x)^2)$ in the prime number theorem, due to von Koch~\cite{vonKoch1901}, with explicit constants in Schoenfeld~\cite{Schoenfeld1976}. It is also equivalent to Robin's inequality $\sigma(n)<e^{\gamma_{\mathrm E}}n\log\log n$ for the sum-of-divisors function when $n>5040$~\cite{Robin1984} and to Lagarias's elementary equivalent criterion~\cite{Lagarias2002}. It directly implies the Lindelöf hypothesis and square-root cancellation for the Möbius function, $\sum_{n\le x}\mu(n)=O_\varepsilon(x^{1/2+\varepsilon})$~\cite{Titchmarsh1986,IwaniecKowalski2004}.
\item \emph{Primes in arithmetic progressions and class number lower bounds.} GRH for Dirichlet $L$-functions gives the uniform square-root error $\psi(x;q,a)=x/\varphi(q)+O(\sqrt{x}(\log qx)^2)$ for primes in arithmetic progressions and an $O\bigl((\varphi(q)\log q)^2\bigr)$ bound for the least prime in a progression. It also rules out Siegel zeros and thus yields precise effective lower bounds for the class number $h(-D)$ of an imaginary quadratic field~\cite{Davenport2000,IwaniecKowalski2004,MontgomeryVaughan2007}.
\item \emph{Least quadratic nonresidues and deterministic primality testing.} Under GRH for Dirichlet $L$-functions, the least quadratic nonresidue modulo a prime $p$ satisfies the bound $O((\log p)^2)$ of Ankeny~\cite{Ankeny1952}, with the explicit bound $2(\log p)^2$ due to Bach~\cite{Bach1990}. Consequently, Miller's primality test runs in deterministic polynomial time~\cite{Miller1976,Bach1990}.
\end{itemize}
Results that depend on GRH for Dedekind $\zeta$-functions of general number fields or for higher-rank automorphic $L$-functions, such as Hooley's conditional proof of Artin's primitive root conjecture, require hypotheses beyond the Dirichlet $L$-functions treated by the public theorems of this book.

\section*{From Jacobi's theta functions to theta lifts}

The classical theta functions originated in Carl Gustav Jacob Jacobi's study of elliptic functions. In his 1828 paper he expressed elliptic functions in terms of theta functions. He developed the theory further in the \emph{New Foundations of the Theory of Elliptic Functions}, published the following year~\cite{Jacobi1828,Jacobi1829}. A familiar special case is the series obtained by summing a Gaussian over the integers,
\[
  \theta(t)=\sum_{n\in\mathbb Z} e^{-\pi n^2t},
  \qquad t>0.
\]
Poisson summation gives the transformation law $\theta(t)=t^{-1/2}\theta(1/t)$. In his 1859 paper, Riemann used it to prove the functional equation of the $\zeta$-function, explicitly citing page 184 of Jacobi's monograph~\cite{Riemann1859,Jacobi1829}. In $\RePart s>1$, he first wrote the completed function $\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$ as a Mellin integral of $(\theta(t)-1)/2$. Splitting the integral at $t=1$, he used the transformation law to rewrite the part over $0<t<1$ as an integral over $t>1$. The resulting expression gives the meromorphic continuation and is invariant under interchanging $s$ and $1-s$, whence $\Lambda(s)=\Lambda(1-s)$. In \secref{sec:public-theorems}, the corresponding functional equations carry nonvanishing in the right half-plane to the other side of the critical line.

In Jacobi's example, the exponent contains the one-variable quadratic form $n^2$. Replacing it by a positive definite quadratic form gives a theta series whose coefficients count representations of integers by that form. As Hardy analyzed in Lecture~IX of \emph{Ramanujan}~\cite{Hardy1940}, for $2s\le 8$ the exact representation count $r_{2s}(n)$ coincides identically with the circle-method singular series $\rho_{2s}(n)$, whereas for $2s=24$ a stark gap opens already at $n=1$ between $r_{24}(1)=48$ and $\rho_{24}(1)=16/691$, accounted for by Ramanujan's cusp-form error term involving $\tau(n)$. The two halves of this classical identity open two deep lines of development. On the main-term side, Siegel took weighted averages of the theta series in a genus with weights $1/|\mathrm O(M)|$, showing that the singular series computes this genus average and equals a Siegel Eisenstein series (reducing for $I_{24}$ at $n=1$ to the mass ratio $\mathrm{mass}(\mathcal G_{23})/\mathrm{mass}(\mathcal G(I_{24}))=16/691$)~\cite{Siegel1935,ConwaySloane1988,Li2023}; Weil used a representation of the metaplectic cover of the symplectic group to explain the transformation laws uniformly, recast the genus average as an adelic theta integral over the orthogonal group, and established the Siegel--Weil formula for classical groups~\cite{Weil1964,Weil1965,Weil1982}. On the error-term side, Ramanujan's conjecture $|\tau(p)|\le 2p^{11/2}$, treated in Hardy's Lecture~X, was proved by Deligne via the $\ell$-adic Galois representation attached to $\Delta$ and the Weil conjectures (the Riemann hypothesis over finite fields)~\cite{Deligne1971,Deligne1974}; the ensuing theory of $\ell$-adic Galois representations attached to automorphic forms on Shimura varieties likewise plays an essential role in \chapref{chap:congruences} when bounding twist congruence denominators. A self-contained exposition of this trajectory and a complete two-sided verification of $\rho_{24}(1)=16/691$ appear in \appref{app:hardy-theta-intro}. Howe's reductive dual pairs introduce two groups that centralize each other into this framework, allowing a single theta kernel to define an integral transform between them~\cite{Howe1979,Howe1989}.

Concretely, the Weil representation transforms the test function $\varphi$ by the source-group variable $g$ and the target-group variable $h$. Summing the resulting function over the rational points of the corresponding vector space gives the theta kernel $\theta_\varphi(g,h)$. For fixed $h$, multiply the kernel by an automorphic form on the source group and integrate in $g$ over the source automorphic quotient. The resulting automorphic form on the target group is the theta lift. Kudla's seesaw identity interchanges lifting and restriction in the pairing~\cite{Kudla1984}. Via the Siegel--Weil formula, the Rallis inner product formula relates the Petersson pairing of lifts to special values of automorphic $L$-functions and local pairings~\cite{Li1992,KudlaRallis1994,GQT2014}.

\begin{samepage}
\leavevmode\phantomsection\label{par:stepanov-method}
\emph{Stepanov's function-field method.} Let $C/\mathbb F_q$ be a smooth projective curve and let $U\subseteq C(\mathbb F_q)$ be the set of points to be counted. Suppose a nonzero rational function $F$ vanishes to order at least $e$ at every point of $U$ and its pole divisor has degree at most $d$. Then
\[
 e\,|U|\le \deg\bigl((F)_0\bigr)=\deg\bigl((F)_\infty\bigr)\le d.
\]
\end{samepage}
Here $(F)_0$ and $(F)_\infty$ are the zero and pole divisors, respectively. The construction must make $e$ large, keep $d$ under control, and ensure that $F$ is nonzero. Alongside the cohomological proof of the Riemann hypothesis for curves over finite fields due to Weil, Grothendieck, and Deligne, Stepanov introduced this elementary auxiliary-polynomial method for hyperelliptic curves over a prime field using $X^p-X$ and derivative conditions~\cite{Stepanov1969}, and Bombieri gave a systematic exposition using rational functions and the Frobenius map on the curve~\cite[Sections~I--II]{Bombieri1974}. The \hyperref[par:a-stepanov-count]{opening of the proof of Lemma~\ref*{lem:a-edge-defect-count}} gives a local application of the same counting principle to residue classes. In the immediate contemporary background, following the October 2026 uniform exclusion of Landau--Siegel zeros, Terence Tao remarked in his blog commentary on the close link to Stepanov's polynomial method for the Weil conjectures and suggested developing ``some sort of adelic version of Stepanov's method''~\cite{Tao2026SiegelComment} (see also~\cite{SIYZ2026}). The following month, Alpöge and Claude (AI) carried this comparison into an adelic number-field proof of full GRH.
\begin{itemize}
\item \emph{Using lift steps to simulate multiplicity.} According to Alpöge's account, for a von Mangoldt-weighted sum of length $x$, Claude proposed taking the number $m$ of theta lifts to be of order $\sqrt{x}$~\cite[p.~1]{Alpoge2026}. The proof compares local valuations at each step so that the divisibility gains add along the chain, while controlling the growth in norm and the cost of clearing denominators.

\item \emph{Transferring divisibility gains between two chains of lifts.} The Alpöge--Claude proof uses two chains between unitary groups over a CM extension, with splitting characters for the Weil representation~\cite{HKS1996}. Along the definite upper chain, a jet map in Taylor coefficients expresses the action of the archimedean kernel, and the finite adelic integral becomes a weighted sum over classes. The divisibility of higher derivatives on CM elliptic curves can thus control the lift kernels step by step. The local valuation bounds add along the chain, and the weighted prime-power sum records the gains at inert primes. See \secref{sec:theta-lifts} for the two lifts and their arrangement in chains and \chapref{chap:derivatives} for the jet divisibility estimates.

The seesaw identity used here compares entire chains. Starting with a definite source form, the first route applies the Poincaré map and then lifts along the lower chain, which starts indefinite and ends definite. The second route applies the composite algebraic theta lift along the definite upper chain and then restricts to the same terminal space. Stepwise unfolding of the Bessel periods along the lower chain gives the proportionality~\eqref{eq:a-seesaw}. The constant of proportionality is independent of the source form and twist, and the construction ensures that the upper-chain kernel data meet the required integrality conditions away from the twist modulus. The divisibility estimates for the upper chain therefore control the integral lattice for the lower-chain lifts. After rational normalization using the local gains, the squared norms of the lifts of the normalized images of the short integral forms of \statementlink{thm:short-forms}{Theorem~A(a)} are bounded by $\exp(H-mS+L)$ under every complex conjugate, for the trivial twist. Here $H$ is the common main amount, $S$ the total two-scale prime-power remainder, and $L$ the error budget. See \chapref{chap:upperbound} for the constructions and upper bounds.

\item \emph{Controlling the cost of lifting by comparing twists.} The covolume lower bound comes from comparing Gram determinants of the whole chain under twisting. The proof passes the single-step Rallis pairings through a commutative diagram and factors the full-chain determinant ratio into a product of single-step ratios, level factors, and ratios of partial Hecke $L$-values. At each $p$-adic embedding we choose a regular twist whose first $m$ powers simultaneously meet the local denominator bounds required at every step. Combining these comparisons in the global product formula gives the covolume lower bound for the trivial twist. See~\eqref{eq:c-chain-ratio} for the chain factorization and \chapref{chap:onelift} and \chapref{chap:congruences} for the single-step height and congruence denominator estimates, respectively.
\end{itemize}

\statementlink{thm:enough-forms}{Theorem~B} shows that the sum of the images of a small number of Poincaré translates nearly spans the target space. From those images we choose a linearly independent family coming from short integral forms, then apply the norm and index upper bounds and the covolume lower bound to that same family. Comparing the upper and lower bounds cancels the common main amount $H$ and gives the main inequality~\eqref{eq:ch1-star} for $mS$. Dividing by $m$ converts the number of lift steps into a square-root saving in the prime-power remainder. See \chapref{chap:reduction} for the deduction of GRH for Dirichlet $L$-functions from this estimate.

\section*{How the main results fit together}

The \hyperref[page:proof-dependencies]{proof dependency map} traces the inputs to Theorems A, B, and C across the chapters, and follows the main inequality through to the five public theorems.

Let $U$ and $W$ be the spaces of ramified source forms and good target forms, respectively, and write $r=\dim_{\CC}W$. Put $h=H-mS+L$, where $H$ is the common main amount in the upper and lower bounds, $S$ is the two-scale total remainder, and $L=fa(\log b)^4$ is the error budget. \statementlink{thm:short-forms}{Theorem~A(a)} gives the spanning set of source forms used to construct short vectors. \statementlink{thm:index-bound}{Theorem~A(b)} controls the local lattice index of their normalized images. Using a second moment, \statementlink{thm:enough-forms}{Theorem~B} bounds the number of translates and the dimension of the sum of their images, so that one can extract a linearly independent family satisfying the rank condition of \statementlink{thm:long-forms}{Theorem~C}. \statementlink{thm:long-forms}{Theorem~C} gives a covolume lower bound for this family through the anticyclotomic twist factorization of the chain and the global product formula~\cite{BombieriGubler2006}. Figure~\ref{fig:global-arch} shows how these results combine into the main inequality \eqref{eq:ch1-star} and lead to RH and GRH for Dirichlet $L$-functions.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
  input/.style={draw=OxfordNavy, rounded corners=1.5pt, fill=SoftSlateBg,
    text width=2.75cm, minimum height=0.90cm, inner sep=2pt, align=center, font=\small},
  result/.style={draw=OxfordNavy, rounded corners=1.5pt,
    text width=7.5cm, minimum height=0.62cm, inner sep=2pt, align=center, font=\small},
  primary/.style={result, draw=DeepBurgundy, fill=SoftIvory},
  arrow/.style={-{Stealth[length=1.5mm]}, color=OxfordNavy, line width=0.55pt},
]
  \node[input] (short) at (-5.25,0)
    {\hyperref[thm:short-forms]{\textbf{A(a)}}\\Norms of short forms};
  \node[input] (index) at (-1.75,0)
    {\hyperref[thm:index-bound]{\textbf{A(b)}}\\Local lattice index};
  \node[input] (span) at (1.75,0)
    {\hyperref[thm:enough-forms]{\textbf{B}}\\Spanning by translates};
  \node[input] (volume) at (5.25,0)
    {\hyperref[thm:long-forms]{\textbf{C}}\\Covolume lower bound};
  \node[primary] (star) at (0,-1.07)
    {Main inequality \eqref{eq:ch1-star}};
  \node[result, below=2.4mm of star] (onesided)
    {\hyperref[thm:one-sided]{\mbox{One-sided bound $R_{d,q_0}(y)\le y^{-1/2+\varepsilon}$}}};
  \node[result, below=2.4mm of onesided] (nonzeros)
    {\hyperref[thm:half-plane]{Nonvanishing in the right half-plane}};
  \node[primary, below=2.4mm of nonzeros] (public)
    {\hyperref[thm:rh]{\textbf{RH and GRH}}};
  \draw[arrow] (short.south) -- ++(0,-0.12)
    -| ([xshift=-29mm]star.north);
  \draw[arrow] (index.south) -- (index.south |- star.north);
  \draw[arrow] (span.south) -- (span.south |- star.north);
  \draw[arrow] (volume.south) -- ++(0,-0.12)
    -| ([xshift=29mm]star.north);
  \draw[arrow] (star) -- (onesided);
  \draw[arrow] (onesided) -- (nonzeros);
  \draw[arrow] (nonzeros) -- (public);
\end{tikzpicture}
\caption{The main inequality and its analytic applications. Each arrow runs from an input to a result that uses it.}
\label{fig:global-arch}
\end{figure}

\section*{Organization and suggested reading}

Begin with \chapref{chap:reduction}, taking Theorems~\statementlink{sec:a-conclusions}{A}, \statementlink{thm:enough-forms}{B}, and~\statementlink{thm:long-forms}{C} as inputs. It explains how the main inequality \eqref{eq:ch1-star} leads to nonvanishing and the critical-line conclusions for Dirichlet $L$-functions through the two-scale identity, a zero-density estimate for quadratic twists, and Landau's criterion. The rest of the book develops the upper and lower bounds.
\begin{itemize}
\item \emph{Upper bounds and spanning (\chapref{chap:derivatives} to \chapref{chap:spanning}).} \chapref{chap:derivatives} gives lower bounds for the $p$-adic valuations of theta-kernel derivatives on CM formal groups and proves attainability of coefficients. \chapref{chap:upperbound} uses the seesaw identity, marking at exceptional primes, and the elementary divisors of the edge Hecke operators to prove Theorems~\statementlink{thm:short-forms}{A(a)} and~\statementlink{thm:index-bound}{A(b)}. \chapref{chap:spanning} proves \statementlink{thm:enough-forms}{Theorem~B} by establishing a second-moment bound through Petersson unfolding, local correlation integrals, and a Poisson sieve.
\item \emph{Lower bounds and analytic inputs (\chapref{chap:determinant} to \chapref{chap:discrete-series}).} \chapref{chap:determinant} factors the Gram determinant ratio of the full lower chain into a product over its steps and deduces \statementlink{thm:long-forms}{Theorem~C} from the global product formula. \chapref{chap:onelift} constructs comparison operators and bounds the height of the single-step determinant ratio. \chapref{chap:congruences} uses crystalline Selmer modules, root-of-unity specialization, and Ribet elements to construct families of regular anticyclotomic twists and bound congruence denominators. \chapref{chap:discrete-series} gives a quantitative Laplace period lower bound for large-gap discrete series at the real place, used in the Bessel test in \statementlink{thm:enough-forms}{Theorem~B} and the spanning by auxiliary forms in \statementlink{thm:long-forms}{Theorem~C}.
\end{itemize}
\appref{app:lib-overview} lists the parts of the background library used in the proof. \appref{app:edition-comparison} compares the notation and analytic steps of the readable and compact editions. \appref{app:hardy-theta-intro} provides a self-contained historical and computational guide starting from Hardy's Lectures~IX, X, and~XII of \emph{Ramanujan}, tracing higher-degree Siegel theta series, the Siegel--Weil formula, a full verification of $\rho_{24}(1)=16/691$, and the $\tau(n)$--Weil-conjectures link through to the iterated theta lift chains of this book.

\section*{Notation}

Table~\ref{tab:global-scales} summarizes the global parameters and spaces along the main proof. See \chapref{chap:reduction} for the full constraints on the admissible data and their construction at large scales.

\begin{table}[htbp]
\centering
\caption{Admissible data and notation for spaces}
\label{tab:global-scales}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}
                  >{\raggedright\arraybackslash}p{0.69\textwidth}@{}}
\toprule
Notation & Meaning and conventions\\
\midrule
$q_0,d$ & Fixed parameters satisfying $18480\mid q_0$, with $d$ prime and $d\equiv q_0/2-1\pmod{q_0}$. \\
$K,E$ & $K=\QQ(\sqrt{-d})$ and $E=K(\zeta_{q_1})$, where $q_1$ is the cyclotomic modulus. \\
$\Phi,\Phi_a,\Phi_b$ & The set of infinite places of $E$ and two selected subsets, with $f=|\Phi|$. \\
$x,x_1,b,a$ & Primary scale, second scale, weight scale, and long order, with $a=xb$. \\
$m,k,r_0,t$ & Number of lifts and rank parameters, with $\sqrt{x}\le m\le2\sqrt{x}$, $k=r_0+1-m$, and $t=5r_0$. \\
$U,W,r$ & Spaces of ramified source forms and good target forms, and complex target dimension $r=\dim_{\CC}W$. \\
$M,N$ & Product $M=p_0p_1$ of the principal congruence level primes, and ramification level prime $N$. \\
$H,S,B,L$ & Main amount, total two-scale remainder, and error budgets $B=fa(\log b)^3$ and $L=B\log b$. \\
\bottomrule
\end{tabular}
\end{table}

The upper chain $X_0,\ldots,X_m$ consists of standard positive definite Hermitian spaces of $E$-ranks $\operatorname{rk}_E X_j=k+j(t+1)$. The lower chain $Y_0,\ldots,Y_m$ has $\operatorname{rk}_E Y_j=r_0+jt$, and its last term $Y_m$ embeds into $X_m$ as a positive definite subspace of codimension one. For the single-step comparison at step $j$, the descent pair $W_j,V_j$ has $E$-ranks $r_0$ and $r_0+t$, respectively. Here $V_j$ is positive definite and $W_j$ has $m-j$ negative signs at each infinite place. The rank $r_0$ refers to the target Hermitian space over $E$, while $r=\dim_{\CC}W$ is the complex dimension of the space of good target forms.

\clearpage
\begingroup
\def\ProofMapInBook{}
\phantomsection
\label{page:proof-dependencies}
\addcontentsline{toc}{chapter}{Proof dependency map}
\thispagestyle{plain}
\noindent\makebox[\linewidth][c]{
\begingroup%
\newcommand{\MapLink}[2]{%
  \ifdefined\ProofMapInBook%
    \hyperref[#1]{\textcolor{MapJump}{#2}}%
  \else%
    #2%
  \fi%
}%
\newcommand{\MapRef}[2]{%
  \ifdefined\ProofMapInBook%
    \MapLink{#1}{\ref*{#1}}%
  \else%
    #2%
  \fi%
}%
\newcommand{\MapSection}[2]{\S\MapRef{#1}{#2}}%
\newcommand{\MapLem}{Lem.}%
\newcommand{\MapThm}{Thm.}%
\newcommand{\MapId}[1]{\textbf{#1}}%
\newcommand{\MapLemma}[2]{\MapId{\MapLem~\MapRef{#1}{#2}}}%
\newcommand{\MapTheorem}[2]{\MapId{\MapThm~\MapRef{#1}{#2}}}%
\newcommand{\MapFont}[2]{\normalfont\sffamily\linespread{1}\fontsize{#1}{#2}\selectfont}%
\newcommand{\MapArrow}{\enspace{\MapFont{10}{11}\ensuremath{\to}}\enspace}%
\definecolor{MapNavy}{HTML}{20354C}%
\definecolor{MapBlue}{HTML}{47678A}%
\definecolor{MapGreen}{HTML}{35695F}%
\definecolor{MapBurgundy}{HTML}{864A58}%
\definecolor{MapOchre}{HTML}{786037}%
\definecolor{MapViolet}{HTML}{5D5078}%
\definecolor{MapSlate}{HTML}{64717C}%
\definecolor{MapJump}{HTML}{195A9A}%
\begin{tikzpicture}[
  x=1cm, y=-1cm,
  map node/.style={
    draw=MapNavy, fill=white, text=MapNavy, rounded corners=1.7pt,
    line width=.5pt, align=center, inner xsep=2.3pt, inner ysep=1.45pt, outer sep=.25pt,
    font=\MapFont{9.5}{11.15}
  },
  map upper/.style={draw=MapBlue, fill=MapBlue!5},
  map span/.style={draw=MapGreen, fill=MapGreen!6},
  map period/.style={draw=MapGreen, fill=MapGreen!11},
  map volume/.style={draw=MapBurgundy, fill=MapBurgundy!5},
  map analytic/.style={draw=MapOchre, fill=MapOchre!6},
  map public/.style={draw=MapViolet, fill=MapViolet!6},
  map gate/.style={line width=.85pt, font=\MapFont{11}{12}},
  map heading/.style={anchor=west, inner sep=0pt, font=\MapFont{10.5}{12}\bfseries},
  map direct/.style={draw=MapNavy, line width=.58pt, -{Stealth[length=1.40mm,width=1.12mm]}},
  map technical/.style={draw=MapSlate, line width=.55pt, dash pattern=on 2.6pt off 1.5pt,
    -{Stealth[length=1.35mm,width=1.08mm]}},
  map cases/.style={draw=MapBlue, line width=.68pt, dash pattern=on 3pt off 1.3pt,
    -{Stealth[length=1.40mm,width=1.12mm]}},
  map implication/.style={draw=MapSlate, line width=.63pt, densely dotted,
    -{Stealth[length=1.35mm,width=1.08mm]}},
  map crossover/.style={preaction={draw=white, line width=1.85pt, -}},
  map key/.style={anchor=west, inner sep=0pt, font=\MapFont{9.5}{10.8}, text=MapNavy},
]
\path[use as bounding box] (0,0) rectangle (15.30,22.40);

\node[text=MapNavy, font=\MapFont{18}{20}\bfseries, inner sep=0pt,
  minimum width=7.6cm, minimum height=.65cm] (title) at (7.65,.43)
  {Proof dependency map};

\draw[map direct] (.34,1.18) -- (1.04,1.18);
\node[map key] at (1.17,1.18) {Direct};
\draw[map technical] (3.89,1.18) -- (4.59,1.18);
\node[map key] at (4.72,1.18) {Technical input};
\draw[map cases] (7.79,1.18) -- (8.49,1.18);
\node[map key] at (8.62,1.18) {Case split};
\draw[map implication] (12.01,1.18) -- (12.71,1.18);
\node[map key] at (12.84,1.18) {Implication};
\draw[MapSlate!40, line width=.45pt] (.32,1.54) -- (14.99,1.54);

\node[map heading,text=MapBlue] at (.32,1.90) {A\quad Norms and lattice indices};
\node[map heading,text=MapGreen] at (6.34,1.90) {B\quad Spanning};
\node[map heading,text=MapBurgundy] at (9.35,1.90) {C\quad Covolume lower bound};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (jets) at (1.63,2.94)
  {\MapId{\MapRef{thm:ch2-normal-form}{2.5}, \MapRef{lem:a-charged-schur-jet}{2.8}}\\
   Taylor form\\and valuations};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (cases) at (1.63,4.37)
  {\MapId{\MapRef{thm:a-edge-elementary-divisors}{3.20} / \MapSection{sec:a-hecke}{3.2}--\MapRef{sec:a-level-prime}{3.4}}\\
   Local divisibility\\and colength};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (loss) at (1.63,5.80)
  {\MapLemma{lem:a-uniform-divisibility}{3.48}\\
   Uniform local\\loss};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (short) at (1.63,7.23)
  {\MapId{\MapLem~\MapRef{lem:a-short-source-basis}{3.4}, \MapRef{lem:a-composite-size}{3.7}}\\
   Short integral\\forms and norms};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (seesaw) at (4.64,4.37)
  {\MapTheorem{thm:a-seesaw}{3.65}\\
   Seesaw identity\\for the lift chains};

\node[map node,map upper,minimum width=2.64cm,minimum height=1.10cm] (ramified) at (4.64,7.23)
  {\MapId{\MapLem~\MapRef{lem:a-ramified-dimension}{3.5}--\MapRef{lem:a-ramified-loss-scale}{3.6}}\\
   Ramified source\\codimension};

\node[map node,map upper,map gate,minimum width=2.64cm,minimum height=1.10cm] (a1) at (1.63,8.86)
  {\MapId{A(a)\enspace\MapRef{thm:short-forms}{3.66}}\\
   Norm bound};

\node[map node,map upper,map gate,minimum width=2.64cm,minimum height=1.10cm] (a2) at (4.64,8.86)
  {\MapId{A(b)\enspace\MapRef{thm:index-bound}{3.67}}\\
   Index bound};

\node[map node,map period,minimum width=2.64cm,minimum height=1.10cm] (laplace) at (7.65,2.94)
  {\MapId{\MapRef{lem:ch8-pointwise}{8.3}, \MapRef{thm:ch8-laplace}{8.4}}\\
   Laplace bound\\for real periods};

\node[map node,map period,minimum width=2.64cm,minimum height=1.10cm] (stationary) at (7.65,4.37)
  {\MapId{\MapLink{use:ch8-stationary-period}{\S8.4}}\\
   Stationary\\position periods};

\node[map node,map span,minimum width=2.64cm,minimum height=1.10cm] (bessel) at (7.65,5.80)
  {\MapId{\MapLink{use:ch8-bessel}{\S8.4 \textperiodcentered\ Bessel}}\\
   Real-place tests};

\node[map node,map span,minimum width=2.64cm,minimum height=1.10cm] (moments) at (7.65,7.23)
  {\MapId{\MapRef{lem:b-amplitude-blocks}{4.1}, \MapRef{lem:b-near-isometry}{4.30}, \MapRef{lem:b-second-moment}{4.45}}\\
   Near isometry\\and 2nd moment};

\node[map node,map span,map gate,minimum width=2.64cm,minimum height=1.10cm] (b) at (7.65,8.86)
  {\MapId{B\enspace\MapRef{thm:enough-forms}{4.46}}\\
   Near spanning};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (coeff) at (10.66,2.94)
  {\MapLemma{lem:c-derivative-sharpness}{2.16}\\
   Jet coefficient\\lower bound};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (hecke) at (10.66,4.37)
  {\MapId{\MapRef{lem:c-test-pairing-lower}{6.5} \textperiodcentered\ \MapRef{lem:c-main-pair-height}{6.6} \textperiodcentered\ \MapRef{lem:c-hecke-product-height}{6.7}}\\
   Inverse Hecke\\ratios via tests};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (restriction) at (10.66,5.80)
  {\MapId{\MapLink{use:ch8-restriction}{\S8.4}}\\
   Rank gap of one\\restriction spans};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (aux) at (10.66,7.23)
  {\MapLemma{lem:c-auxiliary-forms}{5.1}\\
   Auxiliary forms\\with integral lifts};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (factor) at (10.66,8.86)
  {\MapLemma{lem:c-chain-factorization}{5.2}\\
   Chain Gram ratio\\as a product};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (regular) at (13.67,2.94)
  {\MapId{\MapRef{def:regular-twist-family}{7.1} \textperiodcentered\ \MapRef{lem:c-selmer-simultaneous-twist}{7.20}}\\[3pt]
   \MapId{\MapRef{lem:c-clearing-determinant}{7.43}/\MapRef{lem:c-local-twist}{7.44}/\MapRef{lem:c-regular-family}{7.45}}\\
   Regular twists};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (comp) at (13.67,4.37)
  {\MapId{\MapLem~\MapRef{lem:c-comparison-operator}{6.46}--\MapRef{lem:c-compression-identity}{6.47}}\\
   Comparison and\\compression};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (single) at (13.67,5.80)
  {\MapLemma{lem:c-single-volume-height}{6.48}\\
   Single-step\\Gram ratio height};

\node[map node,map volume,minimum width=2.64cm,minimum height=1.10cm] (sync) at (13.67,7.23)
  {\MapLemma{lem:c-good-twists-volume}{5.3}\\
   One twist family\\for all steps};

\node[map node,map volume,map gate,minimum width=2.64cm,minimum height=1.10cm] (c) at (13.67,8.86)
  {\MapId{C\enspace\MapRef{thm:long-forms}{5.4}}\\
   Covolume};

\node[map node,map gate,fill=MapNavy!6,minimum width=6.06cm,minimum height=1.10cm,
  font=\MapFont{11}{14}]
  (star) at (7.65,10.40)
  {\MapTheorem{thm:star}{1.33}\quad Main inequality\\
   $mS\le fa(\log b)^5$};

\node[map heading,text=MapOchre] at (.32,11.40) {Prime-power remainder};
\node[map heading,text=MapOchre] at (9.34,11.40) {Landau's criterion};

\node[map node,map analytic,minimum width=2.64cm,minimum height=1.10cm] (scales) at (1.63,12.46)
  {\MapId{\MapLem~\MapRef{lem:data-existence}{1.45}--\MapRef{lem:data-scales}{1.46}}\\
   Admissible data\\and scales};

\node[map node,map analytic,minimum width=2.64cm,minimum height=1.10cm] (far) at (4.64,12.46)
  {\MapId{\MapLem~\MapRef{lem:weighted-pnt}{1.48}--\MapRef{lem:second-scale}{1.49}}\\
   Fixed-modulus\\prime estimate};

\node[map node,map analytic,minimum width=2.64cm,minimum height=1.10cm] (normalize) at (7.65,12.46)
  {\MapId{\MapRef{lem:remainder}{1.20}, \MapRef{lem:normalized}{1.47}}\\
   Two-scale\\remainder bound};

\node[map node,map analytic,minimum width=2.64cm,minimum height=1.10cm] (qtwist) at (10.66,12.46)
  {\MapId{\MapRef{lem:theta-detect}{1.60}, \MapRef{lem:theta-tail-average}{1.65}--\MapRef{lem:twist-choice}{1.68}}\\
   Tail bounds and\\quadratic twists};

\node[map node,map analytic,minimum width=2.64cm,minimum height=1.10cm] (residues) at (13.67,12.46)
  {\MapId{\MapLem~\MapRef{lem:prime-transform}{1.69}--\MapRef{lem:landau}{1.70}}\\
   Residues and\\Landau's lemma};

\node[map node,map analytic,map gate,minimum width=5.23cm,minimum height=1.10cm] (one) at (4.64,13.90)
  {\MapId{\MapRef{lem:integer-bound}{1.50}, \MapThm~\MapRef{thm:one-sided}{1.51}}\\
   One-sided remainder bound};

\node[map node,map analytic,map gate,minimum width=5.23cm,minimum height=1.10cm] (criterion) at (12.17,13.90)
  {\MapTheorem{thm:criterion}{1.71}\\
   Landau-type nonvanishing};

\node[map node,map analytic,map gate,minimum width=7.15cm,minimum height=1.37cm] (half) at (7.65,15.49)
  {\MapTheorem{thm:half-plane}{1.72}\\
   Dirichlet $L$ nonvanishing for $\operatorname{Re}s>1/2$\\
   Except $s=1$ for the principal character};

\node[map heading,text=MapViolet] at (.32,16.57) {Five public theorems};

\node[map node,map public,minimum width=4.43cm,minimum height=1.03cm] (zsym) at (2.61,17.52)
  {\MapLemma{lem:zeta-reflection}{1.76}\\
   {\MapFont{10}{11.15}$\zeta$} zero symmetry};

\node[map node,map public,minimum width=4.43cm,minimum height=1.03cm] (lsym) at (12.69,17.52)
  {\MapId{\MapLem~\MapRef{lem:primitive-zero-reflection}{1.74}--\MapRef{lem:dirichlet-reflection}{1.75}}\\
   Dirichlet {\MapFont{10}{11.15}$L$} zero symmetry};

\node[map node,map public,map gate,minimum width=4.43cm,minimum height=1.19cm] (rh) at (2.61,19.00)
  {\MapTheorem{thm:rh}{1.77}\\
   Riemann hypothesis};

\node[map node,map public,map gate,minimum width=4.43cm,minimum height=1.19cm] (zline) at (2.61,20.63)
  {\MapTheorem{thm:zeta-zeros}{1.78}\\
   Nontrivial $\zeta$ zeros\\on the critical line};

\node[map node,map public,map gate,minimum width=4.18cm,minimum height=1.19cm] (grh_half) at (7.65,19.35)
  {\MapTheorem{thm:right-nonvanishing}{1.79}\\
   Generalized Riemann\\hypothesis, half-plane};

\node[map node,map public,map gate,minimum width=4.43cm,minimum height=1.19cm] (grh_line) at (12.69,19.00)
  {\MapTheorem{thm:l-zeros}{1.80}\\
   Critical-strip $L(s,\chi)$ zeros\\on the critical line};

\node[map node,map public,map gate,minimum width=4.43cm,minimum height=1.19cm] (grh_primitive) at (12.69,20.63)
  {\MapTheorem{thm:primitive}{1.81}\\
   Critical line for\\primitive characters};

\draw[map technical] (jets.south) -- (cases.north);
\draw[map cases] (cases.south) -- (loss.north);
\draw[map direct] (short.south) -- (a1.north);
\draw[map direct,map crossover] ([xshift=-8mm]ramified.south) -- (3.84,8.15)
  -- (3.06,8.15) -- (3.06,8.86) -- (a1.east);
\draw[map direct] (ramified.south) -- (a2.north);
\draw[map direct] (seesaw.west) -- (3.15,4.37) -- (3.15,7.97)
  -- (2.52,7.97) -- ([xshift=8.9mm]a1.north);
\draw[map direct] (seesaw.east) -- (6.20,4.37) -- (6.20,7.97)
  -- (5.51,7.97) -- ([xshift=8.7mm]a2.north);
\draw[map technical] (loss.west) -- (.15,5.80) -- (.15,8.68) -- ([yshift=1.8mm]a1.west);
\draw[map direct,map crossover] (loss.east) -- (3.02,5.80) -- (3.02,7.89)
  -- (3.60,7.89) -- ([xshift=-10.4mm]a2.north);
\draw[map implication] (laplace.south) -- (stationary.north);
\draw[map technical] (stationary.south) -- (bessel.north);
\draw[map technical] (bessel.south) -- (moments.north);
\draw[map direct] (moments.south) -- (b.north);
\draw[map direct,map crossover] (ramified.east) -- (6.07,7.23)
  -- (6.07,8.86) -- (b.west);

\draw[map technical] (coeff.south) -- (hecke.north);
\draw[map technical] (regular.west) -- (12.12,2.94) -- (12.12,3.66)
  -- (11.45,3.66) -- ([xshift=7.9mm]hecke.north);
\draw[map technical] ([yshift=-1.6mm]regular.east) -- (15.10,3.10)
  -- (15.10,5.80) -- (single.east);
\draw[map direct] (comp.south) -- (single.north);
\draw[map direct] (hecke.south) -- (10.66,5.08) -- (12.83,5.08)
  -- ([xshift=-8.4mm]single.north);
\draw[map direct] ([yshift=1.6mm]regular.east) -- (15.25,2.78)
  -- (15.25,7.23) -- (sync.east);
\draw[map direct] (single.south) -- (sync.north);
\draw[map implication] (stationary.east) -- (9.16,4.37) -- (9.16,5.07)
  -- (9.77,5.07) -- ([xshift=-8.9mm]restriction.north);
\draw[map technical] (restriction.south) -- (aux.north);
\draw[map direct] (aux.south) -- (10.66,8.05) -- (12.86,8.05)
  -- ([xshift=-8.1mm]c.north);
\draw[map direct] (factor.east) -- (c.west);
\draw[map direct] (sync.south) -- (c.north);

\draw[map direct] (a1.south) -- (1.63,9.74) -- (5.17,9.74) -- ([xshift=-24.8mm]star.north);
\draw[map direct] (a2.south) -- (4.64,9.57) -- (6.69,9.57) -- ([xshift=-9.6mm]star.north);
\draw[map direct] (b.south) -- (7.65,9.57) -- (8.22,9.57) -- ([xshift=5.7mm]star.north);
\draw[map direct] (c.south) -- (13.67,9.57) -- (10.13,9.57) -- ([xshift=24.8mm]star.north);

\draw[map direct] (star.south) -- (normalize.north);
\draw[map direct] (normalize.south) -- (7.65,13.19) -- (6.61,13.19) -- ([xshift=19.7mm]one.north);
\draw[map direct] (scales.south) -- (1.63,13.19) -- (2.67,13.19) -- ([xshift=-19.7mm]one.north);
\draw[map direct] (far.south) -- (one.north);
\draw[map direct] (qtwist.south) -- (10.66,13.19) -- (10.89,13.19) -- ([xshift=-12.8mm]criterion.north);
\draw[map direct] (residues.south) -- (13.67,13.19) -- (13.45,13.19) -- ([xshift=12.8mm]criterion.north);
\draw[map direct] (criterion.south) -- (12.17,14.67) -- (9.53,14.67) -- ([xshift=18.8mm]half.north);
\draw[map direct] (one.south) -- (4.64,14.67) -- (5.77,14.67) -- ([xshift=-18.8mm]half.north);

\draw[map direct] ([xshift=-17.3mm]half.south) -- (5.92,16.37) -- (5.16,16.37)
  -- (5.16,19.00) -- (rh.east);
\draw[map direct] (zsym.south) -- (rh.north);
\draw[map implication] (rh.south) -- (zline.north);
\draw[map implication] (half.south) -- (grh_half.north);
\draw[map direct] ([xshift=17.3mm]half.south) -- (9.38,16.37) -- (10.14,16.37)
  -- (10.14,19.00) -- (grh_line.west);
\draw[map direct] (lsym.south) -- (grh_line.north);
\draw[map implication] (grh_line.south) -- (grh_primitive.north);

\draw[MapSlate!40, line width=.45pt] (.32,21.44) -- (14.99,21.44);
\node[map key] at (.32,21.66) {\MapId{Cross-chapter links}\quad
  \MapRef{lem:c-derivative-sharpness}{2.16}\MapArrow\MapRef{lem:c-test-pairing-lower}{6.5}\quad
  \MapRef{def:regular-twist-family}{7.1}\MapArrow\MapRef{lem:c-main-pair-height}{6.6}, \MapRef{lem:c-single-volume-height}{6.48}\quad
  \MapRef{lem:c-single-volume-height}{6.48}, \MapRef{lem:c-regular-family}{7.45}\MapArrow\MapRef{lem:c-good-twists-volume}{5.3}};
\node[map key] at (.32,22.21) {\MapId{Real-place periods}\quad
  \MapLink{use:ch8-bessel}{\S8.4 \textperiodcentered\ Bessel}\MapArrow\MapRef{lem:b-amplitude-blocks}{4.1}\quad
  \MapLink{use:ch8-restriction}{\S8.4 \textperiodcentered\ Rank gap one}\MapArrow\MapRef{lem:c-auxiliary-forms}{5.1}};
\end{tikzpicture}%
\endgroup%
}\par
\clearpage
\endgroup

\mainmatter
\chapter{The Core Theorems and the Proof of GRH}
\label{chap:reduction}

\begin{chapterguide}
The proof first bounds the total remainder $S$ for given admissible data and then constructs admissible data for every sufficiently large primary scale. This gives a one-sided upper bound for the prime remainder and ultimately implies nonvanishing of the $L$-functions. This chapter gives the full analytic reduction. Theorems~\statementlink{sec:a-conclusions}{A}, \statementlink{thm:enough-forms}{B}, and~\statementlink{thm:long-forms}{C} are proved in \chapref{chap:upperbound}, \chapref{chap:spanning}, and \chapref{chap:determinant}, respectively.
\end{chapterguide}

\section{Fixed parameters and admissible data}
\label{sec:admissible-data}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/FieldsAndPlaces.lean}{58}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/ImaginaryQuadraticField.lean\#L97}{Imaginary quadratic fields in the authors' library}.}
\begin{definition}[Fixed parameters]
\label{def:parameters}
\emitthmsource
The fixed parameters $P=(q_0,d)$ consist of a positive integer $q_0$ and a prime $d$ satisfying
\begin{equation}
 18480\mid q_0,\qquad d\equiv q_0/2-1\pmod{q_0}.
\label{eq:fixed-parameters}
\end{equation}
In the Lean formalization, the second congruence condition is equivalently expressed as $q_0\mid 2(d+1)$ and $q_0\nmid d+1$.
Since $16\mid q_0$, we have $d\equiv7\pmod8$. Write $K=\mathbb Q(\sqrt{-d})$ for the imaginary quadratic field.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/FieldsAndPlaces.lean}{193}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/FieldsAndPlaces.lean\#L102}{Tower degree and moduli}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/Cyclotomic/Basic.lean\#L652}{Cyclotomic extensions in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/NumberField/Discriminant/Basic.lean\#L78}{Root discriminant in Mathlib}.}
\begin{definition}[Cyclotomic extension and auxiliary moduli]
\label{def:cyclotomic-field}
\emitthmsource
Given fixed parameters $P$ and a positive integer $s$, called the tower exponent, set
\[
 d_s=3^{\lfloor\log_3s\rfloor+5}2^s,\qquad
 q_1=q_0d_s,\qquad q_2=(q_0d)^{s+6}.
\]
Choose a primitive $q_1$-th root of unity $\zeta_{q_1}$ and put $E=K(\zeta_{q_1})$.
The \emph{root discriminant} of this \emph{CM field} is denoted by
$\mathrm{rd}_E=|\mathrm{Disc}(E)|^{1/[E:\mathbb Q]}$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/FieldsAndPlaces.lean}{280}. See also \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/NumberField/InfinitePlace/Basic.lean\#L56}{Infinite places in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/Cyclotomic/Gal.lean\#L77}{The cyclotomic Galois group in Mathlib}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/FieldsAndPlaces.lean\#L276}{Galois coordinates and the map from integers to infinite places}.}
\begin{definition}[Cyclotomic coordinates on the infinite places]
\label{def:infinite-place-coordinates}
\emitthmsource
Let $\Phi$ be the set of infinite places (also called archimedean places) of $E$, and write $f=|\Phi|$.
Fix a complex embedding of $K$. Exactly one of the two conjugate embeddings associated with each infinite place of $E$ extends it.
The action of this unique representative on $\zeta_{q_1}$ gives the coordinate identification
\[
 \Phi\simeq\operatorname{Gal}(E/K)\simeq(\mathbb Z/q_1\mathbb Z)^\times.
\]
We use these coordinates to give $\Phi$ a multiplicative structure. For each divisor $q'\mid q_1$, let $c_{q'}(\tau)$ be the unit residue class obtained by reducing the coordinate of $\tau$ modulo $q'$.
Given an integer $n$, if $n$ is coprime to $q_1$, let $\nu_n\in\Phi$ be the infinite place with coordinate $-n$. Otherwise, let $\nu_n$ be the place corresponding to the identity.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/AdmissibleData.lean}{71}.}
\begin{definition}[Admissible data]
\label{def:admissible-data}
\emitthmsource
A set of \emph{admissible data} $D$ for the fixed parameters $P$ consists of the following quantities subject to the stated constraints.
\begin{itemize}
\item The positive integer scales $x,x_1,b$ satisfy
\begin{equation}
 (\log b)^{100}\le x,\quad x^{10^6}\le x_1,\quad x_1^{10^6}\le b,\quad
 (\log x_1)^6\le\log b,\quad \log\log b\ge 10^{12}C(P),
\label{eq:admissible-scales}
\end{equation}
Here $C(P)$ depends only on $P$ and incorporates the bound for the conjugates of the integral vacuum, derivative terms from the cyclotomic polynomial, and the Chowla--Selberg constant.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L50}{The parameter constant}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/IntegralVacuum.lean\#L280}{Bound for the conjugates of the integral vacuum}.}
\item The number $m$ of steps in the \emph{theta lift} chain is a positive power of $2$ with $\sqrt x\le m\le2\sqrt x$. The common rank $r_0$ of the single-step descents is a positive power of $3$ with $x^5\le r_0\le3x^5$. The tower exponent $s$ is determined by $2^s=m^{22}$ and satisfies $s\le32\log x$. We also require $q_1x_1\mid b$.
\item Write $a=xb$ for the \emph{long order} and set $k=r_0+1-m$ and $t=5r_0$. Choose a set of $b$-places $\Phi_b\subseteq c_{q_0}^{-1}(-1)$ satisfying the cardinality bound $d_s\le|\Phi_b|\log b$ and the following \emph{sparseness} condition. For every prime $p\le kt$, let $q'_p$ be the largest divisor of $q_1$ coprime to $p$. Then there are no $\sigma,\tau,\rho\in\Phi_b$ and integers $0<i<j<3^{\lfloor\log_3s\rfloor+4}$ for which
\[
 c_{q'_p}(\tau/\sigma)\equiv\pm p^i,\qquad
 c_{q'_p}(\rho/\sigma)\equiv\pm p^j\pmod{q'_p}
\]
hold simultaneously (the two signs may be chosen independently). Define the weight $\kappa_\tau$ of a place by
\begin{equation}
 \kappa_\tau=
 \begin{cases}
 b, &\tau\in\Phi_b,\\
 a/x_1,&\tau\notin\Phi_b.
 \end{cases}
\label{eq:admissible-place-weights}
\end{equation}
Since $x_1\mid b$, both possible weights are integers.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L58}{The sparseness condition}.}
\item Choose distinct primes $p_0,p_1\in[b^{10},b^{11}]$ for the \emph{principal congruence level}, set $M=p_0p_1$, and choose the ramification level prime $N$ with $p_0,p_1,N\equiv1\pmod{q_2^2}$. Write $\bar\kappa=(\prod_{\tau\in\Phi}\kappa_\tau)^{1/f}$ for the geometric mean of the place weights and impose
\[
 N_-=\bar\kappa^m\left(\frac{M\mathrm{rd}_E}{2\pi}\right)^{m-1}b^{-15/2},
 \qquad \log N_-\le\log N\le\log N_-+\sqrt{\log b}.
\]
The data also include an algebraic integer $\pi_M$ in $K$ and an algebraic integer $\pi_N$ in $E$ satisfying
$\pi_M\overline{\pi_M}=M$ and $\pi_N\overline{\pi_N}=N$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L139}{Level primes and their integral factorizations}.}
\end{itemize}
\end{definition}

For given admissible data $D$, the ranks at the steps of the upper chain of definite spaces are $n_j=k+j(t+1)$. Theorems~\statementlink{sec:a-conclusions}{A}, \statementlink{thm:enough-forms}{B}, and~\statementlink{thm:long-forms}{C} are formulated in terms of these quantities with $D$ fixed. \statementref{Lemmas}{lem:admissible-construction}, \ref{lem:admissible-fields}, and~\ref{lem:data-existence} give the explicit construction and existence of admissible data at large scales. See \secref{sec:data-construction}.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/AdmissibleData.lean}{237}.}
\begin{definition}[$a$-places]
\label{def:a-places}
\emitthmsource
Let $D$ be admissible data. The set of $a$-places is $\Phi_a=\{\tau\in\Phi:c_{q_0}(\tau)=1\}$.
\end{definition}

Since $q_1/q_0=d_s$ and $q_1$ and $q_0$ have the same prime factors, the reduction map $(\mathbb Z/q_1\mathbb Z)^\times\to(\mathbb Z/q_0\mathbb Z)^\times$ is surjective. The fiber over each residue class has exactly $d_s$ elements. Hence $|\Phi_a|=d_s$ and $f=\varphi(q_0)|\Phi_a|$, where $\varphi$ is \emph{Euler's totient function}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/PrimeSums.lean\#L75}{Cardinality of the fiber over $1$ and the number of infinite places}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/Data/Nat/Totient.lean\#L37}{Euler's totient function in Mathlib}.}

\section{Prime-power weights and remainders}
\label{sec:prime-remainders}

\thmsource{Lean source: \leansourcelink{src/Lib/General/NumberTheory/ImaginaryQuadraticField.lean}{67}. See also \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/DirichletCharacter/Basic.lean\#L39}{Dirichlet characters in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/DirichletContinuation.lean\#L60}{Dirichlet $L$-functions in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/DirichletContinuation.lean\#L337}{Continuation for principal characters in Mathlib}.}
\begin{definition}[Dirichlet $L$-functions with the pole removed]
\label{def:entire-l}
\emitthmsource
Let $q\ge1$ and let $\psi$ be a \emph{Dirichlet character} modulo $q$, that is, a complex character of $(\mathbb Z/q\mathbb Z)^\times$ extended by zero on nonunit residue classes.
If $\psi$ is identically $1$ on the units, it is called the \emph{principal character}.
Define the entire function $\widetilde L(s,\psi)$ by taking $L(s,\psi)$ when $\psi$ is nonprincipal and the entire continuation of $(s-1)L(s,\psi)$ across $s=1$ when $\psi$ is principal.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/PrimeError.lean}{43}. See also \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/ArithmeticFunction/VonMangoldt.lean\#L66}{The von Mangoldt function in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LegendreSymbol/Basic.lean\#L109}{The Legendre symbol in Mathlib}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/ImaginaryQuadraticField.lean\#L56}{The quadratic character in the authors' library}.}
\begin{definition}[Prime-power weights on residue classes]
\label{def:prime-weight}
\emitthmsource
For a positive integer $q$, let $\chi_d(n)=(n/d)$ be the \emph{Legendre symbol} modulo $d$. Let $\Lambda$ be the \emph{von Mangoldt function}, which takes the value $\log p$ on prime powers $p^j$ with $j\ge1$ and is zero on all other positive integers.
Define
\[
 \lambda_q(n)=\mathbf 1_{n\equiv1\pmod q}\Lambda(n)\bigl(1-\chi_d(n)\bigr).
\]
When $q=1$, the congruence condition holds trivially for all integers. The quadratic character of the imaginary quadratic field $K=\mathbb Q(\sqrt{-d})$ is $\chi_K=\chi_d$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/PrimeError.lean}{52}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/ImaginaryQuadraticField.lean\#L62}{The quadratic twist in the authors' library}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/Analysis/Calculus/LogDeriv.lean\#L32}{The logarithmic derivative in Mathlib}.}
\begin{definition}[Mean logarithmic derivative and constant term]
\label{def:log-derivative-mean}
\emitthmsource
Let $q\ge1$ and let $\psi$ be a Dirichlet character modulo $q$. Lift $\psi$ and $\chi_d$ to modulus $qd$ and write $\psi\chi_d$ for their product, the \emph{quadratic twist}.
For a function $F$, write $\mathcal D F=F'/F$ for its \emph{logarithmic derivative}, with division following Lean's convention that it is defined everywhere.
Define
\[
 G_{d,q}(s)=\frac1{\varphi(q)}
 \left(
   \sum_{\psi\bmod q}\left[
      (\mathcal D\widetilde L(\,\cdot\,,\psi\chi_d))(s)
       -(\mathcal D\widetilde L(\,\cdot\,,\psi))(s)
   \right]-1
 \right),\qquad C_{d,q}=\operatorname{Re}G_{d,q}(1),
\]
The sum is over all complex Dirichlet characters modulo $q$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/PrimeError.lean}{60}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Zeros/PrimeError.lean\#L60}{Definition of the remainder in Lean}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Zeros/PrimeError.lean\#L198}{Rewriting the remainder as a positive-part sum}.}
\begin{definition}[Weighted prime remainder]
\label{def:prime-remainder}
\emitthmsource
For a positive integer $q\ge1$ and a real number $z>0$, define the weighted \emph{prime remainder} by
\begin{equation}
 R_{d,q}(z)
 =\sum_{1\le n\le z}\lambda_q(n)\left(\frac1n-\frac1z\right)
 -\frac{\log z}{\varphi(q)}-C_{d,q}.
\label{eq:ch1-Rdq}
\end{equation}
Here $n$ runs over all positive integers at most $z$, so the sum includes contributions from general prime powers. Throughout the book, $u_+=\max(u,0)$ denotes the \emph{positive part} of a real number $u$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/FieldsAndPlaces.lean}{202}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/ImaginaryQuadraticField.lean\#L71}{The Chowla--Selberg constant}.}
\begin{definition}[CM period]
\label{def:cm-period}
\emitthmsource
Let $\gamma_{\mathrm E}$ be the Euler--Mascheroni constant. The normalized \emph{CM period} used in the admissible data is
\begin{equation}
 \Omega=\frac{2\pi}{\mathrm{rd}_E}
       \exp\!\left(\gamma_{\mathrm E}-\operatorname{Re}
                       \frac{L'}{L}(1,\chi_K)\right),
\label{eq:cm-period}
\end{equation}
The exponent is the \emph{Chowla--Selberg constant} in the authors' library. See the classical formula of Selberg and Chowla for complex multiplication periods and $L$-derivative values~\cite{SelbergChowla1967}.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/AdmissibleData.lean}{257}.}
\begin{definition}[Size of the derivatives at infinity]
\label{def:jet-size}
\emitthmsource
For each degree $j\ge0$, write $s_\infty(j)=\log(j!)+j\log(M/\Omega)$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/AdmissibleData.lean}{248}.}
\begin{definition}[Weighted prime sum at a place]
\label{def:weighted-prime-sum}
\emitthmsource
For a real number $y$ and an infinite place $\tau\in\Phi$, define
\begin{equation}
 s_{\rm fin}(y,\tau)
 =\sum_{1\le n\le a}\lambda_1(n)
       \bigl(y/n-\kappa_{\nu_n\tau}\bigr)_+ ,
\label{eq:weighted-prime-sum}
\end{equation}
Here $\nu_n$ acts by translation on $\Phi$ as in \statementref{Definition}{def:infinite-place-coordinates}, and $\kappa$ is the two-valued place weight of \statementref{Definition}{def:admissible-data}.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{64}.}
\begin{definition}[Average main term of the weighted prime sum]
\label{def:prime-sum-main-term}
\emitthmsource
Write
\[
 s_{\rm main}
 =a\left(\log a-\frac1f\sum_{\tau\in\Phi}\log\kappa_\tau+C_{d,1}\right).
\]
This is the main term in the average of $s_{\rm fin}(a,\tau)$ over $\Phi_a$. \statementref{Lemma}{lem:cancel-prime-sum-main-term} computes it explicitly.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{59}.}
\begin{definition}[Main amount]
\label{def:main-amount}
\emitthmsource
Define the \emph{main amount} by
\begin{equation}
 H=mk\sum_{\tau\in\Phi}
       \bigl(s_\infty(\kappa_\tau)-s_{\rm fin}(\kappa_\tau,\tau)\bigr),
\label{eq:main-amount}
\end{equation}
Here $m$ is the number of lifts and $k$ is the initial rank of the upper chain. Throughout, write
$\ell=\log b$, $B=fa\ell^3$, and $L=fa\ell^4$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{71}.}
\begin{definition}[Total remainder]
\label{def:total-remainder}
\emitthmsource
Define the \emph{total remainder} by
\[
 S=\sum_{\tau\in\Phi_a}\bigl(s_{\rm fin}(a,\tau)-s_{\rm main}\bigr).
\]
We first apply \statementref{Theorem}{thm:star} to bound $mS$ from above. We then use the two-scale identity of \statementref{Lemma}{lem:remainder} to isolate the remainder $R_{d,q_0}(x)$ at the smaller scale $x$.
\end{definition}

\section{The two-scale identity}
\label{sec:two-scale-identity}

Truncating positive-part sums expresses the place-weighted prime sums in terms of sums over prime powers classified modulo $q_0$. We count the number of translates by each integer $n$ that land in each of the two weight regions. Exact cancellation of the average main terms then gives the two-scale identity~\eqref{eq:ch1-remainder-eq}.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{43}.}
\begin{lemma}[Truncated positive-part sums]
\label{lem:positive-part-cutoff}
\emitthmsource
Let $a$ be a positive integer and let $0<z\le a$ be real. Put
$F_q(z)=\sum_{1\le n\le a}\lambda_q(n)(a/n-a/z)_+$. Then
\[
 F_q(z)=a\left(R_{d,q}(z)+\varphi(q)^{-1}\log z+C_{d,q}\right).
\]
\end{lemma}
\begin{proof}
The positive part is zero for $n>z$, and the expression in parentheses is also zero for $n=z$. Thus we can truncate the sum to $1\le n\le z$. Factoring out $a$ and using \statementref{Definition}{def:prime-remainder} gives the identity.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{99}.}
\begin{lemma}[Counting translates into the high-weight places]
\label{lem:count-weighted-places}
\emitthmsource
For every positive integer $n$, we have
\[
 \bigl|\{\tau\in\Phi_a:\nu_n\tau\in\Phi_b\}\bigr|=
 \begin{cases}
 |\Phi_b|,&n\equiv1\pmod{q_0},\\
 0,&n\not\equiv1\pmod{q_0}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Suppose $n\equiv1\pmod{q_0}$. Since $q_1$ and $q_0$ have the same prime divisors, $n$ and $q_1$ are coprime, so $c_{q_0}(\nu_n)=-1$. Multiplication by $\nu_n$ bijects the fiber $\Phi_a$ over $1$ with the fiber $c_{q_0}^{-1}(-1)$ over $-1$. As $\Phi_b\subseteq c_{q_0}^{-1}(-1)$, the set $\Phi_b$ has exactly $|\Phi_b|$ preimages in $\Phi_a$.
If $n\not\equiv1\pmod{q_0}$ and $(n,q_1)=1$, then $c_{q_0}(\nu_n\tau)=-n\not\equiv-1\pmod{q_0}$ for every $\tau\in\Phi_a$. If $(n,q_1)>1$, then $\nu_n$ is the identity place, so $c_{q_0}(\nu_n\tau)=1\not\equiv-1\pmod{q_0}$. In both cases there is no $\tau\in\Phi_a$ satisfying $\nu_n\tau\in\Phi_b$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{132}.}
\begin{lemma}[Weighted prime sums over the $a$-places]
\label{lem:sum-weighted-prime-sums}
\emitthmsource
Write $A=|\Phi_a|$ and $J=|\Phi_b|$. Then
\[
\begin{aligned}
 \sum_{\tau\in\Phi_a}s_{\rm fin}(a,\tau)
 &=a\bigl[A R_{d,1}(x_1)+J(R_{d,q_0}(x)-R_{d,q_0}(x_1))\bigr]\\
 &\quad+a\left[A(\log x_1+C_{d,1})
           +\frac{J}{\varphi(q_0)}(\log x-\log x_1)\right].
\end{aligned}
\]
\end{lemma}
\begin{proof}
Exchange the finite sums over $n$ and $\tau$. For fixed $n$, first assign the baseline weight $a/x_1$ to all $A$ places. Then for every $\tau\in\Phi_a$ satisfying $\nu_n\tau\in\Phi_b$, replace $(a/n-a/x_1)_+$ by $(a/n-a/x)_+$, since $b=a/x$. By \statementref{Lemma}{lem:count-weighted-places} this correction occurs only when $n\equiv1\pmod{q_0}$, in which case it occurs $J$ times. The sum is therefore
\[
 A F_1(x_1)+J\bigl(F_{q_0}(x)-F_{q_0}(x_1)\bigr).
\]
Since $0<x\le x_1\le a$, apply \statementref{Lemma}{lem:positive-part-cutoff} at the two cut-offs $x,x_1$. The constant terms $C_{d,q_0}$ cancel in the difference. Collecting the remainders and logarithms gives the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/PrimeSums.lean\#L110}{The summation over integers in Lean}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{161}.}
\begin{lemma}[Computing the average main term]
\label{lem:cancel-prime-sum-main-term}
\emitthmsource
With the notation $A,J$ as above, we have
\[
 A s_{\rm main}=a\left[A(\log x_1+C_{d,1})
                    +\frac{J}{\varphi(q_0)}(\log x-\log x_1)\right].
\]
\end{lemma}
\begin{proof}
Sum the logarithms using the two place weights. Take $\log(a/x_1)$ as the baseline for all $f$ infinite places and subtract $\log x-\log x_1$ at each of the $J$ high-weight places. This gives
\[
 \sum_{\tau\in\Phi}\log\kappa_\tau
 =f(\log a-\log x_1)-J(\log x-\log x_1).
\]
Substitute this into \statementref{Definition}{def:prime-sum-main-term} and simplify using $f=\varphi(q_0)A$ to obtain the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{175}.}
\begin{lemma}[The two-scale remainder identity]
\label{lem:remainder}
\emitthmsource
The total remainder $S$ satisfies the two-scale identity
\begin{equation}
 S=a\left[|\Phi_b|\bigl(R_{d,q_0}(x)-R_{d,q_0}(x_1)\bigr)
                  +|\Phi_a|R_{d,1}(x_1)\right].
\label{eq:ch1-remainder-eq}
\end{equation}
\end{lemma}
\begin{proof}
By \statementref{Definition}{def:total-remainder}, the total remainder $S$ is the left-hand side of \statementref{Lemma}{lem:sum-weighted-prime-sums} minus $|\Phi_a|s_{\rm main}$. The expression from \statementref{Lemma}{lem:cancel-prime-sum-main-term} cancels the main term exactly, leaving the required two-scale identity.
\end{proof}

\section{Adelic unitary groups, spaces of forms, and twisted lattices}
\label{sec:automorphic-spaces}

\thmsource{Lean source: \leansourcelink{src/Lib/Adelic/Adeles/Basic.lean}{98}. See also \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/RingTheory/DedekindDomain/FiniteAdeleRing.lean\#L95}{The ring of finite adeles in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/NumberField/AdeleRing.lean\#L56}{The adele ring in Mathlib}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Adeles/Basic.lean\#L94}{Finite adeles and the adele ring}.}
\begin{definition}[The adele ring and finite adeles]
\label{def:adele-ring}
\emitthmsource
Let $E$ be a CM field with ring of integers $\mathcal O_E$. For each finite place $w$, viewed as a nonzero prime ideal of $\mathcal O_E$, write $E_w$ for the completion of $E$ at $w$ and $\mathcal O_w$ for its ring of integers.
The ring of \emph{ring of finite adeles} $\mathbb A_f=\mathbb A_{E,f}$ is the restricted product of the local fields $E_w$ with respect to the subrings $\mathcal O_w$. Its integral subring is $\widehat{\mathcal O}_E=\prod_w\mathcal O_w$.
Since $E$ is totally imaginary, its \emph{adele ring} is
\[
 \mathbb A=\mathbb A_E=\Bigl(\prod_{\tau\in\Phi}\mathbb C\Bigr)\times\mathbb A_f ,
\]
The chosen infinite-place embeddings give the diagonal embedding of $E$ into $\mathbb A$ (and $\mathbb A_f$).
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Adelic/Unitary/Defs.lean}{496}. See also \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/LinearAlgebra/UnitaryGroup.lean\#L105}{Unitary matrix groups in Mathlib}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/Groups/CongruenceSubgroups.lean\#L302}{The unitary group of a general Hermitian matrix}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Unitary/Defs.lean\#L185}{Finite adelic and adelic unitary groups}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Unitary/Defs.lean\#L498}{Hermitian spaces with a base point}.}
\begin{definition}[Hermitian spaces and adelic unitary groups]
\label{def:unitary-space}
\emitthmsource
Let $R$ be a commutative ring with involution and let $J\in\mathrm M_n(R)$ be a Hermitian matrix. Its \emph{unitary group} is
\[
 \Ugrp(J)(R)=\bigl\{g\in\mathrm{GL}_n(R): g^* J g=J\bigr\}.
\]
Take $R=\mathbb A_f$ and $J=I_n$ to get the finite adelic unitary group $G_f=\Ugrp(I_n)(\mathbb A_f)$, whose standard compact open level is $K_0=G_f\cap\mathrm{GL}_n(\widehat{\mathcal O}_E)$. For a sign configuration $s\colon I\to\{\pm1\}$, write $G_\infty=\prod_{\tau\in\Phi}\Ugrp(\operatorname{diag}(s))(\mathbb C)$ and define the adelic unitary group $G=G_\infty\times G_f$.
A \emph{Hermitian space with a point} $V=(J,x)$ consists of a Hermitian matrix $J$ over $E$ and a point $x\in\mathrm{GL}_n(\mathbb A)$. At each infinite place $x^*Jx$ equals $\operatorname{diag}(s)$, and at each finite place it equals $I_n$. Conjugation $g\mapsto xgx^{-1}$ gives the isomorphism $G\simeq \Ugrp(J)(\mathbb A)$ and embeds the rational unitary group as a discrete subgroup $\Gamma=x^{-1}\Ugrp(J)(E)x\le G$. Its projection to the finite adelic group is $\Gamma_f\le G_f$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms.lean}{109}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/Basic.lean\#L104}{Adelic automorphic forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms.lean\#L112}{Smooth algebraic automorphic forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms.lean\#L126}{The Weyl gauge}.}
\begin{definition}[Automorphic forms and algebraic automorphic forms]
\label{def:algebraic-form}
\emitthmsource
On a Hermitian space with base point $V$, a continuous function $F\colon G\to\mathbb C$ is an \emph{automorphic form} if it is left $\Gamma$-invariant and right invariant under a compact open subgroup $K\le G_f$, called its level.
When $V$ is the standard definite Hermitian space of rank $n$, a \emph{algebraic modular form} of weight $(\kappa,e)$ is a function $\varphi\colon G_f\to\mathbb C^{\operatorname{Weyl}(n,\kappa)}$ with values in the coordinate space of the corresponding Weyl representation. It satisfies left equivariance $\varphi(\gamma g)=\rho_{\kappa,e}(\gamma)\varphi(g)$ for $\gamma\in\Gamma$ and has an open right-translation stabilizer. Gross develops this theory in~\cite{Gross1999}.
For each $p$-adic place $\iota$, the \emph{Weyl gauge} of a form at $g$ is the maximum $p$-adic absolute value among the coordinates of $g^{-1}\cdot\iota(\varphi(g))$. The form is integral at $\iota$ if this gauge is at most $1$ at every point.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Lattices/TwistedLattice.lean}{105}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/TwistedLattice.lean\#L109}{Definition of a twisted lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/TwistedLattice.lean\#L159}{Local lattice index upper bound}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/TwistedLattice.lean\#L275}{Covolume upper bound}.}
\begin{definition}[Twisted lattices, local lattice indices, and covolumes]
\label{def:twisted-lattice}
\emitthmsource
A \emph{twisted lattice} $L$ on a complex vector space $V$ for a set of twists $T$ containing the trivial twist $1$ consists of the following data. For each $\xi\in T$ there is a complex inner product space $H_\xi$, a linear map $\Theta_\xi\colon V\to H_\xi$, and a predicate for admissibility at each prime $p$. For each $p$-adic isomorphism $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_p$ there is an integral lattice submodule $\mathcal L_{\xi,\iota}\subset H_\xi$, and we write $\bar\iota(z)=\iota(\bar z)$. For each twist admissible at $p$ the pairing between $\mathcal L_{\xi,\bar\iota}$ and $\mathcal L_{\xi,\iota}$ is required to be integral at $\iota$. Finally the trivial-twist space $H_1$ has coordinates in which the pairing is represented by a rational positive definite matrix.
Write $V_\iota^{\mathrm{int}}=\{y\in V:\forall\xi\text{ admissible at }p,\ \Theta_\xi y\in\mathcal L_{\xi,\iota}\}$ for the submodule of vectors integral at $\iota$. For a finite family $y\colon S\to V$ we make the following definitions.
\begin{itemize}
\item The family $y$ satisfies the logarithmic local lattice index bound $\mathcal I_\delta(y)$ (\emph{IndexLe}) if there exist nonnegative local losses $(j_p)$ with $\sum_p j_p\log p\le\delta$ for every finite set of primes, and if for each $\iota$ there is an integral matrix $u\in\mathrm M_S(\mathcal O_\iota)$ independent of the twist whose determinant satisfies $v_p(\det u)\le j_p$ and which sends $y$ into $V_\iota^{\mathrm{int}}$.
\item The family $y$ satisfies the covolume upper bound $\mathcal V_V(y)$ (\emph{CovolumeLe}) if for each complex automorphism $\sigma\in\operatorname{Aut}(\mathbb C)$, applying $\sigma$ to the coordinates of each $\Theta_1(y_i)$ and then forming the Gram matrix with the original rational pairing matrix gives a determinant of absolute value at most $e^V$.
\end{itemize}
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/ShortAndEnough.lean}{183}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L741}{The space of ramified source forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Rows.lean\#L296}{The space of good target forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SeriesPeriod.lean\#L743}{The Poincaré series map}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L185}{The normalized Poincaré map}.}
\begin{definition}[Ramified source forms, good target forms, and the normalized Poincaré map]
\label{def:source-target-poincare}
\emitthmsource
For admissible data $D$, let $X_0$ be the standard definite space of rank $k$ and $Y_0$ the Hermitian space of rank $r_0$. Let $G=\prod_{w\mid\pi_M}\mathrm{GL}_{r_0}(\mathbf k_w)$ be the product of general linear groups over the residue fields at the selected principal-level places.
\begin{itemize}
\item The space $U$ of \emph{ramified source forms} consists of algebraic forms on $X_0$ of weight $(a,0,\ldots,0)$ at the $a$-places that satisfy the principal congruence level and bottom-row conditions modulo $\pi_N$ and have zero average over scalar translations at every prime dividing $\pi_N$.
\item The space $W$ of \emph{good target forms} is the image of the space of principal congruence level forms on $Y_0$ under the central idempotent $e_0\in\mathbb C[G]$ for the good labels. Write $r=\dim_{\mathbb C}W$.
\item Let $\mathcal P\colon U\to\operatorname{principalForms}(Y_0)$ be the Poincaré series map, and let $\rho$ be the translation representation of $G$ on the space of principal congruence level forms. For $g\in G$, use $e_0$ as well for the projection induced by the central idempotent, and define the normalized Poincaré map $P_g\colon U\to W$ by
\begin{equation}
 P_g\phi=c_B c_{\mathrm{ss}}^{-1}|G|\,e_0\rho(g)\mathcal P\phi,
 \label{eq:normalized-poincare}
\end{equation}
Here $c_B$ is the rational normalization factor for the local gains, and $c_{\mathrm{ss}}\ne0$ comes from~\eqref{eq:a-seesaw}. Centrality of $e_0$ gives $P_g\phi=\rho(g)P_1\phi$.
\end{itemize}
\end{definition}

\section{Definitions and normalizations of the theta lifts}
\label{sec:theta-lifts}

Fix a CM field $E$ and admissible data $D$. A theta lift is specified by its source and target spaces, its kernel and test data, and the normalization of the integration measure. We define the adelic and algebraic lifts first, then describe the three restrictions and compositions used in the argument.

\subsection{Adelic integration}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/DualPair/ThetaLiftConvergence.lean}{291}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/Basic.lean\#L84}{Definition of the theta kernel}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/DualPair/ThetaLiftConvergence.lean\#L293}{Adelic theta lift}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Lift.lean\#L767}{Theta lifting between spaces of automorphic forms}.}
\begin{definition}[Adelic theta lifts]
\label{def:adelic-theta-lift}
\emitthmsource
Let $S,T$ be two Hermitian spaces over the CM field $E$, and let $\Gamma_S,\Gamma_T$ be the rational points of their unitary groups $\Ugrp(S),\Ugrp(T)$, respectively.
A \emph{theta kernel} $K=(\omega,\theta)$ for $(S,T)$ consists of a jointly continuous linear action $\omega$ of the product group $\Ugrp(S)(\mathbb A)\times \Ugrp(T)(\mathbb A)$ on a Banach space $X$ and a continuous linear functional $\theta\colon X\to\mathbb C$ with left $\Gamma_S\times\Gamma_T$-invariance:
\[
 \theta\bigl(\omega(\gamma g,\gamma' h)\varphi\bigr)=\theta\bigl(\omega(g,h)\varphi\bigr)
 \qquad (\gamma\in\Gamma_S,\ \gamma'\in\Gamma_T).
\]
For test data $\varphi\in X$ and a function $y$ on $\Ugrp(S)(\mathbb A)$, define the \emph{adelic theta lift} of $y$ as the function on $\Ugrp(T)(\mathbb A)$ given by
\begin{equation}
 (\operatorname{lift}_K(\varphi,y))(h)
 =\int_{\Gamma_S\backslash \Ugrp(S)(\mathbb A)}
   \theta\bigl(\omega(g,h)\varphi\bigr)\,y(g)\,dg ,
\label{eq:adelic-theta-integral}
\end{equation}
The integral uses the quotient measure on $\Gamma_S\backslash \Ugrp(S)(\mathbb A)$. When $y$ is rapidly decreasing on $S$ and the lift lies in the required target type space, this construction gives a bilinear lifting map between the automorphic form spaces.
\end{definition}

In~\eqref{eq:adelic-theta-integral} we fix $h$ and test data $\varphi$ and integrate in $g$ over the source quotient. When $y$ is automorphic, both $y$ and the kernel are left invariant under the rational source group, so the integrand descends to the quotient. The kernels used here have at most polynomial growth in the source variable, ensuring absolute convergence for rapidly decreasing source forms.\leanfn{Lean source: \leansourcelink{src/Lib/Weil/DualPair/ThetaLiftConvergence.lean}{428}.}

For every $\delta\in\Gamma_T$ the kernel has the same value at $h$ and $\delta h$. Hence the lift is left invariant under the rational target group $\Gamma_T$. If a compact open subgroup $K_T$ of the finite adelic target group fixes $\varphi$ through $k\mapsto\omega(1,k)$, then $\omega(g,hk)\varphi=\omega(g,h)\varphi$, so the lift is right $K_T$-invariant. Linearity of integration makes~\eqref{eq:adelic-theta-integral} linear in both the test data $\varphi$ and the source form $y$. When using Petersson pairings we specify which argument is conjugated.

\subsection{Algebraic integration on definite unitary groups}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/CompactLift/ThetaKernelDefs.lean}{186}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/CompactLift/ThetaKernelDefs.lean\#L133}{Algebraic theta kernel}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/CompactLift/ThetaKernelDefs.lean\#L189}{Algebraic theta lift}.}
\begin{definition}[Algebraic theta lifts on definite unitary groups]
\label{def:algebraic-theta-lift}
\emitthmsource
Let $G_f,G'_f$ be the groups of finite adelic points of the standard definite unitary groups over the CM field $E$ of ranks $n,n'$, respectively. Write $\Gamma,\Gamma'$ for their rational point groups.
An algebraic theta kernel $k=(\omega,\operatorname{jetMap})$ of level $K\le G_f$ with data space $S$ consists of a smooth representation $\omega$ of $G_f\times G'_f$ on $S$, in which each datum has an open stabilizer, and a \emph{jet map} $\operatorname{jetMap}$ that satisfies weight $(\kappa,e)\to(\kappa,e')$ equivariance with respect to $\Gamma\times\Gamma'$.
For test data $\Phi\in S$ and an algebraic automorphic form $\varphi$ of weight $(\kappa,e)$, its \emph{algebraic theta lift} is the algebraic automorphic form of weight $(\kappa,e')$ given by
\begin{equation}
 h\longmapsto
 \int_{\Gamma\backslash G_f}
   \operatorname{jetMap}\bigl(\omega(g,h)\Phi\bigr)\bigl(\varphi(g)\bigr)\,dg ,
\label{eq:algebraic-theta-integral}
\end{equation}
The Haar measure for the finite class integral is normalized by $\operatorname{vol}(K)=1$.
\end{definition}

Equation~\eqref{eq:algebraic-theta-integral} integrates only over the finite adelic variable. The Weyl representations encode the archimedean weights, and the kernel's jet map takes values from the source weight space to the target weight space. Equivariance of the jet map absorbs the factor from the rational source action on $\varphi(g)$ and converts the rational target action into the target weight representation, giving equivariance on both sides.\leanfn{Lean source: \leansourcelink{src/Lib/Weil/CompactLift/ThetaKernelDefs.lean}{157}.}

In particular, when the integrand is invariant under right translation by the level $K$, take representatives $g_i$ for the double cosets $\Gamma\backslash G_f/K$. Then~\eqref{eq:algebraic-theta-integral} becomes the finite sum
\begin{equation}
 \sum_i
 \frac{\operatorname{jetMap}\bigl(\omega(g_i,h)\Phi\bigr)\bigl(\varphi(g_i)\bigr)}
 {\lvert\Gamma\cap g_i K g_i^{-1}\rvert},
 \label{eq:finite-theta-sum}
\end{equation}
The denominator comes from the quotient measure normalized by $\operatorname{vol}(K)=1$. The torsion-free level criterion used here is given in \secref{sec:a-short-basis}. When it holds, every stabilizer-order denominator in~\eqref{eq:finite-theta-sum} equals $1$.

\subsection{The lower chain, upper chain, and single-step descent pairs}

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Chain/NormOfChain.lean}{90}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/RowChain.lean\#L120}{A step of the lower chain}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/RowChain.lean\#L178}{Lower-chain theta lift}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Chain/NormOfChain.lean\#L95}{$\Theta_\vartheta$ on good target forms}.}
\begin{definition}[Lower-chain theta lifts on good target forms]
\label{def:target-theta-lift}
\emitthmsource
Given admissible data $D$ and an $m$-fold twist $\vartheta$, consider the chain of Hermitian spaces $Y_0\to\cdots\to Y_m$, where $Y_j$ has rank $r_0+jt$ and the last term $Y_m$ is definite. Let $\mathcal F_j$ be the space of automorphic forms on $Y_j$ of the prescribed archimedean type. For $1\le j\le m$, let $\mathcal L_{\vartheta,j}\colon\mathcal F_{j-1}\to\mathcal F_j$ be the adelic theta lift with character $\mu_j^0\vartheta^j$, the corresponding joint harmonic polynomial, and the finite data. Write $K_{\vartheta,j}$ for the level of the data at this step and put $T_{\vartheta,j}=[K_0:K_{\vartheta,j}]\mathcal L_{\vartheta,j}$.

Let $\operatorname{toAlg}_{Y_m}$ be the identification of automorphic and algebraic automorphic forms on the definite space $Y_m$. Define the lower-chain map $T_\vartheta$ as the following composition restricted to the space of principal congruence level forms on $Y_0$:
\begin{equation}
 T_\vartheta=\operatorname{toAlg}_{Y_m}\circ T_{\vartheta,m}\circ\cdots\circ T_{\vartheta,1}.
 \label{eq:lower-theta-chain}
\end{equation}
Further restrict $T_\vartheta$ to the space $W$ of good target forms and denote the resulting map by $\Theta_\vartheta$. In particular, $\Theta_1$ corresponds to the trivial twist, and $Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$ is the Gram determinant for the chosen inner product.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Objects/Columns.lean}{990}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean\#L986}{Pairwise lifts on the definite chain}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean\#L992}{Composite theta lift}.}
\begin{definition}[The composite theta lift along the upper chain]
\label{def:composite-theta-lift}
\emitthmsource
Consider the chain of standard definite spaces $X_0\to X_1\to\cdots\to X_m$, with $X_j$ of rank $n_j=k+j(t+1)$. Given a tame character $\vartheta$ and chain data $\Psi$, construct a glued tensor from $\Psi$ and compose the adjacent algebraic theta lifts in pairs. This takes $\varphi$ to an algebraic form on $X_m$. Restrict this form at the finite adelic points along $h\mapsto\operatorname{diag}(h,1)$, then apply the branching matrix and multiply by the scalar $\prod_{\tau\in\Phi}\tau(\bar\pi_N)^{-n_\tau}$, where $n_\tau$ is the branching exponent. The resulting algebraic form on $Y_m$ is the composite theta lift, denoted by $\operatorname{Comp}_{\vartheta,\Psi}\varphi$.\leanfn{Lean source: \leansourcelink{src/New/UpperBound/Objects/Columns.lean}{777}.}
\statementref{Theorem}{thm:a-seesaw}, the seesaw identity, identifies the composition of the Poincaré map and the lower-chain lift with this composite theta lift up to the stated scalar.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/FitTwists.lean}{102}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Norms/AdjointThetaLift.lean\#L256}{Single-step theta lift}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Twist/FitTwists.lean\#L108}{Single-step lift on good forms}.}
\begin{definition}[The single-step theta lift on good forms]
\label{def:good-theta-lift}
\emitthmsource
For $1\le j\le m$ and a tame character $\vartheta$, let $W_j$ be a Hermitian space of rank $r_0$ with $m-j$ negative signs at every infinite place, and let $V_j$ be a definite space of rank $r_0+t$.
The restriction to the good forms on $W_j$ of the single-step adelic theta lift for $\vartheta$ on the descent pair $(W_j,V_j)$ is the \emph{single-step theta lift on good forms}.
\statementlink{thm:long-forms}{Theorem~C} uses its Gram determinant $Z_j(\vartheta)$ to express the covolume of the full lower chain in terms of $m$ single-step height estimates.
\end{definition}

Retain the notation $U$, $W$, $P_g$ and the finite translation group $G$ from \statementref{Definition}{def:source-target-poincare}. The following diagram compares the two lifting paths for a single source vector.
\begin{equation}
\label{eq:lift-comparison}
\begin{aligned}
 U &\xrightarrow{\ \mathcal P\ }\operatorname{principalForms}(Y_0)
     \xrightarrow{\ T_\vartheta\ }\operatorname{AlgForms}(Y_m),\\
 U &\lhook\joinrel\longrightarrow \operatorname{AlgForms}(X_0)
     \xrightarrow{\ \operatorname{Comp}_{\vartheta,\Psi_\vartheta}\ }
        \operatorname{AlgForms}(Y_m).
\end{aligned}
\end{equation}
The first row uses $T_\vartheta$ of~\eqref{eq:lower-theta-chain}, and $\Theta_\vartheta$ is its restriction to the good target space $W$. The composite lift in the second row includes the final restriction and normalization factor. For the chain data $\Psi_\vartheta$ of \statementref{Theorem}{thm:a-seesaw}, the second row equals the first multiplied by $c_{\rm ss}^{-1}$, where $c_{\rm ss}$ is the fixed nonzero seesaw scalar. The choice of sections, the level indices, and the determination of $c_{\rm ss}$ are given in \chapref{chap:upperbound}. Equation~\eqref{eq:normalized-poincare} also uses this scalar.

The third comparison uses the successive descent pairs $(W_j,V_j)$. Here $W$ is the fixed space of good target forms, and $W_j$ is the source Hermitian space at step $j$. The dimension $r=\dim_{\mathbb C}W$ is the dimension of the good target space, while $r_0$ is the Hermitian rank of $W_j$. \statementref{Lemma}{lem:c-chain-factorization} factors the Gram determinant ratio of the full lower chain into single-step ratios and correction factors. \statementref{Lemma}{lem:c-single-volume-height} bounds the heights of the single-step ratios. The character theta series used in the analytic conclusion are defined in \statementref{Definition}{def:char-theta-series}. Their variable is a positive real number, and they give the tail integral estimates for quadratic twists.

\section{The main inequality from the three sets of estimates}
\label{sec:main-inequality}

\statementref{Theorems}{thm:short-forms} and~\ref{thm:index-bound} control the norms of the short integral source forms and the local lattice index of the normalized images, respectively. \statementref{Theorem}{thm:enough-forms} provides a linearly independent family of such images whose span has dimension close to $r$. Applying \statementref{Theorem}{thm:long-forms} to this family lets us compare the upper and lower bounds for its covolume. The comparison needs nonnegativity of the main amount $H$, for which we first prove a stronger lower bound.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{204}.}
\begin{lemma}[Truncation estimate for the weighted prime sum]
\label{lem:main-prime-bound}
\emitthmsource
For $0\le y\le a$ and $\tau\in\Phi$, we have
\[
 0\le s_{\rm fin}(y,\tau)\le 4y\log x_1 .
\]
\end{lemma}
\begin{proof}
The summands are nonnegative. Since $\kappa_{\nu_n\tau}\ge a/x_1$, for $n>x_1$ we have
$y/n\le a/x_1\le\kappa_{\nu_n\tau}$, so the positive part vanishes. Also $1-\chi_d(n)\le2$, hence
\[
 s_{\rm fin}(y,\tau)\le 2y\sum_{1\le n\le x_1}\frac{\Lambda(n)}{n}.
\]
Put $N_1=\lfloor x_1\rfloor\ge1$. Sum the identity $\log v=\sum_{n\mid v}\Lambda(n)$ over $1\le v\le N_1$ and apply $\lfloor t\rfloor\ge t/2$ when $t\ge1$ to get
\[
 \log(N_1!)=\sum_{1\le n\le N_1}\Lambda(n)\left\lfloor\frac{N_1}{n}\right\rfloor
 \ge\frac{N_1}{2}\sum_{1\le n\le N_1}\frac{\Lambda(n)}{n}.
\]
Combining $\log(N_1!)\le N_1\log N_1$ and $N_1\le x_1$ gives the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/PrimeSums.lean}{285}.}
\begin{lemma}[Lower bound for the main amount]
\label{lem:main-amount-lower}
\emitthmsource
The main amount for admissible data satisfies $H\ge x^4fa$. In particular, $H\ge0$.
\end{lemma}
\begin{proof}
Both principal congruence level primes lie in $[b^{10},b^{11}]$, and the CM period satisfies $0<\Omega\le1$ and
$\Omega^{-1}\le x^{13}\le b$, so $b^{20}\le M/\Omega\le b^{23}$.
Since $a=xb\le b^2$, for every integer $0\le y\le a$ we have $1\le y!\le b^{2y}$.
Substitution into the definition of $s_\infty$ gives $20y\ell\le s_\infty(y)\le25y\ell$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/Sizes.lean\#L210}{Scale bounds for the principal level and the CM period}.}

Apply \statementref{Lemma}{lem:main-prime-bound} to $y=\kappa_\tau$ and use $4\log x_1\le\ell$ to get
\[
 s_\infty(\kappa_\tau)-s_{\rm fin}(\kappa_\tau,\tau)\ge\kappa_\tau\ell .
\]
Keep only the nonnegative terms for $\tau\in\Phi_b$ in Definition~\eqref{eq:main-amount}. Use $\kappa_\tau=b$ on $\Phi_b$ and the admissibility condition $|\Phi_b|\ell\ge d_s=|\Phi_a|$ to get
\[
 H\ge mk\, b|\Phi_b|\ell\ge mk\, b|\Phi_a|.
\]
Finally $r_0\ge x^5$, $\sqrt x\le m\le2\sqrt x$, and $x\ge2$ give
$k=r_0+1-m\ge x^5/2$.
Further, $x\ge\ell^{100}$, $\log\ell\ge10^{12}c_P$, and $c_P\ge\varphi(q_0)$ imply $\sqrt x\ge 2\varphi(q_0)$,
so $mk\ge x^5\varphi(q_0)$. Substituting $f=\varphi(q_0)|\Phi_a|$ and $a=xb$
gives $H\ge x^5 b f=x^4fa$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/MainInequality.lean}{82}.}
\begin{theorem}[The main inequality]
\label{thm:star}
\emitthmsource
For every set of admissible data $D$,
\begin{equation}
  mS\le fa(\log b)^5.
\tag{$\star$}\label{eq:ch1-star}
\end{equation}
\end{theorem}
\begin{proof}
\emph{Choosing a family of nearly full span.}
Put $h=H-mS+L$ and write $I_h\subseteq I$ for the integral source forms satisfying $\|\Theta_1P_g\phi\|_\sigma^2\le e^h$ for every $g,\sigma$. \statementref{Theorem}{thm:short-forms} gives $\operatorname{span}_{\mathbb C} I_h=U$. Take the finite subset $T$ from \statementref{Theorem}{thm:enough-forms}. By linearity of $P_g$, the set $P_g(I_h)$ spans $P_g(U)$, so
\[
 \operatorname{span}_{\mathbb C}\bigcup_{g\in T}P_g(I_h)
 =\sum_{g\in T}\operatorname{im}P_g.
\]
Extract a basis $y=(y_1,\ldots,y_n)$ from the spanning set on the left. The dimension bound on the right and inclusion in $W$ give
\[
 (1-4/b^2)r\le n\le r.
\]

\emph{Bounding the covolume and local lattice index of the family.}
For each $\sigma$, let $G_\sigma$ be the Gram matrix of the conjugated images $\Theta_1y_i$. Since each $y_i$ belongs to some $P_g(I_h)$, Hadamard's inequality gives
\[
 |\det G_\sigma|\le\prod_{i=1}^{n}\|\Theta_1y_i\|^2_\sigma
 \le(e^h)^n=e^{nh},
\]
Hence $\mathcal V_V(y)$ holds for $V=nh$. Since $I_h\subseteq I$, \statementref{Theorem}{thm:index-bound} applies to $y$. Combining the bound on $|T|$ from \statementref{Theorem}{thm:enough-forms} with $B\ge0$ gives the local lattice index budget
\[
 2|T|\dim_{\mathbb C}(U)B\le 10r\log(1+2b^2)B=:\delta.
\]
Monotonicity in the budget for the local lattice index gives $\mathcal I_\delta(y)$.

\emph{Applying the lower bound and canceling the common main term.}
The dimension, linear independence, covolume, and index conditions of \statementref{Theorem}{thm:long-forms} now hold. Substitute $V$ and $\delta$ to get
\[
 r(H-3L)\le n(H-mS+L)+20r\log(1+2b^2)B.
\]
By \statementref{Lemma}{lem:main-amount-lower}, $H\ge0$. Also $L>0$, so $n(H+L)\le r(H+L)$, and hence
\[
 rH-3rL\le rH+rL-nmS+20r\log(1+2b^2)B.
\]
Canceling $rH$ and rearranging gives $nmS\le r(4L+20\log(1+2b^2)B)$.

\emph{Dividing by the number of vectors and absorbing errors.}
Admissibility gives $\log\ell\ge 10^{12}c_P$, where $c_P\ge64$ depends only on $P$. In particular, $\ell\ge128$ and $b=e^\ell\ge3$. Thus $4/b^2\le1/2$, and $r>0$ together with $n\ge(1-4/b^2)r$ yields $n\ge r/2>0$. The quantity in parentheses in the error term is nonnegative. Divide by $n$ and use $r/n\le2$, $1+2b^2\le3b^2\le b^3$, and $L=\ell B$ to get
\[
\begin{aligned}
 mS &\le \frac rn\bigl(4L+20\log(1+2b^2)B\bigr)\\
    &\le 2(4+60)\ell B
     =128\ell B\le \ell^2B=fa\ell^5 .
\end{aligned}
\]
This is the main inequality.
\end{proof}

\section{Constructing admissible data and prime windows}
\label{sec:data-construction}

Equation~\eqref{eq:ch1-star} holds for any given admissible data. For an asymptotic estimate at scale $x$, we must construct data satisfying all the scale, place-set, and level conditions for every sufficiently large integer $x$. Here we use pole removal to prove a prime-window theorem for power moduli, and construct sparse sets of places to control collisions between place weights.

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/PrimeNumberTheorem/LFunctionGrowth.lean}{175}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Analytic/PrimeNumberTheorem/LFunctionGrowth.lean\#L177}{Regularized Dirichlet $L$-functions}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/DirichletContinuation.lean\#L60}{Dirichlet $L$-functions in Mathlib}.}
\begin{definition}[Pole-removed regularization of Dirichlet $L$-functions]
\label{def:regular-l}
\emitthmsource
For a Dirichlet character $\chi$ modulo $q\ge1$ and $\operatorname{Re}s>0$, define the \emph{regularized Dirichlet $L$-function} (with the pole removed from the Dirichlet $L$-function) by
\[
 f_\chi(s)=
 \begin{cases}
  \widetilde L(s,\chi)/s,&\chi\text{ is principal},\\
  \widetilde L(s,\chi),&\chi\text{ is nonprincipal},
 \end{cases}
\]
Here $\widetilde L(s,\chi)$ is given by \statementref{Definition}{def:entire-l}. For a principal character, dividing by $s$ retains the growth order of $L(s,\chi)$ for large $|s|$ and preserves holomorphy on $\operatorname{Re}s>0$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/AdmissibleData.lean}{54}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L58}{The sparseness condition}.}
\begin{definition}[Sparse sets of infinite places]
\label{def:sparse-places}
\emitthmsource
Given fixed parameters $P$, a tower exponent $s$, a prime bound $L$, and a subset $T\subseteq\Phi$ of the infinite places of the cyclotomic tower field $E$, let $l_0=3^{\lfloor\log_3 s\rfloor+4}$. We call $T$ an $(s,L)$-\emph{sparse set} if for each prime $p\le L$, writing $q'_p$ for the largest divisor of $q_1$ coprime to $p$, there are no $\sigma,\tau,\rho\in T$ and integers $0<i<j<l_0$ for which
\[
 c_{q'_p}(\tau/\sigma)\equiv\pm p^i,\qquad c_{q'_p}(\rho/\sigma)\equiv\pm p^j\pmod{q'_p}
\]
hold simultaneously (the signs may be chosen independently). In constructing admissible data, we use a Behrend set without three-term arithmetic progressions to obtain a set $\Phi_b$ of $b$-places satisfying this condition.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/PrimeNumberTheorem/LFunctionGrowth.lean}{294}.}
\begin{lemma}[Growth bounds for pole-removed regularized Dirichlet $L$-functions]
\label{lem:regular-l-growth}
\emitthmsource
Let $q\ge1$ and let $\chi$ be a Dirichlet character modulo $q$. Write $f_\chi$ for the pole-removed regularization in \statementref{Definition}{def:regular-l}: $(z-1)L(z,\chi)/z$ for a principal character and $L(z,\chi)$ for a nonprincipal character, understood by holomorphic continuation on $\Re z>0$. If $\ell\ge10^{10}$ and $q\le e^\ell$, then
\[
 \Re s\ge 1-\ell^{-1},\quad |s|\le3e^\ell
 \quad\Longrightarrow\quad |f_\chi(s)|\le\ell^2.
\]
\end{lemma}

\begin{proof}
Put $\delta=1$ when $\chi$ is principal and $\delta=0$ otherwise. Write $\kappa=q^{-1}\sum_{j=1}^q\chi(j)$, so $|\kappa|\le1$, and $\kappa=0$ when $\delta=0$. Periodicity gives, for $t\ge1$,
\[
 \sum_{1\le j\le t}\chi(j)=\kappa t+r(t),\qquad |r(t)|\le2q .
\]
More precisely, write $\lfloor t\rfloor=kq+a$ with $0\le a<q$. Then
$r(t)=\sum_{j=1}^a\chi(j)-\kappa(a+t-\lfloor t\rfloor)$, which has absolute value at most $2q$.
Partial summation for $\Re z>1$ gives
\[
 L(z,\chi)
 =z\left(\frac{\kappa}{z-1}+\Phi(z)\right),
 \qquad
 \Phi(z)=\int_1^\infty r(t)t^{-z-1}\,dt .
\]
This integral converges locally uniformly in $\Re z>0$. On each compact subset, we can use
$2q(1+\log t)t^{-1-\epsilon}$ to dominate the integrand and its derivative with respect to $z$, where $\epsilon>0$ is a lower bound for the real parts on the compact set.
Hence $\Phi$ is holomorphic on $\Re z>0$, and the identity theorem gives $f_\chi(z)=\kappa+(z-\delta)\Phi(z)$ for all $\Re z>0$. When $\Re z\ge1/2$, we have $|z-\delta|\le|z|$ and
$|\Phi(z)|\le2q/\Re z\le4q$, hence
\[
 |f_\chi(z)|\le 1+4q|z| \qquad (\Re z\ge1/2).
\]

Put $R=e^\ell$ and $a=\Re s+2/\ell-1/3$ and consider on the closed strip $a\le\Re z\le a+1/3$
\[
 g(z)=\frac{f_\chi(z)}{z-(s-2)}.
\]
The closed strip is contained in $\Re z>1/2$ and satisfies $|z-(s-2)|\ge1$. By $|s|\le3R$,
$|z|\le |z-(s-2)|+3R+2\le 4R|z-(s-2)|$, so
\[
 |g(z)|\le1+16R^2\le R^3.
\]
On the right boundary $\Re z\ge1+1/\ell$. Since $|z-\delta|\le|z|$, we have $|f_\chi(z)|\le |L(z,\chi)|$. The absolutely convergent Dirichlet series gives
\[
 |g(z)|\le\sum_{j\ge1} j^{-\Re z}
   \le 1+\int_1^\infty t^{-1-1/\ell}\,dt=1+\ell .
\]
The horizontal distance from $s$ to the right boundary is $2/\ell$, and the total width of the strip is $1/3$. By the \emph{Hadamard three-lines theorem}, the left and right boundary weights at $s$ are $6/\ell$ and $1-6/\ell$, respectively. Thus
\[
 |f_\chi(s)|=2|g(s)|
 \le 2(R^3)^{6/\ell}(1+\ell)^{1-6/\ell}
 \le 2e^{18}(1+\ell)\le\ell^2.
\]
The last step follows from $e<3$ and $4\cdot3^{18}<10^{10}\le\ell$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/PrimeNumberTheorem/ZeroFreeRegion.lean}{157}.}
\begin{lemma}[A uniform zero-free region with a bound for the logarithmic derivative]
\label{lem:zero-free-region}
\emitthmsource
Let $\chi$ be a Dirichlet character modulo $q\ge1$ with $\ell\ge10^{10}$ and $q\le e^\ell$, and let $f_\chi$ be its pole-removed regularization. If $\chi^2$ is principal, also assume
\[
 |f_\chi(w)|\ge\ell^{-1}\qquad (|w-1|\le\ell^{-1}).
\]
Writing $\mathcal L_\chi(s)=\widetilde L(s,\chi)$ as in \statementref{Definition}{def:entire-l}, in the region
\[
 \Re s\ge 1-\ell^{-25},\qquad |s|\le e^\ell
\]
we have $\mathcal L_\chi(s)\ne0$ (a \emph{zero-free region}), and its \emph{logarithmic derivative} satisfies $\bigl|\mathcal L_\chi'(s)/\mathcal L_\chi(s)\bigr|\le2\ell^{25}$.
\end{lemma}

\begin{proof}
Put $R=e^\ell$ and $\eta=\ell^{-25}$. If $\Re z\ge1-(2\ell)^{-1}$ and $|z|\le2R$, the closed disk centered at $z$ with radius $(2\ell)^{-1}$ lies entirely in
$\Re w\ge1-\ell^{-1}$ and $|w|\le3R$. \statementref{Lemma}{lem:regular-l-growth} and Cauchy's derivative estimate give
\[
 |f_\chi'(z)|\le 2\ell^3.
\]

First prove $|f_\chi(w)|\ge12/\ell^{22}$ in the region on the right with $\Re w\ge1+\eta$ and $|w|\le 3R/2$.
If $\chi^2$ is principal and $|w-1|\le\ell^{-1}$, the hypothesis and $12/\ell^{22}\le\ell^{-1}$ give the bound.
In the remaining cases, write $w=\sigma+it$ and $w_2=\sigma+2it$, and let $\chi_0$ denote the principal character modulo $q$. The \emph{Euler product} gives
\[
 |L(\sigma,\chi_0)|^3\,|L(w,\chi)|^4\,|L(w_2,\chi^2)|\ge1.
\]
Taking the logarithm of the absolute value on the left gives an absolutely convergent series over $p\nmid q$ and $j\ge1$, with general term
$p^{-j\sigma}(3+4\cos\theta+\cos(2\theta))/j$, where
$e^{i\theta}=\chi(p)^j p^{-ijt}$. The expression in parentheses is $2(1+\cos\theta)^2\ge0$.

We now estimate the three factors. The Dirichlet series gives the following bound for the absolute value of the first factor.
$1+(\sigma-1)^{-1}\le2/\eta$.
For the second factor, if $\chi$ is principal, then $|w-1|\ge\ell^{-1}$, so
$|w/(w-1)|\le1+\ell\le2\ell$. If $\chi$ is nonprincipal, then $L(w,\chi)=f_\chi(w)$.
Thus $|L(w,\chi)|\le2\ell|f_\chi(w)|$ holds in either case.
Similarly the third factor satisfies $|L(w_2,\chi^2)|\le2\ell|f_{\chi^2}(w_2)|$, using the following when $\chi^2$ is principal:
$|w_2-1|\ge|w-1|\ge\ell^{-1}$. Also, by $|w_2|\le2|w|\le3R$ and $\Re w_2=\sigma$, \statementref{Lemma}{lem:regular-l-growth} gives
$|f_{\chi^2}(w_2)|\le\ell^2$. Substituting the three estimates into the product inequality yields
\[
 \eta^3\le 256\ell^7 |f_\chi(w)|^4.
\]
Since $256\cdot12^4\le\ell^6$ and $\eta^3=\ell^{-75}$, we have
$256\ell^7(12/\ell^{22})^4\le\eta^3$, proving the lower bound in the right-hand region.

For a point $s$ satisfying the hypotheses, take $v=s+2\eta$. Then $\Re v\ge1+\eta$ and $|v|\le3R/2$.
Since $\eta\le(2\ell)^{-1}$ and the modulus of every point of the segment is at most $R+2\eta\le2R$, the segment joining $s$ to $v$ lies entirely in the region of the derivative bound. Integrating along the segment gives
\[
 |f_\chi(v)-f_\chi(s)|\le(2\ell^3)(2\eta)=4/\ell^{22},
 \qquad |f_\chi(s)|\ge 8/\ell^{22},
\]
so $f_\chi(s)\ne0$ and $|f_\chi'(s)/f_\chi(s)|\le\ell^{25}/4$.

If $\chi$ is nonprincipal, then $\mathcal L_\chi=f_\chi$. If $\chi$ is principal, then $\mathcal L_\chi(s)=s f_\chi(s)$, and $|s|\ge\Re s\ge1/2$. Thus $\mathcal L_\chi(s)\ne0$ still holds, and the logarithmic derivative changes only by $1/s$, of absolute value at most $2$. Both cases satisfy the upper bound $2\ell^{25}$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/PrimeNumberTheorem/ZeroFreeRegion.lean}{193}.}
\begin{lemma}[A zero-free region for a fixed character]
\label{lem:fixed-character-zero-free-region}
\emitthmsource
Fix a Dirichlet character $\chi$ modulo $q\ge1$ and write $\mathcal L_\chi(s)=\widetilde L(s,\chi)$ as in \statementref{Definition}{def:entire-l}. For all sufficiently large real $\ell$, in the region
$\Re s\ge1-\ell^{-25}$ and $|s|\le e^\ell$ we have
\[
 \mathcal L_\chi(s)\ne0,\qquad
 |\mathcal L_\chi'(s)/\mathcal L_\chi(s)|\le2\ell^{25}.
\]
\end{lemma}

\begin{proof}
For the fixed character $\chi$, nonvanishing of the Dirichlet $L$-function at $s=1$ and the nonzero residue for the principal character at $s=1$ give $f_\chi(1)\ne0$. Continuity gives $c,\delta>0$ such that $|f_\chi(s)|\ge c$ when $|s-1|\le\delta$. Take $\ell$ large enough for $\ell\ge10^{10}$, $q\le e^\ell$, and $\ell^{-1}\le\min(c,\delta)$. Then \statementref{Lemma}{lem:zero-free-region} applies and gives the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/Primes.lean}{133}.}
\begin{lemma}[Uniform estimates near $1$ for characters of power moduli]
\label{lem:prime-window-disc}
\emitthmsource
Let $M$ be a positive multiple of $4$, fix $A\in\mathbb N$, and write $\mathcal L_\chi(s)=\widetilde L(s,\chi)$ as in \statementref{Definition}{def:entire-l}. For all sufficiently large real $X$, for every $k\in\mathbb N$ with $k>1$ and $M^k\le X^A$, every Dirichlet character $\chi$ modulo $M^k$, and every $s\in\mathbb C$ with $|s-1|\le X^{-1}$, we have
\[
 \mathcal L_\chi(s)\ne0,\qquad
 \left|\frac{\mathcal L'_\chi(s)}{\mathcal L_\chi(s)}\right|\le X .
\]
\end{lemma}

\begin{proof}
First we establish a reduction of the modulus. If $\chi^2=1$, then $\chi$ is $1$ on every square in $(\mathbb Z/M^k\mathbb Z)^\times$. The moduli $M^k$ and $M^2$ have the same prime factors, so the natural reduction $(\mathbb Z/M^k\mathbb Z)^\times\to(\mathbb Z/M^2\mathbb Z)^\times$ is surjective. Write $R=\mathbb Z/M^k\mathbb Z$. For any unit $u=1+M^2t$ in its kernel, set $a=M(M/4)t\in MR$ and define the following iteration in $R$.
\[
 c_0=0,\qquad c_{j+1}=a-c_j^2 .
\]
Every $c_j\in MR$, and $c_1-c_0\in MR$. The recurrence
$c_{j+1}-c_j=-(c_j+c_{j-1})(c_j-c_{j-1})$ gives $c_{j+1}-c_j\in M^{j+1}R$ by induction. Since $M^kR=0$, the iteration reaches a fixed point $c\in R$ in finitely many steps, with $c+c^2=a$ and hence $(1+2c)^2=1+4a=u$. Since $u$ is a unit, so is $1+2c$. Therefore $\chi$ is identically $1$ on the kernel of reduction and is pulled back from a character $\chi_0$ modulo $M^2$.

The extensions of $\chi_0$ and $\chi$ to Dirichlet characters on the integers agree pointwise. They coincide on units by reduction, and vanish on the same set of nonunits. Their Dirichlet series on $\Re s>1$ agree, and they are either both principal or both nonprincipal. Their entire functions and pole-removed regularizations therefore satisfy $\mathcal L_\chi=\mathcal L_{\chi_0}$ and $f_\chi=f_{\chi_0}$.

Nonvanishing of the Dirichlet $L$-function at $1$ and the nonzero residue for the principal character give $f_{\chi_0}(1)\ne0$ for each character $\chi_0$ modulo $M^2$. The characters modulo $M^2$ form a fixed finite family, so continuity gives $\delta,c_*>0$ for which the following holds uniformly over them.
\[
 |w-1|\le\delta\quad\Longrightarrow\quad |f_{\chi_0}(w)|\ge c_* .
\]

Now apply \statementref{Lemma}{lem:zero-free-region}. For $q=M^k$ take $\ell=(A+1)\log X$. When $X$ is sufficiently large,
\[
 q\le X^A\le e^\ell,\qquad
 \ell\ge10^{10},\qquad
 \ell^{-1}\le\min(\delta,c_*),\qquad
 2\ell^{25}\le X .
\]
The modulus reduction and uniform lower bound for characters modulo $M^2$ also give the hypothesis of \statementref{Lemma}{lem:zero-free-region} on quadratic characters. When $|s-1|\le X^{-1}$, we have from $2\ell^{25}\le X$
$\Re s\ge1-X^{-1}\ge1-\ell^{-25}$ and $|s|\le1+X^{-1}\le e^\ell$.
\statementref{Lemma}{lem:zero-free-region} now gives the claimed nonvanishing and upper bound for the logarithmic derivative.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/Primes.lean}{386}.}
\begin{lemma}[Prime windows for moduli that are powers of a fixed base]
\label{lem:prime-window}
\emitthmsource
Let $M$ be a positive multiple of $4$ and fix $A\in\mathbb N$. For all sufficiently large real $W$ the following holds uniformly in $k$ and $U$. If
\[
 k\in\mathbb N,\qquad 1<k,\qquad
 M^k\le W^A,\qquad W\le U\le W^A,
\]
then there is a prime $p$ satisfying $p\equiv1\pmod{M^k}$ and $U\le\log p\le U+W$.
\end{lemma}

\begin{proof}
Put $X=\sqrt W$ and $q=M^k$, so $X^2\le U\le X^{2A}$ and $q\le X^{2A}$. Take $X\ge200$ and write
\[
 a_j=\mathbf1_{j\equiv1\pmod q}\Lambda(j),\qquad
 b_j=\mathbf1_{j\text{ is not prime}}\Lambda(j)
 \qquad(j\ge1),
\]
Here $\Lambda$ is the von Mangoldt function. Since $b_j$ can be nonzero only on prime powers of exponent at least $2$,
\[
 C:=\sum_{j\ge1}\frac{b_j}{j^{3/4}}
   =\sum_p\sum_{v\ge2}\frac{\log p}{p^{3v/4}}
   \le\frac{1}{1-2^{-3/4}}\sum_{j\ge2}\frac{\log j}{j^{3/2}}
   <\infty .
\]
We further require $X\ge C$ below.

For a Dirichlet character $\chi$ modulo $q$, again write $\mathcal L_\chi(s)=\widetilde L(s,\chi)$ as in \statementref{Definition}{def:entire-l} and define
\[
 F(z)=\frac{1}{\varphi(q)}
      \left(1-z\sum_{\chi\bmod q}
        \frac{\mathcal L'_\chi(1+z)}{\mathcal L_\chi(1+z)}\right).
\]
On $\Re z>0$, the Euler product gives $\sum_{j\ge1}\chi(j)\Lambda(j)j^{-1-z}=-L'(1+z,\chi)/L(1+z,\chi)$.
Average over all characters modulo $q$. Orthogonality selects the residue class $1\pmod q$, and removing the principal pole contributes $1/z$. This gives
\[
 \sum_{j\ge1}a_j j^{-1-z}=F(z)/z \qquad(\Re z>0).
\]
Applying \statementref{Lemma}{lem:prime-window-disc} with exponent $2A$ shows that on the closed disk $|z|\le1/X$ every $\mathcal L_\chi(1+z)$ is nonzero and its logarithmic derivative has absolute value at most $X$. Consequently $F$ is holomorphic on a neighborhood of the disk and satisfies $F(0)=1/\varphi(q)$ and
\[
 |F(z)|\le\frac{1+\varphi(q)}{\varphi(q)}\le2
 \qquad (|z|\le1/X).
\]

Suppose the window $[U,U+W]$ contains no prime satisfying the conditions. For an integer $j$ with $U\le\log j\le U+X^2$, if $j$ is prime then $a_j=0$, and if $j$ is composite then $a_j\le\Lambda(j)=b_j$. Thus $a_j\le b_j$ throughout the window. Define
\[
 P(z)=\sum_{j<e^U}a_j j^{-1-z},\qquad
 H(z)=2-Uz-\frac X4(1+Xz)^2,\qquad
 G(z)=\bigl(F(z)-zP(z)\bigr)e^{-H(z)}.
\]
We now bound the absolute value of $G(z)$ on the circle $|z|=1/X$.
Let $u=\Re z$ and $t=X^2(1+Xu)/2$. By $|z|=1/X$, we have $0\le t\le X^2\le U$, and
\[
 \Re(1+Xz)^2=2Xu(1+Xu),\qquad
 h:=\Re H(z)=2-(U+t)u .
\]
Put $\sigma=1/U\le1/X$. By $a_j\ge0$, at the real point $z=\sigma$ the Dirichlet series gives
\[
 \sum_{j\ge1} a_j j^{-1-\sigma}
   =U F(1/U)\le2U .
\]

If $u\le\sigma$, then $t u\le t/U\le1$, hence $h\ge0$ and
$U(\sigma-u)=1-Uu\le h$. Thus $(\sigma-u)\log j\le h$ holds for all $j<e^U$. Multiplying both sides by $a_j j^{-1-\sigma}$ and summing gives $|P(z)|\le2Ue^h$, so
\[
 |F(z)-zP(z)|\le 2+(2U/X)e^h\le3Ue^h.
\]

If $u>\sigma$, absolute convergence of the series gives
$F(z)/z-P(z)=\sum_{j\ge e^U}a_j j^{-1-z}$. For $\log j>U+X^2$, since $\sigma-u<0$,
\[
 (\sigma-u)\log j\le(\sigma-u)(U+t)
 =1+t/U-(U+t)u\le h,
\]
so this part of the tail has absolute value at most $2Ue^h$. For $U\le\log j\le U+X^2$, we obtain $tu\le U/X\le U/4$ from $u\le1/X$, and hence
\[
 (-1/4-u)\log j\le -U/4-Uu\le h.
\]
Using $a_j\le b_j$ in this range gives $|a_j j^{-1-z}|\le e^h b_jj^{-3/4}$, whose sum is at most $Ce^h$.
Combining $C\le X\le U$ and $|z|\le1$ again gives $|F(z)-zP(z)|\le3Ue^h$.

In both cases $|G(z)|\le3U$ on the entire circle $|z|=1/X$, so the maximum modulus principle gives $|G(0)|\le3U$. On the other hand,
\[
 |G(0)|=\frac{e^{X/4-2}}{\varphi(q)}.
\]
For $X$ sufficiently large, $e^{X/4-2}>3X^{4A}$ while $U\varphi(q)\le Uq\le X^{4A}$, and hence $|G(0)|>3U$, a contradiction. The thresholds depend only on $M$ and $A$, so the result is uniform in $k$ and $U$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/Existence.lean}{77}.}
\begin{lemma}[A Behrend set of exponents]
\label{lem:behrend-exponents}
\emitthmsource
Let $n,H,J,o\in\mathbb N$ satisfy $J>0$ and $(JH)^n\le o$. There is a subset $S\subseteq\{0,\ldots,o-1\}$ with
\[
 |S|\ge\frac{H^n}{nH^2},
\]
Moreover, for any $e_1,e_2,e_3\in S$ and positive integers $\alpha,\beta$ satisfying $\alpha+\beta\le J$, the congruence
\[
 (\alpha+\beta)e_2\equiv\alpha e_1+\beta e_3\pmod o
\]
implies $e_1=e_2=e_3$. The cardinality bound uses Lean's convention for real division, under which the right-hand side is zero when its denominator vanishes.
\end{lemma}

\begin{proof}
If $nH=0$, use the empty set. Assume henceforth that $n,H\ge1$. The cube $\{0,\ldots,H-1\}^n$ contains $H^n$ lattice points, and their squared Euclidean norms $\|u\|^2$ are integers from $0$ to $n(H-1)^2$, giving at most $n(H-1)^2+1\le nH^2$ values.
By the pigeonhole principle, there is a subset $V$ of lattice points on a common sphere with cardinality $|V|\ge H^n/(nH^2)$.

In base $B=JH$, encode each $u=(u_0,\ldots,u_{n-1})\in V$ by
$e(u)=\sum_{j=0}^{n-1}u_j B^j$. If $B=1$, the cube is a singleton. Otherwise uniqueness of base-$B$ expansions implies that the encoding is injective.
Since $u_j<H\le B$, we also have $e(u)\in[0,B^n)\subseteq[0,o)$. Set $S=e(V)$. Its cardinality and range are as required.

Let $e_1=e(u)$, $e_2=e(v)$, and $e_3=e(w)$ satisfy the congruence in the hypothesis. In the base-$B$ expansions of the two sides, each digit is at most
$(\alpha+\beta)(H-1)<B$, so the weighted addition does not carry, and both sides lie in $[0,B^n)\subseteq[0,o)$.
Thus the congruence is an integer equality. Comparing digits gives $(\alpha+\beta)v=\alpha u+\beta w$.
Combining this with $\|u\|^2=\|v\|^2=\|w\|^2$ gives
\[
 0
 =\alpha\|u\|^2+\beta\|w\|^2-(\alpha+\beta)\|v\|^2
 =\frac{\alpha\beta}{\alpha+\beta}\|u-w\|^2 .
\]
so $u=w$. The weighted equality gives $v=u$, and hence $e_1=e_2=e_3$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/Existence.lean}{482}.}
\begin{lemma}[Constructing sparse sets of places from the rank and scale parameters]
\label{lem:sparse-places-ranks}
\emitthmsource
Fix $P=(q_0,d)$. Suppose $m,r,s,n\in\mathbb N$ and $y,W\in\mathbb R$ satisfy
\[
\begin{gathered}
 2\le y,\qquad 0<n,\qquad 10^6 y\le W\le e^{y/2}\le m,\qquad
 r\le 3 e^{5y},\\
 2^s=m^{22}\le W^n,\qquad s\le32y,\qquad
 (5184y)^n\le W,\qquad 7776yn2^n\le W .
\end{gathered}
\]
Put $l_0=3^{\lfloor\log_3 s\rfloor+4}$, $A_s=3l_0 2^s$, and $q_1=q_0A_s$, taking the integer logarithm to be zero when $s=0$. Put $B_r=(r+1-m)5r$, with subtraction in the natural numbers.
Let $\Phi(s)$ be the group of infinite places of $E=K(\zeta_{q_1})$, identified with $(\mathbb Z/q_1\mathbb Z)^\times$ by cyclotomic coordinates. There is a Behrend--Shapira-type subset $T\subseteq\Phi(s)$ (see~\cite{Behrend1946,Shapira2006}) whose elements all reduce to $-1$ modulo $q_0$ and which satisfies $A_s\le|T|W^6$. For each prime $\lambda\le B_r$ and integers $0<i<j<l_0$, there are no $\sigma,\tau,\rho\in T$ satisfying both $\tau/\sigma\equiv\pm\lambda^i$ and $\rho/\sigma\equiv\pm\lambda^j$ modulo the largest divisor of $q_1$ coprime to $\lambda$. The two signs may be chosen independently.
\end{lemma}

\begin{proof}
First turn the rank assumptions into bounds for the parameters of the exponent set. By $1<W\le m\le m^{22}=2^s$ we have $s\ge1$, so
$l_0\le81s\le2592y$, so
\[
 (2l_0)^n\le(5184y)^n\le W,\qquad
 3l_0 n2^n\le7776yn2^n\le W\le W^3 .
\]
By $m\ge1$, the subtraction in the natural numbers gives $r+1-m\le r$, hence
$B_r+1\le 5r^2+1\le46 e^{10y}$.
In conjunction with $10^6y\le W\le e^{y/2}\le e^y$ this gives
\[
 2l_0(B_r+1)
 \le 2\cdot2592y\cdot46e^{10y}
 <10^6y e^{10y}\le e^{11y}\le m^{22}=2^s .
\]

Choose a power $H\ge1$ of $2$ with $H^n\le2^s/W<(2H)^n$. Such a $H$ exists by $n>0$ and $W\le2^s$.
Also $2^s\le W^n$ gives $H\le W$, and
\[
 (2l_0H)^n\le WH^n\le2^s.
\]
Apply \statementref{Lemma}{lem:behrend-exponents} with $J=2l_0$ and $o=2^s$. This gives an exponent set $S\subseteq[0,2^s)$ with the weighted congruence property and $|S|\ge H^n/(nH^2)$.

Identify $\Phi(s)$ with $(\mathbb Z/q_1\mathbb Z)^\times$, and let $g$ be the residue class of $1+3l_0q_0$. Every prime factor of $q_1$ divides $q_0$, so $g$ is a unit residue class.
Write $q_0=2^v q_0'$ with $q_0'$ odd. From $4\mid q_0$ we get $v\ge2$. The integer $1+3l_0q_0$ has the form $1+2^v a$ with $a$ odd, and $2^{s+v}\mid q_1$.
Let $\nu_p$ denote the $p$-adic valuation. Successive squaring gives
\[
 \nu_2\bigl((1+2^v a)^{2^j}-1\bigr)=v+j\qquad(j\ge0).
\]
In the induction, factor the new difference as the difference times the sum for the preceding power. That power is congruent to $1$ modulo $4$, so the sum is divisible by $2$ exactly once. Thus $g$ has order exactly $2^s$ modulo $2^{s+v}$.

Set $T=\{-g^e:e\in S\}$. The order of $g$ makes the powers distinct as $e$ runs over $[0,2^s)$, so $|T|=|S|$. Also $g\equiv1\pmod{q_0}$, so every element of $T$ is $-1$ modulo $q_0$. The required cardinality bound follows from
\[
 A_s=3l_0 2^s
 <3l_0 2^n H^n W
 =\frac{H^n}{nH^2}(3l_0 n2^n)W H^2
 \le |T| W^6 .
\]

Finally we check sparseness. Suppose there exist $\sigma=-g^{e_1}$, $\tau=-g^{e_2}$, and $\rho=-g^{e_3}\in T$, satisfying, for some prime
$\lambda\le B_r$ and $0<i<j<l_0$, both of the forbidden congruences. If $\lambda=2$, reduce the first congruence modulo
$3l_0=3^c$, where $c=\lfloor\log_3 s\rfloor+5$. As $g\equiv1\pmod{3l_0}$, squaring gives $4^i\equiv1\pmod{3^c}$.
But $4$ has order $3^{c-1}=l_0$ modulo $3^c$. Indeed, for any $u\equiv1\pmod3$, the $3$-adic valuation of $u^2+u+1$ is exactly $1$, so from
$u^3-1=(u-1)(u^2+u+1)$ we obtain $\nu_3(4^{3^a}-1)=1+a$ by induction. Thus $l_0\mid i$, contradicting $0<i<l_0$.

If $\lambda$ is odd, both congruences hold modulo $2^{s+v}$. Raising them to the powers $2j$ and $2i$, respectively, removes the signs and gives
\[
 g^{2j(e_2-e_1)}\equiv g^{2i(e_3-e_1)}
 \pmod{2^{s+v}}.
\]
Using the order of $g$ gives the exponent congruence
\[
 2j e_2\equiv 2(j-i)e_1+2i e_3\pmod{2^s}.
\]
The coefficients $2(j-i)$ and $2i$ are positive integers and have sum $2j<2l_0$. The property of the exponent set $S$ gives $e_1=e_2=e_3$.
Reduce the first forbidden congruence modulo $2^{s+1}$ and square it to get $\lambda^{2i}\equiv1\pmod{2^{s+1}}$.
Choose $\epsilon\in\{1,-1\}$ with $u=\epsilon\lambda\equiv1\pmod4$. Successive squaring and factorization of odd powers give
\[
 \nu_2(u^{2i}-1)=\nu_2(u-1)+\nu_2(2i).
\]
Specifically, write $2i$ as $2^h b$, where $b$ is odd. Each squaring adds exactly $1$ to the $2$-adic valuation, and raising to $b$ gives an odd cofactor. Since $u^{2i}=\lambda^{2i}$,
$2^{s+1}\mid (\lambda-\epsilon)2i$. In particular,
\[
 2^s\le(\lambda+1)(2i)\le (B_r+1)2l_0<2^s,
\]
This is again a contradiction, ruling out every forbidden triple of congruences.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/Existence.lean}{812}.}
\begin{lemma}[Constructing admissible data at large scales]
\label{lem:admissible-construction}
\emitthmsource
Fix the parameters $P=(q_0,d)$. Let $x$ be a positive integer with $n\in\mathbb N$, write $y=\log x$, and assume the real number $W$ satisfies
\[
\begin{gathered}
 100(6\log W+1)\le y,\qquad 10^{12}c_P\le\log W,\qquad
 2\cdot10^6y\le W,\qquad 2h_K+2\le W,\\
 0<n,\qquad n+1\le W,\qquad 99q_0dy\le n\log W,\\
 (5184y)^n\le W,\qquad 7776yn2^n\le W,
\end{gathered}
\]
Here $c_P$ is the fixed parameter constant and $h_K$ is the class number of the imaginary quadratic field $K=\mathbb Q(\sqrt{-d})$. Write $Q=q_0d$ and assume that for each integer $k$ satisfying $k>1$ and $Q^k\le W^{n+7}$ and for each $U\in[W,W^{n+7}]$, there is a prime $p$ such that
\[
 p\equiv1\pmod{Q^k},\qquad U\le\log p\le U+W.
\]
Then there is a collection of admissible objects as follows. Take $m$ to be the least power of $2$ at least $\sqrt{x}$, and $r$ to be the least power of $3$ at least $x^5$. Set $2^s=m^{22}$ and write
\[
 A_s=3^{\lfloor\log_3 s\rfloor+5}2^s,
 \qquad q_1=q_0 A_s,\qquad q_2=Q^{s+6},\qquad E=K(\zeta_{q_1})
\]
The integer logarithm in the exponent is taken to be zero when $s=0$. Put $x_1=\lfloor e^W\rfloor$, and take $b$ to be the least multiple of $q_1x_1$ strictly greater than $e^{W^6}$. There is a subset $T$ of the infinite places of $E$ whose elements are congruent to $-1$ modulo $q_0$, with $A_s\le |T|\log b$ and the sparseness property for all primes up to $(r+1-m)5r$. There also exist distinct primes $g_0,g_1\in[b^{10},b^{11}]$, a prime $N$, and algebraic integers $\alpha\in\mathcal O_K$ and $\beta\in\mathcal O_E$ satisfying
\[
 g_0,g_1,N\equiv1\pmod{q_2^2},\qquad
 \alpha\bar\alpha=g_0g_1,\qquad \beta\bar\beta=N .
\]
Let $\Phi(s)$ be the set of all infinite places of $E$. Write $\ell=\log b$ and $M=g_0g_1$, let $R_E$ be the root discriminant of $E$, and put
\[
 \kappa(\tau)=
 \begin{cases}
 b,&\tau\in T,\\
 xb/x_1,&\tau\notin T,
 \end{cases}
 \qquad
 N_{\log}=\frac{m}{|\Phi(s)|}\sum_{\tau\in\Phi(s)}\log\kappa(\tau)
     +(m-1)\log\frac{MR_E}{2\pi}-\frac{15}{2}\ell .
\]
Then $N_{\log}\le\log N\le N_{\log}+\sqrt \ell$.
\end{lemma}

\begin{proof}
By $W\ge n+1\ge2$ and the first scale condition, $y\ge100$ and $\log W\le y/2$. Take the least powers $m=2^a$ and $r=3^c$ as above, with $a,c>0$, and put $s=22a$. The next smaller powers fall below the corresponding thresholds, so
\[
 e^{y/2}\le m\le 2e^{y/2},\qquad
 e^{5y}\le r\le3e^{5y},\qquad
 2^s=m^{22},\qquad
 s\le22+\frac{11y}{\log 2}\le32y,
\]
The last step uses $\log 2\ge1/2$ and $y\ge100$.

By $6\mid Q$ and $\lfloor\log_3 s\rfloor\le s$,
\[
 q_1d=Q\,3^{\lfloor\log_3 s\rfloor+5}2^s\mid Q^{s+6}=q_2 .
\]
Also $s+6\le33y$, so
\[
 \log(q_2^2)=2(s+6)\log Q\le66yQ\le99yQ\le n\log W.
\]
Consequently
\[
 2^s\le q_1d\le q_2^2\le W^n,\qquad
 W\le e^{y/2}\le m\le2^s\le W^n.
\]

Apply \statementref{Lemma}{lem:sparse-places-ranks} to $y,W,m,r,s,n$. Its scale and rank inequalities follow from the large-scale hypotheses and the preceding estimates. We obtain a subset $T\subseteq\Phi(s)$ whose elements are all $-1$ modulo $q_0$, with $A_s\le|T|W^6$ and the sparseness condition for all primes $\lambda\le(r+1-m)5r$.

Set $x_1=\lfloor e^W\rfloor$ and $u=q_1x_1$. By $n+1\le W$ and $\log W\le W$,
\[
 0<u\le W^n e^W\le e^{(n+1)W}\le e^{W^2}\le e^{W^6}.
\]
Thus $b=u(\lfloor e^{W^6}/u\rfloor+1)$ is the least multiple of $u$ strictly greater than $e^{W^6}$, and
\[
 e^{W^6}<b\le e^{W^6}+u\le2e^{W^6},\qquad
 W^6\le \ell\le W^6+1 .
\]
This gives $A_s\le |T|\ell$. Since $W\ge y$ and $x$ are integers and $x_1\mid b$, we have $1\le x\le x_1\le b$. All weights $\kappa(\tau)$ are therefore integers in $[1,b]$. We also have
\[
 W^2\le \ell,\qquad 7\le \ell,\qquad q_1d\le W^n\le b,\qquad
 24\ell\le48W^6\le W^7 ,
\]
where the last step uses $W\ge2\cdot10^6y\ge2\cdot10^8$.

For each $U\in[\ell,24m\ell]$, we have $\ell\ge W$, $24m\ell\le W^{n+7}$, and $q_2^2=Q^{2(s+6)}\le W^n$. Hence the prime-window hypothesis applies, and the resulting primes are $1$ modulo $q_2^2$. By $2h_K+2\le W$ and $W^2\le \ell$ we have $(2h_K+2)W\le \ell$. For $i=0,\ldots,h_K$, choose a prime in each window starting at
$10\ell+2iW$ and denote it by $p_i$. The windows lie in $[10\ell,11\ell]$ and adjacent windows are separated by at least $W>0$. Hence the $p_i$ are distinct and all lie in $[b^{10},b^{11}]$.

Since $q_1d\mid q_2^2$, all the primes satisfy $p_i\equiv1\pmod{q_1d}$. In particular $p_i\equiv1\pmod d$, so $\chi_K(p_i)=1$ and the principal ideal
$(p_i)=\mathfrak p_i\mathfrak p'_i$ splits in $K$ as a product of two prime ideals of norm $p_i$. Two of the $h_K+1$ ideals $\mathfrak p_i$ lie in the same ideal class. Choose the corresponding $i\ne j$. By $[\mathfrak p'_j]=[\mathfrak p_j]^{-1}$ the product $\mathfrak p_i\mathfrak p'_j$ is an integral principal ideal. Choose an integral generator $\alpha\in\mathcal O_K$ and put $g_0=p_i$ and $g_1=p_j$. Then
\[
 \alpha\bar\alpha
 =\operatorname{N}_{K/\mathbb Q}(\mathfrak p_i\mathfrak p'_j)
 =g_0g_1.
\]
The element norm on the left is positive and equals the absolute norm of the principal ideal.

Finally, write $R_E=|\operatorname{disc}E|^{1/[E:\mathbb Q]}$. The different of the cyclotomic tower contains $q_1d$, so
$\mathfrak D_{E/\mathbb Q}\mid(q_1d)$. Taking ideal norms gives $|\operatorname{disc}E|\le(q_1d)^{[E:\mathbb Q]}$, that is, $1\le R_E\le q_1d\le b$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/PrimeDecomposition.lean\#L253}{The different of the cyclotomic tower}.}

The mean logarithmic place weight lies in $[0,\ell]$, and $M=g_0g_1\in[b^{20},b^{22}]$. Using $1\le2\pi\le e^\ell=b$ gives
\[
 19\ell\le\log\frac{MR_E}{2\pi}\le23\ell .
\]
Consequently
\[
 m\ell\le \bigl(19(m-1)-15/2\bigr)\ell
 \le N_{\log}
 \le \bigl(m+23(m-1)-15/2\bigr)\ell\le24m\ell ,
\]
where the first inequality uses $m\ge2$. Choose a prime $N\equiv1\pmod{q_2^2}$ in the prime window starting at $N_{\log}$. Then
$N_{\log}\le\log N\le N_{\log}+W\le N_{\log}+\sqrt \ell$.
By $4\mid q_0\mid q_2^2$, we have $N\equiv1\pmod4$. Fermat's two-square theorem gives
$N=a_0^2+a_1^2$. Since $4\mid q_1$, the field $E$ contains an algebraic integer $\iota=\zeta_{q_1}^{q_1/4}$ satisfying $\iota^2=-1$ and $\bar\iota=-\iota$. Put $\beta=a_0+a_1\iota\in\mathcal O_E$ to get $\beta\bar\beta=N$. This verifies all the conditions.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/Existence.lean}{729}.}
\begin{lemma}[Assembling admissible data from admissible objects]
\label{lem:admissible-fields}
\emitthmsource
Fix parameters $P$ and positive integers $x$ and $n\in\mathbb N$. Assume $W$ is a large scale for $y=\log x$ with exponent $n$. Given a collection of admissible objects at $x$ and $W$,
\[
 (m,r,s,b,T,(g_0,g_1),\alpha,N,\beta),
\]
we can assemble admissible data $D$ whose integer scales are $x$, $x_1=\lfloor e^W\rfloor$, and $b$, respectively, satisfying
\[
 W-1\le\log x_1,\qquad W^6\le\log b\le W^6+1 .
\]
\end{lemma}

\begin{proof}
Write $x_1=\lfloor e^W\rfloor$ and $\ell=\log b$. The large-scale conditions imply $W\ge n+1\ge2$, $y\ge100$, and $W\ge2\cdot10^6y$. From $\lfloor e^W\rfloor\ge e^W-1\ge e^W/2$ and $\log 2\le1$ we get
\[
 W-1\le\log x_1\le W .
\]
By the least-power conditions for the admissible objects, there are positive integers $a,c$ with $m=2^a$ and $r=3^c$. Comparing the next smaller powers with the respective thresholds gives
\[
 e^{y/2}\le m\le2e^{y/2},\qquad
 e^{5y}\le r\le3e^{5y},\qquad
 s=22a\le22+\frac{11y}{\log2}\le32y ,
\]
Here $s=22a$ comes from $2^s=m^{22}$. Using $q_1d\mid q_2^2$, the large-scale conditions, and $s+6\le33y$ gives
\[
 \log(q_2^2)=2(s+6)\log(q_0d)\le99q_0dy\le n\log W,\qquad
 q_1\le W^n.
\]
Put $u=q_1x_1$, so $u\le W^ne^W\le e^{W^2}\le e^{W^6}$. Since $b$ is the least multiple of $u$ strictly greater than $e^{W^6}$,
\[
 e^{W^6}<b\le e^{W^6}+u\le2e^{W^6}.
\]
Taking two logarithms and using $W\ge1$ gives
\[
 W^6\le \ell\le W^6+1,\qquad
 6\log W\le\log \ell\le 6\log W+1 .
\]

To construct $D$, take the three log scales to be $y$, $\log x_1$, and $\ell$. Their exponentials are the given integer scales. The five log-scale inequalities are given in order by
\[
\begin{aligned}
 10^{12}c_P &\le \log W\le 6\log W\le\log \ell,\\
 100\log \ell &\le100(6\log W+1)\le y,\\
 10^6y &\le W-1\le\log x_1,\\
 10^6\log x_1 &\le10^6W\le W^2\le \ell,\\
 6\log\log x_1 &\le 6\log W\le\log \ell
\end{aligned}
\]
The third and fourth lines use $y\ge100$ and $W\ge2\cdot10^6y$, and the last uses $0<\log x_1\le W$.
Take $m,r,s$ for the lift count, rank, and tower exponent. The power bounds give the required parameter restrictions, and $u\mid b$ gives the divisibility condition. Take $T$ for the set of $b$-places and use weight $b$ on $T$ and $xb/x_1$ elsewhere, giving pointwise agreement with the weights in Definition~$N_{\log}$. All remaining conditions on residue classes, the cardinality and sparseness of the place set, the principal level primes and $\alpha\bar\alpha$, and the ramification level prime $N$ and $\beta\bar\beta$ come directly from the admissible objects. This gives admissible data $D$ with the two established scale estimates.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Data/Existence.lean}{890}.}
\begin{lemma}[Construction and scales of admissible data]
\label{lem:data-existence}
\emitthmsource
Fix parameters $P=(q_0,d)$ and $0<\eta<1/100$. For each sufficiently large integer $x$ there are admissible data $D$ with primary scale $x$ satisfying
\[
 x_1=\lfloor\exp(x^{\eta/6})\rfloor,\qquad
 x^{\eta/6}-1\le \log x_1,\qquad x^\eta\le\log b\le x^\eta+1,
\]
Here $b$ is the least multiple of $q_1x_1$ strictly greater than $\exp(x^\eta)$, with $q_1$ the cyclotomic tower modulus for $D$. The count $m$ is the least power of $2$ at least $\sqrt{x}$, and the target rank $r_0$ the least power of $3$ at least $x^5$.
\end{lemma}
\begin{proof}
Put $W=x^{\eta/6}$ and $w=\log x$. First check the large-scale hypotheses for the construction. Choose a positive integer $n$ with $n\eta/6>99q_0d$. For $x$ sufficiently large,
\[
 99q_0dw\le n\log W,\qquad
 100(6\log W+1)=100\eta w+100\le w.
\]
Let $h_K$ be the class number of $K=\mathbb Q(\sqrt{-d})$ and $c_P$ a constant depending only on the fixed parameters. By $W\to\infty$ we have $W\ge2h_K+2$, $W\ge n+1$, and $\log W\ge10^{12}c_P$ for $x$ sufficiently large. Also $(\log x)^j=o(x^{\eta/6})$ for each fixed integer $j$, which gives
\[
 W\ge 2\cdot10^6w,\qquad W\ge(5184w)^n,\qquad
 W\ge7776wn2^n.
\]
This verifies the large-scale hypotheses.

Set $M=q_0d$, so $4\mid M$. Apply \statementref{Lemma}{lem:prime-window} with exponent $n+7$. For $W$ sufficiently large, for every integer $k$ satisfying $k>1$ and $M^k\le W^{n+7}$ and every $V\in[W,W^{n+7}]$, there is a prime $p\equiv1\pmod{M^k}$ with $V\le\log p\le V+W$. By $W=x^{\eta/6}\to\infty$, both the prime-window conditions and the large-scale hypotheses hold for $x$ sufficiently large.

Apply \statementref{Lemma}{lem:admissible-construction} to obtain the admissible objects and \statementref{Lemma}{lem:admissible-fields} to assemble them into admissible data $D$ satisfying $x_1=\lfloor e^W\rfloor$, $W-1\le\log x_1$, and $W^6\le\log b\le W^6+1$. Substitute $W=x^{\eta/6}$ to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{69}.}
\begin{lemma}[Existence of admissible scales]
\label{lem:data-scales}
\emitthmsource
Fix parameters $P$ and $0<\eta<1/100$. For each sufficiently large integer $x$, there are admissible data $D$ of primary scale $x$ satisfying
\[
 \ell\le2x^\eta,\qquad \sqrt{x}\le m,\qquad
 \log x_1\ge x^{\eta/12}.
\]
\end{lemma}
\begin{proof}
By \statementref{Lemma}{lem:data-existence}, for each sufficiently large integer $x$ there are admissible data $D$ of primary scale $x$ satisfying $m\ge\sqrt{x}$ and
\[
 x^{\eta/6}-1\le \log x_1,\qquad x^\eta\le\log b\le x^\eta+1.
\]
When $x\ge1$ we have $x^\eta+1\le2x^\eta$, so $\ell=\log b\le2x^\eta$. Take $x$ still larger so that $v=x^{\eta/12}\ge2$. Then $v^2-1-v=v(v-1)-1\ge1$ gives $x^{\eta/6}-1=v^2-1\ge v$ and hence $\log x_1\ge x^{\eta/12}$. All three estimates hold for the same data $D$.
\end{proof}

\section{The one-sided bound from the two-scale identity}
\label{sec:one-sided-bound}

Solving the two-scale identity~\eqref{eq:ch1-remainder-eq} for $R_{d,q_0}(x)$ gives a term involving the total remainder $S$ and two at the larger scale $x_1$. The main inequality bounds the first, and a weighted prime number theorem for fixed moduli bounds the latter two. We derive the one-sided bound at integers and then pass to real arguments.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{27}.}
\begin{lemma}[The normalized two-scale upper bound]
\label{lem:normalized}
\emitthmsource
For every set of admissible data,
\[
 R_{d,q_0}(x)\le\frac{\varphi(q_0)\ell^6}{m}
                     +|R_{d,q_0}(x_1)|+\ell|R_{d,1}(x_1)|.
\]
\end{lemma}
\begin{proof}
Counting places gives $A=|\Phi_a|=q_1/q_0>0$ and $f=\varphi(q_0)A$. The lower bound on the size of the sparse place set gives $A\le J\ell$, where $J=|\Phi_b|$ and $\ell>0$, so $J>0$. Write $u=A/J$, so $0<u\le\ell$. Since $a,m>0$, divide the two-scale identity~\eqref{eq:ch1-remainder-eq} by $aJ$ and rearrange to obtain
\[
 R_{d,q_0}(x)
 =\frac{S}{aJ}+R_{d,q_0}(x_1)-uR_{d,1}(x_1).
\]
The main inequality~\eqref{eq:ch1-star} together with $maJ>0$ gives
\[
 \frac{S}{aJ}\le\frac{fa\ell^5}{maJ}
   =\frac{\varphi(q_0)u\ell^5}{m}
   \le\frac{\varphi(q_0)\ell^6}{m}.
\]
Also, $R_{d,q_0}(x_1)\le |R_{d,q_0}(x_1)|$ and
$-uR_{d,1}(x_1)\le u|R_{d,1}(x_1)|\le\ell|R_{d,1}(x_1)|$. Adding the three bounds gives the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/PrimeNumberTheorem.lean}{212}.}
\begin{lemma}[A weighted prime number theorem for a fixed modulus]
\label{lem:weighted-pnt}
\emitthmsource
Let $d$ be an odd prime with $q\ge1$ and $(q,d)=1$. For a fixed integer $K\ge0$ and all sufficiently large real $z$ we have
\[
 |R_{d,q}(z)|\le(\log z)^{-K}.
\]
\end{lemma}
\begin{proof}
Write $\lambda_q(n)=\mathbf 1_{n\equiv1\pmod q}\Lambda(n)(1-(n/d))$,
$E(y)=\sum_{n\le y}\lambda_q(n)-y/\varphi(q)$, and $C=C_{d,q}$. From
$0\le\lambda_q(n)\le2\Lambda(n)$ and the Chebyshev bound $\sum_{n\le y}\Lambda(n)\le6y$,
we obtain $|E(y)|\le13y$. Integrating the finite sum for $y\ge1$ term by term gives
\[
 R_{d,q}(y)=\int_1^y E(t)t^{-2}\,dt-C .
\]
Thus $r(v)=R_{d,q}(e^v)$ is measurable on $v\ge0$ and satisfies the Lipschitz estimate
\[
 |r(v)-r(u)|
 \le \int_{e^u}^{e^v}|E(t)|t^{-2}\,dt
 \le13(v-u),\qquad 0\le u\le v .
\]

Write $G(s)=G_{d,q}(s)$ and $F(s)=G(s)/s$. In $\operatorname{Re}s>1$, character orthogonality and the logarithmic derivatives of the Euler products give
\[
 \sum_{n\ge1}\frac{\lambda_q(n)}{n^s}
 =G(s)+\frac{s}{\varphi(q)(s-1)}.
\]
The unique principal character modulo $q$ contributes the pole correction $1/(s-1)$. Every twist by the quadratic character modulo $d$ is nonprincipal. For this, use the Chinese remainder theorem to choose an integer congruent to $1$ modulo $q$ and a quadratic nonresidue modulo $d$. Restricting the displayed identity to the real axis $s>1$ shows that $G(s)$ is real there. Together with analyticity near $s=1$ proved below, this gives $F(1)=G(1)=C$. Integrating $\operatorname{Re}s>2$ by parts and using $R_{d,q}(1)=-C$ and the preceding integral representation gives
\[
\begin{aligned}
 \int_0^\infty r(v)e^{(1-s)v}\,dv
 &=\int_1^\infty R_{d,q}(y)y^{-s}\,dy\\
 &=\frac{1}{s-1}\left(
 \frac{1}{s}\sum_{n\ge1}\frac{\lambda_q(n)}{n^s}
       -\frac{1}{\varphi(q)(s-1)}-C\right)
 =\frac{F(s)-F(1)}{s-1}.
\end{aligned}
\]
Here $R_{d,q}(y)=O(1+\log y)$ makes the boundary term at infinity vanish, and interchanging summation and integration is justified in the half-plane of absolute convergence.

Apply \statementref{Lemma}{lem:fixed-character-zero-free-region} to the finitely many original characters and their quadratic twists. For $l$ sufficiently large, in the region
$\operatorname{Re}s\ge1-l^{-25}$ and $|s|\le e^l$, their pole-removed $L$-functions are nonzero and their logarithmic derivatives have absolute value at most $2l^{25}$. Write $N$ for the number of characters modulo $q$. Then in the narrower region
\[
 \operatorname{Re}s\ge1-l^{-26},\qquad |s|\le e^l
\]
we have $|s|\ge\operatorname{Re}s\ge1/2$, so $F$ is holomorphic there. By the definition of $G$, for $l$ sufficiently large we have
\[
 |F(s)|\le 2(4Nl^{25}+1)\le (8N+2)l^{25}\le l^{26}.
\]

Finally we deduce a pointwise bound from this analytic estimate. Put
\[
 \Psi(s)=\frac{F(s)-F(1)}{s-1},
 \quad k=\lfloor u^{2K+4}\rfloor,
 \quad H=\frac{k+1}{u},\quad l=(2K+5)\log u,\quad \epsilon=l^{-26},
\]
and extend $\Psi$ across the removable singularity at $s=1$. Choose $u$ sufficiently large so that $H>1$. Taking $k$ derivatives of the transform identity at $s=1+H$ gives
\[
 Z_u:=\frac{(-H)^k H}{k!}\Psi^{(k)}(1+H)
  =\int_0^\infty r(v)\frac{H^{k+1}v^k e^{-Hv}}{k!}\,dv .
\]
In a small enough neighborhood of $1+H$, exponential decay dominates the linear growth of $r(v)$ and the powers introduced by differentiation. Thus differentiation and integration commute. The integral kernel is a probability density. From $\int_0^\infty v^j e^{-Hv}\,dv=j!H^{-j-1}$ its mean is $(k+1)/H=u$ and its variance is $(k+1)/H^2=u^2/(k+1)$. Using the Lipschitz estimate and Cauchy--Schwarz gives
\[
 |Z_u-r(u)|\le13\frac{u}{\sqrt{k+1}}\le13u^{-K-1}.
\]

The closed disk centered at $1+H$ of radius $H+\epsilon$ lies in the analytic region above. Its minimum real part is $1-\epsilon$ and the modulus of each point on it is at most $1+2H+\epsilon\le u^{2K+5}=e^l$. On the boundary $|s-1|\ge\epsilon$, so $|\Psi(s)|\le 2l^{26}/\epsilon=2l^{52}$. Cauchy's coefficient estimate gives
\[
 |Z_u|\le2Hl^{52}(1+\epsilon/H)^{-k}
        \le2Hl^{52}e^{-u\epsilon/4},
\]
The last step uses $\log(1+t)\ge t/2$, with $0\le t\le1$, and $k/H\ge u/2$. Since $H=O(u^{2K+3})$ and $u\epsilon/\log u\to\infty$, take $u$ sufficiently large that the right-hand side is at most $u^{-K-1}$. Adding the two bounds gives $|r(u)|\le14u^{-K-1}\le u^{-K}$. Substitute $u=\log z$ to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{91}.}
\begin{lemma}[Remainders at the larger scale]
\label{lem:second-scale}
\emitthmsource
Fix parameters $P$ and $\eta>0$. For all sufficiently large integers $x$ and all $u\ge x^{\eta/12}$, we have
\[
 |R_{d,q_0}(e^u)|\le x^{-2},\qquad |R_{d,1}(e^u)|\le x^{-2}.
\]
\end{lemma}
\begin{proof}
Apply the weighted prime number theorem for fixed moduli, \statementref{Lemma}{lem:weighted-pnt}, to $q_0$ and $1$. Write $h=q_0/2$. By $18480\mid q_0$, $h$ is even, so $d\equiv h-1\pmod{2h}$ is an odd prime and $(d,q_0)=(h-1,2h)=(h-1,2)=1$. The modulus $1$ also satisfies the coprimality requirement.

Take $K=\lceil24/\eta\rceil$. By \statementref{Lemma}{lem:weighted-pnt} there is a common threshold $Y>1$ such that for all real $y\ge Y$ we have $|R_{d,q}(y)|\le(\log y)^{-K}$ for $q\in\{q_0,1\}$. Since $x^{\eta/12}\to\infty$, for all sufficiently large integers $x$ we have $x\ge1$ and $x^{\eta/12}\ge\log Y$. For any $u\ge x^{\eta/12}$ this gives $e^u\ge Y$, so
\[
 |R_{d,q}(e^u)|\le u^{-K}
 \le (x^{\eta/12})^{-K}=x^{-\eta K/12}\le x^{-2},
 \qquad q\in\{q_0,1\},
\]
The last step uses $x\ge1$ and $\eta K/12\ge2$. The threshold for $x$ is independent of $u$, so the conclusion holds uniformly for all such $u$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{119}.}
\begin{lemma}[A one-sided upper bound at integers]
\label{lem:integer-bound}
\emitthmsource
Fix parameters $P$ and $0<\eta<1/100$. For every sufficiently large integer $x$,
\[
 R_{d,q_0}(x)\le \bigl(64\varphi(q_0)+3\bigr)x^{-1/2+6\eta}.
\]
\end{lemma}
\begin{proof}
Take an integer $x\ge1$ large enough for \statementref{Lemmas}{lem:data-scales} and~\ref{lem:second-scale}. By \statementref{Lemma}{lem:data-scales} take admissible data $D$ of primary scale $x$ with $m\ge\sqrt{x}$, $0<\ell\le2x^\eta$, and $\log x_1\ge x^{\eta/12}$. Taking $u=\log x_1$ in \statementref{Lemma}{lem:second-scale} gives $|R_{d,q_0}(x_1)|\le x^{-2}$ and $|R_{d,1}(x_1)|\le x^{-2}$. Substituting into the normalized bound of \statementref{Lemma}{lem:normalized} gives
\[
 \begin{aligned}
 R_{d,q_0}(x)
 &\le \frac{\varphi(q_0)(2x^\eta)^6}{\sqrt{x}}
       +x^{-2}+2x^\eta x^{-2}\\
 &=64\varphi(q_0)x^{-1/2+6\eta}+x^{-2}+2x^{-2+\eta}.
 \end{aligned}
\]
Since $-2\le -1/2+6\eta$ and $-2+\eta\le -1/2+6\eta$, together with $x\ge1$ the last two terms are at most $x^{-1/2+6\eta}$ and $2x^{-1/2+6\eta}$, respectively. Combining the coefficients gives $64\varphi(q_0)+3$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{197}.}
\begin{theorem}[A one-sided upper bound for the prime remainder]
\label{thm:one-sided}
\emitthmsource
For any $\varepsilon>0$ and fixed parameters $P$, all sufficiently large real $y$ satisfy
\begin{equation}
 R_{d,q_0}(y)\le y^{-1/2+\varepsilon}.
\label{eq:ch1-onesided}
\end{equation}
\end{theorem}
\begin{proof}
First bound the rounding error. Write $R=R_{d,q_0}$, $A(t)=\sum_{n\le t}\lambda_{q_0}(n)$, and $E(t)=A(t)-t/\varphi(q_0)$. From $0\le\lambda_{q_0}(n)\le2\Lambda(n)$ and the Chebyshev bound $\sum_{n\le t}\Lambda(n)\le6t$ we obtain
\[
 |E(t)|\le 12t+t/\varphi(q_0)\le13t,\qquad t\ge0.
\]
For $z\ge1$, apply the integral identity $\int_n^z t^{-2}\,dt=1/n-1/z$ term by term and use $\Lambda(1)=0$ to get
\[
 R(z)=\int_1^z E(t)t^{-2}\,dt-C_{d,q_0}.
\]
Hence, when $y\ge2$ and $x=\lfloor y\rfloor$, we obtain from $1\le y/2\le x\le y$ and $0\le y-x<1$
\[
 R(y)-R(x)
   \le \int_x^y |E(t)|t^{-2}\,dt
   \le 13(y-x)/x\le26/y.
\]
This step uses only the finite-sum integral identity and the Chebyshev bound, and is independent of the sign of the two-scale remainder.

Put $\eta=\min\{1/200,\varepsilon/7\}$, $C=64\varphi(q_0)+3$, and $t_0=-1/2+6\eta$. Then $0<\eta<1/100$, $7\eta\le\varepsilon$, and $-1\le t_0\le0$. By $d+1\equiv q_0/2\pmod{q_0}$ we have $q_0\mid2(d+1)$ and $q_0\nmid d+1$, so the fixed parameters $P$ meet the requirements of \statementref{Lemma}{lem:integer-bound}. For $y$ sufficiently large, its floor $x=\lfloor y\rfloor$ exceeds the threshold of \statementref{Lemma}{lem:integer-bound}, giving $R(x)\le Cx^{t_0}$. Monotonicity of the negative power gives $x^{t_0}\le(y/2)^{t_0}=2^{-t_0}y^{t_0}\le2y^{t_0}$, and $y^{-1}\le y^{t_0}$. Thus
\[
 R(y)\le Cx^{t_0}+26y^{-1}\le (2C+26)y^{t_0}.
\]
Take $y$ still larger so that $y^\eta\ge2C+26$. Combining with $y\ge1$ gives $R(y)\le y^{t_0+\eta}=y^{-1/2+7\eta}\le y^{-1/2+\varepsilon}$.
\end{proof}

\section{Character theta series and zero counts for quadratic twists}
\label{sec:twist-density}

To deduce nonvanishing from the one-sided bound~\eqref{eq:ch1-onesided}, we must keep the original characters and the quadratic twists from canceling in the residue formula. We obtain the inversion formula and tail integral estimate~\cite{Davenport2000,MontgomeryVaughan2007} for the character theta series by Poisson summation. A mean-square bound for quadratic symbols then gives a prime $d$ such that all the relevant quadratic twists are simultaneously zero-free in a prescribed rectangle. For the related mean-value theory of real characters, see Heath-Brown~\cite{HeathBrown1995}.

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{34}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Analytic/DirichletTheta.lean\#L35}{Character theta series}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Analytic/QuadraticTwist.lean\#L61}{The theta tail integral}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/Analysis/MellinTransform.lean\#L91}{The Mellin transform in Mathlib}.}
\begin{definition}[Character theta series and tail integrals]
\label{def:char-theta-series}
\emitthmsource
For a parity index $j\in\{0,1\}$, define the Gaussian weight $w_j(u)=u^j e^{-\pi u^2}$. For a complex sequence $c\colon\mathbb N\to\mathbb C$ with $|c(n)|\le1$ and a real number $u>0$, define the \emph{character theta series} and its \emph{theta tail integral} by
\[
 \theta_{j,c}(u)=\sqrt{u}\sum_{n\ge1}c(n)w_j(nu),\qquad
 J_j(c,T)=\int_{1/T}^\infty
 \bigl(|\theta_{j,c}(u)|+|\theta_{j,\mu c}(u)|\bigr)\frac{du}{u},
\]
Here $\mu$ is the \emph{Möbius function}. The Mellin transform of the weight $w_j$ is $\Gamma_j(s)=\int_0^\infty w_j(u)u^s\,\frac{du}{u}$. Below $n_{\mathrm{odd}}$ denotes the odd part of the positive integer $n$, and $\mathrm J$ denotes the \emph{Jacobi symbol}.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/EntireLFunction.lean}{72}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Analytic/EntireLFunction.lean\#L76}{Definition of a polar function}.}
\begin{definition}[Polar functions]
\label{def:polar-function}
\emitthmsource
Let $E\colon\mathbb R\to\mathbb R$ be a measurable function and $r\colon\mathbb C\to\mathbb C$ a residue function. We call $E$ a \emph{polar function} with residues $r$ if there exist a constant $C$ and a meromorphic function $\Phi$ on the plane satisfying the following conditions.
\begin{itemize}
\item Exponential growth. For all $v\ge0$ we have $|E(v)|\le Ce^v$.
\item Transform representation. For $\operatorname{Re}s>2$ we have $\Phi(s)=\int_0^\infty E(v)e^{(1-s)v}\,dv$.
\item Simple poles and residues. On the right half-plane $\operatorname{Re}\rho>0$, the function $\Phi$ has at most simple poles and $\lim_{z\to\rho}(z-\rho)\Phi(z)=r(\rho)$.
\end{itemize}
For $E(v)=R_{d,q}(e^v)$, this transform is $\int_1^\infty R_{d,q}(y)y^{-s}\,dy$.
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{265}.}
\begin{lemma}[Poisson summation for the Gaussian weights]
\label{lem:gaussian-poisson}
\emitthmsource
For any $u>0$ and $a\in\mathbb R$,
\[
 \sum_{n\in\mathbb Z} e^{2\pi ian}w_j(n/u)
   =i^j u\sum_{n\in\mathbb Z}w_j((n+a)u),
\]
and both series converge absolutely.
\end{lemma}
\begin{proof}
Use $e^{-2\pi i x\xi}$ as the Fourier transform kernel and write
$g(x)=e^{-\pi x^2}$. By $g'(x)=-2\pi xg(x)$,
Differentiation in $\xi$ under the Fourier integral and integration by parts in $x$ give
$\widehat g'(\xi)=-2\pi\xi\widehat g(\xi)$.
Using the Gaussian integral $\widehat g(0)=1$ gives $\widehat g(\xi)=e^{-\pi\xi^2}$,
and consequently $\widehat{xg}(\xi)=-\widehat g'(\xi)/(2\pi i)=-i\xi e^{-\pi\xi^2}$.
Thus in both cases $\widehat w_j=(-i)^jw_j$.

Put $f(x)=w_j(ux)$. Then $\widehat f(\xi)=u^{-1}\widehat w_j(\xi/u)$.
Apply the classical \emph{Poisson summation formula} to the periodization of $f$ at $a$ to get
\[
 \sum_{n\in\mathbb Z}f(n+a)
 = \sum_{n\in\mathbb Z}e^{2\pi ina}\widehat f(n)
 =\frac{(-i)^j}{u}\sum_{n\in\mathbb Z}e^{2\pi ina}w_j(n/u).
\]
Gaussian decay gives absolute convergence on both sides. Collecting the factors yields the formula.
\end{proof}

Write $A_c(u)=\sum_{n\ge1}c(n)w_j(nu)$ so that $\theta_{j,c}(u)=\sqrt u\,A_c(u)$.
For a character $\chi$ modulo $q$, write its inverse discrete Fourier transform as
\[
 \check\chi(n)=\frac1q\sum_{a\bmod q}\chi(a)e^{2\pi ian/q}.
\]

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{357}.}
\begin{lemma}[The modular transformation of character theta series]
\label{lem:theta-poisson-classes}
\emitthmsource
Let $\chi$ be a nonprincipal character modulo $q$ with $\chi(-1)=(-1)^j$. For any $u>0$ we have
\[
 u\,|A_\chi(u)|=|A_{\check\chi}(1/(qu))|.
\]
\end{lemma}
\begin{proof}
Split the integers into residue classes modulo $q$. For each representative $a$, use \statementref{Lemma}{lem:gaussian-poisson}
with scale $qu$ and translation $a/q$ to get
\[
 \sum_{n\in\mathbb Z} e^{2\pi ian/q}w_j(n/(qu))
 =i^jqu\sum_{h\in\mathbb Z}w_j((qh+a)u).
\]
Multiply by $\chi(a)/q$ and sum over $a\bmod q$. The left-hand side becomes $\sum_{n\in\mathbb Z}\check\chi(n)w_j(n/(qu))$,
and the right-hand side becomes $i^j u\sum_{n\in\mathbb Z}\chi(n)w_j(nu)$.
Boundedness of the coefficients and Gaussian decay of the weight justify changing the order of summation.

We have $\chi(0)=0$. The sum of the nonprincipal character on the unit group is zero: choose a unit $b$ with $\chi(b)\ne1$ and multiply the index by $b$ to see that the sum equals itself times $\chi(b)$. Hence $\check\chi(0)=0$.
Substituting $a\mapsto-a$ gives $\check\chi(-n)=(-1)^j\check\chi(n)$.
The parity of $\chi$ and $w_j(-v)=(-1)^jw_j(v)$ show that the zero term of each two-sided series vanishes and positive and negative terms agree in pairs. Dividing both sides by $2$ gives
\[
 A_{\check\chi}(1/(qu))=i^j u A_\chi(u).
\]
Taking absolute values proves the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{395}.}
\begin{lemma}[Inversion of theta sums for primitive characters]
\label{lem:theta-primitive-symmetry}
\emitthmsource
Let $\chi$ be a nonprincipal \emph{primitive character} modulo $q$, with conductor \emph{conductor} equal to $q$. If $\chi(-1)=(-1)^j$, then for all $u>0$
\[
 |\theta_{j,\chi}(1/(qu))|=|\theta_{j,\chi}(u)|.
\]
\end{lemma}
\begin{proof}
Write $e_q(v)=e^{2\pi iv/q}$ and let $\tau(\chi)=\sum_{a\bmod q}\chi(a)e_q(a)$ be its \emph{Gauss sum}.
First prove $q\check\chi(n)=\overline{\chi(n)}\tau(\chi)$. If $(n,q)=1$, the substitution $a\mapsto n^{-1}a$ gives it directly.
Otherwise choose a prime divisor $p\mid(q,n)$. The reduction map $(\mathbb Z/q\mathbb Z)^\times\to(\mathbb Z/(q/p)\mathbb Z)^\times$ on unit groups is surjective. By primitivity of $\chi$ there is a unit $b$ modulo $q$
with $b\equiv1\pmod{q/p}$ and $\chi(b)\ne1$. Then $q\mid n(b-1)$, and the exponential factor is invariant under $a\mapsto ba$,
so $q\check\chi(n)=\chi(b)q\check\chi(n)$ and both sides vanish.

By finite Fourier orthogonality,
\[
 \sum_{n\bmod q}|q\check\chi(n)|^2=q\sum_{a\bmod q}|\chi(a)|^2=q\varphi(q).
\]
Substituting the preceding relation gives $\varphi(q)|\tau(\chi)|^2=q\varphi(q)$ and hence $|\tau(\chi)|=\sqrt q$.
Substitute $\check\chi(n)=q^{-1}\tau(\chi)\bar\chi(n)$ into the complex equality in the proof of \statementref{Lemma}{lem:theta-poisson-classes}
and divide by $\sqrt{qu}$ to get
\[
 \theta_{j,\chi}(u)=\frac{i^{-j}\tau(\chi)}{\sqrt q}\,
                         \theta_{j,\bar\chi}(1/(qu)).
\]
Since $w_j$ is real-valued, $\theta_{j,\bar\chi}(v)=\overline{\theta_{j,\chi}(v)}$. Take absolute values to conclude.
\end{proof}

Set
\[
 \Gamma_j(s)=\int_0^\infty w_j(u)u^s\,\frac{du}{u}
              =\frac12\pi^{-(s+j)/2}\Gamma((s+j)/2)
 \qquad(\operatorname{Re}s>0),
\]
where the second equality comes from the change of variable $v=\pi u^2$.

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{462}.}
\begin{lemma}[The Mellin formula for character theta functions]
\label{lem:theta-mellin}
\emitthmsource
Let $\chi$ be a nonprincipal character modulo $q$ with $\chi(-1)=(-1)^j$.
When $\operatorname{Re}s>0$, the \emph{Mellin transform} integral of $\theta_{j,\chi}$ at $s-1/2$ converges absolutely and
\[
 \int_0^\infty\theta_{j,\chi}(u)u^{s-1/2}\frac{du}{u}
   =\Gamma_j(s)L(s,\chi).
\]
\end{lemma}
\begin{proof}
For any coefficient sequence satisfying $|c(n)|\le1$, if $v>0$ then $|w_j(v)|\le3e^{-2v}$.
For $j=0$ use $2v-\pi v^2\le1/\pi$. For $j=1$ use $v\le e^{v-1}$ to bound the exponent from above by $9/(4\pi)-1$.
This gives
\[
 |A_c(u)|\le 3\sum_{n\ge1}e^{-2nu}
 =\frac{3}{e^{2u}-1}\le\frac{3e^{-u}}{u},
\]
where the last step uses $e^{2u}-1=2e^u\sinh u\ge2ue^u$.
Since the inverse discrete Fourier transform is an average of $q$ terms, $|\check\chi(n)|\le1$.
By \statementref{Lemma}{lem:theta-poisson-classes}, for $0<u\le1$ we have
$|A_\chi(u)|\le 3q e^{-1/(qu)}$, and for $u\ge1$ we directly have $|A_\chi(u)|\le 3e^{-u}/u$. Combining the two ranges gives $|A_\chi(u)|\le 3eq e^{-u}$.

Let $\sigma=\operatorname{Re}s>0$. By
$\theta_{j,\chi}(u)u^{s-1/2}=A_\chi(u)u^s$ and the estimates above, the integral converges absolutely. On any compact subset of $\operatorname{Re}s>0$,
the minimum and maximum real parts bound the powers at $0<u\le1$ and $u\ge1$, respectively.
The bounds remain integrable after multiplication by any fixed power of $\log u$, so the integral defines a holomorphic function on $\operatorname{Re}s>0$.

When $\sigma>1$, the change of variable $v=nu$ gives
\[
 \sum_{n\ge1}\int_0^\infty |\chi(n)w_j(nu)|u^\sigma\,\frac{du}{u}
 \le \Gamma_j(\sigma)\sum_{n\ge1} n^{-\sigma}<\infty ,
\]
so termwise integration gives $\Gamma_j(s)\sum_{n\ge1}\chi(n)n^{-s}=\Gamma_j(s)L(s,\chi)$.
Since $L(s,\chi)$ and $\Gamma_j(s)$ for a nonprincipal character are holomorphic on $\operatorname{Re}s>0$, the identity theorem extends the formula to the entire half-plane $\operatorname{Re}s>0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{488}.}
\begin{lemma}[Folding the theta integral for a primitive character]
\label{lem:theta-integral-fold}
\emitthmsource
Let $\chi$ be a primitive nonprincipal character of conductor $q$ with $\chi(-1)=(-1)^j$. Then
\[
 \int_0^\infty|\theta_{j,\chi}(u)|\frac{du}{u}
 =2\int_{q^{-1/2}}^\infty|\theta_{j,\chi}(u)|\frac{du}{u}.
\]
\end{lemma}
\begin{proof}
Taking $s=1/2$ in \statementref{Lemma}{lem:theta-mellin} shows absolute convergence on the left.
The change of variable $u\mapsto v=1/(qu)$ reverses the interval $(0,q^{-1/2})$ bijectively onto $(q^{-1/2},\infty)$
and satisfies $du/u=-dv/v$. By \statementref{Lemma}{lem:theta-primitive-symmetry}, the theta function has the same absolute value at corresponding points,
so the two integrals coincide and their sum gives the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{199}.}
\begin{lemma}[Bounding the Gamma factor at zeros by tail integrals]
\label{lem:theta-three-lines}
\emitthmsource
For each parity index $j\in\{0,1\}$ there is a constant $C_j>0$ with the following property. Let $\chi$ be a primitive nonprincipal character of conductor $q$ with $\chi(-1)=(-1)^j$, $\eta,T>0$, $q\le T^2$, and $J_j(\chi,T)\le T^{2\eta}$. Then every zero $s$ of $L(s,\chi)$ in $1/2+9\eta\le\operatorname{Re}s\le1$ satisfies
\[
 |\Gamma_j(s)|^2\le C_j T^{-2\eta}.
\]
\end{lemma}
\begin{proof}
Define
\[
 \mathcal M(z)=\int_{1/T}^\infty \theta_{j,\mu\chi}(u)u^{z-1/2}\frac{du}{u},
 \qquad
 \Psi(z)=\Gamma_j(z)L(z,\chi)\mathcal M(z)-\Gamma_j(z)^2.
\]
On the right boundary $\operatorname{Re}z=2$, $\Gamma_j(z)L(z,\chi)$ and $\Gamma_j(z)/L(z,\chi)$ are the full Mellin integrals of $\theta_{j,\chi}$ and $\theta_{j,\mu\chi}$, respectively, multiplied by $u^{z-1/2}$, by termwise integration and $1/L(z,\chi)=\sum_{n\ge1}\mu(n)\chi(n)n^{-z}$. For any bounded coefficient sequence $|c(n)|\le1$, use $|w_j(t)|\le3e^{-2t}$ and $e^{2u}-1=2e^u\sinh u\ge2ue^u$ to get
\[
 |\theta_{j,c}(u)u^{z-3/2}|
 \le 3u\sum_{n\ge1}e^{-2nu}\le 3e^{-u}.
\]
This gives $|\Gamma_j(z)L(z,\chi)|\le3$. Also, $\Gamma_j(z)/L(z,\chi)-\mathcal M(z)$ is the integral over $0<u\le1/T$ and has absolute value at most $3/T$. Multiplying the bounds yields the right-boundary estimate $|\Psi(z)|\le9/T$.

On the left boundary $\operatorname{Re}z=1/2$, \statementref{Lemmas}{lem:theta-mellin} and~\ref{lem:theta-integral-fold} together with $q^{-1/2}\ge T^{-1}$ give
\[
 |\Gamma_j(z)L(z,\chi)|
 \le 2\int_{q^{-1/2}}^\infty|\theta_{j,\chi}(u)|\,\frac{du}{u}
 \le 2J_j(\chi,T).
\]
On the same boundary $|\mathcal M(z)|\le J_j(\chi,T)$. The uniform integrable bound of \statementref{Lemma}{lem:theta-mellin} gives boundedness of $\Gamma_j(z)L(z,\chi)$ on the closed strip $1/2\le\operatorname{Re}z\le2$ and holomorphy in its interior. The absolute convergence of the integral for $\mathcal M(z)$ and exponential decay for large $u$ give the same properties. The Mellin integral of $\Gamma_j$ gives a bound $G$ on the closed strip depending only on $j$.

By $J_j(\chi,T)\le T^{2\eta}$ and $T\ge1$, the latter from $q\ge1$ and $q\le T^2$, the left boundary satisfies $|\Psi(z)|\le (2+G^2)T^{4\eta}$. Let $C=9+G^2$ depend only on $j$. At the hypothesized zero $s$ use $t=(\operatorname{Re}s-1/2)/(3/2)\ge6\eta$ in Hadamard's three-lines theorem to obtain
\[
 |\Gamma_j(s)|^2=|\Psi(s)|
 \le (CT^{4\eta})^{1-t}(CT^{-1})^t
 =CT^{4\eta-t(1+4\eta)}\le CT^{-2\eta}.
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{271}.}
\begin{lemma}[Detecting zeros by a three-lines estimate]
\label{lem:theta-detect}
\emitthmsource
Fix a parity index $j$, $\eta>0$, and a real $H_0$. For all sufficiently large $T$, with threshold depending only on $j,\eta,H_0$, suppose the conductor of a primitive nonprincipal character $\chi$ satisfies $q\le T^2$ and $\chi(-1)=(-1)^j$. If $L(s,\chi)$ has a zero in the region $\operatorname{Re}s\ge1/2+9\eta$ and $|\operatorname{Im}s|\le H_0$, then $J_j(\chi,T)>T^{2\eta}$.
\end{lemma}
\begin{proof}
If $H_0<0$ or $1/2+9\eta>1$, nonvanishing of $L(s,\chi)$ on $\operatorname{Re}s>1$ rules out the stated zero.
Otherwise $\Gamma_j$ is continuous and nonzero on the compact rectangle
given by $1/2\le\operatorname{Re}z\le1$ and $|\operatorname{Im}z|\le H_0$, so its absolute value has a positive lower bound $c$.
Dirichlet's nonvanishing theorem also implies that the zero $s$ satisfies $\operatorname{Re}s\le1$.
If $J_j(\chi,T)\le T^{2\eta}$, \statementref{Lemma}{lem:theta-three-lines} gives
$c^2\le|\Gamma_j(s)|^2\le C_jT^{-2\eta}$,
which is a contradiction for $T$ sufficiently large. The threshold depends only on $j,\eta,H_0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{370}.}
\begin{lemma}[Jacobi symbol sums for nonsquare odd parts]
\label{lem:jacobi-interval}
\emitthmsource
If the odd part $N_{\mathrm{odd}}$ of a positive integer $N\ge1$ is not a square and $\eta>0$, then for each integer $X\ge0$,
\[
 \left|\sum_{v=1}^X\mathrm J(-v\mid N_{\mathrm{odd}})\right|
 \le 2(1+2/\eta)N^{1/2+\eta/2}.
\]
\end{lemma}
\begin{proof}
Write $D=N_{\mathrm{odd}}$. On the units modulo $D$, the Jacobi symbol is the product of the Legendre symbols at the odd prime factors raised to their multiplicities.
It is zero on nonunits, so it is a Dirichlet character modulo $D$.
Since $D$ is not a square, some odd prime has odd exponent in the factorization of $D$.
Choose a quadratic nonresidue at that prime and $1$ at the other prime factors.
The Chinese remainder theorem gives a unit modulo $D$ whose Jacobi symbol is $-1$, so this character is nonprincipal.
Factoring out $\mathrm J(-1\mid D)$ preserves absolute values.
Pólya--Vinogradov bounds the absolute value of the sum over an initial interval by $2\sqrt D(1+\log D)$.
Combine $D\le N$ with the following inequality, which follows from $N^{\eta/2}\ge1$ and $e^v\ge v$ on taking $v=(\eta/2)\log N$:
$1+\log N\le (1+2/\eta)N^{\eta/2}$. This gives the claimed bound.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{626}.}
\begin{lemma}[The odd-part identity for quadratic symbols]
\label{lem:twist-reciprocity}
\emitthmsource
If $d$ is prime and $d\equiv7\pmod8$, then for every positive integer $n$,
\[
 \chi_d(n)=\mathrm J(-d\mid n_{\mathrm{odd}}).
\]
\end{lemma}
\begin{proof}
Write the positive integer $n$ as $n=2^a v$ with $v$ odd. By $d\equiv7\pmod8$,
$\chi_d(2)=1$, hence $\chi_d(n)=\chi_d(v)$.
If $d\mid v$, both sides vanish. Otherwise, by $d\equiv3\pmod4$ and quadratic reciprocity for the Jacobi symbol,
\[
 (v/d)=(-1)^{(v-1)/2}\mathrm J(d\mid v)
       =\mathrm J(-1\mid v)\,\mathrm J(d\mid v)
       =\mathrm J(-d\mid v).
\]
When $v=1$ both symbols are $1$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{642}.}
\begin{lemma}[Primitive quadratic twists with coprime conductors]
\label{lem:twist-primitivity}
\emitthmsource
Let $\psi$ be primitive of conductor $M$ and let $d$ be an odd prime coprime to $M$. Then the quadratic twist $\psi\chi_d$ has conductor $Md$.
\end{lemma}
\begin{proof}
As $\chi_d$ is a nonprincipal character modulo the prime $d$, its conductor is $d$.
Write $f_0$ for the conductor of $\psi\chi_d$.
The conductor of the product of two characters divides the least common multiple of their conductors, since both characters are induced from that modulus. Thus $f_0\mid Md$.
The inverse of a character has the same conductor. Multiply $\psi\chi_d$ by $\chi_d^{-1}$ and $\psi^{-1}$, respectively.
The same argument gives $M\mid f_0d$ and $d\mid f_0M$.
From $(M,d)=1$ we get $M\mid f_0$ and $d\mid f_0$, hence $Md\mid f_0$. Combining with $f_0\mid Md$ gives $f_0=Md$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{528}.}
\begin{lemma}[A mean-square bound for Jacobi symbol theta sums]
\label{lem:theta-second-moment}
\emitthmsource
Fix $j\in\{0,1\}$ and $\eta>0$. For arbitrary $T>0$ and $u\ge T^{-1}$ and any coefficient sequence with $|a_n|\le1$, put $c_v(n)=a_n\mathrm J(-v\mid n_{\mathrm{odd}})$. Then
\[
 \sum_{1\le v\le T^2}|\theta_{j,c_v}(u)|^2\ll_{j,\eta} T^2u^{-2\eta}.
\]
\end{lemma}
\begin{proof}
When $u>0$ each theta series converges absolutely. Expand the squares and interchange the finite sum with the absolutely convergent double series. The Jacobi symbol is real and completely multiplicative in the denominator, so the contribution of $(n,m)$ in the double series is
\[
 a_n\bar a_m\,u\,w_j(nu)w_j(mu)
 \sum_{1\le v\le T^2}\mathrm J(-v\mid(nm)_{\mathrm{odd}}).
\]
For any $A>0$, the function $t^A|w_j(t)|$ is bounded on $t>0$. Thus
\[
 u|w_j(nu)w_j(mu)|\ll_{j,A} u^{1-2A}(nm)^{-A}.
\]
If $(nm)_{\mathrm{odd}}$ is a square, the inner Jacobi symbol sum has absolute value at most $T^2$. Take $A=1/2+\eta$. We can write all such $(n,m)$ as $n=2^a k h^2$ and $m=2^b k l^2$, where $k$ is their common squarefree odd part, $h,l$ are odd, and $a,b\ge0$. Since for $A>1/2$,
\[
 \sum_{\substack{n,m\ge1\\(nm)_{\mathrm{odd}}\ \text{is a square}}}(nm)^{-A}
 \le\left(\sum_{a\ge0}2^{-aA}\right)^2
     \left(\sum_{k\ge1}k^{-2A}\right)
     \left(\sum_{h\ge1}h^{-2A}\right)^2<\infty,
\]
the total contribution of these terms is at most $O_{j,\eta}(T^2u^{-2\eta})$.

If $(nm)_{\mathrm{odd}}$ is not a square, apply \statementref{Lemma}{lem:jacobi-interval} to $N=nm$ and $X=\lfloor T^2\rfloor$ to obtain $O_\eta((nm)^{1/2+\eta/2})$ for the inner interval sum. Take $A=3/2+\eta$. Then the absolute value of each term is at most a constant times
\[
 u^{-2-2\eta}(nm)^{-1-\eta/2}
 \le T^2u^{-2\eta}(nm)^{-1-\eta/2}.
\]
The right-hand side is summable over $(n,m)$. Adding the square and nonsquare contributions gives the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{612}.}
\begin{lemma}[A bound for the sum of theta tail integrals]
\label{lem:theta-tail-average}
\emitthmsource
In the notation of \statementref{Lemma}{lem:theta-second-moment},
\[
 \sum_{1\le v\le T^2}J_j(c_v,T)\ll_{j,\eta}T^{2+\eta}.
\]
\end{lemma}
\begin{proof}
For each $u\ge T^{-1}$, Cauchy--Schwarz and \statementref{Lemma}{lem:theta-second-moment} give
\[
 \sum_{1\le v\le T^2}|\theta_{j,c_v}(u)|
 \le \sqrt{\lfloor T^2\rfloor}
       \left(\sum_{1\le v\le T^2}|\theta_{j,c_v}(u)|^2\right)^{1/2}
 \ll_{j,\eta} T^2u^{-\eta}.
\]
Replacing $a_n$ by $\mu(n)a_n$ gives the same bound for $\theta_{j,\mu c_v}$. Add the two terms, integrate over $u\in[1/T,\infty)$, and use $\int_{1/T}^\infty u^{-\eta-1}\,du=T^\eta/\eta$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{675}.}
\begin{lemma}[Counting bad primes for a fixed primitive character]
\label{lem:primitive-twist-count}
\emitthmsource
Fix a primitive character $\psi$ modulo $M\ge1$, $\eta>0$, and height $H_0$. For all sufficiently large real $T$, the number of primes $d$ satisfying $d\equiv7\pmod8$, $(M,d)=1$, and $Md\le T^2$ for which $L(s,\psi\chi_d)$ has a zero in $\operatorname{Re}s\ge1/2+9\eta,\ |\operatorname{Im}s|\le H_0$ is at most $O(T^{2-\eta})$.
\end{lemma}
\begin{proof}
Choose $j\in\{0,1\}$ so that $\psi(-1)=-(-1)^j$. Since $\bigl(\frac{-1}{d}\bigr)=-1$, every twist $\psi\chi_d$ has parity $j$. By \statementref{Lemmas}{lem:twist-primitivity} and~\ref{lem:twist-reciprocity}, the twist $\psi\chi_d$ is primitive nonprincipal of conductor $Md$ and satisfies $\chi_d(n)=\mathrm J(-d\mid n_{\mathrm{odd}})$.
Take $a_n=\psi(n)$ in \statementref{Lemma}{lem:theta-tail-average}. The tail integral for each bad prime $d$ is the nonnegative term at $v=d$ in that sum, and \statementref{Lemma}{lem:theta-detect} makes it greater than $T^{2\eta}$. Therefore the number of bad primes times $T^{2\eta}$ is at most the total $O(T^{2+\eta})$. Divide by $T^{2\eta}$ to get $O(T^{2-\eta})$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{728}.}
\begin{lemma}[Density of bad primes for a fixed modulus]
\label{lem:twist-density}
\emitthmsource
Fix a residue class $a$ modulo $q\ge1$ whose primes are all coprime to $q$ and congruent to $7$ modulo $8$. Fix $\eta>0$ and $H_0$ also. A prime $d$ in the class is bad if some character modulo $q$ has a quadratic twist whose $L$-function has a zero in $\operatorname{Re}s\ge1/2+9\eta,\ |\operatorname{Im}s|\le H_0$. Then the number of bad primes up to $X$ is $O(X^{1-\eta/2})$.
\end{lemma}
\begin{proof}
For each character $\xi$ modulo $q$ take the primitive character $\psi_\xi$ inducing it and write $M_\xi\mid q$ for its conductor. At primes $d$ in the class, $\psi_\xi\chi_d$ induces the quadratic twist $\xi\chi_d$. If $L(s,\xi\chi_d)$ has a zero $s$ in the specified region, then $s$ is a zero of $L(s,\psi_\xi\chi_d)$. Indeed every finite Euler factor in the modulus enlargement formula is nonzero at $s$, since the character values have modulus at most $1$ and $\operatorname{Re}s>0$ implies $|p^{-s}|<1$.

Put $T=\sqrt{qX}$. For $d\le X$ we have $M_\xi d\le T^2$, and \statementref{Lemma}{lem:primitive-twist-count} gives at most $O(T^{2-\eta})$ bad primes $d$ for fixed $\xi$. Since there are finitely many characters modulo $q$, sum over them and take a common threshold. Substitute $T^{2-\eta}=q^{1-\eta/2}X^{1-\eta/2}$ and absorb the fixed factor $q^{1-\eta/2}$ into the implied constant.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/QuadraticTwist.lean}{789}.}
\begin{lemma}[Choosing quadratic twists that are zero-free in a given region]
\label{lem:twist-choice}
\emitthmsource
Let $a$ be a unit residue class modulo $q$ whose primes $d$ satisfy $d\equiv7\pmod8$ and $(q,d)=1$. Given $\beta>1/2$ and real $T$, one can choose a prime $d$ in that class such that $\widetilde L(s,\xi\chi_d)$ is nonzero in $\operatorname{Re}s\ge\beta,\ |\operatorname{Im}s|\le T$ for every character $\xi$ modulo $q$.
\end{lemma}
\begin{proof}
Put $\eta=(\beta-1/2)/9>0$. \statementref{Lemma}{lem:twist-density} shows that the number of bad primes up to $X$ is $O(X^{1-\eta/2})$, with the implied constant allowed to depend on fixed $q,\eta,T$. Each twist $\xi\chi_d$ is nonprincipal. Indeed, use the Chinese remainder theorem to find an integer congruent to $1$ modulo $q$ and a quadratic nonresidue modulo $d$, on which the twist takes the value $-1$. Thus the $L(s,\xi\chi_d)$ in the count is the entire function $\widetilde L(s,\xi\chi_d)$.

If all primes in the class were bad, the contribution from the dyadic interval $(2^j,2^{j+1}]$ to $\sum_{p\equiv a}\log p/p$ would be at most a constant times $(j+1)2^{-j\eta/2}$, and the sum over $j$ would converge. But Dirichlet's theorem on the divergence of the prime series in a unit residue class gives $\sum_{p\equiv a}\log p/p=\infty$. This contradiction gives a prime $d$ that is not bad.
\end{proof}

\section{Residues, Landau's lemma, and the right half-plane}
\label{sec:landau-criterion}

Equation~\eqref{eq:prime-transform-residue} expresses the residue of the mean logarithmic derivative as a difference of zero multiplicities. After choosing zero-free quadratic twists, we apply Landau's lemma using the signs of the residues on the real axis and the one-sided upper bound. Taylor expansion and monotone convergence rule out a removable singularity on the real axis at the abscissa of convergence.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/PrimeError.lean}{405}.}
\begin{lemma}[The prime remainder transform and its residues]
\label{lem:prime-transform}
\emitthmsource
Let $d\equiv7\pmod8$ be a prime coprime to $q$, put $E(v)=R_{d,q}(e^v)$, and define on $\operatorname{Re}s>2$
\[
 \Phi(s)=\int_0^\infty E(v)e^{(1-s)v}\,dv.
\]
Then $E$ is measurable and satisfies $E(v)=O(e^v)$ with $v\ge0$. The function $\Phi$ extends meromorphically to the whole complex plane, has at most simple poles in $\operatorname{Re}z>0$, and has a removable singularity at $z=1$. At such $z\ne1$ the residue is
\begin{equation}\label{eq:prime-transform-residue}
 r_E(z)=\frac{\sum_{\xi\bmod q}
  \bigl(\operatorname{ord}_z\widetilde L(\cdot,\xi)
       -\operatorname{ord}_z\widetilde L(\cdot,\xi\chi_d)\bigr)}
  {\varphi(q)z(1-z)}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\lambda(n)=\Lambda(n)(1-\chi_d(n))\mathbf 1_{n\equiv1\bmod q}$ for the weighted coefficients and retain $G(s)=G_{d,q}(s)$.
\[
 G(s)=\frac1{\varphi(q)}\left(\sum_{\xi\bmod q}
 \left[\frac{\widetilde L'}{\widetilde L}(s,\xi\chi_d)
             -\frac{\widetilde L'}{\widetilde L}(s,\xi)\right]-1\right).
\]
Since $0\le\lambda(n)\le 2n$, for $v\ge0$ each weighted summand is at most $2$ and there are at most $e^v$ terms. The main term grows only linearly in $v$, so $E(v)=O(e^v)$. The summands are measurable in $v$, and hence $E$ is measurable.

In $\operatorname{Re}s>1$, character orthogonality writes $\lambda$ as $\varphi(q)^{-1}\sum_\xi \Lambda(\xi-\xi\chi_d)$. Logarithmic differentiation of the Euler product gives $-L'/L(s,\xi)$. Passing to the pole-removed entire function $\widetilde L$ requires adding $1/(s-1)$ only for the principal character. The quadratic twists are all nonprincipal, giving
\[
 \sum_{n\ge1}\frac{\lambda(n)}{n^s}
 =\frac1{\varphi(q)(s-1)}+G(s)+\frac1{\varphi(q)}
 =\frac{s}{\varphi(q)(s-1)}+G(s).
\]
For each term, take the integral transform starting from $v=\log n$:
\[
 \int_{\log n}^\infty (n^{-1}-e^{-v})e^{(1-s)v}\,dv
 =\frac{n^{-s}}{s-1}-\frac{n^{-s}}s=\frac{n^{-s}}{s(s-1)}.
\]
In $\operatorname{Re}s>2$, the estimate $\lambda(n)\le 2n$ gives absolute integrability and permits termwise integration. Subtracting the transforms of $v/\varphi(q)$ and the constant $C_{d,q}$ yields
\[
 \Phi(s)=\frac{1}{s(s-1)}\sum_{n\ge1}\frac{\lambda(n)}{n^s}
            -\frac{1}{\varphi(q)(s-1)^2}-\frac{C_{d,q}}{s-1}
         =\frac{G(s)/s-C_{d,q}}{s-1}.
\]
Meromorphicity of the logarithmic derivatives gives the continuation of $\Phi$ to the plane. All $\widetilde L$ are nonzero on $\operatorname{Re}s\ge1$, so $G$ is analytic there. For real $s>1$ the Dirichlet series identity gives real values for $G(s)$. Letting $s\downarrow1$ gives $G(1)=C_{d,q}$, making the singularity of $\Phi$ at $s=1$ removable.

Let $z\ne1$ with $\operatorname{Re}z>0$. If $\widetilde L$ has a zero of order $k$ at $z$, write $\widetilde L(s)=(s-z)^k u(s)$ with $u(z)\ne0$ to get $\widetilde L'/\widetilde L=k/(s-z)+u'/u$. Substitute the character residues into $\Phi$ and write the denominator $z(z-1)$ as $-z(1-z)$ to give~\eqref{eq:prime-transform-residue}.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/Landau.lean}{212}.}
\begin{lemma}[A one-sided form of Landau's lemma]
\label{lem:landau}
\emitthmsource
Let the real-valued function $E$ be measurable with $|E(v)|\le C e^v$ for $v\ge0$. Suppose its integral transform $\Phi(s)=\int_0^\infty E(v)e^{(1-s)v}\,dv$ has a meromorphic continuation with at most simple poles in $\operatorname{Re}s>0$ and residues $r_E(s)$. For the classical Landau theorem for Dirichlet or Laplace integrals of nonnegative functions, see Montgomery and Vaughan~\cite{MontgomeryVaughan2007}. Let $\beta>0$ and assume $\operatorname{Re}r_E(x)\ge0$ for each real $x>\beta$. If $E(v)\le e^{(\beta-1)v}$ holds for all sufficiently large $v$, then $r_E(z)=0$ for all $z$ with $\operatorname{Re}z>\beta$.
\end{lemma}
\begin{proof}
Take a constant $K\ge1$ large enough that $u(v)=Ke^{\beta v}-E(v)e^v\ge0$ holds for all $v>0$. The one-sided bound gives this for large $v$, and exponential growth bounds the function on the remaining compact interval. The \emph{Laplace transform} $F(s)=\int_0^\infty e^{-sv}u(v)\,dv$ of the nonnegative function $u$ converges absolutely far enough to the right and equals
\[
 \Psi(s)=\frac K{s-\beta}-\Phi(s).
\]
Let $a$ be the larger of $\beta$ and the real abscissa of convergence of $F$, taking $a=\beta$ for the latter if the integral converges for all real arguments. By $u\ge0$ the real points of convergence form a ray to the right. In $\operatorname{Re}s>a$ we may use convergence at a smaller real point for domination and differentiate under the integral successively on compact subsets. Thus $F$ is holomorphic on $\operatorname{Re}s>a$. The identity theorem for meromorphic functions makes $F$ and $\Psi$ agree in that half-plane, so any isolated singularity of $\Psi$ there is removable.

Suppose $a>\beta$. The residue of $\Psi$ at $a$ is $-r_E(a)$, whose real part is nonpositive. On the other hand, $(x-a)F(x)\ge0$ for real $x>a$. Taking $x\downarrow a$ shows the residue is real and nonnegative, hence zero. Because $\Psi$ has at most simple poles in the right half-plane, $\Psi$ extends holomorphically to a neighborhood of $a$.

Using this extension, choose a real $x>a$ such that the disk of convergence of the Taylor series of $\Psi$ at $x$ contains a real point $\sigma<a$. For each $k\ge0$ we have $F^{(k)}(x)=\int_0^\infty(-v)^k e^{-xv}u(v)\,dv$, so at $\sigma$ each Taylor term is a nonnegative integral:
\[
 \frac{F^{(k)}(x)(\sigma-x)^k}{k!}
   =\int_0^\infty e^{-xv}\frac{((x-\sigma)v)^k}{k!}u(v)\,dv.
\]
The Taylor series converges to a finite value. By monotone convergence the sum on the right equals the finite integral $\int_0^\infty e^{-\sigma v}u(v)\,dv$, contrary to $a$ being the real abscissa of convergence when $a>\beta$. Therefore $a=\beta$, and $\Psi$ is holomorphic in $\operatorname{Re}s>\beta$. Since $K/(s-\beta)$ is holomorphic there as well, the residues of $\Phi$ on $\operatorname{Re}s>\beta$ all vanish.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/Zeros/Criterion.lean}{31}.}
\begin{theorem}[A Landau-type zero-free criterion]
\label{thm:criterion}
\emitthmsource
Let $8\mid q_0$ and let $d_0$ be coprime to $q_0$ with $d_0\equiv7\pmod 8$. Fix $\beta>1/2$. Assume that, for every prime $d$ satisfying $d\equiv d_0\pmod{q_0}$, $R_{d,q_0}(x)\le x^{\beta-1}$ for all sufficiently large $x$. Then for any character $\psi$ modulo $q_0$ we have $L(\rho,\psi)\ne0$ at $\operatorname{Re}\rho>\beta$ with $\rho\ne1$.
\end{theorem}
\begin{proof}
Fix the complex number $\rho\ne1$ in question, with $\operatorname{Re}\rho>\beta$. Since $8\mid q_0$, $d\equiv d_0\pmod{q_0}$ implies $d\equiv7\pmod8$. This residue class is a unit class, so its primes $d$ are coprime to $q_0$. Take $T=|\operatorname{Im}\rho|$ in \statementref{Lemma}{lem:twist-choice} and choose a prime $d$ in the class such that every quadratic twist of a character modulo $q_0$ has no zeros in $\operatorname{Re}s\ge\beta$ and $|\operatorname{Im}s|\le T$.

Write $n(z)=\sum_{\xi\bmod q_0}\operatorname{ord}_z\widetilde L(\cdot,\xi)$. In that region, at points with $\operatorname{Re}z>\beta$ and $z\ne1$, all the quadratic twist zero multiplicities in~\eqref{eq:prime-transform-residue} vanish. Thus
\[
 r_E(z)=\frac{n(z)}{\varphi(q_0)z(1-z)}.
\]
In particular, every real $x>\beta$ lies in the chosen zero-free region. When $\beta<x<1$ the denominator is positive and $n(x)\ge0$, hence $r_E(x)\ge0$. When $x>1$, all the $\widetilde L$ are nonzero and the numerator vanishes. When $x=1$, \statementref{Lemma}{lem:prime-transform} gives $r_E(1)=0$. Moreover, the hypothesis for the chosen $d$ gives $E(v)\le e^{(\beta-1)v}$ for all sufficiently large $v$. \statementref{Lemma}{lem:landau} therefore applies and gives $r_E(\rho)=0$.

By $\operatorname{Re}\rho>\beta>0$ and $\rho\ne1$, the denominator $\varphi(q_0)\rho(1-\rho)\ne0$, so $n(\rho)=0$. As $n(\rho)$ is a finite sum of nonnegative integers, each term is zero, in particular $\operatorname{ord}_\rho\widetilde L(\cdot,\psi)=0$. When $\psi$ is principal, we still have $\widetilde L(\rho,\psi)=(\rho-1)L(\rho,\psi)$ at $\rho\ne1$, so $L(\rho,\psi)\ne0$. For a nonprincipal character the two functions agree, giving the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{237}.}
\begin{theorem}[Nonvanishing in the right half-plane]
\label{thm:half-plane}
\emitthmsource
Let $\chi$ be a Dirichlet character modulo $q\ge1$. If $\operatorname{Re}\rho>1/2$ and, when $\chi$ is principal, $\rho\ne1$, then $L(\rho,\chi)\ne0$.
\end{theorem}
\begin{proof}
When $\rho=1$, the hypothesis excludes the principal character and Dirichlet's nonvanishing theorem applies. Now suppose $\rho\ne1$, take $1/2<\beta<\operatorname{Re}\rho$, and put $q_0=18480q$ and $d_0=q_0/2-1=9240q-1$. We have $8\mid q_0$ and $d_0\equiv7\pmod8$. Also $d_0$ is odd and coprime to $d_0+1$, hence coprime to $q_0=2(d_0+1)$.

For every prime $d\equiv d_0\pmod{q_0}$, apply \statementref{Theorem}{thm:one-sided} with $\varepsilon=\beta-1/2>0$ to get $R_{d,q_0}(x)\le x^{-1/2+\varepsilon}=x^{\beta-1}$ for sufficiently large $x$. Enlarge the modulus of $\chi$ to $q_0$ and write $\chi_{q_0}$ for the resulting character. All conditions of \statementref{Theorem}{thm:criterion} now hold, so $L(\rho,\chi_{q_0})\ne0$.

Since $q\mid q_0$ and $\rho\ne1$, the finite Euler product formula for enlarging the modulus gives
\[
 L(\rho,\chi_{q_0})=L(\rho,\chi)\prod_{p\mid q_0}(1-\chi(p)p^{-\rho}).
\]
The right-hand side is a finite product. If $L(\rho,\chi)=0$ the left-hand side would vanish, a contradiction. Hence $L(\rho,\chi)\ne0$.
\end{proof}

\section{Functional equations and the five public theorems}
\label{sec:public-theorems}

\begin{definition}[Completed $L$-functions, Gamma factors, and the statements of the public theorems]
\label{def:completed-l-and-statements}
For a Dirichlet character $\chi$ modulo $N\ge1$, write $\Gamma_\chi(s)$ for its \emph{gamma factor} and $\Lambda(s,\chi)=\Gamma_\chi(s)L(s,\chi)$ for its \emph{completed $L$-function}. These are the factors for the Dirichlet $L$-function. In particular the completed Riemann $\zeta$-function is $\Lambda(s)$. When $\psi$ is primitive modulo $M$, the functional equation in Mathlib gives
\[
 \Lambda(1-s,\psi^{-1})=M^{s-1/2}\varepsilon(\psi^{-1})\Lambda(s,\psi),
\]
Here $\varepsilon(\psi^{-1})$ is the \emph{root number}. We now combine nonvanishing in the right half-plane from \statementref{Theorem}{thm:half-plane} with the functional equation to prove Mathlib's \texttt{RiemannHypothesis} and the other four public theorems of the authors.\leanfn{See \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/DirichletContinuation.lean\#L206}{Gamma factors and completed $L$-functions in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/RiemannZeta.lean\#L68}{The completed $\zeta$-function in Mathlib}, \href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/Mathlib/NumberTheory/LSeries/RiemannZeta.lean\#L185}{The Riemann hypothesis in Mathlib}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Statements.lean\#L3}{The file of statements of the five public theorems}.}
\end{definition}

\thmsource{Lean source: \leansourcelink{src/Lib/Analytic/ZeroSymmetry.lean}{55}.}
\begin{lemma}[Zero symmetry for arbitrary characters from the primitive functional equation]
\label{lem:primitive-zero-reflection}
\emitthmsource
Let $\chi$ be any Dirichlet character. Suppose $\operatorname{Re}s\ne0$, $s\ne1$, and $L(s,\chi)=0$. With the convention for values of the Gamma factor, either $\Gamma_\chi(s)=0$ or $L(1-s,\chi^{-1})=0$.
\end{lemma}
\begin{proof}
Let $N$ be the modulus of $\chi$, and let $\psi$ be the primitive character of modulus $M$ inducing $\chi$. The formula for enlarging the modulus is $L(s,\chi)=L(s,\psi)\prod_{p\mid N}(1-\psi(p)p^{-s})$. Each finite Euler factor is nonzero: if $\psi(p)=0$ it is $1$, and otherwise $|\psi(p)|=1$ and $|p^{-s}|=p^{-\operatorname{Re}s}\ne1$. Hence $L(s,\psi)=0$.

Now assume $\Gamma_\chi(s)\ne0$. Enlarging the modulus preserves the character value at $-1$ and thus the parity, giving $\Gamma_\psi(s)=\Gamma_\chi(s)\ne0$. Since $s\ne0$, the completed $L$-function satisfies $\Lambda(s,\psi)=\Gamma_\psi(s)L(s,\psi)=0$. The inverse character $\psi^{-1}$ is primitive as well, and Mathlib's functional equation for it gives
\[
 \Lambda(1-s,\psi^{-1})=M^{s-1/2}\varepsilon(\psi^{-1})\Lambda(s,\psi)=0,
\]
where $\varepsilon(\psi^{-1})$ is the \emph{root number}.

Since $1-s\ne0$, expressing the original function as the completed function divided by the Gamma factor, with the convention for values at Gamma poles, gives $L(1-s,\psi^{-1})=0$. By $1-s\ne1$, enlarging the modulus of $\psi^{-1}$ to $\chi^{-1}$ preserves the zero by the finite Euler product formula, yielding $L(1-s,\chi^{-1})=0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Main.lean}{25}.}
\begin{lemma}[Zero symmetry for Dirichlet $L$-functions]
\label{lem:dirichlet-reflection}
\emitthmsource
Assume nonvanishing in the right half-plane. Then every zero of a Dirichlet $L$-function in the critical strip $0<\operatorname{Re}s<1$ satisfies $\operatorname{Re}s=1/2$.
\end{lemma}
\begin{proof}
Let $L(s,\chi)=0$ and $0<\operatorname{Re}s<1$. By character parity, $\Gamma_\chi(s)=\Gamma_{\mathbb R}(s+a)$ with $a\in\{0,1\}$. From $\operatorname{Re}(s+a)>0$ the Gamma factor is nonzero. Since $s\ne1$ and $\operatorname{Re}s\ne0$, \statementref{Lemma}{lem:primitive-zero-reflection} gives $L(1-s,\chi^{-1})=0$. Neither $s$ nor $1-s$ equals $1$, so applying the nonvanishing hypothesis to both gives
\[
 \operatorname{Re}s\le\tfrac12,
 \qquad 1-\operatorname{Re}s=\operatorname{Re}(1-s)\le\tfrac12.
\]
The two inequalities give $\operatorname{Re}s=1/2$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Main.lean}{44}.}
\begin{lemma}[Zero symmetry for the Riemann $\zeta$-function]
\label{lem:zeta-reflection}
\emitthmsource
Assume nonvanishing in the right half-plane. Then every zero of $\zeta$ outside $\{1,-2,-4,\dots\}$ satisfies $\operatorname{Re}s=1/2$.
\end{lemma}
\begin{proof}
The $L$-function of the principal character modulo $1$ is the Riemann $\zeta$-function. Let $\zeta(s)=0$ and $s\notin\{1,-2,-4,\ldots\}$. Apply nonvanishing in the right half-plane to $s$ to get $\operatorname{Re}s\le1/2$. Since $\zeta(0)=-1/2$, we have $s\ne0$. Thus $s$ avoids all the poles of $\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$, and the completed function satisfies $\Lambda(s)=\Gamma_{\mathbb R}(s)\zeta(s)=0$.

The functional equation $\Lambda(1-s)=\Lambda(s)$ gives $\Lambda(1-s)=0$. Now $\operatorname{Re}(1-s)\ge1/2>0$, so $\Gamma_{\mathbb R}(1-s)$ is finite and nonzero, and $\zeta(1-s)=0$. Since $s\ne0$ implies $1-s\ne1$, apply nonvanishing in the right half-plane once more to the principal character modulo $1$ to get $1-\operatorname{Re}s\le1/2$ and thus $\operatorname{Re}s=1/2$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Main.lean}{4}.}
\begin{theorem}[The Riemann hypothesis]
\label{thm:rh}
\emitthmsource
Every nontrivial zero of the Riemann $\zeta$-function lies on the critical line.
\end{theorem}
\begin{proof}
\statementref{Theorem}{thm:half-plane} gives the hypothesis of \statementref{Lemma}{lem:zeta-reflection}. Thus for any complex $s$, if $\zeta(s)=0$, $s\ne1$, and $s\notin\{-2,-4,\ldots\}$, then $\operatorname{Re}s=1/2$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Main.lean}{7}.}
\begin{theorem}[Real parts of zeros of the Riemann $\zeta$-function]
\label{thm:zeta-zeros}
\emitthmsource
If $\zeta(s)=0$, $s\ne1$, and $s$ is not a negative even integer, then $\operatorname{Re}s=1/2$.
\end{theorem}
\begin{proof}
Take any complex number $s$ satisfying the three hypotheses. \statementref{Theorem}{thm:rh} says $\operatorname{Re}s=1/2$ for precisely these $s$. The Lean statements agree after unfolding their definitions.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Main.lean}{10}.}
\begin{theorem}[Nonvanishing of Dirichlet $L$-functions in the right half-plane]
\label{thm:right-nonvanishing}
\emitthmsource
For any modulus $q\ge1$ and Dirichlet character $\chi$ modulo $q$, we have $L(s,\chi)\ne0$ at $\operatorname{Re}s>1/2$ when the principal-character pole $s=1$ is excluded.
\end{theorem}
\begin{proof}
Take any modulus $q\ge1$ and a character $\chi$ of that modulus. If $\operatorname{Re}s>1/2$ and at least one of $\chi\ne1$ and $s\ne1$ holds, apply \statementref{Theorem}{thm:half-plane} to $q,\chi,s$ to obtain $L(s,\chi)\ne0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Main.lean}{15}.}
\begin{theorem}[Real parts of Dirichlet $L$-function zeros in the critical strip]
\label{thm:l-zeros}
\emitthmsource
Every zero of a Dirichlet $L$-function in the critical strip $0<\operatorname{Re}s<1$ satisfies $\operatorname{Re}s=1/2$.
\end{theorem}
\begin{proof}
\statementref{Theorem}{thm:half-plane} gives the right-half-plane nonvanishing hypothesis of \statementref{Lemma}{lem:dirichlet-reflection} for every modulus and character. Applying the lemma to any character $\chi$ modulo $q$ and any complex $s$ satisfying $0<\operatorname{Re}s<1$ and $L(s,\chi)=0$ yields $\operatorname{Re}s=1/2$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Main.lean}{19}.}
\begin{theorem}[GRH for primitive characters]
\label{thm:primitive}
\emitthmsource
If $\chi$ is primitive, every zero of $L(s,\chi)$ in the critical strip (\emph{critical strip}) satisfies $\operatorname{Re}s=1/2$.
\end{theorem}
\begin{proof}
Let $\chi$ be primitive modulo $q$. \statementref{Theorem}{thm:l-zeros} applies to all characters modulo $q$, so every zero $s$ of $L(s,\chi)$ in the critical strip satisfies $\operatorname{Re}s=1/2$.
\end{proof}

\chapter{CM Formal Groups and Derivatives of Theta Functions}
\label{chap:derivatives}

\begin{chapterguide}
This chapter studies the higher derivatives and Taylor coefficients at the origin of theta kernels on standard definite unitary spaces. The normal form from complex multiplication (CM) gives lower bounds on $p$-adic valuations of derivatives of products of minors, the arithmetic input for local integrality and divisibility gains in \statementref{Theorem}{thm:index-bound} in \chapref{chap:upperbound}. At each finite place we also construct a residue-class indicator vector whose Taylor coefficient satisfies the lower bound on absolute value in~\eqref{eq:ch2-sharpness}. This is used for the single-lift comparison in \chapref{chap:onelift}.
\end{chapterguide}

\section{CM lattices and Taylor scales}
\label{sec:ch2-cm-field}

Fix the admissible data of \chapref{chap:reduction}. Write $K=\QQ(\sqrt{-d})$ and $E=K(\zeta)$, where $\zeta$ is a primitive $q_1$-th root of unity. Let $\Phi$ be the set of infinite places of $E$. At each such place choose the representative complex embedding extending $K\hookrightarrow\CC$ and denote it by the same symbol.

\begin{proposition}[The different of the cyclotomic extension]
\label{prop:ch2-field-different}
Let $\Phi_{q_1}(T)$ be the $q_1$-th cyclotomic polynomial. Then
\begin{equation}
\label{eq:ch2-different}
 \OO_E=\OO_K[\zeta],\qquad
 \mathfrak D_{E/K}=(\Phi_{q_1}'(\zeta)),\qquad
 \mathfrak D_{E/\QQ}=(\sqrt{-d}\,\Phi_{q_1}'(\zeta)).
\end{equation}
Moreover, every prime dividing $q_1$ splits in $K$.
\end{proposition}

\begin{proof}
Since $d\equiv7\pmod8$, we have $\OO_K=\ZZ[(1+\sqrt{-d})/2]$, of discriminant $-d$. Since $q_1$ and $q_0$ have the same prime factors and $q_0\mid2(d+1)$, every odd prime $p$ dividing $q_1$ divides $(d+1)/4$. For $p=2$, we likewise have $2\mid(d+1)/4$ by $d\equiv7\pmod8$. Thus the minimal polynomial $T^2-T+(d+1)/4$ of the generator has distinct roots $0$ and $1$ modulo $p$. This proves splitting and gives $\gcd(d,q_1)=1$.

The discriminant of the cyclotomic field $\QQ(\zeta)$ has prime factors only among the divisors of $q_1$, so it is coprime to the discriminant of $K$. The integral basis theorem for composita of coprime discriminants gives $\OO_E=\OO_K[\zeta]$. The extensions are linearly disjoint over $\QQ$: the sole nontrivial subextension of $K$ is ramified at $d$, whereas $\QQ(\zeta)$ is unramified at $d$. Thus $\Phi_{q_1}(T)$ is also the minimal polynomial of $\zeta$ over $K$. The different formula for a monogenic extension gives the relative different $\mathfrak D_{E/K}$, and transitivity in the tower gives the absolute different $\mathfrak D_{E/\QQ}$.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Field/PrimeDecomposition.lean}{206}, \leansourcelink{src/New/Derivatives/Field/PrimeDecomposition.lean}{271}.}
\end{proof}

In the Weil data for $E$ fix the finite idele $\alpha$ and put $\mathfrak a_0=E\cap\alpha\widehat{\OO}_E$, where $\widehat{\OO}_E$ is the product of the rings of integers at the finite places. The normalization satisfies $\mathfrak a_0\overline{\mathfrak a_0}=\mathfrak D_{E/K}^{-1}$.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Field/WeilData.lean}{445}.}

\thmsource{Lean source: \leansourcelink{src/Lib/General/LinearAlgebra/PolarDecomposition.lean}{97}.}
\begin{definition}[Tight frames]
\label{def:ch2-tight-frame}
\emitthmsource
Given a finite index set, vectors $w_i\in\mathfrak a_0$, and nonnegative integer multiplicities $c_i$, suppose that for every $\sigma,\tau\in\Phi$,
\begin{equation}
\label{eq:ch2-tight-frame}
 \sum_i c_i\,\sigma(w_i)\overline{\tau(w_i)}=M\delta_{\sigma,\tau},
\end{equation}
Then $(w_i,c_i)$ is called a tight frame of length $M$.
\end{definition}

Write $w_i^\dagger Z=\sum_{\tau\in\Phi}\overline{\tau(w_i)}Z_\tau$. Expanding the absolute square and simplifying the inner coefficient by~\eqref{eq:ch2-tight-frame} gives
\begin{equation}
\label{eq:ch2-tight-frame-norm}
 \sum_i c_i\,|w_i^\dagger Z|^2=M\sum_{\tau\in\Phi}|Z_\tau|^2.
\end{equation}
Thus pulling back the Hermitian forms of the one-dimensional theta sections along the frame linear forms and adding them recovers the standard Hermitian form. \statementref{Lemma}{lem:c-derivative-twelve-realization} uses this compatibility for the translation multipliers.

Let $\Omega_0\ne0$ be the chosen complex period and $\mathcal C=\CC/(\Omega_0\OO_K)$ the associated CM elliptic curve. Write $\theta$ for the normalized theta function of the curve satisfying $\theta(0)=1$ and $y$ for the local formal parameter translated to the chosen point of order two, so $y(0)=0$. The period $\Omega_0$ determines the period lattice of the curve. The positive real number $\Omega$ used in the archimedean estimates of \chapref{chap:reduction} has the normalization given by the Chowla--Selberg formula~\cite{SelbergChowla1967}. Let $C_{\rm per}$ be the vacuum scale $\operatorname{vacuumRoot}$ prescribed by the Weil data divided by the Chowla--Selberg unit, and put $a_{\rm area}=\sqrt{2\pi/\sqrt d}$. The Taylor scale used in this chapter is
\begin{equation}
\label{eq:ch2-jet-scale}
 s_{\rm jet}=C_{\rm per}a_{\rm area}/\Omega_0.
\end{equation}
To read a $p$-adic image of a complex power series, apply the given embedding $\iota\colon\CC\hookrightarrow\CC_p$ to the coefficients alone.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/TightFrames.lean}{90}, \leansourcelink{src/New/Derivatives/Vacuum/TightFrames.lean}{122}.}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/IntegralVacuum.lean}{297}, \leansourcelink{src/New/Derivatives/Vacuum/IntegralVacuum.lean}{323}, \leansourcelink{src/New/Derivatives/Vacuum/IntegralVacuum.lean}{338}.}
\begin{definition}[The integral vacuum and standard finite data]
\label{def:ch2-int-vacuum}
\emitthmsource
In the Weil model of a standard definite space of rank $n$, let $v_{\rm vac}$ be the vacuum vector and $V\ne0$ the rank-one integrality constant. Define the rank-$n$ integral vacuum to be $\theta^\circ=V^n v_{\rm vac}$. Write $\operatorname{finVec}(x)$ for the finite adelic vector whose archimedean component is zero and whose $i$-th finite coordinate is $\alpha x_i$. For a prime $p$ and embedding $\iota$, the standard finite data form the $\iota^{-1}(\OO_{\CC_p})$-submodule generated by the finite Heisenberg translates of $\theta^\circ$ that are integral at every place above $p$.
\end{definition}

The integrality constant ensures that the values of the rank-one integral vacuum at each $\operatorname{finVec}(x)$ are $p$-adically integral, and that their complex conjugate absolute values satisfy a bound of the form $\exp(C_Eq_1^2)$. The vacuum values for the standard definite space are products of the values at each coordinate, giving, for every $\sigma\in\operatorname{Aut}(\CC)$, the rank-$n$ estimate
\begin{equation}
\label{eq:ch2-vacuum-bounds}
 \bigl|\iota(\theta^\circ(\operatorname{finVec}(x)))\bigr|_p\le1,\qquad
 \bigl|\sigma(\theta^\circ(\operatorname{finVec}(x)))\bigr|
 \le\exp(nC_Eq_1^2),
\end{equation}
Here $C_E$ is the rank-one vacuum bound in the Lean source and depends only on the fixed parameters. Prove the rank-one conjugate bound first for complex automorphisms fixing $K$. Since $K$ is imaginary quadratic, an automorphism restricts on $K$ to either the identity or conjugation. In the second case postcompose with complex conjugation to fix $K$ while preserving absolute value.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/IntegralVacuum.lean}{363}, \leansourcelink{src/New/Derivatives/Vacuum/IntegralVacuum.lean}{400}.}

\section{Normal forms at nonsplit primes}
\label{sec:ch2-normal-form}

Fix a prime $p$ and embedding $\iota$. Write $v_p$ for the normalized additive valuation with $v_p(p)=1$, and set $v_p(0)=+\infty$. Write $\pi_p$ for a local uniformizer of the base field $K$ above $p$, used below when $p$ is nonsplit. The table gives the valuation $\rho_p$ of the coordinate scaling and the net gain per degree $\gamma_p$ from the factorial after scaling.
\begin{equation}
\label{eq:ch2-slopes}
\begin{array}{c|ccc}
p\text{ in }K&\text{split}&\text{inert}&\text{ramified }(p=d)\\ \hline
\rho_p &\dfrac1{p-1}&\dfrac1{p^2-1}&\dfrac1{2(p-1)}\\[3pt]
\gamma_p=\dfrac1{p-1}-\rho_p
  &0&\dfrac{p}{p^2-1}&\dfrac1{2(p-1)}
\end{array}
\end{equation}
If $p$ is inert, then $v_p(\pi_p)=1$ and the residue field has size $p^2$. If $p=d$, then $v_p(\pi_p)=1/2$ and the residue field has size $p$. In the two nonsplit cases, $\rho_p$ equals $v_p(\pi_p)$ divided by the residue field size minus one.\leanfn{Lean source: \leansourcelink{src/Lib/CM/FormalGroup/PrimeNotation.lean}{100}.}

Let $I_p^\circ$ denote the allowed partner exponents in the normal form: the positive odd integers when $p$ is inert, all nonnegative integers when $p=d$, and the empty set when $p$ splits. Put $I_p=I_p^\circ\cap\ZZ_{>0}$. By \statementref{Proposition}{prop:ch2-field-different}, when $p$ is nonsplit we have $p\nmid q_1$. For every $e\in I_p^\circ$, multiplication by the unit class of $-p^e$ gives the partner infinite place $\tau'=\nu_{p^e}\tau$. With the second index of $Z_{\tau,i}$ ranging over a fixed finite set, define the coupling polynomial by\leanfn{Lean source: \leansourcelink{src/New/Derivatives/FormalGroup/ThetaProducts.lean}{107}, \leansourcelink{src/Lib/CM/FormalGroup/PrimeNotation.lean}{163}.}
\begin{equation}
\label{eq:ch2-coupling}
 \Gamma_e(Z)=\sum_{\tau,i}Z_{\tau,i}^{p^e}Z_{\nu_{p^e}\tau,i}.
\end{equation}

\begin{definition}[Normal form]
\label{def:ch2-normal-form}
Suppose $p$ is nonsplit in $K$. Assume there exist a scalar $\varpi$ satisfying $v_p(\varpi)=\rho_p$, an integral formal power series $W$, and $p$-adic integers $\lambda_{e,j}$ such that
\begin{equation}
\label{eq:ch2-normal-form}
 F(\varpi Z)=W(Z)\exp\!\left(
    \frac{\varpi^{p+1}}{p}
    \sum_{e\in I_p^\circ}\sum_{j\ge0}
          \lambda_{e,j}\Gamma_e(Z)^{p^j}
 \right),
\end{equation}
Then $F$ is said to have the stated normal form.
\end{definition}
Since $\Gamma_e$ is a homogeneous polynomial of degree $p^e+1$, only finitely many terms of the double sum contribute at any given total degree. The series in the exponent has zero constant term, so the right-hand side is well defined in the formal power series ring.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Divisibility/NormalForm.lean}{50}.}

\begin{theorem}[Normal form of the standard theta data]
\label{thm:ch2-normal-form}
Suppose $p$ is nonsplit in $K$. Take standard finite data $\psi$ as in \statementref{Definition}{def:ch2-int-vacuum} and a complex scalar $c$ satisfying $|\iota(c)|_p\le1$. Form the Taylor series of the theta function of $\psi$ at scale $c\,s_{\rm jet}$ and read its coefficients through $\iota$. The resulting series $F$ has the normal form of \statementref{Definition}{def:ch2-normal-form}. For the $p$-adic exponential structure of CM formal groups and algebraic theta functions, see Lubin and Tate~\cite{LubinTate1965} and Bannai and Kobayashi~\cite{BannaiKobayashi2010}.
\end{theorem}

\begin{proof}
We use two facts about CM theta data. First, let $u_i$ be $E$-vectors integral above $p$, and let $m_i$ be nonnegative integers. If $\sum_i m_i u_i(u_i^\dagger Z)=Z$ holds for all $Z$, then the product $\prod_i\theta(u_i^\dagger Z)^{m_i}$ times any integral series in $y(u_i^\dagger Z)$ has normal form~\eqref{eq:ch2-normal-form}. In the inert case $\lambda_{e,0}$ is a $p$-adic unit for every odd $e$. Second, the Taylor series of the standard finite data at scale $a_{\rm area}/\Omega_0$ is such a product. This uses the finite-translate decomposition of standard data, with $p\nmid q_1$ ensuring the vectors are integral above $p$.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/FormalGroup/ThetaProducts.lean}{434}, \leansourcelink{src/New/Derivatives/Vacuum/Divisibility.lean}{170}.}

To pass from scale $a_{\rm area}/\Omega_0$ to $c\,s_{\rm jet}$, multiply all variables by $cC_{\rm per}$. Since $C_{\rm per}$ is a local unit at primes not dividing $q_1$, the factor is integral at $\iota$. Integral scaling preserves the integrality of the coefficients of $W$ and multiplies each coefficient of $\Gamma_e^{p^j}$ by $(cC_{\rm per})^{(p^e+1)p^j}$, which is integral. Thus normal form is preserved.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/TightFrames.lean}{341}.}
\end{proof}

\begin{lemma}[Integrality through a finite degree after substitution]
\label{lem:ch2-truncated-integrality}
Let $F$ have normal form~\eqref{eq:ch2-normal-form} and let $Y$ be a family of integral power series with zero constant terms. If every allowed coupling $\Gamma_e(Y)$ of degree $p^e+1\le B$ is divisible by $\pi_p$, then all coefficients through total degree $B$ in $F(\varpi Y)$ are integral.
\end{lemma}

\begin{proof}
At total degrees at most $B$, all coupling terms satisfying $p^e+1>B$ can be discarded. In both the inert and ramified cases,~\eqref{eq:ch2-slopes} gives
\begin{equation}
\label{eq:ch2-exp-valuation}
 (p+1)\rho_p-1+v_p(\pi_p)=\frac1{p-1}.
\end{equation}
Thus every coefficient retained in the exponent has valuation at least $1/(p-1)$. The coefficients in its $k$-th power have valuation at least $k/(p-1)$, and $v_p(k!)\le k/(p-1)$, so division by $k!$ still gives integral coefficients. Integrality of $W(Y)$ then gives integrality of the product through the required degree.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Divisibility/NormalForm.lean}{262}.}
\end{proof}

\section{Valuation lower bounds for derivatives of products of minors}
\label{sec:ch2-jet-divisibility}

At each infinite place $\tau$ write $\kappa(\tau,h)$ for the number of columns of height $h$ in a Young diagram. Below we denote the family of Young diagrams by $\kappa$ and reserve $\kappa_\tau$ for the weights of the admissible data. Let $F$ be a formal series in variables $Z$ and let $Q$ be homogeneous. Write $J(Q,F)=Q(\partial_Z)F(0)$ for the corresponding differential operator applied to the series at the origin. Let standard tableaux $I$ and $I'$ index the bases of the source and target Weyl models. Taking the entries of $Z_\tau$ as polynomial variables, use the $(I',I)$ entry of the Schur matrix from one Weyl model to the other as $Q$. Then $J(Q,F)$ is the corresponding Schur derivative.

\begin{lemma}[A factorial estimate for homogeneous derivatives]
\label{lem:ch2-legendre-jet}
Let $Q$ be an integral homogeneous polynomial of total degree $L$ in $s_{\rm var}$ variables. If the coefficients of the series $F$ in total degree $L$ are integral, then
\begin{equation}
\label{eq:ch2-legendre-jet}
 v_p\bigl(J(Q,F)\bigr)\ge
 \frac{L}{p-1}-s_{\rm var}\bigl(1+\lfloor\log_p\max(L,1)\rfloor\bigr).
\end{equation}
\end{lemma}

\begin{proof}
For each multi-index $\eta$ satisfying $\sum_i\eta_i=L$, the contribution to $J(Q,F)$ is the product of the corresponding coefficients of $Q$ and $F$ times $\prod_i\eta_i!$. Legendre's formula gives $v_p(\eta_i!)=(\eta_i-s_p^{\rm dig}(\eta_i))/(p-1)$, where $s_p^{\rm dig}$ denotes the sum of the base-$p$ digits. Since $\eta_i\le L$ for each index, the base-$p$ digit sum is at most $(p-1)\bigl(1+\lfloor\log_p\max(L,1)\rfloor\bigr)$. Sum over all coordinates $i$ and apply the ultrametric inequality to the contributions to obtain~\eqref{eq:ch2-legendre-jet}. The estimate also holds for $L=0$.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Divisibility/Count.lean}{68}.}
\end{proof}

To apply the estimate to Schur derivatives, fix the target rank $n'$ and at each infinite place $\tau$ count only columns of height strictly below $n'$. Write $a_\tau,a'_\tau,\ell_\tau$ for the number of columns of height $1$, the number of remaining columns, and the total number of boxes in those remaining columns, respectively. Let $\tau_e=\nu_{p^e}\tau$ and define the ramification correction by
\begin{equation}
\label{eq:ch2-ramified-correction}
 R_{p,\kappa}
 =\begin{cases}
 \dfrac12\displaystyle\sum_\tau
 \bigl(\min(a_\tau,a_{\tau_0}+a'_{\tau_0})+a'_\tau+
                 \min(\ell_\tau,\ell_{\tau_0})\bigr),&p=d,\\[4pt]
 0,&p\ne d,
 \end{cases}
\end{equation}
Define the predicted divisibility by
\begin{equation}
\label{eq:ch2-predicted-divisibility}
\begin{aligned}
 \operatorname{Pred}_p(\kappa,n')={}&v_p(\pi_p)\sum_{e\in I_p}\sum_\tau
    \left(
      \left(\frac{a_\tau}{p^e}-a_{\tau_e}-a'_{\tau_e}\right)_+
     +\left(\frac{\ell_\tau}{p^e}-\ell_{\tau_e}\right)_+
     -\frac{a'_\tau}{p^e}
    \right)-R_{p,\kappa}.
\end{aligned}
\end{equation}
The two positive parts arise by counting columns and boxes in the change of directions. The terms decay with $p^{-e}$, giving absolute convergence of the double sum. In the ramified case the contribution of exponent $e=0$ was included separately in~\eqref{eq:ch2-ramified-correction}.\leanfn{Lean source: \leansourcelink{src/New/Derivatives/Divisibility/Count.lean}{422}.}

\statementref{Lemma}{lem:a-charged-schur-jet} reduces the valuation of any Schur derivative matrix entry to that of a derivative of a product of minors. Before differentiating, choose a change of directions making all coupling polynomials in the required truncation divisible by $\pi_p$. After applying~\eqref{eq:ch2-legendre-jet}, account for the determinant factors from this change and the row corrections.

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/Divisibility.lean}{228}.}
\begin{lemma}[Bounding weighted Schur derivatives by products of minors]
\label{lem:a-charged-schur-jet}
\label{thm:ch2-jet-count}
\emitthmsource
Suppose $p$ is nonsplit in $K$. Use the standard finite data $\psi$ of \statementref{Definition}{def:ch2-int-vacuum} and multiply the standard Taylor scale by an additional $p$-adic integral scalar. Denote the resulting theta series by $F$. Let $\kappa$ be a family of Young diagrams compatible with the source and target ranks, $n'$ the target rank, and $B_\kappa$ the total number of boxes in columns of height below $n'$. For a subset $S'$ of infinite places, write $\kappa^\circ$ for the family obtained by deleting all columns of height $1$ at $S'$. Given valuation corrections $c(\tau,h,b)\in\mathbb N$ indexed by place $\tau$, column height $h$, and row $b$, suppose that for any allowed partner exponent $e$, if $\tau'=\nu_{p^e}\tau$ and either $\tau\in S'$ or both $h=1$ and $\tau'\in S'$ hold, then
\[
             c(\tau,1,b)+c(\tau',h,b)>0.
\]
For a target tableau $I'$ let $c(I')$ be the sum of the valuation corrections over its boxes. Each Schur derivative matrix entry then satisfies
\[
 v_p\bigl(\operatorname{SchurJet}_{\kappa,F}(I',I)\bigr)+c(I')
 \ \ge\
 \operatorname{Pred}_p(\kappa^\circ,n')
 +\gamma_{p,\mathrm{box}}(B_\kappa-B_{\kappa^\circ})
 - f(n')^3\bigl(1+\log_p\max(B_\kappa,1)\bigr),
\]
Here $\operatorname{Pred}_p$ is given by~\eqref{eq:ch2-predicted-divisibility}, $\gamma_{p,\mathrm{box}}=(p-1)^{-1}-v_p(\varpi)$, and $\varpi$ is the scaling factor in the normal form of the standard series.
\end{lemma}
\begin{proof}
First bound the $p$-adic absolute values of all entries in a row of the Schur matrix by a derivative of a product of minors. Fix a target tableau $I'$ and write $J_I$ for the entries in its derivative row. To each source tableau $I$ associate its flag-minor basis polynomial $B_I(Y)$ multiplied by the determinant factor for the weight representation. The Schur expansion shows that for any family $Y$ of integral matrices, taking each column as a minor of $ZY$ yields the derivative of the product of minors equal to $\sum_I J_I B_I(Y)$. The basis polynomials $B_I$ remain independent modulo the maximal ideal, and the residue field of $\mathbb C_p$ is infinite. For a nonzero row, choose an entry $J_\ast$ of largest absolute value and divide the row by $J_\ast$. The resulting polynomial is nonzero after reduction, hence is nonzero at some family of residue matrices. Pick integral lifts $Y$ of those matrices. The corresponding derivative of the product of minors has $p$-adic absolute value $|J_\ast|_p$, and it therefore bounds every entry in the row. If the row is zero, take any $Y$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/Count.lean\#L772}{Schur expansion of the product of minors}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/Count.lean\#L800}{Choosing integral matrices to bound the Schur terms by a product of minors}.}

By \statementref{Theorem}{thm:ch2-normal-form}, $F$ has normal form~\eqref{eq:ch2-normal-form}. Apply an integral change of directions to the product of minors for the chosen $Y$, and write
\[
 L_0=\left\lfloor\log_p\max(B_\kappa,1)\right\rfloor,\qquad
 D_0=\sum_{\substack{e\le L_0\\ e\ \text{allowed}}}
          \sum_\tau \operatorname{deductionTerm}_{p,\kappa,n',S'}(\tau,\nu_{p^e}\tau,e).
\]
Choose the change-of-directions matrices $G_{\tau,h}$ at the $\tau$-th place for columns of height $h$ so that the product of their determinant absolute values satisfies
\[
 \prod_{\tau,h<n'}|\det G_{\tau,h}|_p^{\kappa(\tau,h)}
 \ge p^{-v_p(\pi_p)D_0},
\]
Here $\pi_p$ is a local uniformizer of $K$ above $p$. Multiply the directions by the correction factors $p^{c(\tau,h,b)}$. By hypothesis, each coupling involving a deleted column has at least one direction with this extra factor, making its coupling divisible by $\pi_p$. The partner conditions for the directions give divisibility of the remaining couplings. \statementref{Lemma}{lem:ch2-truncated-integrality} now gives integral coefficients of the substituted series in the required total degree $B_\kappa$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/Divisibility.lean\#L170}{The nonsplit normal form of standard data}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/NullFrames.lean\#L361}{Partner terms and the determinant cost of the new directions}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/Count.lean\#L585}{Valuation corrections in the normal form}.}

Differentiate the integral series to total degree $B_\kappa$ in the new variables. Each multi-index $\eta$ contributes a factorial $\prod_\ell\eta_\ell!$. By Legendre's estimate~\eqref{eq:ch2-legendre-jet} its valuation is at least $B_\kappa/(p-1)$ minus the number of nonzero coordinates times $1+L_0$, since each base-$p$ digit sum is at most $(p-1)(1+L_0)$. There are at most $f(n')^3$ direction variables, so the new derivative has valuation at least $B_\kappa/(p-1)-f(n')^3(1+L_0)$. By the chain rule, the derivative of the original product of minors was multiplied by $\varpi^{B_\kappa}$, the total correction $p^{c(I')}$, and the product of the direction-matrix determinants. Moving these factors back gives the following lower bound for the original valuation plus $c(I')$.
\[
 \gamma_{p,\mathrm{box}} B_\kappa-v_p(\pi_p)D_0
 -f(n')^3(1+L_0).
\]
Counting the terms to subtract gives
\[
 \gamma_{p,\mathrm{box}} B_\kappa-v_p(\pi_p)D_0
 \ge\operatorname{Pred}_p(\kappa^\circ,n')
   +\gamma_{p,\mathrm{box}}(B_\kappa-B_{\kappa^\circ}).
\]
Finally use $L_0\le\log_p\max(B_\kappa,1)$ and bound the Schur entry by the chosen product of minors to obtain the claimed lower bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/Count.lean\#L369}{Determinants and corrections in the chain rule}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Divisibility/Count.lean\#L547}{Terms subtracted from the predicted divisibility}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/Divisibility.lean\#L246}{Weighted Schur derivatives}.}
\end{proof}

\section{Local prime sums and upper bounds for coefficient valuations}
\label{sec:ch2-sharpness}

Fix the place weights $\kappa_\tau$ from the admissible data. For each prime $p$ define the local prime sum
\begin{equation}
\label{eq:ch2-localprimesum}
\begin{aligned}
 s_p(y,\tau)&=v_p^*\sum_{e\in I_p}
      \bigl(y/p^e-\kappa_{\nu_{p^e}\tau}\bigr)_+,\\
 S_{p,\tau}&=s_p(\kappa_\tau,\tau),\qquad
 S_p=\sum_{\tau\in\Phi}S_{p,\tau},\qquad
 v_p^*=\begin{cases}1/2,&p=d,\\1,&p\ne d.\end{cases}
\end{aligned}
\end{equation}
When $p$ splits in $K$, we have $I_p=\varnothing$, so $s_p(y,\tau)=0$. The positive part cuts off all but finitely many terms for each fixed $y$. Let $\Lambda$ be the von Mangoldt function. Then for any integer $e\ge1$,
\begin{equation}
\label{eq:ch2-weighted-primes}
 2\log p\;v_p^*\,\mathbf1_{e\in I_p}
 =\Lambda(p^e)(1-\chi_K(p^e)).
\end{equation}
More precisely, when $p$ is inert the right-hand side is $2\log p$ for odd $e$ and zero for even $e$. When $p=d$ is ramified it is always $\log p$, and when $p$ splits it is zero. Summing over primes $p$ thus identifies~\eqref{eq:ch2-localprimesum} with the weighted prime-power sum of \chapref{chap:reduction}.\leanfn{Lean source: \leansourcelink{src/New/UpperBound/Size/ShortColumns.lean}{65}.}

The local integrality argument in \statementlink{sec:a-conclusions}{Theorem~A} uses lower bounds for the $p$-adic valuations of derivatives. The single-lift comparison for \statementlink{thm:long-forms}{Theorem~C} also needs a coefficient of the specified degree whose valuation is at most a given bound, establishing sharpness from the other side. Here we construct tight frames and bound valuations of coefficients of a product of twelve curve series. The next section transfers the estimate to residue-class indicator vectors by finite Fourier inversion. Let $l_0=3^{\lfloor\log_3 s\rfloor+4}$ be the sparseness parameter determined by the tower exponent $s$, used to constrain nearby partner indices at small primes. As before, $\Phi_b$ is the set of infinite places of weight $b$.

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Vacuum/ShortVectors.lean}{780}.}
\begin{lemma}[Tight frames of principal level with unit coefficients]
\label{lem:c-derivative-frame}
\emitthmsource
Take admissible data and let $\mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E$, where $\alpha$ is the finite idele of the Weil data. There is a finite family of vectors $w_i\in\mathfrak a_0$ with integer multiplicities $c_i\ge6fb$ satisfying the tight frame identity
\[
       \sum_i c_i\,\sigma(w_i)\overline{\tau(w_i)}
        =M\delta_{\sigma,\tau}
        \qquad(\sigma,\tau\in\Phi).
\]
Let $C_{\mathrm{per}}$ be the period factor from comparing the curve period with the vacuum. For each prime $p$ and $p$-adic embedding $\iota$, there is a single index $i_0$ such that $|\iota(C_{\mathrm{per}}\overline{\tau(w_{i_0})})|_p=1$ for each $\tau\in\Phi$.
\end{lemma}

\begin{proof}
Let $\zeta$ be a primitive root of unity in $E$ of order $q_1$. The powers $\zeta^a$ for $0\le a<q_1$ form a tight frame of length $q_1$ with multiplicity $1$ at each entry. At a single embedding the sum of products is $q_1$, and at distinct embeddings it is a nontrivial geometric sum and hence vanishes. There is also an auxiliary tight frame $(v_i)$ of length $h$ with all multiplicities $1$, satisfying $1\le h\le b$ and $\gcd(h,q_1)=1$. For each $p$-adic embedding $\iota$, a vector in the union of the two families has all coefficients of its period linear form $p$-adic units. The choices are $1$ or the last vector of the relative trace-dual basis multiplied by $\zeta$, according to whether the conjugate of the quadratic generator is a unit at $\iota$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L388}{A tight frame of roots of unity}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/ShortVectors.lean\#L552}{Two choices for unit coefficients}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/ShortVectors.lean\#L753}{A short frame of length coprime to $q_1$}.}

Put $R=\lceil6fb\rceil$. The admissible scales ensure $M\ge q_1h+R(q_1+h)$. By $\gcd(q_1,h)=1$ and the two-generator theorem for nonnegative integer combinations, nonnegative integers $a_1,a_2$ exist such that
\[
 a_1q_1+a_2h=M-R(q_1+h).
\]
Give each root of unity power multiplicity $a_1+R$ and each auxiliary frame vector multiplicity $a_2+R$. Add the two tight frame identities to get precisely the scalar $(a_1+R)q_1+(a_2+R)h=M$ on the right. All multiplicities are now at least $R$, and the vector with unit coefficients for each $\iota$ still lies in the union of the two families.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/ShortVectors.lean\#L584}{Combining coprime lengths}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/ShortVectors.lean\#L787}{Scale estimates for the principal-level frame}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/Couplings.lean}{568}.}
\begin{lemma}[Sixfold theta coupling at an inert prime]
\label{lem:c-derivative-six-coupling}
\emitthmsource
Let $C$ be a CM lattice for the imaginary quadratic field $\mathbb Q(\sqrt{-d})$, with $d\equiv7\pmod8$ prime and $p>2$ inert in the field. Put $\Theta=\prod_i\theta(\mu_i z)^{m_i}$, where $\mu_i$ is an integral linear form. Take a scaling factor satisfying $v_p(\varpi)=\rho_p=1/(p^2-1)$ and assume the series has normal form~\eqref{eq:ch2-normal-form}:
\[
 \Theta(\varpi z)=W(z)\exp(\kappa\Xi(z)),\qquad
 \kappa=\varpi^{p+1}/p,\qquad
 \Xi=\sum_{\substack{a\ \text{odd}\\ b\ge0}}\lambda_{a,b}\Gamma_a^{p^b},
 \qquad
 \Gamma_a=\sum_\tau z_\tau^{p^a}z_{\operatorname{pr}(a,\tau)},
\]
Here each $W,\lambda_{a,b}$ is integral and each $\lambda_{a,0}$ is a unit. Choose couplings by assigning to each chosen source place $\tau$ an odd exponent $e_\tau$. The corresponding coupling has neighboring place $\tau^+=\operatorname{pr}(e_\tau,\tau)$ and strictly smallest degree among couplings from the chosen source places with that neighbor. Given a nonnegative degree allocation $j_\tau\ge0$, let $\nu'$ and $\nu''$ be the exponent vectors of the monomials $\prod_\tau z_\tau^{p^{e_\tau}j_\tau}$ and $\prod_\tau z_{\tau^+}^{j_\tau}$, respectively, and put $\nu=\nu'+\nu''$ and $J=\sum_\tau j_\tau$. For a multi-index $\beta$, write $v_p(\beta!)=\sum_i v_p(\beta_i!)$. Write $\operatorname{val}_6(\nu)\le r$ if an element $H_c$ of the integral power series ring generated by the shifted coordinates $y(\mu_i z_c)$ gives a coefficient in the product $\prod_{c=0}^5(H_c\Theta)(z_c)$ in six independent sets of variables with total placewise degree $\nu$ and valuation at most $r$. Then
\[
 \operatorname{val}_6(\nu)\le -J,\qquad
 \operatorname{val}_6(\nu)+v_p(\nu'!\nu''!)\le\gamma_p|\nu|-J,
 \qquad \gamma_p=\frac1{p-1}-\rho_p.
\]
\end{lemma}

\begin{proof}
Put $F(z)=\Theta(\varpi z)$. Since $F(0)=1$ and $\Xi(0)=0$, the integral series $W$ is a unit. Integrality of the sixfold theta product supplies an integral scalar $\delta_c$ with $\delta_0=1$ such that $U(z)=\prod_c F(\delta_c z)$ is an integral series of constant term $1$. Introduce two independent sets of variables $z',z''$ and consider $G=F(z'+z'')\prod_{c\ne0}F(\delta_c z')$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L471}{An integral product of six scaled factors}.}

Apply the partial derivatives specified by $\nu''$ to $G$ in the second variables $z''$. Suppose $\kappa^kQ_kG$ is the result after $k$ derivatives, with $Q_0=1$, and write $\partial$ for the next partial derivative. Since $W$ is an integral unit, the recurrence is
\[
 Q_{k+1}=\kappa^{-1}\partial Q_k+
    \left(\kappa^{-1}\frac{\partial W}{W}+\partial\Xi\right)Q_k ,
\]
Here $W$ and $\Xi$ are evaluated at $z'+z''$. Since $v_p(\kappa^{-1})>0$, all $Q_k$ are integral, and their reductions modulo the maximal ideal come only from the products of the successive $\partial\Xi$. Take $z''=0$. The reduction becomes $\prod_\tau(\partial_{\tau^+}\Xi)^{j_\tau}$, and $G(z',0)=U(z')$. Modulo the maximal ideal the higher powers of $b>0$ and the terms differentiating $z_\tau^{p^a}$ vanish. Among the selected source variables the lowest-degree term of each $\partial_{\tau^+}\Xi$ is a unit times $z_\tau^{p^{e_\tau}}$. Set the unselected variables to zero and use $U(0)=1$ to see that the coefficient at $z'^{\nu'}$ in the product is still a unit. The relation between higher derivatives and Taylor coefficients gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L201}{Lowest-degree terms with the same neighbor}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L358}{The coefficient identity in the two sets of variables}.}
\[
 v_p([z'^{\nu'}z''^{\nu''}]G)=J\,v_p(\kappa)-v_p(\nu''!).
\]

Undoing the variable scaling $\varpi$ decreases the coefficient valuation by $\rho_p|\nu|$. Both linear substitutions are integral, so the coefficient is an integral linear combination of coefficients of the sixfold product of total placewise degree $\nu$. The ultrametric inequality gives
\[
 \operatorname{val}_6(\nu)\le \frac{J}{p-1}-J-\rho_p|\nu|-v_p(\nu''!).
\]
From $|\nu|\ge(p+1)J$ and $\rho_p(p+1)=1/(p-1)$, the right-hand side is at most $-J$, giving the first estimate. For the second, Legendre's formula gives $v_p(\nu'!)\le|\nu'|/(p-1)$. Adding back both factorial valuations and using $|\nu|=|\nu'|+J$ proves the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L506}{Removing the scaling and applying the integral substitution}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L581}{The two valuation bounds}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/Cases.lean}{669}.}
\begin{lemma}[A valuation estimate for twelve curve series]
\label{lem:c-derivative-valuation}
\emitthmsource
Let $p$ be prime and fix a $p$-adic embedding $\iota$. Take a tight frame $(w_i,c_i)$ of length $M$ with a linear form $\mu_{i_0}$ whose coefficients are all $p$-adic units. Let the integers $d_\tau$ satisfy $\kappa_\tau\le d_\tau\le\kappa_\tau+x^{42}$, write $\boldsymbol d=(d_\tau)_\tau$, and put
\[
 n^\sharp=\lceil6b/k\rceil,\qquad
 B_\tau=\prod_{i=1}^{n^\sharp}\bigl((d_\tau-n^\sharp)_++i\bigr).
\]
Write $v(\boldsymbol\nu!)=\sum_\tau v_p(\nu_\tau!)$. For $n$ copies of the curve series, write $\operatorname{val}_n(\boldsymbol\nu)\le r$ if coefficients can be selected in $n$ factors $H_j\Theta$ with total placewise degree $\boldsymbol\nu$ and product of valuation at most $r$. Here $\Theta=\prod_i\theta(\mu_i X)^{c_i}$, and each $H_j$ is an integral series in the curve coordinates $y(\mu_i X)$. Then
\[
 \operatorname{val}_{12}(\boldsymbol d)
 \le S_p+2\sum_\tau v_p(B_\tau)-v(\boldsymbol d!).
\]
\end{lemma}

\begin{proof}
When the placewise degrees are split among different factors, the degrees add, as do the upper bounds on the valuations of the products. The constant term of a factor can be used at zero cost to supply any remaining copies. We consider three cases according to the arithmetic type of $p$.

\emph{Case 1. The prime $p$ splits in $K$.} Here $S_p=0$. The sixfold estimate along $\mu_{i_0}$, whose coefficients are all $p$-adic units, gives $\operatorname{val}_6(\boldsymbol d)\le-v(\boldsymbol d!)$. In the other six copies use only the constant terms. Since each $v_p(B_\tau)\ge0$, this proves the bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/LeastValuation.lean\#L509}{Estimate from one unit linear form}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L526}{The split-prime case}.}

\emph{Case 2. We have $p>k$ and $p$ is nonsplit.} Since a ramified prime satisfies $d\le k$, the prime $p$ is inert. Let $\tau(1)$ be the partner place of $\tau$ at exponent $1$, and put
\[
 i_\tau=\left\lfloor\frac{(d_\tau-n^\sharp)_+}{p}\right\rfloor,
 \qquad j_\tau=\min\{i_\tau,d_{\tau(1)}\}.
\]
In the first six copies, couple each $\tau$ with its partner $\tau(1)$ a total of $j_\tau$ times. Each coupling uses $p$ degrees at the source and $1$ at the target. Since $\tau\mapsto\tau(1)$ is bijective and $j_\tau\le n^\sharp$, the total degree used is at most $\boldsymbol d$. By the normal form and \statementref{Lemma}{lem:c-derivative-six-coupling}, the first six copies give valuation at most $-\sum_\tau j_\tau$. Fill the remaining degrees with the other six copies. In the inert case the additional valuation cost of doing so is at most zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L504}{Allocation of the degrees at each place}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Couplings.lean\#L581}{The sixfold coupling estimate}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L220}{Filling the remaining degrees in the inert case}.}

Further, $i_\tau\le n^\sharp$ and $n^\sharp!\mid B_\tau$ imply $v_p(i_\tau!)\le v_p(B_\tau)$. Applying the Legendre recurrence to $(d_\tau-n^\sharp)_+!$ and restoring the missing factor gives $v_p(d_\tau!)\le i_\tau+2v_p(B_\tau)$. Using $(d_\tau-n^\sharp)_+\le\kappa_\tau$ and $d_{\tau(1)}\ge\kappa_{\tau(1)}$ and keeping only the term of exponent $1$ in the local prime sum gives
\[
 i_\tau-j_\tau
  \le (\kappa_\tau/p-\kappa_{\tau(1)})_+
  \le S_{p,\tau}.
\]
Summing over all $\tau\in\Phi$ gives the bound in this case.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L349}{Factorial error at a large inert prime}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L544}{The large inert-prime case}.}

\emph{Case 3. We have $p\le k$ and $p$ is nonsplit.} Let $\Phi_0$ be the set of source places admitting a near pairing. This means that for some allowed partner exponent $e<l_0/2$ the source and target both lie in the set $\Phi_b$ of infinite places of weight $b$. By sparseness, the exponent $e_\tau$ is unique for each $\tau\in\Phi_0$. Take $j_\tau=\lfloor d_\tau/p^{e_\tau}\rfloor$ for $\tau\in\Phi_0$ and zero elsewhere. Let $\boldsymbol\nu'$ and $\boldsymbol\nu''$ be the degrees used at the sources and targets. Comparing degrees place by place gives $\boldsymbol d=\boldsymbol\nu'+\boldsymbol\nu''+\boldsymbol\eta$ with $\boldsymbol\eta\ge0$. Let $\gamma_p$ be the net slope in~\eqref{eq:ch2-slopes}, namely $p/(p^2-1)$ in the inert case and $1/(2p-2)$ in the ramified case. The first six copies use the near pairings, and the other six use the unit-coefficient linear form to supply the remainder $\boldsymbol\eta$. Thus
\[
 \operatorname{val}_{12}(\boldsymbol d)
 \le \gamma_p\sum_\tau d_\tau-\sum_\tau j_\tau
    -v(\boldsymbol\nu'!)-v(\boldsymbol\nu''!)-v(\boldsymbol\eta!).
\]
For the ramified prime $p=d$ there are no near pairings, so take the constant terms in the first six copies.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/NearPairs.lean\#L113}{The near-pairing condition}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L595}{The sixfold estimate for near pairings}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L619}{The small nonsplit-prime case}.}

Legendre's formula at each place bounds the difference between $v(\boldsymbol d!)$ and the sum of the three factorial valuations by $3f(\log b+2)$. Comparing the contributions from near pairings and the other partner exponents gives
\[
  \gamma_p\sum_\tau d_\tau-\sum_\tau j_\tau+3f(\log b+2)
      \le S_p+\sum_\tau v_p(B_\tau).
\]
Thus in case $p\le k$ we lose at most one copy of $\sum_\tau v_p(B_\tau)$. Together the three cases prove the uniform valuation bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L377}{Rounding error in Legendre's formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L403}{Comparison with the local prime sum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/Cases.lean\#L672}{Combining the three cases}.}
\end{proof}

\section{From curve coefficients to indicator vectors for theta kernels}
\label{sec:ch2-realization}

\statementref{Lemma}{lem:c-derivative-valuation} bounds the valuation of a coefficient of a product in twelve independent sets of curve variables. We realize such a coefficient as a Taylor coefficient of a vector in the target Weil model. The tight frame identity~\eqref{eq:ch2-tight-frame-norm} determines the translation multiplier of the product of sections, and finite Fourier expansion supplies the residue-class indicator vector.

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/BoundAttained.lean}{154}.}
\begin{lemma}[Integral theta realization of a product of twelve elliptic-curve sections]
\label{lem:c-derivative-twelve-realization}
\emitthmsource
Take a tight frame $(w_i,c_i)$ of length $M$ and write $\mu_i(X)=C_{\mathrm{per}}\sum_\tau\overline{\tau(w_i)}X_\tau$ for its period linear forms. Given nonnegative integers $e_{j,i}$ indexed by $1\le j\le12$ satisfying $3e_{j,i}\le c_i$, fix a prime $p$ and a $p$-adic embedding $\iota$. There is a first-block Heisenberg vector $F$ taking $p$-adic integer values at all adelic points with zero archimedean component. Its theta function is invariant under signed translation by $\pi_M\mathfrak a_0^{12}$. Applying $\iota$ to its Taylor series at scale $\pi_M s_{\mathrm{jet}}$ gives
\[
 \iota_*\mathcal J(F)=
 \prod_{j=1}^{12}\prod_i
       y(\mu_i(X_j))^{e_{j,i}}\theta(\mu_i(X_j))^{c_i},
\]
Here $X_j=(X_{j,\tau})_\tau$ is the $j$-th set of variables. On the right, take the Taylor series of the curve functions at zero and map the coefficients into $\CC_p$ by $\iota$.
\end{lemma}

\begin{proof}
On the CM curve $C=\mathbb C/(\Omega_0\mathcal O_K)$ take monomial sections with exponents $(c_i-3e_{j,i},0,e_{j,i})$ of weighted degree $c_i$ and function expression $\theta^{c_i-3e_{j,i}}(y\theta^3)^{e_{j,i}}=y^{e_{j,i}}\theta^{c_i}$. Set $a_{\mathrm{area}}=\sqrt{2\pi/\sqrt d}$ and use the linear forms
\[
 A_{j,i}(Z)=\frac{\Omega_0}{\pi_M a_{\mathrm{area}}}
                \sum_\tau\overline{\tau(w_i)}Z_{j,\tau}
\]
to pull back the sections and multiply them to get the entire function $S$. The period lattice has covolume $|\Omega_0|^2\sqrt d/2$. Since $\pi_M\bar\pi_M=M$, the Hermitian form $B_C$ on the curve acquires the factor $1/M$ on multiplication by the square of the scale of $A_{j,i}$. Summing by the tight frame identity~\eqref{eq:ch2-tight-frame-norm} shows that $\sum_{j,i}A_{j,i}^*(c_i B_C)$ is exactly the standard Fock Hermitian form on the first block.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L795}{Summing the pulled-back Hermitian forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L183}{The curve period and area}.}

By integrality of the CM inner product, multiplying the CM inner product of a lattice vector with $w_i$ by $\Omega_0$ gives an element of the curve period lattice. Thus each $A_{j,i}$ sends the archimedean lattice $\pi_M\mathfrak a_0^{12}$ into the period lattice. The translation multipliers of the sections multiply to the standard multiplier for the Fock form, so signed translation fixes $S$. Finite Fourier inversion for the theta function on this period lattice gives $S=\Theta_F$, where $F$ belongs to the finite part.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L686}{Integrality of the period lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L824}{The translation multiplier of the product}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L860}{Realizing the theta product}.}

Each finite adelic translation can be replaced by a rational translation acting the same way on $F$. The value there is the translated theta function at the origin, the product of the twisted values of the sections at the corresponding translated points. Clearing the denominator of the rational translation with a positive integer $L$ puts the $ML$-fold multiple of each translated point in the period lattice. Thus each translated point is torsion. The twisted torsion values of the monomial sections are $p$-adic integers, so their product is as well.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/TightFrames.lean\#L755}{Integrality from torsion values}.}

Finally take $Z=\pi_M s_{\mathrm{jet}}X$ using the integrality normalization. Equation~\eqref{eq:ch2-jet-scale} gives $A_{j,i}(Z)=\mu_i(X_j)$. Expand the curve sections in twelve distinct sets of variables and map the coefficients into $\mathbb C_p$ by $\iota$ to obtain the Taylor identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L169}{The Taylor identity in twelve sets of variables}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/BoundAttained.lean}{216}.}
\begin{lemma}[Comparing indicator vectors by finite Fourier inversion]
\label{lem:c-derivative-fourier-indicator}
\emitthmsource
Fix a prime $p$ and a $p$-adic embedding $\iota$. Let $F$ be a first-block Heisenberg vector taking $p$-adic integer values on all adelic points with zero archimedean component, whose theta function is invariant under signed translation by $\pi_M\mathfrak a_0^{12}$. Let $v_0$ be the value of the unscaled vacuum at any such point. Given a complex linear functional $L$ on the first-block vector space and a modulus $\mathfrak m$ of ideal $(\pi_M)$, there is a residue class $a$ modulo $\mathfrak m$ such that
\[
  |\iota(M^{12f}L(F)v_0)|_p\le|\iota(L(D_a))|_p ,
\]
Here $D_a$ is the vacuum vector with the indicator of the residue class $a$ at the finite modulus $\mathfrak m$.
\end{lemma}

\begin{proof}
Apply finite Fourier inversion on the first block with the integer $\delta=\bar\pi_M$ in the general formula, satisfying $\delta\bar\delta=M$. Let $v$ be the unscaled vacuum vector and $\rho(u)$ the finite Heisenberg translation by a rational vector $u$. Inversion gives finitely many $u$ and scalars $b_u$ such that
\[
 M^{12f}F=\sum_u b_u\rho(u)v,\qquad
 \bar\pi_M u\in\mathfrak a_0^{12}.
\]
Each $b_u v$ is a sum obtained by translating $F$ by $-u$, then translating by lattice representatives with phases. At adelic points of zero archimedean component these operations change only the finite coordinates and multiply by roots of unity, so each term has $p$-adic absolute value at most $1$. The ultrametric inequality gives $|\iota(b_u v_0)|_p\le1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Construction/FourierInversion.lean\#L429}{Inversion and evaluation formulas}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Construction/FourierInversion.lean\#L478}{Integrality of sums of translations with phases}.}

By $\bar\pi_M u\in\mathfrak a_0^{12}$, on each residue class modulo $\pi_M$ the finite component of $\rho(u)v$ is a root of unity times the corresponding vacuum indicator. This gives $\rho(u)v=\sum_a\epsilon_{u,a}D_a$ and $|\iota(\epsilon_{u,a})|_p=1$. Apply the linear functional $L$ to the inversion formula and multiply by $v_0$ to get
\[
 M^{12f}v_0 L(F)
      =\sum_{u,a}(v_0 b_u)\epsilon_{u,a}L(D_a).
\]
The right-hand side has $p$-adic norm at most $\max_a|\iota(L(D_a))|_p$ by the ultrametric inequality. Choose a residue class $a$ attaining the maximum.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/Algebra/LevelModulus.lean\#L258}{Expanding a vacuum translation by residue classes}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L224}{Comparison of indicator vectors}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/BoundAttained.lean}{272}.}
\begin{lemma}[Transferring curve coefficients to residue-class indicator vectors]
\label{lem:c-derivative-indicator}
\emitthmsource
Fix a prime $p$ and a $p$-adic embedding $\iota$. Take a tight frame $(w_i,c_i)$ of length $M$, with period linear forms $\mu_i$ and curve theta product $\Theta=\prod_i\theta(\mu_i X)^{c_i}$. Let the nonnegative degrees $\boldsymbol d=(d_\tau)$ satisfy $3\sum_\tau d_\tau\le c_i$ for every place $i$. Suppose we can choose a coefficient in each of $12$ factors $H_j\Theta$, where each $H_j$ is integral in the curve coordinates $y(\mu_i X)$, giving total placewise degree $\boldsymbol d$ and product valuation at most $r$.

Let $c_{\mathrm{vac}}$ denote the value of the $12$-row integral vacuum at any adelic point with archimedean component zero. Then for each modulus $\mathfrak m$ with ideal $(\pi_M)$ there is a residue class $a$ and multi-index $\gamma$ satisfying $\sum_j\gamma_{\tau,j}=d_\tau$ and
\[
  p^{-r}|\iota(M^{12f}c_{\mathrm{vac}})|_p
      \le \bigl|\iota(V^{12}[X^\gamma]\mathcal J(D_a))\bigr|_p ,
\]
Here $D_a$ is the first-block indicator vector, and $\mathcal J$ is the Taylor transform at scale $\pi_M s_{\mathrm{jet}}$.
\end{lemma}

\begin{proof}
Fix the degrees $\boldsymbol\gamma_j$ in the individual factors given by the hypothesis. Since each $y(\mu_i X)$ has zero constant term, only monomials of degree at most $|\boldsymbol\gamma_j|$ can contribute to the chosen coefficient. The ultrametric inequality for the integral coefficients allows each $H_j$ to be replaced by some monomial $\prod_i y(\mu_i X)^{e_{j,i}}$ without decreasing the $p$-adic absolute value of the coefficient in factor $j$. By $\sum_i e_{j,i}\le|\boldsymbol\gamma_j|\le\sum_\tau d_\tau$ the bound $3e_{j,i}\le c_i$ is automatic.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/LeastValuation.lean\#L362}{Choosing a monomial that attains the coefficient bound}.}

At linear form $i$ in factor $j$, use the identity $y^{e_{j,i}}\theta^{c_i}=(y\theta^3)^{e_{j,i}}\theta^{c_i-3e_{j,i}}$ to regard the monomial as a curve section of degree $c_i$. By \statementref{Lemma}{lem:c-derivative-twelve-realization} the product of these sections is the theta function of a Heisenberg vector $F$ taking $p$-adic integer values at adelic points with archimedean component zero and invariant under signed translation along $\pi_M\mathfrak a_0^{12}$. Substituting the Taylor scale $\pi_M s_{\mathrm{jet}}$ into the sections recovers the period linear forms $\mu_i$. The twelve sets of variables are independent, so the coefficient $a_F$ of degree $\gamma=(\boldsymbol\gamma_j)_j$ of $\mathcal J(F)$ is the product of the $12$ chosen coefficients, and $|\iota(a_F)|_p\ge p^{-r}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L78}{Product of coefficients in separate sets of variables}.}

Let $v_0$ be the value of the unscaled vacuum at the chosen adelic point, so $c_{\mathrm{vac}}=V^{12}v_0$. Define the linear functional $L_\gamma(F')=V^{12}[X^\gamma]\mathcal J(F')$ and apply \statementref{Lemma}{lem:c-derivative-fourier-indicator} to obtain
\[
 |\iota(M^{12f}v_0 L_\gamma(F))|_p
 \,\le\,\max_a|\iota(L_\gamma(D_a))|_p .
\]
The left-hand side equals $|\iota(M^{12f} c_{\mathrm{vac}}a_F)|_p\ge p^{-r}|\iota(M^{12f}c_{\mathrm{vac}})|_p$. A residue class $a$ attaining the maximum on the right gives the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L226}{Ultrametric comparison of coefficients}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/BoundAttained.lean}{323}.}
\begin{lemma}[Conjugate absolute values of the common derivative scaling factor]
\label{lem:c-derivative-height}
\emitthmsource
Take admissible data, let $d_\tau\le\kappa_\tau+x^{42}$ be nonnegative integers, and put $n^\sharp=\lceil6b/k\rceil$ and $B_\tau=\prod_{i=1}^{n^\sharp}\bigl((d_\tau-n^\sharp)_++i\bigr)$. For the value $c_{\mathrm{vac}}$ of the first-block integral vacuum at any adelic point with archimedean component zero, and every $\sigma\in\operatorname{Aut}(\mathbb C)$, we have
\[
 \left|\sigma\left(M^{12f}c_{\mathrm{vac}}\prod_\tau B_\tau^2\right)\right|
       \le\exp(fmb/k).
\]
\end{lemma}

\begin{proof}
Let $C_E$ be the fixed parameter bound and $q_1$ the order of the root of unity giving the cyclotomic part of $E$. The conjugate norm bound for the integral vacuum~\eqref{eq:ch2-vacuum-bounds} gives $|\sigma(c_{\mathrm{vac}})|\le\exp(12C_E q_1^2)$. By $d_\tau\le2b$, each factor of $B_\tau$ is at most $2b+n^\sharp$, so
\[
 \prod_\tau B_\tau^2\le(2b+n^\sharp)^{2f n^\sharp}.
\]
Since complex automorphisms fix rational integers, the product of the three conjugate absolute values is at most
\[
 \exp\left(12f\log M+2f n^\sharp\log(2b+n^\sharp)+12 C_E q_1^2\right).
\]
Substitute $n^\sharp=\lceil6b/k\rceil$ and use the logarithmic bounds on the principal level, ranks, and field constants in the admissible data to see that the exponent is at most $fmb/k$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L332}{Bounds on the three factors and comparison of scales}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/Magnitudes.lean\#L77}{Scale inequalities for admissible data}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Derivatives/Sharpness/BoundAttained.lean}{371}.}
\begin{lemma}[A finite-place lower bound for first-block derivative coefficients]
\label{lem:c-derivative-sharpness}
\label{thm:ch2-sharpness}
\emitthmsource
Take admissible data. Let $V$ be the rank-one vacuum integrality constant and $s_{\mathrm{jet}}$ the integrality factor for Taylor scaling. Write $S_p$ for the sum over infinite places of local prime sums for the weights $\boldsymbol\kappa$ at the prime $p$. For every infinite place $\tau$ let the integer $d_\tau$ satisfy $\kappa_\tau\le d_\tau\le\kappa_\tau+x^{42}$. On the definite first block of $12$ rows let $D_a$ be the vector with the vacuum at infinity, the indicator of residue class $a$ at the finite modulus $\mathfrak m$, and the vacuum at the other finite places. Let $\mathcal J(D_a)$ be the Taylor series of its theta function at the origin at scale $\pi_M s_{\mathrm{jet}}$.

There is a nonzero constant $u$ independent of the finite place and modulus, such that for every $\sigma\in\operatorname{Aut}(\mathbb C)$,
\[
     |\sigma(u)|\le \exp(fmb/k),
\]
and for every modulus $\mathfrak m$ with ideal $(\pi_M)$, every prime $p$, and every $p$-adic embedding $\iota$, there is a residue class $a$ and multi-index $\gamma=(\gamma_{\tau,j})$ with $1\le j\le12$ such that
\begin{equation}
\label{eq:ch2-sharpness}
\begin{gathered}
 \sum_{j=1}^{12}\gamma_{\tau,j}=d_\tau\qquad(\tau\in\Phi),\\
 \left|\iota\left(\frac{V^{12}}{u}\,
       \Bigl(\prod_\tau d_\tau!\Bigr)
       [X^\gamma]\mathcal J(D_a)\right)\right|_p
 \ge p^{-S_p}.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Write $n^\sharp=\lceil6b/k\rceil$ and at every infinite place $\tau$ set
\[
 B_\tau=\prod_{i=1}^{n^\sharp}\bigl((d_\tau-n^\sharp)_++i\bigr),
 \qquad
 F_{\boldsymbol d}=\prod_\tau d_\tau!,
 \qquad B_{\boldsymbol d}=\prod_\tau B_\tau .
\]
Choose an adelic point with archimedean component zero where the rank-$12$ integral vacuum has nonzero value $c_{\mathrm{vac}}$. Define
\[
 U=M^{12f}c_{\mathrm{vac}},\qquad u=U B_{\boldsymbol d}^2 .
\]
Each $B_\tau$ is a positive integer, and $M>0$. Hence $u\ne0$. \statementref{Lemma}{lem:c-derivative-height} gives the bound for the conjugate absolute values. This $u$ is fixed before choosing $p,\iota,\mathfrak m$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Vacuum/IntegralVacuum.lean\#L428}{An integral vacuum with nonzero value}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L393}{Choosing the common scaling factor}.}

By \statementref{Lemma}{lem:c-derivative-frame} take a tight frame of length $M$ with multiplicities satisfying $c_i\ge6fb$. For the given $p,\iota$, one of its linear forms has $p$-adic unit coefficients at every infinite-place coordinate. By $d_\tau\le\kappa_\tau+x^{42}\le2b$ we have $3\sum_\tau d_\tau\le6fb\le c_i$, so \statementref{Lemma}{lem:c-derivative-valuation} applies along this frame to give a valuation bound for a coefficient of a product of $12$ curve series,
\[
 r_p=S_p+2v_p(B_{\boldsymbol d})-v_p(F_{\boldsymbol d})
\]
where $v_p(p)=1$. Transfer this coefficient by \statementref{Lemma}{lem:c-derivative-indicator} to an indicator vector for a finite residue class. This gives $a,\gamma$ with the required placewise degrees and
\[
 \bigl|\iota(V^{12}[X^\gamma]\mathcal J(D_a))\bigr|_p
       \ge p^{-r_p}|\iota(U)|_p .
\]
Multiplying both sides by $|\iota(F_{\boldsymbol d}/u)|_p$ and substituting $u=U B_{\boldsymbol d}^2$ gives exactly the following on the right.
\[
 p^{-r_p}\frac{|\iota(F_{\boldsymbol d})|_p}
                     {|\iota(B_{\boldsymbol d})|_p^2}
 =p^{-S_p},
\]
This also shows that the Taylor coefficient is nonzero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L406}{Valuations on the curve and the factorial correction}.}
\end{proof}

In~\eqref{eq:ch2-sharpness} the common scaling factor $u$ is fixed as soon as the degree vector $\boldsymbol d$ is given. At different finite places the residue class $a$ and multi-index $\gamma$ may be chosen separately. The test pairing in \statementref{Lemma}{lem:c-test-pairing-lower}, which enters the single-step height estimate, uses both the global conjugate absolute-value bound for $u$ and the coefficient lower bounds at each finite place $p$.

\chapter{Composite Theta Lifts and Theorem A}
\label{chap:upperbound}

\begin{chapterguide}
\statementlink{thm:short-forms}{Theorem~A(a)} gives a spanning family of short integral forms for the ramified source space. It bounds the squared norms of the untwisted lifts of their normalized images under every complex automorphism. \statementlink{thm:index-bound}{Theorem~A(b)} bounds the local lattice indices of the normalized images of integral source forms. Both estimates use the local gains in~\eqref{eq:a-local-gain} and the rational normalizing factor $c_B$ in~\eqref{eq:normalized-poincare}. The seesaw identity of \secref{sec:a-seesaw} transfers the upper-chain estimates for the composite lift to the lower chain.
\end{chapterguide}

\section{Short integral forms and archimedean norms}
\label{sec:a-short-basis}

Let $U$ be the space of \emph{ramified source forms} and $W$ the space of \emph{good target forms}. Put $r=\dim_{\mathbb C}W$. Let $G$ be the product of general linear groups $\mathrm{GL}_{r_0}(\mathbf k_w)$ at the selected finite places $w\mid\pi_M$ above $p_0,p_1$.

For $g\in G$ write $P_g\colon U\to W$ for the \emph{Poincaré map} of~\eqref{eq:normalized-poincare}. Its construction applies the Poincaré series map, right translation by $g$, and projection to the good target space. Write $\Theta_1$ for the lower-chain theta lift for the trivial twist and $\|z\|^2_\sigma$ for the squared norm of $z$ under the complex automorphism $\sigma$. Write $I\subseteq U$ for the source forms integral at every $p$-adic place.

Write $\chi_K=\chi_d$ for the quadratic character of $K=\mathbb Q(\sqrt{-d})$. Let $I_p$ consist of the positive odd integers if $\chi_d(p)=-1$, the positive integers if $p=d$, and no indices if $\chi_d(p)=1$. Take $v_p^*=1$ in case $p\ne d$ and $1/2$ in case $p=d$. The \emph{local gain} at the prime $p$ is
\begin{equation}\label{eq:a-local-gain}
\begin{aligned}
 s_p(y,\tau)&=v_p^*\sum_{e\in I_p}\bigl(y/p^e-\kappa_{\nu_{p^e}\tau}\bigr)_+,\\
 \mu_p&=\sum_{\tau\in\Phi}s_p(\kappa_\tau,\tau),\qquad
 \gamma_p=m\left(\sum_{\tau\in\Phi_a}s_p(a,\tau)+k\mu_p\right).
\end{aligned}
\end{equation}
For $S'\subseteq\Phi$ write $C_p(S')$ for the \emph{collision sum} among unmarked places, defined over the ordered pairs $(\tau,j)$ by
\[
 C_p(S')=\sum_{\substack{\tau\in\Phi_a\setminus S',\ j\in I_p\\
                         \nu_{p^j}\tau\in\Phi_a\setminus S'}}\frac a{p^j}.
\]

Retain the notation of \statementref{Definition}{def:twisted-lattice}. For a finite family $y$, the condition $\mathcal I_\delta(y)$ requires nonnegative local losses $j_p$ such that $\sum_{p\in J}j_p\log p\le\delta$ for every finite set $J$ of primes. At each $p$-adic place above $p$, an integral matrix with determinant valuation at most $j_p$ must send $y$ into the lattice defined by all admissible twists simultaneously. The normalization is $v_p(p)=1$. The covolume upper bound $\mathcal V_V(y)$ requires the Gram determinant of the conjugated coordinates of $\Theta_1(y)$, using the original rational pairing matrix, to have absolute value at most $e^V$ under every complex automorphism.

\thmsource{Lean source: \leansourcelink{src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean}{887}.}
\begin{lemma}[A short basis for a definite unitary lattice]
\label{lem:a-unitary-lattice-basis}
\emitthmsource
Let $E$ be a CM field with $f_E$ infinite places, and let $g$ be a finite adelic point of the standard definite unitary group of rank $n\ge1$. Let the positive integer $\Delta_0$ belong to the different of $E/\mathbb Q$. Then there exists $Y\in\mathrm{GL}_n(E)$ such that $g^{-1}Y$ is a finite adelic integral matrix and every entry of $Y$ at each complex embedding has absolute value at most $6\Delta_0(f_E n)^2$.
\end{lemma}
\begin{proof}
Write $L=E^n\cap g\widehat{\mathcal O}_E^{\,n}$ and let $\iota_\infty$ be the real coordinate map obtained by choosing one complex embedding at each infinite place. Then $\Lambda=\iota_\infty(L)$ is a full lattice in real dimension $d_{\mathbb R}=2f_E n$. Write $h$ for the standard \emph{Hermitian form}. Unitarity of $g$ makes $g\widehat{\mathcal O}_E^{\,n}$ self-dual for the finite adelic $h$-pairing, where the integral dual consists of the vectors whose pairings against the whole lattice lie in $\widehat{\mathcal O}_E$. Density of $L$ in the finite completion then expresses self-duality as
\[
 \{v\in E^n:h(v,L)\subseteq\mathcal O_E\}=L.
\]
For any nonzero vector $v\in L$, the value $h(v,v)$ is a totally positive algebraic integer in the maximal real subfield of $E$. If $\|\iota_\infty(v)\|<1$, the images of $h(v,v)$ under all real embeddings of that subfield would be less than $1$, though their product is a positive integer. Thus each nonzero vector of $\Lambda$ has length at least $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L504}{The integral Hermitian pairing on the lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L560}{Lower bound for the length of a nonzero lattice vector}.}

Put $L^\vee=\{v\in E^n:\operatorname{Tr}_{E/\mathbb Q}h(v,L)\subseteq\mathbb Z\}$. Since $L$ is an $\mathcal O_E$-module, integrality of the trace pairing against $L$ implies $h(v,L)$ belongs to the inverse different $\mathfrak D_{E/\mathbb Q}^{-1}$. Multiplication by $\Delta_0$ then makes all pairings integral, and the preceding identity gives $\Delta_0 L^\vee\subseteq L$. At infinity we have $\operatorname{Tr}_{E/\mathbb Q}h(v,l)=2\langle\iota_\infty(v),\iota_\infty(l)\rangle_{\mathbb R}$. This trace pairing is nondegenerate on $\mathbb Q$, so the trace-dual basis of any $\mathbb Z$-basis of $L$ still lies in $E^n$. Hence the Euclidean dual of the scaled lattice $\Lambda'=(2/\Delta_0)\Lambda$ is
\[
 (\Lambda')^*=\iota_\infty(\Delta_0 L^\vee)\subseteq \Lambda.
\]
Its shortest nonzero vector also has length at least $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L674}{Trace duality and the scaled lattice}.}

The transference bound~\cite{LLS1990} between the covering radius and the first minimum of the dual lattice gives covering radius at most $r=d_{\mathbb R}^2$ for $\Lambda'$. The vectors in $\Lambda'$ of length at most $3r$ then span the real coordinate space. If their span were proper, take a vector $u$ of length $2r$ orthogonal to that span. By the covering radius there exists $\lambda\in\Lambda'$ with $\|\lambda-u\|\le r$. Thus $\|\lambda\|\le3r$, so $\lambda$ would lie in the span, contrary to the distance $2r$ of $u$ from it. Multiplying the short vectors by $\Delta_0/2$ gives a family in $L$ of lengths at most $3r\Delta_0/2=6\Delta_0(f_E n)^2$. Since their coordinates at infinity span the real space, they span $E^n$. Choose an $E$-basis from the family as the columns of $Y$. Then $g^{-1}Y$ is integral, and at each complex embedding the absolute values of the entries are at most the lengths of their columns.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L150}{A weak lattice transference theorem}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L809}{Constructing a short basis from the covering radius}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Shimura/HeckeTower/HeckeData.lean}{979}.}
\begin{lemma}[A stabilizer criterion for principal congruence levels]
\label{lem:a-free-congruence-level}
\emitthmsource
Let $E$ be a CM field with at least two infinite places, with $n\ge1$, and let $\Gamma$ be the rational point group of the standard definite unitary group of rank $n$. Let $K$ be a subgroup of its finite adelic integral points reducing to the identity at the distinct finite places in $\mathcal W$. If
\[
 \prod_{w\in\mathcal W}\operatorname{Nm}(w)>(2n)^{[E:\mathbb Q]},
\]
then for every finite adelic point $g$ we have $\Gamma\cap gKg^{-1}=\{1\}$.
\end{lemma}
\begin{proof}
If $\gamma\in\Gamma\cap gKg^{-1}$, then $k=g^{-1}\gamma g\in K$. Put $t=\operatorname{tr}(\gamma)-n\in E$. By conjugation invariance of the trace, $t$ is integral at every finite place and reduces to zero at $w\in\mathcal W$. Thus $t\in\mathcal O_E$ and the trace difference belongs to $\prod_{w\in\mathcal W} w$. If $t\ne0$, divisibility of principal ideals gives
\[
 |\operatorname{Nm}_{E/\mathbb Q}(t)|
 \ge \prod_{w\in\mathcal W}\operatorname{Nm}(w).
\]
On the other hand, $\gamma$ is unitary at every complex embedding, so its eigenvalues have modulus $1$. Hence $|\tau(t)|\le2n$ and $|\operatorname{Nm}_{E/\mathbb Q}(t)|\le(2n)^{[E:\mathbb Q]}$, contradicting the hypotheses. Thus $t=0$. Consequently, at each complex embedding the real parts of the eigenvalues of $\gamma$ sum to $n$, and each is at most $1$. All eigenvalues equal $1$. Since a unitary matrix is diagonalizable, $\gamma=1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Shimura/HeckeTower/HeckeData.lean\#L923}{A trace argument for stabilizers at principal congruence level}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Size/ShortColumns.lean}{362}.}
\begin{lemma}[Short integral forms at a torsion-free level]
\label{lem:a-free-level-short-forms}
\emitthmsource
Let $E$ be a CM field with $f_E$ infinite places, $G_f$ the finite adelic point group of the standard definite unitary group of rank $n\ge1$, $\Gamma$ its rational point group, and $K$ an integral level satisfying $\Gamma\cap gKg^{-1}=\{1\}$ for every $g\in G_f$. Fix Weyl weight $(\kappa,e)$ and write $s$ for the total number of boxes in columns of height less than $n$ at the infinite places. Let the positive integer $\Delta_0$ lie in the different of $E/\mathbb Q$ and put $C=6\Delta_0(f_E n)^2$. The algebraic forms of level $K$ are spanned by $C^{6(nf_E+s)}$-short forms. A form is $M$-short if it is integral at every $p$-adic place and the \emph{Weyl norm} at every $\operatorname{Aut}(\mathbb C)$-conjugate point value is at most $M$.
\end{lemma}
\begin{proof}
Fix representatives of the double-coset space $\Gamma\backslash G_f/K$. For a representative $g$ and a Weyl coordinate vector $v$, define the single-class form $\delta_{g,v}$ to be zero off $\Gamma gK$, to take value $v$ at $g$, and to extend by the rational action on the left and $K$-invariance on the right. Triviality of the stabilizers makes this well defined. Every form is the sum of these single-class forms for its values at the representatives. If $v$ has \emph{Weyl gauge} at most $1$ at the representative $g$, then moving $\delta_{g,v}(\gamma gk)$ back to the identity cancels the left $\gamma$ action with $\gamma^{-1}$. The remaining $k^{-1}$ preserves the integral lattice. The single-class form is therefore integral at that place. At infinity, the rational action preserves the Weyl norm under every complex embedding, so the pointwise bound follows from the bound for $v$ at the representative.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/HeckeEigenforms.lean\#L221}{Evaluation isomorphism at a torsion-free level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L330}{Integrality and norms of forms supported on a single class}.}

For each $h\in G_f$, \statementref{Lemma}{lem:a-unitary-lattice-basis} supplies $Y(h)\in\mathrm{GL}_n(E)$ such that $h^{-1}Y(h)$ is a finite adelic integral matrix and the entries of $Y(h)$ have absolute value at most $C$ under each complex embedding. Fix a representative $g$ and write $Y_0=Y(g)$ and $Y_\tau=Y(g^{e_\tau})$. Let $\rho_{\kappa,0}$ be the Weyl representation without the determinant powers, and use $\tau$ also for the chosen complex embedding. Put
\[
 A_g=\left(\prod_\tau\det\tau(Y_\tau)\right)
      \rho_{\kappa,0}\bigl((\tau(Y_0))_\tau\bigr).
\]
The operator $A_g$ is invertible. Take the coordinates of the array $y$ to be roots of unity, and let $\operatorname{ev}_\kappa(y)$ be the vector of the values at $y$ of the integral Weyl basis polynomials. Set $v_y=A_g\operatorname{ev}_\kappa(y)$. We show that the vectors $v_y$ span the Weyl coordinate space. If a linear functional vanished on all $\operatorname{ev}_\kappa(y)$, the corresponding finite linear combination of the basis polynomials would vanish whenever all variables are roots of unity. There are infinitely many roots of unity, so the univariate root bound applied to each variable shows the polynomial vanishes identically. Independence of the basis polynomials then makes the functional zero. Invertibility of $A_g$ gives the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L888}{A short basis for the finite adelic lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GLn/SchurModule/WeylKernel.lean\#L188}{Spanning by the value vectors}.}

At a $p$-adic place, move $v_y$ to the identity by $g^{-1}$ at weight $(\kappa,e)$. Its Weyl part becomes the Schur matrix given by the images of $g^{-1}Y_0$ at the embeddings, and the determinant part is the product of the determinants of the images of $(g^{e_\tau})^{-1}Y_\tau$. Both kinds of matrices are integral, and the entries of the Schur matrices are integral polynomials. Roots of unity have absolute value $1$ at every finite place, so each coordinate of $\operatorname{ev}_\kappa(y)$ is integral. Thus all coordinates of the transported vector are integral and the gauge of $v_y$ at $g$ is at most $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L186}{Local Weyl integrality}.}

Fix $\sigma\in\operatorname{Aut}(\mathbb C)$. The entries of $\sigma\tau(Y_0)$ and $\sigma\tau(Y_\tau)$ still have absolute value at most $C$, and the entries of $\sigma(y)$ still have absolute value $1$. Let $T_\tau$ be the square matrix of the first $n$ columns of $\sigma(y)$ at $\tau$. Using the value vector $u$ of the standard tableau array gives
\[
 \rho_{\kappa,0}\bigl((\sigma\tau(Y_0))_\tau\bigr)
       \operatorname{ev}_\kappa(\sigma(y))
 =\operatorname{Schur}_\kappa\bigl((\sigma\tau(Y_0)T_\tau)_\tau\bigr)u,
 \qquad \|u\|_{\mathrm{Weyl}}^2=1.
\]
The entries of each product matrix have absolute value at most $nC$, so its squared singular values are at most $n^4C^2\le C^6$. The Schur operator bound for the squared Weyl norm uses these as bases with the row lengths of the Young diagram as exponents, which sum to $s$. Hence the squared norm above is at most $C^{6s}$. Hadamard's inequality also gives
$|\det(\sigma\tau(Y_\tau))|\le(\sqrt n\,C)^n\le C^{3n}$, so the squared product of the $f_E$ determinants is at most $C^{6nf_E}$. Combining the two bounds gives $\|\sigma(v_y)\|^2_{\mathrm{Weyl}}\le C^{6(nf_E+s)}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L275}{Archimedean bounds for Weyl vectors}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GLn/SchurModule/SchurNorm.lean\#L197}{A bound for squared singular values of the Schur operator}.}

Thus each $\delta_{g,v_y}$ satisfies the requirements. Since the vectors $v_y$ span all coordinates at each representative, the short integral forms span the algebraic forms at that level.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Size/ShortColumns.lean}{976}.}
\begin{lemma}[Short integral forms in the full source space]
\label{lem:a-short-source-basis}
\emitthmsource
For admissible data $D$, the full source space $U_0$ is spanned by $e^B/4^f$-short forms.
\end{lemma}
\begin{proof}
The initial source space has rank $k$ and its level lies inside the chosen principal congruence level. This level reduces to the identity at $f$ places of residue degree $1$ above the chosen prime $p_0$, whose norms have product $p_0^f$. The scales give $p_0>(2k)^2$ and hence $p_0^f>(2k)^{[E:\mathbb Q]}$. \statementref{Lemma}{lem:a-free-congruence-level} gives trivial stabilizers at every point for the source level.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftChains.lean\#L514}{Stabilizer bounds for the principal congruence level}.}

Take $\Delta_0=q_1d$. A generator of the relative different $\mathfrak D_{E/K}$ divides $q_1$, and the generator $\sqrt{-d}$ of $\mathfrak D_{K/\mathbb Q}$ divides $d$. Transitivity of the different gives $\Delta_0\in\mathfrak D_{E/\mathbb Q}$. In a Young diagram for the source space, every nonempty column of height less than $k$ has height $1$, with at most $a$ such columns per infinite place. Hence the total number $s$ of boxes is at most $fa$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/PrimeDecomposition.lean\#L253}{The different and the conductor}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L806}{Counting boxes in the source weights}.}

Put $C=6(q_1d)(fk)^2$. \statementref{Lemma}{lem:a-free-level-short-forms} gives the squared-norm threshold $C^{6(kf+s)}$, and the scale estimates give
\[
 f\log 4+6(kf+fa)\log C\le B .
\]
Since $C\ge1$ and $s\le fa$, we get
$C^{6(kf+s)}\le C^{6(kf+fa)}\le e^B/4^f$. The spanning family therefore satisfies the required upper bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L977}{Explicit constants for the full source space}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Size/ShortColumns.lean}{942}.}
\begin{lemma}[Dimension of the ramified source space]
\label{lem:a-ramified-dimension}
\emitthmsource
Let $U_0$ be the full source space, $U$ the ramified source space, and $N$ the level prime. Then
\[
 \dim_{\mathbb C}U\ge
 \left(1-\frac{f}{N-1}\right)\dim_{\mathbb C}U_0 .
\]
\end{lemma}
\begin{proof}
Let $K_0$ be the level of $X_0$, and $\pi=\pi_N$ the level integer with $\pi\bar\pi=N$. For $w\mid\pi$ denote the chosen scalar adelic point and its translation operator by $z_w$. Its residue at $w$ generates the multiplicative group of order $N-1$, and at the other places dividing $\pi$ it is $1$. For a positive integer $i$, the scalar matrix $z_w^i$ belongs to $K_0$ exactly when its bottom row satisfies the level condition at each place dividing $\pi$. This requires its residue at $w$ to be $1$, or equivalently $N-1\mid i$. Thus $1,z_w,\dots,z_w^{N-2}$ represent distinct $K_0$-cosets in $K_w=\langle K_0,z_w\rangle$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L632}{Local order of a scalar translation}.}

As $K_0$ and $z_w$ lie in the chosen principal congruence level, the rational stabilizers for $K_w$ and $K_0$ are trivial. Fix a double coset $\Gamma gK_w$ for the larger level $K_w$. The smaller-level double cosets $\Gamma gkK_0$ correspond bijectively to cosets $kK_0\in K_w/K_0$. In fact, $\Gamma gk_1K_0=\Gamma gk_2K_0$ gives $\gamma\in\Gamma$ and $t\in K_0$ with $\gamma gk_1=gk_2t$, so $\gamma\in\Gamma\cap gK_wg^{-1}=\{1\}$ and hence $k_1K_0=k_2K_0$. At a torsion-free level one can assign any value in the same Weyl module to each representative. Thus the dimension is the number of double cosets times the Weyl module dimension. The $K_0$-level forms fixed by $z_w$ are exactly the $K_w$-level forms, so\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L514}{Dimensions and indices for torsion-free levels}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L819}{Dimension bound for the fixed subspace}.}
\[
 \dim_{\mathbb C}\ker(1-z_w)
 =\frac{\dim_{\mathbb C}U_0}{[K_w:K_0]}
 \le \frac{\dim_{\mathbb C}U_0}{N-1}.
\]

The $(N-1)$-th power of each $z_w$ is the identity on $U_0$. The operators $z_w$ commute, and $X^{N-1}-1$ has simple roots over $\mathbb C$, so $U_0$ splits into their simultaneous eigenspaces. Ramification requires the operator $\sum_{i=0}^{N-2}z_w^i$ to annihilate the vector for each $w$. On a common eigenspace the sum acts by $N-1$ when the eigenvalue of $z_w$ is $1$ and by zero otherwise. The ramified space is thus the sum of eigenspaces where each $z_w$ has eigenvalue different from $1$, or equivalently the image of $\prod_{w\mid\pi}(1-z_w)$. Every excluded eigenspace is contained in some $\ker(1-z_w)$. Since $N$ splits completely in $E$, the $2f$ finite places above $N$ occur in conjugate pairs, exactly one of each pair dividing $\pi$. Thus\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L712}{The ramification condition and the product operator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean\#L601}{Counting places above the level prime}.}
\[
 \dim_{\mathbb C}U_0-\dim_{\mathbb C}U
 \le \sum_{w\mid\pi}\dim_{\mathbb C}\ker(1-z_w)
 \le \frac{f}{N-1}\dim_{\mathbb C}U_0 .
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Size/ShortColumns.lean}{954}.}
\begin{lemma}[A scale bound for the codimension of the ramified space]
\label{lem:a-ramified-loss-scale}
\emitthmsource
For admissible data $D$, we have $f/(N-1)\le b^{-8}$.
\end{lemma}
\begin{proof}
The scale conditions give $0<b$, $f\le b$, and $b^9+1\le N$. Hence $N-1\ge b^9>0$, so\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L954}{The level prime and scale conditions}.}
\[
 \frac{f}{N-1}\le\frac{b}{b^9}=b^{-8}.
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Size/ArchimedeanSize.lean}{426}.}
\begin{lemma}[Archimedean size of the composite lift]
\label{lem:a-composite-size}
\emitthmsource
Let $\Psi$ be \emph{chain datum} for the trivial twist, with $\sigma\in\operatorname{Aut}(\mathbb C)$ and $u\in\mathbb R$. If all $\sigma$-conjugate point values of the full source form $\phi$ have squared Weyl norm at most $e^u$, then for each finite adelic point $v$,
\[
 \bigl\|\sigma\bigl((\operatorname{Comp}_{1,\Psi}\phi)(v)\bigr)
 \bigr\|^2_{\mathrm{Weyl}}
 \le \exp\bigl(u+H-mS+2G_0+B\bigr),
 \qquad
 G_0=\sum_{p\in Q}\gamma_p\log p .
\]
Here $Q$ is the set of primes less than $x_1$ that are nonsplit in $\mathbb Q(\sqrt{-d})$.
\end{lemma}
\begin{proof}
By \statementref{Lemma}{lem:a-weak-chain-replacement} the composite lift can be written as a restricted lift for some \emph{weak chain datum} $\Psi'$ satisfying $\sum_w|\sigma(\Psi'(w))|\le\exp(x^{60})$. Let $S_j$ be the sum of the $s_\infty$ in the first $n_j$ rows at the infinite places for the upper-chain Young diagram at step $j$. The single-step Weyl norm bound for the kernel is $\exp(x^{50}+S_j/2)$. Applying the operator norm bounds successively, at any tuple of finite adelic points and translation parameter the product term obtained by acting on the source value with the $m$ kernels has norm bounded by
\[
 R=\exp(u/2)\prod_{j=0}^{m-1}\exp(x^{50}+S_j/2).
\]
The value before restriction is the sum of these product terms. At each step the class number is at most $\exp(x^{30})$, so the number of tuples of classes is at most $\exp(mx^{30})$. Apply the triangle inequality over the classes and translation parameters, then the bound on the coefficient sum. The norm before restriction is at most $R\exp(mx^{30}+x^{60})$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L359}{Product of kernels and class-sum estimates}.}

Write $h_*=r_0^8$, half the difference of the weights of consecutive lifts. The squared norm estimate for restriction to $Y_m$ multiplies the bound by
\[
 \exp\bigl(x^{70}-(|\Phi_a|a-fmh_*)\log N\bigr).
\]
Here the branching exponents sum to $|\Phi_a|a-fmh_*$. Combining the restriction estimate with the square of the previous bound gives the required exponent for the squared norm.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L402}{Restriction and the combined error terms}.}
\[
 u+\sum_{j=0}^{m-1} S_j- |\Phi_a|a\log N+E_0,
 \qquad
 E_0=x^{70}+fmh_*\log N+2(mx^{30}+x^{60}+mx^{50}).
\]

Let $A_0=m\bigl(|\Phi_a|s_\infty(a)+k\sum_{\tau\in\Phi}s_\infty(\kappa_\tau)\bigr)$ denote the main term in the size at step $m$. The total row size and the compensation from level primes satisfy
\[
 \begin{aligned}
 \sum_{j=0}^{m-1} S_j&\le A_0+B/2,\\
 A_0-|\Phi_a|a\log N&\le H-mS+2G_0+32fa\ell .
 \end{aligned}
\]
For the first bound, consider a row of main length $r$ with at most $h$ extra boxes. By $r+h\le2a$, the difference from the derivative size at the main length is at most
$h[\log(2a+1)+\log(M/\Omega)]\le25h\ell$. The main length contributes $|\Phi_a|s_\infty(a)+(k-1)\sum_\tau s_\infty(\kappa_\tau)$ at each step. Adding over the extra boxes gives total error at most
\[
 25mf\ell\bigl(b+a/x_1+n_mh_*^2\bigr)\le B/2 .
\]
By $s_\infty(\kappa_\tau)\ge0$, replacing $k-1$ by the larger $k$ bounds the sum of the main lengths by $A_0$. The second formula follows from the identity
\[
 H-mS+2G_0
 =m|\Phi_a|s_{\rm main}
   +mk\sum_{\tau}s_\infty(\kappa_\tau),
\]
with $A_0=m|\Phi_a|s_\infty(a)+mk\sum_\tau s_\infty(\kappa_\tau)$, which makes the second term on the right cancel in the difference. The size estimates for the level primes give
\[
 |\Phi_a|\bigl(m(s_\infty(a)-s_{\rm main})-a\log N\bigr)\le32fa\ell .
\]
The admissible scales also give $E_0+32fa\ell\le B/2$. Substituting the three estimates into the bound for the exponent gives $u+H-mS+2G_0+B$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L126}{Level compensation and the gain identity}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L284}{Row sizes and the bound for the full chain}.}
\end{proof}

\section{Exceptional primes and elementary divisors of edge Hecke operators}
\label{sec:a-hecke}

We use the cyclotomic orders at exceptional primes to construct full markings, then bound the colength of the edge restriction pairing. An approximate inverse reduces the problem to bounding the number of extra generators, and the filtration by deep forms gives the needed dimension bound.

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/MarkedPrimes.lean}{146}.}
\begin{lemma}[The cyclotomic order at an exceptional prime]
\label{lem:a-exceptional-order}
\emitthmsource
Let $p$ be an \emph{exceptional prime}, so $\chi_K(p)=-1$ and $p\not\equiv\pm1\pmod m$ and the order $o_0$ of $-p$ modulo $q_0$ is odd and at most $r_p=\lceil\log_p m\rceil$. Let $\rho_p$ be the residue class of $-p$ in $(\mathbb Z/q_1)^\times$, and let $o=\operatorname{ord}(\rho_p)$. Then $m\mid o$.
\end{lemma}
\begin{proof}
Every prime factor of $q_1$ splits in $K$, whereas $\chi_K(d)=0$. By $\chi_K(p)=-1$ we have $p\nmid q_1d$. In particular, $2\mid q_1$ makes $p$ odd. Write $m=2^e$. The admissible data give the tower exponent $s=22e$ and $2^{s+1}\mid q_1$, so $u=-p$ satisfies $u^o\equiv1\pmod{2^{s+1}}$. Write $o$ as $o=2^\nu v$, with $v$ odd. Factoring $u^o-1$ shows that the odd power $v$ does not change the $2$-adic valuation of $u^{2^\nu}-1$.

When $\nu=0$, the valuation is $v_2(p+1)\le e-1$ by $p\not\equiv-1\pmod m$, which cannot give the required congruence. Hence $\nu\ge1$, and further factorization gives
\[
 v_2(u^o-1)=v_2(u-1)+v_2(u+1)+(\nu-1).
\]
For each $j\ge1$, the factor $u^{2^j}+1$ contains exactly one factor of $2$. One of $p-1$ and $p+1$ has $2$-adic valuation $1$, and by $p\not\equiv\pm1\pmod m$ the other has valuation at most $e-1$. Therefore
\[
 s+1\le v_2(u^o-1)\le e+\nu-1.
\]
Combining this with $s=22e$ gives $\nu\ge e$, that is, $m\mid o$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkedPrimes.lean\#L136}{The order and $2$-adic valuation at an exceptional prime}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/PrimeDecomposition.lean\#L723}{Inert primes and the conductor}.}
\end{proof}

Fix an exceptional prime $p<x_1$ and a $p$-adic embedding $\iota$. For each $\tau\in\Phi$ take the representative complex embedding agreeing with the fixed embedding on $K$, and write $w_\tau$ for the place induced by $\iota\circ\tau$ on $E$. Call a set $\Lambda$ of places a marking at $p$ if its places are all induced by $\Phi_a$ and $\Lambda\cap\bar\Lambda=\varnothing$. It is a \emph{full mark} if $w_\tau\in\Lambda$ or $\bar w_\tau\in\Lambda$ for every $\tau\in\Phi_a$.

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/MarkedPrimes.lean}{225}.}
\begin{lemma}[Full markings at exceptional primes]
\label{lem:a-full-mark}
\emitthmsource
For every exceptional prime $p<x_1$ and $p$-adic embedding $\iota\colon\mathbb C\hookrightarrow\mathbb C_p$ there is a full marking.
\end{lemma}
\begin{proof}
Retain the notation of \statementref{Lemma}{lem:a-exceptional-order} and let $c$ denote complex conjugation on $E$. Since $p$ is inert in $K$, the Frobenius for $E/\mathbb Q$ acts by complex conjugation on $K$ and by the $p$-th power on the cyclotomic part. The element $\rho_p$ of $\operatorname{Gal}(E/K)$ acts by the $-p$-th power on that part, so the Frobenius is $c\rho_p$. For any place $w$ above $p$, Frobenius fixes $w$, hence $\rho_p$ sends $w$ to $\bar w$. The same relation holds for the pullback action on places.

By $m\mid o$ and the evenness of $m$, the integer $o$ is even. If $w=\bar w$, then $c$ belongs to the decomposition group. By $p\nmid q_1d$ this group is generated by Frobenius, so the element can be written as $c=(c\rho_p)^j$. Restriction to $K$ shows that $j$ is odd, and then $\rho_p^j=1$, contrary to evenness of $o$. Thus the places above $p$ form pairs of distinct complex conjugates. Since $o$ is even, $c\rho_p$ also has order $o$, and each residue field has $p^o$ elements.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/PrimeDecomposition.lean\#L733}{The Frobenius action above an inert prime}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkedPrimes.lean\#L171}{Residue fields and conjugate pairs}.}

If $\tau\in\Phi_a$, the residue class of $\tau$ modulo $q_0$ is $1$. As $\rho_p^{o_0}$ is also $1$ modulo $q_0$, the place $\rho_p^{o_0}\tau$ still belongs to $\Phi_a$. By the pullback definition of the induced place and the oddness of $o_0$,
\[
 w_{\rho_p^{o_0}\tau}=\overline{w_\tau}.
\]
Thus the finite set $\{w_\tau:\tau\in\Phi_a\}$ is stable under conjugation. Choose one place from each conjugate pair $\{w,\bar w\}$ to obtain a set $\Lambda$ meeting all three requirements. Also $\chi_K(p)=-1$ and $p<x_1$, so $p$ is a small nonsplit prime meeting the size conditions in the definition of a marking.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkedPrimes.lean\#L205}{Induced places and construction of a full marking}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/MarkedPrimes.lean}{486}.}
\begin{lemma}[Full markings eliminate collisions]
\label{lem:a-full-mark-collision}
\emitthmsource
Let $\Lambda$ be a full marking at $p$, and suppose $S_\Lambda=\{\tau\in\Phi:w_\tau\in\Lambda\}$. Then
\[
 C_p(S_\Lambda)=0.
\]
\end{lemma}
\begin{proof}
Each pair $(\tau,j)$ in the collision sum must have $j$ odd and $\tau,\rho_p^j\tau$ both in $\Phi_a\setminus S_\Lambda$. Fullness makes $w_\tau\notin\Lambda$ imply $\bar w_\tau\in\Lambda$. Since $j$ is odd, however, $w_{\rho_p^j\tau}=\bar w_\tau$ and hence $\rho_p^j\tau\in S_\Lambda$, a contradiction. Therefore all terms of the sum vanish.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkedPrimes.lean\#L481}{Full markings and the collision sum}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{156}.}
\begin{lemma}[An approximate inverse and a rank bound for additional generators]
\label{lem:a-near-inverse-few-generators}
\emitthmsource
Let $O$ be a valuation ring with maximal ideal $\mathfrak m$, and let $\mathbf k=O/\mathfrak m$. Take a finite index set $J,F,I$ and linear maps
\[
 Q,B:O^J\longrightarrow O^{F\times I},
 \qquad R,A:O^{F\times I}\longrightarrow O^J .
\]
Let $RQ=1$, let $C\subseteq O^I$ be a submodule and $S\subseteq\mathbf k^I$ a subspace. Suppose the images of $Q$ and $B$ have each $F$-component in $C$. For a scalar $a,z,w\in O$ assume $w\in\mathfrak m$ and $aw\mid z$ and suppose
\[
 AB\equiv a\operatorname{Id}\pmod z,\qquad
 zh\in C\ \Longrightarrow\ \overline h\in S .
\]
Then there is a finite set $\mathcal S\subseteq O^J$ such that
\[
 |J|+|\mathcal S|\le |F|\dim_\mathbf kS,\qquad
 aO^J\subseteq \operatorname{im}(AQ)+\langle\mathcal S\rangle_O .
\]
\end{lemma}
\begin{proof}
By $RQ=1$ the operator $1-QR$ projects onto $\ker R$. Take the Smith decomposition of the square matrix $((1-QR)B)R$. Since $R$ is surjective, its image equals that of $(1-QR)B$. Thus there exist an invertible matrix $U$ and diagonal entries $t_i$ such that
\[
 \operatorname{im}Q+\operatorname{im}B
   =\operatorname{im}Q+\big\langle t_iU_i:i\in F\times I\big\rangle_O ,
\]
Here $U_i$ is column $i$ of $U$. By $t_iU_i\in\ker R$ and integrality in the ring, $t_i\ne0$ implies $RU_i=0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L64}{Smith decomposition on the complementary summand}.}

Take $J_0=\{i:t_i\ne0,\ t_i\mid z\}$. For each $i\in J_0$, membership of $t_iU_i$ in the left-hand side above implies that $zU_i$ lies componentwise in $C$. Similarly, multiplying each column of $Q$ by $z$ gives componentwise membership in $C$. Therefore the columns of $Q$ and the columns $U_i$ of $J_0$ reduce into $S^F$. They are linearly independent over the residue field $\mathbf k$: left multiplication of a relation by $\overline R$ forces the coefficients of the columns of $\overline Q$ to vanish. Invertibility of $\overline U$ then forces all remaining coefficients to vanish. Hence $|J|+|J_0|\le |F|\dim_\mathbf kS$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L117}{Independence of the two sets of columns over the residue field}.}

Put $\mathcal S=\{AU_i:i\in J_0\}$ and let $G=\operatorname{im}(AQ)+\langle\mathcal S\rangle_O$. Divisibility in the valuation ring is a total preorder, so $i\notin J_0$ implies $z\mid t_i$. Thus after applying $A$ to $\operatorname{im}Q+\operatorname{im}B$ the images of all $t_iU_i$ lie in $G$ or $zO^J$. Together with $AB\equiv a\operatorname{Id}\pmod z$ this gives
\[
 aO^J\subseteq G+zO^J\subseteq G+\mathfrak m\,aO^J .
\]
Apply Nakayama's lemma to the finitely generated module $(G+aO^J)/G$ to get $aO^J\subseteq G$. By $|\mathcal S|\le|J_0|$ the number of generators satisfies the required bound as well.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L144}{Removing the precision error by Nakayama's lemma}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L162}{A generator bound from the approximate inverse}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/Depth.lean}{752}.}
\begin{lemma}[Total dimension of the deep-form filtration]
\label{lem:a-edge-deep-form-count}
\emitthmsource
Let $T$ be a \emph{Frobenius cycle} at the prime $p$, with coefficient field $\mathbf k$ of characteristic $p$. Write $\nu$ for the cycle length and $P$ for the Frobenius power. Take $0<2r\le k$ and degree $n$, and let $\mathcal B$ index monomials of degree $n$ in each of $\nu$ copies of $k$ variables. The row index $b$ of variable $(b,i)$ starts at zero, and the parity of the copy index $i$ alternates along the cycle. A variable is deep if $i$ is even and $b\ge r$, or if $i$ is odd and $b<r$. The depth of a monomial is its degree in the deep variables. Let $\mathcal D_\delta$ be the space of coefficient vectors whose every $g\in\mathrm{GL}_k(W)$ by $\rho(g)$ contains only monomials of depth at least $\delta$. Here $\rho(g)$ is the tensor product of the $n$-th symmetric powers, using $g$ under the embedding of every even copy and $(g^{-1})^\top$ for the odd copies. Then for every integer $x\ge0$,
\[
 \sum_{\delta=1}^x\dim_{\mathbf k}\mathcal D_\delta
 \le c_{\rm div}|\mathcal B|,
 \qquad
 c_{\rm div}=\nu n\left(\frac1{P^{2r}}+\frac{r^2}{kP}\right).
\]
\end{lemma}
\begin{proof}
Give each variable $(b,i)$ a real weight: $0$ for a variable that is not deep, $P^{-1}$ for a deep variable when $b<2r$, and $P^{-2r}$ when $b\ge2r$. Write $\operatorname{wt}(\beta)$ for the resulting weighted sum of the exponents of a monomial $\beta$. The weighted-degree lemma for deep forms shows that every nonzero $F\in\mathcal D_\delta$ has a nonzero coefficient at some monomial $\beta$ with $\operatorname{wt}(\beta)\ge\delta$. Projecting $F$ to the coefficients of these monomials is thus injective, giving
\[
 \dim\mathcal D_\delta
 \le \#\{\beta\in\mathcal B:\operatorname{wt}(\beta)\ge\delta\}.
\]
Sum over $\delta=1,\ldots,x$. Each fixed $\beta$ is counted at most $\lfloor\operatorname{wt}(\beta)\rfloor$ times, so the left-hand side is at most $\sum_\beta\operatorname{wt}(\beta)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Depth.lean\#L612}{Weighted degree of deep forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Depth.lean\#L755}{Summing dimensions}.}

In a single copy, permuting any two rows preserves $\mathcal B$, and each monomial has degree $n$ in that copy. The mean exponent of each variable is therefore $n/k$. Since the parity alternates, each row is deep in exactly half the copies, so
\[
 \begin{aligned}
 \frac1{|\mathcal B|}\sum_\beta\operatorname{wt}(\beta)
   &=\frac nk\cdot\frac{\nu}{2}
       \left(\frac{2r}{P}+\frac{k-2r}{P^{2r}}\right)\\
   &\le \nu n\left(\frac1{P^{2r}}+\frac{r^2}{kP}\right),
 \end{aligned}
\]
Here $r\ge1$ was used to deduce $r\le r^2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Depth.lean\#L62}{The number of deep copies for each row}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Depth.lean\#L690}{The mean exponent of one variable}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{876}.}
\begin{lemma}[A basis of starting functions and the endpoint colength]
\label{lem:a-edge-origin-basis}
\emitthmsource
Keep the notation for the Frobenius cycle, with coefficient ring $O$ now a valuation ring of characteristic zero and $p$ a nonunit of $O$. Let $w\in O$ be the element furnished by the cycle with $w^2=p$. Assume $0<2r\le k$, $0<\theta\le1$, $n^4\le q=P^\nu$, and $(\nu k\log q/\theta)^5P^{3r}\le n$. Take a set $V$ of starting points and a set $E_0$ of edges. Write $a(e)$ for the start of edge $e$ and $g(e)\in\mathrm{GL}_k(W)$ for its basis change. Suppose $e\mapsto(a(e),[g(e)^{-1}])$ surjects onto $V\times\mathcal P$, where $\mathcal P$ is the coset set of the quasiparabolic with block sizes $r,k-r$. Put $\Delta=\operatorname{diag}(w^{\operatorname{dep}(\beta)})$ and define edge restriction by
\[
 JF(e)=\Delta\rho(g(e))F(a(e)).
\]
The starting-function module is the saturation of the image of $J$ with respect to $w$:
\[
 \mathcal F_{\mathrm{orig}}
   =\{\psi\in O^{E_0\times\mathcal B}:
                          w^a\psi\in\operatorname{im}J
                          \text{ for some }a\ge0\}.
\]
Use divisibility of the determinant to measure \emph{colength}. Then there is a matrix $Q,R,d$ satisfying $\operatorname{im}Q=\mathcal F_{\mathrm{orig}}$, $RQ=1$, and $J=Qd$, and
\[
 \det d\mid w^{|V|\lfloor c_{\rm div}|\mathcal B|\rfloor}.
\]
\end{lemma}
\begin{proof}
Surjectivity from edges to starting points shows that $J$ has at least as many rows as columns. Over the valuation ring, take the Smith decomposition of $J$ and write
\[
 JU^{-1}=Q\operatorname{diag}(t_i),\qquad RQ=1,
 \qquad d=\operatorname{diag}(t_i)U ,
\]
Here $U$ is invertible and $i$ ranges over $V\times\mathcal B$. Each $t_i$ therefore divides every coordinate in column $i$ of $JU^{-1}$. For a start $v$ and any $\gamma\in\mathrm{GL}_k(W)$ there is an edge $e$ with $a(e)=v$ and $\gamma g(e)^{-1}$ in the specified quasiparabolic. For every element $u$ of this subgroup, depth scaling gives $\Delta\rho(u)=A_u\Delta$ with $A_u$ integral. Thus each coefficient of the component $F_i(v)$ of this column at $v$ satisfies
\[
 t_i\mid w^{\operatorname{dep}(\beta)}
               \bigl(\rho(\gamma)F_i(v)\bigr)_\beta .
\]
Let $x$ bound all depths. Taking $\gamma=1$ shows that $t_i$ divides $w^x$ times every coordinate of column $i$ of $U^{-1}$. Pairing with row $i$ of $U$ gives $t_i\mid w^x$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L323}{The quasiparabolic preserves the halfway depth lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L612}{Smith decomposition of edge restriction}.}

By the $t_i\mid w^x$, multiplying any $QF$ by $w^x$ puts it in $\operatorname{im}J$, so $\operatorname{im}Q\subseteq\mathcal F_{\mathrm{orig}}$. Conversely, if $w^a\psi\in\operatorname{im}J$ then $QR$ fixes $w^a\psi$. Cancel the nonzero scalar $w^a$ to obtain $QR\psi=\psi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L676}{Projection onto the starting-function module}.}

If $t_i\nmid w^\delta$, those divisibilities imply that for each starting point $v$ and each $\gamma$, the coefficients of monomials of depth at most $\delta$ in the $\gamma$-translate of $F_i(v)$ are all nonunits. A unit would cancel and give $t_i\mid w^\delta$. Thus the reduction of column $i$ belongs pointwise to the deep-form space $\mathcal D_{\delta+1}$ over the residue field. Since $U^{-1}$ is invertible, the columns remain independent there, so
\[
 \#\{i:t_i\nmid w^\delta\}\le |V|\dim\mathcal D_{\delta+1}.
\]
Put $s_i=\min\{s\ge0:t_i\mid w^s\}\le x$. Then $\sum_i s_i=\sum_{\delta=0}^{x-1}\#\{i:t_i\nmid w^\delta\}$, and $\det d$ agrees with $\prod_i t_i$ up to a unit. Hence
\[
 \det d\mid w^{\,|V|\sum_{\delta=1}^x\dim\mathcal D_\delta}.
\]
The residue field has characteristic $p$ and reduction preserves the Frobenius power $P$ of $T$. \statementref{Lemma}{lem:a-edge-deep-form-count} and rounding the sum of integer dimensions give the required exponent.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L654}{Counting deep forms from the Smith diagonal}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L886}{The determinant bound for the endpoint basis decomposition}.}
\end{proof}

In the Frobenius cycle, the coefficient representation $\rho(g)$ acts on even copies by the embedded $g$ and on odd copies by the embedded $(g^{-1})^{\mathsf T}$. For adjacent rows $r-1,r$, write $u_i=(r,i)$ and $\bar u_i=(r-1,i)$ and swap these two variables in the odd copies. If the cycle has length $\nu$ and $q=P^\nu$, then the \emph{defect} of an exponent $\beta$ along this root in copy $i$ is
\[
 \operatorname{def}_i(\beta)
   =\beta_{u_i}+\frac1{q-1}\sum_{j\in\mathbb Z/\nu}
        P^{[j-i]_\nu}\bigl(\beta_{u_j}-\beta_{\bar u_j}\bigr),
\]
Here $[j-i]_\nu$ is the representative in $0,\ldots,\nu-1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/TwistingData.lean\#L166}{Root defect weights and coefficient conditions}.}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/AveragingMap.lean}{566}.}
\begin{lemma}[Eliminating bad row weights with a Frobenius averaging matrix]
\label{lem:a-edge-average}
\emitthmsource
Let $W$ be a Frobenius cycle of $\nu=2h$ copies in the valuation ring $O$ of characteristic zero. Suppose $w^2=p$, with $p$ a nonunit in $O$, and $q=P^\nu$ the size of the residue field of $W$.
Let $\mathcal B$ index monomials of degree $n$ in each of $\nu$ copies of $k$ variables.
Use the block sizes $r,k-r$ with $1\le r<k$ and compute defects along the adjacent rows $r-1,r$.
Let $\nu k(h+2)n+n+k<P^h$. For each $c\ge0$ write $c_\ast=3kc$ and $c_0=k^2\log_p q$.
Then for the weighted pairing $\langle\ ,\ \rangle_b$ satisfying edge adjointness, there is an integral matrix $\mathrm{Av}$ such that
\[
 \begin{aligned}
 w^c&\mid (\rho(g)\mathrm{Av} F)_\beta
     &&\text{if $g$ is block diagonal and some $\operatorname{def}_i(\beta)>3c_\ast$},\\
 \langle\mathrm{Av} F,G\rangle_b
   &\equiv p^{\nu c_0}\langle F,G\rangle_b \pmod{w^c}
     &&\text{if $G$ is in the halfway lattice of every outgoing edge}.
 \end{aligned}
\]
\end{lemma}

\begin{proof}
Put $D=\nu nk(h+2)P^h$, so $D+k<P^{2h}=q$. Substitute generic matrices in the variables of each copy and apply the Frobenius substitutions to obtain polynomials in the matrix coefficients. Use finite-field averaging on generic matrices to choose a linear form $I_j$ for each $j$. It is invariant under block diagonal conjugation and kills monomials of row weight greater than $2c_\ast P^h$. On polynomials of degree at most $D$ whose bad row-weight coefficients vanish modulo $w^c$ for every conjugation, it agrees with $e=p^{c_0}\operatorname{ev}_{1}$ modulo $w^c$. The row weight is the degree in row $r$ minus that in row $r-1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/AveragingMap.lean\#L579}{Degree budget and selection of the averages}.}

For $J\subseteq\mathbb Z/\nu$ let $\mathrm{Av}_J$ be the coefficient operator obtained by applying $I_j$ to copy $j\in J$ and $e$ to the copies $j\notin J$, and take $\mathrm{Av}=\mathrm{Av}_{\mathbb Z/\nu}$. Consider a bad exponent $\beta$ of defect exceeding $3c_\ast$ in copy $i$. Keep copy $j=i-h$ and contract all others first. In the resulting generic matrix polynomial, the row weight divided by $P^h$ differs from $\operatorname{def}_i(\beta)$ by at most $c_\ast$ for any coefficient not divisible by $w^c$. These row weights are among those killed by $I_j$. Thus applying $I_j$ gives a value divisible by $w^c$. Invariance under block diagonal conjugation gives the calculation for every $\rho(g)\mathrm{Av}F$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/AveragingMap.lean\#L426}{Comparing row weights and defects}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/AveragingMap.lean\#L477}{Eliminating coefficients of large defect}.}

If $j\notin J$, the difference of the two pairings is $(I_j-e)\Psi$, where $\Psi$ is a polynomial of degree at most $D$ obtained by keeping copy $j$ and pairing with $G$. In each block diagonal conjugate of $\Psi$, a coefficient of row weight exceeding $2c_\ast P^h$ is a sum whose terms either have contraction coefficient divisible by $w^c$ or correspond to exponent $\beta$ of defect exceeding $c_\ast$ in copy $j+h$. In the latter case the large-defect pairing bound for the halfway lattice makes its pairing with $G$ divisible by $w^c$. Thus $(I_j-e)\Psi\equiv0\pmod{w^c}$. Add the copies successively to $J$ and sum the congruences. Using $\mathrm{Av}_{\varnothing}=p^{\nu c_0}I$ gives the second formula.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/AveragingMap.lean\#L512}{Congruence of the pairing when adding one copy}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/DefectCount.lean}{921}.}
\begin{lemma}[The quasiparabolic index and the dimension of bounded-defect forms]
\label{lem:a-edge-defect-count}
\emitthmsource
Over a coefficient field $\mathbf k$ of characteristic $p$ take Frobenius data with cycle length $\nu$ and residue field size $q=P^\nu$. Let $C_t$ be the space of degree $n$ in each copy with bounded defect: after any translate by the Levi group of block sizes $r,k-r$, the coefficients of defect exceeding $3t$ along any root $(r-1,r)$ in any copy vanish. Suppose $n>0$, $t\ge2(k+1)$, $\theta\le1$, and $8\nu kt P^{2r}\le\theta n$. If $\mathcal P$ is the corresponding quasiparabolic coset set, then
\[
 |\mathcal P|\dim_{\mathbf k} C_t
 \le (1+\theta)\binom{n+k-1}{k-1}^{\nu}.
\]
\end{lemma}

\begin{proof}
\phantomsection\label{par:a-stepanov-count}
\emph{Stepanov's count in the root lemma.} Let $W$ be a local ring with $q$ residue classes, let $\iota:W\to R$ be a homomorphism to a commutative ring, and let $a$ range over a set of representatives for the residue classes. If a nonzero polynomial $\Phi\in R[T]$ is divisible by $(T-\iota(a))^e$ for every $a$, where $e$ is a nonnegative integer, then $qe\le\deg\Phi$. Indeed, distinct representatives differ by units in $W$, so the monic factors are pairwise coprime. Their product divides $\Phi$ and has degree $qe$. This is the local form of the \hyperref[par:stepanov-method]{zero count in the preface}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/RootLemma.lean\#L58}{Counting zeros with multiplicity at residue classes}.}

Among the translates under $\mathrm{SL}_2(W)$ acting on the two adjacent rows, the root lemma picks a term $X^\beta$ minimizing the sum of the coefficient's $w$-adic order and the monomial weight. Write $\ell$ for the $w$-adic order of its coefficient. The proof makes a Frobenius substitution in the original polynomial and extracts the coefficient associated with $\beta$ to obtain a univariate auxiliary polynomial $\Phi$ modulo $w^{\ell+1}$. Let $d$ and $e$ be the pole and zero weights of $\beta$, respectively. Expansion at infinity gives $\deg\Phi\le d$ and identifies the coefficient of $T^d$ with the reduction of the selected coefficient, so $\Phi\ne0$. The Taylor expansions at the residue representatives give vanishing to order at least $e$. The two weights satisfy
\[
 \operatorname{def}_i(\beta)=\frac{e-d/q}{q-1}.
\]
Thus $qe\le\deg\Phi\le d$ implies $\operatorname{def}_i(\beta)\le0$. In the characteristic-$p$ case used here, applying this to the simple roots within the blocks yields a nonzero term of nonpositive defect along all these roots in a translate by a representative of a Levi flag. The lattice-point count below uses this fact.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/RootLemma.lean\#L873}{The auxiliary polynomial and degree comparison}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/RootLemma.lean\#L942}{The root lemma}, and \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L450}{The choice of a Levi flag representative}.}

Write $E=4tP^{2r}$, let $\mathcal L$ be the Levi group, and let $\mathcal I$ be the lower Iwahori, consisting of matrices reducing to lower triangular ones. Counting lattice points in the defect cone gives the upper bounds $D_i\in[1,n+E]$ for the copies, such that
\[
 \dim_{\mathbf k} C_t
 \le [\mathcal L:\mathcal L\cap\mathcal I]\,
       \operatorname{vol}(\mathcal D_0\cap S_D).
\]
Here $S_D$ is the region of nonnegative exponent vectors whose degrees in each copy lie in $[D_i-1,D_i]$, and $\mathcal D_0$ requires nonpositive defect at every adjacent root. The estimate combines degree-$n$ exponents and grid indices of denominator $q^j$ into translates and adds a fixed shift taking bounded defect into the zero-defect cone. Record the coefficients for each Levi flag and grid index, divide the lattice-point dimension bound by $q^{j k\nu}$, and pass to the limit. The intersection of the cone with the degree region is bounded with boundary of measure zero, so lattice-point density converges to volume.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L752}{Flags, grid indices, and the dimension bound}.}

Cyclic differences turn the zero-defect conditions into Pieri inequalities. The Pieri cone occupies fraction $\prod_{i=1}^k(q-1)/(q^i-1)$ of the volume of $S_D$. The quasiparabolic level index times the number of Levi flags is at most $\prod_{i=1}^k(q^i-1)/(q-1)$, since the block flag and parabolic coset determine the full flag. Thus multiplication by $|\mathcal P|$ leaves just $\operatorname{vol}(S_D)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L872}{The flag index}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L909}{The volume fraction of the cone in the degree region}.}

The interval width in each copy is $1$. Integrate over the last coordinate in the nonnegative orthant to bound the volume of each copy by $D_i^{k-1}/(k-1)!$. Multiply and use $D_i\le ne^{E/n}$ to get
\[
 \operatorname{vol}(S_D)\le e^{\nu(k-1) E/n}
           \bigl(n^{k-1}/(k-1)!\bigr)^{\nu}.
\]
By $2\nu k E\le\theta n$ the exponent $z=\nu(k-1)E/n$ satisfies $0\le z\le\theta/2\le 1/2$, hence $e^z\le1+2z\le1+\theta$. The claim follows from $n^{k-1}/(k-1)!\le\binom{n+k-1}{k-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L939}{The budget for increasing the degree}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{672}.}
\begin{lemma}[Edge congruence conditions and reduction spaces]
\label{lem:a-edge-condition}
\emitthmsource
Let $T$ be a Frobenius cycle from the local ring $W$ to the valuation ring $O$ of characteristic zero, of cycle length $\nu$, with $w^2=p$ and prime $p$ a nonunit in $O$. The cycle gives $\nu$ ring maps $\iota_i:W\to O$ satisfying $\iota_{i+1}(x)\equiv\iota_i(x)^P\pmod p$, where $P$ is a power of $p$ with $P\ge5$, and the residue field of $W$ has size $q=P^\nu$. Let $\mathcal B$ index monomials of degree $n$ in each of $\nu$ copies of $k$ variables. Assume
\[
 0<2r\le k,\quad 0<\theta\le1,\quad n^4\le q,\quad
 (\nu k\log q/\theta)^5 P^{3r}\le n .
\]
Put $c_0=k^2\log_p q$ and $c=5\nu c_0$, and let $\mathcal P$ denote the coset set of the quasiparabolic with block sizes $r,k-r$. Suppose weight $b,b'$ gives the adjoint pairing
\(\langle F,G\rangle_b=G^\top\operatorname{diag}(b)F\), satisfying $b_\beta b'_\beta=p^{\nu c_0}$. In the standard halfway lattice coordinates, put
\[
 \mathcal D=\{F\in O^{\mathcal B}:
       \Delta\rho(g)\Delta^{-1}F\in O^{\mathcal B}
            \text{ for every }g\in\mathrm{GL}_k(W)\},
 \qquad
 \Delta=\operatorname{diag}(w^{\operatorname{dep}(\beta)}).
\]
where $\Delta^{-1}$ is defined over the fraction field. This says $F$ belongs to the halfway lattices of all outgoing edges. Then there is a submodule $C\subseteq O^{\mathcal B}$, an averaging matrix $\mathrm{Av}$, and a subspace $S\subseteq\mathbf k^{\mathcal B}$ over the residue field $\mathbf k$ satisfying
\[
 \begin{gathered}
 \mathcal D+w^cO^{\mathcal B}\subseteq C,\qquad
 \mathrm{Av}\bigl(O^{\mathcal B}\bigr)\subseteq C,\\
 \langle \mathrm{Av}F,G\rangle_b
     \equiv p^{\nu c_0}\langle F,G\rangle_b \pmod{w^c}
          \quad (G\in\mathcal D),\\
 w^{c-1}F\in C\ \Longrightarrow\ \overline F\in S,\qquad
 |\mathcal P|\dim_\mathbf k S\le (1+\theta)|\mathcal B|.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Take $c_\ast=3kc$. Define $C$ by requiring that after each translate by the block diagonal group $\mathrm{GL}_r(W)\times\mathrm{GL}_{k-r}(W)$, every coefficient whose defect in some copy exceeds $3c_\ast$ belongs to $(w^c)$. Impose the same conditions on the reduced cycle but require those coefficients to vanish. This gives $S$, where the reduced cycle is obtained by composing each embedding of $T$ with $O\to\mathbf k$, and $\mathbf k$ has characteristic $p$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L667}{Characteristic of the residue field}.}

The large-defect pairing estimate gives $\mathcal D\subseteq C$. Since $\rho(g)$ is integral, we also have $w^cO^{\mathcal B}\subseteq C$. If $w^{c-1}F\in C$, for each relevant translate and monomial we obtain $w^c\mid w^{c-1}(\rho(g)F)_\beta$. Canceling $w^{c-1}$ gives $w\mid(\rho(g)F)_\beta$. Because $p$ is a nonunit, $w$ lies in the maximal ideal. Thus all these coefficients reduce to zero, which gives $\overline F\in S$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L773}{Coefficient conditions for the halfway lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L647}{Reduction after removing one level of precision}.}

As the parity alternates along the cycle, put $h=\nu/2$, an integer. The size assumptions give
\[
 \nu k(h+2)n+n+k<P^h.
\]
Indeed $n^4\le P^{2h}$ gives $n^2\le P^h$. By $n\ge(\nu k)^5$ and $\nu,k\ge2$, we have $h+2\le\nu k$, $k<n$, and $(\nu k)^2+2\le n$, so the left side is strictly below $((\nu k)^2+2)n\le n^2$. This meets the hypotheses for the averaging matrix. By \statementref{Lemma}{lem:a-edge-average}, the image of $\mathrm{Av}$ lies in $C$ and satisfies the claimed congruence modulo $w^c$ when paired with $\mathcal D$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L495}{The degree inequality for the averaging matrix}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/AveragingMap.lean\#L579}{The averaging matrix and its pairing congruence}.}

Finally the degree condition gives $8\nu k c_\ast P^{2r}\le\theta n$. We also have $c>0$ and $k\ge2$, so $c_\ast\ge 2(k+1)$. \statementref{Lemma}{lem:a-edge-defect-count} gives $|\mathcal P|\dim_\mathbf kS\le(1+\theta)|\mathcal B|$, and the preceding steps furnish the required data.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L577}{Degree bound for the defect threshold}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/DefectCount.lean\#L939}{Dimension of the reduced conditions and the quasiparabolic index}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L688}{Constructing the edge congruence conditions}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{944}.}
\begin{lemma}[An approximate inverse of the edge pairing]
\label{lem:a-edge-pairing-near-inverse}
\emitthmsource
Let $C,S,\mathrm{Av}$ satisfy \statementref{Lemma}{lem:a-edge-condition} and let $J$ be a finite coordinate set. Suppose $Q':O^J\to O^{(H\times\mathcal E)\times\mathcal B}$ has left inverse $R'$ and each local component of $Q'$ lies in $\mathcal D$. For each edge $e\in\mathcal E$ take an integral invertible auxiliary transformation $u_e$. Let $P_b$ apply $u_e\otimes\operatorname{diag}(b)$ edge by edge, and define
\[
 \mathrm{Add}=Q'^\top P_b,\qquad
 \mathrm{Inv}=\Bigl(\bigoplus_e
          u_e^{-1}\otimes\bigl(\mathrm{Av}\operatorname{diag}(b')\bigr)\Bigr)R'^\top ,
\]
where the local tensor coordinates use the same ordering. The image of $\mathrm{Inv}$ lies componentwise in $C$, and
\[
 \mathrm{Add}\,\mathrm{Inv}\equiv p^{2\nu c_0}\operatorname{Id}
         \pmod{w^c}.
\]
\end{lemma}
\begin{proof}
The factors $u_e$ and $u_e^{-1}$ in the product cancel. Thus entry $(i,j)$ of $\mathrm{Add}\,\mathrm{Inv}$ is the sum over $x\in H\times\mathcal E$ of
\[
 \left\langle\mathrm{Av}\bigl(\operatorname{diag}(b')R'_j(x)\bigr),
                      Q'_i(x)\right\rangle_b ,
\]
Here $Q'_i(x)$ and $R'_j(x)$ are the coefficient vectors of column $i$ of $Q'$ and row $j$ of $R'$, respectively, at $x$. Since $Q'_i(x)\in\mathcal D$, modulo $w^c$ each $\mathrm{Av}$ may be replaced by $p^{\nu c_0}$ times the identity. By $b_\beta b'_\beta=p^{\nu c_0}$ the same scalar appears again. The sum is therefore congruent modulo $w^c$ to
\[
 p^{2\nu c_0}\sum_x Q'_i(x)^\top R'_j(x)
    =p^{2\nu c_0}(R'Q')_{ji}
    =p^{2\nu c_0}\delta_{ij}.
\]
The approximate inverse first takes integral linear combinations with $u_e^{-1}$ on auxiliary coordinates edge by edge, then applies the averaging matrix on the coefficient coordinates. The result lies componentwise in $C$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L312}{Entrywise product of the pairing and the approximate inverse}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L958}{The approximate inverse congruence from the edge conditions}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{990}.}
\begin{lemma}[Additional generators for the edge pairing]
\label{lem:a-edge-few-generators}
\emitthmsource
Retain the setting of \statementref{Lemma}{lem:a-edge-condition}. Let $V,H,\mathcal E$ be a finite set with $|H\times\mathcal E|=|V|\,|\mathcal P|$ and put $\mathcal L=O^{V\times\mathcal B}$. Let $Q,Q'$ be maps from $\mathcal L$ to $O^{(H\times\mathcal E)\times\mathcal B}$, each with a left inverse and with image lying locally in $\mathcal D$. Continue to let $P_b$ apply $u_e\otimes\operatorname{diag}(b)$ edge by edge and put $A_0=Q'^\top P_bQ$. There is a finite set $\mathcal S\subseteq\mathcal L$ such that
\[
 |\mathcal S|\le\theta\,|V|\,|\mathcal B|,\qquad
 p^{2\nu c_0}\mathcal L\ \subseteq\ A_0\mathcal L+\langle\mathcal S\rangle_O .
\]
\end{lemma}
\begin{proof}
Use the left inverse of $Q'$ to construct $\mathrm{Inv}$ in \statementref{Lemma}{lem:a-edge-pairing-near-inverse}, and put $a=p^{2\nu c_0}$ and $z=w^{c-1}$. From $\nu c_0\ge2$ and $c=5\nu c_0$ we get
\[
 aw=w^{4\nu c_0+1}\mid w^{5\nu c_0-1}=z .
\]
Here $w$ lies in the maximal ideal and $\mathrm{Add}\,\mathrm{Inv}\equiv a\operatorname{Id}\pmod{w^c}$. The congruence therefore also holds modulo $z$. The image of $Q$ lies componentwise in $\mathcal D\subseteq C$, and that of $\mathrm{Inv}$ lies componentwise in $C$. Also $zh\in C$ implies $\overline h\in S$. This gives the hypotheses of the linear algebra lemma for the approximate inverse. It gives $\mathcal S$ satisfying the stated inclusion and
\[
 |V|\,|\mathcal B|+|\mathcal S|
   \le |H\times\mathcal E|\dim_\mathbf k S
   \le (1+\theta)|V|\,|\mathcal B|.
\]
The last step uses $|H\times\mathcal E|=|V|\,|\mathcal P|$ and the edge dimension bound. Rearranging gives the bound on $|\mathcal S|$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L413}{The pairing exponent is at least two}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1011}{Precision of the approximate inverse and additional generators}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{1066}.}
\begin{lemma}[Pairings and colengths of edge restriction]
\label{lem:a-edge-pairing-colength}
\emitthmsource
Let $T$ be a Frobenius cycle from a local ring $W$ to a valuation ring $O$ of characteristic zero, of cycle length $\nu$, with $p$ prime and a nonunit in $O$. Write $w=\sqrt p\in O$. Let $P$ be the Frobenius power of the cycle and $q=P^\nu$ the size of the residue field of $W$. Take rank $k$, degree $n$ in each copy, first block size $r$, and real $\theta$ satisfying
\[
 0<2r\le k,\qquad 0<\theta\le1,\qquad n^4\le q,
 \qquad \left(\frac{\nu k\log q}{\theta}\right)^5 P^{3r}\le n .
\]
Let $\mathcal B$ index monomials of degree $n$ in each of $\nu$ copies of $k$ variables, and put
\[
  c_0=k^2\log_p q,\qquad
  c_{\rm div}=\nu n\left(\frac1{P^{2r}}+\frac{r^2}{kP}\right).
\]
Let $\mathcal P$ be the coset set of the quasiparabolic of block sizes $r,k-r$, the subgroup of $\mathrm{GL}_k(W)$ whose upper right block reduces to zero. Take a finite set $V,H,\mathcal E$. For $e\in H\times\mathcal E$ give the starting points $a(e),a'(e)\in V$ of the original and dual edges and the respective basis changes $g(e),g'(e)\in\mathrm{GL}_k(W)$. Suppose the maps
\[
 e\longmapsto\bigl(a(e),[g(e)^{-1}]\bigr),\qquad
 e\longmapsto\bigl(a'(e),[g'(e)^{-1}]\bigr)
\]
both surject onto $V\times\mathcal P$ and $|H\times\mathcal E|=|V|\,|\mathcal P|$. Let $\rho$ denote the degree-$n$ representation of $T$ and $D_T$ the depth matrix with diagonal entries $w^{\operatorname{dep}(\beta)}$. Define the edge restriction $E,E'$ by
\[
 (EF)(e)=D_T\rho(g(e))F(a(e)),\qquad
 (E'F)(e)=D_T\rho(g'(e))F(a'(e)).
\]
Suppose weight $b,b'$ satisfies $b_\beta b'_\beta=p^{\nu c_0}$, and $\rho(g)$ and $\rho(g^\top)$ are adjoint for the pairing of weight $b$. For each original edge $e\in\mathcal E$ choose an integral invertible auxiliary transformation $u_e$. Let $P_b$ be the block operator applying $u_e$ and $\operatorname{diag}(b)$ on each edge. Put $\mathcal L=O^{V\times\mathcal B}$ and $A=E'^\top P_bE$. Then for every integer $s\ge0$ there exists $\lambda\in\mathbb N$ such that
\[
 \lambda\le(3c_{\rm div}+\theta s)\,|V|\,|\mathcal B|,
 \qquad
 \operatorname{ColengthDvd}\bigl(\mathcal L,A\mathcal L+p^s\mathcal L;p^\lambda\bigr).
\]
Here colength divisibility means that each finite family in $\mathcal L$ can be sent into the indicated submodule by an integral matrix whose determinant divides $p^\lambda$.
\end{lemma}
\begin{proof}
Put $d_{\mathcal L}=|V|\,|\mathcal B|$ and $K=\lfloor c_{\rm div}|\mathcal B|\rfloor$. Apply the starting-function basis lemma to each side to get $E=Qd$ and $E'=Q'd'$, where $Q,Q'$ each has a left inverse, their images are the starting-function modules on the two sides, and
\[
 \det d\mid w^{|V|K},\qquad
 \det d'\mid w^{|V|K},
\]
Hence $\det d'\det d\mid p^{|V|K}$. If $\psi$ lies in the starting-function module for the original edges, there exists $a,F$ with $w^a\psi=EF$. Fix edge $e$ and put $G=\rho(g(e))F(a(e))$. The original edges run over all parabolic cosets for each starting point, so $w^a\mid(\Delta\rho(\gamma)G)_\beta$ for every $\gamma,\beta$. Thus $\psi(e)=w^{-a}\Delta G$ lies in the intersection $\mathcal D$ of the halfway lattices. The dual edges are treated in the same way. The images of $Q,Q'$ therefore satisfy the edge congruence conditions at each edge. The pairing matrix factors as
\[
 A=d'^\top A_0d,\qquad A_0=Q'^\top P_bQ .
\]
Take the congruence conditions of precision $5\nu c_0$ for the edge data and the corresponding averaging operator. The additional-generator lemma for edge pairings gives a finite family $\mathcal S\subseteq\mathcal L$ satisfying\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L578}{Values of starting functions in the intersection of the halfway lattices}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1095}{Basis changes at the endpoints and generators for the middle factor}.}
\[
 |\mathcal S|\le\theta d_{\mathcal L},\qquad
 p^{2\nu c_0}\mathcal L\subseteq A_0\mathcal L+\langle\mathcal S\rangle_O .
\]

To combine the bounds, first $p^{2\nu c_0}\mathcal L\subseteq A_0\mathcal L+\langle\mathcal S\rangle_O$ gives colength dividing $(p^{2\nu c_0})^{d_{\mathcal L}}$. The image of matrix $d$ has colength in $\mathcal L$ dividing $\det d$. Map it by $A_0$ and add $\langle\mathcal S\rangle_O$ to reach $A_0d\mathcal L+\langle\mathcal S\rangle_O$, multiplying the colength by $\det d$. Next multiply each additional generator by $p^s$ to replace it by $p^s\mathcal L$ at the cost of another factor $(p^s)^{|\mathcal S|}$. Finally map by $d'^\top$ and enlarge $p^sd'^\top\mathcal L$ to $p^s\mathcal L$. The preceding colength for reaching $d'^\top\mathcal L$ divides $\det d'$. The product of the divisibility bounds is therefore\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L232}{Multiplication of colengths under the pairing factorization}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/Colength.lean\#L199}{The colength of the additional generators}.}
\[
 \det d'\det d\;p^{2\nu c_0 d_{\mathcal L}+s|\mathcal S|}.
\]

Thus we can take $\lambda=|V|K+2\nu c_0 d_{\mathcal L}+s|\mathcal S|$. The degree condition implies $\nu c_0\le c_{\rm div}$. Substitute $K\le c_{\rm div}|\mathcal B|$ and $|\mathcal S|\le\theta d_{\mathcal L}$ to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L561}{Upper bound for the polynomial pairing exponent}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1080}{Colength formula for the edge restriction}.}
\[
 \lambda\le c_{\rm div}d_{\mathcal L}
        +2c_{\rm div}d_{\mathcal L}+\theta s\,d_{\mathcal L}.
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean}{1158}.}
\begin{theorem}[An elementary divisor bound for the edge Hecke operator]
\label{thm:a-edge-elementary-divisors}
\emitthmsource
Use the cycle, size conditions, and notation of \statementref{Lemma}{lem:a-edge-pairing-colength}. Let $X$ be a finite vertex set and $H$ the basis index set of the free auxiliary module at each vertex, with $J:I\simeq\mathcal B\times H$. Index the edges entering $x\in X$ by $c\in\mathcal P$. Edge $e=(x,c)$ starts at $a(e)$, has source and target basis changes $\gamma_e$ and $h_c$, and acts on the auxiliary module by $u_e\in\mathrm{GL}_H(O)$. Suppose $[h_c^{-1}]=c$ and that $a(e)$ and $[(\gamma_e^\top)^{-1}]$ uniquely determine each edge. Define the \emph{edge Hecke operator} $A_T$ by sending the starting value along edge $e=(x,c)$ via
\[
 \bigl(\rho(\gamma_e)D_T^2\rho(h_c)\bigr)^\top\otimes u_e
\]
to the target, then summing over the edges entering $x$ and reordering the coordinates by $J$.

Suppose $f:(X\to O^I)\to\mathcal M$ and $Y:\mathcal M\to\mathcal M$ are $O$-linear maps satisfying $Yf=fA_T$, and write $L=\operatorname{im}f$. Then $YL\subseteq L$, and for every integer $s\ge0$ there exists $\lambda\in\mathbb N$ such that
\[
 \operatorname{ColengthDvd}(L,YL+p^sL;p^\lambda),
 \qquad
 \lambda\le (3c_{\rm div}+\theta s)\,|X|\,|I|.
\]
\end{theorem}
\begin{proof}
The size conditions give $1<n$, which together with $n^4\le q$ gives $n<q$. Choose a monomial pairing weight $b,b'$ of degree $n$ satisfying $b_\beta b'_\beta=p^{\nu c_0}$ and $\operatorname{diag}(b)\rho(g^\top)=\rho(g)^\top\operatorname{diag}(b)$. Put $V=H\times X$. Regard edge $e=(x,c)$ and auxiliary basis index $h\in H$ together as an edge coordinate. Take the original starting point and basis change to be $(h,a(e))$ and $\gamma_e^\top$, and the dual ones to be $(h,x)$ and $h_c$. The uniqueness assumption makes $(x,c)\mapsto (a(e),[(\gamma_e^\top)^{-1}])$ an injection of the finite set $X\times\mathcal P$ into itself and hence a surjection. The corresponding dual map is $(x,c)\mapsto(x,[h_c^{-1}])=(x,c)$. After adding $H$, the two sides still satisfy the surjectivity and cardinality conditions in the lemma.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/Edges.lean\#L458}{Pairing weights and adjointness}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1148}{Exhausting the cosets at the starts of original edges}.}

Write $B_b=\operatorname{diag}(b)$. Since $D_T$ and $B_b$ are diagonal, the two halfway depth matrices on an edge multiply to give
\[
  (D_T\rho(h_c))^\top B_b(D_T\rho(\gamma_e^\top))
    =\bigl(\rho(\gamma_e)D_T^2\rho(h_c)\bigr)^\top B_b .
\]
The auxiliary factor is still $u_e$. Summing over the edges gives the following identity for $A=E'^\top P_bE$ in \statementref{Lemma}{lem:a-edge-pairing-colength}.
\[
  \operatorname{regroup}(AF)
     = A_T\bigl(\operatorname{regroup}(B_bF)\bigr)
 \qquad\text{for every }F\in O^{V\times\mathcal B},
\]
Here $\operatorname{regroup}:O^{V\times\mathcal B}\simeq X\to O^I$ is induced by $J$, and $B_b$ acts by the monomial indices at each vertex.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L776}{The depth matrix identity on one edge}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L807}{Reordering after summing over all edges}.}

Take $\pi=f\circ\operatorname{regroup}$. By $Yf=fA_T$, its image $L$ is stable under $Y$. The identity also gives $\pi(AF)=Y\pi(B_bF)$ and hence $\pi(A\mathcal L)\subseteq YL$. Since $\pi$ surjects onto $L$, lift any finite family in $L$ to one in $\mathcal L$. Correct the lifted family by the matrix from \statementref{Lemma}{lem:a-edge-pairing-colength} and apply $\pi$. The corrected family then lies in $YL+p^sL$ and the determinant condition is preserved. Finally,
\[
 |V|\,|\mathcal B|=|H|\,|X|\,|\mathcal B|=|X|\,|I|,
\]
This gives the stated upper bound for the same $\lambda$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1166}{The elementary divisor theorem for the edge Hecke operator}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/MarkOperator.lean}{336}.}
\begin{lemma}[Colength of the Hecke operator for one marking]
\label{lem:a-mark-single-colength}
\emitthmsource
Fix a $p$-adic embedding. Let $\Lambda$ be a marking at $p$, with $w\in\Lambda$, and let $T_w=p^{A_w}H_{w,r_p}$ be the scaled Hecke operator, where $r_p=\lceil\log_p m\rceil$ and $A_w=a\,\#\{\tau\in\Phi_a:w_\tau=w\}$. Write $M_0$ for the local integral module of the full source space and let $u_0=\dim_{\mathbb C}U_0$. Then $T_w$ preserves $M_0$. For each $j_0\in\mathbb N$ there exists $i_0\in\mathbb N$ such that every finite family in $M_0$ can be sent into $T_wM_0+p^{j_0}M_0$ by an integral matrix with determinant dividing $p^{i_0}$, where
\[
 i_0\le
 \left(\frac{12A_w}{mp}+\frac{j_0}{m^2f}\right)u_0 .
\]
\end{lemma}
\begin{proof}
Write $o=\operatorname{ord}(\rho_p)$, $o_0=\operatorname{ord}(\rho_p\bmod q_0)$, and $h=o/o_0$, with $\rho_p$ as in \statementref{Lemma}{lem:a-exceptional-order}. Choose a place $\tau_0\in\Phi_a$ inducing $w$. The decomposition group of $E/\mathbb Q$ at $w$ is generated by Frobenius $c\rho_p$, with $c$ complex conjugation. Thus $\tau$ induces $w$ or $\bar w$ exactly when there exists $j$ with $\tau=\rho_p^j\tau_0$. These places lie in $\Phi_a$ exactly when $\rho_p^j\equiv1\pmod{q_0}$, or $o_0\mid j$. Thus the places of $\Phi_a$ inducing $w$ or $\bar w$ are precisely
\[
 \tau_i=\rho_p^{o_0 i}\tau_0\qquad (i\in\mathbb Z/h\mathbb Z).
\]
The places are distinct, so $h\le f$. Since $o_0$ is odd, even $i$ corresponds to $w$ and odd $i$ to $\bar w$. Since $m\mid o$, the number $h$ is even, and hence $A_w=ah/2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkOperator.lean\#L157}{Cyclotomic orbit inducing the conjugate pair}.}

Regard each $\tau_i$ as a complex embedding. When $i$ is odd, first compose $\tau_i$ with $c$, then compose with the fixed $p$-adic embedding. The resulting maps all induce the same place $w$. Each therefore maps the valuation ring of $w$ into the fixed $p$-adic valuation ring. Each successive map is obtained from the previous one by precomposing with the $o_0$-th Frobenius at $w$. Since $p$ is unramified in $E$, the element $p$ itself is a uniformizer at $w$. Modulo $p$ the adjacent maps differ by the $P_*=p^{o_0}$-th power, and the residue field has size $Q_*=p^o=P_*^h$. These maps with their alternating parities form the Frobenius cycle required by the elementary divisor theorem.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkOperator.lean\#L196}{The Frobenius cycle in the valuation ring}.}

In the coefficient valuation ring, $p$ is a nonunit and $\sqrt p$ is integral. Put $\theta=(m^2f)^{-1}$. Applying the elementary divisor theorem requires checking $0<r_p$, $2r_p\le k$, $0<\theta\le1$, and
\[
 a^4\le Q_*,
 \qquad
 \left(\frac{h k\log Q_*}{\theta}\right)^5P_*^{3r_p}\le a.
\]
The first three follow from the admissible scales and $1\le o_0\le r_p$. Also $m\mid o$ and $p\ge13$ give $Q_*\ge p^m\ge e^m$, and $a^4\le e^{5\ell}\le e^m$. Write $l_0=3^{\lfloor\log_3 s\rfloor+4}$. By $r_p\le l_0$, $P_*^{3r_p}\le x_1^{3l_0^2}\le\sqrt b$. Using $p<x_1$ gives $\log Q_*\le o_0h\log x_1$. Together with the scale bounds
\[
 \left(\frac{h k(o_0h\log x_1)}{\theta}\right)^5\sqrt b\le a,
\]
this proves both size conditions.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkOperator.lean\#L43}{Size conditions for the Frobenius cycle}.}

Choose a representative integral above $p$ for every double coset of the source level. Triviality of rational stabilizers identifies $M_0$ with the product of integral Weyl coordinates at these representatives. On the orbit $\{\tau_i\}$ the Weyl part of the source weight is a tensor product of $h$ symmetric powers of degree $a$. The weights at other places form the auxiliary factor. In the right-coset expansion of the Hecke operator, each rational edge matrix is integral invertible on the auxiliary factor. On the orbit factor, the matrix factors into integral basis changes at the ends and a depth operator in the middle, with two complementary depth scalings for the even and odd embeddings. Multiplying by $p^{A_w}$ turns the Hecke operator into an integral edge operator. \statementref{Theorem}{thm:a-edge-elementary-divisors} applies with degree $a$, first block size $r_p$, and Frobenius power $P_*$. It gives preservation of $M_0$ and a colength exponent at most
\[
 (3c_T+\theta j_0)u_0,\qquad
 c_T=h a\left(\frac{1}{P_*^{2r_p}}+\frac{r_p^2}{kP_*}\right),
\]
Here $u_0$ is the number of double cosets times the dimension of the Weyl module.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/HeckeEdges.lean\#L725}{Source coordinates and the edge Hecke operator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem.lean\#L1166}{Elementary divisor bound for the edge operator}.}

Finally $P_*\ge p$, $p^{r_p}\ge m$, and $r_p\ge1$ give $P_*^{2r_p}\ge mp$. The scales also give $mr_p^2\le k$ and hence $r_p^2/(kP_*)\le1/(mp)$. Thus
\[
 3c_T\le \frac{6ha}{mp}=\frac{12A_w}{mp}.
\]
Substituting in the elementary divisor bound gives the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkOperator.lean\#L108}{Simplifying the elementary divisor constant}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/LocalDivisibility.lean}{326}.}
\begin{lemma}[Colength of a product of Hecke operators at the marked places]
\label{lem:a-exceptional-hecke-colength}
\emitthmsource
Fix a $p$-adic embedding and let $M_0$ be the local integral module of the full source space $U_0$, with $u_0=\dim_{\mathbb C}U_0$. Let $\Lambda$ be a marking at $p$, with $A_w=a\,\#\{\tau\in\Phi_a:w_\tau=w\}$ and $r_p=\lceil\log_p m\rceil$. For $w\in\Lambda$ write $T_w$ for the $r_p$-th Hecke operator multiplied by $p^{A_w}$. Let $Y_\Lambda$ be their ordered product and put $j_p=\lceil2mfa/p\rceil$ and $d_p=fa\ell^2/p$. Then $Y_\Lambda^m$ preserves $M_0$, and there is $c\in\mathbb N$ with $c\le d_pu_0$ such that every finite family in $M_0$ can be sent by an integral matrix into
\[
 Y_\Lambda^m M_0+p^{j_p}M_0,
 \qquad\text{where the determinant of the matrix divides }p^c.
\]
\end{lemma}
\begin{proof}
By \statementref{Lemma}{lem:a-mark-single-colength}, $T_w$ preserves $M_0$. There is a nonnegative integer $c_w$ such that each finite family can be sent into $T_w M_0+p^{j_p}M_0$ by an integral matrix with determinant dividing $p^{c_w}$, and\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkOperator.lean\#L334}{Hecke colength for one marking}.}
\[
 c_w\le
  \left(\frac{12A_w}{mp}+\frac{j_p}{m^2f}\right)u_0 .
\]

First consider how to combine bounds under products. Suppose operators $V_1,V_2$ preserving $M_0$ have exponent bounds $c_1,c_2$ and the same allowed error $p^{j_p}M_0$. For a finite family $\boldsymbol v$ take an integral matrix $A$ such that
$A\boldsymbol v=V_1\boldsymbol x+p^{j_p}\boldsymbol e$ with each member of $\boldsymbol x,\boldsymbol e$ in $M_0$. Then take an integral matrix $B$ for $\boldsymbol x$ so that the members of $B\boldsymbol x$ lie in $V_2M_0+p^{j_p}M_0$. Since $V_1$ preserves $M_0$ and commutes with the action of the coefficient matrices,
\[
 BA\boldsymbol v=V_1(B\boldsymbol x)+p^{j_p}B\boldsymbol e
    \ \in\ (V_1V_2M_0+p^{j_p}M_0)^{\#\boldsymbol v}.
\]
Also $\det(BA)=(\det B)(\det A)\mid p^{c_1+c_2}$. Applying this argument successively in the product order gives an exponent at most $m\sum_{w\in\Lambda}c_w$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/Colength.lean\#L83}{Additivity of colength exponents under products}.}

Each $w\in\Lambda$ is induced by a place of $\Phi_a$, so $\#\Lambda\le f$. The subsets of $\Phi_a$ corresponding to the different $w$ are disjoint, hence $\sum_{w\in\Lambda} A_w\le af$. Using $j_p\le 2mfa/p+1$ gives
\[
 \begin{aligned}
 m\sum_{w\in\Lambda}
       \left(\frac{12A_w}{mp}+\frac{j_p}{m^2f}\right)
 &\le \frac{12af}{p}+\frac{1}{m}\left(\frac{2mfa}{p}+1\right)\\
 &=\frac{14fa+p/m}{p}
 \le \frac{fa\ell^2}{p}
 =d_p .
 \end{aligned}
\]
The penultimate inequality uses $p<x_1\le a$, $f,m\ge1$, and $\ell=\log b\ge128$. The last equality uses the exceptional-prime condition $p\not\equiv\pm1\pmod m$. Multiply by $u_0$ and use the exponent bound for one operator to obtain the required $c$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L285}{Computing the cost of the product}.}
\end{proof}

\section{Glued tensors, transfer operators, and local gains}
\label{sec:a-local-divisibility}

Expanding the glued tensor into tensor products of translated vacua lets us estimate the Weyl gauge along the chain, one lift at a time. At a marked place, Hecke transfer moves powers of the Hecke operators from the source forms to the kernel data. \statementref{Lemma}{lem:a-charged-schur-jet} of \chapref{chap:derivatives} then bounds the kernel derivatives.

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ChainDatumExpansion.lean}{324}.}
\begin{lemma}[Translation expansion of the glued tensor]
\label{lem:a-glued-translate-expansion}
\emitthmsource
Let $\Psi$ be chain data for twist $\vartheta$, with $\pi_N\bar\pi_N=N$, and write $q_\vartheta$ for the twist level norm. For a tuple $t=(t_j)_j$ of translations, write $\mathcal U(t)$ for the tensor of the vacua translated at the separate steps and $\mathcal G(t)$ for the tensor obtained by gluing adjacent steps in pairs. Put
\[
 \mathcal Y=\prod_{0\le i<m/2}\prod_{w\mid\pi_N}
                \mathbb F_N^{\,n_{2i+1}}.
\]
Each $y\in\mathcal Y$ defines a translation tuple $g(y)$ supported above $N$. At step $2i$ the last column has value $-\widetilde y_{i,w}/N$ at $w\mid\pi_N$, where $\widetilde y_{i,w}$ is a chosen integral lift of $y_{i,w}$. The last row at step $2i+1$ is its conjugate transpose, and all other entries are zero. Then
\[
 \sum_t\Psi(t)\mathcal G(t)
  =\sum_{t\in\operatorname{supp}\Psi}\Psi(t)
     \sum_{y\in\mathcal Y}\mathcal U\bigl(t+g(y)\bigr),
 \qquad
 \#\mathcal Y\le N^{fmn_m/2}.
\]
\end{lemma}
\begin{proof}
Each $t\in\operatorname{supp}\Psi$ is supported above $Mq_\vartheta$. Since $N$ and $Mq_\vartheta$ are coprime, $t_j$ is zero at every place above $N$. The column translation in the gluing is supported above $\pi_N$, and the conjugate row translation is supported above $\bar\pi_N$. Write $z_j$ for this translation at a given step. The Heisenberg product formula gives the phase from $\overline{t_j}\cdot z_j$. Conjugation preserves the places above $N$, so the pairing vanishes at each place. Two successive translations thus equal the single translation by $t_j+z_j$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L117}{Product of translations with disjoint supports}.}

For double step $i$, expand the gluing operator as a finite sum over $(y_{i,w})_{w\mid\pi_N}$. By the preceding argument the two factors in each term are the vacua translated by $t_{2i}+g(y)_{2i}$ and $t_{2i+1}+g(y)_{2i+1}$, respectively. Multilinearity gives $\mathcal Y$ as the index set over all double steps, so $\mathcal G(t)=\sum_y\mathcal U(t+g(y))$. Weight and sum with $\Psi(t)$ to get the identity. There are also $f$ places above $\pi_N$, each with residue field $\mathbb F_N$, hence
\[
 \#\mathcal Y=N^{f\sum_{i<m/2}n_{2i+1}}
       \le N^{fmn_m/2},
\]
Here we use monotonicity of the ranks, $n_{2i+1}\le n_m$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L134}{Expansion of one double step}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L198}{Counting the gluing classes}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L338}{Expansion of the full tensor}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ChainDatumExpansion.lean}{352}.}
\begin{lemma}[Weak chain data preserving the composite lift]
\label{lem:a-weak-chain-replacement}
\emitthmsource
For any chain data $\Psi$ for twist $\vartheta$, there are weak chain data $\Psi'$ with the following property for each source form $u\in U_0$. The composite lift from gluing $\Psi$ equals the restriction to $Y_m$ of the linear combination with coefficients $\Psi'$ of the chains of single-step lifts.
\end{lemma}
\begin{proof}
Retain the translation tuples and gluing classes of \statementref{Lemma}{lem:a-glued-translate-expansion} and define the finitely supported coefficients
\[
  \Psi'(z)=
    \sum_{\substack{t\in\operatorname{supp}\Psi,\ y\in\mathcal Y\\
                    t+g(y)=z}}
           \Psi(t).
\]
If $z\in\operatorname{supp}\Psi'$, then $g(y)$ vanishes at every finite place outside $q_\vartheta N$. Hence $\bar\pi_M z_j=\bar\pi_M t_j$ is integral at each such place, the required support condition for weak chain data. For any $p\nmid q_\vartheta$ and any $p$-adic place, each $\Psi(t)$ is integral, so $\Psi'(z)$ is integral. When the twist has no finite ramification, for every automorphism $\sigma$ of the complex field the triangle inequality and the original bound for the chain data give
\[
 \sum_z|\sigma(\Psi'(z))|
 \le \#\mathcal Y\sum_t|\sigma(\Psi(t))|
 \le M^{3fmn_m^2}N^{fmn_m}
 \le e^{x^{60}} .
\]
The last expression is the logarithmic size condition for $M,N$ and $x$ in the admissible data.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L249}{Admissible support after adding the translations}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L357}{The coefficients and their size bound}.}

Collecting terms with the same $z=t+g(y)$ gives
$\sum_z\Psi'(z)\mathcal U(z)=\sum_t\Psi(t)\mathcal G(t)$.
By definition of the chain data, the right-hand tensor is fixed by the joint action of the source and intermediate levels, with the identity at the last level. Splitting each pair of consecutive factors, the associativity isomorphism for tensor products carries each level action on a double step to the tensor product of the single-step Weil actions. Thus the single-step tensor on the left is also jointly invariant. With the coefficient properties, this makes $\Psi'$ weak chain data.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L295}{Joint invariance for double-step and single-step tensors}.}

Fix $u$ and send the two equal tensors into the same linear lifting map, which applies the theta kernels in succession on a pure tensor. The left side then gives the sum of chains of single-step lifts weighted by $\Psi'$. The right side gives the original glued lift. Apply the restriction from $X_m$ to $Y_m$ to both sides.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L376}{The lift identity from the tensor identity}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ChainDatumExpansion.lean}{414}.}
\begin{lemma}[Vacuum projection and the weak chain conditions on the original coefficients]
\label{lem:a-weak-chain-vacuum-projection}
\emitthmsource
For any chain data $\Psi$ for twist $\vartheta$, the unglued tensor $\sum_t\Psi(t)\mathcal U(t)$ formed with the original coefficients is jointly invariant under the levels. The original coefficients $\Psi$ meet the weak chain conditions.
\end{lemma}
\begin{proof}
At each step take the integral vacuum projection above $N$, averaging integral Heisenberg translations at those places with normalized measure. For $t\in\operatorname{supp}\Psi$, each $t_j$ is zero there, so that average fixes the translated vacuum. With an additional translate $z_j$, the projection multiplies by the indicator that $z_j$ is integral at those places. This follows by averaging an additive character over the integral translation lattice and using self-duality of the standard lattice.

For a gluing class $y_i$ of double step $i$, a nonzero residue class forces a nonintegral entry of the form $-\widetilde y/N$ in the last column at step $2i$ at the corresponding place. This term is killed by the vacuum projection. The zero class gives the original pair of translated vacua. Thus the projection on each double step returns the original unglued data. Taking tensor products over the double steps and summing with $\Psi(t)$ gives $\sum_t\Psi(t)\mathcal U(t)$ as the projection of the full glued tensor.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L56}{Invariance of the translated vacuum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L86}{Eliminating nonzero gluing classes}.}

The Weil action of each level preserves the integral translation lattice. Change variables in the averaging integral to see that the vacuum projection commutes with each level action, preserving joint invariance. Integrality of the original coefficients at all $p\nmid q_\vartheta$ is part of the chain data. Admissibility of the translations away from $q_\vartheta$ implies admissibility away from $q_\vartheta N$. In the absence of finite ramification of the twist, the original bound $M^{3fmn_m^2}$ is at most $e^{x^{60}}$ by the same logarithmic scale conditions. Thus $\Psi$ meets the weak chain conditions.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L390}{The projection commutes with the level action}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L421}{Weak chain conditions for the original coefficients}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ChainValuation.lean}{238}.}
\begin{lemma}[Multiplication of the gauges along the chain]
\label{lem:a-weak-chain-gauge}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ and let $p$ be a prime coprime to $q_\vartheta$. Let $\varphi_j(t)$ be the finite kernel datum at step $j$, namely the vacuum translated by $t_j$. Choose gauge base points $d_j$ at the levels and linear operators $A_j$ on the kernel data so that $A_j$ commutes with the joint action of the preceding and following levels on each datum $\varphi_j(t)$ in the support. If for each $t\in\operatorname{supp}\Psi$ the kernel at step $j$ for the new datum $A_j\varphi_j(t)$ has gauge multiplier at most $p^{r_j}$ from $d_j$ to $d_{j+1}$, the $\Psi$-weighted lift for those new data sends source forms of gauge at most $1$ at $d_0$ to forms of gauge at most $p^{\sum_{j<m}r_j}$ at $d_m$. If $d_j=1$ and $p\ne N$, the same bound holds after restriction from $X_m$ to $Y_m$.
\end{lemma}
\begin{proof}
The gauge at $d_j$ means the gauge of $u(g)$ for every finite point $g$ in the Weyl lattice determined by $gd_j$. The commutation condition lets the tensor map $\bigotimes_{j<m}A_j$ carry the jointly invariant tensor to another jointly invariant tensor. Thus the compact-level averages at each step combine in the class integral. At each stage $X_j$ with $j<m$, choose representatives $c_j$ of the rational-point and level double cosets. Every level is inside the principal congruence level and $n_j\le n_m$. The stabilizer criterion therefore gives trivial automorphism groups, so the weights in the class integral are all $1$. Thus at any finite point $g_m$ of $X_m$ the weighted lift chain has value
\[
 \sum_{(c_0,\ldots,c_{m-1})}\ \
 \sum_{t\in\operatorname{supp}\Psi}
 \Psi(t)\,K^{A,t}_{m-1}(g_m,c_{m-1})\cdots
 K^{A,t}_0(c_1,c_0)\,u(c_0),
\]
Here $K^{A,t}_j(g_{j+1},g_j)$ is the linear action of the single-step kernel for the new data $A_j\varphi_j(t)$ at the two specified points.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L156}{The class expansion at each stage and the trivial stabilizers}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L248}{Joint invariance of the new data}.}

In one term start from the gauge bound $1$ for $u(c_0)$. Each kernel increases it by a factor at most $p^{r_j}$, giving gauge at most $\prod_{j<m}p^{r_j}$ in the lattice at $g_md_m$ for the product. The coefficient $\Psi(t)$ is integral at the given $p$-adic place, so it does not increase the bound. The finite sum has the same bound by the ultrametric inequality. This holds for every $g_m$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L214}{Local gauges of products of kernels}.}

When $p\ne N$ the restricted value at $h$ is the value of $X_m$ at $\operatorname{diag}(h,1)$ times the integral branching matrix and a scalar formed from powers of embeddings of $\bar\pi_N$. The integral branching matrix maps the Weyl lattice into the target lattice. By $\pi_N\bar\pi_N=N$ the scalar is a unit at the $p$-adic place. Thus restriction does not increase the gauge with base point $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L349}{Restriction to $Y_m$}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L146}{Stepwise gauge bound for the restricted lift}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/LocalDivisibility.lean}{155}.}
\begin{lemma}[Standard data preserve integrality away from the level]
\label{lem:a-weak-chain-integral-away}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ with $p\nmid q_\vartheta$ and $p\notin\{N,d\}$. Then the restricted lift for $\Psi$ sends each integral source form to one with $p$-adic gauge at most $1$ at every point.
\end{lemma}
\begin{proof}
For any $t\in\operatorname{supp}\Psi$ the support condition ensures that $\bar\pi_Mt_j$ is integral at every finite place away from $q_\vartheta N$, in particular above $p$. Choose $\delta=\bar\pi_M$ clearing the translation denominators. The vacuum translated by $t_j$ hence belongs to the $\delta$-standard data, the module over the valuation ring generated by translates of the vacuum whose translation vectors become integral above $p$ after multiplication by $\delta$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L174}{Standard data from the support of weak chain data}.}

In the single-step gauge estimate for standard data, use extra Taylor scaling $\bar\delta$ to bound the multiplier by
\[
  \left(\frac{|\bar\delta|_p}{|d\bar\delta|_p}\right)^{b_{j+1}},
\]
Here $b_{j+1}$ counts the boxes in columns of height less than $n_{j+1}$ in the weight diagram at stage $j+1$. The absolute value is normalized by $|p|_p=p^{-1}$. By $\bar\delta\ne0$ and $p\ne d$ the ratio above is $1$, so we can take $r_j=0$ at every step. An integral source form has gauge at most $1$ at the identity base point. Apply \statementref{Lemma}{lem:a-weak-chain-gauge}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L161}{Integrality of the chain away from the level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Kernels/ThetaLiftGauge.lean\#L298}{Single-step gauge for standard data}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/LocalDivisibility.lean}{183}.}
\begin{lemma}[Unmarked divisibility at nonsplit primes]
\label{lem:a-weak-chain-unmarked-valuation}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ with restricted lift $\mathcal L_\Psi$. Take $p<x_1$, $\chi_K(p)\ne1$, and $p\nmid q_\vartheta$, and put
\[
 d_p=\frac{fa\ell^2}{p}
  \begin{cases}
   m,&p\equiv\pm1\pmod m,\\
   1,&p\not\equiv\pm1\pmod m,
  \end{cases}
 \qquad j_p=\left\lceil\frac{2mfa}{p}\right\rceil .
\]
For each integral source form $u$ we have at every point
\[
 \operatorname{Gauge}_p\bigl(\mathcal L_\Psi(u)\bigr)
 \le p^{m C_p(\varnothing)+d_p-\gamma_p},
 \qquad
 \operatorname{Gauge}_p\bigl(\mathcal L_\Psi(p^{j_p}u)\bigr)
 \le p^{d_p-\gamma_p}.
\]
\end{lemma}
\begin{proof}
By $p<x_1$, we have $p\nmid MN$. For every $t$ in the support, $\bar\pi_M$ is a unit at all places above $p$. Thus $t_j$ is itself integral there and each kernel is $1$-standard. Let $D_{p,j}(S')$ be the predicted divisibility bound at step $j$ after deleting the columns of height $1$ on $S'$, including the compensation for deleting columns and the logarithmic error. The standard-data estimate at a nonsplit prime gives a single-step gauge multiplier at most $p^{-D_{p,j}(\varnothing)}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L174}{Standard data without denominator clearing}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L66}{The single-step gain at a nonsplit prime}.}

Comparing the single-step predicted divisibility with the local gain gives
\[
 D_{p,j}(\varnothing)
 \ge \frac{\gamma_p}{m}-C_p(\varnothing)-\frac{fa\ell^2}{mp}
 \ge \frac{\gamma_p-d_p}{m}-C_p(\varnothing),
\]
The second inequality follows from $d_p\ge fa\ell^2/p$. The exponent from \statementref{Lemma}{lem:a-weak-chain-gauge} is $\sum_{j<m}-D_{p,j}(\varnothing)$ and so is at most $mC_p(\varnothing)+d_p-\gamma_p$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/JetExponent.lean\#L504}{Single-step predicted divisibility and collision terms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L190}{Divisibility along the unmarked chain}.}

For each fixed infinite place the collision terms use only exponents $e\ge1$, so sum to at most $\sum_{e\ge1}a/p^e=a/(p-1)\le 2a/p$. With at most $f$ places this gives $mC_p(\varnothing)\le j_p$. By linearity we can move $p^{j_p}$ to the output, multiplying its gauge by $p^{-j_p}$. Substitute in the first inequality to get the second.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L222}{An integer power that cancels all collisions}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Unramified/HeckeTransfer.lean}{495}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Unramified/HeckeTransfer.lean\#L413}{Hecke operator identities for the Weil kernel}.}
\begin{lemma}[Transfer of Hecke polynomials for an unramified local pairing]
\label{lem:a-unramified-pairing-hecke}
\emitthmsource
We use the Hecke operator form of the unramified theta correspondence. See Howe~\cite{Howe1979} and Kudla~\cite{Kudla1986} for the representation-theoretic background. Let $w$ be a split finite place with residue field of size $q$. Take Hermitian spaces $X,X'$ of ranks $n$ and $n+\delta$ and a Weil action $\omega$ determined by two base-change characters unramified at $w$. Write $a,b$ for the characters and $\upsilon$ for the splitting characters. Let their Frobenius scalars be $\alpha=q^{n/2}a^\flat_n(\varpi_w)$ and $\beta=q^{(n+\delta)/2}b^\flat_{n+\delta}(\varpi_w)$, with $a^\flat_N(y)=a(y/\bar y)\upsilon(y)^{-N}$ and the analogous definition of $b^\flat_N$. Suppose the finite data $\psi$ are fixed by the integral vacuum projection on $w,\bar w$. Let $L$ be a bilinear lift on a linear data space containing the Weil orbit of $\psi$, satisfying the following for the source representation $\pi$ and target representation $\rho$.
\[
 \rho(h)L(\psi,v)=L\bigl(\omega(g,h)\psi,\pi(g)v\bigr),
\]
Then whenever $v$ is fixed by the source maximal compact at $w$, the lift $L(\psi,v)$ is fixed by the corresponding target maximal compact. Define the source Hecke polynomial by
\[
 P_{w,X}(U)=\sum_{i=0}^{n}(-U)^i q^{\binom i2}T_{w,i}^{X},
\]
Define the target polynomial likewise. For $v$ as above,
\[
 P_{w,X'}(U)L(\psi,v)=
 \prod_{j=0}^{\delta-1}(1-q^j\alpha U)\,
 L\bigl(\psi,P_{w,X}(q^\delta\alpha\beta^{-1}U)v\bigr).
\]
\end{lemma}
\begin{proof}
First compute the Hecke polynomial acting on $\psi$ in the local Weil model. The double-coset sum of index $i$ is indexed by $i$-dimensional subspaces of the residue vector space. For an integral matrix $x:X\to X'$, inverse translation by a representative $\gamma_{U_0}$ of a subspace $U_0$ gives an integral matrix exactly when $U_0\subseteq\ker\bar x$. Conversely, since $\gamma_{U_0}$ is integral, integrality after inverse translation implies integrality of the original matrix. The target-group calculation uses the transpose $\bar x^\top$. The character value at the uniformizer and the vacuum scaling contribute weights $\alpha^{\dim U_0}$ and $\beta^{\dim U_0}$, respectively. Thus both polynomial actions are multipliers on the local matrix variable.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Unramified/HeckeTransfer.lean\#L305}{Subspace coset sums and vacuum translations}.}

Let $\bar x$ have rank $a_x$ and write $(Y;q)_d=\prod_{j=0}^{d-1}(1-q^jY)$. On integral matrices the multipliers for the target polynomial and the source polynomial at the conjugate place $\bar w$ are respectively
\[
 (\alpha U;q)_{n+\delta-a_x},\qquad
 (\beta U;q)_{n-a_x}.
\]
In fact, in the sum over subspace dimensions each $i$-dimensional subspace contributes $(-Y)^i q^{\binom i2}$. The finite-field binomial identity gives $(Y;q)_d$ after summing over all subspaces, where $d$ is the dimension of the kernel. Both multipliers vanish on nonintegral matrices. The factorization
\[
 (Y;q)_{n+\delta-a_x}
   =(Y;q)_\delta(q^\delta Y;q)_{n-a_x}
\]
gives the transfer identity on the local Weil data. The determinant characters on the integral vacuum are trivial on local units, so the maximal compacts on both sides fix $\psi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Unramified/HeckeTransfer.lean\#L413}{Frobenius scalars and the product factorization}.}

View $L(\psi,\cdot)$ as a linear map from the source space to the target. Equivariance turns the action of $(g,h)$ on the datum into composition with $\rho(h)$ on the left and $\pi(g)^{-1}$ on the right. The target polynomial therefore acts on the image and the source polynomial on the input. Inversion in the source action also exchanges the conjugate place $\bar w$ with $w$. In a split unitary group, the $\bar w$-component is the inverse transpose of the $w$-component. Inverting the double-coset representatives thus matches the Hecke sums. For $v$ spherical at $w$, compact factors do not affect the values. Apply the local data identity to $v$ to get transfer and sphericity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Unramified/SplitHecke.lean\#L436}{The adjoint of the source Hecke polynomial for the pairing}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Unramified/HeckeTransfer.lean\#L495}{Transfer through the bilinear lift}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{466}.}
\begin{lemma}[An integral Hecke polynomial for one theta lift]
\label{lem:a-marked-hecke-polynomial}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ with $p\nmid q_\vartheta$, and let $\Lambda$ be a marking at $p$ with $w\in\Lambda$. Denote by $q_w=z^2$ the residue field size of $w$, with $z$ a positive integer. Fix a $p$-adic embedding and put $\mathcal O_p=\{u\in\mathbb C:|\iota_p(u)|_p\le1\}$. Let $\Theta_e^x$ be the lift at step $e$ with translation datum $x$ in the support, and let $\delta=t+1$ be the rank difference. There is a polynomial $R_e(U)\in\mathcal O_p[U]$ independent of $x$ satisfying $R_e(0)=1$. Every input $\phi$ spherical at $w$ has spherical lift and satisfies
\[
 P_{w,X_{e+1}}(U)\Theta_e^x\phi
   =R_e(U)\,\Theta_e^x\bigl(P_{w,X_e}(z^\delta U)\phi\bigr).
\]
\end{lemma}
\begin{proof}
The marked place $w$ and its conjugate $\bar w$ are distinct. At both, $Mq_\vartheta N$ is a unit. The weak-chain support condition makes $x_e$ integral there, so the data are fixed by both vacuum projections. The extra tame data occur only at the chosen level and twist places, so the rank-twisted characters on both sides are unramified at $w$. Apply \statementref{Lemma}{lem:a-unramified-pairing-hecke} to $\Theta_e^x$, using Weil equivariance of the theta kernel at this step.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L387}{Unramifiedness of the rank-twisted characters}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L402}{The finite vacuum at marked places}.}

Write $\chi$ for the value of the base change of the step character at a uniformizer of $w$. It is a $p$-adic unit. By definition it is the character value at $a/\bar a$, where the finite idele $a$ is the uniformizer only at $w$. The character weight formula gives the $p$-adic absolute-value exponent as the difference between the total weights of the infinite places inducing $w$ and $\bar w$, which is zero. Since both consecutive ranks are even, the rank-twisted Frobenius scalars are $z^{n_e}\chi$ and $z^{n_{e+1}}\chi$. In the transfer formula the source variable is then scaled by
\[
 q_w^\delta\frac{z^{n_e}\chi}{z^{n_{e+1}}\chi}=z^\delta.
\]
The extra polynomial factor is
\[
 R_e(U)=\prod_{j=0}^{\delta-1}\bigl(1-q_w^jz^{n_e}\chi\,U\bigr),
\]
Its coefficients are integral and its constant term is $1$. It depends only on the character and place for this step, hence is independent of $x$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L420}{Norm of the character value at the uniformizer}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L475}{The integral Hecke polynomial for a single step}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{623}.}
\begin{lemma}[Coefficients and cost in powers of $p$ for one transfer step]
\label{lem:a-marked-hecke-one-step-cost}
\emitthmsource
Retain the preceding setting, put $r_p=\lceil\log_p m\rceil$ and $b_p=fr_pt$, and write $T_i^{(e)}$ for the index-$i$ Hecke operator at $w$. Spherical inputs have spherical images under $\Theta_e^x$. For each step $e$ there are integral coefficients $d_e(i,i')\in\mathcal O_p$ independent of $x$ such that, for $0\le i\le r_p$ and each $\phi$ spherical at $w$,
\[
 \sum_{i'=0}^{i}d_e(i,i')\,T_{i'}^{(e+1)}(\Theta_e^x\phi)
      =p^{b_p}\Theta_e^x(T_i^{(e)}\phi).
\]
\end{lemma}
\begin{proof}
By $R_e(0)=1$, the series $R_e(U)$ is invertible in $\mathcal O_p[[U]]$. Write $a_h=[U^h]R_e(U)^{-1}$. Multiply the single-step polynomial identity by $R_e(U)^{-1}$, extract the coefficient of $U^i$ and multiply by $(-1)^i$. Retaining only terms with $i'\le i$ gives
\[
 \sum_{i'=0}^{i}
    (-1)^{i+i'}a_{i-i'}q_w^{\binom{i'}2}\,T_{i'}^{(e+1)}(\Theta_e^x\phi)
  =z^{(t+1)i}q_w^{\binom i2}\,\Theta_e^x(T_i^{(e)}\phi)
 \quad (i\le n_e).
\]
All coefficients on the left belong to $\mathcal O_p$ and are independent of $x$. To compare coefficients in the identity for all $U$, apply any linear functional on the target. This gives a scalar polynomial identity over the infinite field $\mathbb C$. Inverting the formal power series completes the argument.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L550}{Coefficients of the inverse power series}.}

The local degree of a marked place is even, so write it as $q_w=p^{2h}$. It is the order of $-p$ in the group of infinite places, hence $2h\le f$. Take $z=p^h$. The scaling on the right above simplifies to
\[
 z^{(t+1)i}q_w^{\binom i2}
  =p^{h i(t+i)}.
\]
The scales give $r_p\le t$ and $r_p\le k\le n_e$, hence when $i\le r_p$,
\[
 h i(t+i)\le2h\,r_pt\le fr_pt=b_p.
\]
Multiply the coefficients by the integer $p^{b_p-h i(t+i)}$ to obtain the required integral coefficients $d_e(i,i')$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L457}{Even local degree at a marked place}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L608}{Integer power bound for single-step scaling}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L634}{A uniform single-step transfer cost}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{668}.}
\begin{lemma}[Iterating Hecke transfer along the lift chain]
\label{lem:a-marked-hecke-chain-transfer}
\emitthmsource
Keep the marked place and weak chain data, and write $C_e^x$ for the first $e$ lifts with data $x$. For each $e$ there are coefficients $c_e(i)\in\mathcal O_p$ independent of $x$ such that for every source form $\phi$ spherical at $w$, the image $C_e^x\phi$ is still spherical and
\[
 \sum_{i=0}^{r_p}c_e(i)\,T_i^{(e)}(C_e^x\phi)
     =p^{e b_p}\,C_e^x(T_{r_p}^{(0)}\phi).
\]
\end{lemma}
\begin{proof}
When $e=0$ take $c_0(i)=\mathbf 1_{i=r_p}$. Suppose the identity holds for $e$. The single-step sphericity result makes $C_{e+1}^x\phi=\Theta_e^x(C_e^x\phi)$ spherical. Apply $\Theta_e^x$ to the identity at step $e$ and multiply by $p^{b_p}$. Apply \statementref{Lemma}{lem:a-marked-hecke-one-step-cost} to each $i$ and exchange the two finite sums to give coefficient $i'$ as
\[
 c_{e+1}(i')=\sum_{i=i'}^{r_p}c_e(i)d_e(i,i').
\]
The terms are integral and independent of $x$, and so are the new coefficients. The right-hand exponent becomes $(e+1)b_p$, completing the induction.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L679}{Preserving sphericity and collecting coefficients step by step}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{758}.}
\begin{lemma}[A uniform Hecke transfer exponent for one marked place]
\label{lem:a-single-mark-hecke-transfer}
\emitthmsource
Retain the setting and write $E_p^{\rm tr}=r_pf(n_m+r_p)$. Each original datum $\varphi_j(x)$ is fixed by the target maximal compact at $w$. For each $j$ there are coefficients $c_i$ independent of $x$, all in $\mathcal O_p$ when $j<m$, such that every source form $\phi$ spherical at $w$ satisfies
\[
 \sum_{i=0}^{r_p} c_i\,T_i^{(j+1)}(C_{j+1}^x\phi)
    =p^{E_p^{\rm tr}} C_{j+1}^x(T_{r_p}^{(0)}\phi).
\]
\end{lemma}
\begin{proof}
At $w$ the original datum is the vacuum. The target maximal compact acts on it through an unramified determinant character, which takes the value $1$ on local units. Thus the datum is spherical. The preceding lemma for the chain up to stage $j+1$ supplies coefficients $c_{j+1}(i)$ and transfer exponent $(j+1)b_p$. Set
\[
 c_i=p^{E_p^{\rm tr}-(j+1)b_p}c_{j+1}(i)
\]
to obtain the identity. For $j<m$, since $n_m=k+m(t+1)$, we have $(j+1)t\le mt\le n_m$ and hence
\[
 (j+1)b_p\le fr_p n_m\le fr_p(n_m+r_p)=E_p^{\rm tr}.
\]
The additional power of $p$ is nonnegative, so $c_i$ is integral.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L741}{The vacuum at a marked place is spherical}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L770}{The transfer theorem for one marked place}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{251}.}
\begin{lemma}[Counting boxes at a marked neighboring point]
\label{lem:a-marked-neighbor-box-count}
\emitthmsource
Let $\Lambda$ be a marking. Fix a $p$-adic embedding and write $S_\Lambda=\{\tau:w_\tau\in\Lambda\}$ and $S_\Lambda^-=\{\tau:\bar w_\tau\in\Lambda\}$. For each $w\in\Lambda$ take a subset $J_w$ of at most $r$ basis indices of $X_{j+1}$. If $\tau\in S_\Lambda$ put $J_\tau=J_{w_\tau}$, if $\tau\in S_\Lambda^-$ put $J_\tau=J_{\bar w_\tau}$, and otherwise put $J_\tau=\varnothing$. Define
\[
 \begin{aligned}
 e(\tau,b)&=\mathbf 1_{\tau\in S_\Lambda,\ b\in J_\tau}
              -\mathbf 1_{\tau\in S_\Lambda^-,\ b\in J_\tau},\\
 c(\tau,h,b)&=\mathbf 1_{\tau\in S_\Lambda,\ h=1,\ b\notin J_\tau}
              +\mathbf 1_{\tau\in S_\Lambda^-,\ b\in J_\tau}.
 \end{aligned}
\]
Then for every target tableau $I'$, the sum of $e+c$ over its boxes is at most
\[
 \sum_{w\in\Lambda}s_w+r\sum_{\tau\in S_\Lambda}c_j(\tau),
 \qquad s_w=a\,\#\{\tau\in\Phi_a:w_\tau=w\},
\]
Here $c_j(\tau)$ counts the columns of height below $n_{j+1}$ and different from $1$.
\end{lemma}
\begin{proof}
If $\tau\in S_\Lambda^-$, the contribution $e=-1$ occurs exactly in the marked rows, whose correction is $1$. The sum is zero, and both terms vanish outside the two subsets. For $\tau\in S_\Lambda$ a column of height $1$ contributes $1$ whether or not its row entry is in $J_\tau$. These columns occur only in $\Phi_a$, with $a$ columns at each place. Other low columns contribute $1$ only for row entries in $J_\tau$. Since row entries within each tableau column are distinct, one column contributes at most $|J_\tau|\le r$. Summing over places and grouping columns of height $1$ by induced place gives $\sum_w s_w$. The remaining low columns give the second term.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L115}{Counting boxes in one column}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L256}{Exponents and total corrections at the neighboring point}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{292}.}
\begin{lemma}[The single-step gauge at marked double-coset points]
\label{lem:a-marked-neighbor-jet-gauge}
\emitthmsource
Let $\Lambda$ be a marking and suppose $r_p=\lceil\log_p m\rceil$. For each $w\in\Lambda$ choose a component in the $\operatorname{diag}(\varpi_w1_{i_w},1)$ double coset with $i_w\le r_p$. Use the unitary condition to take the corresponding component at the conjugate place and take the identity at other places. This gives a finite target point $g$. If the finite datum $\psi$ at step $j$ is $1$-standard, the theta kernel for $\omega(1,g)\psi$ has gauge multiplier between the identity base points at most
\[
 p^{\,\sum_{w\in\Lambda}s_w+
      r_p\sum_{\tau\in S_\Lambda}c_j(\tau)-D_{p,j}(S_\Lambda)}.
\]
Here $D_{p,j}(S_\Lambda)$ is the predicted lower bound after removing height-$1$ columns on $S_\Lambda$ and including the deletion correction and logarithmic error.
\end{lemma}
\begin{proof}
The marked place is unramified, so we may take $p$ as local uniformizer. At each $w$ write $g_w$ as an integral invertible factor, a diagonal factor, and another integral invertible factor. On a set of indices with $|J_w|=i_w$ the diagonal entries are $p$, and elsewhere they are $1$. The unitary condition gives entries $p^{-1}$ at the conjugate place. The weight embedding reads the conjugate of $w_\tau$, so place $\tau$ sees the entry $p^{-e(\tau,b)}$, with $e$ from \statementref{Lemma}{lem:a-marked-neighbor-box-count}. There are two contributions in the Weyl representation. First, for each marked finite place the infinite places inducing it and those inducing its conjugate have the same distribution of lift character weights, so the total determinant exponent is zero. The remaining gauge factor is $p^{\sum_{I'} e(\tau,b)}$, with the sum over the boxes of the target tableau.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L179}{Integral basis changes for the double coset}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L213}{Images of the diagonal entries under the weight embeddings}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L240}{Cancellation of determinant weights}.}

Use $c(\tau,h,b)$ of \statementref{Lemma}{lem:a-marked-neighbor-box-count} for the corrections on the boxes. As the marked prime is inert in $K$, every allowed partner exponent is odd and the places induced by $\tau'$ and $w_\tau$ are conjugate. Thus $\tau\in S_\Lambda$ implies $\tau'\in S_\Lambda^-$ and $J_\tau=J_{\tau'}$. If $b\notin J_\tau$, columns of height $1$ on $\tau$ supply the correction, while if $b\in J_\tau$ every height on $\tau'$ does. If $h=1$ and $\tau'\in S_\Lambda$, swap the two places. This proves the partner conditions for the weighted Schur derivatives.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L141}{Valuation corrections for partner places}.}

The integral basis changes preserve standard data. By \statementref{Lemma}{lem:a-charged-schur-jet} the $(I',I)$ entry of the derivative matrix between integral bases has absolute value at most $p^{\sum_{I'}c(\tau,h,b)-D_{p,j}(S_\Lambda)}$. The diagonal Weyl factor changes the exponent to $\sum_{I'}(e+c)-D_{p,j}(S_\Lambda)$. Counting boxes and using $|J_w|\le r_p$ gives the claimed exponent. Finally, weak approximation at finite places and kernel equivariance reduce the gauge at any point to this integral-basis matrix norm estimate, so the bound is uniform.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Kernels/ThetaLiftGauge.lean\#L186}{Bounding the kernel gauge by a diagonally weighted derivative matrix}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L304}{The single-step gauge at a marked neighboring point}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{868}.}
\begin{lemma}[Transferring marked Hecke operators to the single-step kernel]
\label{lem:a-marked-hecke-datum-transfer}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ with $p\nmid q_\vartheta$ and let $\Lambda$ be a marking at $p$, so $p<x_1$ is exceptional and nonsplit, $\Lambda$ is disjoint from its conjugate, and each of its places is induced by an infinite place of $\Phi_a$. Put $r_p=\lceil\log_p m\rceil$ and $E_p^{\rm tr}=r_p f(n_m+r_p)$ and let $s_w=a\#\{\tau\in\Phi_a:w_\tau=w\}$ denote the Hecke scaling exponent of $w\in\Lambda$. Put $Y_w=p^{s_w}T_{w,r_p}^{(0)}$, where $T_{w,i}^{(j)}$ is the Hecke operator on $X_j$ at $w$ defined by $\operatorname{diag}(\varpi_w1_i,1)$. Let $S_\Lambda$ be the set of infinite places inducing places in $\Lambda$ and set
\[
 H_{\Lambda,j}
   =r_p\sum_{\tau\in S_\Lambda}c_j(\tau)-D_{p,j}(S_\Lambda),
\]
Here $c_j(\tau)$ counts columns of height below $n_{j+1}$ and different from $1$. For an ordered list $L$ of distinct places in $\Lambda$, write $Y_L=\prod_{w\in L}Y_w$ with product in the specified order. Fix step $j$, write $\varphi_j(t)$ for the original finite datum at step $j$, and $C_j^t$ for the first $j$ lifts with the original data. There is a linear operator $A_{j,L}$ on kernel data satisfying the following for each $t\in\operatorname{supp}\Psi$.
\begin{enumerate}
\item On $\varphi_j(t)$, the operator $A_{j,L}$ commutes with the Weil actions of the full finite unitary group of $X_j$ and the standard integral level of $X_{j+1}$.
\item For every source form $u\in U_0$, lifting $C_j^t u$ with $A_{j,L}\varphi_j(t)$ gives precisely $C_{j+1}^t(Y_Lu)$.
\item Suppose $j<m$. Use the identity at $w\in L$ and take at each $w\in\Lambda\setminus L$ a point of the double coset corresponding to $0\le i_w\le r_p$. Assemble these and their unitary conjugate components into a finite target point $g$. After applying the Weil action of $g$ to $A_{j,L}\varphi_j(t)$, the kernel has gauge multiplier at most $p^{\beta_L}$, where
\[
  \beta_L=\sum_{w\in L}(E_p^{\rm tr}-s_w)
                +\sum_{w\in\Lambda}s_w+H_{\Lambda,j}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Induct on the ordered list $L$. When $L$ is empty take $A_{j,\varnothing}=1$, which gives the first two properties by definition. Since the small nonsplit prime $p$ does not divide $MN$ and $p\nmid q_\vartheta$, the original data are $1$-standard. For the double-coset translations at all marked places, \statementref{Lemma}{lem:a-marked-neighbor-jet-gauge} gives gauge multiplier
\[
 p^{\sum_{w\in\Lambda}s_w+H_{\Lambda,j}} .
\]
The estimate factors each double-coset representative into left and right integral factors and a diagonal factor, then uses the weight exponents of the boxes and the valuations of the Taylor coefficients. The total cost of the two contributions is at most
$\sum_{w\in\Lambda}s_w+r_p\sum_{\tau\in S_\Lambda}c_j(\tau)$, with divisibility $D_{p,j}(S_\Lambda)$ from the Taylor coefficients.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L304}{The single-step estimate at double-coset points}.}

Now suppose $L=(w,L')$ with $w\notin L'$ and put $\varphi'=A_{j,L'}\varphi_j(t)$. The original datum is fixed by the target maximal compact at $w$. The first induction property makes $\varphi'$ fixed by it as well. \statementref{Lemma}{lem:a-single-mark-hecke-transfer} gives coefficients $c_i$ independent of $t$, all $p$-adically integral when $j<m$, such that for any source form $z$ spherical at $w$,
\[
 \sum_{i=0}^{r_p}c_iT_{w,i}^{(j+1)}(C_{j+1}^t z)
   =p^{E_p^{\rm tr}}C_{j+1}^t(T_{w,r_p}^{(0)}z).
\]
The target Weil representation gives the Hecke operator for the same double coset on the kernel data. Write it as $\mathsf T_{w,i}$ and define
\[
 A_{j,L}
   =\left(\sum_{i=0}^{r_p}
       c_i p^{s_w-E_p^{\rm tr}}\mathsf T_{w,i}\right) A_{j,L'} .
\]
The Hecke sum commutes with the source action. On $\varphi'$ spherical at $w$ it also commutes with the target integral level, which permutes the compact cosets used in the sum. Together with the first induction property, this gives the required commutation for $A_{j,L}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L770}{Single-marking transfer and integrality of coefficients}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L812}{The target integral level and the Hecke sum}.}

Target translation equivariance of the theta kernel moves $\mathsf T_{w,i}$ from the data to the lift, giving $T_{w,i}^{(j+1)}$. The second induction property says that lifting $C_j^tu$ with $\varphi'$ gives $C_{j+1}^t(Y_{L'}u)$. The source form $Y_{L'}u$ is still of source level, so it is spherical at $w$. Apply transfer and multiply by $p^{s_w-E_p^{\rm tr}}$ to obtain $C_{j+1}^t(Y_wY_{L'}u)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L830}{Equivariance moves the Hecke sum to the lift value}.}

Finally, take $g$ from the third property. In expanding $\mathsf T_{w,i}$ each coset representative can be absorbed into the $w$ component of $g$. Since the original $w$ component is $1$, the new point remains the identity at $L'$ and lies in the index-$i$ double coset at $w$. Apply the third induction property. Multiplication by $c_i p^{s_w-E_p^{\rm tr}}$ increases the gauge by a factor at most $p^{E_p^{\rm tr}-s_w}$. The ultrametric inequality gives
$p^{\beta_{L'}+E_p^{\rm tr}-s_w}=p^{\beta_L}$. This completes the induction.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L844}{Combining the double-coset representatives}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L888}{Induction on the list of marked places}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean}{975}.}
\begin{lemma}[Restricted lifts of marked Hecke powers]
\label{lem:a-marked-hecke-chain-gauge}
\emitthmsource
Let $\Psi$ be weak chain data for twist $\vartheta$ with $p\nmid q_\vartheta$, and let $\Lambda$ be a marking at $p$. In the notation above take $Y_\Lambda=\prod_{w\in\Lambda}Y_w$ and write $\mathcal L_\Psi$ for the restricted lift given by $\Psi$. For every integral source form $u$, at every point we have
\[
 \operatorname{Gauge}_p\bigl(\mathcal L_\Psi(Y_\Lambda^m u)\bigr)
 \le p^{\sum_{j<m}(\#\Lambda\,E_p^{\rm tr}+H_{\Lambda,j})}.
\]
\end{lemma}
\begin{proof}
Take an ordered list of all $\Lambda$ and let $A_j$ be the operator from \statementref{Lemma}{lem:a-marked-hecke-datum-transfer}. The exponent in its third property for $g=1$ simplifies to
\[
 \sum_{w\in\Lambda}(E_p^{\rm tr}-s_w)+\sum_{w\in\Lambda}s_w+
 H_{\Lambda,j}=\#\Lambda\,E_p^{\rm tr}+H_{\Lambda,j}.
\]
The preceding and following levels lie in their standard integral levels. The first property therefore gives commutation of $A_j$ with those levels on the original data.

Fix $t\in\operatorname{supp}\Psi$ and write $\widehat C_j^t$ for the operator of the first $j$ lifts with new data $A_i\varphi_i(t)$. Induction on $j$ gives
\[
 \widehat C_j^t u=C_j^t(Y_\Lambda^j u).
\]
For $j=0$ both sides are $u$. Suppose the identity holds for $j$. Substitute the right side into the next lift and apply the second property of \statementref{Lemma}{lem:a-marked-hecke-datum-transfer} to the source form $Y_\Lambda^ju$. This gives $C_{j+1}^t(Y_\Lambda^{j+1}u)$. Take $j=m$, sum with weights $t$, and restrict to $Y_m$. Thus $\mathcal L_\Psi(Y_\Lambda^mu)$ is the restriction obtained by lifting $u$ with the new data.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L1011}{Moving the Hecke powers to the data step by step}.}

Since $u$ is integral, its gauge at the identity base point is at most $1$. Apply the chain gauge bound of \statementref{Lemma}{lem:a-weak-chain-gauge} to obtain the sum of the single-step exponents. Since the marked prime satisfies $p\ne N$, restriction preserves the bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L984}{The gauge bound for marked Hecke powers}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/LocalDivisibility.lean}{372}.}
\begin{lemma}[Composite-lift divisibility on the full-marking submodule]
\label{lem:a-full-mark-valuation}
\emitthmsource
Let $\Lambda$ be a full marking at $p$, with $Y_\Lambda$, $j_p$, $M_0$, and $d_p$ as in \statementref{Lemma}{lem:a-exceptional-hecke-colength}, and retain the local gain $\gamma_p$. For every twist with level norm coprime to $p$ and each of its chain data, the composite lift on
\[
 Y_\Lambda^m M_0+p^{j_p}M_0
\]
has pointwise $p$-adic Weyl gauge at most $p^{2d_p-\gamma_p}$.
\end{lemma}
\begin{proof}
By \statementref{Lemma}{lem:a-weak-chain-replacement} the composite lift for the original chain data is the restricted lift of some weak chain data. Write $\mathcal L$ for this lift and set $S_\Lambda=\{\tau\in\Phi:w_\tau\in\Lambda\}$ and $b_\Lambda=\#(\Phi_a\cap S_\Lambda)$. At each step $j<m$, remove the columns of height $1$ on $S_\Lambda$ and include the deletion correction and logarithmic error. The predicted divisibility lower bound $D_{p,j}(S_\Lambda)$ satisfies
\[
 D_{p,j}(S_\Lambda)
 \ge \frac{\gamma_p}{m}+b_\Lambda\frac{a}{x_1}-\frac{d_p}{m}.
\]
Fullness of the marking makes the collision sum zero, and $p$ is inert in $K$, so the uniformizer has $p$-adic valuation $1$. Substituting gives the estimate.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/JetExponent.lean\#L491}{Single-step predicted divisibility}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L254}{Lower bound with a full marking}.}

\statementref{Lemma}{lem:a-marked-hecke-chain-gauge} bounds the gauge exponent of $\mathcal L(Y_\Lambda^m u)$ by the sum of $m$ single-step exponents, with step $j$ contributing
\[
 \#\Lambda\,E_p^{\rm tr}
 +r_p\sum_{\tau\in S_\Lambda}c_j(\tau)-D_{p,j}(S_\Lambda),
\]
Here $E_p^{\rm tr}=r_p f(n_m+r_p)$ is the transfer exponent and $c_j(\tau)$ the number of the relevant low columns. The low-column and transfer cost estimates give
\[
 \#\Lambda\,E_p^{\rm tr}+r_p\sum_{\tau\in S_\Lambda}c_j(\tau)
     \le \frac{d_p}{m}+b_\Lambda\frac a{x_1}.
\]
Subtracting the two estimates cancels $b_\Lambda a/x_1$, giving a single-step exponent at most $(2d_p-\gamma_p)/m$. Summing gives, for $u\in M_0$,\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtNonSplitPrimes.lean\#L969}{Hecke transfer and the gauge at each step}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/MarkedPrimes.lean\#L513}{Cost of the low columns and transfer}.}
\[
 \operatorname{Gauge}_p\bigl(\mathcal L(Y_\Lambda^m u)\bigr)
 \le p^{2d_p-\gamma_p}.
\]

Now take $v\in M_0$. By \statementref{Lemma}{lem:a-weak-chain-unmarked-valuation}, with no marking the collision cost for each initial infinite place is at most $\sum_{j\ge1}a/p^j=a/(p-1)\le 2a/p$, hence at most $2mfa/p\le j_p$ over all $m$ steps. The unmarked gauge bound gives exponent at most
\[
 m C_p(\varnothing)+d_p-\gamma_p.
\]
Multiplication by $p^{j_p}$ reduces the exponent by $j_p$. Thus
\[
 \operatorname{Gauge}_p\bigl(\mathcal L(p^{j_p}v)\bigr)\le p^{d_p-\gamma_p}.
\]
By $d_p\ge0$ this bound is at most $p^{2d_p-\gamma_p}$ as well. The ultrametric triangle inequality for the local Weyl gauge gives the same bound for $\mathcal L(Y_\Lambda^m u+p^{j_p}v)$. Every vector of the submodule admits this decomposition.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L183}{Unmarked collision cost and the power correction}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L371}{Combining the two summands after changing to weak chain data}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/JetExponent.lean}{163}.}
\begin{lemma}[Collision losses at nonexceptional primes]
\label{lem:a-nonexceptional-collision}
\emitthmsource
Let $p<x_1$ be a small nonsplit prime that is nonexceptional. Then
\[
 m\,C_p(\varnothing)\le d_p,\qquad
 d_p=\frac{fa\ell^2}{p}
 \begin{cases}
  m,&p\equiv\pm1\pmod m,\\
  1,&p\not\equiv\pm1\pmod m.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Collision terms are indexed by an infinite place $\tau$ and a positive integer $j$ and have size $a/p^j$. There is no collision when $p=d$. Such a collision would require $\tau$ and $-d^j\tau$ to both lie in the class $1$ modulo $q_0$. But $d\equiv q_0/2-1\pmod{q_0}$ and $4\mid q_0$ give $d^2\equiv1\pmod{q_0}$, so $d^j$ modulo $q_0$ can only be $1$ or $q_0/2-1$. Neither equals $-1$, ruling out the required $-d^j\equiv1\pmod{q_0}$.

Suppose $p\ne d$ and a collision occurs. The partner exponent condition gives $\chi_K(p)=-1$ with $j$ odd, hence $-p^j=(-p)^j$. Membership of both places in $\Phi_a$ forces $o_0\mid j$, where $o_0$ is the order of $-p$ modulo $q_0$. If all collision exponents are at least $J$, sum over $\tau$ and enlarge the range of the geometric series to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/NearPairs.lean\#L53}{Excluding collisions at the ramified prime}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/JetExponent.lean\#L124}{Collision exponents and the geometric series}.}
\[
 C_p(\varnothing)
 \le f\sum_{j\ge J}\frac{a}{p^j}
 =\frac{fa}{p^J}\frac{p}{p-1}
 \le\frac{2fa}{p^J}.
\]

If $p\equiv\pm1\pmod m$, take $J=1$. Then $d_p=mfa\ell^2/p$, and $\ell^2\ge2$ gives the bound. If $p\not\equiv\pm1\pmod m$, any collision forces $o_0$ odd. Since $p$ is nonexceptional, $o_0>r_p$ with $r_p=\lceil\log_p m\rceil$. Thus each collision exponent is at least $r_p+1$. Take $J=r_p+1$ and use $p^{r_p}\ge m$ to get
\[
 m\,C_p(\varnothing)
 \le \frac{2mfa}{p^{r_p+1}}
 \le \frac{2fa}{p}
 \le \frac{fa\ell^2}{p}=d_p.
\]
If there are no collisions, the left side is zero and the bound holds.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/JetExponent.lean\#L162}{Total loss in the nonexceptional case}.}
\end{proof}

\section{The level prime and uniform local losses}
\label{sec:a-level-prime}

At the level prime $N$, gluing changes the lattice in which integrality is measured. We bound the cost of correcting source forms into the required lattice, then combine it with the losses at the other primes.

Fix a $N$-adic place $\iota$ and write $\mathcal O_\iota$ for its valuation ring, with $|N|_\iota=N^{-1}$. Let $\Sigma_N$ be the conjugate set of places induced by $\iota$. It contains one place from each conjugate pair above $N$, each with residue field $\mathbb F_N$. Write $\pi_N\bar\pi_N=N$. For upper-chain space $X_j$ at stage $j$ let $\delta_j(S)$ be the finite adelic unitary point given by $\operatorname{diag}(1,\ldots,1,N)$ at $\Sigma_N\cap S$ and the identity at $\Sigma_N\setminus S$, and write
\[
 \delta_j^{\mathrm{all}}=\delta_j(\Sigma_N),\qquad
 \delta_j=\delta_j(\{w:w\mid\pi_N\}),\qquad
 \delta_j^\vee=\delta_j(\delta_j^{\mathrm{all}})^{-1}.
\]
At $\Sigma_N$, the points $\delta_j$ and $\delta_j^\vee$ send the standard lattice to $L_j$ and its dual, respectively. A stage-$j$ form $\phi$ is integral at $d$ if, for every finite adelic point $g$, the Weyl action of $(gd)^{-1}$ moving $\phi(g)$ back to the identity gives all coordinates in $\mathcal O_\iota$. Write $\mathcal A_\iota,\mathcal A^L,\mathcal A^\vee$ for the full source form modules integral at $1,\delta_0,\delta_0^\vee$, respectively.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/SetupAtLevel.lean\#L32}{Lattices and adelic points at the level prime}.}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ColengthAtLevel.lean}{98}.}
\begin{lemma}[Mean degree in the last coordinate of the source space]
\label{lem:a-level-mean-degree}
\emitthmsource
Let $\mathcal J$ be the product of source-level double cosets for $X_0$ with the Weyl basis index set. For $i\in\mathcal J$ and a source coordinate variable $v$, let $d_i(v)$ be the total degree of letter $v$ in the tableaux of the Weyl basis vector at all infinite places. Put $s(v)=\sum_{i\in\mathcal J}d_i(v)$. Then
\[
 k\,s(v)\le u_0fa,\qquad u_0=\dim_{\mathbb C}U_0.
\]
\end{lemma}
\begin{proof}
Fix two coordinate variables $v,v'$. Swapping them at all infinite places conjugates the diagonal matrix with diagonal coefficient $2$ only at $v$ into the one with $2$ only at $v'$. Their Weyl representations thus have equal determinants. A diagonal matrix acts on the tableau basis by the degrees of the letters, with eigenvalues $2^{d_i(v)}$ on the module for each double coset. The source level has trivial stabilizers, so the values at each double coset lie in the same Weyl module. Multiplying determinants over the cosets gives $2^{s(v)}=2^{s(v')}$, and $s(v)$ is independent of $v$.

The degree of the tableau at one infinite place is the number of boxes in the columns of height below $k$. The source weight has at most $a$ such boxes per infinite place, so $\sum_v d_i(v)\le fa$. Summing over $i$ and using $|\mathcal J|=u_0$ gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L75}{Tableau degrees, transpositions, and mean degrees}.}
\[
 k\,s(v)=\sum_{i\in\mathcal J}\sum_v d_i(v)\le u_0fa .
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ColengthAtLevel.lean}{156}.}
\begin{lemma}[Colength between the dual lattice and the $L_0$-lattice]
\label{lem:a-level-diagonal-colength}
\emitthmsource
Let $s_N=s(v_{\mathrm{last}})$ be the total degree of the last coordinate in the source space. Any finite family in $\mathcal A^\vee$ has a correction by a matrix over $\mathcal O_\iota$ of determinant dividing $N^{s_N}$ that sends the family into $\mathcal A^L$.
\end{lemma}
\begin{proof}
Given a representative $c$ of a source-level double coset, use weak approximation at finite places for $c\delta_0^\vee$, also requiring its conjugate under $(\delta_0^{\mathrm{all}})^{-1}$ to be integral above $N$. Replace $c$ within the double coset by $r_c$, with
\[
 r_c\delta_0^\vee\text{ integral and invertible above }N\text{ },\qquad
 (\delta_0^{\mathrm{all}})^{-1}r_c\delta_0\text{ integral and invertible above }N\text{ },
\]
The second equality uses $\delta_0^\vee \delta_0^{\mathrm{all}}=\delta_0$. The Weyl gauge is invariant under rational left translation and under integral invertible right multiplication above $N$. Thus for every $\phi\in\mathcal A^\vee$ the coordinates at the representatives $r_c$ belong to $\mathcal O_\iota$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/PAdicGauge.lean\#L84}{Weak approximation at finite places}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L145}{Representatives adapted to both lattices}.}

Now consider the gauge at $\delta_0$. If $k_0$ lies in the source level, then $\delta_0^{-1}k_0\delta_0$ is integral invertible above $N$. At $\Sigma_N$ the matrix for the source level in the $L_0$ basis is integral invertible and its last column reduces to the last basis vector modulo $N$. At the conjugate place of $\Sigma_N$ this follows from the unitary condition. Write any point as $\gamma r_ck_0$ with $\gamma$ rational. The factorization
\[
 r_ck_0\delta_0
   =\delta_0^{\mathrm{all}}\bigl((\delta_0^{\mathrm{all}})^{-1}r_c\delta_0\bigr)
                  \bigl(\delta_0^{-1}k_0\delta_0\bigr)
\]
and the two gauge invariance properties reduce the check of $\phi(r_c)$ to $\delta_0^{\mathrm{all}}$. Each weight embedding reads one place of $\Sigma_N$, where $\delta_0^{\mathrm{all}}$ multiplies the last coordinate by $N$. The determinant power of the source weight is zero, so the Weyl action of $(\delta_0^{\mathrm{all}})^{-1}$ multiplies coordinate $i=(c,\alpha)$ by $N^{-d_i(v_{\mathrm{last}})}$. If the value coordinates at every $i$ are divisible by $N^{d_i(v_{\mathrm{last}})}$, then $\phi\in\mathcal A^L$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/SetupAtLevel.lean\#L191}{The source level in the $L_0$ basis}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L182}{The corrected values satisfy Weyl integrality}.}

Correct the value coordinates of the given family in order of the indices $i$. If the current coordinate does not vanish for the whole family, pick a vector with smallest valuation at that coordinate. Its entry divides the other entries, so integral elementary row operations clear them. Multiply the chosen vector by $N^{d_i(v_{\mathrm{last}})}$. If all entries are zero, do nothing. Each operation preserves divisibility of the earlier coordinates, and the resulting matrix has determinant dividing
\[
 \prod_{i\in\mathcal J} N^{d_i(v_{\mathrm{last}})}=N^{s_N}.
\]
The gauge criterion puts the corrected family in $\mathcal A^L$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L159}{Colength for the diagonal coordinate lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/Colength.lean\#L134}{Coordinate correction over a valuation ring}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ColengthAtLevel.lean}{243}.}
\begin{lemma}[Colength for iterates of the raising operator]
\label{lem:a-level-up-iterate}
\emitthmsource
Let $\mathsf U_N$ be the raising operator at the level, read in the $L_0$ basis. For $i\ge0$ put $\mathcal A_i=(\mathsf U_N^i)^{-1}(\mathcal A^L)$. Any finite family in $\mathcal A_\iota$ can be sent into $\mathcal A_i$ by an integral matrix of determinant dividing $N^{s_N(i+1)}$.
\end{lemma}
\begin{proof}
First $\mathcal A_\iota\subseteq\mathcal A^\vee$. Indeed $(\delta_0^\vee)^{-1}=\delta_0^{-1}\delta_0^{\mathrm{all}}$ is an integral diagonal matrix under all the weight embeddings used for the gauge. The Weyl representation of the source weight is polynomial, so the matrix preserves coordinate integrality.

Next prove $\mathsf U_N(\mathcal A^L)\subseteq\mathcal A^\vee$. The raising operator preserves source-level invariance. Above $N$ this can be checked locally: above $N$ the source level in the $L_0$ basis fixes the last column modulo $N$, and the coset sum preserves its invariants. At the remaining finite places the source-level action commutes with every summand. At the finite coordinate $y$ the translations in the raising operator have the form
\[
 g_y=\delta_0^\vee k_y\delta_0^{-1},
\]
where $k_y$ is integral invertible above $N$. Their coefficients are values of finite additive characters, of $N$-adic absolute value $1$. At each finite adelic point $g$,
$gg_y\delta_0=g\delta_0^\vee k_y$. Thus when $\phi$ is integral at $\delta_0$ each summand of the raising operator has gauge at most $1$ at $g\delta_0^\vee$. The ultrametric inequality gives the required $\delta_0^\vee$ integrality.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L118}{The standard and dual integral modules}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/SetupAtLevel.lean\#L287}{The raising operator preserves the source level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L217}{The raising operator from the $L_0$ integral module to the dual integral module}.}

For $i=0$, $\mathcal A_\iota\subseteq\mathcal A^\vee$ and \statementref{Lemma}{lem:a-level-diagonal-colength} give exponent $s_N$. Suppose a family was corrected into $\mathcal A_i$. Apply $\mathsf U_N^{i+1}$ to get an image family in $\mathcal A^\vee$ by $\mathsf U_N(\mathcal A^L)\subseteq\mathcal A^\vee$, and use \statementref{Lemma}{lem:a-level-diagonal-colength} to send it into $\mathcal A^L$. Since the operator commutes with the coefficient matrix, the second matrix sends the initial family in $\mathcal A_i$ into $\mathcal A_{i+1}$. The determinants multiply, increasing the exponent from $s_N(i+1)$ to $s_N(i+2)$, which completes the induction.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L243}{Induction for inverse images of the raising operator}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ColengthAtLevel.lean}{265}.}
\begin{lemma}[Colength of the full integral source module at the level prime]
\label{lem:a-level-up-colength}
\emitthmsource
Let $\mathcal A'=(\mathsf U_N^{m/2})^{-1}(\mathcal A^L)$. There exists $c_N\in\mathbb N$ such that any finite family in $\mathcal A_\iota$ can be sent into $\mathcal A'$ by an integral matrix with determinant dividing $N^{c_N}$, and
\[
 c_N\le m f b\,u_0.
\]
\end{lemma}
\begin{proof}
Take $i=m/2$ in \statementref{Lemma}{lem:a-level-up-iterate} and put $c_N=s_N(m/2+1)$. \statementref{Lemma}{lem:a-level-mean-degree} gives $ks_N\le u_0fa$ and the scales give $(m/2+1)a\le mbk$. Thus
\[
 kc_N \le u_0fa(m/2+1)\le k\,mfb\,u_0.
\]
Since the source rank is $k>0$, cancel $k$ to get the bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/SetupAtLevel.lean\#L321}{The integral module given by the raising-operator preimage}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ColengthAtLevel.lean\#L265}{The final source-module exponent}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtLevel.lean}{331}.}
\begin{lemma}[Determinant character factors in the gluing basis change]
\label{lem:a-level-glued-factor}
\emitthmsource
Fix a tame character $\vartheta$. Write $\chi_j$ for the base change to $E$ of the character for step $j$ of the upper chain. For a matrix $A$ at $\Sigma_N$, put
\[
 \chi_{j,r}(A)=\chi_j(\det A)|\det A|^{-r/2},
\]
where $|\det A|$ is the finite-place modulus. Define the gluing factor $\Delta_{\vartheta,i}$ of double step $i$ as the product of the value of $\chi_{2i+2,n_{2i+1}}$ on matrix $\delta_{2i+2}(\Sigma_N\setminus\{w:w\mid\pi_N\})$ at $X_{2i+2}$ and the value of $\chi_{2i+1,n_{2i+1}}$ on $\delta_{2i}(\{w:w\mid\pi_N\})$ at $X_{2i}$. Then for $0\le i<m/2$,
\[
 |\Delta_{\vartheta,i}|_\iota\le N^{2fb}.
\]
\end{lemma}
\begin{proof}
For any $\delta_j(S)$, its determinant at $\Sigma_N\cap S$ is $N$ and elsewhere it is $1$. Thus $|\det|^{-r/2}$ is a nonnegative power of $\sqrt N$ and has $N$-adic absolute value at most $1$. For the base-change character itself, unitarity means that at the $N$-adic place corresponding to $\tau$ the determinant read is the inverse determinant at the conjugate place. Hence the $\tau$-th weight factor can exceed $1$ only when $\bar w_\tau\in S$, when it is a power of $N$ given by the weight. The two edge indices are at most $m$ and the weight at any infinite place is at most $2b$, so the factor is at most $N^{2b}$.

The two place sets of $\Sigma_N$ occurring in the gluing factor are complementary. At each $\tau$ exactly one term can supply the factor exceeding $1$. Multiplying over the $f$ infinite places gives $N^{2fb}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L53}{Placewise absolute values of determinant characters}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L323}{Complementary place sets and the double-step gluing factor}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtLevel.lean}{403}.}
\begin{lemma}[Reducing the glued chain to direct lifts]
\label{lem:a-level-direct-chain}
\emitthmsource
Let $\vartheta$ be tame. For the finite Weil data $v_j$ on the upper edges, write $\mathcal G_i$ for the lift obtained by projecting $v_{2i},v_{2i+1}$ onto the vacuum above $N$ and gluing double steps. Write $\mathcal D_j$ for the lift with direct data in the $L_j,L_{j+1}$ basis, the indicator on integral matrices whose last column is the final basis vector modulo $N$. There is a constant $c_\vartheta\in\mathbb C$ depending only on $D,\vartheta$ and the chosen $N$-adic place, such that for every ramified source form $\phi$ and all finite data $v_j$,
\[
 \mathcal G_{m/2-1}\cdots\mathcal G_0\phi
 =c_\vartheta\,\mathcal D_{m-1}\cdots\mathcal D_0
                (\mathsf U_N^{m/2}\phi),\qquad
 |c_\vartheta|_\iota\le N^{mfb}.
\]
\end{lemma}
\begin{proof}
In the $L_j$ basis, write $\rho_j$ for translation of stage-$j$ forms by a matrix at $\Sigma_N$ and $\mathsf U_j$ for the raising operator, so $\mathsf U_0=\mathsf U_N$. Write $\mathcal L_j(F)$ for the lift with a matrix function $F$ in the two lattice bases. The substitution $T\mapsto B^{-1}TA$ in that function moves $A^{-1}$ to the input and $B$ to the output and introduces the determinant character ratio
\[
 \frac{\chi_{j+1,n_{j+1}}(A)}{\chi_{j+1,n_j}(B)} .
\]
This is the formula for the Weil action on the matrix argument together with lift equivariance. For integral invertible matrices the ratio is $1$ because the lift character is unramified above $N$. If $D_j^\sharp$ denotes scaling the last coordinate by $N^{-1}$ in either lattice basis, the last-row indicator $\mathbf 1_{\mathrm{row}}$ and the direct data satisfy
\[
 \rho_{j+1}(D_{j+1}^\sharp)\,\mathcal L_j(\mathbf 1_{\mathrm{row}})
   =\eta_j\,\mathcal D_j\,\rho_j(D_j^\sharp),
\]
Here $\eta_j$ is the quotient of $\chi_{j+1,n_{j+1}}(\delta_j^{\mathrm{all}})$ at $X_j$ by $\chi_{j+1,n_j}(\delta_{j+1}^{\mathrm{all}})$ at $X_{j+1}$. The matrices have the same local determinants so their character values cancel. By $n_{j+1}\ge n_j$, the remaining modulus power has $N$-adic absolute value at most $1$. Thus $|\eta_j|_\iota\le1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L231}{Local basis changes and the lifting formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean\#L331}{Absolute values of determinant character ratios}.}

For each $w\in\Sigma_N$, a ramified vector can be written as $\psi-\rho_j(x)\psi$, where $x$ is a local integral unit scalar congruent to $1$ at the other places modulo $N$. For source forms this is the ramification condition at $w$ or its conjugate. At intermediate stages, the same scalar on the input and output leaves the matrix data unchanged, so the direct lift preserves this property. The raising operator consists of local translations commuting with the scalars and also preserves ramification.

At double step $i$ the local gluing expansion runs over vectors $y$ modulo $N$. On the first edge it uses the indicator with last column $y$. On the second it uses the finite additive character pairing the last row with $y$. When the endpoint bases are changed to $L_{2i},L_{2i+2}$, the opposite basis changes at the intermediate level cancel. This leaves the factor $\Delta_{\vartheta,i}$ and the output action $\rho_{2i+2}(D_{2i+2}^\sharp)$. If $y$ is zero at some $w$, integral unit scalars there fix the first-edge datum, and the term vanishes on a ramified vector. If $y$ is nonzero at every place, take an integral invertible basis change taking the last basis vector to $y$ over each residue field. The change cancels between the two edges, so those terms are all equal. Write $h_i$ for the number of vectors nonzero at every place. The double step is then $\Delta_{\vartheta,i}h_i$ times the direct lift followed by the reflected lift and the output translation.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/SetupAtLevel.lean\#L245}{Ramified forms in the local representation}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L349}{Finite expansion of glued data in the lattice bases}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftLawsModuloN.lean\#L770}{Contribution of vectors nonzero at every place}.}

The reflected datum is the finite additive character of the bottom right entry of an integral matrix. Its part with bottom right entry zero at some place also vanishes on ramified vectors. Grouping the remaining terms by their last column shows that the reflected lift with output translation is $\mathsf U_{j+1}\mathcal D_j$. Grouping by the last row and using its basis change identity gives $\eta_j\mathcal D_j\mathsf U_j$ for the same lift. Thus moving the raising operator past the $j$-th direct lift introduces only the factor $\eta_j$. The $i$-th glued double step on ramified vectors is therefore
\[
 \Delta_{\vartheta,i}h_i\,\eta_{2i+1}\eta_{2i}\,
    \mathcal D_{2i+1}\mathcal D_{2i}\mathsf U_{2i}.
\]
Move each $\mathsf U_{2i}$ past the $2i$ preceding direct lifts in turn. Induction gives the identity with common scalar
\[
 c_\vartheta
 =\prod_{i=0}^{m/2-1}\left(
   \Delta_{\vartheta,i}h_i\prod_{j=0}^{2i+1}\eta_j\right).
\]
Since $h_i$ is an integer and $|\eta_j|_\iota\le1$, only $\Delta_{\vartheta,i}$ can increase the gauge. \statementref{Lemma}{lem:a-level-glued-factor} bounds the total increase by $(N^{2fb})^{m/2}=N^{mfb}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftLawsModuloN.lean\#L687}{Commutation of the reflected data and the raising operator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftLawsModuloN.lean\#L885}{Induction moving the raising operators toward the source}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L403}{The common factor for the direct chain}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtLevel.lean}{488}.}
\begin{lemma}[Single-step gauge for direct data]
\label{lem:a-level-direct-gauge}
\emitthmsource
For $j<m$ apply the direct datum to any integral vacuum translate on upper edge $j$ and read it in the $L_j,L_{j+1}$ bases. For any tame character this kernel sends a source value of gauge at most $C$ at $g\delta_j$ to a target value of gauge at most $N^{fb}C$ at $g'\delta_{j+1}$, where $g,g'$ are arbitrary finite adelic points at the two stages.
\end{lemma}
\begin{proof}
First use the standard bases. Choose an integer $\omega_K=(1+\sqrt{-d})/2$ of $K$ reducing to $\bar u\in\mathbb F_N$ modulo $N$ at the $K$-place induced by $\iota$. Take an integer representative $u$ and put $\alpha=\omega_K-u$. The $E$-places induced by $\iota$ restrict to the same place of $K$, so $\alpha$ vanishes at them all. Meanwhile $\bar\alpha$ reduces to $1-2\bar u$ there, whose square is $-d\ne0$. Thus $\bar\alpha$ vanishes on $\Sigma_N$ and $|\bar\alpha d|_\iota=1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L96}{An integer clearing the Fourier translation denominators}.}

The direct datum is a function on matrices modulo $N$ with values in $\{0,1\}$. Expand it by finite Fourier inversion on $\Sigma_N$ (\emph{finite Fourier expansion}), bounding the Fourier denominator for $n_{j+1}\times n_j$ matrix coordinates by
\[
 F_j=\operatorname{Nm}_{E/\mathbb Q}((N))^{n_{j+1}n_j}
     =N^{2f n_{j+1}n_j}.
\]
The actual Fourier denominator is the cardinality of the residue matrix space. Since the modulus ideal contains $(N)$, the cardinality divides $F_j$. Multiplication by $F_j$ makes the datum an integral combination of a vacuum projection above $N$ followed by finitely many Heisenberg translations. Since $\bar\alpha$ clears the Fourier denominators on $\Sigma_N$, the local denominators of the translations can be cleared by $\alpha$. The vacuum projection itself sends a translated vacuum to zero or to a translate integral above $N$. Thus, after multiplication by $F_j$, the data belong to the standard-data module with translation denominators cleared by $\alpha$. Since the extra kernel scaling is a $N$-adic integer and $|\bar\alpha d|_\iota=1$, the standard kernel estimate gives a factor at most $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L126}{Vacuum projection and Fourier expansion of the direct datum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Kernels/ThetaLiftGauge.lean\#L288}{Kernel gauge for standard data}.}

Dividing by $F_j$ gives a factor at most $N^{2fn_{j+1}n_j}$ in the standard bases. Together with $n_j,n_{j+1}\le n_m$ and the admissible scales $2n_m^2\le b$, this is at most $N^{fb}$. Finally, apply Weil translation by $(\delta_j,\delta_{j+1})$ to the data. Kernel equivariance carries the standard-basis gauge estimate to $g\delta_j$ and $g'\delta_{j+1}$ with the same constant.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L197}{Scale bound for the single-step loss}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L488}{Changing to the $L_j$ lattice bases}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/ValuationAtLevel.lean}{504}.}
\begin{lemma}[The gauge of the composite lift at the level prime]
\label{lem:a-level-composite-gauge}
\emitthmsource
If a ramified source form $\phi\in U$ is in $\mathcal A'$, then for every twist $\vartheta$ and its chain data $\Psi$ the composite lift $\operatorname{Comp}_{\vartheta,\Psi}(\phi)$ has $N$-adic Weyl gauge at most $N^{2mfb}$ at every point for the standard lattice.
\end{lemma}
\begin{proof}
Set $\psi=\mathsf U_N^{m/2}\phi$. By definition of $\mathcal A'$, the source form $\psi$ is integral at $\delta_0$. The denominators of the chain data come only from $M$ and the twist modulus, both coprime to $N$. Each vacuum translate is integral above $N$ and hence fixed by the vacuum projection at $N$. Apply \statementref{Lemma}{lem:a-level-direct-chain} to each translation and sum with the coefficients of $\Psi$. This gives the sum of the direct lifts of $\psi$ multiplied by a common constant $c_\vartheta$ of gauge at most $N^{mfb}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L52}{Projection of admissible vacuum translates at $N$}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L516}{Changing from the glued chain to the direct chain}.}

In the $L_j$ basis at $\Sigma_N$ the upper-chain levels are integral invertible matrices whose last column reduces to the last basis vector modulo $N$. Acting on the matrix argument of the direct datum by levels $j$ and $j+1$ preserves integrality and this last-column condition. The direct-data operator therefore commutes with the Weil actions of those levels. By \statementref{Lemma}{lem:a-weak-chain-vacuum-projection} the original unglued tensor is jointly invariant, so applying the direct-data operators at each step preserves joint invariance. At each point the sum of direct lifts then expands as a finite class sum. Each term is an integral coefficient $\Psi(x)$ times $m$ kernels applied successively to the source value. By \statementref{Lemma}{lem:a-level-direct-gauge} each kernel contributes at most $N^{fb}$, so the gauge of a term at $\delta_m$ is at most $N^{mfb}$. The ultrametric inequality gives this for the class sum. Multiplication by $c_\vartheta$ bounds the gauge of the upper-chain result at $\delta_m$ by $N^{2mfb}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L449}{Direct data commute with the level actions}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainDatumExpansion.lean\#L415}{Joint invariance of the unglued tensor}.}

The gauge estimate for the product of kernels is \statementref{Lemma}{lem:a-weak-chain-gauge}.

Restrict the form on $X_m$ to $Y_m$. The integral branching matrix does not increase the gauge. Restriction also introduces a scalar $\prod_\tau\tau(\bar\pi_N)^{-\beta_\tau}$ with branching exponent $\beta_\tau$. Under a weight embedding, the last coordinate of $\delta_m^{-1}$ is $N^{-1}$ or $1$, with the first corresponding to $\bar w_\tau\mid\pi_N$. Branching raises the action of that coordinate to power $\beta_\tau$. Since $|\tau(\bar\pi_N)|_\iota$ equals $N^{-1}$ or $1$ by the same condition, the absolute value of this branching factor cancels that of the scalar in restriction. Thus the standard-lattice gauge on $Y_m$ is controlled by the gauge of $X_m$ at $\delta_m$, still at most $N^{2mfb}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L286}{The branching matrix and scalar in restriction}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean\#L541}{The final gauge of the composite lift}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Divisibility/LocalDivisibility.lean}{482}.}
\begin{lemma}[Uniform local losses for the composite lift]
\label{lem:a-uniform-divisibility}
\emitthmsource
There is a family $e_p$ of nonnegative reals with $e_p=0$ whenever $p\ne N$ and either $\chi_K(p)=1$ or $x_1\le p$ holds. For every finite index set $J$ we have $\sum_{p\in J}e_p\log p\le B$. Fix a prime $p$ and a $p$-adic place above it. Let $M$ be the integral ramified source module there, with $u_0=\dim_{\mathbb C}U_0$. There exist $j\in\mathbb N$ and a submodule $M'\subseteq M$ with $j\le e_pu_0$ such that every finite family in $M$ can be sent into $M'$ by an integral matrix with determinant dividing $p^j$. For each source form in $M'$, every twist with level coprime to $p$, and all its chain data, the composite lift has $p$-adic Weyl gauge at most $p^{e_p-\gamma_p}$ at each finite adelic point.
\end{lemma}
\begin{proof}
Defining the allowable losses
\[
 e_p=
 \begin{cases}
 2d_p, &p\in Q,\\
 2mfb,&p=N,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad
 d_p=f\ell^2\frac ap
       \begin{cases}m,&p\equiv\pm1\pmod m,\\ 1,&\text{otherwise}.
       \end{cases}
\]
Here $d_p$ is used only when $p\in Q$, and $N\ge x_1$ implies $Q$ and $\{N\}$ are disjoint. Nonnegativity and the support condition follow from the definition. Write $\chi_K$ for the characteristic of $K=\mathbb Q(\sqrt{-d})$. In $Q$ we require $\chi_K(p)\ne1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/Estimates.lean\#L314}{Definition of allowable losses}.}

Write $\lambda=\log x_1$ and $T_0=4fa\ell^2\lambda$. If $p\in Q$ and $p\not\equiv\pm1\pmod m$, take $c=p$ to get $e_p\log p\le T_0/c$. If $p\in Q$ and $p\equiv\pm1\pmod m$, write $p=mc\pm1$ with $1\le c\le p$ and $mc\le p+1\le2p$ to get $e_p\log p\le T_0/c$ again. The level prime $N$ corresponds to $c=1$: by $\log N\le30m\ell$, $m^2\le4x$, and $a=xb$,
\[
 e_N\log N\le60m^2fb\ell\le240fa\ell\le T_0 .
\]
The last step uses $\ell\lambda\ge60$ from the scales. For fixed $c$ this bound controls at most the four indices $N,mc-1,c,mc+1$, so for every finite set $J$,
\[
 \sum_{p\in J} e_p\log p\le
 4T_0\sum_{c=1}^{\lfloor x_1\rfloor}\frac1c
 \le16fa\ell^2\lambda(1+\lambda)\le fa\ell^3=B.
\]
The last step uses $\ell\ge\lambda^6$ and $\lambda\ge3$, for instance $16(1+\lambda)\le(64/3)\lambda$ and $\lambda^4\ge81$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/Estimates.lean\#L326}{A bound for harmonic partial sums}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/LevelAndTwists.lean\#L228}{A size bound for the level prime}.}

Now fix a prime $p$ and a $p$-adic place above it, and let $M_0$ be the full integral source module there. First choose $S_0$ so any finite family in $M_0$ is sent into $S_0$ by a matrix of determinant dividing $p^j$. Then verify the local lift estimate for ramified vectors in $S_0$. We construct $S_0$ in four cases.
\begin{enumerate}
\item If $p\notin Q\cup\{N\}$, then $d<x_1$ and $\chi_K(d)=0$ force $p\ne d$, and $\gamma_p=0=e_p$. \statementref{Lemma}{lem:a-weak-chain-replacement} gives weak chain data for the same lift, and \statementref{Lemma}{lem:a-weak-chain-integral-away} gives integrality. Take $S_0=M_0$ and $j=0$.
\item If $p\in Q$ and $p$ is nonexceptional, still take $S_0=M_0$ and $j=0$. \statementref{Lemma}{lem:a-weak-chain-unmarked-valuation} gives the weak-chain local bound of exponent $mC_p(\varnothing)+d_p-\gamma_p$. By $mC_p(\varnothing)\le d_p$ of \statementref{Lemma}{lem:a-nonexceptional-collision} the exponent is at most $e_p-\gamma_p$.
\item If $p\in Q$ and $p$ is exceptional, take a full marking $\Lambda$ from \statementref{Lemma}{lem:a-full-mark}. Let $Y_\Lambda$ be the product of scaled Hecke operators at the marked places, put $j_p=\lceil 2mfa/p\rceil$, and take $S_0=Y_\Lambda^m M_0+p^{j_p}M_0$. \statementref{Lemma}{lem:a-exceptional-hecke-colength} gives $j\le d_pu_0$ with correction determinant dividing $p^j$. By \statementref{Lemma}{lem:a-full-mark-collision} the unmarked places have no collisions, so \statementref{Lemma}{lem:a-full-mark-valuation} gives the bound $p^{2d_p-\gamma_p}=p^{e_p-\gamma_p}$.
\item If $p=N$, take $S_0$ to be the preimage in the source space of the integral module for the raising operator in \statementref{Lemma}{lem:a-level-up-colength}. That lemma gives $j\le mfbu_0\le e_pu_0$, and \statementref{Lemma}{lem:a-level-composite-gauge} gives the lift bound $N^{2mfb}$. By $\gamma_N=0$ this equals $p^{e_p-\gamma_p}$.
\end{enumerate}
The local bounds hold simultaneously for all the specified twists and chain data. Finally put $M'=M\cap S_0$. A finite family from $M$ is also one in $M_0$, so an appropriate matrix sends it into $S_0$. Since the matrix is integral and $M$ is a module, the corrected family remains in $M$ and thus lies in $M'$ with the same determinant bound. The local lift estimate then applies to its vectors.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L402}{The four local cases and the uniform bound}.}
\end{proof}

\section{The seesaw identity}
\label{sec:a-seesaw}

The classical seesaw identity interchanges the pairings along two theta-lifting paths~\cite{Kudla1984}. For unfolding of nilpotent orbit periods under a single theta lift see Wang~\cite[Theorem~4.5]{Wang2025}. To compare the two chains in~\eqref{eq:lift-comparison}, we unfold the constant term of the Bessel period. The unipotent character determines the rational string classes that survive. Absolute integrability and lattice support then express the expansion as a restriction of the upper-chain lift.

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean}{353}.}
\begin{lemma}[A weighted section integral for the Bessel period]
\label{lem:a-seesaw-cut-integral}
\emitthmsource
Let $G=G_\infty\times G_f$ be a lower-chain unitary group, $R\subset G$ the corresponding \emph{Bessel subgroup}, $R_f$ its finite part, and $\Gamma_R$ its rational point group. Let $A,J$ be the finite level and $J^\circ$ the standard integral level. Take a finite subset $\Omega$ of $G_f/J$ stable under $R_f\cap A$. For $\omega\in G_f/J$ let $\mu(\omega)$ count the classes in $R_f/(R_f\cap A)$ of elements $u\in R_f$ satisfying $u^{-1}\omega\in\Omega$, with the count defined to be zero if infinite.

Let $H$ be continuous, left $\Gamma_R$-invariant and integrable on $\Gamma_R\backslash G$, vanishing off points $t$ satisfying $\mu(\bar t_f)\ne0$. Suppose when $\bar t_f\in\Omega$ its \emph{Bessel period} satisfies
\[
 \int_{\Gamma_R\backslash R}H(rt)\,d[r]
     =[J^\circ:J]\, a(t_\infty)b(\bar t_f),
\]
Then there is a constant $\kappa$ depending only on $R,A,a$ and the measure such that
\[
 \int_{\Gamma_R\backslash G} H(t)\,d[t]
   =\kappa\sum_{\omega\in\Omega}\frac{b(\omega)}{\mu(\omega)} ,
\]
where the reciprocal is taken to be zero when the multiplicity vanishes.
\end{lemma}
\begin{proof}
Normalize Haar measure $\eta$ on $R_f$ so that $R_f\cap A$ has volume $1$. Put $\psi=\mathbf 1_\Omega/\mu$ and regard it as a function on $G_f/J$. Fix $\omega$. Since $\Omega$ is stable under $R_f\cap A$, the elements $u$ satisfying $u^{-1}\omega\in\Omega$ form a union of $R_f\cap A$ cosets. Left translation by $R_f$ identifies the sets being counted, so $\mu$ is constant on each $R_f$ orbit. Thus when $\mu(\omega)>0$,
\[
 \int_{R_f}\psi(u^{-1}\omega)\,d\eta(u)
   =\frac{1}{\mu(\omega)}\eta\{u:u^{-1}\omega\in\Omega\}
   =1.
\]
When $\mu(\omega)=0$ the integrand vanishes identically. The orbit integral of the finite section weight is thus the indicator of the covered set.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean\#L200}{Orbit integral of the finite section weight}.}

Choose a nonnegative measurable cutoff $\beta$ on $G$ with $\int_R\beta(rt)\,dr=1$ for each $t$. Such a cutoff exists by properness of left translation by a closed subgroup. Put
\[
 \alpha(v)=\int_{R_f}\beta(v,u)\,d\eta(u),\qquad
 w(t)=\alpha(t_\infty)\psi(\bar t_f).
\]
To compute the orbit integral of $w$, use Tonelli to exchange the integrals over $R$ and $R_f$. With $u$ fixed, left translate by $r\mapsto(1,u^{-1})r$ in $R$. Exchange the integrals again, and with $r$ fixed, left translate by $u\mapsto r_fu$ in $R_f$. These substitutions give\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean\#L278}{From the cutoff to the product weight}.}
\[
 \int_R w(rt)\,dr
   =\int_{R_f}\psi(u^{-1}\bar t_f)
                 \left(\int_R\beta(r(t_\infty,u))\,dr\right)d\eta(u)
   =\mathbf 1_{\{\mu(\bar t_f)\ne0\}}.
\]

Since $H$ vanishes outside the covered set, insert the orbit normalization and expand the quotient integral in stages along $\Gamma_R\subset R\subset G$ to get
\[
 \int_{\Gamma_R\backslash G}H(t)\,d[t]
   =\int_G w(t)\left(\int_{\Gamma_R\backslash R}H(rt)\,d[r]\right)dt .
\]
The map $(t,r)\mapsto rt$ pushes $w(t)\,dt\,dr$ forward to the restriction of Haar measure to the covered set. Left $\Gamma_R$-invariance makes the decomposition descend to the rational-point quotient, and integrability justifies the integral identity there. The right-hand side samples only at $\bar t_f\in\Omega$, so the period formula applies.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean\#L318}{Successive unfolding on the rational-point quotient}.}

The product weight $w$ factors into archimedean and finite parts. By the normalization of Haar measure on $G_f$, the volume of $J^\circ$ is $1$. Each $J$ coset therefore has volume $[J^\circ:J]^{-1}$, so
\[
 \int_G w(t)[J^\circ:J]a(t_\infty)b(\bar t_f)\,dt
   =\left(\int_{G_\infty}\alpha(v)a(v)\,dv\right)
      \sum_{\omega\in\Omega}\frac{b(\omega)}{\mu(\omega)} .
\]
The integral in parentheses depends only on the fixed $R,A,a$ and the measure. Take it as $\kappa$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean\#L367}{Cancellation of level volumes and the archimedean constant}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/GoodDatum.lean}{526}.}
\begin{lemma}[Vacuum expansion of the finite evaluation tensor]
\label{lem:a-seesaw-vacuum-expansion}
\emitthmsource
Write $R=M^{f n_m^2}$. There exists a common constant $C\in\mathbb C$ with the following property for every tame character $\vartheta$. Write $q$ for the modulus norm of twist $\vartheta$. If the lower-chain finite variables $y_j$ are integral away from $q$, then the pure tensor $E_\vartheta(\bar y)$ obtained by evaluating the double steps has a finite expansion
\[
 E_\vartheta(\bar y)
  =C\sum_x r(x)\operatorname{Vac}_{\rm gl}(x),
\]
Here $x$ is an admissible translation and $R^{2m}r(x)$ is integral at every finite place away from $q$. If the support of the finite conductor is empty, then for each $\sigma\in\operatorname{Aut}(\mathbb C)$ we have $\sum_x|\sigma(r(x))|\le1$.
\end{lemma}
\begin{proof}
Let $\beta=\pi_M$ be the modulus element for the principal level in $E$, with $A=\operatorname{Nm}((\beta))=M^f$. Fix double step $Y_{2i}\to Y_{2i+1}\to Y_{2i+2}$ of index $i$. For a single edge $Y_j\to Y_{j+1}$, the finite Schwartz datum translated at $y_j,y_{j+1}$ is obtained by applying the finite Weil action to the initial vacuum expansion and multiplying by the character value of the determinant of the point. Its absolute value is $1$ at finite places away from $q$ and at all $\operatorname{Aut}(\mathbb C)$-conjugates. Since $y_j,y_{j+1}$ is integral away from $q$, the Weil action sends each vacuum translate to a finite linear combination on the same admissible set with coefficients integral away from $q$. The averaging denominator $A^{\dim Y_j\dim Y_{j+1}}$ of the initial datum is also a denominator of the translated expansion. With empty modulus support the sum of absolute values of the coefficients at each conjugate is at most $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L359}{Finite Weil translation of edge data and the coefficients}.}

Take the arrow product of the edge data. It is bilinear, and the arrow product of two vacuum translates is another vacuum translate times a root of unity. The new translation belongs to the finite adelic coordinate space
\[
 \operatorname{Hom}\bigl(Y_{2i+1},\,Y_{2i}^{-}\oplus Y_{2i+2}\bigr)
\]
and becomes integral away from $q$ upon multiplying the two blocks by $\beta$ and $\bar\beta$, respectively. By bilinearity and the unit absolute values of roots of unity, use the product of the two edge denominators for the denominator. The bound on the sum of conjugate absolute values is still $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L446}{Admissible expansion of the arrow product}.}

Apply double-step evaluation to this expansion. Its local evaluation theorem applies to each vacuum translate and writes it as a finite expansion of glued double-step vacuum translates with a common constant $C_i$. The two translations in the output have allowed denominator $\bar\beta$ away from $q$. The evaluation denominator counts a class of matrices modulo $\beta$ with at most $2n_m$ rows and $n_m$ columns. Writing $A^{d_i}$ for the denominator, $d_i\le2n_m^2$. Combining with the denominators of the two edges gives divisibility of the full denominator by
\[
 A^{n_m^2+n_m^2+2n_m^2}=R^4 .
\]
With empty modulus support, multiply the absolute value of each original coefficient by the absolute coefficient sum in the corresponding local expansion and add. The result for each conjugate is still at most $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L418}{Counting residue matrices and bounding the denominator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L481}{Local expansion of double-step evaluation}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L155}{The local evaluation theorem}.}

To pass to the integral vacua of the chain data, let $\kappa_j$ be the nonzero multiple giving the integral vacuum at edge $j$ from the ordinary one. Linearity of translation and gluing changes the common factor $C_i$ for double step $i$ to $c_i=C_i/(\kappa_{2i}\kappa_{2i+1})$ when using integral vacua. Take the tensor product of the expansions for all $m/2$ double steps. Each term is an admissible tuple of translations and its coefficient is the product of the double-step coefficients. The common constant is $C=\prod_i c_i$ and the total denominator divides $(R^4)^{m/2}=R^{2m}$. If the finite modulus support is empty, the sum of the absolute values under each $\sigma$ is at most the product of the separate sums, hence at most $1$. Combining repeated tuples preserves the bounds and gives the expansion.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L531}{Integral vacuum normalization and the double-step tensor product}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/BesselIntegral.lean}{200}.}
\begin{lemma}[Eichler transformations in a graded unipotent group]
\label{lem:a-bessel-eichler}
\emitthmsource
Let $\mathcal Y$ be a string grading of the Hermitian space $V$, with $g(a)$ the degree of basis index $a$, $\sigma$ the string reversal, and $J$ the Gram matrix in the rational basis with coefficients viewed as adeles. The only nonzero pairing of $J$ at index $a$ is with $\sigma(a)$, and $g(\sigma(a))=-g(a)$. Given an integer $k$, let $v$ have support in degrees strictly greater than $\max(0,k)$ and $x$ have support in degree $-k$. Put $c=x^\ast Jx/2$ with $^\ast$ the conjugate transpose. Then the matrix
\[
 U=1+v x^\ast J-(x+c v)v^\ast J
\]
is the matrix in rational coordinates of an element of the unipotent group of $\mathcal Y$.
\end{lemma}
\begin{proof}
The degree pairing gives $v^\ast Jv=0$. Since $x$ can pair only with degree $k$, we also have $x^\ast Jv=0$. Put $B=U-1$. By $J^\ast=J$, the element $c$ is conjugation-invariant. Direct multiplication gives
\[
 B^\ast J+JB=-2c\,Jv v^\ast J,\qquad
 B^\ast JB=(x^\ast Jx)\,Jv v^\ast J ,
\]
In the second formula the terms with $v^\ast Jv$ or $x^\ast Jv$ vanish. This gives $U^\ast JU=J$, so $U$ is unitary.

Now consider degrees. The term $v x^\ast J$ sends source degree $k$ to strictly higher degree. The term $x v^\ast J$ has nonzero source degrees strictly below $-k$ and target degree $-k$. Finally $v v^\ast J$ sends negative degrees to positive ones. Thus $U-1$ strictly raises degree, the unipotent condition for the string grading.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Witt/WittTheorem.lean\#L736}{The Eichler matrix}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L204}{The Eichler transformation is unipotent}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/BesselIntegral.lean}{541}.}
\begin{lemma}[Equality of Gram entries from equality of unipotent phases]
\label{lem:a-bessel-eichler-gram}
\emitthmsource
Let $\mathcal Y,\mathcal Y'$ be string gradings of $V,V'$ of lengths $s,\max(s-1,0)$, with string map $T$. Keep $J,g,\sigma$, write $J'$ for the target Gram matrix, and $^\dagger$ for the Hermitian adjoint. Fix integer weights $d'(b)$ on the target basis. Suppose $w$ passes the following phase test. For every source unipotent $U$, whenever $U-1$ has degree at least $2$ and $w(U-1)$ has degree at least $1$ relative to the target weights $d'$, we have
\[
 \mathfrak b(TU,T)=\mathfrak b(wU,w),
\]
where $\mathfrak b$ is the Weil bicharacter on the Hom space. Fix a source index $k$ and a source vector $v$ satisfying
\[
 \begin{aligned}
 g(a)<\max(1,2+g(k))&\ \Longrightarrow\ v_a=0,\\
 d'(b)\le\max(-1,g(k))&\ \Longrightarrow\ (wv)_b=0,\\
 d'(b)+g(a)\le0&\ \Longrightarrow\ 
                        w_{b,\sigma(k)}=0\ \text{or}\ v_a=0 .
 \end{aligned}
\]
Then $(T^\dagger T v)_k=(w^\dagger wv)_k$.
\end{lemma}
\begin{proof}
Take any adele $t$ and let $x$ be supported only at index $\sigma(k)$, with coordinate
\[
  \overline{\jmath{}^{-1}(J^{-1})_{k,\sigma(k)}\,t},
\]
Here $\jmath{}$ is the nonzero purely imaginary parameter of the Weil data, so $\bar{\jmath{}}=-\jmath{}$. The first support condition allows \statementref{Lemma}{lem:a-bessel-eichler} for $v,x$, and the resulting $U-1$ has degree at least $2$. In fact, $v x^\ast J$ sends degree $g(k)$ to at least $g(k)+2$, $x v^\ast J$ sends degrees at most $-g(k)-2$ to $-g(k)$, and $v v^\ast J$ sends degrees at most $-1$ to at least $1$.

For the degree condition on $w(U-1)$, check its three terms. For $wv x^\ast J$ the source degree is $g(k)$ and the second condition gives $d'$ at least $g(k)+1$ on every nonzero target row. For $wx v^\ast J$, if $v_a$ contributes, the source degree is $-g(a)$ and the third condition gives $d'$ at least $1-g(a)$ on the nonzero rows. For $wv v^\ast J$ the second condition gives $d'$ at least $0$ on each nonzero row and the degree of a nonzero source column is at most $-1$. The phase test applies.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L550}{An Eichler transformation for the phase test}.}

For a matrix $y$ put $C_y=y^\ast J'y$. Substitute $U$ into the trace formula for the Weil bicharacter to get
\[
 \operatorname{tr}(J^{-1}C_yU)
 =\operatorname{tr}(J^{-1}C_y)
      +x^\ast C_yv-v^\ast C_yx-c\,v^\ast C_yv .
\]
The first and last terms are conjugation-invariant and the two middle terms are opposite conjugates. The bicharacter evaluates the standard additive character at the trace times $\jmath{}/2$. This character is invariant under replacing its argument with its average with its conjugate, so
\[
 \mathfrak b(yU,y)=\psi_E(\jmath{} x^\ast C_yv).
\]
Row $k$ of the inverse source Gram matrix $J^{-1}$ is nonzero only at $\sigma(k)$. The choice of $x$ gives $\jmath{} x^\ast C_yv=t(J^{-1}C_yv)_k=t(y^\dagger y v)_k$. Taking $y=T,w$ in turn, the phase test gives for each $t$
\[
  \psi_E\!\left(t\bigl((T^\dagger Tv)_k-(w^\dagger wv)_k\bigr)\right)=1 .
\]
Nondegeneracy of the standard additive pairing makes the difference zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L572}{The phase trace and the additive pairing}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/BesselIntegral.lean}{765}.}
\begin{lemma}[Rational string representatives from the unipotent test]
\label{lem:a-bessel-rational-chord-representative}
\emitthmsource
Keep the grading and notation of \statementref{Lemma}{lem:a-bessel-eichler-gram}. Let $w$ be a rational map from $V$ to $V'$ satisfying its phase test with target weight $d'=0$. There is a rational unitary transformation $\delta$ of $V'$ such that $\delta w$ agrees with $T$ on each positive-degree source basis vector. In particular,
\[
 (\delta w)_{ba}=T_{ba}
 \quad\text{whenever}\quad
        g(a)>0,\quad g'(b)<g(a),
\]
where $g'$ is the target grading.
\end{lemma}
\begin{proof}
Let $V_{>0}$ be spanned by the positive-degree basis vectors. First prove that $w|_{V_{>0}}$ is injective. If there were a nonzero $v\in V_{>0}$ with $wv=0$, take a string index $a$ of minimal degree among the nonzero coordinates of $v$. Positive degrees on the string decrease by $2$ each step. The next string index $k=a+1$ therefore exists and satisfies $g(k)=g(a)-2$, and every nonzero coordinate has degree at least $\max(1,g(k)+2)$. Since $wv=0$ and $v$ vanishes in nonpositive degrees, the three conditions of \statementref{Lemma}{lem:a-bessel-eichler-gram} hold, giving $(T^\dagger T v)_k=(w^\dagger wv)_k=0$.

But $T^\dagger T$ is the shift on the source string. It sends each nonterminal string vector to a nonzero multiple of the next and kills the definite block and the terminal vector. On positive-degree columns the multiple is $-Nc_{\mathcal Y}^2$ when the degree is $1$ and $c_{\mathcal Y}$ in the other cases, with $N,c_{\mathcal Y}$ nonzero. Thus $(T^\dagger Tv)_k$ is a nonzero multiple of $v_a$, a contradiction. Hence $w|_{V_{>0}}$ is injective. Also $T$ carries the positive-degree source vectors to distinct nonzero target string vectors with the same indices, so $T$ is injective on the positive-degree part as well.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Grading.lean\#L875}{The adjoint product of the string map is a shift}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L722}{Independence of the positive-degree columns}.}

Compare the Gram matrices of the two restrictions. For positive-degree index $a,b$ take $v=e_a$ and $k=\sigma(b)$ in \statementref{Lemma}{lem:a-bessel-eichler-gram}. Since $g(a),g(b)\ge1$, the first support condition holds. By $g(k)=-g(b)\le-1$ the second condition with target weights zero is vacuous. The third says exactly that $e_a$ vanishes in nonpositive degree. Thus $(T^\dagger T e_a)_{\sigma(b)}=(w^\dagger w e_a)_{\sigma(b)}$. Multiply by entry $(b,\sigma(b))$ of the source Gram matrix to obtain at $(b,a)$
\[
 (T^\ast J'T)_{ba}=(w^\ast J'w)_{ba}.
\]
Here $y^\ast J'y=Jy^\dagger y$ is used along with the fact that row $b$ of $J$ is nonzero only at $\sigma(b)$. The number field embeds injectively into its adele ring, so this is an identity of rational-coordinate matrices.

Thus $w v\mapsto Tv$ from $w(V_{>0})$ to $T(V_{>0})$ is an isometric isomorphism of rational subspaces. By Witt extension it extends to a rational unitary transformation $\delta$ of $V'$. By construction $\delta w$ and $T$ agree in each positive-degree source column, giving the required string agreement.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Unitary/RationalPoints.lean\#L173}{Witt extension for rational unitary spaces}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L774}{A rational representative agreeing with the string map}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/BesselIntegral.lean}{642}.}
\begin{lemma}[Target transformations preserving string agreement]
\label{lem:a-bessel-chord-stabilizer}
\emitthmsource
Suppose $w$ and the string map $T$ agree in negative-degree entries of every positive-degree source column, meaning $w_{ba}=T_{ba}$ when $g(a)>0$ and $g'(b)<g(a)$. If $\gamma$ is in the source Bessel group and $\delta$ in the target unitary group, then $\delta w\gamma$ still satisfies the string agreement if and only if $\delta$ belongs to the target Bessel group. Matrices use rational coordinates.
\end{lemma}
\begin{proof}
If $\delta$ is in the target Bessel group, the matrices $\delta,\gamma$ do not lower degree. For a positive-degree source column, each component of $(w-T)\gamma$ has degree at least the degree of that column, which remains true after left multiplication by $\delta$. Also,
\[
 \delta T\gamma-T=(\delta-1)T\gamma+T(\gamma-1)
\]
has nonnegative degree. Indeed $T$ joins corresponding string coordinates and lowers degree by one, while $\delta-1$ and $\gamma-1$ strictly raise degree on the relevant string coordinates. Thus $\delta w\gamma-T$ vanishes in negative-degree entries of positive-degree source columns.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Grading.lean\#L817}{Left and right Bessel actions preserve negative-degree terms of the string map}.}

Conversely, suppose $\delta w\gamma$ satisfies string agreement. The preceding argument with $\delta=1$ shows that $w\gamma$ also satisfies it. To show that $\delta$ is in the target Bessel group, its column criterion asks for $(\delta-1)_{bk}=0$ whenever column $k$ is a string index with $g'(k)\ge0$ and row $b$ satisfies $g'(b)\le g'(k)$.

Fix $b$ and induct over the indicated columns in decreasing degree. For $k$ take the matching source string index $a$. Then $g(a)=g'(k)+1>0$ and $T_{ka}\ne0$, and the column of $T$ is nonzero only at $k$. For columns $i$ with $g'(i)>g'(k)$ the induction hypothesis gives $(\delta-1)_{bi}=0$. For columns $i$ with $g'(i)\le g'(k)$, use $g'(i)<g(a)$ and string agreement to get $(w\gamma)_{ia}=T_{ia}$. Hence
\[
 ((\delta-1)w\gamma)_{ba}=(\delta-1)_{bk}T_{ka}.
\]
Here $\delta w\gamma$ and $w\gamma$ both equal $T$, so the left-hand side is zero. Cancel the nonzero rational factor $T_{ka}$ to get $(\delta-1)_{bk}=0$. Induction and the column criterion imply that $\delta$ is in the target Bessel group.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L617}{The unique nonzero entry of the matching column}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L645}{The group preserving string agreement}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/BesselIntegral.lean}{672}.}
\begin{lemma}[The class passing the unipotent test in the target grading]
\label{lem:a-bessel-surviving-chord-class}
\emitthmsource
Keep the two string gradings. Suppose $w$ and $T$ agree on the negative-degree entries of positive-degree source columns. If $w$ also passes the phase test of \statementref{Lemma}{lem:a-bessel-eichler-gram} with target grading $d'=g'$, then $w-T$ has nonnegative degree: $w_{ba}=T_{ba}$ for all index pairs satisfying $g'(b)<g(a)$.
\end{lemma}
\begin{proof}
Induct on the target row degree $g'(b)$ in increasing order. For $g(a)>0$ use string agreement, leaving the case $g'(b)<g(a)\le0$. Let $b^\vee=\sigma'(b)$ denote the target dual index, of degree $-g'(b)>0$, so $b^\vee$ lies on the target string. Take the matching source string index $i$. Then
\[
 g(i)=1-g'(b),\qquad T_{b^\vee i}\ne0,\qquad
       T_{u i}=0\quad(u\ne b^\vee).
\]
Put $k=\sigma(a)$ and $v=e_i$ and check the three support conditions of \statementref{Lemma}{lem:a-bessel-eichler-gram}.

First $g(i)\ge2-g(a)=2+g(k)$ and $g(i)>0$. Next, $g'(u)\le\max(-1,g(k))=-g(a)$ gives $g'(u)<-g'(b)=g'(b^\vee)$. With $g(i)>0$ and string agreement this gives $w_{ui}=T_{ui}=0$. For the third condition, consider a source index $i$. If $g'(u)+g(i)\le0$ then $g'(u)\le g'(b)-1<g'(b)$, so row induction gives $w_{ua}=T_{ua}$. By $g'(u)<g'(b)<g(a)$ we get $g'(u)\le g(a)-2$, and since $T$ lowers degree by just one, $w_{ua}=0$.

This gives
\[
 (w^\dagger w)_{ki}=(T^\dagger T)_{ki}.
\]
For $u$ with $g'(u)\le g'(b^\vee)$, use $g(i)=g'(b^\vee)+1$ and string agreement to get $w_{ui}=T_{ui}$. For $u$ with $g'(u)>g'(b^\vee)$, the dual row $\sigma'(u)$ has degree strictly below $g'(b)$. The induction hypothesis and the fact that $T$ lowers degree by one give $w_{\sigma'(u),a}=0$. The entry formula for the adjoint gives $(w^\dagger)_{k u}=0$. The left-hand side now has only $(w^\dagger)_{k b^\vee}T_{b^\vee i}$ and the right only $(T^\dagger)_{k b^\vee}T_{b^\vee i}$. Cancel the nonzero factor $T_{b^\vee i}$ and use the adjoint entry formula again to get $w_{ba}=T_{ba}$, completing row induction.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Grading.lean\#L453}{Dual entries of the adjoint matrix}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L680}{The second orbit selection leaves only the string class}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/Unfolding.lean}{432}.}
\begin{lemma}[An orbit expansion of the Bessel period by constant terms]
\label{lem:a-bessel-orbit-unfold}
\emitthmsource
Let $V,V'$ be two Hermitian spaces with gradings $\mathcal Y,\mathcal Y'$ of string lengths $s,\max(s-1,0)$, respectively. Let $R,R'$ be their Bessel groups, $\Gamma'\subset \Ugrp(V')(\mathbb A)$ their rational point groups, and $R'_{\mathbb Q}=\Gamma'\cap R'$. Suppose $W$ is continuous and left rationally invariant on $R$, and equivariant for the graded unipotent character on elements raising degree by at least $2$. Let $T$ be the string map from $\mathcal Y$ to $\mathcal Y'$, $\Phi$ Weil data on $\operatorname{Hom}(V,V')$, and $\omega$ the fixed twisted Weil action. For $h\in \Ugrp(V')(\mathbb A)$ define
\[
 A(h)=\int_{R(\mathbb Q)\backslash R}W(r)
        \operatorname{CT}_{T}\bigl(\omega(r,h)\Phi\bigr)\,dr ,
\]
where the \emph{constant term} averages over positive-degree maps for the grading of $\mathcal Y,\mathcal Y'$. Then for every $h\in \Ugrp(V')(\mathbb A)$,
\[
 \int_{R(\mathbb Q)\backslash R}
       W(r)\theta\bigl(\omega(r,h)\Phi\bigr)\,dr
   =\sum_{\gamma\in R'_{\mathbb Q}\backslash\Gamma'} A(\gamma h)
\]
and the right-hand side converges absolutely.
\end{lemma}
\begin{proof}
Set $\deg_d(b,a)=d(b)-\deg_{\mathcal Y}(a)$, first with target weight $d=0$, and take rational maps modulo the rational subspace of maps satisfying $\deg_d\ge0$. The theta function is the sum of the constant terms over these classes. Indeed, the positive-degree coordinates give an isotropic subspace. Parametrize negative-degree coordinates by the dual frame. The constant term for each class is the theta value of the mixed-model slice at that rational parameter. The Weil data norm bounds the sum of the slice norms, giving absolute convergence. On a compact covering set of representatives of $R(\mathbb Q)\backslash R$, the product of $W(r)$ and the norm of $\omega(r,1)\Phi$ is bounded. This permits termwise integration.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/ConstantTerm.lean\#L492}{Rational classes and mixed-model slices}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/ConstantTerm.lean\#L549}{Absolute summation of the constant terms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L215}{Termwise integration}.}

A representative $w$ passes the unipotent character test if for each source unipotent $u$, whenever $u-1$ has degree at least $2$ and $w(u-1)$ degree at least $1$, the phase of the constant term of $w$ under $u$ cancels the unipotent phase of the source function. If the test fails, some such $u$ gives the weighted term $F_w(r)$ with $F_w(ur)=cF_w(r)$, where $|c|=1$ and $c\ne1$. In any family of classes stable under the rational Bessel action, first group the sum by rational orbits. Unfold each orbit contribution as an integral of one term on the stabilizer quotient. The term is continuous and left invariant under the discrete stabilizer. The vanishing theorem for a nontrivial phase on the quotient makes the integral zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L228}{The phase when the test fails}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L250}{An orbit integral on the stabilizer quotient}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/QuotientMeasure/UnfoldingInStages.lean\#L365}{Vanishing by a nontrivial phase on the quotient}.}

Write $\mathcal C_d$ for the classes satisfying string agreement, where $w$ and $T$ agree in the entries $(b,a)$ satisfying $\max(0,\deg_{\mathcal Y'}(b))<\deg_{\mathcal Y}(a)$. When $d=0$, \statementref{Lemma}{lem:a-bessel-rational-chord-representative} moves every passing $w$ into $\mathcal C_0$ by a rational target point. Thus only the rational target translates of $\mathcal C_0$ contribute to the integral. The rational source Bessel group preserves $\mathcal C_0$, and \statementref{Lemma}{lem:a-bessel-chord-stabilizer} shows that a rational target point maps classes of $\mathcal C_0$ back into $\mathcal C_0$ exactly when it belongs to $R'_{\mathbb Q}$. Thus $R'_{\mathbb Q}\backslash\Gamma'$ times $\mathcal C_0$ parametrizes the remaining classes. A rational change of variable expresses each contribution as an integral of the sum over $\mathcal C_0$ evaluated at $\gamma h$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L774}{Surviving classes move to classes satisfying string agreement}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L346}{Removing the other orbits}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L404}{Rational cosets and classes with string agreement}.}

Finally replace target weights $0$ by $\deg_{\mathcal Y'}$ in each block. The sum of string-agreement classes is the same Fourier coefficient for either choice. Let $v$ range over adelic maps from $V'$ to $V$ modulo rational maps, and let $v_+$ keep only entries $(a,b)$ with $\max(0,\deg_{\mathcal Y'}(b))<\deg_{\mathcal Y}(a)$. For Weil datum $\Psi$ this coefficient is
\[
 \operatorname*{mean}_{v}\,
   \frac{\bigl(H(v_+^\dagger)\Psi\bigr)(0)}
        {\psi\bigl(\jmath{}\,\operatorname{tr}(v_+T)\bigr)} ,
\]
Here $\psi$ is the standard additive character, $\jmath{}$ the nonzero imaginary parameter of the Weil data, and $H$ Heisenberg translation. For both choices of target weights, $v_+^\dagger$ has positive degree. Expand the numerator in rational classes and interchange the two translations. Class $w$ acquires character $\psi\bigl(\jmath{}\,\operatorname{tr}(v_+(w-T))\bigr)$. Averaging over $v$ keeps exactly the trivial character, hence $\mathcal C_d$. The block integral is therefore independent of the choice of target weights. With $\deg_{\mathcal Y'}$, \statementref{Lemma}{lem:a-bessel-surviving-chord-class} shows that any passing representative satisfying string agreement differs from $T$ by a map of nonnegative degree. It must belong to the class of $T$. This class is fixed by the source rational Bessel group. Phase vanishing for the other classes leaves the constant term of $T$ alone, equal to $A(\gamma h)$. The original integrable absolute sum bounds the sum of the block norms, so the resulting coset sum converges absolutely.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/ConstantTerm.lean\#L592}{The Fourier coefficient from the sum over string-agreement classes}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/BesselIntegral.lean\#L680}{Classes satisfying string agreement and passing the test}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L370}{The retained string constant term in each block}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L435}{The absolutely convergent period expansion}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/Unfolding.lean}{512}.}
\begin{lemma}[Bessel unfolding and integrability for one step]
\label{lem:a-bessel-unfold-integral}
\emitthmsource
Keep the data of \statementref{Lemma}{lem:a-bessel-orbit-unfold}. If $z$ is a rapidly decreasing automorphic function on $\Ugrp(V')(\mathbb A)$, then $A(h)z(h)$ is absolutely integrable on $R'_{\mathbb Q}\backslash \Ugrp(V')(\mathbb A)$ and
\[
 \int_{R(\mathbb Q)\backslash R} W(r)
   \int_{\Gamma'\backslash \Ugrp(V')(\mathbb A)}
     \theta\bigl(\omega(r,h)\Phi\bigr)z(h)\,dh\,dr
  =
 \int_{R'_{\mathbb Q}\backslash \Ugrp(V')(\mathbb A)}
     A(h)z(h)\,dh .
\]
\end{lemma}
\begin{proof}
Write $a_w(r,h)$ for the weighted term obtained from the decomposition using $d=0$. There exists a constant $C$ such that for every $r,h$,
\[
 \sum_w|a_w(r,h)z(h)|\le C.
\]
First use the rational source Bessel group to move $r$ to a compact covering set of representatives and take a uniform norm bound for $W(r)\omega(r,1)\Phi$. Next use $\Gamma'$ to reduce $h$. The rational action permutes $w$. After reduction, the operator norm of $\omega(1,h)$ is bounded by a power of the target height. Automorphic invariance and rapid decay of $z$ bound the corresponding product of $h$ at the original point. The sum of constant-term norms then gives $C$. Both original quotient measures are finite, so the product integrand is absolutely integrable.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L459}{Combining reduction and rapid decay}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L562}{Integrability on the product space}.}

\statementref{Lemma}{lem:a-bessel-orbit-unfold} and its blockwise proof give
\[
 \sum_{\gamma\in R'_{\mathbb Q}\backslash\Gamma'}
      |A(\gamma h)z(h)|\le C\,\operatorname{vol}\bigl(R(\mathbb Q)\backslash R\bigr).
\]
To prove this bound, take absolute values and expand each block in rational classes. The block index sets are disjoint, so the preceding sum over all classes bounds the result. Thus the absolute coset sum is integrable on $\Gamma'\backslash \Ugrp(V')(\mathbb A)$. Since $A$ is left $R'_{\mathbb Q}$-invariant and $z$ left $\Gamma'$-invariant, the unfolding formula for the quotient integral gives
\[
 \int_{\Gamma'\backslash \Ugrp(V')(\mathbb A)}
      \sum_{\gamma\in R'_{\mathbb Q}\backslash\Gamma'}A(\gamma h)z(h)\,dh
 = \int_{R'_{\mathbb Q}\backslash \Ugrp(V')(\mathbb A)}A(h)z(h)\,dh .
\]
Applying the same formula to absolute values proves absolute integrability on the right. Apply Fubini to the original double integral and replace the inner Bessel period by \statementref{Lemma}{lem:a-bessel-orbit-unfold} to get the identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L483}{A bound for the absolute coset sum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Unfolding.lean\#L518}{Quotient unfolding and Fubini}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/UnfoldingStages.lean}{678}.}
\begin{lemma}[Single-step unfolding along the lower chain]
\label{lem:a-seesaw-single-stage}
\emitthmsource
Fix a twist $\vartheta$, source form $\phi$, linear functional $t$ on the source Weyl module, and lower-chain points $g_k=(\xi_k,y_k)$. Let $k\le m-1$ and let $\mathcal Y'$ be a grading of string length $(m-2-k)_+$ on $Y_{k+1}$, with $(j)_+=\max(j,0)$. Let $R_k$ be the Bessel group of the standard grading of $Y_k$, and $R'_{\mathbb Q}$ the rational points of the Bessel group for $\mathcal Y'$. Write $W_k$ for the function on $R_k$ entering step $k+1$ and $\mathcal W_{k+1}$ for the result of unfolding with $\mathcal Y'$. Then for every rapidly decreasing automorphic function $z$ on $Y_{k+1}$,
\[
 \int_{R_k(\mathbb Q)\backslash R_k} W_k(r)
 \int_{[\Ugrp(Y_{k+1})]}
  \theta\bigl(\omega_k(rg_k,h)\Phi_k\bigr)z(h)\,dh\,dr
 =
 \int_{R'_{\mathbb Q}\backslash \Ugrp(Y_{k+1})(\mathbb A)}
    \mathcal W_{k+1}(h)z(h)\,dh ,
\]
and the right-hand side is absolutely integrable. Here $\Phi_k$ is the lower-chain kernel datum at step $k+1$ and $\omega_k$ uses that step's fixed weight and twist.
\end{lemma}
\begin{proof}
Put $\Phi_k'=\omega_k(g_k,1)\Phi_k$. The representation law for the Weil action gives
\[
 \omega_k(r,h)\Phi_k'=\omega_k(rg_k,h)\Phi_k .
\]
By definition $W_0$ is the source Bessel function of $t,\phi$. For the next standard grading the recursion is
\[
 W_{k+1}(r')=\mathcal W_{k+1}(r'g_{k+1}),
 \qquad
 \mathcal W_{k+1}(h)=
 \int_{R_k(\mathbb Q)\backslash R_k}
    W_k(r)\operatorname{CT}_{T_k}\bigl(\omega_k(r,h)\Phi_k'\bigr)\,dr ,
\]
Here $T_k$ is the string map between the two stages. The initial $W_0$ satisfies source-grading equivariance, and the generic characters of adjacent standard gradings use the same constant. A target unipotent change of variables in one unfolding sends the string map $T_k$ to $uT_k$. Since $u-1$ raises degree by at least $2$ and $T_k$ lowers it by $1$, the two maps differ by positive degree. The phase of the constant term under this change is determined by $T_kT_k^\dagger$, precisely the shift in the target character. With continuity and left rational invariance, the recursion gives the equivariance of each $W_k$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L589}{Moving $g_k$ into the kernel data}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L610}{Recursion for the unfolded functions}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/ConstantTerm.lean\#L887}{One unfolding step preserves equivariance}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L657}{Equivariance at each stage}.}

Apply \statementref{Lemma}{lem:a-bessel-unfold-integral} to $W_k$, $\Phi_k'$, $\mathcal Y'$, and $z$. Its constant-term integral is by definition $\mathcal W_{k+1}$. Reexpress the Weil action using the original data at $(rg_k,h)$ to obtain the identity and absolute integrability.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L688}{Unfolding step $k+1$ along the lower chain}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/UnfoldingStages.lean}{828}.}
\begin{lemma}[The matrix coefficient after unfolding a double step]
\label{lem:a-seesaw-double-coefficient}
\emitthmsource
Fix the functional $t$, the earlier infinite variables $\xi$, and the current terminal infinite variable $v_\infty$. For $0\le i<m/2$ consider the double step formed from the gradings of $Y_{2i},Y_{2i+1},Y_{2i+2}$. The two edge evaluation data determine the embedding of the terminal definite group. Evaluating $\mathcal W_{2i+2}$ at the product of the embedded $k$ and $(v_\infty,y_{2i+2})$ for a terminal point $k$ gives a matrix coefficient of the first $i+1$ upper-chain double lifts on the $X_{2i+2}$ side of the embedding of $k$. The functional defining the coefficient is independent of $\vartheta,\phi,y$.
\end{lemma}
\begin{proof}
Start from $\mathcal W_0$. On the stage-zero Bessel group it is the source function determined by $\phi$ and $t$, completely specified by its matrix coefficient on the definite part $\Ugrp(X_0)$ and equivariance for the unipotent character. Assume the function at even stage $2i$ is still of this form, with definite-side form $\psi$ and functional $\lambda$. We compute the functional after the double step.

Write the next two unfoldings as integrals over the two Bessel groups. Each edge contributes a theta constant term translated along the string map. Write $\Phi_i,\Phi'_i$ for the Schwartz data of the two edges after translation by the outer variables. The product of their constant terms can be computed using the arrow product of $\Phi_i,\Phi'_i$. This datum lies in
\[
 \operatorname{Hom}\bigl(Y_{2i+1},Y_{2i}^{-}\oplus Y_{2i+2}\bigr).
\]
On the first unipotent group the characters of the source function and the first-edge kernel cancel. On the second unipotent group the integral restricts the arrow product to the degree-zero term, obtained by Heisenberg translation along the combined string map followed by the degree-zero projection. The two averages give a constant $z_i$ depending only on the gradings and measures, and a double theta integral on $\Ugrp(X_{2i})$ and $\Ugrp(X_{2i+1})$ with that datum as kernel, at the definite embedding of the terminal variable in $k$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L428}{Constant terms and unipotent averages for a double step}.}

The degree-zero datum factors as an infinite Fock vector times the evaluated finite tensor. First separate the infinite and finite parts of the two Schwartz data. Weil translation, the arrow product, Heisenberg translation, and the degree-zero projection all preserve the product structure. The infinite Weil action depends only on the character weights, fixed for admissible twists. Thus the infinite vector $u_i$ depends only on the fixed string maps and infinite variables, independently of $\vartheta,y$. The finite factor is obtained by double-step evaluation of the two translated data. Absorb $z_i$ into the fixed infinite vector and use $z_i u_i$ for the infinite datum.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L705}{Factoring the real and finite data}.}

For any fixed infinite Fock vector, the double theta integral on the definite spaces gives a common terminal functional. First use a product of edge polynomials for the infinite vector and a pure tensor of edge data for the finite part. The theta kernel of the arrow product is the product of the edge theta kernels times a fixed constant. Apply the matrix coefficient formula for algebraic theta lifting to $\Ugrp(X_{2i})$ with the input functional $\lambda$ to obtain the intermediate functional. The formula for $\Ugrp(X_{2i+1})$ then gives the terminal functional, so the double integral agrees with the matrix coefficient of the two successive lifts. Linearity extends this to any finite tensor, and products of the two sets of edge polynomials span all polynomial vectors. Finally the coefficient families from terminal functionals form a finite-dimensional linear space, closed in the pointwise topology indexed by twist, finite data, input form, and terminal point. The double integrals depend continuously on the infinite vector and polynomial vectors are dense in Fock space. The formula extends to all infinite vectors with a terminal functional valid for the entire family.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L116}{The definite double theta integral and closedness of the coefficient space}.}

Take $z_i u_i$ as infinite vector. The argument above turns the double integral into a matrix coefficient of the double lift with the upper-chain evaluation tensor. Equivariance for the unipotent character is preserved on the terminal Bessel group, so this coefficient determines the source function there. The induction starts with $\lambda=t$ and $\psi=\phi$ and supplies a common functional at every even stage. Evaluate on the indicated terminal embedding.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L749}{Double-step induction and evaluation at the terminal stage}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/EdgePairEvaluation.lean}{199}.}
\begin{lemma}[Lattice support of the finite degree-zero term]
\label{lem:a-finite-zero-term-support}
\emitthmsource
In the finite Weil model, let $H(z)$ be the Heisenberg operator for displacement $z\in\mathbb A_{E,f}^{n}$. Let $C$ be the isotropic frame of a Witt decomposition in standard lattice coordinates, and $Z$ the linear map taking the finite degree-zero term along it. Write $\widehat{\mathcal O}$ for the ring of finite adelic integers and $^\ast$ for conjugate transpose. Suppose $M,M'$ satisfies $MM'^\ast=1$ and $H(Mx)F=F$ for every $x\in\widehat{\mathcal O}^{n}$. If $Z(H(y)F)\ne0$, there exists $l\in\widehat{\mathcal O}^{n}$ such that
\[
 C^\ast(y-M'l)=0.
\]
\end{lemma}
\begin{proof}
Since $C$ is a frame of the decomposition and $MM'^\ast=1$, the matrix $A=M'^\ast C$ has a finite adelic left inverse. We can further choose an invertible square matrix $B$ so that $AB$ is integral and has integral left inverse $L$. At each finite place $w$ the module $\operatorname{im}(A_w)\cap\mathcal O_w^n$ is saturated, so over the discrete valuation ring it is a direct summand. A basis for the intersection lattice is $A_wB_w$ and gives an integral left inverse $L_w$. At almost all places $A_w$ and its original left inverse are integral, so take $B_w=1$. Assembling the local matrices gives $B,L$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/EdgePairEvaluation.lean\#L204}{Finite support from an integral frame}.}

For an integral vector $a$ put $z=CBa$. By $z=M(ABa)$ we have $H(z)F=F$. Since $z$ is in the span of the isotropic frame, the averaging definition of the degree-zero term gives $Z(H(z)F')=Z(F')$ for every datum $F'$. The Heisenberg commutation relation yields
\[
 \psi_{\mathrm{sd}}(z^\ast y)\,Z(H(y)F)=Z(H(y)F),
\]
Here $\psi_{\mathrm{sd}}$ is the additive character for which the standard lattice is self-dual. By nonvanishing it always takes value $1$, so the pairing of $v=B^\ast C^\ast y$ with each integral $a$ lies in its kernel. Self-duality gives integrality of $v$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/EdgePairEvaluation.lean\#L186}{Isotropic translation and the degree-zero term}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/EdgePairEvaluation.lean\#L217}{The commutation relation and the dual lattice condition}.}

Take an integral vector $l=L^\ast v$. Conjugate transposition of $LAB=1$ gives $B^\ast C^\ast M' L^\ast=1$ and hence $B^\ast C^\ast(y-M'l)=0$. Cancel the invertible matrix $B^\ast$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/Frequency.lean}{222}.}
\begin{lemma}[A lattice map from a nonzero string constant term]
\label{lem:a-frequency-negative-degree}
\emitthmsource
Keep the two gradings $\mathcal Y,\mathcal Y'$, with string map $T$ and finite part $T_f$. Let $\alpha$ be the finite idele defining the self-dual pairing of the standard lattice. Suppose $\Phi$ factors into an infinite Fock vector and finite datum $F$, with $F$ invariant under the Heisenberg translations given by $b\widehat{\mathcal O}^{\,\dim\operatorname{Hom}(V,V')}$ for a finite idele $b$. If the constant term at $T$ of the twisted Weil translate of $\Phi$ at the adelic point $(x,x')$ is nonzero, there is a finite adelic matrix $W$ such that
\[
  W\Lambda(x_f)\subseteq\Lambda'(x_f'),
  \qquad
  W-\frac{\bar b}{\alpha}T_f\ \text{has degree at least }0 ,
\]
where lattices and matrices are written in rational coordinates of $V,V'$.
\end{lemma}
\begin{proof}
In rational coordinates of $\operatorname{Hom}(V,V')$ take the isotropic frame $C_0$ of the positive-degree coordinates. Source and target reversal both reverse the weights, so Gram matrix $J$ pairs each degree with its negative. Thus
\[
 P_{<0}=J^{-1}C_0C_0^\ast J
\]
is the diagonal projection to negative-degree coordinates. Taking the degree-zero term along $C_0$ and evaluating theta on the complement gives the constant term along the positive-degree coordinates. Factor the Weil translation and the Heisenberg translation by $T$ into infinite and finite parts. The degree-zero term on a pure tensor also factors, and the twist contributes just a scalar. Thus nonvanishing of the original constant term implies that the finite degree-zero term of the moved datum translated along $T_f$ is nonzero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/ConstantTerm.lean\#L403}{The graded Witt decomposition and the constant term}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L172}{Nonvanishing of the finite degree-zero term}.}

Let $g$ be the unitary matrix induced by $(x_f,x_f')$ in the lattice coordinates of $\operatorname{Hom}(V,V')$ and $F_g$ the finite Weil translate of $F$. Commutation of the Weil and Heisenberg actions makes $F_g$ invariant under translations in $bg\widehat{\mathcal O}^{\,\dim\operatorname{Hom}(V,V')}$. Let $z$ be the finite displacement coordinate of $T$ in this model. In \statementref{Lemma}{lem:a-finite-zero-term-support} use $M=bg$ and $M'=\bar b^{-1}g$, satisfying $MM'^\ast=1$. Since the finite degree-zero term is nonzero, there is a vectorization $l$ of an integral matrix such that
\[
 C^\ast\bigl(z-\bar b^{-1} g l\bigr)=0,
\]
where $C$ is the frame of $C_0$ in finite Weil lattice coordinates.

Let $A_x,A_{x'}$ be the coordinate matrices from the chosen standard lattices to $\Lambda(x_f),\Lambda'(x_f')$ at the two stages. Let $L_0$ be the integral matrix corresponding to $l$, and put $W=A_{x'}L_0A_x^{-1}$. Then $W\Lambda(x_f)\subseteq\Lambda'(x_f')$. If $A_H$ changes $\operatorname{Hom}(V,V')$ from finite Weil lattice coordinates to rational coordinates, then
\[
 A_H\bigl(z-\bar b^{-1}g l\bigr)
     =\operatorname{vec}\bigl(\alpha^{-1}T_f-\bar b^{-1}W\bigr).
\]
The displacement coordinate of $T$ includes the self-dual scaling $\alpha^{-1}$, and the unitary action on Hom uses left multiplication by the target matrix and right multiplication by the source inverse. Also $C^\ast=C_0^\ast J A_H$. Multiplying the frame identity on the left by $J^{-1}C_0$ gives
\[
 P_{<0}\operatorname{vec}
     \bigl(\alpha^{-1}T_f-\bar b^{-1}W\bigr)=0.
\]
This says every negative-degree entry of $W-(\bar b/\alpha)T_f$ vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L55}{Conjugate transpose of the frame}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L207}{Change of basis for the finite displacement coordinate}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L229}{The lattice map in negative degree}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/Frequency.lean}{289}.}
\begin{lemma}[String lattice inclusion for graded source and target lattices]
\label{lem:a-frequency-graded-lattices}
\emitthmsource
Under \statementref{Lemma}{lem:a-frequency-negative-degree} take finite Bessel points $r,r'$ such that $\Lambda(rx_f)$ and $\Lambda'(r'x_f')$ are graded lattices, meaning they contain every homogeneous component of their vectors. Write $\Lambda(\,\cdot\,)^+$ for lattice projection to the source string and $\Lambda'(\,\cdot\,)^-$ for intersection with the target string. Then
\[
  \frac{\bar b}{\alpha}\,
     T_f\bigl(\Lambda(rx_f)^+\bigr)
  \ \subseteq\ \Lambda'(r'x_f')^- .
\]
\end{lemma}
\begin{proof}
Let $R,R'$ be the matrix of $r,r'$ in rational coordinates. Put $c=\bar b/\alpha$ and take $W$ from \statementref{Lemma}{lem:a-frequency-negative-degree}. Then
\[
 W_0=R'W R^{-1}
\]
sends $\Lambda(rx_f)$ into $\Lambda'(r'x_f')$. The Bessel matrices and their inverses do not lower degree, and
\[
 R'T_f R^{-1}-T_f
   =(R'-1)T_f R^{-1}+T_f(R^{-1}-1)
\]
has nonnegative degree. Indeed, $T_f$ changes degree $d$ to $d-1$ between corresponding string coordinates only. On the relevant entries the Bessel conditions make the columns of $R'-1$ and rows of $R^{-1}-1$ strictly raise degree. Thus both terms have nonnegative degree. From
\[
 W_0-cT_f=R'(W-cT_f)R^{-1}+c(R'T_fR^{-1}-T_f)
\]
we see $W_0-cT_f$ also has nonnegative degree. Since $T_f$ is homogeneous of degree $-1$, the degree-$-1$ component of $W_0$ equals $cT_f$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/Grading.lean\#L817}{Bessel translations preserve the negative-degree part of the string map}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L136}{Matrix comparison under the two Bessel translations}.}

For $\lambda\in\Lambda(rx_f)$ each source homogeneous component $\operatorname{pr}_d\lambda$ is still in the source lattice. Mapping it by $W_0$ into the target lattice and taking $\operatorname{pr}'_{d-1}$ keeps it in that lattice. Sum over $d$ to obtain
\[
 cT_f\lambda=\sum_d\operatorname{pr}'_{d-1}
                         W_0\operatorname{pr}_d\lambda
            \in\Lambda'(r'x_f').
\]
Finally $T_f$ kills the definite source block and takes values in the target string space. Thus the image of the source lattice by $cT_f$ is the image of its projection to the string, and it lies in the intersection of the target lattice with the string space.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L74}{Homogeneous parts preserve graded lattices}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L108}{String projection and the string map}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Frequency.lean\#L307}{String lattice inclusion from a nonzero constant term}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/UnfoldingStages.lean}{1093}.}
\begin{lemma}[Lattice support of the unfolded functions]
\label{lem:a-seesaw-lattice-support}
\emitthmsource
Suppose $\phi\in U$ and the first finite variable $y_0$ belongs to the chosen principal level. At intermediate stage $1\le j<m$, suppose the unfolded function $\mathcal W_j$ is nonzero at some infinite point and finite point $x$. Then every finite Bessel translation $r'$ sending $x$ to a graded lattice satisfies
\[
 \bar{\mathfrak q}^{\,j}\Lambda_j^{-}\ \subseteq\ \Lambda_j'{}^{-},
 \qquad
 {\mathfrak q}^{\,j}\Lambda_j'{}^{-}\ \subseteq\ \Lambda_j^{-},
\]
Here $\mathfrak q$ is the finite idele generating the twist modulus. The lattices $\Lambda_j,\Lambda'_j$ correspond to the identity and $r'x$, respectively, and the superscript $-$ denotes intersection with the string space.
\end{lemma}
\begin{proof}
Induct on $j=k+1$. The function $\mathcal W_{k+1}$ integrates the preceding Bessel function times the single-edge theta constant term. A nonzero integral supplies a point where both factors are nonzero. Write $x_k$ for its finite variable at the preceding stage. If $k=0$, then $x_0$ is a Bessel translate of $y_0$ and can be returned to the standard graded lattice. If $k>0$, the nonzero value of the preceding function comes from $\mathcal W_k$. The induction hypothesis and existence of graded representatives give a graded lattice $\Lambda'_k$ for $x_k$ satisfying $\mathfrak q^{\,k}\Lambda_k'{}^{-}\subseteq\Lambda_k^{-}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L1092}{Choosing a lattice at the previous stage from a nonzero integral}.}

Let $\Lambda_k^+$ and $\Lambda_k'{}^+$ be the projections of the two lattices to the string spaces. Lattice pairing duality turns the preceding inclusion into $\bar{\mathfrak q}^{\,k}\Lambda_k^+\subseteq\Lambda_k'{}^+$. Write $\mathrm{sh}_k$ for the edge string map and $\mathfrak a$ for the fixed finite idele of the data. The nonzero constant term condition of \statementref{Lemma}{lem:a-frequency-graded-lattices} gives
\[
 \frac{\bar{\mathfrak q}}{\mathfrak a}\,
       \mathrm{sh}_k(\Lambda_k'{}^+)\ \subseteq\ \Lambda'_{k+1}{}^{-}.
\]
The standard lattice also satisfies $\mathrm{sh}_k(\Lambda_k^+)=\mathfrak a\Lambda_{k+1}^{-}$. Substitute the dual inclusion in the frequency condition to obtain
\[
 \bar{\mathfrak q}^{\,k+1}\Lambda_{k+1}^{-}
   =\frac{\bar{\mathfrak q}}{\mathfrak a}\,
           \mathrm{sh}_k(\bar{\mathfrak q}^{\,k}\Lambda_k^+)
   \ \subseteq\ \Lambda'_{k+1}{}^{-}.
\]
The argument works for every graded lattice in the terminal orbit.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Sandwich.lean\#L136}{Dual lattices and transfer of the lower bound}.}

It remains to prove the reverse inclusion. Use the lower bound just proved in the comparison lemma for standard string lattices. There are two possibilities. The first gives $\mathfrak q^{\,k+1}\Lambda'_{k+1}{}^{-}\subseteq\Lambda_{k+1}^{-}$. The second is possible only when $k+1$ is even and the terminal lattice splits along the definite part at some $w\mid\pi_N$. The twist modulus is coprime to $N$, so $\mathfrak q$ is a unit at $w$ and its conjugate. In the second case the splitting makes the scalar operator $z_w$ fix the terminal finite evaluation data. Equivariance along double lifts transfers this invariance to the source and gives the average over its $z_w$ powers. Ramification of the source form makes that average zero. Thus the even-stage unfolded function vanishes on the Bessel orbit, contradicting nonvanishing. Only the first possibility remains.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L1053}{Vanishing in the split case by ramification}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L1141}{The upper lattice bound and exclusion of the exceptional case}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/SeesawIdentity.lean}{535}.}
\begin{lemma}[Seesaw unfolding and the section tensor]
\label{lem:a-seesaw-unfolding}
\emitthmsource
Fix a complex linear functional $t$ on the Weyl module of $X_0$ and an archimedean adelic point $g_\infty$ of $Y_0$. Write $\mathcal P=\mathcal P_{g_\infty,t}$ for the corresponding Poincaré map. For tame character $\vartheta$ and lower-chain finite variables $y=(y_j)_{j=0}^m$, write $E_\vartheta(\bar y)$ for the pure tensor of the double-step finite data evaluated at $y$, where $\bar y_j$ is the class of $y_j$ modulo its level. Let $\Omega_j$ be the finite section classes at step $j$ and $\mu_j(\omega)$ their covering multiplicity. The terminal finite variable is the identity. Define
\[
 F_\vartheta
 =\sum_{\omega\in\Omega_0\times\cdots\times\Omega_{m-1}}
  \left(\prod_{j=0}^{m-1}\mu_j(\omega_j)^{-1}\right)E_\vartheta(\omega).
\]
There exists a constant $c_0\in\mathbb C$ depending only on $D,t,g_\infty$ such that for every $\vartheta$ and $\phi\in U$,
\[
 T_\vartheta(\mathcal P\phi)
   = c_0\,\operatorname{Res}_{X_m\to Y_m}
            \mathcal T_\vartheta(\phi;F_\vartheta),
\]
where $T_\vartheta$ is the full lower-chain lift and $\mathcal T_\vartheta(\phi;F)$ is the form on $X_m$ given by $m$ lifts of $\phi$ using upper-chain finite tensor $F$.
\end{lemma}
\begin{proof}
Let $G_j=\Ugrp(Y_j)$ be the lower-chain group at stage $j$, with Bessel subgroup $R_j$. Write $J_j$ for the level on $G_j(\mathbb A_f)$ with twist $\vartheta$, $J_j^\circ$ for the standard lattice stabilizer, $J_M$ for the chosen principal level at stage zero, and $[\cdot]$ for the corresponding rational left quotient. Write $L_j$ for the lower lift on edge $j$, including factor $[J_j^\circ:J_j]$. Interchanging the integration variables of its two-sided theta kernel gives the transpose lift $L_j^{\mathrm t}$ with the same factor. For a stage-$j$ form $v$ and a conjugate-type stage-$j+1$ form $z$,
\[
 \int_{[G_{j+1}]} z\,L_jv
   =\int_{[G_j]}(L_j^{\mathrm t}z)\,v .
\]
The arrow property of the lift and transpose lift for Schwartz data gives absolute convergence and permits exchanging the integrals. As the theta data for $L_j^{\mathrm t}$ are fixed by $J_j$, $L_j^{\mathrm t}z$ is invariant under $J_j$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L168}{Transpose lifts and level invariance}.}

\emph{Recursion for the finite section sums.}
Write $T_\vartheta^{[j]}$ for the first $j$ lifts of the lower chain, and $\xi=(\xi_i)$ and $y=(y_i)$ for the archimedean and finite coordinates of the outer variables. Let $\mathcal W_j(\xi,y;h)$ be the function remaining on $G_j$ after $j$ unfoldings and put
\[
 \Xi_j(z;\xi,y)=\int_{R_j(\mathbb Q)\backslash G_j(\mathbb A)}
                    \mathcal W_j(\xi,y;h)z(h)\,dh ,
\]
where $R_j(\mathbb Q)$ is the corresponding rational Bessel subgroup. Single-step unfolding expresses the Bessel period of the stage-$j$ remaining function and the transpose lift as a period at the next stage. Fix $(\xi,y)$ and put
$H_j(h)=\mathcal W_j(\xi,y;h)(L_j^{\mathrm t}z)(h)$. Updating outer variable $j$ to $h=(\alpha,v)$ gives
\[
 \int_{[R_j]}H_j(rh)\,dr
    =[J_j^\circ:J_j]\,
      \Xi_{j+1}\bigl(z;\xi[j\leftarrow\alpha],y[j\leftarrow v]\bigr).
\]
\statementref{Lemma}{lem:a-seesaw-single-stage} also gives integrability of the product of $\mathcal W_j$ and the conjugate-type form on the required quotient.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L267}{The single-step period recursion}.}

Suppose at an endpoint $\Xi_j$ factors as $a(\xi)S(\bar y)$, with the factorization needed only when $y_0\in J_M$ and $y_m=1$. Induct on $j$ to show that $\int_{[G_j]}z\,T_\vartheta^{[j]}(\mathcal P\phi)$ equals a constant independent of $\vartheta,\phi,z,S$ times
\[
 \sum_{\omega\in\Omega_0\times\cdots\times\Omega_{j-1}}
   \left(\prod_{i=0}^{j-1}\mu_i(\omega_i)^{-1}\right)S(\omega),
\]
where the coordinates not summed over are the identity classes.

For $j=1$ first transpose $L_0$ onto $z$. Expanding the Poincaré map averages the Bessel period over representatives of $J_M/J_0$. This quotient corresponds to $\Omega_0$ and $J_0$-invariance of the transpose lift makes the average independent of the representatives. Unfold the period for each representative. The numerator has factor $[J_0^\circ:J_0]$ and the averaging denominator is $[J_M:J_0]$, leaving $[J_0^\circ:J_M]$. Since $\mu_0=1$ and the first archimedean variable is fixed at $g_\infty$, the constant is $[J_0^\circ:J_M]a(\xi^{(0)})$, with first coordinate $g_\infty$ of $\xi^{(0)}$ and all others the identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L327}{The first period and level indices}.}

In passing from stage $j+1$ back to stage $j$, first transpose $L_j$ onto $z$ and substitute the assumed factorization in the Bessel period of $H_j$. By $1\le j<m$, updating coordinate $j$ preserves $y_0\in J_M$ and $y_m=1$. \statementref{Lemma}{lem:a-seesaw-cut-integral} turns $\Xi_j(L_j^{\mathrm t}z;\xi,y)$ into
\[
 a'(\xi)\sum_{\omega\in\Omega_j}
    \mu_j(\omega)^{-1} S(\bar y[j\leftarrow\omega]).
\]
The finite part of this formula cancels the factor $[J_j^\circ:J_j]$ in the stage-$j$ period. Here $a'(\xi)$ is the integral over $\alpha$ of $a(\xi[j\leftarrow\alpha])$ for a fixed archimedean measure depending only on $R_j$ and standard level $J_j^\circ$, so $a'$ is independent of $\vartheta$. The hypotheses follow from continuity and rational left Bessel invariance of the unfolded functions, the integrability just proved, and the lattice support bound of \statementref{Lemma}{lem:a-seesaw-lattice-support}. That bound ensures that $\Omega_j$ covers the orbit of the finite variables whenever $\mathcal W_j$ is nonzero. Apply the stage-$j$ induction hypothesis to the new factorization and combine the new step-$j$ sum with the previous $j$-fold finite sum. This gives stage $j+1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/IntegralAsCosetSum.lean\#L352}{The section integral formula for the Bessel period}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L413}{Induction on the section sum and orbit coverage}.}

\emph{Factoring the terminal period.}
Take $j=m$ and put $\psi=\mathcal T_\vartheta(\phi;E_\vartheta(\bar y))$. The terminal space $Y_m$ is definite and embeds in $X_m$ by $k\mapsto\operatorname{diag}(k,1)$. When $y_m=1$, \statementref{Lemma}{lem:a-seesaw-double-coefficient} gives a functional $\lambda_\xi$ such that $\mathcal W_m(\xi,y;k)$ is the matrix coefficient of $\psi$ for $\lambda_\xi$ at this embedding. The functional $\lambda_\xi$ depends only on $t,\xi,D$ and is independent of $\vartheta,\phi,y$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/UnfoldingStages.lean\#L828}{The matrix coefficient formula for double-step unfolding}.}

For a form $v$ on $Y_m$ take $z=\overline v$. Write $A(v,\psi)$ for the class integral over finite points whose integrand is the Gram pairing at $h$ of the algebraic value of $v$ with the Weyl vector obtained by branching from $\psi(\operatorname{diag}(h,1))$. The archimedean matrix coefficient integral gives $\Xi_m(\overline v;\xi,y)=C(\lambda_\xi)A(v,\psi)$, with coefficient $C(\lambda_\xi)$ depending only on $\lambda_\xi$ and the fixed weight and measures. Also let $d_m$ be the Weyl dimension of $Y_m$, and let $c_N=\prod_{\tau\in\Phi}\tau(\overline{\pi_N})^{|\mu_{X_m,\tau}|-|\mu_{Y_m,\tau}|}$ with $|\mu_{X_m,\tau}|$ and $|\mu_{Y_m,\tau}|$ the box counts of the source and target Young diagrams, respectively. Restriction includes the constant $c_N^{-1}$ and the target inner product is the class integral divided by $d_m$. Hence
\[
 \big\langle v,\operatorname{Res}_{X_m\to Y_m}\psi\big\rangle
  =d_m^{-1}c_N^{-1}A(v,\psi),
\]
Here $d_m,c_N$ are nonzero. Combining the two identities shows that $\Xi_m(\overline v;\xi,y)$ has the required factorization. Take\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L82}{The terminal matrix coefficient and the inner product after restriction}.}
\[
 a(\xi)=C(\lambda_\xi)d_mc_N,\qquad
 S(\bar y)=
 \big\langle v,\operatorname{Res}_{X_m\to Y_m}
                 \mathcal T_\vartheta(\phi;E_\vartheta(\bar y))\big\rangle .
\]

Substitute in the section-sum formula from the induction. The inner product is linear in the second argument, and lifting and restriction are linear in the data. Thus the weighted sum moves inside the tensor argument, giving $F_\vartheta$. For every $v$,
\[
 \big\langle v,T_\vartheta(\mathcal P\phi)\big\rangle
 =c_0\big\langle v,\operatorname{Res}_{X_m\to Y_m}
                          \mathcal T_\vartheta(\phi;F_\vartheta)\big\rangle.
\]
The constant $c_0$ from the induction depends only on $a,D,g_\infty$, and the terminal $a$ depends only on $t,D$ and the outer archimedean variables. Thus $c_0$ is common to $\vartheta$ and $\phi$. Nondegeneracy of the inner product gives the identity of forms.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L535}{The section tensor formula for the full lower chain}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/UpperBound/Seesaw/SeesawIdentity.lean}{624}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L592}{An admissible expansion of the section tensor}.}
\begin{theorem}[The seesaw identity]
\label{thm:a-seesaw}
\emitthmsource
The \emph{seesaw identity} here compares the following lifts. Fix an archimedean adelic point $g_\infty$ of $Y_0$ and a complex functional $t$ on the Weyl module of $X_0$. Let $\mathcal P=\mathcal P_{g_\infty,t}\colon U\to\operatorname{Forms}(Y_0)$ be the associated Poincaré map. There is a constant $c_{\mathrm{ss}}\in\mathbb C^\times$ independent of twist and source form such that for every twist $\vartheta$ there are chain data $\Psi_\vartheta$ satisfying
\begin{equation}
 T_\vartheta(\mathcal P\phi)
   =c_{\mathrm{ss}}\operatorname{Comp}_{\vartheta,\Psi_\vartheta}(\phi)
 \qquad(\phi\in U),
\label{eq:a-seesaw}
\end{equation}
where $T_\vartheta$ is the lift along lower chain $Y_0\to\cdots\to Y_m$ and $\operatorname{Comp}_{\vartheta,\Psi_\vartheta}$ lifts along upper chain $X_0\to\cdots\to X_m$ using glued data and then restricts to $Y_m$.
\end{theorem}
\begin{proof}
Let $F_\vartheta$ be the finite tensor of \statementref{Lemma}{lem:a-seesaw-unfolding}. The lemma also gives a constant $c_0\in\mathbb C$ such that $T_\vartheta(\mathcal P\phi)$ equals the upper-chain lift for $c_0F_\vartheta$ followed by restriction to $Y_m$. We construct chain data expressing a nonzero multiple of $c_0F_\vartheta$ independent of $\vartheta$.

Let $Q_\vartheta$ be the support of the finite twist modulus and $q_\vartheta=\operatorname{Nm}(Q_\vartheta)$ the product of the norms of those places. Put $R=M^{f n_m^2}$ and $\Delta=R^{2m}$. Write the section sum for the finite tensor as
\[
 F_\vartheta=\sum_{\omega\in\Omega_0\times\cdots\times\Omega_{m-1}}
             \left(\prod_{j=0}^{m-1}\mu_j(\omega_j)^{-1}\right)
             E_\vartheta(\omega),
\]
Here $\Omega_j$ are the section classes for lower-chain finite variables, $\mu_j$ their covering multiplicities, and $E_\vartheta(\omega)$ the pure tensor from evaluation on the classes. Representatives are integral away from $q_\vartheta$. Since $\mu_j(\omega_j)$ divides a power of $q_\vartheta$, the rational weight $\prod_j\mu_j(\omega_j)^{-1}$ is integral at every prime outside $q_\vartheta$. If $Q_\vartheta=\varnothing$, then $\#\Omega_j\le R$ and each weight has real absolute value at most $1$, so their sum is at most $R^m$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Cut.lean\#L201}{Section multiplicities and class counts}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Cut.lean\#L321}{Integrality of the weighted section sum}.}

\statementref{Lemma}{lem:a-seesaw-vacuum-expansion} gives a common constant $C\in\mathbb C$ such that for each $\omega$,
\[
 E_\vartheta(\omega)=\sum_x r_{\vartheta,\omega}(x)\,
                         C\,\operatorname{Vac}_{\rm gl}(x),
\]
where $x$ is a tuple of adelic translations at the upper stages and $\operatorname{Vac}_{\rm gl}(x)$ the tensor obtained by translating their integral vacua and then gluing in pairs. Every $x$ in the expansion is admissible, becoming integral away from $q_\vartheta$ after multiplication by $\overline{\pi_M}$. Each $\Delta r_{\vartheta,\omega}(x)$ is integral at the primes away from $q_\vartheta$, and if $Q_\vartheta=\varnothing$, then for every $\sigma\in\operatorname{Aut}(\mathbb C)$,
$\sum_x|\sigma(r_{\vartheta,\omega}(x))|\le1$.
Substituting into the section sum and collecting the coefficients of each $x$ gives
\[
 F_\vartheta=C\sum_x r_\vartheta(x)\operatorname{Vac}_{\rm gl}(x).
\]
The valuation rings are closed under addition and multiplication, so $\Delta r_\vartheta(x)$ is integral at the primes away from $q_\vartheta$. When $Q_\vartheta=\varnothing$, take the sum of absolute values under $\sigma\in\operatorname{Aut}(\mathbb C)$ and use the triangle inequality to get $\sum_x|\sigma(r_\vartheta(x))|\le R^m$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/GoodDatum.lean\#L526}{The finite pure tensor evaluation theorem}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L581}{Finite expansion of the section sum}.}

Choose a common scalar $u\in\mathbb C^\times$: take $u=\Delta/(c_0C)$ if $c_0C\ne0$ and $u=1$ if $c_0C=0$. In the former case the vacuum expansion of $u c_0F_\vartheta$ has coefficients $\Delta r_\vartheta(x)$. In the latter $u c_0F_\vartheta=0$ and use zero coefficients. In both cases the coefficients are integral away from $q_\vartheta$. If $Q_\vartheta=\varnothing$, their sum of absolute values under any conjugate is at most
\[
 \Delta R^m=R^{3m}=M^{3fm n_m^2}.
\]

Set the coordinates of each $x$ to zero at finite places not dividing $M q_\vartheta$, giving $x'$. The element $\overline{\pi_M}$ is a unit at those places, so the removed components are integral and act trivially on the vacuum. The supports of the retained and removed parts are disjoint and stable under complex conjugation, so the Heisenberg product adds no phase. Thus $\operatorname{Vac}_{\rm gl}(x')=\operatorname{Vac}_{\rm gl}(x)$. Add coefficients for the same $x'$ and discard zeros. This gives a finitely supported function $\Psi_\vartheta$ with admissible support at the places dividing $M q_\vartheta$, preserving integrality and the absolute coefficient sum bound. The glued tensor is\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ChainValuation.lean\#L107}{Reducing the support of the translations}.}
\[
 \operatorname{Glue}(\Psi_\vartheta)
 =\sum_{x'}\Psi_\vartheta(x')\operatorname{Vac}_{\rm gl}(x')
 =u c_0F_\vartheta.
\]

Finally check joint invariance. Let $K_j$ be the level of $X_j$ and take $b_j\in K_j$ with $b_m=1$. For $j<m$ let $h_j$ be the finite embedding of $b_j$ in the lower-chain group and put $h_m=1$. Each $h_j$ permutes the section classes $\Omega_j$ and preserves the multiplicities $\mu_j$. By equivariance of finite evaluation, simultaneous left translation of all lower-chain variables by $h_j$ before evaluating the double steps gives the joint Weil action of $b_j$ on the evaluated upper-chain tensor. The terminal embedding in the last double step uses the identity, so $b_m=1$ preserves this equivariance. Changing variables by $\omega_j\mapsto h_j\omega_j$ in the section sum shows that the joint Weil action fixes $F_\vartheta$ and hence $u c_0F_\vartheta$. Thus $\Psi_\vartheta$ satisfies every condition for chain data.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/Cut.lean\#L184}{Translation of sections and preservation of multiplicities}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L503}{Joint invariance of the section tensor}.}

Upper-chain lifting and restriction are linear in the finite tensor. Combining \statementref{Lemma}{lem:a-seesaw-unfolding} with $\operatorname{Glue}(\Psi_\vartheta)=u c_0F_\vartheta$ gives
\[
 u\,T_\vartheta(\mathcal P\phi)=\operatorname{Comp}_{\vartheta,\Psi_\vartheta}(\phi).
\]
The identification of automorphic and algebraic forms gives the same identity in both models. Take $c_{\mathrm{ss}}=u^{-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Seesaw/SeesawIdentity.lean\#L612}{Common normalization of the chain data}.}
\end{proof}

\section{Norm bounds for short forms and bounds for local lattice indices}
\label{sec:a-conclusions}

Equation~\eqref{eq:a-short} covers all translates and all complex automorphisms. Equation~\eqref{eq:a-index} covers any finite family drawn from finitely many translated images, with the local correction required to work simultaneously for all twists admissible at the given prime.

\thmsource{Lean source: \leansourcelink{src/New/Reduction/ShortAndEnough.lean}{254}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L231}{Rational normalization and conjugate squared norms}.}
\begin{theorem}[A(a): short integral forms span the source space]
\label{thm:short-forms}
\emitthmsource
Put $h=H-mS+L$. The forms
\begin{equation}
  \phi\in I,\qquad
  \|\Theta_1P_g\phi\|_\sigma^2\le e^h
  \quad (g\in G,\ \sigma\in\operatorname{Aut}(\mathbb C))
\label{eq:a-short}
\end{equation}
$\phi$ satisfying this bound span $U$.
\end{theorem}
\begin{proof}
Let $U_0$ be the full source space and $N$ the level prime. A source form is $M$-short if it is integral at every $p$-adic place and its conjugate value at every finite adelic point under every field automorphism of the complex numbers has squared Weyl norm at most $M$. Continue to use $\|\cdot\|_{\mathrm{Weyl}}$ for the Weyl norm on the value space.

\emph{Choosing short integral forms spanning the ramified source space.}
By \statementref{Lemma}{lem:a-short-source-basis}, $U_0$ is spanned by $e^B/4^f$-short forms.

Let $z_w$ be the finite-place scalar translation for each $w\mid\pi_N$. The proof of \statementref{Lemma}{lem:a-ramified-dimension} shows that the ramification operator $\prod_{w\mid\pi_N}(1-z_w)$ has image $U$. Each $z_w$ comes from the standard integral level, so right translation preserves integrality. At any conjugate and any point, a squared norm bound $M$ for the form gives bound $(\sqrt M+\sqrt M)^2=4M$ for the difference from its translate. After all $f$ factors the forms remain integral and their squared norms are at most $4^f(e^B/4^f)=e^B$. A linear map sends a spanning family to a spanning family of its image. If $\mathcal S$ is the family of images, then $\operatorname{span}_{\mathbb C}\mathcal S=U$ and $\mathcal S\subseteq I$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L962}{Ramification and spanning by short forms}.}

\emph{Estimating the lifts before normalization.}
Write $\mathcal P$ for the Poincaré map, $c_{\mathrm{ss}}\ne0$ for the seesaw constant, and $e_0$ for the projection to the target. For $\phi\in\mathcal S$ put $z=\mathcal P(c_{\mathrm{ss}}^{-1}\phi)$ and let $T_\vartheta$ be the lower-chain lift for twist $\vartheta$. For a fixed twist, \statementref{Theorem}{thm:a-seesaw} gives chain data $\Psi$ such that
\[
 T_\vartheta(\mathcal P\phi)=
 c_{\mathrm{ss}}\operatorname{Comp}_{\vartheta,\Psi}(\phi)
 \qquad (\phi\in U),
\]
where $\operatorname{Comp}_{\vartheta,\Psi}$ is the restriction of the upper-chain composite lift to the terminal target. Linearity of $T_\vartheta\circ\mathcal P$ gives
$T_\vartheta z=\operatorname{Comp}_{\vartheta,\Psi}(\phi)$. The projected translate is defined by $P_g^{\mathrm{proj}}\phi=|G|e_0gz$ and its normalization is $P_g\phi=c_B P_g^{\mathrm{proj}}\phi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L168}{Normalization and the seesaw identity}.}

Use the set of primes $Q$ and local gains $\gamma_p$ of \statementref{Lemma}{lem:a-composite-size} and set
\[
 G_0=\sum_{p\in Q}\gamma_p\log p,\qquad
 \beta=H-mS+2G_0+B .
\]
\statementref{Lemma}{lem:a-composite-size} uses chain data for the trivial twist and a bound on source values. Given $\sigma$, if the conjugates of the point values of the source form have squared Weyl norms at most $e^u$, then those of the composite lift are at most $e^{u+\beta}$. Take $u=B$ to obtain
\[
 \|\sigma((T_1 z)(v))\|_{\mathrm{Weyl}}^2\le e^{B+\beta}
\]
at each finite adelic point $v$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L426}{The size theorem for the composite lift}.}

After projection and translation, the point values have the expansion
\[
 \bigl(T_1(|G|e_0gz)\bigr)(v)
   = \sum_{t\in G}|G| e_0(t)\,(T_1z)(v\,a_1(tg)),
\]
Here $a_1(tg)$ is the first-block lift of group element $tg$ and the coefficients satisfy $|\sigma(e_0(t))|\le1$. The triangle inequality under $\sigma$ bounds the Weyl norm of each term by $|G|e^{(B+\beta)/2}$ and the norm of the sum by $|G|^2e^{(B+\beta)/2}$. The target squared norm is the class sum of squared pointwise norms, with each stabilizer weight at most $1$. Use the class number bound $\exp(x^{30})$ and the scale estimate $\exp(x^{30})|G|^4\le\exp(x^{99})$ to get\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L475}{The projected translate formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L519}{A size bound for the projected translate}.}
\[
 \|\Theta_1 P_g^{\mathrm{proj}}\phi\|_\sigma^2
 \le \exp(x^{30})|G|^4 e^{B+\beta}
 \le \exp(x^{99}+B+\beta).
\]

\emph{Normalization and cancellation of the local gains.}
Fix the normalization witnesses $(e_p)_p$ given by \statementref{Lemma}{lem:a-uniform-divisibility}, common to every $P_g$. The errors satisfy
\[
 \sum_{p\in J}e_p\log p\le B
\]
for any finite set $J$ of primes. Put $Q'=Q\cup\{N\}$ and define
\[
 g_p=\lfloor\gamma_p-e_p\rfloor,\qquad c_B=\prod_{p\in Q'}p^{-g_p}.
\]
The number $c_B$ is positive rational. Since the level prime has $N\ge x_1$, we have $\gamma_N=0$ and hence $\sum_{p\in Q'}\gamma_p\log p=G_0$. The rounding inequality gives
\[
 \log c_B
 =-\sum_{p\in Q'}g_p\log p
 \le -G_0 +\sum_{p\in Q'}e_p\log p+\sum_{p\in Q'}\log p
 \le -G_0+B+b .
\]
The rounding error in the last step is bounded by
$\sum_{p\in Q'}\log p\le\lceil x_1\rceil x_1+\log N\le b$. The first term uses $|Q|\le\lceil x_1\rceil$ and $p<x_1$, and the last inequality is the scale bound for the level prime.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L109}{Rounding error and the normalization bound}.}

Every automorphism $\sigma$ fixes the rational $c_B$, so multiplying by $c_B$ multiplies every conjugate squared norm by $c_B^2$. Combining the estimates gives
\[
 \|\Theta_1P_g\phi\|_\sigma^2
 \le \exp(x^{99}+B+\beta+2\log c_B)
 \le \exp(H-mS+x^{99}+4B+2b).
\]
Here $2G_0$ cancels the term $-2G_0$ in $2\log c_B$. The scales give $\ell\ge128$, $x\ge1$, and $x^{99}\le b$. Together with $a=xb$ and $f\ge1$ this yields $B=fa\ell^3\ge b$ and hence
\[
 x^{99}+4B+2b\le7B\le\ell B=L .
\]
Thus $\|\Theta_1P_g\phi\|_\sigma^2\le e^{H-mS+L}$ for each $\phi$ in $\mathcal S$ and every $g,\sigma$. Since $\mathcal S$ spans $U$, the proof is complete.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/ShortAndEnough.lean}{373}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L342}{Local lattice index of one translated image}.}
\begin{theorem}[A(b): local lattice indices of normalized images]
\label{thm:index-bound}
\emitthmsource
Let $T\subset G$ be finite. If each member of a finite family $y$ belongs to $\bigcup_{g\in T}P_g(I)$, then $y$ satisfies
\begin{equation}
  \mathcal I_{2|T|\dim_{\mathbb C}(U)B}(y).
\label{eq:a-index}
\end{equation}
\end{theorem}
\begin{proof}
Let $U_0$ be the full source space, with $u_0=\dim_{\mathbb C}U_0$ and $u=\dim_{\mathbb C}U$, and keep $Q'$, $\gamma_p$, $e_p$, $g_p$, $c_B$, and $P_g^{\mathrm{proj}}$ from \statementlink{thm:short-forms}{Theorem~A(a)}. For a $p$-adic place $\iota$ write $\mathcal O_\iota$ for the valuation ring it induces on $\mathbb C$ and $W_{\iota}^{\mathrm{int}}\subseteq W$ for the integral target lattice. By definition, $y\in W_{\iota}^{\mathrm{int}}$ is equivalent to integrality of $\Theta_\vartheta y$ at $\iota$ for every $m$-fold twist $\vartheta$ with level norm coprime to $p$. The underlying twist of an $m$-fold twist has the same modulus norm, so the local divisibility lemma applies.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/IntegralTargetForms.lean\#L65}{Definition of the integral target lattice}.}

\emph{A common correction matrix from local divisibility.}
Fix a $p$-adic place $\iota$. With the chosen loss family, \statementref{Lemma}{lem:a-uniform-divisibility} supplies a nonnegative integer $j_\iota\le e_pu_0$ and a local submodule $M_\iota$ of the integral ramified source space with two properties.
\begin{enumerate}
\item For any finite family $(\phi_i)_i$ from $I$ there is a matrix $A\in\operatorname{Mat}(\mathcal O_\iota)$ such that
$\det A\mid p^{j_\iota}$ and each $\sum_i A_{ki}\phi_i$ lies in $M_\iota$.
\item For $\phi\in M_\iota$, every admissible twist, and any chain data for it, the composite lift has $p$-adic Weyl gauge at most $p^{e_p-\gamma_p}$ at every finite adelic point.
\end{enumerate}
The same submodule $M_\iota$ works for every twist and set of chain data in the second property.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/LocalDivisibility.lean\#L482}{Local divisibility for the selected loss family}.}

\emph{Mapping the corrected source forms into the integral target lattice.}
When $p\in Q'$, the other prime factors of $c_B$ are units at $\iota$, so $|\iota(c_B)|_p=p^{g_p}$. When $p\notin Q'$, both gain and error are zero and hence $g_p=0$, so the same absolute-value formula holds. Combining this with $g_p\le\gamma_p-e_p$ shows that, for $\phi\in M_\iota$, the normalized composite lift has $p$-adic gauge at most
\[
 |\iota(c_B)|_p p^{e_p-\gamma_p}=p^{g_p+e_p-\gamma_p}\le1 .
\]
The seesaw identity transfers this bound to the normalized lower-chain lift. The projected translate formula in \statementlink{thm:short-forms}{Theorem~A(a)} also holds for arbitrary twists. Its coefficients $|G|e_0(t)$ are algebraic integers and the right translations are by elements of the standard integral level, so the local gauge of each term is at most $1$. The ultrametric inequality bounds the sum by $1$. Thus for every admissible $\vartheta$, the lift $\Theta_\vartheta P_g\phi$ is integral at $\iota$, which proves\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L151}{Local absolute value of the normalizing factor}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L490}{The projection preserves integrality}.}
\[
 P_g(M_\iota)\subseteq W_\iota^{\mathrm{int}}
 \qquad (g\in G).
\]

\emph{Bounding the logarithmic index for one translate.}
Fix $g$. For each $y_i\in P_g(I)$ in the family choose $\phi_i\in I$ with $P_g\phi_i=y_i$ and take the matrix $A$ from local divisibility. Linearity of $P_g$ gives, for each row index $k$,
\[
 \sum_i A_{ki}y_i=P_g\Bigl(\sum_i A_{ki}\phi_i\Bigr)\in W_\iota^{\mathrm{int}}.
\]
Divisibility of the determinant gives $v_p(\det A)\le j_\iota\le e_pu_0$. Thus the places above $p$ can use the same loss budget $e_pu_0$ even though the correction matrix may depend on the place. At each fixed place the matrix sends the vectors into $W_\iota^{\mathrm{int}}$ and works for every twist admissible there.

\statementref{Lemmas}{lem:a-ramified-dimension} and~\ref{lem:a-ramified-loss-scale} give $u\ge(1-f/(N-1))u_0$ and $f/(N-1)\le b^{-8}\le1/2$, hence $u_0\le2u$. For every finite set $J$ of primes,
\[
 \sum_{p\in J}(u_0e_p)\log p
 \le u_0B\le2uB.
\]
By the definition of $\mathcal I_\delta$, any finite family in a single translated image has index budget $2uB$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ShortColumns.lean\#L942}{The codimension bound for ramification}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/ShortAndEnough.lean\#L338}{The index estimate for one translate}.}

\emph{Combining finitely many translates.}
For each $y_i$ choose $g\in T$ with $y_i\in P_g(I)$ and group the indices by the choices. Fix $\iota$ and combine the correction matrices of the groups into a block diagonal matrix, restoring the index order if needed. All corrected vectors lie in $W_\iota^{\mathrm{int}}$. The determinant is the product of the block determinants, so the valuation is at most the sum of the group budgets. Summing the local losses over the same finite prime set $J$ gives total budget at most $|T|(2uB)$. For the empty family take the empty matrix with determinant $1$ and zero loss. This is the required $\mathcal I_{2|T|\dim_{\mathbb C}(U)B}(y)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Lattices/TwistedLattice.lean\#L205}{Combining local indices block by block}.}
\end{proof}

\chapter{The Second Moment and Theorem B}
\label{chap:spanning}

\begin{chapterguide}
Starting from the Petersson expansion of the scaled Poincaré map, we estimate the main and remainder terms of the amplitudes separately. Combining the two yields the second-moment bound~\eqref{eq:b-second-moment}. Selecting translates in the finite group then gives the dimension bound~\eqref{eq:b-spanning}.
\end{chapterguide}

\section{Petersson unfolding and bad types}
\label{sec:b-amplitude}

The second moment uses the Hilbert--Schmidt norms of the amplitude matrices for the translates. The expansion in \statementref{Lemma}{lem:b-amplitude-blocks} uses real-place Bessel test functions. Their normalization uses the period lower bound in the \hyperref[use:ch8-bessel]{Bessel application} of \statementref{Theorem}{thm:ch8-laplace}.

\thmsource{Lean source: \leansourcelink{src/New/Spanning/SecondMoment/SpanningTheorem.lean}{158}.}
\begin{lemma}[Petersson unfolding for the scaled Poincaré map]
\label{lem:b-amplitude-blocks}
\emitthmsource
Fix admissible data $D$. Let $\mathcal P$ be the scaled
Poincaré map and $\rho$ the unitary action of the residue linear group $G$ on principal-level forms.
Write $e_{c,i}$ for the standard basis vector in full source Euclidean coordinates indexed by the double coset $c$ and Bessel coordinate $i$.
Let $h_c$ be a double-coset representative, $\beta_c$ its cutoff function, and $W_i$ the
$i$-th coordinate of the untruncated Bessel function. For $s\in G$ let $\mathcal T(c,s,c')$ be the set of
rational elements $\gamma$ for which $h_c^{-1}\gamma_f h_{c'}$ belongs to the finite lattice stabilizer and reduces to $s$.
Define the matrix entries of the \emph{amplitude sum} by
\[
 A(c,s,c')_{i,i'}
 =\sum_{\gamma\in\mathcal T(c,s,c')}\!
   \int \beta_c(y)\beta_{c'}(\gamma_\infty^{-1}y)
     W_i(y)\overline{W_{i'}(\gamma_\infty^{-1}y)}\,dy .
\]
where the integral is over the archimedean unitary group of the source space. If $\nu>0$ is the common \emph{unipotent covolume} of the rational unipotent subgroups of the classes, then
\[
 \langle \rho(s)\mathcal P e_{c',i'},\mathcal P e_{c,i}\rangle
 =\nu^{-1} A(c,s,c')_{i,i'} .
\]
Here the \emph{Petersson inner product} is conjugate linear in the first argument, so the same equality gives the
$(c,c')$ block of $\mathcal P^*\rho(s)\mathcal P$
$\overline{A(c,s,c')}/\nu$.
\end{lemma}
\begin{proof}
Let $V$ be the Hermitian space on $Y_0$, $\mathcal G$ its adelic unitary group, $\Gamma$ the rational point group, and
$J$ the principal level at the chosen places. Let $x_c$ denote the class point corresponding to $h_c$ in the finite adelic model of $V$,
including the central translation chosen for the \emph{filling datum}. The measure-preserving homeomorphism between the archimedean models is
$x\mapsto y(x)$. Write $F_{c,i}=P_0e_{c,i}$, where $P_0$ is the unscaled Poincaré map in full source coordinates.
The dual formula for the Bessel period expresses $P_0$ as the series
\[
 F_{c,i}(g)=\sum_{\gamma\in\Gamma} f_{c,i}(\gamma g),\qquad
 f_{c,i}(g)
 =\beta_c(y(g_\infty))W_i(y(g_\infty))\,
       \mathbf 1_{x_cJ}(g_f).
\]
The dual formula expresses the original Poincaré map as source change of coordinates followed by amplitude expansion.
In defining $P_0$ in coordinates, first apply the inverse change of source coordinates.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SeriesPeriod.lean\#L692}{Bessel periods and source coordinates}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/PoincareSeries.lean\#L588}{Class points and cutoff functions}.}

Choose a lift $\widetilde s$ integral at the finite places with reduction $s$ at the selected places, and put $z(g)=F_{c',i'}(g\widetilde s)$.
Because $J$ is the kernel of reduction, the right translate $z$ remains left $\Gamma$-invariant and right $J$-invariant.
The orbit sum of absolute values of the cutoff has a uniform bound, and $\Gamma\backslash\mathcal G$ has finite volume.
Thus $f_{c,i}$ is absolutely integrable on $\mathcal G$ and remains so after multiplication by the bounded form $\overline z$.
Apply the orbit integration formula to unfold $F_{c,i}$, obtaining
\[
 \langle z,F_{c,i}\rangle
 =\int_{\Gamma\backslash\mathcal G}
     \sum_{\gamma\in\Gamma}\overline{z(\gamma g)}f_{c,i}(\gamma g)\,dg
 =\int_{\mathcal G}\overline{z(g)}f_{c,i}(g)\,dg .
\]
The finite integral is supported in $x_cJ$, where $z(x,g_f)$ is identically
$z(x,x_c)$. By the product measure and left invariance of Haar measure, the expression becomes\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/PoincareSeries.lean\#L349}{Absolute integrability and orbit integration}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/PoincareSeries.lean\#L619}{Integration over a principal-level coset}.}
\[
 \operatorname{vol}(J)\int
    \beta_c(y(x))W_i(y(x))\,\overline{z(x,x_c)}\,dx.
\]

Next expand $z(x,x_c)$ into a sum over rational points using $\gamma^{-1}$ as summation index.
Keep the notation $\widetilde s$ after conversion to the finite model. The finite indicator of a summand is $1$ exactly when
$h_{c'}^{-1}\gamma_f^{-1}h_c\widetilde s\in J$, that is, $(h_c^{-1}\gamma_f h_{c'})^{-1}\widetilde s\in J$.
As $\widetilde s$ is integral with reduction $s$, this is equivalent to
$h_c^{-1}\gamma_f h_{c'}$ being integral with the same reduction.
Thus $z(x,x_c)$ retains only terms with $\gamma\in\mathcal T(c,s,c')$, with
archimedean factor $\beta_{c'}(\gamma_\infty^{-1}y(x))
W_{i'}(\gamma_\infty^{-1}y(x))$.
Change variables by $x\mapsto y(x)$. The integrable majorant for the amplitudes ensures absolute summability,
so we may exchange the rational sum and integral to obtain
$\langle \rho(s)P_0e_{c',i'},P_0e_{c,i}\rangle=\operatorname{vol}(J)A(c,s,c')_{i,i'}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/PoincareSeries.lean\#L677}{The reduction condition for rational terms and the Petersson formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/AmplitudeSums.lean\#L578}{An integrable majorant for the amplitudes}.}

The principal level $J$ is compact open, so $\operatorname{vol}(J)>0$.
Substitute $\mathcal P=(\operatorname{vol}(J)\nu)^{-1/2}P_0$ into both arguments of the inner product.
The square of the real scaling factor times $\operatorname{vol}(J)$ is exactly $\nu^{-1}$.
The definition of the adjoint and conjugate symmetry give the matrix block formula.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/SecondMoment/SpanningTheorem.lean}{239}.}
\begin{lemma}[An upper bound for the share of bad types]
\label{lem:b-bad-types}
\emitthmsource
Fix admissible data $D$. For $i=0,1$ let $G_i$ be the product of residue linear groups at the selected places above $p_i$,
and write $g_i$ for the sum of the central idempotents of all good tuples of labels.
Then each $g_i$ is a central idempotent, and $g_0\otimes g_1$ acts on principal-level forms as the projection $e_0$ onto good forms.
The coefficient of the bad types at the identity satisfies
\[
 \operatorname{Re}\bigl((1-g_i)(1)\bigr)\le \frac{b^{-8}}2
 \qquad(i=0,1),
\]
where $(1)$ extracts the identity coefficient of the group-algebra element in parentheses.
\end{lemma}
\begin{proof}
Write $n_0=r_0$ and let $M_0=(q_0d)^{s+6}$, where $s$ is the tower exponent satisfying $2^s=m^{22}$.
Fix $i$ and write $q=p_i$. Each chosen residue field $\mathbf k_w$ has order $q$, and the number of chosen places is $f$.
Over a single residue field an allowed label is a monic squarefree polynomial of degree $n_0$, with nonzero constant term
and no root at a $M_0$-th root of unity in $\mathbf k_w$.
A good tuple has all labels allowed and includes at least one primitive label.
A primitive label is an irreducible polynomial with a root of order $q^{n_0}-1$.
The Green idempotents at a place are central and pairwise orthogonal, as in Green's character theory of finite general linear groups~\cite{Green1955}.
The idempotents for tuples are tensor products, so those of distinct tuples multiply to zero.
The sum $g_i$ over the good tuples is therefore a central idempotent.
The global good tuples are the product of those at the two level primes. On expanding $g_0\otimes g_1$,
the coefficient of each group element agrees with that of the global good idempotent,
so it acts by $e_0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/LocalGL/Green/LabelCharacters.lean\#L490}{Tensor idempotents for local labels}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/SpanningTheorem.lean\#L184}{The good projection at the two level primes}.}

Give each monic polynomial of degree $n_0$ counting weight
$\omega=(1-n_0/q)/q^{n_0}$. The admissible data ensure $1<n_0<q$.
For an allowed label $c$, the corresponding identity coefficient is at least $\omega$.
Specifically, if $\Xi_c$ is the Green character for the label, the coefficient is
$|\Xi_c(1)|^2/|\operatorname{GL}_{n_0}(\mathbf k_w)|$.
The local degree formula gives
\[
 \Xi_c(1)=
 \frac{|\operatorname{GL}_{n_0}(\mathbf k_w)|}
      {q^{n_0(n_0-1)/2}\prod_{P\mid c}(q^{\deg P}-1)} ,
\]
where the product runs over the monic irreducible factors.
The product factor in the denominator is at most $q^{n_0}$.
Substitution of the order of the finite general linear group gives an identity coefficient at least
$q^{-n_0}\prod_{j=1}^{n_0}(1-q^{-j})\ge\omega$,
The last step uses $\prod_j(1-a_j)\ge1-\sum_j a_j$ and $q^{-j}\le q^{-1}$.
Thus every good tuple has identity coefficient at least $\omega^f$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/LocalGL/Green/TauFunctions.lean\#L727}{Computing the Green label degrees in the pairing}.}

There are $q^{n_0}$ monic polynomials of degree $n_0$.
If one has a root at zero or at a $M_0$-th root of unity, it can be written as $(X-a)B$.
There are at most $(1+M_0)q^{n_0-1}$ such polynomials.
If a polynomial has a repeated factor, it can be written $P^2B$, with $P,B$ monic and $\deg B=d<n_0$.
For fixed $d$ the number of such factor pairs is at most
$q^{\lfloor(n_0-d)/2\rfloor+d}\le q^{n_0-1}$.
Summing over $d$ and including the polynomials having a forbidden root gives at most
$(1+M_0+n_0)q^{n_0-1}$.
disallowed polynomials. Therefore, with counting weight $\omega$, the allowed polynomials have total weight at least $1-\varepsilon$,
where $\varepsilon=(1+M_0+2n_0)/q\le1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/BadTypes.lean\#L47}{Counting disallowed labels}.}

On the other hand, $\mathbf F_{q^{n_0}}^\times$ has $\varphi(q^{n_0}-1)$ generators.
The minimal polynomial of each has degree $n_0$. Otherwise the generator lies in a proper subfield,
and its order is less than $q^{n_0}-1$. One minimal polynomial has at most $n_0$ such roots,
so there are at least $\varphi(q^{n_0}-1)/n_0$ primitive polynomials.
If a positive integer $N$ has exactly $j$ distinct prime divisors, then $2^j\le N$. The $a$-th prime divisor is at least $a+1$, so
\[
 \frac{\varphi(N)}{N}\ge
   \prod_{a=1}^j\left(1-\frac1{a+1}\right)=\frac1{j+1}
   \ge\frac1{2\log N+1}.
\]
Take $N=q^{n_0}-1$ and combine with $q^{n_0}\le2N$ and $\log N\le n_0\log q$.
Writing $A=2n_0(2n_0\log q+1)$ gives at least $q^{n_0}/A$ primitive polynomials.
The total weight of nonprimitive polynomials is thus at most
$(q^{n_0}-q^{n_0}/A)q^{-n_0}\le e^{-1/A}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/BadTypes.lean\#L105}{Primitive labels and total weight}.}

The tuples with every coordinate allowed therefore have total weight at least $(1-\varepsilon)^f$,
and the tuples with no primitive coordinate have total weight at most $e^{-f/A}$.
The identity coefficient summed over good tuples is at least the difference.
Bernoulli's inequality $(1-\varepsilon)^f\ge1-f\varepsilon$ gives
\[
 \operatorname{Re}\bigl((1-g_i)(1)\bigr)\le f\varepsilon+e^{-f/A}.
\]
The admissible scales ensure $f\ge9A\log b$ and
$f\varepsilon+b^{-9}\le b^{-8}/2$, which gives the claimed upper bound for the coefficient.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/BadTypes.lean\#L228}{Tuple weights}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/SpanningTheorem.lean\#L221}{Substituting the scale bounds}.}
\end{proof}

\section{Lattice decomposition and discriminant sums for the remainder}
\label{sec:b-remainder}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Cut.lean}{528}.}
\begin{lemma}[Orthogonal decomposition of the common link]
\label{lem:b-link-splitting}
\emitthmsource
Let $\gamma$ be a term of cell rank $j$ for the class pair $(c,c')$, with reduction $s$ modulo $M$ compatible with the unipotent character.
Let the nonnegative integer $z$ be at most the product of norms of the frame-intersection places of $s$. Allow $z\ne1$ only when $j=\varrho+1$ and the links coincide.
In $\operatorname{link}(\gamma)$ one can choose a complement of $\operatorname{link}(\gamma)\cap\operatorname{link}(\gamma')$ whose rank is the corank of the two links, with a lattice having integral lifts. The common lattice has full rank in $\operatorname{commonLink}(\gamma,\gamma')$. Write $D$ for the squared discriminant of the complementary lattice in the link metric, $d$ for the discriminant of the common lattice, $t$ for the torsion index of $\gamma$ in the class lattice basis, and $g$ for the level gauge of the term. Then
\[
 (tdz)^2D\le g^2.
\]
\end{lemma}

\begin{proof}
Choose a basis $B_0$ in the link intersection for the common kernel of the two last-coordinate linear forms. With respect to the positive definite link metric, extend it by $B_1$ to a basis of the intersection and then by $B_2$ to a basis of the entire link. Take the link lattice with integral lifts and write $D_0,D_1,D_2$ for the squared discriminants of its successive pieces on these blocks. The lattice basis change is block upper triangular, so its diagonal blocks control the projected lattices. The rational subspaces are pairwise orthogonal, giving original squared discriminant $D_0D_1D_2$. The projected lattice for $B_2$ still has integral lifts and gives the required complement, with $D=D_2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Cut.lean\#L543}{A three-block basis and the decomposed discriminants}.}

The image of $B_0$ under projection to the first side $X_0$ is exactly the common link. Comparing the common lattice with the projected lattice for this block gives full rank and $d^2\le D_0$. The two last-coordinate linear forms are jointly injective on the image of $B_1$, so its rank is at most $1+(j-\varrho)_+$. When $z\ne1$, at the highest cell rank with coincident links, it is exactly $2$. The bound for minors in the last coordinates of the integral lifts gives
\[
 z^2\mathfrak m^2\le D_1G^2,\qquad
 G=\max(\operatorname{termDiscNorm}(\gamma),N^f\mathfrak m),
\]
Here $\mathfrak m$ is the norm of a minor of rank $j$. The original link-lattice bound also gives
\[
 t^2D_0D_1D_2\le
 \left(M^{2f\min(j,\varrho)}\operatorname{minorGauge}(\gamma)/N^f\right)^2 .
\]
Multiply the estimates and substitute $d^2\le D_0$ to obtain $(tdz)^2D_2\mathfrak m^2\le g^2\mathfrak m^2$. By definition $g$ contains factor $G/\mathfrak m$. Since $\mathfrak m>0$, cancel $\mathfrak m^2$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Cut.lean\#L594}{Rank and gain in the last-coordinate block}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Cut.lean\#L623}{Combining the three block estimates}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Discriminants.lean}{509}.}
\begin{lemma}[Sublattice indices and discriminants]
\label{lem:b-discriminant-index}
\emitthmsource
Let $E$ be a CM field containing a primitive $5040$-th root of unity. Let $L$ be the rank-$r$ finite adelic lattice generated by the columns of the full-column-rank matrix $B=xa$, with $x$ over $E$ and $a$ invertible finite adelic. If $M\subseteq L$ is a finite-index sublattice, then
\[
 \operatorname{disc}M=\operatorname{disc}L\,[L:M].
\]
\end{lemma}
\begin{proof}
Elementary divisors describe the finite-index submodule over each valuation ring, with identity change at almost all places. Assemble these changes into an invertible finite adelic matrix $A$ such that the columns of $BA$ generate $M$. In the original column coordinates the index is $[\det A]_f$. The discriminant is the square root of the generalized index of the Gram determinant. By $(BA)^*(BA)=A^*(B^*B)A$ this index is multiplied by $[\det A]_f^2$. Take the positive square root.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Discriminants.lean\#L475}{A basis for a finite-index sublattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Discriminants.lean\#L514}{Change in the Gram discriminant}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Discriminants.lean}{720}.}
\begin{lemma}[A Dirichlet-series bound for sublattice indices]
\label{lem:b-sublattice-index-zeta}
\emitthmsource
Retain the CM field $E$ and write $R=\widehat{\mathcal O}_E$. For a rank-$r$ finite adelic lattice $L$ and $\mu\in\mathbb N$,
\[
 \sum_{\substack{M\subseteq L\\ \left[L:M\right]<\infty}} [L:M]^{-(r+\mu)}
       \le \zeta_R(\mu)^r,\qquad
 \zeta_R(\mu)=\sum_{[R:I]<\infty}[R:I]^{-\mu}.
\]
where the sum on the right is over finite-index ideals $I$ and both sides take extended nonnegative real values.
\end{lemma}
\begin{proof}
Choose a column basis to define a map from $R^r$ to $L$. It is an isomorphism at full rank, identifying the finite-index submodules and their indices.
Any finite-index ideal $I$ contains a nonzero integer $[R:I]$. It is thus a finitely generated extension of an ideal of $\mathcal O_E$, and finitely generated ideals of $R$ are principal.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Discriminants.lean\#L695}{Finite-index ideals are principal}.}

For a finite-index submodule of $R\oplus R^h$, its first projection is a finite-index ideal $I$ and its intersection with the second summand is a finite-index submodule $M'$. Fix a generator of $I$ and choose a lift in the submodule. Its second coordinate is well defined modulo $M'$ and, together with $(I,M')$, determines the submodule. Its index is $[R:I][R^h:M']$, and summing over the possible residue classes reduces the absolute value of the negative exponent of $[R^h:M']$ by $1$. Write $Z_h(s)$ for the index series of the free rank-$h$ module. The count gives $Z_{h+1}(s+1)\le \zeta_R(s+1) Z_h(s)$. Set $s=h+\mu$ and use $\zeta_R(h+\mu+1)\le\zeta_R(\mu)$ and the initial value $Z_0(\mu)=1$ to conclude by induction.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Discriminants.lean\#L172}{A product recursion for the index Dirichlet series}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Gain.lean}{814}.}
\begin{lemma}[Congruence gain for the discriminant of the common lattice]
\label{lem:b-pair-discriminant-gain}
\emitthmsource
Let the base CM field contain a primitive $5040$-th root of unity. Take two terms $\gamma,\gamma'$ in the same \emph{agreeing block} $(c,s,c')$, with \emph{cell rank} $j,j'$ and \emph{level gauge} $G,G'$, respectively.
Let $i$ be the codimension of the intersection of the two \emph{link} in either link, and let $d$ be the discriminant of the \emph{common lattice}.
Let the nonnegative integer $x$ be at most the \emph{product of meeting-place norms} of the reduction $s$, and put
\[
 X=\begin{cases}
 x,& j>\varrho\ \text{and}\ i=0,\\
 1,&\text{otherwise}.
 \end{cases}
\]
Then
\[
 (dX)^2\le (2/M)^{2if}GG'.
\]
\end{lemma}
\begin{proof}
Let $L_1,L_2$ be the parts of the two lattices in the common link space and put $D_a=\operatorname{disc}L_a$.
Write $T_1,T_2$ for the \emph{isotropic torsion index} of the two terms.
For the first term, let $k$ be its matrix in class coordinates and let $A$ be the standard isotropic space.
Define $T_1$ to be the index of $(\Lambda\cap A)+k(\Lambda\cap A)$ in $\Lambda\cap(A+kA)$,
and define $T_2$ for the second term in the same way.
The common lattice $L_{12}$ is the intersection of $L_1$ with the lattice of the second term.
By the definition of the second lattice, the pairing from $X_0$ coordinates to the second frame comes from $M$ times the standard isotropic row lattice.
The pairing maps $L_1$ into $M$ times the saturated isotropic row lattice.
Thus $[L_1:L_{12}]$ divides $T_2$. Interchanging the two terms similarly gives
$[L_2:L_{12}]\mid T_1$. Since the indices are finite, \statementref{Lemma}{lem:b-discriminant-index} gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L712}{Divisibility for indices of the common lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L756}{Change of discriminant with the index}.}
\[
 d\le D_1T_2,\qquad d\le D_2T_1,\qquad d^2\le (T_1D_1)(T_2D_2).
\]

Decompose each link along their intersection and write the squared discriminants of the complementary lattices as
$\Delta_1,\Delta_2$. If $X\ne1$, the links coincide and the first term has maximal cell rank.
The nonvanishing discriminant condition then depends only on the link, so the second term also has maximal rank.
Thus both decompositions can use the same $X$. Applying \statementref{Lemma}{lem:b-link-splitting} twice yields\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L85}{Discriminant vanishing for equal links}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Cut.lean\#L543}{Lattice decomposition of a link and its level gauge}.}
\[
 (T_1D_1X)^2\Delta_1\le G^2,\qquad
 (T_2D_2X)^2\Delta_2\le (G')^2.
\]

The difference between the two coordinate Hermitian forms gives a nondegenerate pairing on the complements.
The two terms reduce to the same element in the block. The pairing matrix of the complementary lattices divided by $M$ is therefore integral,
and the common-space vectors added in the decomposition contribute nothing to the pairing.
In source coordinates of the two links the pairing is $a^*Q(1-v)b$,
where $Q$ is positive definite and $v$ is the ratio of the two link isometries.
At every infinite place $v$ is an isometry, so $1-v$ has operator norm at most $2$.
Apply Cauchy--Schwarz to the rank-$i$ determinant and take the global norm.
The determinant index lower bound from finite-place integrality now gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L212}{A determinant estimate for the integral pairing}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L316}{Integrality of the pairing of complementary lattices}.}
\[
 1\le (2/M)^{4if}\Delta_1\Delta_2.
\]

Combining the preceding three inequalities gives
\[
 \bigl((T_1D_1)(T_2D_2)X^2\bigr)^2
 \le (2/M)^{4if}G^2(G')^2.
\]
Take square roots and substitute $d^2\le (T_1D_1)(T_2D_2)$ to get the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L373}{Combining the congruence and the link decomposition}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L826}{A squared discriminant bound for the common lattice}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Sum.lean}{86}.}
\begin{lemma}[Discriminants and coranks for pairs of near representatives]
\label{lem:b-pair-corank}
\emitthmsource
Let $S$ be admissible filling data over a CM field with a primitive $5040$-th root of unity and $f$ infinite places.
Write $k_0=\dim_E X_0$ and $n=\varrho+1$, let $b$ be the large scale, and let $M$ be the congruence level.
Fix classes $c,c'$. A pair $(\gamma,\gamma')$ consists of \emph{near representative}s if both are chosen unipotent double-coset near representatives
with a cell rank and the same compatible reduction $s$. Compatibility means that whenever $\bar u s=s\bar u'$,
the integral unipotents $u,u'$ on the two sides have the same unipotent character value.
Write $L_{12}$ for the common lattice of the two terms, the vectors in the common link that lie in both term lattices,
and put $d=\operatorname{disc}L_{12}$ and $l=k_0-\dim_E(\operatorname{span}L_{12})$.
Then
\[
  l\le n^3,\qquad 1\le d\le b^{n^3 f}.
\]
\end{lemma}
\begin{proof}
Let $j,j'$ be their respective cell ranks, $G,G'$ their respective level gauges,
and $i$ the codimension of the intersection in either link, each link having dimension $k_0+1$.
Take the norm lower bound $1$ for intersection places in \statementref{Lemma}{lem:b-pair-discriminant-gain}. Since the common lattice lies in the integral lattice, we obtain
\[
 1\le d,\qquad
 d^2\le (2/M)^{2if}GG'.
\]
The near-representative gauge bound gives $G,G'\le b^{n^3 f}$.
Also $M\ge b^{19}$ and $b\ge2$ imply $2/M\le b^{-18}$, hence
\[
  b^{18if}d\le b^{n^3 f}.
\]
Since $d\ge1$, $b>1$, and $f\ge1$, this gives $18i\le n^3$ and $d\le b^{n^3 f}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L793}{A lower bound for the common lattice discriminant}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L867}{Level gauges of near representatives}.}

The first link has domain in $X_0$ of dimension $k_0-(j-\varrho)_+$.
Restricting to the link intersection loses at most $i$ dimensions, so
$l\le i+(j-\varrho)_+\le i+1$.
Combining $18i\le n^3$ and $\varrho\ge10^5$ gives $l\le n^3$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L74}{Dimension of the common link}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L89}{Corank range for pairs of near representatives}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/FramesOverLattice.lean}{573}.}
\begin{lemma}[Counting terms for a fixed label and common lattice]
\label{lem:b-frames-over-lattice}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Fix classes $c$, a residual Bessel label $t$, and a lattice $L\subseteq L_c$ of rank $r$,
with $r+l=k_0$ and $\operatorname{disc}L\le b^{n^3 f}$.
Consider the $(c',\gamma)$ such that $\gamma$ is a chosen near representative from $c'$ to $c$, has a cell rank,
and its reduction $s$ has chosen factorization $s=s_0t$ with label $t$, and $L\subseteq L_\gamma$.
There are at most $b^{2000n^6(l+1)f}$ such $(c',\gamma)$.
\end{lemma}
\begin{proof}
First we show that the image frame determines these terms up to an admissible unipotent translation.
Let $U_c^0$ be the rational unipotent group fixing the standard frame pointwise at level $M$.
If some $u,u'\in U_c^0$ makes the image frames of $u\gamma$ and $u'\gamma'$ equal,
the reductions of the two terms are still the original reductions $s,s'$.
Equality of the image frames puts $s'^{-1}s$ in the residual Bessel subgroup, so $s,s'$ have the same coset representative.
The labels also coincide, giving $s=s'$. Two terms with the same reduction and image frame
have the same right class and $(u\gamma)^{-1}(u'\gamma')\in U_{c'}^0$.
Thus $\gamma,\gamma'$ belong to the same $U_c^0$--$U_{c'}^0$ double coset.
Uniqueness of the chosen representative gives $\gamma=\gamma'$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Terms.lean\#L586}{Reduction cosets of terms with equal image frames}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Terms.lean\#L599}{The right class and the unipotent group}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FrameCount.lean\#L121}{Injectivity of the frame for a fixed label}.}

Group by cell rank $j$ and frame pairing matrix $Z$. The near-representative bounds give
at most $b^{2f}$ and $b^{270n^3 f}$ possible values of the two parameters, respectively.
Fix a group and express a basis matrix of $L$ as $ya$, with $y$ having $r$ independent rational columns
and $a$ finite adelic invertible. Let $\delta_j(Z)$ be the specified nonzero leading principal minor.
Put $d=M\delta_j(Z)$ and $d'=M\det(YY^*)$, with $Y$ obtained by completing $Z$ using identity rows for cell rank $j$.
Write $[d]$ for the generalized index of $d$. Count within the group using the following three lattice quotients.

First, condition $L\subseteq L_\gamma$ supplies lifts of the lattice columns orthogonal to the translated frame.
Group the $\varrho$ rows of the lift matrix by their classes in the row lattice of the Gram matrix of $L$.
The index per row is $(\operatorname{disc}L)^2$, giving at most $(\operatorname{disc}L)^{2\varrho}$ groups.
Within a group translation by $U_c^0$ makes the pairing of the $X_0$ component with $y$ constant.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L435}{Counting lifts of the common lattice}.}

Second, once the pairing is fixed, the columns of the difference between the $X_0$ components of the frames lie in
the class lattice $P$ in the orthogonal complement of $y$, of rank $l$.
Group further by the classes in $P/dP$. Across the $n$ columns there are at most $[d]^{ln}$ groups.
Within a group the differences lie in $dP$, so another unipotent translation fixes the $X_0$ component to a common value.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L360}{Counting anisotropic components}.}

Third, with the $X_0$ component fixed, the shared vectors have at most $b^{366n^4 f}$ matrix values.
Fix that matrix and record the $\varrho$ isotropic rows of the moved frame in class coordinates modulo $d'$,
with at most $[d']^n$ values per row.
If all those rows agree for two terms, one more unipotent translation makes their image frames coincide.
By the first uniqueness argument the two terms are the same.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L201}{Counting shared vectors}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L275}{Congruent rows determine the frame}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L337}{Counting isotropic components}.}

The product bound from the three groupings is
\[
 (\operatorname{disc}L)^{2\varrho}[d]^{ln}\,
       b^{366n^4 f}[d']^{n\varrho}.
\]
The near-representative estimates give $[d],[d']\le b^{2n^3 f}$ and
$(\operatorname{disc}L)^2\le b^{2n^3 f}$.
After multiplying by the number of values of $j,Z$, the total exponent divided by $f$ is at most
\[
  2+270n^3+366n^4+2n^3(\varrho+ln+n\varrho)
  \le 2000n^6(l+1),
\]
Here $\varrho=n-1$. This gives the asserted count.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L485}{Combining the constants from the three groupings}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L528}{Summing over cell ranks and pairing matrices}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/FramesOverLattice.lean\#L585}{Counting labeled terms on the lattice}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/LatticesOfCorank.lean}{408}.}
\begin{lemma}[A specified row that vanishes modulo $\pi_N$ on a given sublattice]
\label{lem:b-vanishing-rows}
\emitthmsource
Assume the base CM field contains a primitive $5040$-th root of unity and write $\widehat{\mathcal O}_E$ for the finite adelic integers.
Take a finite adelic unitary element $u$. Let $\mathcal A$ be the coset family of the integral unitary group modulo the preimage of the lattice stabilizer.
For each $\phi\in\mathcal A$ choose a representative $y_\phi$ and let $\ell_\phi$ be the specified row of $y_\phi^{-1}u^{-1}$.
Let $L\subseteq u\widehat{\mathcal O}_E^{\,k_0}$ be a lattice of rank $r$ satisfying $r+l=k_0$.
There is a rational subspace $V$ of dimension $r$ such that $L$ has
\[
 L_V=(V\otimes_E\mathbb A_{E,f})\cap u\widehat{\mathcal O}_E^{\,k_0}
\]
finite index $i$ in
\[
 \operatorname{disc}L=i\operatorname{disc}L_V,\qquad
 \#\{\phi\in\mathcal A:\ell_\phi(L)\subseteq\pi_N\widehat{\mathcal O}_E\}
 \le i(N^f)^l.
\]
\end{lemma}
\begin{proof}
Take $V$ to be the rational span of $L$, that is, of the rational columns of a full-rank representation of $L$.
Take a basis matrix $m$ for $L_V$. Then $L$ is the column lattice $mA$,
where $A$ is an integral matrix invertible over the finite adeles with generalized determinant index $i=[\det A]$.
Computing the discriminant from the Gram determinant of $mA$ gives
$\operatorname{disc}L=i\operatorname{disc}L_V$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Discriminants.lean\#L659}{A saturated lattice basis and the discriminant}.}

Write $R=\widehat{\mathcal O}_E$ and $d=\pi_N$,
and let $v_\phi$ be the specified row of $y_\phi^{-1}$. If $v_\phi\equiv v_{\phi'}\pmod{d}$,
then the difference of the two rows applied to each integral column of $y_{\phi'}$ is still divisible by $d$.
Thus the specified row of $y_\phi^{-1}y_{\phi'}$ agrees with the corresponding identity row modulo $d$.
It follows that $y_\phi^{-1}y_{\phi'}$ belongs to the preimage of the lattice stabilizer, so $\phi=\phi'$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L99}{The inverse matrix row determines the coset}.}

The columns of $u^{-1}m$ span a primitive sublattice, so they extend to an integral basis of $R^{k_0}$.
For each $\phi$ satisfying the vanishing condition, record
\[
  w_\phi=d^{-1}v_\phi u^{-1}m A\in R^r
\]
its class in the row lattice of $A$, and the values of $v_\phi$ modulo $d$ on the other $l$ basis vectors.
The first entry has $[\det A]=i$ possible values. Also $[d]=N^f$,
so there are $(N^f)^l$ possibilities for the second entry.
If two $\phi$ give the same records, $w_\phi-w_{\phi'}$ is the product of an integral row and $A$.
Cancel $A$ to see that $v_\phi,v_{\phi'}$ agree modulo $d$ on every column of $u^{-1}m$.
The second record gives agreement on the other $l$ basis vectors.
Since these vectors form an integral basis, $v_\phi\equiv v_{\phi'}\pmod d$,
and the previous argument gives $\phi=\phi'$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L319}{Two sets of residue classes from the completed basis}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L373}{Substitution of the specified residue row}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L417}{Counting rows on the saturated lattice}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/SiegelLemma.lean}{516}.}
\begin{lemma}[Discriminants of orthogonal saturated lattices and short vectors of bounded product]
\label{lem:b-siegel-short-basis}
\emitthmsource
Let $E$ be a CM field containing a primitive $5040$-th root of unity. Let $f$ be the number of infinite places and $\mathrm{rd}_E$ the root discriminant.
Let $u$ be a finite adelic unitary matrix and $T\subset E^{k_0}$ a subspace of corank $s$. Let $d$ be the discriminant
of its saturated lattice $T_{\mathbb A_f}\cap u\widehat{\mathcal O}_E^{k_0}$. There are $s$ nonzero rational lattice vectors $X_i\in E^{k_0}\cap u\widehat{\mathcal O}_E^{k_0}$ spanning $T^\perp$ such that
\[
 \left(\prod_i\|X_i\|_\infty\right)^{2f}\le (8fs\,\mathrm{rd}_E)^{fs}d,
\]
where $\|\cdot\|_\infty$ is the Euclidean norm combining the Euclidean lengths at the infinite places.
\end{lemma}

\begin{proof}
Choose rational column bases $x,y$ for $T,T^\perp$ and write the saturated lattices using column bases $m=xb$ and $ya$.
Now $u^{-1}m$ and $u^{-1}ya$ are primitive integral matrices, each with an integral left inverse. Hermitian orthogonality gives $m^*ya=0$. Jacobi's complementary minor identity on the standard lattice gives equal generalized indices for the two Gram determinants. Using unitarity of $u^{-1}$ and the fact that the finite generalized index $[\ \cdot\ ]_f$ of a nonzero rational element is its absolute field norm, we obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L357}{The discriminant identity for primitive orthogonal lattices}.}
\[
 d^2=[\det(m^*m)]_f=[\det a]_f^2\,|\operatorname{Nm}_{E/\mathbb Q}\det(y^*y)|.
\]

At each infinite place choose $r_v$ so that $\Phi_v(y)r_v$ has orthonormal columns. Combine $(r_v)_v$ and $a$ into an adelic matrix $R$. The preceding identity and the local identities $\det(r_v^*\Phi_v(y)^*\Phi_v(y)r_v)=1$ give idelic absolute value $|\det R|_{\mathbb A}d\ge 1$ for its determinant.
Minkowski's second theorem gives an invertible rational matrix $B$ with $a^{-1}B^\top$ integral, such that the $2f$-th power of the product of the lengths of its rows $B_i$ under $R$ is at most $(2fs\,\mathrm{rd}_E)^{fs}/|\det R|_{\mathbb A}$. See Bombieri and Vaaler~\cite{BombieriVaaler1983} for the product form of Siegel's lemma over adeles and number fields. Put $X_i=yB_i$. Since $u^{-1}ya$ and $a^{-1}B^\top$ are integral, $X_i$ lies in the corresponding rational lattice. Since $y$ has a left inverse and $B$ is invertible, $X_i$ form a basis for $T^\perp$. The choice of $r_v$ makes the Euclidean length of $X_i$ equal to the length of $B_i$ under $R$. Substitute $|\det R|_{\mathbb A}^{-1}\le d$ and enlarge $2$ to $8$ to get the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L495}{Minkowski's second theorem in an adelic basis}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/SiegelLemma.lean}{626}.}
\begin{lemma}[A discriminant series for subspaces of fixed codimension]
\label{lem:b-subspace-height-zeta}
\emitthmsource
Assume the base CM field contains a primitive $5040$-th root of unity, with $f$ infinite places and root discriminant $\mathrm{rd}_E$.
Take a finite adelic unitary element $u$. Let $T$ range over rational subspaces of $E^{k_0}$ of codimension $l$,
and let $L_T$ be the saturation of $T$ in the unimodular lattice $u\widehat{\mathcal O}_E^{\,k_0}$. Then
\[
 \sum_{\operatorname{codim}T=l}
        (\operatorname{disc}L_T)^{-(k_0+1)}
 \le (200 f k_0\,\mathrm{rd}_E)^{f(k_0+1)l}.
\]
\end{lemma}
\begin{proof}
Put $\mathcal L=E^{k_0}\cap u\widehat{\mathcal O}_E^{\,k_0}$.
Write $\|\,\cdot\,\|_\infty$ for its Euclidean norm in all infinite coordinates,
and put $s=f(k_0+1)$. \statementref{Lemma}{lem:b-siegel-short-basis} gives $l$ nonzero vectors of $\mathcal L$,
$x_1,\dots,x_l$, whose Hermitian orthogonal complement is $T$, with
\[
 \left(\prod_{a=1}^l\|x_a\|_\infty\right)^{2f}
     \le (8 f l\,\mathrm{rd}_E)^{fl}\operatorname{disc}L_T.
\]
Enlarge the constant using $l\le k_0$, raise both sides to power $k_0+1$, and rearrange to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L520}{The product form of Siegel's lemma}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L590}{The discriminant weight of one term}.}
\[
 w(x)=(8 f k_0\,\mathrm{rd}_E)^s\|x\|_\infty^{-2s},
 \qquad
 (\operatorname{disc}L_T)^{-(k_0+1)}\le\prod_{a=1}^l w(x_a).
\]

A nonzero lattice vector has norm at least $1$, so any two distinct lattice vectors are separated by at least $1$.
The real coordinate space has dimension $2fk_0$, with $2s\ge 2fk_0+2$. A sphere packing estimate gives
$\sum_{x\in\mathcal L\setminus\{0\}}\|x\|_\infty^{-2s}\le5^{2s}$;
Using $5^2\cdot8=200$ gives
\[
 \sum_{x\in\mathcal L\setminus\{0\}}w(x)\le (200 f k_0\,\mathrm{rd}_E)^s.
\]
Choose such an ordered tuple for each subspace $T$. The orthogonality condition recovers $T$, so this correspondence is injective.
The series over $T$ is therefore bounded by the total weight of all $l$-tuples.
The tuple weight is the product of the component weights, so the total is at most
$\bigl(\sum_{x\in\mathcal L\setminus\{0\}}w(x)\bigr)^l$,
Substitution gives the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L484}{A length lower bound in the integral lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/Analysis/PackingAndSobolev.lean\#L88}{An inverse power sum over separated points}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/SiegelLemma.lean\#L630}{Summing the subspace series}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/LatticesOfCorank.lean}{587}.}
\begin{lemma}[Vanishing rows on a unimodular lattice and the total lattice weight]
\label{lem:b-row-lattice-sum}
\emitthmsource
Keep the notation of \statementref{Lemma}{lem:b-vanishing-rows} and suppose the coset family $\mathcal A$ is finite.
Assume $r+l=k_0$. Put $H=b^{n^3 f}$ and write $\mathrm{rd}_E$ for the root discriminant. Then
\[
 \sum_{\phi\in\mathcal A}\ \
 \sum_{\substack{L\subseteq u\widehat{\mathcal O}_E^{\,k_0}\\
          \operatorname{rk}L=r,\ \operatorname{disc}L\le H\\
          \ell_\phi|_L\equiv0\bmod\pi_N}}(\operatorname{disc}L)^{-k_0}
 \le
 (N^f)^l H^{2\varrho+6}
        (200 f k_0\,\mathrm{rd}_E)^{f(k_0+1)l} 2^{k_0}.
\]
\end{lemma}
\begin{proof}
Nonnegativity lets us fix $L$ first and sum over $\phi$.
Let $L_V$ be the saturated lattice from \statementref{Lemma}{lem:b-vanishing-rows},
and write $d=\operatorname{disc}L_V$ and $i=[L_V:L]$.
As $u$ is unitary, the Gram matrix of $L_V$ can be computed in integral coordinates, so $d\ge1$.
Also $i\ge1$, and \statementref{Lemma}{lem:b-discriminant-index} gives $di=\operatorname{disc}L\le H$.
The contribution for fixed $L$ is at most $(N^f)^l i(di)^{-k_0}$.
Put $\mu=2\varrho+4$. From $r\le k_0$ we obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L452}{Comparing weights under the discriminant cutoff}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L469}{A discriminant lower bound for the saturated lattice}.}
\[
 i(di)^{-k_0}
 =\frac{i(di)^{\mu+1}}{d^{k_0+\mu+1}i^{k_0+\mu+1}}
 \le H^{\mu+2}d^{-(k_0+1)}i^{-(r+\mu)}.
\]

Group $L$ by $V$, then sum over finite-index sublattices of $L_V$.
By \statementref{Lemma}{lem:b-sublattice-index-zeta}, at $r+\mu$ the sublattice index series of a rank-$r$ lattice is bounded by
the $r$-th power of the integral adelic ideal series at $\mu$.
That series at $\mu=2\varrho+4$ is at most $2$,
so the total sublattice index weight is at most $2^r\le 2^{k_0}$.
Finally sum over the rational subspaces $V$ of codimension $l$. \statementref{Lemma}{lem:b-subspace-height-zeta} gives
\[
 \sum_{\operatorname{codim}V=l}
           (\operatorname{disc}L_V)^{-(k_0+1)}
 \le (200 f k_0\,\mathrm{rd}_E)^{f(k_0+1)l}.
\]
Multiply the two bounds by $(N^f)^l H^{\mu+2}$ to get the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L570}{The series for finite-index sublattices}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L597}{Joint summation over rows and lattices}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/LatticesOfCorank.lean}{765}.}
\begin{lemma}[Inverse discriminant weights for lattices of fixed corank]
\label{lem:b-corank-lattices}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Put $\tau=b^{k_0 f/4}$ and $H=b^{n^3f}$. Let $N$ be the auxiliary prime of the filling data and $\mathcal C$ the class set.
For $r+l=k_0$, let $\mathcal L_r(c)$ be the sublattices of rank $r$ in the class lattice $L_c$
of discriminant at most $H$. Then
\[
 \sum_c\ \sum_{L\in\mathcal L_r(c)}(\operatorname{disc}L)^{-k_0}
 \le \frac{|\mathcal C|}{N^{k_0f}}\tau^{l+1}.
\]
\end{lemma}
\begin{proof}
Write $F(c)=\sum_{L\in\mathcal L_r(c)}(\operatorname{disc}L)^{-k_0}$,
and let $\mathcal A$ denote the cosets of the integral unitary group modulo the preimage of the lattice stabilizer.
Let $\pi_N$ be the specified split factor at level prime $N$, of generalized index $N^f$.
For each coset $\phi$ choose a representative $\dot\phi$ in the integral unitary group.
For any finite adelic unitary $u$, since the source level lies in the lattice stabilizer,
the chosen representative of class $[u\dot\phi]$ has the form
$\eta u y_\phi$ with $\eta$ rational unitary and $y_\phi$ an integral unitary element of $\phi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L251}{Factorization of the class representative}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L269}{The generalized index of the level factor}.}

Translation by $\eta^{-1}$ preserves the ranks and discriminants of the class lattices.
The class condition requires $(y_\phi^{-1}u^{-1})v$ to be integral, with the specified row zero modulo $\pi_N$,
so $F([u\dot\phi])$ is at most
\[
 \sum_{\substack{L\subseteq u\widehat{\mathcal O}_E^{\,k_0}\\
         \operatorname{rk}L=r,\ \operatorname{disc}L\le H\\
         \ell_\phi|_L\equiv 0\bmod \pi_N}}(\operatorname{disc}L)^{-k_0},
\]
where $\ell_\phi$ is the specified row of $y_\phi^{-1}u^{-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L174}{The row constraint from the class lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L210}{Isometric embeddings preserve the weights}.}

Let $\mathrm{rd}_E$ be the root discriminant. By \statementref{Lemma}{lem:b-row-lattice-sum} the sum over $\phi$ of the preceding bound is at most
\[
 (N^f)^l H^{2\varrho+6}
     (200 f k_0\,\mathrm{rd}_E)^{f(k_0+1)l} 2^{k_0}.
\]

This constant is at most $\tau^{l+1}/b^f$. Indeed,
\[
 b^f H^{2\varrho+6}2^{k_0}\le \tau,
 \qquad
 N^f(200 f k_0\,\mathrm{rd}_E)^{f(k_0+1)}\le\tau.
\]
the first inequality expands $H$ and uses $2^{k_0}\le b^f$ to compare the powers of $b$.
For the second, raise both sides to the $1000$-th power and use
$N\le b^{60n}$, $(200 f k_0\,\mathrm{rd}_E)^{1000}\le b$, and
$60000n+k_0+1\le250k_0$.
The lower index bound for the admissible filling data gives $|\mathcal A|\ge(N^{k_0}/b)^f$,
so for each $u$ we have\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L688}{The discriminant cutoff constant}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L708}{The root discriminant constant}.}
\[
 \sum_{\phi\in\mathcal A}F([u\dot\phi])
 \le |\mathcal A|\,\frac{\tau^{l+1}}{N^{k_0f}}.
\]

Integrate the inequality over the adelic quotient by the rational unitary group.
Right translation preserves the integrals of the class functions. The source-level stabilizers are trivial, so the integral normalized by that level equals the sum of the class values.
Thus the left integral is $|\mathcal A|\sum_c F(c)$,
and the right integral is $|\mathcal A||\mathcal C|\tau^{l+1}/N^{k_0f}$.
Cancel $|\mathcal A|$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L40}{From the translate average to the class average}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/LatticesOfCorank.lean\#L774}{Lattice count for fixed corank}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Count.lean}{177}.}
\begin{lemma}[Inverse discriminant weights for pairs of near representatives of fixed corank]
\label{lem:b-pair-disc-count}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Let $\mathcal C$ be the class set and $\overline R$ the residual image of the Bessel subgroup.
Let $N$ be the auxiliary prime of the filling data, let $\tau=b^{k_0 f/4}$, and put
\[
 n_{\mathrm p}=\frac{|\overline R|\cdot|\mathcal C|}{N^{k_0 f}},
 \qquad H=b^{n^3 f}.
\]
For $0\le l\le n^3$ let $\mathcal P_l(c,c')$ be the pairs of near representatives whose common lattice has corank $l$
and discriminant $d$ at most $H$. Then
\[
  \sum_{c,c'}\sum_{(\gamma,\gamma')\in \mathcal P_l(c,c')}
        d(\gamma,\gamma')^{-k_0}\le \tau^{l+2}n_{\mathrm p}.
\]
\end{lemma}
\begin{proof}
If $l>k_0$ the sum is empty. Assume $r=k_0-l$ from now on.
Fix the first class $c$. Let $\mathcal L_r(c)$ be the rank-$r$ sublattices of $L_c$ of discriminant at most $H$.
Each pair has a common reduction $s$, written as $s=s_0t$,
where $s_0$ is a chosen representative of $s\overline R$ and $t\in\overline R$.
Thus the two terms have the same label $t$. By the construction of the common lattice,
\[
 L_{12}\subseteq L_\gamma\cap L_{\gamma'}\subseteq L_c,
 \qquad L_{12}\in\mathcal L_r(c),
\]
where $L_\gamma$ is the lattice of vectors in $L_c$ that become orthogonal to the $\gamma$ frame after adding an integral frame vector of level $M$.
Since $L_{12}$ is full rank in the common link space, mapping the pairings into $(t,L_{12})$
gives the weight $(\operatorname{disc}L_{12})^{-k_0}$ of the corresponding lattice.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Count.lean\#L84}{The common label and lattice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Gain.lean\#L784}{Rank of the common lattice}.}

Fix $(t,L)$. Each pair is determined by two ordered terms $(c',\gamma),(c',\gamma')$,
both with label $t$ and term lattices containing $L$.
\statementref{Lemma}{lem:b-frames-over-lattice} bounds the number of choices for each term by
$b^{2000n^6(l+1)f}$, so each fiber has cardinality at most
\[
 b^{4000n^6(l+1)f}\le b^{10^5n^9f}\le \tau,
\]
The first comparison of exponents uses $l+1\le2n^3$, and the second uses the admissible lower bound for $k_0/4$.
Summing over the fibers, the contribution for $c$ is at most
$|\overline R|\tau\sum_{L\in\mathcal L_r(c)}(\operatorname{disc}L)^{-k_0}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Count.lean\#L125}{Counting pairs for a fixed first class}.}

Finally \statementref{Lemma}{lem:b-corank-lattices} gives
\[
 \sum_{c\in\mathcal C}\sum_{L\in\mathcal L_r(c)}
     (\operatorname{disc}L)^{-k_0}
 \le \frac{|\mathcal C|}{N^{k_0 f}}\tau^{l+1}.
\]
Multiplying by the preceding factor $|\overline R|\tau$ gives the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Count.lean\#L187}{Total weight of pairs of fixed corank}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Sum.lean}{242}.}
\begin{lemma}[A weighted sum over pairs of near representatives]
\label{lem:b-weighted-near-pairs}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Keep $\tau,n_{\mathrm p},k_0$ as in \statementref{Lemma}{lem:b-pair-disc-count},
and let $\mathcal P(c,c')$ be any set of pairs of near representatives, with $B\ge0$.
For a pair let $l,d$ be its common lattice corank and discriminant, and $G,G'$ its two level gauges.
Suppose each pair admits $\eta>0$ and $D$ such that both cells have second-moment constants at most $D$ and
\[
   (d\eta)^2\le GG',\qquad \tau^{l+6}D/\eta^{k_0}\le B.
\]
If $a(\gamma),a(\gamma')$ are the sizes of its two terms, then
\[
  \sum_{c,c'}\sum_{(\gamma,\gamma')\in\mathcal P(c,c')}
        a(\gamma)a(\gamma')\le \tau B.
\]
\end{lemma}
\begin{proof}
By definition of the individual sizes,
\[
   a(\gamma)^2\le \frac{\tau^4 D}{n_{\mathrm p}G^{k_0}},
   \qquad
   a(\gamma')^2\le \frac{\tau^4 D}{n_{\mathrm p}(G')^{k_0}} .
\]
The denominators are positive. Multiply the two bounds, take the square root, and use $(d\eta)^2\le GG'$ to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L173}{Product of the sizes for one pair}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L208}{Substituting the budget}.}
\[
  a(\gamma)a(\gamma')\le
  \frac{\tau^4 D}{n_{\mathrm p}(d\eta)^{k_0}}
  \le \frac{B}{\tau^{l+2}n_{\mathrm p}}d^{-k_0}.
\]

By \statementref{Lemma}{lem:b-pair-corank} only coranks $0\le l\le n^3$ occur,
and the discriminants all meet the cutoff in \statementref{Lemma}{lem:b-pair-disc-count}.
Sum the inequality by corank $l$. By nonnegativity, enlarge each group to $\mathcal P_l(c,c')$.
The inverse discriminant bound for pairs gives contribution at most $B$ from each group.
Thus the total is at most $(n^3+1)B$.
The admissible data give $n\le b$, $2\le b$, and $b^4\le\tau$,
so $n^3+1\le 2b^3\le b^4\le\tau$ and the result follows.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L233}{Bounding the number of corank groups}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L248}{A weighted sum over pairs of near representatives}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Sum.lean}{744}.}
\begin{lemma}[Frame-intersection places control the square sum for equal links]
\label{lem:b-link-meet}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Choose a set $\Omega$ of residual elements and a positive integer $z$ such that, for each $s\in\Omega$,
the product of the norms of the finite places where the frame span and its image under $s$ intersect nontrivially after reduction is at least $z$.
In each block take only the terms of nonzero discriminant, sum truncated amplitudes with the same link, and square the absolute value.
The resulting sum of squares over blocks and links, divided by $\nu^2$, is at most
\[
 \left(\frac{b^{2f}}{z}\right)^{k_0}D_{\mathrm{main}},
\]
where $k_0$ is the rank of $X_0$, $f$ the number of infinite places, $\nu$ the unipotent covolume, and
$D_{\mathrm{main}}$ the square of the full source dimension divided by the product of the Bessel degrees times the mass of the standard lattice.
\end{lemma}
\begin{proof}
Fix classes $c,c'$ and $s\in\Omega$. For each link $\Lambda$,
let $\mathcal T_\Lambda$ consist of the terms of nonzero discriminant with link $\Lambda$.
This set is stable under left and right unipotent actions and lies in the remainder set $\Gamma_*$.
By the block amplitude bound for near representatives, the squared absolute value of its truncated sum divided by $\nu^2$
is bounded by the sum of the size products for ordered pairs of near representatives in $\mathcal T_\Lambda$.
A near representative is a chosen unipotent double-coset representative whose two reduced regions intersect at infinity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L538}{Pairs of near representatives from the same block}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L566}{A product bound for near representatives}.}

Any such pair has the same link, nonzero discriminants, and a compatible reduction.
The first term already determines the reduction $s$ and link $\Lambda$.
Thus each ordered pair occurs at most once when summing over $s$ and $\Lambda$.
It remains to bound the weight of equal-link pairs for which the frame-intersection product is at least $z$.

Write $\tau=b^{k_0 f/4}$. For such pairs the common link has corank at most $1$.
The equal links and nonzero discriminants make both cells have maximal rank,
so the corank is at most the difference between the maximal rank and the isotropic frame dimension, namely $1$.
The two cell constants are at most $D_{\mathrm{main}}$.
Let $d$ be the pair discriminant and $g,g'$ the two level gauges.
\statementref{Lemma}{lem:b-pair-discriminant-gain} gives $(zd)^2\le gg'$.
In \statementref{Lemma}{lem:b-weighted-near-pairs} we may therefore use gain $\eta=z$,
cell constant bound $D_{\mathrm{main}}$, and budget
$B=\tau^7D_{\mathrm{main}}/z^{k_0}$, since the common corank $l$ satisfies $l+6\le7$.
Thus the weight of the pairs is at most
\[
 \tau B=\frac{\tau^8}{z^{k_0}}D_{\mathrm{main}}
       =\left(\frac{b^{2f}}{z}\right)^{k_0}D_{\mathrm{main}}.
\]
Substitute this into the block square sum to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L248}{A weighted sum over pairs of near representatives}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L454}{Gain for pairs with equal links}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/RemainingTerms/Sum.lean}{676}.}
\begin{lemma}[Collecting the square sum of the remainder]
\label{lem:b-off-link-square}
\emitthmsource
Let $S$ be admissible filling data and assume the CM field contains a primitive $5040$-th root of unity.
Let $\Omega$ be any residual set and $\Gamma_*$ the union of two sets of rational terms:
terms of nonzero discriminant, and terms of zero discriminant whose two unipotent characters are compatible and which change the isotropic frame span.
Write $A_*$ for the truncated amplitude sum of $\Gamma_*$. Suppose the nonzero-discriminant terms, summed by link,
have total squared absolute value over blocks in $\Omega$ at most $C\nu^2$, with $C\ge0$. Then
\[
 \frac1{\nu^2}\sum_{c,c'}\sum_{s\in\Omega}
       \|A_*(c,s,c')\|_{\mathrm{HS}}^2
 \le C+b^{-k_0f} D_{\mathrm{id}},
 \qquad D_{\mathrm{id}}=|\overline R|u_0 ,
\]
Here $\nu$ is the unipotent covolume, $k_0$ the rank of $X_0$, $f$ the number of infinite places,
$\overline R$ the residual Bessel subgroup, and $u_0$ the full source dimension.
\end{lemma}
\begin{proof}
Fix a block $(c,s,c')$. Put all zero-discriminant terms in one group
and group the nonzero-discriminant terms by link. Both the link and discriminant are invariant under left and right unipotent actions,
so the groups are stable, and the truncated group sums can be added absolutely.
By the triangle inequality, the squared absolute value of the block is at most the sum of norm products over all ordered group pairs.
For two identical nonzero-discriminant groups, retain the squared absolute value of their sum.
The remaining products are cross-products of distinct groups and the square of the zero-discriminant group.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L504}{Stable groups by discriminant and link}.}

A near representative is a chosen unipotent double-coset representative in the block with a cell rank,
for which some archimedean point and its inverse image both lie in the bounded reduced region.
Near representatives occur only in blocks whose reduction makes the two characters compatible.
For any two groups, the near-representative estimate on each gives the following bound for the product of norms:
\[
 \nu^2\sum_{\gamma,\gamma'}d_{c,c'}(\gamma)d_{c,c'}(\gamma'),
\]
here $d_{c,c'}(\gamma)$ is the size of one term and the two indices range over the two groups' near representatives.
Each ordered pair determines its group pair. If the product was excluded from the retained square sum,
the links differ or at least one discriminant vanishes.
The upper bounds can therefore be summed directly over pairs of that type.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L566}{Bounding the product of two group amplitudes}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L606}{Expanding the squared absolute value by groups}.}

When also summing over $s$, each representative $\gamma$ lies only in the block with reduction
$h_c^{-1}\gamma_f h_{c'}$. Thus pairs from different blocks are distinct.
We show that the total weight of these pairs is at most $b^{-k_0 f}D_{\mathrm{id}}$.
Write $\tau=b^{k_0 f/4}$.
\statementref{Lemma}{lem:b-weighted-near-pairs} takes the following data for each pair:
common link corank $l$, pair discriminant $d$, positive gain $\eta$,
and an upper bound $D$ for both cell constants.
If $(d\eta)^2$ is at most the product of the two level gauges and
$\tau^{l+6}D/\eta^{k_0}\le B$, then the total weight is at most $\tau B$.
The proof groups by common link corank and applies inverse discriminant counting in each group.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L248}{A uniform weighted sum over pairs of near representatives}.}

Here we may take $B=D_{\mathrm{id}}/\tau^{10}$ throughout.
If the links agree but the pair is outside the retained square terms,
both discriminants vanish. The common link has corank $l=0$,
and both cell constants equal $D_{\mathrm{id}}/\tau^{16}$.
Taking $\eta=1$ gives $\tau^6D=B$.
If the links differ, let $i\ge1$ be their link corank.
\statementref{Lemma}{lem:b-pair-discriminant-gain} gives gain $\eta=(M/2)^{if}$, and the proof of \statementref{Lemma}{lem:b-pair-corank} gives $l\le i+1$.
Take $D=D_{\mathrm{main}}$ and put $u=\tau(2/M)^{k_0 f}$.
Using $\tau^4=b^{k_0f}$, $\tau\ge1$, and $M\ge 2b$ gives $u\le1$.
Combining with $D_{\mathrm{main}}\le(M/b^6)^{k_0f}D_{\mathrm{id}}$ gives
\[
 \frac{\tau^{l+6}D_{\mathrm{main}}}{(M/2)^{ik_0f}}
 \le \tau^7 u^iD_{\mathrm{main}}
 \le \tau^8(2/b^6)^{k_0f}D_{\mathrm{id}}
 \le \tau^{-12}D_{\mathrm{id}}\le B.
\]
Thus the total weight is at most
$\tau B=\tau^{-9}D_{\mathrm{id}}\le b^{-k_0f}D_{\mathrm{id}}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L384}{Gains and constants for distinct links and zero discriminants}.}

By hypothesis the retained groups contribute at most $C\nu^2$ in total.
Add the bound for the pair weights multiplied by $\nu^2$ and divide by $\nu^2$ to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/SquareExpansion.lean}{635}.}
\begin{lemma}[The Bessel remainder with one reduction fixed]
\label{lem:b-bessel-remainder}
\emitthmsource
Let $S$ be admissible filling data over a CM field with a primitive $5040$-th root of unity.
Let $\overline R$ be the image of the Bessel subgroup in the residual group $G_0\times G_1$.
For $i=0,1$ put
\[
 \Omega_i=\{s:\ s_i=t_i\ \text{for some }t\in\overline R\}.
\]
Use the amplitude notation of \statementref{Lemma}{lem:b-amplitude-blocks}.
Let $A_{\mathrm{off}}$ be the amplitude sum over rational terms outside the Bessel subgroup, and put

\[
 E(s)=\frac{1}{\nu^2}\sum_{c,c'}\|A_{\mathrm{off}}(c,s,c')\|_{\mathrm{HS}}^2 .
\]
If $u_0$ is the full source dimension, then
\[
 \sum_{s\in\Omega_i}E(s)\le b^{-12}|\overline R|u_0.
\]
\end{lemma}
\begin{proof}
Put $M=p_0p_1$ and let $f$ count the infinite places of the base CM field. Let $k_0$ be the rank of the
definite space $X_0$ in the Bessel construction and let $D_{\mathrm{id}}=|\overline R|u_0$.
Put $D_{\mathrm{main}}=u_0^2/(d_{\mathrm{Bes}}\mu)$,
where $d_{\mathrm{Bes}}$ is the product of the local Bessel degrees and $\mu$ the weighted class sum for the standard lattice.

First check the two reduction conditions. Bessel subgroup elements fix the first frame vector.
Hence elements of $\Omega_i$ fix that vector at each chosen place above $p_i$.
If $s\in\Omega_i$ also belongs to a coset obtained from an integral scalar
$\zeta$ of norm one times $\overline R$, comparison of coordinates at the first frame vector shows that
$\zeta$ reduces to $1$ at each of those places.
Regard $\zeta$ as a rational automorphism of the standard rank-one lattice.
Freeness at this level gives $\zeta=1$, so $\Omega_i$ avoids all nontrivial scalar cosets.
At each selected place above $p_i$ and its conjugate, elements of $\overline R$
have a nonzero frame-intersection vector, a condition that depends only on $s_i$.
Thus the frame-intersection product for each $s\in\Omega_i$ is at least
$z=p_i^{2f}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SquareExpansion.lean\#L599}{The product of the norms of the intersection places}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SquareExpansion.lean\#L612}{Excluding nontrivial scalar cosets}.}

For nonzero discriminants, in each block $(c,s,c')$
sum truncated amplitudes with the same link, then square their absolute values.
Let $X$ be the span of the first $\varrho$ isotropic frame vectors.
The link of the rational element $\gamma$ is the subspace in two copies of $X^\perp/X$ given by
\[
 \bigl([v],[\gamma^{-1}v]\bigr),\qquad v\in X^\perp\cap(\gamma X)^\perp,
\]
Let $\mathcal L(\Omega_i)$ be the square sum over all blocks and links, divided by $\nu^2$.
Use the frame-intersection lower bound $z$ in \statementref{Lemma}{lem:b-link-meet} to obtain
$\mathcal L(\Omega_i)\le C$, where
\[
 C=\left(\frac{b^{2f}}{z}\right)^{k_0}D_{\mathrm{main}} .
\]
The admissible scales give $p_i^2\ge M/b$,
$D_{\mathrm{main}}\le(M/b^6)^{k_0 f}D_{\mathrm{id}}$
and $k_0 f\ge40$. Hence\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L759}{The link square-sum estimate}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SquareExpansion.lean\#L626}{Scale comparison at the level primes}.}
\[
 C\le\left(\frac{b^3}{M}\right)^{k_0 f}
        \left(\frac{M}{b^6}\right)^{k_0 f}D_{\mathrm{id}}
   =b^{-3k_0 f}D_{\mathrm{id}}
   \le b^{-30}D_{\mathrm{id}} .
\]

In blocks avoiding nontrivial scalar cosets, the amplitude of all terms outside the subgroup equals that of the following remainder terms:
those with nonzero discriminant and those with zero discriminant having compatible characters and moving the isotropic frame span.
Indeed the removed terms with incompatible characters vanish under unipotent averaging.
Any other removed term would come from a scalar translate of the Bessel subgroup,
excluded by the condition on $\Omega_i$.
Write $A_{\mathrm{rem}}$ and $A_{\mathrm{cut}}$ for the untruncated and truncated amplitude blocks of these terms.
Use the normalized two-norm on the blocks, taking the sum of squared absolute values, dividing by $\nu^2$, then taking the square root.
The truncation estimate and the cross-term bound of \statementref{Lemma}{lem:b-off-link-square} give, respectively,
\[
 \|A_{\mathrm{rem}}-A_{\mathrm{cut}}\|^2
 \le b^{-40}D_{\mathrm{id}},\qquad
 \|A_{\mathrm{cut}}\|^2\le C+b^{-k_0f}D_{\mathrm{id}},
\]
where the equal-link terms in the second bound are controlled by $\mathcal L(\Omega_i)$ and the unequal links contribute the second error.
The triangle inequality, $k_0f\ge40$, and $b\ge1000$ give
\[
 \begin{aligned}
 \left(\sum_{s\in\Omega_i}E(s)\right)^{1/2}
 &=\|A_{\mathrm{rem}}\|\\
 &\le \sqrt C+2b^{-20}\sqrt{D_{\mathrm{id}}}\\
 &\le \sqrt C+b^{-15}\sqrt{D_{\mathrm{id}}}
 \le 2b^{-15}\sqrt{D_{\mathrm{id}}}.
 \end{aligned}
\]
Squaring and using $4b^{-30}\le b^{-12}$ gives the conclusion.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SquareExpansion.lean\#L519}{Collecting terms outside the subgroup}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Size.lean\#L184}{Truncation error}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L682}{Square sum of the cross-terms for different links}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/Moments.lean}{468}.}
\begin{lemma}[The Gram operator at the identity]
\label{lem:b-unit-moment}
\emitthmsource
Let $S$ be admissible filling data over a CM field with a primitive $5040$-th root of unity.
Let $\mathcal P$ map the full source Euclidean space $U_0$ to a finite-dimensional complex inner product space, with $\rho$ the
residual group action. Suppose $\mathcal P^*\rho(s)\mathcal P$
satisfies the amplitude block formula of \statementref{Lemma}{lem:b-amplitude-blocks}.
Write $u_0=\dim_{\mathbb C}U_0$. Then
\[
 \|\mathcal P^*\mathcal P-I\|_{\mathrm{HS}}^2\le b^{-12}u_0 .
\]
\end{lemma}
\begin{proof}
Write $P_s=\mathcal P^*\rho(s)\mathcal P$ and let $R(s)$ be the normalized amplitude operator formed only from
rational terms in the Bessel subgroup, with residual image $\overline R$.
The amplitude difference comes from outside the subgroup. Summing squared absolute values by block in the standard orthonormal basis gives
$\|P_s-R(s)\|_{\mathrm{HS}}^2=E(s)$,
where $E(s)$ is the single-point remainder second moment of \statementref{Lemma}{lem:b-bessel-remainder}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L404}{Squared absolute value of the amplitude difference}.}

For every $t\in\overline R$ the operator $R(t)$ is unitary, and $R(1)=I$.
Indeed, for each source class $d$ choose $\delta$ in the Bessel subgroup
and a class $d'$ so that $\delta$ is in the rational sum for block $(d,t^{-1},d')$.
When $W(\delta y)=MW(y)$ the corresponding block formula gives
\[
 R(t)e_{d,j}=\sum_k M_{jk}e_{d',k},
\]
where $M$ is unitary. Thus $R(t)$ is a class permutation composed with unitary maps on the individual classes.
Right multiplication by $\delta$ bijects the rational terms of blocks $(c,st,d)$ and $(c,s,d')$.
The orbit sums of the translated cutoffs over the corresponding unipotent lattices are still $1$,
so they compute the same amplitude sum. Together with $W(\delta y)=MW(y)$ this gives
\[
 A(c,st,d)_{i,j}
   =\sum_k \overline{M_{jk}}\, A(c,s,d')_{i,k}.
\]
Conjugate and divide by the unipotent covolume to give $P_{st}=P_s R(t)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L191}{The representation of the Bessel action on the source}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/AmplitudeSums.lean\#L806}{The translated cutoff orbit sum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L298}{Right equivariance of the full amplitude}.}

Put $s=1$. For every $t\in\overline R$,
$P_t-R(t)=(\mathcal P^*\mathcal P-I)R(t)$.
Right multiplication by a unitary preserves the Hilbert--Schmidt norm, so all $E(t)$ coincide.
Their common value is the squared norm required.
Also $\overline R$ is contained in the set $\Omega_i$ for either level prime.
By \statementref{Lemma}{lem:b-bessel-remainder} and nonnegativity we have
\[
 |\overline R|\|\mathcal P^*\mathcal P-I\|_{\mathrm{HS}}^2
 =\sum_{t\in\overline R}E(t)
 \le\sum_{s\in\Omega_i}E(s)
 \le b^{-12}|\overline R|u_0 .
\]
Divide by the positive integer $|\overline R|$ to conclude.
\end{proof}

\section{Local correlation integrals, shells, and projections}
\label{sec:b-local-mass}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/Depth.lean}{883}.}
\begin{lemma}[Reconstructing relative position matrices from stable pairings]
\label{lem:b-frame-matrix-reconstruction}
\emitthmsource
Let $\Gamma$ and $\Gamma'$ be two gauges for one local frame. Each gives bounded sets filtered by powers of the scale, with matrix size controlled by the layers of all entries. Let $M$ be the layer scale.
Suppose $x,xy$ have unipotent representatives in the frame box and the difference divided by $M$ has size at most $2$ in $\Gamma$.
Suppose $0\le j\le\varrho$. There are two sequences $p,q$ of prefix coordinates of length $j$ adapted to $\Gamma'$, with $w_p^{-1}x$ and $w_q^{-1}xy$ in the near zone of layer $j$.
If $j>0$, suppose also that $M^{-1}$ has size at most $1$ in $\Gamma'$ and that any scalar of size at most $10n$ in $\Gamma'$ has size at most $1$ in $\Gamma$.
Suppose further that for every $a\ge j$ the stable pairing set contains a unit with inverse of size at most $1$ in $\Gamma$. Then
\[
  \operatorname{size}_{\Gamma}\bigl(M^{-1}(y-I)\bigr)\le 99n,
  \qquad n=\varrho+1.
\]
\end{lemma}

\begin{proof}
For each $a<j$ the adapted prefix coordinates bound the coordinate lengths of the standard dual vector $e_a^\ast$ at both points by $8\varrho+7$. Both points can be moved into the box, the prefix coordinates bound the dual columns of the move, and the inverse matrix in the box pulls the column back. Choose a unit $c$ scaling both vectors so that $c e_a^\ast$ is a near pair. It is orthogonal to the previous layers, so the vector is stable and its pairing at layer $a$ is $c$. In this choice $c^{-1}$ has size at most $8\varrho+9\le10n$ in $\Gamma'$, hence at most $1$ in $\Gamma$. Thus each layer admits a stable pairing whose inverse has size at most $1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Depth.lean\#L851}{Prefix coordinates control stable pairings at lower layers}.}

Divide each stable vector by its pairing unit to obtain a short dual vector common to both points, with length budget $5$. On the top quotient the difference of the box representatives bounds the difference of gauges by $9$. Reconstruct downward. The short dual vector separates the one-dimensional pairing coordinate of the current layer from the remaining quotient. The balanced frames on the two sides and the common dual vector add at most $4\cdot5+12$ to the gauge difference at each step. This gives full-space budget $9+32\varrho$, which converts back to the claimed entry bound $99n$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/TwoGauges.lean\#L162}{Reconstructing the gauges layer by layer}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Depth.lean\#L821}{The matrix bound on the full space}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/OneFrame.lean}{661}.}
\begin{lemma}[A weighted square integral for a single frame]
\label{lem:b-one-frame-weighted-integral}
\emitthmsource
Give a local frame $F$, a gauge $\Gamma$, and a kernel $K$ satisfying the pairing-kernel conditions at layer $j\le\varrho$.
Let $B_\Gamma$ be the position ball and $\mathcal W_j(K;x)$ the integral of the depth-weighted sum of the squared partial correlations of the layers.
Let $\mu$ be Haar measure on the group, $\mu_0$ the quotient integration measure at layer zero, and $C_a$ the integration cost at layer $a$. Then
\[
 \int_{B_\Gamma}\mathcal W_j(K;x)\,d\mu(x)
 \le (\varrho+1)\left(\prod_{a<\varrho}C_a\right)
      \iint |K(g,y)|^2\,d\mu_0(g)\,d\mu_0(y).
\]
\end{lemma}

\begin{proof}
Fix layer $l$ with $j\le l\le\varrho$. Factor the group measure using Heisenberg convolution measures below layer $l$ and a $s$-finite measure $\rho_l$, a countable sum of finite measures. Write the variable as $x=g^{-1}\nu y$, with $\nu$ in the lower unipotent group. By the kernel transformation rule the absolute correlation is independent of $\nu$. On fibers where the ball has zero mass, the weighted integral is zero. On the other fibers the depth-weight integral estimates bound the weighted square integral by the truncated square integral times the product of lower-layer costs. The truncation multiplies the squared correlation by the indicator of positive fiber mass, equal to $1$ on positive mass and $0$ on zero mass.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L618}{Change of variables and fiber integration on the position ball}.}

Bound the truncated square by descending induction from the top layer. Its correlation kernel is $K$, with both variables using the layer-zero quotient measure. When descending a layer, convolve the new Heisenberg measure into $\rho_l$ and use that layer's Cauchy--Schwarz bound for the truncated square to introduce its cost. Lower unipotent invariance and the measure factorization remove the translation of the second variable from the simultaneous translation of both variables. Thus the product of lower costs and the truncated square integral remains at most $\prod_{a<\varrho}C_a$ times $\|K\|_{L^2(\mu_0\otimes\mu_0)}^2$. Every $l$ has the same bound, and the weighted square integral has at most $\varrho+1$ terms $l$. Sum these bounds.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L559}{Heisenberg measure decomposition and recursion}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L665}{Summing the layers for one frame}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/FiniteShells.lean}{126}.}
\begin{lemma}[Denominator ideals and depths of stable pairings]
\label{lem:b-ideal-depth}
\emitthmsource
Let $R$ be the integers of the semilocal algebra $A$ and let $g$ be the unitary level element for the large lattice data.
Let $Z$ be the intermediate group. Choose a local \emph{local gauge} $\Gamma$ of scale $\alpha\in R\cap A^\times$,
with $\bar\alpha=\alpha$, and write $\Lambda=2/|\alpha|$ for its loss.
Let $0\le j\le\varrho$ and take $p,q$ to be a length-$j$ prefix coordinate sequence under $\Gamma$.
When $j>0$, assume $\alpha g^{-1}\in R$. Put $n=\varrho+1$.
Let $I_x$ be the \emph{common denominator ideal} of the position $x$, the ideal of multipliers making all entries of $g^{-1}(x-I)$ integral.
If $0\le\sigma<1$ and
\[
  \Lambda^{990n^2}\le \sigma^{400n^2}[R:I_x],
\]
then at each active point $y$ at least one $j\le a<\varrho$ satisfies
\[
  \operatorname{vol}\bigl(\mathfrak d_a(y,x)\bigr)\le \sigma^2,
\]
Here $\mathfrak d_a(y,x)$ is the \emph{set of stable products}, formed by the values in $e_a$ dual coordinates of vectors stable at both $y$ and $yx$.
A point is active if the correlation of the intermediate-group Bessel vector at $y,yx$ is nonzero and
$w_p^{-1}y$ and $w_q^{-1}(yx)$ both lie in the layer-$j$ near zone.
\end{lemma}
\begin{proof}
Write $I_x=cR$, with $c\in R\cap A^\times$ and $[R:I_x]=|c|^{-1}$. Then
\[
 |c|\Lambda^{990n^2}\le \sigma^{400n^2}.
\]
Fix an active point $y$. Suppose $\operatorname{vol}(\mathfrak d_a(y,x))>\sigma^2$ for each $a\ge j$.
From each set choose an integral element $d_a\in A^\times$ of modulus at least its volume.
Put
\[
 C=\prod_{j\le a<\varrho} d_a\overline{d_a}.
\]
Then $C\in R\cap A^\times$ and $\bar C=C$, and each $C/d_a$ is integral.
Multiplicativity and conjugation invariance of the modulus give
\[
 |C|=\prod_{j\le a<\varrho}|d_a|^2\ge \sigma^{4n},
\]
The last step uses $0\le\sigma<1$ and the fact that the product has at most $n$ terms.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L112}{A generator for the common denominator ideal}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L168}{Generators of the stable pairing sets}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L445}{A self-conjugate common multiple}.}

Choose scale $\alpha'=\alpha^{10n}C$ for the new gauge.
For each $a\ge j$ the product $\alpha'(d_a)^{-1}=\alpha^{10n}(C/d_a)$ is integral.
An old-gauge element $z$ of size $10n$ satisfies $\alpha^{10n}z\in R$,
so $z$ has size at most $1$ in the new gauge.
The nonzero correlation at the active point gives two unipotent translations moving $y$ and $yx$ into the lattice box
so that their matrix difference divided by $g$ is integral, of new-gauge size at most $2$.
Apply \statementref{Lemma}{lem:b-frame-matrix-reconstruction} with these properties and the prefix-coordinate and near-zone assumptions to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L192}{Nonzero correlation supplies translations into the lattice box}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Depth.lean\#L890}{The matrix reconstruction estimate}.}
\[
  (\alpha')^{99n}g^{-1}(x-I)\in\operatorname{Mat}(R).
\]

Thus $(\alpha')^{99n}\in I_x$, equivalently
$c^{-1}(\alpha')^{99n}\in R$.
Expanding $\alpha'$ shows that $c^{-1}C^{99n}$ has old-gauge size at most $990n^2$,
hence $\lvert c^{-1}C^{99n}\rvert\le\Lambda^{990n^2}$.
Put $X=|C|^{99n}$, so $0<X<\infty$. By $400n^2\ge 396n^2+1$,
\[
 X=|c|\,\lvert c^{-1}C^{99n}\rvert
 \le |c|\Lambda^{990n^2}
 \le \sigma^{400n^2}
 \le \sigma(\sigma^{4n})^{99n}
 \le \sigma X
 < X.
\]
The contradiction proves the required volume bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L483}{Comparing moduli}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L133}{The depth criterion for denominator ideals}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/OneFrame.lean}{697}.}
\begin{lemma}[A correlation integral over one position ball]
\label{lem:b-position-ball}
\emitthmsource
Let $W$ be the \emph{truncated Bessel function} and let $\mu$ be Haar measure on the group.
Put $0\le j\le\varrho$ and $n=\varrho+1$. For the gauges $\Gamma,\Gamma'$,
write $\Lambda,\Lambda'$ for the respective losses and $B_{\Gamma'}$ for the \emph{position ball} of $\Gamma'$.
Take unit sequences $p,q$, with $q$ prefix coordinate sequences of length $j$ for $\Gamma$.
Let $\Delta_j$ be the corresponding prefix density and $\mathcal W_j(x)$ the product of weighted second moments for $\Gamma$,
with shell normalizing factor $\mathcal N(W)$.
Let $S\subseteq B_{\Gamma'}$ and $f$ be nonnegative functions satisfying on $S$
$f(x)^2\le e^2\mathcal W_j(x)$ with $e\ge0$. Then
\[
 \Delta_j\int_S f\,d\mu
 \le e\,\Lambda^{1500000 n^3+1}(\Lambda')^{25000 n^2}\mathcal N(W).
\]
\end{lemma}
\begin{proof}
Let $\theta_a(u)$ be the modulus at unipotent layer $a$ and write $\theta_a$ for its value at the layer element.
Let $\nu$ denote Bessel quotient measure and put
\[
 P_W=\iint \lvert\langle W(v),W(z)\rangle\rvert^2\,d\nu(v)\,d\nu(z),
 \qquad
 C=\Bigl(\prod_{a<\varrho}\theta_a\Bigr)c_{\mathrm{Pl}}^{h\varrho},
\]
where $c_{\mathrm{Pl}}$ is the Plancherel constant and $h$ the dimension of the free coordinate space $X'$,
with $\mathcal N(W)=CP_W$. Let $d$ be the Weyl diagonal element scaling frame vector $a<j$ by
$p_a/q_a$, and take the correlation kernels
\[
 k_1(v,z)=\langle W(v),W(z)\rangle,\qquad
 k_2(v,z)=\langle W(v),W(dz)\rangle .
\]
Write $N_1(x),N_2(x)$ for the weighted second moments of kernel $k_1,k_2$ at layers $0$ and $j$
using the corresponding depth weights and layer measures.
The weighted product is
\[
 \mathcal W_j(x)=D\Lambda^{3\cdot10^6 n^3}N_1(x)N_2(x),
 \qquad
 D=\Bigl(\prod_{a<j}\theta_a(p_a^{-1})\Bigr)^2 .
\]
Since $N_1,N_2$ is measurable, even if $f$ is given only pointwise we can first use the square root of the right side
to bound $f$ and then enlarge the domain to $B_{\Gamma'}$. Cauchy--Schwarz gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Correlations.lean\#L98}{Weighted square sums at the layers}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Densities.lean\#L130}{The weighted product}.}
\[
 \left(\int_S f\,d\mu\right)^2
 \le e^2D\Lambda^{3\cdot10^6n^3}E_1E_2,\qquad
 E_i=\int_{B_{\Gamma'}}N_i(x)\,d\mu(x).
\]

Truncation and Bessel equivariance give the hypotheses of the one-frame estimate for both kernels.
Let $V=C(\Lambda')^{4900n\varrho}$ be the product of the layer constants.
\statementref{Lemma}{lem:b-one-frame-weighted-integral} gives
\[
 E_1\le nVP_W,\qquad E_2\le nV JP_W,\qquad
 J=\prod_{a<j}|p_a/q_a|^{k+2(\varrho-a)},
\]
where $k$ is the dimension outside the frame hyperbolic pairs. The second formula uses the integral change of variables $z\mapsto dz$.
$\int \Phi(dz)\,d\nu(z)=J\int\Phi(z)\,d\nu(z)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Densities.lean\#L388}{Equivariance and truncation of the correlation kernels}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L665}{The one-frame estimate}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Levels.lean\#L547}{Change of variables by the Weyl diagonal element}.}

The prefix density cancels most of the moduli. Put $r_a=k+1+2(\varrho-a-1)$. Then
factor $a$ of $\Delta_j^2D J$ is
\[
 |p_aq_a|^{r_a}|p_a|^{-2r_a-1}|p_a/q_a|^{r_a+1}
 = |q_a|^{-1}.
\]
so $\Delta_j^2D J=\lvert(\prod_{a<j}q_a)^{-1}\rvert\le \Lambda^2$,
because that inverse has size at most $1$ under $\Gamma$, hence at most $2$.
Also $\Lambda'\ge2$ gives
\[
 nV\le C(\Lambda')^{n+4900n\varrho}
 \le C(\Lambda')^{25000n^2}.
\]
Substitute the bounds into $\Delta_j^2(\int_S f\,d\mu)^2$ and take the square root.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L677}{The density identity}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/OneFrame.lean\#L705}{The correlation integral over the position ball}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/Shells.lean}{86}.}
\begin{lemma}[Covering a single shell by position balls]
\label{lem:b-shell-cover}
\emitthmsource
Keep \statementref{Lemma}{lem:b-position-ball}'s notation, with $q$ prefix coordinate sequences for gauge $\Gamma$.
Let $S$ be a shell of height $1\le H<\infty$.
Suppose it is covered by at most $2H^{9n}$ position balls each of gauge loss at most $\Lambda H^2$.
If $f(x)^2\le e^2\mathcal W_j(x)$ for each $x\in S$, then
\[
 \Delta_j\int_S f\,d\mu\le
 e\,\Lambda^{2\cdot10^6n^3}H^{10^5n^2}\mathcal N(W).
\]
\end{lemma}
\begin{proof}
Intersect $S$ with each covering ball. By \statementref{Lemma}{lem:b-position-ball} the integral on each intersection
multiplied by the prefix density is at most
\[
 e\,\Lambda^{1500000n^3+1+25000n^2}H^{50000n^2}\mathcal N(W).
\]
The integrand is nonnegative, so we can add over the intersections.
The number of balls is at most $2H^{9n}$. The factor $2$ is absorbed by $\Lambda\ge2$.
Since also
\[
 1500000n^3+25000n^2+2\le2\cdot10^6n^3,\qquad
 50000n^2+9n\le 10^5n^2,
\]
substitution gives the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Shells.lean\#L92}{The integral estimate for the shell cover}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/FiniteShells.lean}{264}.}
\begin{lemma}[Summing finite-place dyadic shells]
\label{lem:b-dyadic-shells}
\emitthmsource
Consider the semilocal unitary group with large lattice data. Let $J\subseteq Z\subseteq K$ be the principal congruence, 
intermediate, and integral groups. Let $W_Z$ be the truncated Bessel vector on the intermediate group and $\mu$ the group measure.
Use gauge $\Gamma$ of scale $\alpha$, a self-conjugate integral element, with $\alpha$ invertible in the semilocal algebra.
Write $\Lambda$ for the gauge loss. For $j\le\varrho$ take two length-$j$ prefix sequences in this gauge.
If $j>0$, assume the inverse of the level element $g$ has gauge size $1$.
Let $M_j(x)$ be the pointwise integrable majorant for the orbital forms and $\Delta_j$ the prefix density.
Write $\mathcal W_j(x)$ for the product of the weighted second moments and its normalization,
and $s_0$ for the volume exponent for depth.

Suppose $0\le f(x)\le M_j(x)$, and when $e<1$ suppose for every position $x$
$f(x)^2\le e^{2s_0}\mathcal W_j(x)$.
If the nonnegative integer $r$ satisfies $r+10^8 n^4\le k_0$, where $n=\varrho+1$, then
\[
 \Delta_j\int f\,d\mu
 \le \min(1,e^r)\,\mathcal R(Z)\,\Lambda^{10^9 n^4},
 \qquad
 \mathcal R(Z)=\frac{\mu(Z)\mu(J)}{\mathfrak m_U^2},
\]
where $\mathfrak m_U$ is the unipotent mass.
\end{lemma}
\begin{proof}
For each integration position $x$ the matrix $g^{-1}(x-I)$ has a common denominator ideal
\[
 I_x=\{c\in R:\ c\,g^{-1}(x-I)\text{ whose entries belong to }R\},
\]
where $R$ is the ring of integers of the semilocal algebra.
Take a common divisor of the vector consisting of $1$ and the matrix entries.
The ideal is generated by an integral $c$ invertible in the semilocal algebra,
with $[R:I_x]=|c|^{-1}$. Thus each position lies in a unique shell.
Take $H=2^i$ to be the least power of $2$ at least $[R:I_x]$.
The support of $f$ lies in the position set and is covered by these shells.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L75}{The common denominator ideal}.}

First prove two properties of the shell of height $H$.
First, if $I_x=cR$, then in the gauge of scale $\bar c c$,
$\bar c c\,g^{-1}(x-I)$ is integral, so the shell lies in this gauge's position ball,
with loss $2|c|^{-2}=2[R:I_x]^2\le\Lambda H^2$.
The ideal series of the large lattice data at some $m<9n$ is at most $2$,
and each ideal of index at most $H$ contributes at least $H^{-m}$.
There are thus at most $2H^{9n}$ such ideals, bounding the number of covering position balls.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L161}{Position balls from denominator ideals}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L203}{Shell height and the number of ideals}.}

Second, if $\sigma<1$ and
$\Lambda^{1200n^2}\le \sigma^{400n^2}H$,
then every active point on the shell has depth at least $\sigma^{-2}$ at some frame layer from $j$ onward.
Indeed $H\le2[R:I_x]$ and $\Lambda\ge2$ give
$\Lambda^{990n^2}\le \sigma^{400n^2}[R:I_x]$,
and \statementref{Lemma}{lem:b-ideal-depth} bounds some stable pairing set by volume $\sigma^2$.

We now estimate the integral on the shell of height $H$.
Let $V=2^{99\cdot 13 n}$ bound the mass of layer $j$ at scale $1$.
Write $\mathcal N(W_Z)$ for the shell normalization, the squared correlation integral times
the prescribed powers of the unipotent layer moduli and the Plancherel constant.
The norm estimate for the large lattice Bessel vector gives $\mathcal N(W_Z)\le\mathcal R(Z)$.
Put $\eta=\min(1,e)$ and apply the hypothesis and the weighted second moment bound for the mass at layer $j$.
This gives $f^2\le V^2\eta^{2s_0}\mathcal W_j$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/QuadricPlancherel.lean\#L113}{Mass of layer $j$}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Shells.lean\#L44}{Shell normalization}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/BesselVector.lean\#L632}{An upper bound for the normalization}.}

The first shell property permits \statementref{Lemma}{lem:b-shell-cover}.
When $f^2\le V^2 u^{2s_0}\mathcal W_j$, the shell integral times the prefix density is at most
\[
 V u^{s_0}\Lambda^{2\cdot10^6n^3}H^{10^5n^2}\mathcal N(W_Z).
\]

For $H\le\Lambda^{2400n^2}$ take $u=\eta$.
Otherwise put $\sigma=H^{-1/(800n^2)}$ and take $u=\min(\eta,\sigma)$.
In the latter case $\sigma^{400n^2}H=H^{1/2}>\Lambda^{1200n^2}$, so the depth criterion applies.
The depth gain gives the same integrated majorant bound with $\sigma$ in place of $\eta$.
We can therefore take the smaller bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Shells.lean\#L143}{Additional decay on far shells}.}

The rank assumptions give $s_0\ge r+9\cdot10^7n^4$ for the large lattice volume exponent.
Since $u\le\eta$, use $\eta^r u^{9\cdot10^7n^4}$ to bound $u^{s_0}$.
On near shells $H\le\Lambda^{2400n^2}$ gives by direct comparison of powers $u^{9\cdot10^7n^4}H^{1+10^5n^2}\le
\Lambda^{29\cdot10^7n^4}$;
On far shells $u^{9\cdot10^7n^4}\le H^{-112500n^2}$ makes the same left-hand side at most $1$.
Thus the bound for each shell integral is
\[
 H^{-1}V\eta^r\Lambda^{3\cdot10^8n^4}\mathcal N(W_Z).
\]
Sum over $H=2^i$ using $\sum_i 2^{-i}=2$, $\Lambda\ge2$, $V\le\Lambda^{99\cdot13n}$, and
$4\cdot10^8n^4+99\cdot13n\le10^9n^4$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Shells.lean\#L174}{Absorbing powers for one shell}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L271}{Sum of the dyadic shells}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/FiniteShells.lean}{660}.}
\begin{lemma}[Finite-place shell decay outside the principal congruence group]
\label{lem:b-local-shell}
\emitthmsource
Consider the semilocal unitary group with large lattice data. Let $R$ be the ring of integers, $K$ the integral group,
$J=K(g)$ the principal congruence group at level element $g$, and $\mu$ the corresponding group measure.
Given intermediate group $J\subseteq Z\subseteq K$, let $W_Z$ be the truncated Bessel vector of $Z$,
and let $M_0(x)$ be the pointwise integrable majorant for the bottom orbital forms with no prefix coordinates.
Write $\mathcal R(Z)=\mu(Z)\mu(J)/\mathfrak m_U^2$, with $\mathfrak m_U$ the unipotent mass.
Suppose $Q\ge2$ and that every invertible semilocal element $c$ that is integral in $R$ but has nonintegral inverse
satisfies the multiplicative modulus bound $|c|\le Q^{-1}$.
If the nonnegative integer $t$ satisfies $t+2\cdot10^9 n^4\le k_0$,
where $n$ is the number of frame vectors and $k_0$ the rank of the definite part, then
\[
 \int_{x\notin J} M_0(x)\,d\mu(x)\le Q^{-t}\mathcal R(Z).
\]
\end{lemma}
\begin{proof}
Put $e=Q^{-1}$. At position $x$, if the Bessel correlation of $y$ with $yx$ is nonzero,
then $y$ is active at the bottom layer.
At each frame layer $a$, let $\mathfrak d_a$ be the pairings with frame vector $a$ of vectors stable at both points of $y,yx$.
Its depth is $\operatorname{vol}(\mathfrak d_a)^{-1}$.
The integral lattice description of stable pairings gives $\mathfrak d_a=c_aR$,
where $c_a\in R$ is invertible in the semilocal algebra and has modulus equal to the volume of the set.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Levels.lean\#L213}{Stable pairings and their depth}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L168}{The pairing ideal at an active point}.}

If every $\operatorname{vol}(\mathfrak d_a)>e$, then each $c_a^{-1}$ is integral,
since otherwise the assumed modulus bound contradicts the volume inequality.
Nonzero Bessel correlation also gives integral positions on both sides after unipotent translation,
and their difference divided by $g$ is an integral matrix.
Use the unit inverses of $c_a$ and these two conditions in the layerwise matrix reconstruction estimate.
In the gauge of scale $1$ this puts every entry of $g^{-1}(x-I)$ in the integer ring.
Unimodularity of the integral unitary lattice and integrality of the level element then give $x\in J$.
Thus when $x\notin J$, each active point has depth at least $e^{-1}$ at some layer.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L192}{Integral positions from nonzero correlation}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Depth.lean\#L890}{Matrix reconstruction from stable pairings}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteShells.lean\#L596}{Depth of positions outside the group}.}

Put $f(x)=\mathbf 1_{J^{\mathrm c}}(x)M_0(x)$.
Depth controls the bottom-layer correlation integral. If every active point has depth at least $e^{-1}$ at some layer,
then $M_0(x)^2$ is bounded by the product of the two weighted second moments for the gauge of scale $1$,
times $e^{2s_0}$, where $s_0$ is the depth volume exponent.
With no prefix coordinates the two pivot correlation integrals agree, so both square estimates can use the same depth.
Within $J$ we have $f=0$, so $f^2$ satisfies the pointwise gain required for shell summation everywhere.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Gains.lean\#L435}{The depth gain for the bottom-layer majorant}.}

Set $L=10^9 n^4$ and use exponent $t+L$ in \statementref{Lemma}{lem:b-dyadic-shells}.
The scale condition follows from $t+L+10^8 n^4\le k_0$.
The bottom prefix density is $1$ and the gauge of scale $1$ has loss $2$. Hence
\[
 \int f\,d\mu
 \le e^{t+L}\mathcal R(Z)2^L
 =Q^{-t}\mathcal R(Z)(2/Q)^L
 \le Q^{-t}\mathcal R(Z).
\]
If $Q=+\infty$ is allowed, the extended nonnegative real power convention gives
the same inequality.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/FiniteShells.lean}{685}.}
\begin{lemma}[The main term and shell error for local conjugation mass]
\label{lem:b-local-mass}
\emitthmsource
Keep the large lattice data, $J\subseteq Z\subseteq K$, and $Q,t$ of \statementref{Lemma}{lem:b-local-shell}.
Let $\widetilde\chi$ be the function given by extending the integral unipotent Bessel character to $U J$ and by zero outside, and write
\[
 a_Z(x)=\int_Z\widetilde\chi(yxy^{-1})\,d\mu(y),
 \qquad
 \mathcal M(Z)=\int |a_Z(x)|^2\,d\mu(x).
\]
Then
\[
 \mathcal M(Z)\le\mu(Z)\mu(J)\bigl(\mu(Z)+Q^{-t}\bigr).
\]
\end{lemma}
\begin{proof}
If $x\in J$, normality of $J$ in $K$ puts all $yxy^{-1}$ in $J$.
The extended character equals $1$ on $J$, so $a_Z(x)=\mu(Z)$ and the mass inside $J$ equals $\mu(Z)^2\mu(J)$.

Outside $J$, use the relation between the conjugation integral and the bottom partial correlation.
In detail, the bottom partial correlation is evaluated at endpoints $1,x$. Its modulus times the unipotent mass $\mathfrak m_U$
equals $|a_Z(x)|$. Express it by the integral one layer down.
Its modulus is at most the integral of the absolute correlation at that layer.
Without prefix coordinates, the product of these equal absolute-value integrals is $M_0(x)$,
giving $|a_Z(x)|^2\le\mathfrak m_U^2M_0(x)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/BesselVector.lean\#L663}{The partial correlation formula for the conjugation integral}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Gains.lean\#L423}{The majorant without prefix coordinates}.}

\statementref{Lemma}{lem:b-local-shell} bounds the mass outside $J$ by
$\mathfrak m_U^2 Q^{-t}\mathcal R(Z)$.
By the mass ratio definition $\mathfrak m_U^2\mathcal R(Z)=\mu(Z)\mu(J)$,
add the contribution from inside $J$ to get the claimed bound.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/Moments.lean}{984}.}
\begin{lemma}[Conjugation averaging of the unipotent character]
\label{lem:b-conjugation-l2}
\emitthmsource
Let $S$ be admissible filling data with Weil data for the CM field. Let $G$ be the product of residue linear groups at the chosen places.
Let $\chi_U$ be the Bessel character of the integral unipotent group on its residual image and zero off that image.
Put $\chi_U^\natural(s)=|G|^{-1}\sum_{g\in G}\chi_U(gsg^{-1})$.
Then
\[
 \sum_{s\in G}|\chi_U^\natural(s)|^2\le2.
\]
\end{lemma}
\begin{proof}
Let $T$ consist of the chosen places above both level primes and their conjugates, and put $M=p_0p_1$.
In the local product over $T$, let $K$ be the integral unitary group of the standard lattice and $J=K(M)$ the principal congruence group modulo $M$.
Since $T$ contains all places where $M^{-1}$ is nonintegral and is stable under conjugation,
the filling data induce large lattice data on this local product with level element $M$.
Write $dx$ for local Haar measure, giving finite positive measure to $K$ and $J$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L968}{The inverse level element is integral elsewhere}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FillingLevel.lean\#L532}{Local filling data}.}

Reduction $K\to G$ is surjective with kernel $J$.
Each local integral point extends to an element of the lattice stabilizer, so global reduction suffices to verify this.
At a chosen place and its conjugate the two unitary components are inverse transposes for the Hermitian pairing,
so only the reductions at the chosen places need to be checked. Let $\widetilde\chi$ be the extended local Bessel character.
On $K$ it is precisely the pullback of $\chi_U$ by reduction. Indeed on
$uJ$ it has value $\psi(\sigma(u)/M)$, with $\sigma(u)$ the sum of simple-root coordinates of the unipotent element and
$\psi$ the additive character normalized by the Weil data.
This agrees with the character of the integral unipotent before reduction. Conversely, nonvanishing on an integral coset
gives a unipotent representative. Extend by the identity away from $T$ to obtain an integral unipotent lift,
so the reduction belongs to the residual image of the integral unipotent subgroup.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L791}{Compatibility of the local and residual characters}.}

Define the following function on the local group.
\[
 a(x)=\int_K\widetilde\chi(yxy^{-1})\,dy.
\]
If $k_s\in K$ lifts $s$, every $K/J$ coset has the same volume.
Partition the inner integral by $K/J$ to obtain
$a(k_s)=\operatorname{vol}(K)\chi_U^\natural(s)$.
Since $K$ normalizes $J$ and $\widetilde\chi$ is right $J$-invariant, $a$ is constant on $k_sJ$.
Disjointness of the cosets gives
\[
 \operatorname{vol}(J)\operatorname{vol}(K)^2
       \sum_{s\in G}|\chi_U^\natural(s)|^2
 =\int_K |a(x)|^2\,dx
 \le\int |a(x)|^2\,dx ,
\]
where the final integral is over the whole local unitary group.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L840}{The local integral formula for conjugation averaging}.}

To bound the last integral let $n$ be the frame size and $k_0$ the rank of $X_0$,
and apply \statementref{Lemma}{lem:b-local-mass} to $Z=K$. The multiplicative modulus of an integral element with nonintegral inverse
is at most $1/2$ in the local integer ring, and the scales satisfy $n+2\cdot10^9 n^4\le k_0$,
so take decay exponent $n$ to obtain
\[
 \int |a(x)|^2\,dx\le
 \operatorname{vol}(K)\operatorname{vol}(J)
             \bigl(\operatorname{vol}(K)+2^{-n}\bigr).
\]

A nonunit of the integer ring of $T$ has some component in the corresponding maximal ideal.
The nonunits therefore have volume at most $\sum_{w\in T}|\mathbf k_w|^{-1}\le b^{-9}$,
where $|T|\le b$ and the residue fields at the chosen places have size at least $b^{10}$.
The integer ring has volume $1$, so the units have volume at least $1/2$.
The lower bound for the integral group's box in the large lattice data then gives $\operatorname{vol}(K)\ge2^{-n}$.
Thus the integral over the full group is bounded by
$2\operatorname{vol}(K)^2\operatorname{vol}(J)$,
Divide by the common positive volume factor to obtain the result.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L105}{Volume of the nonunits}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L63}{A lower bound for the volume of the integral unitary group}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/Moments.lean}{1091}.}
\begin{lemma}[A projection bound at one level prime]
\label{lem:b-one-level-moment}
\emitthmsource
Let $S$ be admissible filling data over a CM field equipped with Weil data.
Let $\mathcal P$ and $\rho$ be the map and residual action of \statementref{Lemma}{lem:b-unit-moment},
with $\rho$ unitary and residual group $G_0\times G_1$.
Let $x\in\mathbb C[G_i]$ be a central idempotent with coefficient $x(t)$ at $t$,
and suppose $\operatorname{Re} x(1)\le b^{-8}/2$.
Let $\rho(x)$ be the group algebra action induced by embedding $G_i$ in the product group. Then
\[
 \|\rho(x)\mathcal P\|_{\mathrm{HS}}^2\le 2b^{-4}u_0.
\]
\end{lemma}
\begin{proof}
Keep the notation $P_s=\mathcal P^*\rho(s)\mathcal P$, $R(s)$, and $\overline R$.
Put $D_s=P_s-R(s)$ and write $\widehat t$ for the image of $t\in G_i$ in the product group.
A central idempotent in the complex group algebra is self-adjoint, acting as $0$ or $I$ in each irreducible block.
Hence $\rho(x)$ is an orthogonal projection, and
\[
 \|\rho(x)\mathcal P\|_{\mathrm{HS}}^2
 =\operatorname{Re}\operatorname{tr}
       \left(\sum_{t\in G_i}x(t)R(\widehat t)\right)
  +\operatorname{Re}\operatorname{tr}
       \left(\sum_{t\in G_i}x(t)D_{\widehat t}\right).
\]
We bound the two terms separately.

\emph{The Bessel subgroup contribution.}
Let $\chi_U$ be the character of the integral unipotent subgroup on its residual image, extended by zero.
When the component of $s$ at the other level prime is $1$,
$\operatorname{tr}R(s)=u_0\chi_U(s)$.
Indeed each nonzero diagonal class block comes from $h_c^{-1}\gamma_f h_c$, with $\gamma$ in the rational Bessel subgroup.
Decompose $\gamma$ into its unipotent and definite
$\Ugrp(X_0)$ parts. The finite components of the latter are integral and reduce to $1$ at the chosen places of the other level prime.
Freeness at that level makes the rational $\Ugrp(X_0)$ part equal to $1$, so only the unipotent part contributes.
On the unipotent image, translation by the unipotent character gives a diagonal block equal to $\chi_U(s)$ times the identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L696}{The integral decomposition and freeness of the level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L751}{The trace of the Bessel operator}.}

Let $\chi_U^\natural$ be the average of $\chi_U$ over all conjugates.
Since $x(t)$ is a class function, rearranging $t$ gives
\[
 \sum_{t\in G_i}x(t)\chi_U(\widehat t)
 =\sum_{t\in G_i}x(t)\chi_U^\natural(\widehat t).
\]
\statementref{Lemma}{lem:b-conjugation-l2} gives $\sum_s|\chi_U^\natural(s)|^2\le 2$.
Comparing the identity coefficient of $x^2=x$ and using self-adjointness gives
$\sum_t|x(t)|^2=\operatorname{Re}x(1)\le b^{-8}/2$.
Cauchy--Schwarz thus bounds the absolute value above by $b^{-4}$.
Multiplying by $u_0$ bounds the first trace by $b^{-4}u_0$.

\emph{The remainder outside the subgroup.}
Unitarity and right equivariance in the proof of \statementref{Lemma}{lem:b-unit-moment} give
$P_{vs}=R(v)P_s$ for every $v\in\overline R$.
Indeed put $w=\rho(v)\mathcal P a-\mathcal P R(v)a$.
Right equivariance gives, for each $s$,
$\mathcal P^*\rho(s^{-1})w=0$. Thus $w$ is orthogonal to all $\rho(s)\mathcal P U_0$.
But $w$ lies in the sum of these subspaces, so $w=0$.
Taking the adjoint gives the required left equivariance. Using $R(vs)=R(v)R(s)$ then gives
$D_{vs}=R(v)D_s$. This holds also when $s\notin\overline R$,
because $R$ vanishes off the subgroup.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L220}{The left action of the Bessel operator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/Moments.lean\#L347}{The left action of the amplitude operator}.}

Use the Hilbert--Schmidt inner product on operators.
Define $F(s)=\mathbf 1_{\Omega_{1-i}}(s)D_s$,
and consider right convolution on square-summable functions with these operator values.
\[
 (C_xF)(s)=\sum_{t\in G_i}x(t)F(s\widehat t).
\]
Right translations form a unitary representation. The self-adjoint idempotent $x$ induces an orthogonal projection.
Hence $\sum_s\|(C_xF)(s)\|_{\mathrm{HS}}^2\le\sum_s\|F(s)\|_{\mathrm{HS}}^2$.
If $s\in\overline R$ then $s\widehat t\in\Omega_{1-i}$,
hence $(C_xF)(s)=R(s)\sum_t x(t)D_{\widehat t}$.
and all these norms agree by the unitarity of $R(s)$.
Sum over $s\in\overline R$ alone and apply \statementref{Lemma}{lem:b-bessel-remainder} to get
\[
 |\overline R|\left\|\sum_t x(t)D_{\widehat t}\right\|_{\mathrm{HS}}^2
 \le \sum_s\|F(s)\|_{\mathrm{HS}}^2
 \le b^{-12}|\overline R|u_0 .
\]
Since $\|I\|_{\mathrm{HS}}=\sqrt{u_0}$,
the absolute value of the remainder trace is at most $b^{-6}u_0\le b^{-4}u_0$.
Add the two estimates to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/SecondMoment/SpanningTheorem.lean}{252}.}
\begin{lemma}[A near-isometry estimate for projection to good forms]
\label{lem:b-near-isometry}
\emitthmsource
Fix admissible data $D$ and let $U_0$ be the Euclidean coordinate space of all source forms.
Put $u_0=\dim_{\mathbb C}U_0$ and let $\mathcal P$ be the scaled Poincaré map.
Let $e_0$ be the orthogonal projection from principal-level forms to good forms. For any subspace $F\subseteq U_0$,
its orthogonal projection $\pi_F$ satisfies
\[
 \|e_0\mathcal P\pi_F\|_{\mathrm{HS}}^2\geq \dim F-5b^{-4}u_0.
\]
\end{lemma}
\begin{proof}
By \statementref{Lemma}{lem:b-amplitude-blocks},
the $(c,c')$ block of $\mathcal P^*\rho(g)\mathcal P$ is the amplitude sum $\overline{A(c,g,c')}/\nu$.
\statementref{Lemma}{lem:b-unit-moment} then gives
\[
 \|\mathcal P^*\mathcal P-I\|_{\mathrm{HS}}^2\le b^{-12}u_0 .
\]
Thus
\begin{align*}
 \|\mathcal P\pi_F\|_{\mathrm{HS}}^2-\dim F
 &=\operatorname{Re}\operatorname{tr}\bigl(\pi_F(\mathcal P^*\mathcal P-I)\bigr)\\
 &\ge -b^{-6}\sqrt{u_0\dim F}\ge -b^{-4}u_0 ,
\end{align*}
where the first inequality is Cauchy--Schwarz for the Hilbert--Schmidt inner product
and the second uses $\dim F\le u_0$ and $b\ge 1$.

For $i=0,1$ let $g_i$ be the central good-type idempotent for level prime $p_i$ in the finite group algebra,
and let $E_i$ be its action on principal-level forms.
By \statementref{Lemma}{lem:b-bad-types},
We have $e_0=E_0E_1$, and the real part of the identity coefficient of $1-g_i$ is at most $b^{-8}/2$.
Each $g_i$ is self-adjoint, so the unitary action realizes $E_i$ as an orthogonal projection.
Apply \statementref{Lemma}{lem:b-one-level-moment} to the central projection $1-g_i$
to get $\|(I-E_i)\mathcal P\|_{\mathrm{HS}}^2\le 2b^{-4}u_0$.
From
\[
 (I-E_0E_1)\mathcal P=(I-E_0)\mathcal P+E_0(I-E_1)\mathcal P
\]
and orthogonality of the images of the two terms on the right, we obtain
\[
 \|(I-e_0)\mathcal P\|_{\mathrm{HS}}^2
 \le \|(I-E_0)\mathcal P\|_{\mathrm{HS}}^2
     +\|(I-E_1)\mathcal P\|_{\mathrm{HS}}^2
 \le 4b^{-4}u_0 .
\]
Right multiplication by $\pi_F$ on the domain does not increase Hilbert--Schmidt norm.
Thus the orthogonal decomposition of $\mathcal P\pi_F$ by $e_0$ gives the bound.
\[
 \|e_0\mathcal P\pi_F\|_{\mathrm{HS}}^2
 =\|\mathcal P\pi_F\|_{\mathrm{HS}}^2
   -\|(I-e_0)\mathcal P\pi_F\|_{\mathrm{HS}}^2
 \ge \dim F-5b^{-4}u_0 .
\]
\end{proof}

\section{Finite-place sieving and square sums at fixed coordinates}
\label{sec:b-finite-sieve}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/SecondMoment/PositiveType.lean}{147}.}
\begin{lemma}[Singular matrices under positive-type weights]
\label{lem:b-positive-type-determinant}
\emitthmsource
Let $k$ be a finite field of size $q$ and $\pi:G\to\mathrm{GL}_n(k)$ a representation of a finite group $G$.
Suppose $\pi^\vee(s)=\pi(s)^{-{\mathsf T}}$ and $A_0,A_1\in\operatorname{Mat}_{n\times m}(k)$.
Let $\Theta:G\to\mathbb R_{\ge0}$ be of \emph{function of positive type}, so that there are inner-product-space vectors $(u_a)_{a\in G}$ with
$\Theta(a^{-1}b)=\langle u_a,u_b\rangle$.
Write $\Theta(E)=\sum_{s\in E}\Theta(s)$. Suppose each $v\in k^m\setminus\{0\}$ satisfies the following condition:
the $\Theta$-mass of the stabilizer of $A_0v$ under $\pi$ and of $A_1v$ under $\pi^\vee$ is at most $Y\ge0$. Then
\[
 q\,\Theta\{s:\det(A_1^{\mathsf T}\pi(s)A_0)=0\}
 \le 2\Theta(G)+q^{m+n/2}Y.
\]
\end{lemma}
\begin{proof}
Take a nontrivial additive character $\psi$ of $k$. In $\ell^2(k^n)$ with counting measure,
for $z,x\in k^n$ let $e_z$ be the point masses at $z$, respectively.
$c_x(\xi)=q^{-n/2}\psi(-x^{\mathsf T}\xi)$.
Character orthogonality makes both families orthonormal bases. In particular, as the inner product is conjugate linear in the first argument,
\[
 \langle c_{\pi^\vee(a)x},e_{\pi(b)z}\rangle
 =q^{-n/2}\psi\bigl(x^{\mathsf T}\pi(a^{-1}b)z\bigr).
\]
Take $x=A_1y$ and $z=A_0v$ with $y,v\ne0$, and put
\[
 X_1=\sum_{a\in G}c_{\pi^\vee(a)x}\otimes u_a,\qquad
 X_0=\sum_{b\in G}e_{\pi(b)z}\otimes u_b .
\]
Expanding $\|X_1\|^2$ retains only terms satisfying $\pi^\vee(a)x=\pi^\vee(b)x$, that is,
$\pi^\vee(a^{-1}b)x=x$. For fixed $a$ the map $b\mapsto a^{-1}b$ is bijective,
so $\|X_1\|^2$ equals $|G|$ times the $\Theta$-mass of the stabilizer of $x$.
Similarly, $\|X_0\|^2$ equals $|G|$ times the $\Theta$-mass of the stabilizer of $z$.
By hypothesis both are at most $|G|Y$. Expanding $\langle X_1,X_0\rangle$ gives
\[
 \sum_{s\in G}\psi\bigl(x^{\mathsf T}\pi(s)z\bigr)\Theta(s)
    =q^{n/2}|G|^{-1}\langle X_1,X_0\rangle ,
\]
so the left-hand side has absolute value at most $q^{n/2}Y$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/PositiveType.lean\#L105}{A character sum bound from the two stabilizers}.}

Put $Z_s=A_1^{\mathsf T}\pi(s)A_0$. Average over $v$ to get
$\mathbb E_{v\in k^m}\psi(y^{\mathsf T}Z_s v)=\mathbf 1_{y^{\mathsf T}Z_s=0}$.
When $Z_s$ is singular, its left kernel contains all multiples of some nonzero vector and hence at least $q$ elements.
Weight by $\Theta$ and exchange the sums to obtain
\[
 q\,\Theta\{s:\det Z_s=0\}
 \le \sum_{y\in k^m}\mathbb E_{v\in k^m}
              \operatorname{Re}\sum_{s\in G}\psi(y^{\mathsf T}Z_s v)\Theta(s).
\]
where row $y=0$ contributes $\Theta(G)$ and column $v=0$ contributes at most $\Theta(G)$.
When $y,v\ne0$, each term is at most $q^{n/2}Y$ by the character sum bound.
Their total weight in the outer sum and average is at most $q^m$.
Add the three contributions to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/MomentBounds.lean}{322}.}
\begin{lemma}[Vanishing of leading principal minors under fixed-vector bounds]
\label{lem:b-leading-minor}
\emitthmsource
Let $S$ be admissible filling data, $G$ its residual group, $\Gamma\subseteq G$ a subgroup, and $w$ a chosen place above
the first level prime $p_0$. Let $k_0$ be the rank of $X_0$ and $n$ the number of Bessel frame vectors.
Let $\beta:G\to[0,\infty)$ be of positive type, with vectors $u_s$ in a complex inner product space
satisfying $\beta(a^{-1}c)=\langle u_a,u_c\rangle$, and put $Y=\sum_{s\in\Gamma}\beta(s)$.
Suppose at the residue field of $w$ or its conjugate that the stabilizer in $\Gamma$ of each nonzero frame vector
has $\beta$-mass at most $b^{-6k_0}Y$.
For every proper leading principal minor $\delta_j$ of the frame pairing matrix with $0\le j<n$,
\[
 \sum_{\substack{s\in\Gamma\\\delta_j(s)=0}}\beta(s)\le 3b^{-10}Y .
\]
\end{lemma}
\begin{proof}
Put $q=p_0$ and let $d_0=k_0+2n-1$ be the rank of the reduced Hermitian space.
Let $\pi$ be the $d_0$-dimensional representation of $\Gamma$ at $w$ and $J_w$ the pairing matrix in the lattice basis.
The leading principal minor of order $j$ uses only the first $j$ frame vectors.
Take them as columns of $E_j$. Then
\[
 \delta_j(s)=\det\bigl((J_w E_j)^{\mathsf T}\pi(s)E_j\bigr).
\]
Indeed entry $(a,c)$ of $(J_w E_j)^{\mathsf T}\pi(s)E_j$
is the pairing of frame vector $a$ with the image of frame vector $c$ under $s$.
The empty minor is $1$, so assume $j\ge1$.

We check the two finite-field positive-type counting conditions for $\pi$ and matrices
$A_0=E_j$ and $A_1=J_wE_j$.
For every nonzero $v\in\mathbf F_q^j$, the vector $A_0v$ is a nonzero frame vector at $w$.
Hence the elements of $\pi(s)$ fixing $A_0v$ have mass at most $b^{-6k_0}Y$.
Similarly the elements of $\pi(s)^{-\mathsf T}$ fixing $A_1v$ have mass at most $b^{-6k_0}Y$.
The Hermitian unitary condition identifies action at the conjugate place with the dual action.
The form $J_wE_jv$ is induced by the frame vector at that place.
Both matrices have full column rank, so both types of vectors are nonzero.
Apply \statementref{Lemma}{lem:b-positive-type-determinant} to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/PositiveType.lean\#L153}{Counting minors over a finite field under positive-type weights}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/MomentBounds.lean\#L330}{The two fixed-vector conditions}.}
\[
 q\sum_{\substack{s\in\Gamma\\\delta_j(s)=0}}\beta(s)
   \le 2Y+q^{j+d_0/2}b^{-6k_0}Y .
\]

The scales give $b^{10}\le q\le b^{11}$ and $2000n\le k_0$.
Using $j<n$ yields
$11(2j+d_0)\le11(k_0+4n-3)\le12k_0$,
hence $q^{j+d_0/2}\le b^{6k_0}$.
so the right-hand side above is at most $3Y$. Divide by $q\ge b^{10}$ to conclude.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Frames/FixedLines.lean}{374}.}
\begin{lemma}[The gain from a fixed vector at one chosen place]
\label{lem:b-fixed-one-place}
\emitthmsource
Let $S$ be admissible filling data over a CM field with Weil data.
Equip a conjugation-stable set $T$ of local places with the filling data, and let $J\subseteq K$ be its principal congruence and integral groups.
Assume $T_0$ contains all places where the inverse level parameter is nonintegral.
Among the chosen places above the first level prime $p_0$, take a subset $A$.
For each $w\in A$ specify a nonzero frame vector over the residue field at $w$ or its conjugate.
One may leave the place unspecified, or specify some $w\in A$ and assume $T=T_0\cap\{w,\bar w\}$.
Then there is an intermediate group $J\subseteq Z\subseteq K$
containing the components at $T$ of every integral element fixing all specified vectors,
and for the mass $\mathcal M$ of \statementref{Lemma}{lem:b-local-mass},
\[
  \mathcal M(Z)\mu(K)\,B_*
     \le \mathcal M(K)\mu(Z),
 \qquad B_*=
 \begin{cases}
  1,&\text{no place specified},\\
  b^{6k_0},&\text{place specified } w,
 \end{cases}
\]
where $k_0$ is the rank of $X_0$.
\end{lemma}
\begin{proof}
If no place is specified take $Z=K$.
Otherwise the inverse level parameter is nonintegral at $w$ and $w\in T_0$, so $w\in T$.
The integral adelic lattice stabilizer projects surjectively onto the integral group $K$ at $T$.
Let $H$ be the subgroup of the adelic stabilizer whose reduction fixes the specified vector at $w$.
Use the conjugate-place action for a vector from $\bar w$. Take $Z$ to be the image of $H$ in $K$.
Under this projection the preimage of $J$ reduces to $1$ at $w$,
and acts by $1$ at $\bar w$. Thus it lies in $H$, so $J\subseteq Z$.
This also puts the kernel of the projection inside $H$,
so $[K:Z]$ equals the index of $H$ in the integral adelic lattice stabilizer.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L241}{Reduction of the principal congruence group}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L383}{Constructing the local fixed-vector group}.}

Let $d_0=k_0+2n-1$ be the rank of the reduced Hermitian space and $n$ the number of frame vectors.
Reduction surjects onto $\operatorname{GL}_{d_0}(\mathbf F_{p_0})$,
as does the inverse-transpose action at a conjugate place.
This linear group is transitive on nonzero vectors, so the index of a nonzero-vector stabilizer is
$p_0^{d_0}-1$, hence\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L266}{The index of the fixed-vector group}.}
\[
 [K:Z]=p_0^{d_0}-1,\qquad
 \mu(Z)=\mu(K)/(p_0^{d_0}-1).
\]

Put $B=b^9$ and choose the integer $\tau=k_0-10^{10}n^4$.
By $10^{10}n^4\le n^6$ and $3n^6+12\le n^7\le k_0$,
\[
 \tau+1+n+2\cdot10^9n^4\le k_0,\qquad
 6k_0\le9\tau,\qquad \tau+1<d_0 .
\]
and because $B\le p_0$ we have $B^{\tau+1}\le p_0^{d_0}-1$.
The index formula then gives $\mu(Z)\le B^{-(\tau+1)}\mu(K)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L286}{Choosing the shell exponent}.}

In the local integer ring of $T$, nonunits have volume at most $B^{-1}$.
If $c$ is integral and invertible in the semilocal algebra with nonintegral inverse,
then $cR$ contains no unit of the integer ring, so $|c|=\operatorname{vol}(cR)\le B^{-1}$.
The units have volume at least $1/2$, giving the following box volume lower bound for the integral group.
$\mu(K)\ge2^{-n}\ge B^{-n}$.
Take $Q=B$ and $t=\tau+1+n$ in \statementref{Lemma}{lem:b-local-mass} to get
\[
 \begin{aligned}
 \mathcal M(Z)
 &\le \mu(Z)\mu(J)
       \bigl(\mu(Z)+B^{-(\tau+1+n)}\bigr)\\
 &\le 2B^{-(\tau+1)}\mu(Z)\mu(J)\mu(K)
 \le B^{-\tau}\mu(Z)\mu(J)\mu(K),
 \end{aligned}
\]
The last step uses $B\ge2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L105}{Volume of the nonunits}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FiniteDepth.lean\#L63}{A lower bound for the volume of the integral box}.}

In the mass integral for the integral group $K$ keep only the contribution from $x\in J$.
$\mathcal M(K)\ge\mu(K)^2\mu(J)$.
By $B^\tau=b^{9\tau}\ge b^{6k_0}$, multiplying by $\mu(K)b^{6k_0}$
gives the required comparison. The containment of $Z$ follows directly from the definition of $H$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L309}{From the index to the mass gain}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/FiniteSieveSystem.lean}{262}.}
\begin{lemma}[Finite-place sieve data for fixed frame vectors]
\label{lem:b-finite-sieve}
\emitthmsource
Let $S$ be admissible filling data over a CM field with Weil data and $T$ a finite conjugation-stable set of places.
Suppose the inverse of level element $M$ is integral off $T$. Take the local filling data on $T$ and let $K$ be the integral unitary group
and $J$ its principal congruence group at level $M$.
Choose a subset $A$ of the selected places above $p_0$ and a nonzero frame vector at each place or its conjugate.
There is an intermediate group $J\subseteq Z\subseteq K$ containing the components on $T$ of all integral elements fixing those vectors.
Take the orbital forms at each layer for the Bessel vector of $Z$, using the last-coordinate density at the top,
and divide all of them by the mass ratio of $Z$. The resulting forms satisfy the local sieve axioms, and the bottom-layer mass bound is
\[
 (1+b^{-6})b^{-6k_0|A|},
\]
where $k_0$ is the rank of $X_0$. The frequency decay and coordinate weights are given in the proof.
\end{lemma}
\begin{proof}
Write $\mathfrak m_U$ for the local unipotent mass and define for the intermediate group $Y$
\[
 \mathcal M(Y)=\int\left|\int_Y\widetilde\chi(yxy^{-1})\,dy\right|^2dx,
 \qquad
 \mathcal R(Y)=\frac{\operatorname{vol}(Y)\operatorname{vol}(J)}
                       {\mathfrak m_U^2},
\]
where $\widetilde\chi$ is the extended local Bessel character.
Group $T$ by each chosen place of $A$ and its conjugate, with all other places in one group.
For each chosen pair, \statementref{Lemma}{lem:b-fixed-one-place} gives an intermediate group satisfying the fixed-vector conditions.
Its $\mathcal M(Y)/\operatorname{vol}(Y)$ is at most $b^{-6k_0}$ times the corresponding ratio for the integral group,
and it contains the local components of integral elements fixing the vector. Use the integral group elsewhere.
The local unitary group is the product of these groups, and the extended character factors accordingly.
If the given Haar measure differs from the product measures by a positive factor $c$,
the outer integral and squared inner integral together put a factor $c^3$ in $\mathcal M$, and volume gains factor $c$.
The common factor $c^2$ cancels upon comparing the two mass-to-volume ratios.
Take $Z$ to be the product of the intermediate groups. It has the required containment $Z$ and\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/FixedLines.lean\#L827}{Multiplying over the chosen places}.}
\[
 \frac{\mathcal M(Z)}{\operatorname{vol}(Z)}
 \le b^{-6k_0|A|}\frac{\mathcal M(K)}{\operatorname{vol}(K)} .
\]

Let $n=\varrho+1$ be the number of frame vectors. The shell estimate outside the principal congruence group gives
\[
 \mathcal M(K)\le\operatorname{vol}(K)\operatorname{vol}(J)
 \bigl(\operatorname{vol}(K)+2^{-n}\bigr).
\]
In this normalization $\operatorname{vol}(K)\le1+2^{-n}$, and
$2^{-\varrho}\le b^{-6}$, so
$\mathcal M(K)\le\operatorname{vol}(K)\operatorname{vol}(J)(1+b^{-6})$.
The bottom orbital form is the local integral of the squared partial correlation,
with absolute value at most $\mathcal M(Z)/\mathfrak m_U^2$.
Dividing by $\mathcal R(Z)$, the bottom form has absolute value at most
$(1+b^{-6})b^{-6k_0|A|}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L64}{An upper bound for the integral-group mass}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L147}{The bottom layer and the conjugation integral}.}

Let $J_j(p,q)$ be the normalized layer-$j$ form. For $0\le j\le\varrho$ use the orbital form,
and for $j=\varrho+1$ use the last-coordinate density.
Here $p,q$ is a sequence of parameters invertible in every coordinate of the local product algebra.
Let $\psi$ be the $\psi(0)=1$.
In position $j$ set both coordinates to $x$ and integrate $J_{j+1}$ over $x$.
For $j<\varrho$, descent of orbital forms gives $J_j$.
For $j=\varrho$, the integral identity for the last-coordinate density also gives $J_j$.
The integral with factor $\psi(\xi x)$ remains integrable and equals the matching weighted orbital form.
Define its value as $1$ on the null set of noninvertible parameters.
The top layer is positive semidefinite on families with a fixed last coordinate.
It integrates the pairing on the same last-coordinate fiber.
For a linear combination of weighted vectors on that fiber the quadratic form is the integral of its squared norm.
Continuity at the top follows from continuity of the last-coordinate density.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L244}{Positive semidefiniteness on last-coordinate fibers}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L303}{Descent and recursion for the last coordinate}.}

It remains to verify the two frequency estimates. Let $\mathcal O_T$ be the integer ring of the local product.
For an invertible $\xi$ let $I(\xi)=[\mathcal O_T:\xi\mathcal O_T]$ be its generalized index,
and $D(\xi)=[\mathcal O_T:\mathcal O_T\cap\xi^{-1}\mathcal O_T]$ its denominator index.
Let $H_j(p)$ be the product of the $n^6/2$-th powers of the indices of the first $j$ partial products.
Set it to $H_j(p)=0$ if any partial product is nonintegral.
The recursion integral with factor $\psi(\xi x)$ has absolute value at most
\[
 b^{n^9 f}\frac{I(\xi)^{(k_0-n^7)/2}}{D(\xi)^3}\,
     H_j(p)H_j(q)
\]
where $f$ is the number of infinite places.
For $j<\varrho$, if $\xi=M^{-1}(p_j^{-1}-q_j^{-1})$ is invertible,
then $J_{j+1}(p,q)$ has the same form of bound with weight $H_{j+1}$.
Both bounds come from the weighted orbital forms. The original denominator index is $D(\xi)^6$,
which is bounded by the cube using $D(\xi)\ge1$.
The remaining layer factor is at most
$(2M^{2f})^{n^6}\le b^{n^9f}$ by $M\le b^{23}$ and $46f+1\le n^3f$.
This verifies all the local sieve axioms.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L43}{The scale bound on layer factors}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L110}{Frequency decay for both orbital forms}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/SiegelTopBound.lean}{829}.}
\begin{lemma}[A Siegel square sum with fixed last coordinate]
\label{lem:b-siegel-last-entry}
\emitthmsource
Let $S$ be admissible filling data over a CM field with Weil data. Choose a conjugation-stable finite set $T$ of places
such that the inverses of the level parameter and auxiliary prime $N$ and the lattice basis matrices and their inverses are integral outside $T$.
Take the local filling data on $T$ and intermediate group $Z$ with mass ratio $\mathcal R(Z)$.
Choose a finite nonempty family $(c_i,c_i',s_i,\sigma_i)$ of distinct quadruples.
Assume $\sigma_i$ fixes the first $\varrho$ hyperbolic pairs,
the translate $h_{c_i}^{-1}\sigma_i h_{c_i'}$ is integral off $T$,
and $s_i$ has an integral lift whose $T$-component belongs to $Z$.
Suppose the last frame pairing coordinate of every $\sigma_i$ is the same element $t\in E^\times$,
with $|t|_v^2>N^2$ at each infinite place $v$. Put
\[
 F_t=\left(\prod_v (|t|_v^2-N^2)\right)^{k_0-1},
\]
where $k_0$ is the rank of $X_0$.

Choose finitely many sequences $p$, with their first $\varrho$ coordinates and inverses integral off $T$.
Let their coordinate at position $\varrho$ be $t$ and $w_p$ the Weyl element determined by the prefix.
Let $V_i(p)$ be the archimedean orbital integral tensor of the Bessel function or its truncation at $w_p\sigma_i$.
Let $L_i(p)$ also denote the unipotent double-coset amplitude sum of the corresponding rational element in block $(c_i,s_i,c_i')$.
Let $\rho_p$ be a real scalar such that for every $i$, the Gram matrix of the vectors $\rho_pV_i(p)$
is the same matrix $R$. If each $\rho_p$ times its finite prefix density
equals $r_*\sqrt{F_t}$ with $r_*\in\mathbb R$, then
\[
 r_*^2\sum_i\left\|\sum_p L_i(p)\right\|^2
 \le (1+b^{-6})C_{\mathrm S}
       \operatorname{Re}\sum_{p,q}
           R_{pq}\,\frac{\mathcal D_{Z,t}(p,q)}{\mathcal R(Z)},
\]
where $\mathcal D_{Z,t}$ is the finite last-coordinate density and $C_{\mathrm S}$ the scaled Siegel constant of the filling data.
\end{lemma}
\begin{proof}
Put $y_i=r_*^2\|\sum_p L_i(p)\|^2$ and let
$Q_t=\operatorname{Re}\sum_{p,q}R_{pq}\mathcal D_{Z,t}(p,q)$.
as a Gram matrix, $R$ is positive semidefinite.
Let $z_0$ be the last frame vector and $x_i$ the component of $\sigma_i z_0$ in $X_0$.
Group by $g_i=(c_i,x_i)$. Since $\sigma_i$ fixes the first $\varrho$ hyperbolic pairs and is unitary,
\[
 N\langle x_i,x_i\rangle=t\bar t-N^2 ,
\]
the right-hand side is strictly positive at every infinite place.
The lattice basis and translate are integral off $T$,
so the finite component of $h_{c_i}^{-1}x_i$ is integral off $T$ as well.
At finite places consider the image of the last frame vector under the translated $\sigma_i^{-1}$.
The data $g_i$ and $t$ uniquely determine that point $e(g_i)$ on the last-vector quadric.
Specifically, using the fixed $\pi_N$ and $t$, insert
the $T$ component of $h_{c_i}^{-1}x_i$ into the last vector.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L707}{Coordinates of the last-vector point}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L818}{Integrality of the definite component}.}

At a last-vector point $e$ let $\mathcal K_Z(p,q;e)$ be the finite fiber pairing,
and assign $e$ the following weight on the quadric.
\[
 \operatorname{Re}\sum_{p,q}R_{pq}\mathcal K_Z(p,q;e).
\]
Positive semidefiniteness of $R$ makes this weight nonnegative. The step-function construction for local fiber pairings extends it to
a compactly supported nonnegative function $\Psi$, invariant under translation by a sufficiently small common additive neighborhood
and under the principal congruence group of the definite factor.
Let $J$ be the principal congruence group, $\mu$ the local unitary group measure, and $\mu_H$ the measure of its definite factor.
For fixed $g$ use the fiber-pairing square-sum estimate at one last-vector point.
Group first by right class and rational element, and use disjointness of the cosets for distinct groups in the principal congruence group.
The quadruples within each group are distinct, and each $\rho_p$ times its finite prefix density equals $r_*\sqrt{F_t}$. This gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L516}{A compactly supported function of the fiber pairing}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L637}{The square sum at one last-vector point}.}
\[
 \Psi(e(g))\ge
   \mu_H(J)\mu(J)^2[Z:J]\,F_t\!\sum_{i:g_i=g} y_i.
\]

Let $\mathcal C$ be the full source class set and $c_{\mathrm S}$ the constant in the Siegel mass formula.
The mass normalization gives a positive $D$ with
\[
 \mathcal R(Z)\le D\,\mu_H(J)\mu(J)^2[Z:J],
 \qquad C_{\mathrm S}=D\,|\mathcal C|\,c_{\mathrm S}.
\]
Summing over all $g$ then gives
$F_t\mathcal R(Z)\sum_i y_i/D\le\sum_g\Psi(e(g))$.
The upper bound in the Siegel mass formula~\cite{Siegel1935} bounds the right-hand side by
$(1+b^{-6})|\mathcal C|c_{\mathrm S}F_t$
times the integral of $\Psi$ over the norm sphere divided by the finite modulus of $\pi_N$.
Positivity of the norm and integrality off $T$ ensure that every $g$ is counted by this formula.
The last-coordinate density is precisely the normalized sphere integral.
Substituting the expression for $\Psi$ on the quadric,
each term becomes $\mathcal D_{Z,t}(p,q)$ and the total is $Q_t$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L249}{Normalization by the mass ratio}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L738}{The Siegel formula on the norm sphere}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SiegelTopBound.lean\#L935}{The sphere integral and last-coordinate density}.}

Combining the estimates,
\[
 F_t\,\mathcal R(Z)\sum_i y_i/D
 \le (1+b^{-6})|\mathcal C|c_{\mathrm S}F_t Q_t .
\]
Since $F_t>0$ and $\mathcal R(Z)>0$, cancel the common positive factor to get the result.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/EnergyEstimate.lean}{462}.}
\begin{lemma}[Passing from the Siegel square sum to band-limited pairings]
\label{lem:b-siegel-modal-sum}
\emitthmsource
Let $S$ be admissible filling data over a CM field with Weil data and $T$ a finite conjugation-stable set of places.
Assume the inverses of the level element and $N$ and the lattice basis matrices and their inverses are integral off $T$.
Take local filling data on $T$ and intermediate group $Z$.
Choose finitely many distinct quadruples $(c_i,c_i',s_i,\sigma_i)$.
Suppose $\sigma_i$ fixes the first $\varrho$ hyperbolic pairs and is integral off $T$ after translation by the class representatives.
Its last frame pairing coordinate $t_i\in E^\times$ satisfies $|t_i|_v^2>N^2$ at all infinite places.
Each $s_i$ has an integral lift lying in $Z$ on $T$.

Let $\mathcal A\subset E^\times$ be a finite set whose elements and inverses are integral off $T$.
For $p\in\mathcal A^\varrho$ let $L_i(p)$ be the truncated double-coset amplitude sum of $w_p\sigma_i$
in block $(c_i,s_i,c_i')$. Let $\lambda_{v,a}$ be the square scale.
Let $p^v_t$ be the archimedean image of the sequence with prefix $p$ and last coordinate $t$, scaled by $\lambda_{v,a}$.
Let $J_{v,n}$ be the highest-layer Bessel \emph{band-limited Bessel pairing} at the infinite place $v$, with $n=\varrho+1$.
Write $\mathcal D_{Z,t}(p,q)$ for the last-coordinate density of the same sequences placed unscaled in $T$,
and $\mathcal R(Z)$ for the mass ratio. Put
\[
 r_{\mathrm{norm}}=\frac{\displaystyle\prod_v\left(
     \sqrt{c_{\mathrm{cell}}}
      \prod_{a=0}^{\varrho}\lambda_{v,a}^{k_0-1+2(\varrho-a)}\right)}
                    {d_{\mathrm{coord}}},
\]
where $c_{\mathrm{cell}}$ is the open-cell volume constant and $d_{\mathrm{coord}}$ the number of Bessel coordinates.
Here $k_0$ is the rank of $X_0$. Then
\[
 \begin{aligned}
 r_{\mathrm{norm}}^2\sum_i\left\|\sum_{p\in\mathcal A^\varrho}L_i(p)\right\|^2
 &\le (1+b^{-6})C_{\mathrm S}
       \operatorname{Re}\sum_{t\in\{t_i\}}
            \sum_{p,q\in\mathcal A^\varrho}
          \left(\prod_v J_{v,n}(p^v_t,q^v_t)\right)
             \frac{\mathcal D_{Z,t}(p,q)}{\mathcal R(Z)} .
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Group by $t_i=t$, fix a nonempty group, and put
$R_{pq}(t)=\prod_v J_{v,n}(p^v_t,q^v_t)$.
At the infinite place $v$ write $x_a=(p^v_t)_a$.
By definition the highest-layer band-limited pairing is the inner product of the normalized orbital integrals at $w_p\sigma_i$ and
$w_q\sigma_i$,
with the following scalar normalizing the first integral.
\[
  \frac{\sqrt{c_{\mathrm{cell}}}}{d_{\mathrm{coord},v}}\,
  (|x_\varrho|^2-1)^{(k_0-1)/2}
  \prod_{a<\varrho}|x_a|^{k_0-1+2(\varrho-a)},
\]
Here $d_{\mathrm{coord},v}$ is the number of Bessel coordinates at that place.
The formula applies because $\sigma_i$ fixes the first $\varrho$ hyperbolic pairs and both sequences have last coordinate
equal to the scaled pairing value $\Phi_v(t)/N$ there.
Take the product over all infinite places. Fubini identifies the orbital integral of the product Bessel function with the tensor product of the
orbital integrals at the places. Let $\rho_{t,p}$ be the product of the normalizing scalars.
Then for each $i$ in the group, $R(t)$ is the Gram matrix of the vectors
given by the archimedean orbital integral tensors multiplied by $\rho_{t,p}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Bessel/Basic.lean\#L924}{Normalized orbital integrals}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L422}{The Gram formula for band-limited pairings}.}

Now multiply by the finite prefix density. For each $a<\varrho$,
as $p_a$ and its inverse are integral off $T$ the product formula gives
$|p_a|_T^{1/2}\prod_v|\Phi_v(p_a)|=1$,
where $|\cdot|_T$ is the multiplicative modulus of the local product.
Term $a$ in the finite prefix density is
$|p_a|_T^{(k_0-1+2(\varrho-a))/2}$,
and cancels all unscaled prefix coordinates in the archimedean scalar.
At the last coordinate $\lambda_{v,\varrho}=1/N$, so
\[
 (|\Phi_v(t)/N|^2-1)^{(k_0-1)/2}
 =N^{-(k_0-1)}(|\Phi_v(t)|^2-N^2)^{(k_0-1)/2}.
\]
Absorbing the leading factor and the scaling powers of the earlier coordinates into $r_{\mathrm{norm}}$,
we find that $\rho_{t,p}$ times the finite-place density of the earlier coordinates is exactly $r_{\mathrm{norm}}\sqrt{F_t}$,
where $F_t=(\prod_v(|t|_v^2-N^2))^{k_0-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Frames/Densities.lean\#L63}{Density of the earlier coordinates}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L368}{Scales and the product formula}.}

Each group now satisfies the common Gram matrix and density conditions of \statementref{Lemma}{lem:b-siegel-last-entry}.
The integrality of the family, the integral lifts, and the distinctness of the quadruples give the remaining conditions.
Apply the lemma to each group and sum over all $t$ that occur to obtain the desired estimate.
\end{proof}

\section{The Poisson Sieve and the Main Term of the Second Moment}
\label{sec:b-poisson}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/GlobalSieve.lean}{409}.}
\begin{lemma}[From a Product of Local Factors to an Adelic Poisson Upper Bound]
\label{lem:b-poisson-transfer}
\emitthmsource
Let $T$ be a set of finite places, $\lambda_v>0$ an archimedean scale, and $\varpi$ the generator of the difference-product ideal in the filling datum.
Write $\mathcal X=(\prod_v\mathbb C)\times\prod_{w\in T}E_w$ and take a nonnegative integrable function $F$.
For $t\in E$, let $x(t)$ be the image of $t$ in $\mathcal X$ with archimedean components multiplied by $\lambda_v$.
Take a finite set $\mathcal V$ of nonzero rational elements integral outside $T$ and suppose $F$ is lower semicontinuous at each $x(t)$.
Write $\widehat F(\xi)$ for the Fourier integral with respect to the product of the local characters. Suppose that for each invertible frequency $\xi$ we have
$|\widehat F(\xi)|\le H\beta(\xi)$, where $H\ge0$.
For $y\in E$, let $\xi(y)$ have the image of $y$ on $T$
and the component $\frac{2\pi i}{\Phi_v(\varpi)\lambda_v}\Phi_v(y)$ at the archimedean place $v$.
Suppose that for any finite collection of nonzero $y$ integral outside $T$, the sum of the corresponding $\beta(\xi(y))$ is at most $\epsilon$. Then
\[
 \sum_{t\in\mathcal V} F(x(t))
  \le \frac{\operatorname{vol}(\widehat{\mathcal O}_E)}
              {\prod_v\lambda_v^2}\left(\int_{\mathcal X}F+H\epsilon\right).
\]
\end{lemma}
\begin{proof}
Define $\widetilde F(z)$ on the adelic space as follows.
If the components of $z$ outside $T$ are integral, evaluate $F$ at the $T$ components of $z$ and at
$(\lambda_v z_v)_v$. Otherwise set the value to zero.
Integrality outside $T$ is a clopen condition, so the extension is still lower semicontinuous at every selected rational point.
Integrating out the integer components outside $T$ and changing variables by scaling at each complex place extracts a common positive factor
\[
 P=\operatorname{vol}(\widehat{\mathcal O}_E)\left(\prod_v\lambda_v^2\right)^{-1}.
\]
In particular, $\widetilde F$ is integrable and $\int\widetilde F=P\int_{\mathcal X}F$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L344}{Integrability and lower semicontinuity of the extension}.}

Take the Fourier transform of $\widetilde F$ with respect to the standard adelic character.
Since $\widetilde F$ is invariant under integer translations outside $T$,
its transform at frequency $y/\varpi$ vanishes if $y$ fails to be integral outside $T$.
Indeed, some integer translation outside $T$ then multiplies the character by a nontrivial scalar,
and translation invariance of the integral forces the transform to vanish.
If $y$ is integral outside $T$, every character factor outside $T$ is identically $1$ on the integer ring.
Rewrite the remaining finite and archimedean characters using the convention for $\mathcal X$
and make the same scaling change of variables to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L369}{The Fourier integral and the scales at each place}.}
\[
 \widehat{\widetilde F}(y/\varpi)=P\,\widehat F(\xi(y)).
\]

The modulus at zero frequency is $P\int_{\mathcal X}F$.
For a nonzero $T$-integer $y$, its image at every selected place is nonzero,
so $\xi(y)$ is invertible. By hypothesis the sum of absolute values over any finite set of nonzero frequencies is at most
$PH\epsilon$. Multiplication by $\varpi$ reindexes all rational dual frequencies by $y$,
so every finite partial sum of the Fourier absolute values is at most
$P(\int_{\mathcal X}F+H\epsilon)$.
Apply the one-sided Poisson summation formula on the dual adelic lattice (\emph{one-sided Poisson summation formula}).
The required nonnegative integrability, lower semicontinuity at the selected rational points, and uniform bound on the dual absolute partial sums have all been verified.
Since $\widetilde F(t)=F(x(t))$ for $t\in\mathcal V$, the conclusion follows.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Adeles/StrongApproximation.lean\#L661}{One-sided Poisson summation on the dual adelic lattice}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/Frequencies.lean}{250}.}
\begin{lemma}[Summing the Inverse Cubes of Heights]
\label{lem:b-inverse-height-sum}
\emitthmsource
Let $E$ be a totally imaginary number field with $f$ archimedean places, and choose one complex embedding $\Phi_v$ in each conjugate pair.
For $y\in E$ write $\mathfrak d(y)=\{a\in\mathcal O_E:ay\in\mathcal O_E\}$.
Then for any finite set $Y\subset E$ we have
\[
 \sum_{y\in Y}
  \left(\prod_v\max(1,|\Phi_v(y)|)^{-6}\right)
        (\mathrm N\mathfrak d(y))^{-3}
 \le (64\cdot38e^4)^f .
\]
\end{lemma}
\begin{proof}
First consider frequencies in one coset modulo $\mathcal O_E$.
Partition each complex coordinate plane into half-open squares of side length $1/2$.
If two points lie in the same square at every archimedean place, their integral difference has modulus less than $1$ at every complex embedding.
The absolute field norm of a nonzero integer is at least $1$, so the points coincide. Thus each tuple of squares contains at most one point.
Let $q(z)$ be the lower left corner of the square containing $z$. Then $|z-q(z)|<1$, hence\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L132}{Distance within one square}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L149}{Comparison of the lattice-point weights}.}
\[
 \max(1,|q(z)|)\le 2\max(1,|z|),\qquad
 \max(1,|z|)^{-6}\le64\max(1,|q(z)|)^{-6}.
\]

These corners are pairwise at distance at least $1/2$.
For $R\ge1$, a disk of radius $R$ contains at most $(1+4R)^2$ corners,
since the open disks of radius $1/4$ centered at the corners are disjoint and lie in a disk of radius $R+1/4$.
Set $u(q)=\max(1,|q|)$ and use the identity
$u(q)^{-6}=\int_{u(q)}^\infty 6R^{-7}\,dR$ to obtain
\[
 \sum_q u(q)^{-6}\le
 \int_1^\infty 6R^{-7}(1+4R)^2\,dR
 \le \int_1^\infty 150R^{-5}\,dR=\frac{75}{2}<38.
\]
The complex coordinates can be summed independently, so the total archimedean weight of each coset of the integers is at most $(64\cdot38)^f$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L177}{Sum of the corner weights}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L198}{Sum of the weights in a single coset of the integers}.}

Now fix a nonzero denominator ideal $\mathfrak d$.
All numbers satisfying $\mathfrak d\subseteq\mathfrak d(y)$ belong to $\mathfrak d^{-1}$.
Take a nonzero element $a\in\mathfrak d$ and write $(a)=\mathfrak d\mathfrak c$.
Multiplication by $a$ identifies $\mathfrak d^{-1}/\mathcal O_E$ with $\mathfrak c/(a)$,
which has order $\mathrm N(a)/\mathrm N\mathfrak c=\mathrm N\mathfrak d$.
Frequencies with denominator ideal exactly $\mathfrak d$ therefore lie in at most $\mathrm N\mathfrak d$ cosets of the integers.
Multiply the coset estimate by $(\mathrm N\mathfrak d)^{-3}$ and sum over the denominator ideals to get the upper bound
\[
 (64\cdot38)^f
      \sum_{\mathfrak d\ne0}(\mathrm N\mathfrak d)^{-2}.
\]
The sum over ideals is the value of the Dedekind zeta function at $2$, namely $\zeta_E(2)$.
Above each rational prime there are at most $[E:\mathbb Q]$ prime ideals, each of norm at least that prime.
Thus the local factor is bounded by the corresponding factor of $\zeta(2)^{[E:\mathbb Q]}$.
It follows that $\zeta_E(2)\le\zeta(2)^{[E:\mathbb Q]}\le e^{2[E:\mathbb Q]}=e^{4f}$,
as required.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L68}{Number of cosets of the integers for a denominator ideal}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L102}{Sum of inverse squares of ideal norms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean\#L253}{Summing the Inverse Cubes of Heights}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/GlobalSieve.lean}{174}.}
\begin{lemma}[The Frequency Sum at General Dual Scales]
\label{lem:b-frequency-sum}
\emitthmsource
Let $S$ be a filling datum whose CM base field has $f$ archimedean places. Let $T$ be the set of finite places and $O_T$ the associated semilocal integer ring.
For a nonzero $T$-integer $y$, let $y_T$ be its image in $T$ and set
\[
 I_T(y)=[O_T:y_TO_T],\qquad
 D_T(y)=[O_T:O_T\cap y_T^{-1}O_T],
\]
where the first index is taken in the generalized sense. Let
$\mathcal D_m(r)=r^m\min(1,r)^6$, with $m\ge0$ an integer.
Take $B\ge1$ and choose $s_v\in\mathbb C$ and $x_v\in\mathbb R$ at each archimedean place
satisfying $|s_v|^{-1}\le |x_v|\le B$, with reciprocals defined as in $0^{-1}=0$.
Then for every finite set $Y$ of nonzero $T$-integers we have
\[
 \sum_{y\in Y}\frac{I_T(y)^{m/2}}{D_T(y)^3}
      \prod_v\mathcal D_m\!\left(|s_v\Phi_v(y)|^{-1}\right)
 \le \prod_v |x_v|^m(bB^2)^3 .
\]
\end{lemma}
\begin{proof}
Write $\mathfrak d(y)=\{a\in\mathcal O_E:ay\in\mathcal O_E\}$.
Since $y$ is integral outside $T$, $\mathfrak d(y)$ is exactly
the preimage of $O_T\cap y_T^{-1}O_T$ in $\mathcal O_E$.
Thus $\mathcal O_E/\mathfrak d(y)$ embeds in $O_T/(O_T\cap y_T^{-1}O_T)$,
hence $\mathrm N\mathfrak d(y)\le D_T(y)$.
and integrality outside $T$ together with the product formula gives
\[
 I_T(y)^{1/2}\le\prod_v|\Phi_v(y)|.
\]
More precisely, the generalized index equals $\prod_{w\in T}|y|_w^{-1}$,
and the factor $|y|_w^{-1}$ at each finite place outside $T$ is at least $1$.
The product over all finite-place factors is the square of the product of the archimedean absolute values.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L112}{Index of the denominator ideal}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Adeles/SemilocalProducts.lean\#L351}{The generalized index and the product formula}.}

Put $a_v=|\Phi_v(y)|>0$. Comparing $a_v$ and $1$ gives
\[
 \min(1,|s_v|^{-1}/a_v)\le B\max(1,a_v)^{-1}.
\]
The left-hand side is at most $|s_v|^{-1}/a_v\le B/a_v$ when $a_v\ge1$,
and at most $1\le B$ when $a_v\le1$. Canceling the powers of $m$ gives
\[
 \mathcal D_m(|s_v\Phi_v(y)|^{-1})\,a_v^m
 \le |x_v|^m B^6\max(1,a_v)^{-6},
\]
The inequality also holds when $s_v=0$. Multiply over all archimedean places and apply the two finite-place index bounds
to obtain the termwise upper bound\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L140}{Height bound for the decay factors}.}
\[
  \left(\prod_v |x_v|^m B^6\right)
  \left(\prod_v\max(1,|\Phi_v(y)|)^{-6}\right)
  (\mathrm N\mathfrak d(y))^{-3}.
\]

By \statementref{Lemma}{lem:b-inverse-height-sum}, the sum of the product of the last two factors over $Y$ is at most $(64\cdot38e^4)^f$.
The admissible parameter $b$ satisfies $b\ge1000$, so $64\cdot38e^4\le b^3$.
Combining $B^6$ and $b^3$ place by place gives the conclusion.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L177}{Frequency estimate at general scales}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/GlobalSieve.lean}{810}.}
\begin{lemma}[The Nonzero Frequency Sum for the Poisson Sieve]
\label{lem:b-global-frequency-decay}
\emitthmsource
Let $S$ be an admissible filling, take $n=\varrho+1$ and $m=k_0-n^7$, and let $\Theta$ be the scaled volume ratio.
Let $\varpi$ be the generator of the difference-product ideal, and set $\kappa_v=M\Phi_v(\varpi)/(2\pi i)$.
$\lambda_{v,a}=\kappa_v^{2(\varrho-a)_+}/N$.
On the product of $T$ and all archimedean places, take the decay function
\[
 \beta(\xi)=
 \left(\prod_v\Theta b^{2000n^9}\mathcal D_m(|\xi_v|^{-1})\right)
 \frac{[O_T:\xi_TO_T]^{m/2}}{[O_T:O_T\cap\xi_T^{-1}O_T]^3}\,b^{n^9 f},
\]
where $\mathcal D_m$ is as in \statementref{Lemma}{lem:b-frequency-sum} and the finite-place indices are computed at invertible frequencies.
Let $a\ge0$ and take scales $c_v$ satisfying $|c_v|^{-1}\le|\kappa_v|/M$.
For any finite set $Y$ of nonzero $T$-integers, put
$\xi(y)_v=(c_v/\lambda_{v,a})\Phi_v(y)$ and $\xi(y)_T=y_T$. Then
\[
 \sum_{y\in Y}\beta(\xi(y))
 \le C_{\mathrm{dec}}\,b^{2002n^9 f},\qquad
 C_{\mathrm{dec}}=\prod_v\Theta
          \left(\frac{|\kappa_v|^{2\varrho+1}}{MN}\right)^m .
\]
\end{lemma}
\begin{proof}
By $1\le|\kappa_v|\le b^{23}$ we have
\[
 |c_v/\lambda_{v,a}|^{-1}
 \le \frac{|\kappa_v|}{M}\lambda_{v,a}
 \le \frac{|\kappa_v|^{2\varrho+1}}{MN}.
\]
In \statementref{Lemma}{lem:b-frequency-sum} take
$x_v=\kappa_v^{2\varrho+1}/(MN)$ and $B=(b^{23})^{2\varrho+1}$.
By $|\kappa_v|\le b^{23}$ and $MN\ge1$ we have $|x_v|\le B$. Moreover,
\[
 (bB^2)^3=b^{3+138(2\varrho+1)}\le b^{n^9},
\]
where $\varrho\ge10^5$ ensures that the exponent is at most $n^2$.
Thus, omitting the constant factors in $\beta$, the frequency sum is at most
$\prod_v \bigl(|x_v|^m\,b^{n^9}\bigr)$.
Restore the constant $\Theta b^{2000n^9}$ at each archimedean place and the combined finite-place factor
$b^{n^9f}$ to obtain $C_{\mathrm{dec}}b^{2002n^9f}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L773}{Upper bounds for the squared frame scales}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L818}{Poisson frequency sum}.}

In particular, the Poisson dual scales $c_v=2\pi i/\Phi_v(\varpi)$ satisfy the required reciprocal-scale bound,
and the scales $c_v=M$ used for the difference of the last coordinates also satisfy this bound by $|\kappa_v|\ge1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L514}{A common condition for the two dual scales}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/GlobalSieve.lean}{1097}.}
\begin{lemma}[The Sum of Squared Sequence Weights in the Poisson Sieve]
\label{lem:b-poisson-head-weights}
\emitthmsource
Let $S$ be an admissible filling and $\mathcal A\subset E^\times$ a finite set of elements integral outside $T$.
Retain the local squared scales $\lambda_{v,a}=\kappa_v^{2(\varrho-a)_+}/N$ and take $0\le i\le\varrho$.
For $p\in\mathcal A^i$ use
$\delta_j=\prod_{a<j}p_a$ and $c_{v,j}=\prod_{a<j}\lambda_{v,a}$ for the product of the first $j$ entries and its scale, respectively.
Define the weight $\Lambda_i(p)$ of $p$ as the product over $1\le j\le i$ of the following factors.
At the archimedean place $v$ the factor is $\max(1,|c_{v,j}\Phi_v(\delta_j)|^{-1})^{n^6}$,
with value zero if $|c_{v,j}\Phi_v(\delta_j)|>b^{60n^2}$.
At the finite places the factor is $[O_T:(\delta_j)_TO_T]^{n^6/2}$,
again with value zero if $(\delta_j)_T\notin O_T$.
Put $P_a=\operatorname{vol}(\widehat{\mathcal O}_E)/\prod_v\lambda_{v,a}^2$.
Then
\[
 \left(\sum_{p\in\mathcal A^i}\Lambda_i(p)\right)^2
 \le b^{400n^9f}\prod_{a<i}P_a .
\]
\end{lemma}
\begin{proof}
If $\Lambda_i(p)>0$, every $\delta_j$ is integral both inside and outside $T$.
By $|\kappa_v|\ge1$ and $N\le b^{60n}$,
\[
 |c_{v,j}|^{-1}
 =\frac{N^j}{\prod_{a<j}|\kappa_v|^{2(\varrho-a)}}
 \le b^{60n^2}.
\]
Together with the cutoff on the archimedean weights, this gives $|\Phi_v(\delta_j)|\le b^{120n^2}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L947}{Local factors of the weight}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L974}{Cutoff conditions for nonzero weight}.}

For fixed $j$ the product formula gives
$[O_T:(\delta_j)_TO_T]^{1/2}\le\prod_v|\Phi_v(\delta_j)|$.
Absorbing this into the base of the archimedean weight at each place gives
\[
 |\Phi_v(\delta_j)|\max(1,|c_{v,j}\Phi_v(\delta_j)|^{-1})
 =\max(|\Phi_v(\delta_j)|,|c_{v,j}|^{-1})
 \le b^{120n^2}.
\]
Thus each $j$ contributes at most $b^{120n^8 f}$ and each sequence has weight at most
$b^{120n^8fi}$, a bound that also holds for weight zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L894}{Local weights and the product formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1006}{The weight of a single sequence}.}

Since $p_a=\delta_{a+1}/\delta_a$, the tuple $(\delta_1,\dots,\delta_i)$ determines the sequence $p$.
Let $R=b^{120n^2}$. The tuples of products with nonzero weight then lie in the sup-norm ball in $\mathbb C^{if}$
of radius $\|z\|_{\max}\le R$. Any two distinct tuples have distance at least $1$,
since a nonzero integral difference has product of archimedean absolute values at least $1$.
The open balls of radius $1/2$ centered at the tuples are disjoint and all lie in the ball of radius $R+1/2$.
Comparing $2if$-dimensional volumes gives at most $(1+2R)^{2if}$ such tuples.
By $b\ge1000$ and $R\ge1$ we have $1+2R\le b^{120n^2+1}$.
Multiply by the bound for the weight of each sequence and use $i\le n$ and $\varrho\ge10^5$ to compare the exponents, giving\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Box.lean\#L77}{Counting bounded integral tuples}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1043}{Sum of the sequence weights}.}
\[
 \sum_{p\in\mathcal A^i}\Lambda_i(p)
 \le b^{(2(120n^2+1)+120n^8)if}
 \le b^{130n^9 f}.
\]

Finally, by $\lambda_{v,a}\le b^{46\varrho}$ and
$\operatorname{vol}(\widehat{\mathcal O}_E)=(2/\mathrm{rd}_E)^f\ge b^{-f}$ with $\mathrm{rd}_E\le b$, we have
\[
 \prod_{a<i}P_a\ge b^{-i(1+92\varrho)f}\ge b^{-100n^2f}.
\]
To bound the square of the sum of sequence weights, multiply it by a factor at least $1$,
namely $b^{100n^2f}\prod_{a<i}P_a$, and apply $260n^9+100n^2\le400n^9$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1076}{Lower bound for the product of the Poisson constants}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1103}{Square of the weight sum}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/GlobalSieve.lean}{1124}.}
\begin{lemma}[The Coordinatewise Poisson Sieve]
\label{lem:b-poisson-sieve}
\emitthmsource
Let $S$ be an admissible filling and $T$ the local set of finite places, with $M^{-1}$ integral outside $T$.
Let $\mathcal A\subset E^\times$ be a finite set whose elements and their inverses are integral outside $T$,
and take $\mathcal U\subseteq\mathcal A$.
Suppose that on $T$ a family of pairings $J_{T,j}$ satisfies the local sieve axioms with base mass bound $m_T$.
Use the coordinate weights and frequency decay of \statementref{Lemma}{lem:b-finite-sieve}.
Let $n=\varrho+1$ be the number of frame vectors and $\lambda_{v,i}>0$ the squared scale of frame vector $i$ at the archimedean place $v$.
For a sequence whose first $\varrho$ entries are $p\in\mathcal A^\varrho$ and last entry is $t\in\mathcal U$,
let $p^v_t$ be its archimedean sequence scaled by $\lambda_{v,i}$ and
$p^T_t$ its unscaled finite-place sequence. Unspecified entries are set to $1$ before scaling.
Write $J_{v,n}$ for the band-limited Bessel pairing at the archimedean place $v$ and $d_v$ for its degree.
Then
\[
 \begin{aligned}
 &\operatorname{Re}\sum_{t\in\mathcal U}
      \sum_{p,q\in\mathcal A^\varrho}
      \left(\prod_v J_{v,n}(p^v_t,q^v_t)\right)J_{T,n}(p^T_t,q^T_t)\\
 &\qquad\le
 \left(\prod_{i=0}^{n-1} P_i\right)
 \left(m_T\prod_v\frac{1+b^{-10}}{d_v}
                 +b^{2403n^9f}C_{\mathrm{dec}}\right),
 \end{aligned}
\]
Here $f$ is the number of archimedean places and $P_i=\operatorname{vol}(\widehat{\mathcal O}_E)/\prod_v\lambda_{v,i}^2$
is the corresponding Poisson constant, while
\[
 C_{\mathrm{dec}}=\prod_v \Theta\left(
      \frac{|\kappa_v|^{2\varrho+1}}{MN}\right)^{k_0-n^7}.
\]
Here $\Theta$ is the scaled volume ratio for the Hermitian space, $k_0$ is the rank of $X_0$,
and $\kappa_v=M\Phi_v(\varpi)/(2\pi i)$, with $\varpi$ the fixed generator of the difference-product ideal.
\end{lemma}
\begin{proof}
For each level $i$, let $J_i$ be the product of the finite-place form $J_{T,i}$ and the archimedean forms $J_{v,i}$.
By Fubini's theorem, the recurrence for integration in the common coordinate and the absolute value bounds with a character persist under products.
Positive semidefiniteness at the top level also persists, since the entrywise product of positive semidefinite matrices is the Gram matrix of tensor products of vectors.
Continuity follows from taking a finite product. Thus $J_i$ satisfies the sieve axioms on the product space,
with base mass bound $m_*=m_T\prod_v(1+b^{-10})/d_v$.
The coordinate weights $\Lambda_i$ and frequency decay $\beta$ are also products of the corresponding local factors.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/SieveSystem.lean\#L149}{The sieve axioms under finite products}.}

Let $S_i$ be the sum of the real parts of $J_i$ over pairs of rational sequences of length $i$ having the same last coordinate.
Set $S_0$ equal to the real part of $J_0$ on the empty sequences. For sequences of length $i$, write $W_i$ for the sum of the weights
$\Lambda_i$. Consider the common coordinate $i$ to be adjoined.
Append the same variable $x$ to both sequences and sum $J_{i+1}$ over all earlier pairs to obtain the common-last-coordinate density $F_i(x)$.
Positive semidefiniteness at the top level passes to each lower level by integration.
Thus $F_i$ is a nonnegative real-valued function and is lower semicontinuous at the chosen rational points.
The recurrence axiom of the sieve gives $\int F_i$ as the sum of the real parts of $J_i$ over all earlier sequence pairs,
and the Fourier transform at nonzero frequency has modulus at most $\beta(\xi)W_i^2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L580}{Nonnegativity and lower semicontinuity of the density}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L620}{Integral and Fourier bound in one coordinate}.}

Apply \statementref{Lemma}{lem:b-poisson-transfer} to $F_i$.
Extending by the indicator of the integer ring outside $T$ gives the zero-frequency factor
$\operatorname{vol}(\widehat{\mathcal O}_E)$,
and the archimedean scaling Jacobian divides it by $\prod_v\lambda_{v,i}^2$.
Thus the common multiplier is exactly $P_i$. If the sum of the decay factors at nonzero frequencies is at most $\epsilon$, then
we have
\[
 S_{i+1}\le P_i\left(\int F_i+\epsilon W_i^2\right),
\]
where the frequencies are the local images of nonzero $T$-integers, with the scales above and the dual scale supplied by the difference-product ideal.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L416}{Adelic Poisson upper bound}.}

Next separate from $\int F_i$ the sequence pairs with different last coordinates.
If the two last coordinates $t\ne s$, the difference frequency comes from a nonzero $T$-integer
$M^{-1}(t^{-1}-s^{-1})$:
via its ordinary image at the finite places and its image multiplied by $M/\lambda_{v,i-1}$ at the archimedean places.
The off-diagonal frequency bound of the sieve bounds the real part for each pair by $\epsilon$ times the product of the two weights.
Summing and using nonnegativity of the weights gives $\int F_i\le S_i+\epsilon W_i^2$
which also holds when $i=0$ because then there are no pairs with different last coordinates. Hence\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L653}{Frequency from two distinct last coordinates}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L731}{One step of the recurrence}.}
\[
 S_{i+1}\le P_i(S_i+2\epsilon W_i^2).
\]

\statementref{Lemma}{lem:b-global-frequency-decay} applies to both the dual scales above and the difference-frequency scales
and gives $\epsilon=C_{\mathrm{dec}}b^{2002n^9f}$.
\statementref{Lemma}{lem:b-poisson-head-weights} gives
$W_i^2\le b^{400n^9f}\prod_{a<i}P_a$.
Write $B=b^{400n^9 f}$. Induction using $S_0\le m_*$ and the recurrence gives
\[
 S_i\le\left(\prod_{a<i}P_a\right)(m_*+2iB\epsilon),
\]
The induction step factors the same product of Poisson constants out of the previous error term and $2\epsilon W_i^2$.
By $2n\le k_0\le b\le b^{n^9f}$,
$2nB\epsilon\le b^{2403n^9f}C_{\mathrm{dec}}$.
retaining only last coordinates in $\mathcal U$ at level $n$ can only decrease the sum of the nonnegative densities.
The desired sum is therefore at most $S_n$, as required.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L818}{Sum of the decay factors at nonzero frequencies}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1103}{Sum of squared sequence weights}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/MainTerm/EnergyEstimate.lean}{617}.}
\begin{lemma}[The Same-Link Sum of Squares on Open Elements]
\label{lem:b-open-link}
\emitthmsource
Let $S$ be admissible filling data over a CM field with Weil data.
Choose a subset $A$ of the selected places over the first level prime and, at each $w\in A$, specify a nonzero frame vector over the residue field of $w$ or of its conjugate place.
Call a residue element \emph{open} (\emph{open element}) if it fixes all specified vectors and all nonempty proper leading principal minors of its frame-pairing matrix are nonzero at some selected place.
In each block of such elements, keep only the nonzero-discriminant terms and take the squared modulus of the sum of the truncated amplitudes for each link.
Then the sum of these squares over the blocks and links, divided by $\nu^2$, is at most
\[
 (1+b^{-4})b^{-6k_0|A|}D_{\mathrm{main}},
\]
where $k_0$ is the rank of $X_0$ and $\nu$ is the unipotent covolume,
$D_{\mathrm{main}}$ the square of the full source dimension divided by the product of the Bessel degrees times the mass of the standard lattice.
\end{lemma}
\begin{proof}
let $n=\varrho+1$ be the number of frame vectors and $f$ the number of archimedean places, and set $a_0=|A|$.
It suffices to prove the same bound for the sum of squares of any finite collection of nonzero blocks.
Each block is indexed by a quadruple $(c,s,c',\Lambda)$, with link $\Lambda$.
Let $\mathcal A$ be the finite set of frame coordinates from the filling datum
and choose a conjugation-stable set $T$ of finite places such that the elements of $\mathcal A$ and their inverses, the inverse of the level parameter,
the inverse of the auxiliary prime $N$, and the lattice basis matrices and their inverses are integral outside $T$.

In any nonzero block, the nonzero principal minors at the selected place ensure that every contributing rational term has the corresponding big-cell decomposition.
Take any such term and write it as $u w_p\sigma u'^{-1}$,
where $u,u'$ is unipotent, $w_p$ is the Weyl element determined by the first $\varrho$ frame coordinates,
and $\sigma$ fixes the first $\varrho$ hyperbolic pairs. The link is uniquely determined by $\sigma$,
and all other rational terms in the same link share the same $\sigma$ in their decomposition.
Let $t$ be the last frame-pairing coordinate of $\sigma$. The nonzero-discriminant condition ensures that $t\bar t-N^2$
is strictly positive at every archimedean place. Nonvanishing of the truncated amplitude forces the coordinates of $t$ and every contributing $p$ to lie in
$\mathcal A$. By uniqueness of the big-cell decomposition, summing first over $u,u'$ and then over $p\in\mathcal A^{\varrho}$
gives exactly the block sum for the link.
The construction also gives an integral lift of $s$ and integrality of the translated $\sigma$ outside $T$.
Furthermore, two blocks with the same $(c,c',s,\sigma)$ have the same link and hence coincide.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L90}{Lifting nonzero minors from the reduction}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalToLocal.lean\#L383}{The big cell and the double coset decomposition}.}

Let $I$ be the sum of squares for the chosen finite collection of blocks, $r_{\mathrm{norm}}>0$ the main-term normalization constant,
and $C_{\mathrm{S}}>0$ the scaling constant for the Siegel estimate.
By \statementref{Lemma}{lem:b-finite-sieve}, on the product of local groups at $T$, fixing the specified vectors defines a subgroup between the principal congruence group and the integral group.
It contains the components of the integral lifts at $T$, and its normalized last-coordinate density satisfies the sieve axioms
with mass at most $(1+b^{-6})b^{-6k_0a_0}$.
Group by the common last coordinate $t$ and apply \statementref{Lemma}{lem:b-siegel-modal-sum} to obtain
\[
 r_{\mathrm{norm}}^2 I
 \le (1+b^{-6}) C_{\mathrm{S}}\mathcal H ,
\]
where $\mathcal H$ is the sum of real parts over the common last coordinate and the two sets of $\varrho$ preceding coordinates.
Each term is the product of the archimedean band-limited Bessel pairings times the last-coordinate density normalized at $T$.
The integrality of the double coset decomposition and the injectivity for the blocks above verify all the hypotheses of this sum-of-squares estimate.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/FiniteSieveSystem.lean\#L280}{Local sieve data on the vector stabilizer}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L479}{The Siegel sum-of-squares estimate}.}

Let $\Pi_{\mathrm P}$ be the product of the coordinatewise Poisson constants and $C_{\mathrm{dec}}$ the decay constant,
and let $d_{\mathrm{Bes}}$ be the product of the Bessel degrees. \statementref{Lemma}{lem:b-poisson-sieve} gives
\[
 \mathcal H\le \Pi_{\mathrm P}
 \left(\frac{(1+b^{-10})^f}{d_{\mathrm{Bes}}}(1+b^{-6})b^{-6k_0a_0}
          +b^{2403n^9 f}C_{\mathrm{dec}}\right),
\]
where the mass bound at each archimedean place is $(1+b^{-10})$ divided by the local Bessel degree.
Integrality outside $T$ allows the sieve to be applied to all common last coordinates and preceding coordinates.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean\#L1145}{Main term and error of the coordinatewise sieve}.}

Set $P=\Pi_{\mathrm P}/r_{\mathrm{norm}}^2$, let $d_{\mathrm{coord}}$ be the number of Bessel coordinates, and set
$D_{\mathrm{id}}=|\overline R|u_0$. The identity for the product of the Poisson constants and the admissible lattice mass bound yield
\[
 C_{\mathrm S}P\le(1+b^{-9})D_{\mathrm{main}}d_{\mathrm{Bes}}\nu^2 ,
\]
and the decay constant estimate gives
$C_{\mathrm S}PC_{\mathrm{dec}}\le b^{n^9f}d_{\mathrm{coord}}D_{\mathrm{id}}\nu^2$.
Combining $d_{\mathrm{coord}}\le b^{2k_0f}$, $k_0\ge512000n^9$, and $a_0\le f$ gives
$2404n^9f+2k_0f+6k_0a_0+10\le11k_0f$.
Then $b^{11k_0f}D_{\mathrm{id}}\le D_{\mathrm{main}}$ shows that the sieve error, multiplied by
$C_{\mathrm S}P$, is at most $b^{-10}\cdot b^{-6k_0a_0}D_{\mathrm{main}}\nu^2$.
By $f\le b/1000$ we also have $(1+b^{-10})^f\le1+b^{-9}$.
Therefore $I$ is at most $b^{-6k_0a_0}D_{\mathrm{main}}\nu^2$ times
\[
 (1+b^{-6})\bigl((1+b^{-9})^2(1+b^{-6})+b^{-10}\bigr)\le1+b^{-4}.
\]
For the last inequality, put $x=b^{-1}$, increase each $x^6,x^9,x^{10}$ to $x^4/100$, and expand.
Taking the supremum over all finite collections of blocks gives the total sum-of-squares estimate.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L150}{Product of the Poisson constants}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L183}{Decay constant}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean\#L273}{Simplifying the main-term and error constants}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Spanning/Unfolding/MomentBounds.lean}{437}.}
\begin{lemma}[The Total Second Moment of the Positive-Type Amplitude]
\label{lem:b-global-moment}
\emitthmsource
Let $S$ be admissible filling data over a CM field equipped with Weil data.
Let $\beta(s)$ be the second moment of the single-point amplitude of all rational terms at a point of the residue group $G$.
Suppose there are vectors $u_s$ in a complex inner product space satisfying
$\beta(a^{-1}c)=\langle u_a,u_c\rangle$ and $\beta(1)\le 2u_0$,
where $u_0$ is the dimension of the full source. Put
$D_{\mathrm{main}}=u_0^2/(d_{\mathrm{Bes}}\mu)$,
where $d_{\mathrm{Bes}}$ is the product of the local Bessel degrees and $\mu$ the weighted class sum for the standard lattice.
Then
\[
 \sum_{s\in G}\beta(s)\le(1+9b^{-4})D_{\mathrm{main}}.
\]
\end{lemma}
\begin{proof}
Let $k_0$ be the rank of $X_0$, $f$ the number of archimedean places, and $n$ the number of Bessel frame vectors.
Let $d_0$ be the rank of the Hermitian space being reduced, and set $B=b^{6k_0}$ and $D_{\mathrm{id}}=|\overline R|u_0$.
Choose a subset $A$ of the selected places over $p_0$ and at each $w\in A$ specify a nonzero frame vector $v_w$ over the residue field at $w$ or its conjugate place.
Let $\Gamma(A,v)$ be the subgroup of the residue group fixing these vectors,
and set $Y(A,v)=\sum_{s\in\Gamma(A,v)}\beta(s)$ and $C_A=B^{-|A|}D_{\mathrm{main}}$.
As before, an element is open if all nonempty proper leading principal minors of its frame-pairing matrix are nonzero at some selected place over $p_0$.

First establish two estimates on the subgroup. By $|A|\le f$ the admissibility condition
$b^{11k_0f}D_{\mathrm{id}}\le D_{\mathrm{main}}$
implies $b^{5k_0f}D_{\mathrm{id}}\le C_A$.
Open elements lie in no scalar coset of $\overline R$, so their second moment comes entirely from the contribution outside the Bessel subgroup.
On open elements in $\Gamma(A,v)$, \statementref{Lemma}{lem:b-open-link} shows that summing all nonzero-discriminant terms within each link,
taking the square, and summing over links gives, after division by $\nu^2$, at most $(1+b^{-4})C_A$.
By the estimates for truncation and distinct links, if the normalized same-link sum of squares is at most $C$,
the normalized \(\ell^2\)-norm of all terms outside the subgroup is at most
$\sqrt C+b^{-15}\sqrt{D_{\mathrm{id}}}$.
Take $x=b^{-4}$. The \(\ell^2\)-norm on the open elements is then at most
\[
 \sqrt{(1+x)C_A}+b^{-15}\sqrt{D_{\mathrm{id}}}
 \le (1+x)\sqrt{C_A},
\]
where we used $\sqrt{1+x}\le1+x/2$ and $b^{-15}\le x/2$.
Squaring gives a total mass of at most $(1+4x)C_A$ on the open elements.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/SquareExpansion.lean\#L559}{From the link sum of squares to all remaining terms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/MomentBounds.lean\#L264}{Total mass on the open elements}.}

When $A$ contains all $f$ selected places, we have the stronger estimate $Y(A,v)\le C_A$.
Indeed, the positive-type hypothesis gives $\|u_s\|^2=\beta(1)$, so $\beta(s)\le\beta(1)\le2u_0$.
An element in a scalar coset is determined by the residue scalar and an element of $\overline R$.
There are at most $M^f|\overline R|$ such elements, where $M=p_0p_1$,
and their total mass is at most $2M^f D_{\mathrm{id}}\le C_A/4$
by $M\le b^{23}$, $8\le b$, $23f+1\le5k_0f$, and the preceding scale conditions.
For the other elements in $\Gamma(A,v)$, each specified fixed vector supplies a place of frame intersection,
so the product of the norms at the intersection places is at least $p_0^f$.
By \statementref{Lemma}{lem:b-link-meet} and $p_0\ge b^{10}$, the normalized link sum of squares is at most
\[
 \left(\frac{b^{2f}}{p_0^f}\right)^{k_0}D_{\mathrm{main}}
 \le b^{-2k_0f}C_A\le C_A/8.
\]
We also have $b^{-30}D_{\mathrm{id}}\le C_A/8$.
Combining the preceding remainder norm formula with $(a+c)^2\le2(a^2+c^2)$
shows that the mass outside the scalar cosets is at most $C_A/2$,
and adding the two parts gives at most $C_A$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/MomentBounds.lean\#L89}{Counting scalar cosets}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/RemainingTerms/Sum.lean\#L759}{Intersection places and the link sum of squares}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/MomentBounds.lean\#L202}{Estimate with fixed vectors at all places}.}

Choose $(A,v)$ maximizing $B^{|A|}Y(A,v)$, and write $Y=Y(A,v)$.
The possible choices form a finite set, so the maximum is attained. Comparing with $A=\varnothing$ shows that
it suffices to prove $Y\le(1+9x)C_A$. If $A$ includes all the selected places, this follows from the preceding paragraph.
Otherwise choose $w\notin A$. For any nonzero frame vector $d$ at $w$ or its conjugate place,
add $d$ to the fixed-vector conditions and use maximality to get
\[
 \sum_{\substack{s\in\Gamma(A,v)\\s\ \text{Fix }d}}\beta(s)\le Y/B.
\]

Apply \statementref{Lemma}{lem:b-leading-minor} to the subgroup $\Gamma(A,v)$ and the selected place $w$.
With the new fixed-vector mass bound $Y/B$ as input, the mass on which any given proper leading principal minor vanishes is at most $3Y/b^{10}$.
Every non-open element has at least one such vanishing minor at $w$. Take the union over at most $n$ conditions
and use $3n\le b^6$ to bound the total mass of the non-open elements by $xY$.

The masses of the open and non-open elements together give $Y\le(1+4x)C_A+xY$.
Since $0\le x\le1/10$, we have
$(1+4x)/(1-x)\le1+9x$. The claim now follows from the definition of the maximum.
\end{proof}

\section{The Second-Moment Bound and a Small Set of Translates}
\label{sec:b-translate}

We first select translates on the full source space. Restricting the map to the ramified source space reduces the dimension of each image by at most the codimension of the ramified source. The total dimension loss is thus bounded by this codimension times the number of translates.

\thmsource{Lean source: \leansourcelink{src/New/Spanning/SecondMoment/SpanningTheorem.lean}{283}.}
\begin{lemma}[The Second-Moment Bound for the Scaled Poincaré Map]
\label{lem:b-second-moment}
\emitthmsource
Fix admissible data $D$ and let $U_0$ be the Euclidean coordinate space of all source forms.
Let $u_0=\dim_{\mathbb C}U_0$, let $W$ be the good-form space, and let $r=\dim_{\mathbb C}W$.
Let $\mathcal P$ be the scaled Poincaré map and $\rho$ the unitary action of the finite group
$G$ on the principal-level space of forms. Then
\begin{equation}
 r\sum_{g\in G}\|\mathcal P^*\rho(g)\mathcal P\|_{\mathrm{HS}}^2
 \le |G|(1+9b^{-4})u_0^2 .
\label{eq:b-second-moment}
\end{equation}
\end{lemma}
\begin{proof}
Grouping the selected places by the two level primes identifies $G$ with the residue linear group in the amplitude expansion.
Put
\[
 \beta(g)=\|\mathcal P^*\rho(g)\mathcal P\|_{\mathrm{HS}}^2,
 \qquad
 K_g=\rho(g)\mathcal P\mathcal P^*\rho(g)^* .
\]
\statementref{Lemma}{lem:b-amplitude-blocks}
gives the block formula for the amplitude of $\mathcal P^*\rho(g)\mathcal P$.
Taking squared moduli block by block and summing shows that $\beta(g)$ is exactly the second moment on the singleton $\{g\}$
of the full amplitude sum.
By unitarity of $\rho$ and cyclicity of the trace,
\[
 \langle K_a,K_c\rangle_{\mathrm{HS}}
 =\operatorname{tr}(K_a^*K_c)
 =\|\mathcal P^*\rho(a^{-1}c)\mathcal P\|_{\mathrm{HS}}^2
 =\beta(a^{-1}c),
\]
so $\beta$ is of positive type. At the identity, \statementref{Lemma}{lem:b-unit-moment} gives
\[
 \sqrt{\beta(1)}
 \le \|I\|_{\mathrm{HS}}+\|\mathcal P^*\mathcal P-I\|_{\mathrm{HS}}
 \le (1+b^{-6})\sqrt{u_0}.
\]
and $b\ge1000$ implies $\beta(1)\le 2u_0$. Apply \statementref{Lemma}{lem:b-global-moment} to the admissible unfolding data.
The single-point second moment has the Gram representation above, and its value at the identity is at most $2u_0$. This gives
\[
 \sum_{g\in G}\beta(g)
 \le (1+9b^{-4})\frac{u_0^2}{d_{\mathrm{Bes}}\mu},
\]
where $d_{\mathrm{Bes}}>0$ is the product of the local Bessel degrees and
$\mu>0$ is the sum of the reciprocals of the stabilizer orders of the standard lattice classes.

On the other hand, the inner-form exchange from the simple trace formula comparison~\cite{HarrisLabesse2004,Labesse2011} gives equality of the dimensions of the good-form space $W$ and the corresponding space for the definite space
$W_m$. The latter is a subspace of the principal-level space of forms on $W_m$.
The level action on that definite space is free, so the dimension of the principal-level space of forms is
the class number $|G|\mu$ times the product of the archimedean formal degrees.
The Weyl dimension formula identifies that product with $d_{\mathrm{Bes}}$.
Hence $r\le |G|\mu d_{\mathrm{Bes}}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/SpanningTheorem.lean\#L65}{Dimension bound for the good-form space}.}
Multiply the total second-moment estimate by this dimension bound and cancel the positive factor $\mu d_{\mathrm{Bes}}$ to obtain the claim.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Reduction/ShortAndEnough.lean}{443}.}
\begin{theorem}[B: A Small Set of Translates Spans Most of the Target Space]
\label{thm:enough-forms}
\emitthmsource
We have $r>0$, and there exists a finite set $T\subset G$ such that
\begin{equation}
  |T|\dim_{\mathbb C}U\le 5r\log(1+2b^2),\qquad
  \dim_{\mathbb C}\sum_{g\in T}\operatorname{im}P_g
        \ge (1-4/b^2)r.
\label{eq:b-spanning}
\end{equation}
\end{theorem}
\begin{proof}
\emph{Two estimates for the full-source map.}
Write $U_0$ for the full source space and put $u_0=\dim_{\mathbb C}U_0>0$. In isometric coordinates for the full source, let $\mathcal P$ be the scaled Poincaré map, $e_0$ the orthogonal projection onto $W$, and $\rho(g)$ the unitary action by translation. Then $e_0$ commutes with each $\rho(g)$. Write $\pi_F$ for the orthogonal projection onto a subspace $F$ and $\|\cdot\|_{\mathrm{HS}}$ for the Hilbert--Schmidt norm. \statementref{Lemmas}{lem:b-near-isometry} and~\ref{lem:b-second-moment} respectively give
\begin{align*}
 \|e_0\mathcal P\pi_F\|_{\mathrm{HS}}^2
 &\ge \dim F-5b^{-4}u_0 &&(F\subseteq U_0),\\
 r\sum_{g\in G}\|\mathcal P^*\rho(g)\mathcal P\|_{\mathrm{HS}}^2
 &\le |G|(1+9b^{-4})u_0^2.
\end{align*}
Take $\eta=(8b^2)^{-1}$. The admissible scales ensure $b\ge10$, so
$5b^{-4},9b^{-4}\le\eta$ and $0<16\eta<1$. Setting $F=U_0$ in the first inequality gives a strictly positive right-hand side. Thus $e_0\mathcal P$ is nonzero and in particular $r>0$.

\emph{Selecting a translate with sufficient dimension gain using the second moment.}
Put $Q_g=e_0\rho(g)\mathcal P:U_0\to W$.
Fix a subspace $F\subseteq W$, put $\alpha=\dim F/r$, and let
\[
 M=\frac{1}{|G|}\sum_{g\in G}\rho(g)\mathcal P\mathcal P^*\rho(g)^* .
\]
In the double sum for $\|M\|_{\mathrm{HS}}^2=\operatorname{tr}(M^2)$,
cyclicity of the trace makes the trace term with indices $(g,h)$ equal to
$\|\mathcal P^*\rho(g^{-1}h)\mathcal P\|_{\mathrm{HS}}^2$.
Each $g^{-1}h$ occurs exactly $|G|$ times, so the second-moment estimate gives
\[
 \|M\|_{\mathrm{HS}}^2
 =\frac{1}{|G|}\sum_{g\in G}\|\mathcal P^*\rho(g)\mathcal P\|_{\mathrm{HS}}^2
 \le \frac{(1+\eta)u_0^2}{r}.
\]
Cyclicity of the trace also shows that $\operatorname{tr}(\pi_F M)$ is exactly the average of
$\|\pi_F\rho(g)\mathcal P\|_{\mathrm{HS}}^2$ over $g$.
Cauchy--Schwarz for the Hilbert--Schmidt inner product gives
\[
 \operatorname{tr}(\pi_F M)
 \le \sqrt{\dim F}\,\|M\|_{\mathrm{HS}}
 \le u_0\sqrt{\alpha(1+\eta)}
 \le \tfrac12(1+\alpha+\eta)u_0.
\]
Hence for some $g\in G$ this squared norm is at most the upper bound. Let $F'=Q_g^{-1}F$. On $F'$,
$e_0\rho(g)\mathcal P$ and $\pi_F\rho(g)\mathcal P$ agree
because $e_0\rho(g)\mathcal P$ takes values in $F$ and the other part is orthogonal to $W$.
Commute $e_0$ with $\rho(g)$ and use unitarity of $\rho(g)$ to get
\[
 \|e_0\mathcal P\pi_{F'}\|_{\mathrm{HS}}^2
 =\|\pi_F\rho(g)\mathcal P\pi_{F'}\|_{\mathrm{HS}}^2
 \le\|\pi_F\rho(g)\mathcal P\|_{\mathrm{HS}}^2.
\]
Applying the near-isometry estimate to $F'$ now gives
\[
 \dim F'\le \tfrac12(1+\alpha+3\eta)u_0 .
\]

\emph{Greedy selection of translates.}
Use a greedy covering argument, as in the classical analysis of submodular set cover~\cite{Wolsey1982}. If the current sum space $F$ has codimension $c=r-\dim F$ satisfying $c>16\eta r$,
then $1-\alpha>16\eta$. By the quotient space isomorphism
$(F+Q_g(U_0))/F\simeq U_0/Q_g^{-1}F$, the translate selected above increases the dimension by at least
\[
 u_0-\dim F'\ge \tfrac12(1-\alpha-3\eta)u_0
 \ge \tfrac{13}{32}(1-\alpha)u_0
 \ge \tfrac25(1-\alpha)u_0.
\]
Thus the new codimension is at most $(1-\tau)c$, where $\tau=2u_0/(5r)>0$.
The codimension after the first step from $F=0$ is nonnegative, so this bound also gives $\tau\le1$.
Stop adding translates once the codimension is at most $16\eta r$.
Otherwise iterate using $1-\tau\le e^{-\tau}$, starting at $F=0$. It takes at most
\[
 k=\Bigl\lceil\tau^{-1}\log\bigl((16\eta)^{-1}\bigr)\Bigr\rceil
\]
steps to reach a codimension of at most $16\eta r=2r/b^2$. Since $k\tau\le1+\log((16\eta)^{-1})$,
the resulting finite set $T$ satisfies
\[
 |T|u_0\le ku_0
 \le \tfrac52\bigl(1+\log((16\eta)^{-1})\bigr)r
 \le 5r\log(1+2b^2),
\]
The last step uses $(16\eta)^{-1}=b^2/2\le1+2b^2$ and $1\le\log(1+2b^2)$.

\emph{Restricting the translates to the ramified source space.}
By \statementref{Lemmas}{lem:a-ramified-dimension} and~\ref{lem:a-ramified-loss-scale} we have
\[
 u_0-\dim U\le \frac{f}{N-1}u_0\le b^{-8}u_0.
\]

The quotient space $\bigl(\sum_{g\in T}Q_g(U_0)\bigr)\big/\bigl(\sum_{g\in T}Q_g(U)\bigr)$ is
a quotient of $\bigoplus_{g\in T}U_0/U$. Thus restricting from the sum of the full-source images to the sum of the ramified-source images
costs at most
\[
 |T|(u_0-\dim U)
 \le 5r b^{-8}\log(1+2b^2)
 \le 2r/b^2 ,
\]
in dimension. The last step follows from $1+2b^2\le b^3$, $\log b\le b$, and $b\ge10$.
Under the identification by isometric source coordinates, $Q_g(U)$ is exactly the image of the normalized map $P_g$,
since the scaled Poincaré map and the normalized map differ by nonzero scalar factors.
Combining the two dimension losses gives a codimension at most $4r/b^2$, with $|T|\dim U\le |T|u_0$ satisfying the required bound on the number of translates.
\end{proof}

\chapter{Determinants of the Lift Chain and Theorem C}
\label{chap:determinant}

\begin{chapterguide}
Given a linearly independent family that nearly spans the good target space, we use auxiliary forms to extend it to a basis. We bound the same untwisted Gram determinant at the finite and infinite places, and use the global product formula to obtain the covolume lower bound of \statementlink{thm:long-forms}{Theorem~C}. \statementref{Lemma}{lem:c-good-twists-volume} combines the single-step height bound of \statementref{Lemma}{lem:c-single-volume-height} with the regular anticyclotomic twists constructed in \statementref{Lemma}{lem:c-regular-family}.
\end{chapterguide}

\section{Determinant ratios and height budgets}
\label{sec:c-height}

Let $\nu_j^{(0)}$ be the untwisted Hecke character at step $j$. For a twist $\chi$, write $\mathcal R(\nu,\chi)$ for the product over $1\le z\le t$ of the ratios of the absolute values of the partial Hecke $L$-values, with the twisted partial $L$-value in the numerator and the untwisted value in the denominator. The untwisted partial $L$-value omits the chosen places and their conjugates. The twisted value also omits the places of the twist modulus and their conjugates. To compare the entire chain of lifts, define the two families of products
\[
 \begin{aligned}
 T_{ij}(\vartheta)&=\mathcal R\bigl(\nu_{i+1}^{(0)}\nu_{j+1}^{(0)},\vartheta^{j+1}\bigr)
      &&(0\le i,j<m),\\
 Q_{ij}(\vartheta)&=\mathcal R\bigl(\nu_j^{(0)}/\nu_i^{(0)},\vartheta^{j-i}\bigr)
      &&(1\le i<j\le m).
 \end{aligned}
\]

Write $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_p$ for a $p$-adic place, with absolute value normalized by $|p|_p=p^{-1}$. For a family of complex numbers $Y=(Y_\iota)$, write $\operatorname{ht}(Y)\le c$ if there exist a common nonzero multiplier $\lambda$, an archimedean budget $\alpha$, and nonnegative finite-place budgets $h_p$ such that for every $\sigma\in\operatorname{Aut}(\mathbb C)$, every $\iota$, and every finite set $S$ of primes,
\begin{equation}\label{eq:height-budget}\begin{aligned}
 &|\sigma(\lambda)|\le e^\alpha,\qquad |\iota(\lambda Y_\iota)|_p\le p^{h_p},
\\
&\alpha+\sum_{p\in S} h_p\log p\le c.
\end{aligned}\end{equation}
For the termwise product of two such families, multiply the corresponding multipliers and add the budgets at each place to bound the height of the product. Taking a positive integer power multiplies the height bound by that power.

Write $B_0=B/(mk)$ for the single-step logarithmic denominator budget. In~\eqref{eq:height-budget} the finite-place budget may depend on $p$, but the multiplier $\lambda$ must be common to the entire family. This lets us apply the global product formula directly to the untwisted Gram determinant. The admissible twist can be chosen separately at each $p$-adic isomorphism, provided the budgets for all steps are controlled simultaneously.

\section{Auxiliary forms, basis completion, and chain factorization}
\label{sec:c-chain}

Surjectivity of the restriction map in \statementref{Lemma}{lem:c-auxiliary-forms} uses the \hyperref[use:ch8-restriction]{spanning criterion for restrictions with rank difference one}. The criterion uses the real-place period bound in \statementref{Theorem}{thm:ch8-laplace}.

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/LongForms.lean}{53}.}
\begin{lemma}[Auxiliary forms with integral lifts]
\label{lem:c-auxiliary-forms}
\emitthmsource
Fix admissible data $D$. For an $m$-fold twist $\vartheta$, let $N_\vartheta$ be the norm of its twist modulus. There are an integer $e$ and a family of nonzero scalars $\gamma(\vartheta)$ with $\gamma(1)=1$ and
\[
 |\gamma(\vartheta)|
 =N_\vartheta^{e/2}\prod_{0\le i,j<m}T_{ij}(\vartheta).
\]
The good target space $W$ is spanned by vectors $z$ with the following two properties. For each $p$-adic embedding $\iota$ above the prime $p$ and each twist $\vartheta$ with $p\nmid N_\vartheta$, the lift $\gamma(\vartheta)\Theta_\vartheta z$ is integral at $\iota$. For each archimedean conjugate $\sigma\in\operatorname{Aut}(\mathbb C)$,
\[
 \|\Theta_1 z\|_\sigma^2\le \exp(2x_1^2b^2).
\]
\end{lemma}
\begin{proof}
Let $V_{\mathrm{pr}}$ be the space of principal-level forms on $Y_0$ and $V_{\mathrm{grid}}$ the space of forms at the outer endpoint of the last path through the double grid. Write
\[
 F(\vartheta)=\prod_{0\le i,j<m}T_{ij}(\vartheta).
\]
The last-path integrality and norm estimates give a surjection $R\colon V_{\mathrm{grid}}\to V_{\mathrm{pr}}$, a nonzero scalar $s$, a family of nonzero scalars $c(\vartheta)$, an integer $e$, and a real constant $C_0$ such that $|c(\vartheta)|^2=C_0 N_\vartheta^e F(\vartheta)^2$. For any $\phi\in V_{\mathrm{grid}}$, if its algebraic form satisfies the gauge condition at $p$ and $p\nmid N_\vartheta$, then $\bigl(c(\vartheta)/c(1)\bigr)T_\vartheta(sR\phi)$ is integral at $\iota$. If the squared Weyl norms of the values of that form under $\sigma$ are bounded by $B_0$, then the squared Weyl norms of the values of $T_1(sR\phi)$ under that conjugate are bounded by $\exp(2x^{201}b^2)B_0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/AuxiliaryForms/SpanningForms.lean\#L667}{Integrality and norm estimates for the last path}.}

Short forms at the outer endpoint of the double grid span $V_{\mathrm{grid}}$. The level acts freely there, and the short basis theorem for algebraic forms gives a spanning family with values in the Weyl representation. The outer rank is at most $2n_m$, and the admissible scales control the number of boxes in the Young diagrams and the highest weights. Thus the family is integral at all finite places, and the squared Weyl norms of its values at all conjugates are at most $\exp(x^{99}b^2)$. The surjection $sR$ carries it to a spanning family of $V_{\mathrm{pr}}$, which still spans $V_{\mathrm{pr}}$. By the preceding estimates these forms have integral lifts, and the untwisted lifts have pointwise squared norm at each conjugate bounded by\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/AuxiliaryForms/SpanningForms.lean\#L743}{Short forms at the outer endpoint and their images under the surjection}.}
\[
 \exp((2x^{201}+x^{99})b^2)\le \exp(x^{202}b^2).
\]

Set $\gamma(\vartheta)=c(\vartheta)/c(1)$. Each $T_{ij}(\vartheta)$ is nonnegative and equals $1$ at the trivial twist. Since $N_1=1$, it follows that $C_0=|c(1)|^2>0$. Dividing the squared absolute value identity by $|c(1)|^2$ and taking the nonnegative square root gives the desired factorization of the absolute value and $\gamma(1)=1$.

Finally apply the integral multiple $|G|e_0$ of the projection to the spanning family of $V_{\mathrm{pr}}$ to obtain a spanning family of $W$. Let $\mathcal L_\vartheta$ be the chain of lifts on the full principal-level space. The chain commutes with the finite group action, so the value of $\mathcal L_\vartheta(|G|e_0 v)$ at $h$ is
\[
 \sum_{t\in G} |G|e_0(t)\,
       (\mathcal L_\vartheta v)(h\,\widetilde t_\vartheta),
\]
Here $e_0(t)$ is a group algebra coefficient and $\widetilde t_\vartheta$ is an integral right translation on the lift. The coefficient $|G|e_0(t)$ is an algebraic integer, and integral right translation preserves local integrality. Thus, if $\gamma(\vartheta)\mathcal L_\vartheta v$ is integral at $\iota$, the ultrametric triangle inequality gives integrality of $\gamma(\vartheta)\Theta_\vartheta(|G|e_0 v)$ at $\iota$ as well.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L480}{The projection onto good forms preserves integrality}.}

At infinity each $\sigma(e_0(t))$ has absolute value at most $1$. Indeed, $|G|\sigma(e_0(t))$ is the value of a finite group character of degree at most $|G|$. The displayed expression thus has pointwise squared norm at most $|G|^4\exp(x^{202}b^2)$. The class number at the untwisted final level is at most $\exp(x^{30})$, and each weight in the class sum is at most $1$. Using $x^{30}+4\log |G|\le x^{99}$ gives
\[
 \|\Theta_1(|G|e_0 v)\|_\sigma^2
 \le \exp(x^{99}+x^{202}b^2)
 \le \exp(2x_1^2b^2),
\]
The last step uses $x_1\ge x^{10^6}$ and $x,b\ge1$. These projected vectors span $W$, completing the proof.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/ArchimedeanSize.lean\#L526}{Archimedean estimate for the projection onto good forms}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/LongForms.lean}{154}.}
\begin{lemma}[The Gram determinant ratio of the chain of lifts]
\label{lem:c-chain-factorization}
\emitthmsource
Fix admissible data $D$. Let $Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$, and for $1\le j\le m$ let $Z_j(\vartheta)$ be the Gram determinant on good forms of the $j$-th single-step lift with twist $\vartheta^j$. There exists an integer $e$ such that for every $m$-fold twist $\vartheta$,
\begin{equation}
 \frac{Z(1)}{Z(\vartheta)}
 =\left(N_\vartheta^{e/2}
          \prod_{1\le i<j\le m}Q_{ij}(\vartheta)\right)^{-r}
       \prod_{j=1}^m \frac{Z_j(1)}{Z_j(\vartheta)},
\label{eq:c-chain-ratio}
\end{equation}
Here $N_\vartheta$ is the norm of the twist level.
\end{lemma}
\begin{proof}
Let $S_j(\vartheta)$ be the realization on $W$ of the Rallis operator for lift step $j$ with twist $\vartheta^j$, and let $c_Q(\vartheta)$ be the level factor in the single-step norm formula. Since $\vartheta$ is an $m$-fold twist, every power $\vartheta^j$ with $1\le j\le m$ has nontrivial local character at the twist places. These powers share the same modulus, so the factor $c_Q(\vartheta)$ is the same at every step. The single-step Rallis norm formula gives nonzero constants $a_j$ independent of the twist. For the classical background, see Li~\cite{Li1992}, Kudla and Rallis~\cite{KudlaRallis1994}, and Gan, Qiu, and Takeda~\cite{GQT2014}. Passing between inner forms on the good space preserves its dimension $r$ and the determinant of $S_j(\vartheta)$, so
\[
 Z_j(\vartheta)=(a_j c_Q(\vartheta))^r\det S_j(\vartheta),
\]
Here $\det(u^*u)$ is the Gram determinant of the lift $u$, and we use $\det(aS)=a^r\det S$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Chain/NormOfChain.lean\#L115}{The single-step Rallis determinant}.}

Write $F(\vartheta)=\prod_{1\le i<j\le m}Q_{ij}(\vartheta)$. Let $g_n(\vartheta)$ be the order of the finite linear group at level $n$ of the lift triangle, and $M(\vartheta)$ the number of matrices over the single-step level modulus. The weighted lift-chain Gram formula gives
\[
 \kappa(\vartheta)
 \frac{g_0(\vartheta)\,g_1(\vartheta)^m}{g_m(\vartheta) M(\vartheta)^m}
 \left\langle x,
     S_1(\vartheta)\cdots S_m(\vartheta)y\right\rangle,
\]
Here $|\kappa(\vartheta)|^2=C_1N_\vartheta^{k_1}F(\vartheta)^2$, with $C_1,k_1$ independent of $\vartheta$. The triangle formula passes the successive Rallis pairings through the commutative diagram and introduces the corresponding Hecke-value ratio at each square. For commutation of theta integrals of automorphic characters on groups of complementary rank, see Snitz~\cite{Snitz2007} and Erez~\cite{Erez2024}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Chain/NormOfChain.lean\#L158}{Gram formula for the weighted chain of lifts}.}

To pass from the weighted chain's Petersson pairing to the inner product for $\Theta_\vartheta$, multiply by the terminal level index and a Weyl dimension factor independent of the twist. The terminal level index has the form
\[
 C_2 N_\vartheta^{k_2}\,\delta(\vartheta)^m\,
     \frac{g_m(\vartheta)}{g_0(\vartheta)g_1(\vartheta)^m},
\]
Here $\delta(\vartheta)$ is the local Gram factor at the first step and satisfies $\delta(\vartheta)/M(\vartheta)=C_3c_Q(\vartheta)$, with $C_2,C_3$ independent of $\vartheta$. After cancellation of finite group orders, the remaining factors are $c_Q(\vartheta)^m$, $\kappa(\vartheta)$, a fixed constant, and an integer power of $N_\vartheta$. Thus there exists a scalar $c(\vartheta)$ such that\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Chain/ChainNorms.lean\#L710}{Formula for the terminal level index}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Chain/NormOfChain.lean\#L212}{Conversion between the two inner products}.}
\[
 \Theta_\vartheta^*\Theta_\vartheta
   =c(\vartheta)c_Q(\vartheta)^m S_1(\vartheta)\cdots S_m(\vartheta),
 \qquad
 |c(\vartheta)|^2=C_4N_\vartheta^{k_4}F(\vartheta)^2 .
\]

The single-step lifts and the full chain are injective, so $Z(\vartheta)$ and each $Z_j(\vartheta)$ are positive reals. If $r=0$, the determinants are empty and equal $1$, and we can take $e=0$. Now suppose $r>0$. At the trivial twist, the left-hand side of the operator formula for the chain is positive definite, so $c(1)\ne0$. The twist ratios are nonnegative and equal $1$ at the trivial twist. Using $N_1=1$ and the squared absolute value formula gives $C_4=|c(1)|^2$ and therefore
\[
 |c(\vartheta)|=|c(1)|N_\vartheta^{k_4/2}F(\vartheta).
\]
Taking determinants in the chain operator identity and using multiplicativity and the single-step formula gives
\[
 Z(\vartheta)
 =\left(\frac{c(\vartheta)}{\prod_{j=1}^m a_j}\right)^r
       \prod_{j=1}^m Z_j(\vartheta).
\]
Take absolute values on both sides. Positivity of the determinants permits replacing $c(\vartheta)$ and $\prod_j a_j$ by $|c(\vartheta)|$ and $\prod_j |a_j|$, respectively. Divide the identity at the trivial twist by the one at the given twist. The common constant $|c(1)|/\prod_j |a_j|$ cancels, and $e=k_4$ gives~\eqref{eq:c-chain-ratio}.
\end{proof}

\section{The covolume lower bound and the product formula}
\label{sec:c-covolume}

In using~\eqref{eq:c-chain-ratio} to compare the chain determinants before and after twisting, the integral corrections for the completed basis contribute at most $\delta$ at each of $\iota$ and $\bar\iota$. At the infinite places, the order of the complex automorphism and complex conjugation matters. The proof below first estimates a mixed Gram determinant, then uses the global product formula to obtain~\eqref{eq:c-long-forms}.

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/LongForms.lean}{136}.}
\begin{lemma}[A family of twists with simultaneous height bounds at all steps]
\label{lem:c-good-twists-volume}
\emitthmsource
There is a family of $m$-fold twists $(\vartheta_\iota)_\iota$ such that each twist's modulus norm is coprime to its corresponding prime, each inverse Hecke-value ratio for a ramification pair has height at most $x_1$, and for every $1\le j\le m$,
\begin{equation}
 \operatorname{ht}\left(\left(\frac{Z_j(1)}{Z_j(\vartheta_\iota)}\right)_\iota\right)
 \le r\left(\frac{L}{m}-k\mathcal D\right).
\label{eq:c-uniform-volume}
\end{equation}
\end{lemma}
\begin{proof}
Choose the regular twist family of \statementref{Lemma}{lem:c-regular-family}. It meets the coprimality conditions and height bounds for the ramification pairs. Apply the bound~\eqref{eq:c-single-volume} from \statementref{Lemma}{lem:c-single-volume-height} at every step $j$ and substitute $k\ell B_0=k\ell B/(mk)=L/m$ to obtain~\eqref{eq:c-uniform-volume}.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/LongForms.lean}{208}.}
\begin{theorem}[C: a lower bound for covolume]
\label{thm:long-forms}
\emitthmsource
Let $y=(y_1,\dots,y_n)$ be a linearly independent family in the good target space $W$ satisfying $n\ge(1-4/b^2)r$. If the local lattice index bound $\mathcal I_\delta(y)$ and the covolume upper bound $\mathcal V_V(y)$ both hold, then
\begin{equation}
  r(H-3L)\le V+2\delta.
\label{eq:c-long-forms}
\end{equation}
\end{theorem}
\begin{proof}
\emph{Completing the basis.}
\statementref{Lemma}{lem:c-auxiliary-forms} gives nonzero scalars $\gamma(\vartheta)$ and a spanning family of auxiliary vectors for $W$. For each vector $z$ in the family, whenever the prime $p$ does not divide the level norm of the twist $\vartheta$, the lift $\gamma(\vartheta)\Theta_\vartheta z$ is integral at every $p$-adic place above $p$. Also $\|\Theta_1 z\|_\sigma^2\le \exp(2x_1^2b^2)$ for every $\sigma\in\operatorname{Aut}(\mathbb C)$. Successively choosing auxiliary vectors outside the current span extends $y$ to a basis $w=(y_1,\dots,y_n,z_1,\dots,z_{n'})$ of $W$. The number of added vectors satisfies
\[
 n'=r-n\le 4r/b^2.
\]

\emph{A consequence of the product formula.}
First we establish a height consequence of the product formula. Suppose $z\ne0$, the constant family $z$ has height at most $c$, and $|\sigma(z)|\le e^A$ for every $\sigma\in\operatorname{Aut}(\mathbb C)$. Then $0\le A+c$. Indeed, for the constant family $z^{-1}$ we can take multiplier $\lambda=z$, archimedean budget $A$, and zero finite-place budgets. Thus the constant family $1$ has height at most $A+c$. Let $\lambda$ be a multiplier for the family $1$. Its $2$-adic images are uniformly bounded, so $\lambda$ is algebraic over $\mathbb Q$. If $\lambda$ were transcendental, take a transcendence basis containing $\lambda$, send the basis element $\lambda$ to $2^{-k}\lambda$, and fix all the others. Extend to an automorphism of $\mathbb C$ and compose with a fixed $2$-adic embedding. The absolute values would become unbounded as $k$ grows, a contradiction. Now let $q=\mathrm N_{\mathbb Q(\lambda)/\mathbb Q}(\lambda)\ne0$ and write $d_\lambda=[\mathbb Q(\lambda):\mathbb Q]$. Each local embedding extends to the corresponding field isomorphism, giving $\log |q|\le d_\lambda\alpha$ and $\log |q|_p\le d_\lambda h_p\log p$. Apply the global product formula on $\mathbb Q$ to a finite set of primes containing all finite places where $q$ is nontrivial, as in Bombieri and Gubler~\cite{BombieriGubler2006}. This gives $0\le d_\lambda(A+c)$ and hence $0\le A+c$.

\emph{Choosing twists and comparing the chain determinants.}
Let $Z(\vartheta)$ be the Gram determinant of $\Theta_\vartheta$ on the good target space, and $Z_j(\vartheta)$ the Gram determinant at step $j$. \statementref{Lemma}{lem:c-good-twists-volume} supplies twists $(\vartheta_\iota)$ satisfying~\eqref{eq:c-uniform-volume}, with the level norm of each $\vartheta_\iota$ coprime to the prime below $\iota$. For each $1\le j\le m$, the family $Z_j(1)/Z_j(\vartheta_\iota)$ has height at most $r\bigl(L/m-k\mathcal D\bigr)$, where $H=mk\mathcal D$. Each reciprocal of a ratio in the next two factorizations is a product of at most $t$ inverse Hecke-value ratios of height at most $x_1$. Its height is therefore at most $tx_1$.

By \statementref{Lemma}{lem:c-chain-factorization} there is a fixed integer $e_1$ such that
\[
 \frac{Z(1)}{Z(\vartheta)}
 =A(\vartheta)^{-r}\prod_{j=1}^{m}\frac{Z_j(1)}{Z_j(\vartheta)},\qquad
 A(\vartheta)=\operatorname{Nm}(Q_\vartheta)^{e_1/2}
                  \prod_{1\le i<j\le m}Q_{ij}(\vartheta).
\]
By \statementref{Lemma}{lem:c-auxiliary-forms} there is also a fixed integer $e_2$ such that
\[
 |\gamma(\vartheta)|=\operatorname{Nm}(Q_\vartheta)^{e_2/2}
                   \prod_{0\le i,j<m}T_{ij}(\vartheta),
\]
Here $\operatorname{Nm}(Q_\vartheta)$ is the twist level norm. For $\vartheta_\iota$ the level norm is a unit at the prime below $\iota$, so its integer and half-integer powers have absolute value $1$ there. The corresponding factor can use multiplier $1$ and zero budgets. Hence the reciprocals of the two products have heights at most $m^2 t x_1$ each, and $|\gamma(\vartheta_\iota)|^{-2}$ has height at most $2m^2 t x_1$. The admissible scales give $2m^2tx_1\le b$. Specifically, $m\le 2\sqrt{x}$, $t\le e^8 x^5$, $x^{10^6}\le x_1$, and $x_1^{10^6}\le b$ imply $8e^8x^6x_1\le x_1^3\le b$. Combining the $m$ single-step ratios in the chain factorization with $A(\vartheta_\iota)^{-r}$ gives
\[
 \operatorname{ht}\left(\left(\frac{Z(1)}{Z(\vartheta_\iota)}\right)_\iota\right)
 \le r(b+L-H),\qquad
 \operatorname{ht}\bigl((|\gamma(\vartheta_\iota)|^{-2})_\iota\bigr)\le b.
\]

\emph{Control of the same untwisted determinant at the finite places.}
Let $\mathcal G_\vartheta$ be the Gram determinant of the images $\Theta_\vartheta w$ of the basis. Since $w$ is a basis of $W$, writing $A_w$ for the coordinate matrix of $w$ in an orthonormal basis gives $\mathcal G_\vartheta=|\det A_w|^2 Z(\vartheta)$. Every $\Theta_\vartheta$ is injective, so the determinants are nonzero.

Fix $\iota$ and set $\vartheta=\vartheta_\iota$. Write $\bar\iota(v)=\iota(\bar v)$ for the conjugate embedding. Let $u,u'$ be the correction matrices supplied by the local lattice index condition at $\iota$ and $\bar\iota$, respectively, so that $|\det u|_\iota,|\det u'|_{\bar\iota}\ge p^{-j_p}$. The index conditions at both places hold simultaneously for every twist with level norm coprime to $p$, so we may use the same $\vartheta$. Put $\gamma(\vartheta)I_{n'}$ in the lower block for the added basis vectors and call the resulting block matrices $v,v'$. After correction the left vectors in the Gram pairing are integral at $\bar\iota$ and the right vectors at $\iota$. By the integral pairing condition on the twisted target lattice, the $\iota$-absolute value of each entry is at most $1$, as is the determinant. Change of basis expresses that determinant as $\overline{\det v'}\,\mathcal G_\vartheta\,\det v$. Using the determinants of the two blocks and the index inequalities to eliminate $u,u'$, together with $\iota(|\gamma|^{2n'})=\iota(\gamma)^{n'}\bar\iota(\gamma)^{n'}$, gives
\[
 |\iota(|\gamma(\vartheta)|^{2n'}\mathcal G_\vartheta)|_p\le p^{2j_p}.
\]
Taking multiplier $1$ for this family gives height budget $2\delta$.

For every $\iota$ we have the identity
\[
 \mathcal G_1
 =\bigl(|\gamma(\vartheta)|^{2n'}\mathcal G_\vartheta\bigr)
  \bigl(|\gamma(\vartheta)|^{-2}\bigr)^{n'}\,\frac{Z(1)}{Z(\vartheta)} .
\]
By subadditivity of height, the constant family $\mathcal G_1$ has height at most $2\delta+n'b+r(b+L-H)$.

\emph{Incorporating the infinite places in the product formula.}
For any $\sigma\in\operatorname{Aut}(\mathbb C)$, apply Fischer's and Hadamard's inequalities in turn to the Gram matrix obtained by applying $\sigma$ to the coordinates of $w$. The covolume of the original block is controlled by $e^V$, and each diagonal entry of the added block is at most $\exp(2x_1^2b^2)$. This gives
\[
 \mathcal V_{V+2n'x_1^2b^2}(w).
\]
It remains to turn the bound for the Gram determinant of the conjugated coordinates into an estimate for $\sigma(\mathcal G_1)$. The coordinate matrix of the original pairing is rational. Put $\sigma'=\operatorname{conj}\circ\sigma\circ\operatorname{conj}$. Applying $\sigma$ to the pairing applies $\sigma'$ to the coordinates on the left and $\sigma$ to those on the right. The Cauchy--Schwarz inequality for the exterior-power inner product bounds the squared absolute value of this mixed Gram determinant by the product of the Gram determinants of the two individual families. The covolume bound above controls both factors, so $|\sigma(\mathcal G_1)|\le\exp(V+2n'x_1^2b^2)$.

Apply the consequence of the product formula proved above to $\mathcal G_1$ to obtain
\[
 0\le V+2\delta+n'(2x_1^2b^2+b)+r(b+L-H).
\]
Finally, $n'\le 4r/b^2$ together with $b\ge x_1^{10^6}$ and $x_1\ge 12$ gives $n'(2x_1^2b^2+b)\le 4r(2x_1^2+b^{-1})\le rb$. Also $a=xb$, $f\ge1$, and $\log b\ge1$ imply $b\le L$, hence $r(b+L-H)+rb\le r(3L-H)$. Rearranging yields $r(H-3L)\le V+2\delta$.
\end{proof}

\chapter{Single-Step Theta Lifts and Comparison Operators}
\label{chap:onelift}

\begin{chapterguide}
This chapter bounds the ratio of the Gram determinants of a single-step lift of good forms. Test forms for the main critical pairs give the norms for the trivial twist, and \statementref{Definition}{def:regular-twist-family} specifies the denominator bounds. \statementref{Lemma}{lem:c-regular-family} constructs such a family, and \statementref{Lemma}{lem:c-good-twists-volume} applies the single-step height bound to each step in that family. The comparison operator is constructed from twist-independent period lifts and their orthogonality to the false lift space. For related seesaw pairings and nonvanishing results, see Kudla~\cite{Kudla1984}, Li~\cite{Li1992}, and Gan--Qiu--Takeda~\cite{GQT2014}.
\end{chapterguide}

\section{Main critical pairs and test forms}
\label{sec:c-main-pairs}

Write
\[
 J_0=\sum_{\tau}s_\infty(\kappa_\tau),\qquad
 S_0=\sum_{\tau}s_{\rm fin}(\kappa_\tau,\tau),\qquad
 \mathcal D=J_0-S_0 ,
\]
By definition of $H$, we have $H=mk\mathcal D$.

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/AlgebraicPartSize.lean}{461}.}
\begin{lemma}[Norm of the trivially twisted lift for a main pair]
\label{lem:c-untwisted-main-pair}
\emitthmsource
For any main pair $P=(\nu,z)$ at step $j$, let $\phi_1$ be the normalized lift with trivial twist. Then the height of the constant family $\|\phi_1\|^2$ is at most $B_0-J_0$.
\end{lemma}
\begin{proof}
Choose a flat critical pair (\emph{flat pair}) $Q$ of the same rank, with negative weight $z$ at every archimedean place, and with lift of rank $2z$. Write $\psi_1$ for its normalized lift. With trivial twist, the integral algebraic part (\emph{integral algebraic part}) $I_Q$ equals $n_{\rm aut}d_Q^2\|\psi_1\|^2$, where $d_Q$ is the denominator factor for the flat pair. Since $I_Q$ is nonzero and integral at every finite place, the common multiplier $\lambda=I_Q/\|\phi_1\|^2$ gives zero budget at every finite place.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/AlgebraicPartSize.lean\#L469}{A flat pair of the same rank and a common multiplier}.}

For an automorphism $\sigma$ fixing the base field $K$, the equal-rank formula for conjugate norms gives the same constant $c_\sigma$ and yields
\[
 \log|\sigma(\|\psi_1\|^2)|=c_\sigma+e_Q,\qquad
 \log|\sigma(\|\phi_1\|^2)|=c_\sigma+e_P+
     \sum_\tau s_\infty(\kappa'_\tau),
\]
where $e_Q\le4f$ and $e_P\ge-4f$, and $\kappa'_\tau$ is the row length of the main pair. The weight condition for the main pair implies $\kappa'_\tau\ge\kappa_\tau$, and the derivative scale $s_\infty$ is nondecreasing on the range in use. Subtract the two formulas and combine with $\log(n_{\rm aut}d_Q^2)\le x^{33}$ to obtain
\[
 \log|\sigma(\lambda)|\le x^{33}+8f-J_0\le B_0-J_0 .
\]
Any automorphism of the complex numbers either fixes $K$ or fixes $K$ after composition with complex conjugation. This composition preserves absolute values, so we can use the same budget $B_0-J_0$ at every archimedean place. The common scale term $c_\sigma$ in the equal-rank norm formula cancels when the two types of critical pairs are compared.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/AlgebraicPartSize.lean\#L329}{Formula for conjugate norms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/AlgebraicPartSize.lean\#L483}{Subtracting the common equal-rank term}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{93}.}
\begin{lemma}[Twist averaging over the rank-one class group]
\label{lem:c-test-character-average}
\emitthmsource
Suppose $\Gamma$ contains the rational points of $\Ugrp(1)$ and $K$ is a compact open subgroup containing the principal level at the set $S$ of finite places. Suppose also that $H=\Gamma\backslash \Ugrp(1)(\mathbb A_f)/K$ is finite and every class has trivial stabilizer. For any function $s:\Ugrp(1)(\mathbb A_f)\to\mathbb C$ and any $\ell$-adic embedding $\iota$ there exist $z\in \Ugrp(1)(\mathbb A_f)$ and a character $\psi$ of weight zero with trivial tame part outside $S$ such that
\[
 \left|\iota\left(\frac1{|H|}\sum_{c\in H}\psi(c^\circ z)s(c^\circ z)\right)\right|_\ell
 \ge |\iota(s(1))|_\ell .
\]
where $c^\circ$ is the fixed representative of each class.
\end{lemma}
\begin{proof}
Since $\Ugrp(1)(\mathbb A_f)$ is abelian, $H$ is its finite quotient by $\Gamma K$. Pulling back a character of $H$ to the full adelic group makes it trivial on the rational points, at the archimedean places, and on the integral level associated with $S$. It is thus an admissible tame character of weight zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L74}{Principal level and pullback of class group characters}.}

Take $z$ to be the inverse of the representative of the identity class. Translation by $z$ sends that representative to $1$ and keeps every other representative in its nonidentity class. Average over the characters $\psi$ of $H$ and interchange the finite sums. Character orthogonality gives
\[
 \frac1{|H|}\sum_{c\in H}s(c^\circ z)
         \sum_{\psi\in\widehat H}\psi(c)=s(1).
\]
The class stabilizers are trivial, so the weights are those of an ordinary class sum. Apply $\iota$ to this identity. The ultrametric inequality in the $\ell$-adic field shows that at least one term has absolute value at least $|\iota(s(1))|_\ell$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{660}.}
\begin{lemma}[A common geometric mean for two flat blocks]
\label{lem:c-test-geometric-mean}
\emitthmsource
Let $X$ be the group of admissible weight-zero tame characters at the selected places. For each $\chi\in X$, choose flat critical pairs $q_1(\chi),q_3(\chi)$ of the two specified even ranks and let $A_i(\chi)$ be the nonzero untwisted integral algebraic part of $q_i(\chi)$. Then there exists $L\ne0$ satisfying
\[
 L^{|X|}=\prod_{\chi\in X} A_1(\chi)A_3(\chi),
 \qquad |\sigma(L)|\le e^{2x^{34}}\quad(\sigma\in\operatorname{Aut}(\mathbb C)).
\]
Moreover, given $\psi\in X$ and a $\ell$-adic embedding $\iota$, we can factor $\psi$ as $\psi=\psi_3\psi_1$ so that
\[
 |\iota(L)|_\ell\le|\iota(A_3(\psi_3)A_1(\psi_1))|_\ell.
\]
\end{lemma}
\begin{proof}
The right-hand side is nonzero, so taking a $|X|$-th root in $\mathbb C$ gives $L$. The integral algebraic part of each flat pair has absolute value at most $e^{x^{34}}$ under every $\sigma\in\operatorname{Aut}(\mathbb C)$. Multiply these bounds and take the $|X|$-th root to bound the absolute values of the conjugates of $L$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/AlgebraicPartSize.lean\#L138}{Integral algebraic parts and size bounds for flat critical pairs}.}

Fix $\psi\in X$. The map $\chi\mapsto\psi\chi^{-1}$ permutes $X$, so the product $\prod_{\chi\in X}A_3(\psi\chi^{-1})A_1(\chi)$ still equals $L^{|X|}$. Taking $\ell$-adic absolute values at $\iota$, some term is at least the geometric mean $|\iota(L)|_\ell$. Choose a maximizing $\chi$ as $\psi_1$ and set $\psi_3=\psi\chi^{-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L160}{Comparing the products of absolute values}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{557}.}
\begin{lemma}[Seesaw pairing for a four-block test form]
\label{lem:c-test-seesaw-factorization}
\emitthmsource
Let $P=(\nu,z)$ be a main pair at step $j$ and suppose the modulus norm of the twist $\vartheta$ is coprime to $\ell$. Partition the $2z$ indices of the main pair into four blocks of ranks $12,4,4,2z-20$ in order. The last three correspond to flat critical pairs $q_2,q_3,q_1$, with twists $\vartheta,1,1$ and integral algebraic parts $A_2,A_3,A_1$. Choose the character $\chi$ for the first block so that its product with those of the three flat blocks is the character of the higher-rank member of the twisted main pair. Take a residue point $a$ and Taylor monomial $X^\alpha$ for the first block. Suppose the degree at each archimedean place $\tau$ equals the main pair's row length $d_\tau$. Let $s_\chi(g)$ be the value at $(1,g)$ of the first-block kernel determined by the point indicator and $X^\alpha$. Write $h_1$ for the rank-one class number at the chosen level, $V$ for the rank-one vacuum's integral normalization constant, and $K_P(g)$ for the kernel form of the main pair. Then there is a test form $\Xi$ such that for each $g\in \Ugrp(1)(\mathbb A_f)$ we have
\[
 h_1^3 V^{2z-12}\langle\Xi,K_P(g)\rangle
  =\frac{\prod_\tau d_\tau!}{\prod_i\alpha_i!}\, A_1 A_3 A_2\,s_\chi(g),
\]
and $\Xi$ is integral at all places above $\ell$ and orthogonal to the specified false lifts in the kernel of the descent operator.
\end{lemma}
\begin{proof}
Choose the integral Weyl vector for $X^\alpha$. Its Fock polynomial is $\bigl(\prod_\tau d_\tau!/\prod_i\alpha_i!\bigr)X^\alpha$. The chosen first-block operator fixes it. Combine the first-block residue point $a$ with the residue columns of the three flat blocks to obtain the full residue column. This column defines an injection. Thus placing the vector at the four-block point $(1,h_2,h_3,h_1')$ and extending by the level action defines the point form $F(h_1',h_2,h_3)$. Injectivity ensures compatibility of the residue conditions on the support of the point form.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L327}{Injectivity of the test residue column}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L602}{Integral Weyl vector and point form}.}

Expand the main kernel at a point into its four blocks. The first block leaves only the point $a$ and the monomial $X^\alpha$, and the others give the Weyl coordinates of their respective flat kernels. The character product condition gives the product of determinant characters across blocks. Hence the pairing of the point form with $K_P(g)$ becomes
\[
 \frac{\prod_\tau d_\tau!}{\prod_i\alpha_i!}\,s_\chi(g)\,
 K_2(g;h_2)K_3(g;h_3)K_1(g;h_1'),
\]
where each kernel is evaluated in the Weyl coordinates of its block.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L349}{Blockwise pairing of the point form and kernel}.}

Take class sums over $h_1',h_3,h_2$ in order, using the normalized lift of the corresponding flat pair as the weight at each stage. The first sum gives a test form with integral point values and zero periods against the false lifts in the descent kernel. The next two sums form linear combinations with integral weights after clearing the stabilizer denominators, and thus preserve the integral lattice and the orthogonality. Coprimality of the twist modulus with $\ell$ ensures integrality of the weights for the twisted blocks.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L216}{Preservation of the integral submodule by the class sums}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L448}{Test conditions after the first class sum}.}

Apply the same three class sums to the pairing formula. The seesaw scalar formula for each flat pair replaces the contribution of the rank-$d$ block by $A_i/(h_1V^d)$. The ranks $2z-20,4,4$ sum to $2z-12$, so the three divisors have product $h_1^3V^{2z-12}$. Extract the common first-block coefficient to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L246}{Seesaw scalars of the flat blocks}.}
\end{proof}

\section{Finite-place pairings and Hecke value ratios}
\label{sec:c-hecke-ratios}

\statementref{Lemma}{lem:c-derivative-sharpness} of \chapref{chap:derivatives} lets us choose a nonzero coefficient at a given finite place. We then use it in the pairing with a test form to control the inverse Hecke value ratios for the main critical pairs and the single-step lift.

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{691}.}
\begin{lemma}[Finite-place pairing of the test form with the main-pair lift]
\label{lem:c-test-pairing-lower}
\emitthmsource
Let $P=(\nu,z)$ be a main pair at step $j$ and $q_2$ a flat critical pair of rank $4$. There is a nonzero number $c_0$, independent of the finite place and the twist, satisfying
\[
 |\sigma(c_0)|\le \exp(fmb/k+3x^{34}) \qquad(\sigma\in\operatorname{Aut}(\mathbb C)).
\]
For each $\ell$-adic embedding $\iota$ and twist $\vartheta$ whose modulus norm is coprime to $\ell$, let $\phi_\vartheta$ be the normalized twisted lift of the main pair, let $\rho_2=\operatorname{ratio}_{q_2}(\vartheta)$, and let $\mu_\ell$ be the sum of the local prime sums over the archimedean places from the derivative divisibility bound. Then there is a test form $\Xi$ such that
\[
 |\iota(\langle\Xi,\phi_\vartheta\rangle)|_\ell
 \ge |\iota(c_0\rho_2)|_\ell\,\ell^{-\mu_\ell}.
\]
\end{lemma}
\begin{proof}
For each weight-zero tame character $\chi$, choose flat critical pairs $q_1(\chi),q_3(\chi)$ of ranks $2z-20$ and $4$ with the required residue labels on their characters. Use \statementref{Lemma}{lem:c-test-geometric-mean} to choose the common $L$. Write $A_2^0$ for the untwisted integral algebraic part of $q_2$. The row length for the main pair satisfies $\kappa_\tau\le d_\tau\le\kappa_\tau+x^{42}$, so \statementref{Lemma}{lem:c-derivative-sharpness} gives a nonzero number $u$ independent of the prime place and twist, satisfying $|\sigma(u)|\le e^{fmb/k}$. At any admissible prime place and twist it also selects a first-block residue point $a$ and monomial $\alpha$. Let $s$ be the first-block kernel function for this point and monomial. Take its character $\chi_0$ to be the quotient of the higher-rank character of the main pair by the higher-rank character after twisting by $q_2$. At the identity adelic point the character takes value $1$, so Taylor expansion gives
\[
 [X^\alpha]\mathcal J(D_a)=J\,s(1)/\prod_i\alpha_i!,
 \qquad J=(\pi_M s_{\rm jet})^{\sum_\tau d_\tau},
\]
where $s_{\rm jet}$ is the Taylor expansion's integral normalization factor and $D_a$ is the indicator datum at the residue point $a$. The finite-place lower bound in the lemma can therefore be written as
\[
 \ell^{-\mu_\ell}\le |\iota(c\,s(1))|_\ell,\qquad
 c=V^{12}u^{-1}
       \frac{\prod_\tau d_\tau!}{\prod_i\alpha_i!}\,J.
\]
Put $c_0=uA_2^0 L$. The conjugate absolute value bounds on the three factors give the required $\exp(fmb/k+3x^{34})$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L732}{Common derivative scaling and the choice of flat blocks}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Sharpness/BoundAttained.lean\#L381}{Finite-place lower bound for a nonzero derivative coefficient}.}

Apply \statementref{Lemma}{lem:c-test-character-average} to $s$ and choose the translation $z_0$ and tame character $\psi$. Write $A$ for the resulting normalized twisted class average. Then $|\iota(A)|_\ell\ge|\iota(s(1))|_\ell$. \statementref{Lemma}{lem:c-test-geometric-mean} factors $\psi$ as $\psi=\psi_3\psi_1$ with $W=A_3(\psi_3)A_1(\psi_1)$ satisfying $|\iota(W)|_\ell\ge|\iota(L)|_\ell$. Choose $\chi_0/\psi$ as the first-block character. Its kernel is then $\psi(g)s(g)$ and its product with the last three block characters is the main-pair character. \statementref{Lemma}{lem:c-test-seesaw-factorization} constructs the desired test form $\Xi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L645}{Transformation of the kernel under a change of character}.}

Write $T=\prod_\tau d_\tau!/\prod_i\alpha_i!$ and let $A_2^\vartheta$ be the integral algebraic part of the second block after twisting. Take the class sum over $g z_0$ of the four-block pairing formula. Translation invariance of the lift of the constant function by the main kernel gives
\[
 \left\langle\Xi,\sum_{c'\in H}K_P(c'^\circ z_0)\right\rangle
 =\frac{T\,W A_2^\vartheta A}{h_1^2V^{2z-12}}.
\]
The normalized lift of the main pair is this kernel class sum multiplied by $V^{2z}J$. Since $A_2^\vartheta=A_2^0\rho_2$, we have
\[
 \frac{h_1^2\langle\Xi,\phi_\vartheta\rangle}{\rho_2}
 =V^{12}JTWA_2^0 A=u A_2^0 W\,c A .
\]
By $|\iota(h_1)|_\ell\le1$ the right-hand side has absolute value at most $|\iota(\langle\Xi,\phi_\vartheta\rangle/\rho_2)|_\ell$. Combining $|\iota(W)|_\ell\ge|\iota(L)|_\ell$ and $|\iota(A)|_\ell\ge|\iota(s(1))|_\ell$ with the lower bound for the derivative value gives a lower bound $|\iota(c_0)|_\ell\ell^{-\mu_\ell}$ for the same absolute value. Combine the bounds and multiply back by $|\iota(\rho_2)|_\ell$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L790}{Exact scalar for the class sum and two absolute value comparisons}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{851}.}
\begin{lemma}[Inverse Hecke value ratio for a main pair]
\label{lem:c-main-pair-height}
\emitthmsource
Let $(\vartheta_\iota)_\iota$ be a regular $m$-tuple family of twists, and let $P=(\nu,z)$ be a main pair at step $j$. Then the family
\[
 \left(\operatorname{ratio}_{P}(\vartheta_\iota^j)^{-1}\right)_\iota
\]
has height at most $6B_0-\mathcal D$. Here $\operatorname{ratio}_{P}$ is the ratio of the absolute values of the twisted and untwisted critical $L$-values, each with Euler factors omitted as prescribed by its own level.
\end{lemma}
\begin{proof}
Choose a flat critical pair of rank $4$ with finite tame part $\chi_M$. The pair is ramified because $\chi_M$ is nontrivial at a selected place. Let $\rho_\iota$ be its positive real Hecke value ratio under $\vartheta_\iota^j$, let $\phi_\iota$ be the normalized lift for the same twist of the main pair, and retain $\phi_1$ for the trivially twisted lift.

\statementref{Lemma}{lem:c-test-pairing-lower} gives a nonzero number $c_0$ independent of $\iota$, with all conjugates of absolute value at most $\exp(fmb/k+3x^{34})\le e^{B_0}$. Keep the notation $\mu_p$ for the local prime sum. At $\iota$ choose a test form $\Xi$ such that $|\iota\langle\Xi,\phi_\iota\rangle|_p\ge |\iota(c_0\rho_\iota)|_p p^{-\mu_p}$. For the same twist choose a test form $\Xi'$ at the conjugate place $\bar\iota$. Conjugate the second formula and use $\overline{\rho_\iota}=\rho_\iota$, then multiply the two to obtain
\[
 |\iota M_\iota|_p\ge
 |\iota(c_0\bar c_0\rho_\iota^2)|_p p^{-2\mu_p},
 \qquad M_\iota=\langle\Xi,\phi_\iota\rangle
                        \langle\phi_\iota,\Xi'\rangle .
\]
In particular, $M_\iota\ne0$, and both test forms are integral and orthogonal to the corresponding false lifts.

Let $\pi_\iota$ be orthogonal projection onto the line $\mathbb C\phi_\iota$. The projection formula gives $\langle\pi_\iota\Xi,\pi_\iota\Xi'\rangle=M_\iota/\|\phi_\iota\|^2$. The algebraic-part formula for the main pair thus expresses the reciprocal Hecke value ratio as
\[
 (\operatorname{Nm} Q_{\vartheta_\iota})^{2z-1}
 \underbrace{\|\phi_1\|^2}_{\text{Norm for the trivial twist}}\,
 \langle\pi_\iota\Xi,\pi_\iota\Xi'\rangle\,
 \rho_\iota^{-2}\,\frac{\rho_\iota^2}{M_\iota}.
\]
The initial level norm factor is a $p$-adic unit. For the next four factors, \statementref{Lemma}{lem:c-untwisted-main-pair} gives the first height budget $B_0-J_0$. The line-projection bound of \statementref{Lemma}{lem:c-local-twist}, as required in \statementref{Definition}{def:regular-twist-family}, gives the second budget $B_0$. The inverse ratio bound for a ramified pair gives the third budget $2x_1$. Use $c_0\bar c_0$ as a common multiplier for the fourth factor, with archimedean budget $2B_0$ and finite-place loss controlled by $2\mu_p\log p$. The derivative divisibility count gives $2\sum_{p\in T}\mu_p\log p\le S_0$ for every finite set $T$ of primes. Thus the fourth budget is $2B_0+S_0$. Add the four and use $x_1\le B_0$ and $\mathcal D=J_0-S_0$ to obtain\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L879}{Test forms at two places and four height budgets}.}
\[
 (B_0-J_0)+B_0+2x_1+(2B_0+S_0)
 \le6B_0-\mathcal D .
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/HeckeValues/TwistedValueHeights.lean}{1057}.}
\begin{lemma}[Height of the inverse ratio for the single-step Hecke value product]
\label{lem:c-hecke-product-height}
\emitthmsource
Let $(\vartheta_\iota)_\iota$ be a regular family. For the three critical pairs $(\nu_i,z_i)$ at step $j$, write $s_i\in\{1,-1\}$ for their twist signs and let $S_\vartheta$ be the union of the selected finite places and those in the twist modulus. Let $\mathrm{Nm}(w)$ be the norm of $w$ and define
\[
 \mathcal E_j(\vartheta)=\prod_i
 \left(\prod_{w\in S_\vartheta}\operatorname{Nm}(w)^{z_i^2}
       \prod_{z=1}^{z_i}|L^{S_\vartheta}(z,(\nu_i\vartheta^{s_i})^{-1})|^2\right),
 \qquad \rho_\vartheta=\frac{\mathcal E_j(\vartheta)}{\mathcal E_j(1)}.
\]
Then the family $(\rho_{\vartheta_\iota^j}^{-1})_\iota$ has height at most
\[
 10mx_1+k(6B_0-\mathcal D).
\]
\end{lemma}
\begin{proof}
Expand the Hecke value product using the three critical pairs in the single-step exchange. For critical pair $i$, let $z_i$ be its critical upper bound and $s_i\in\{1,-1\}$ its twist sign. Its factors correspond to $1\le z\le z_i$. In the twisted-to-untwisted ratio, the common level factors cancel, leaving a fixed integer power of the twisted level norm times the product of all squared ratios of absolute values of critical values. The three critical upper bounds are $7(m/2)+k/2$, $m$, and $m/2$. For the first critical pair, the $k/2$ terms corresponding to $7(m/2)<z\le7(m/2)+k/2$ are all main pairs, since $k$ is even. The three other ranges contain $7(m/2)+m+m/2=5m$ terms altogether, all ramified pairs, since $m$ is even and the tame part $\chi_M^{\pm j}$ at step $j$ is nontrivial at a selected place.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/TwistedValueHeights.lean\#L969}{Classification of the critical factors and factorization of the product}.}

Take reciprocals and substitute $\vartheta_\iota^j$ at each $\iota$. Coprimality of $\operatorname{Nm}Q_{\vartheta_\iota}$ and $p$ gives finite-place absolute value $1$ for the level norm power. \statementref{Lemma}{lem:c-main-pair-height} bounds each main pair's inverse ratio by budget $6B_0-\mathcal D$, and regularity bounds each ramified pair's contribution by budget $x_1$. Squaring each factor doubles its budget, so the total budget is
\[
 2\bigl((k/2)(6B_0-\mathcal D)+5mx_1\bigr)
 =k(6B_0-\mathcal D)+10mx_1 .
\]
\end{proof}

\section{Gluing maps and three kernel exchanges}
\label{sec:c-gluing}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{704}.}
\begin{lemma}[Pointwise values of an individual product form in gluing]
\label{lem:c-gluing-product-value}
\emitthmsource
Fix admissible data and step $j$ and decompose $V_j=V''\oplus V^\circ$ for the trivial twist. Let $i$ be a gluing choice (\emph{gluing choice}) and choose a representative $h^\circ_c$ of a principal congruence class $c$ for $V^\circ$. Take a finite point $h$ of $V''$ and let $h_i$ be the glued lattice basis matrix corresponding to $i$. Let $F_{i,c,h}$ be the form supported on the double coset of $(h,h^\circ_c)h_i$, generated by the Cartan product (\emph{Cartan product}) of the first factor $\phi_i''(h)$ and tuple component $\zeta_{i,c}$. Let $n_{\rm aut}$ be a common multiple of the stabilizer orders, let $A=fmb(\log b)^2$, and let $\|\zeta\|_\sigma^2=\sum_{i,c}\|\sigma(\zeta_{i,c})\|_{\rm W}^2$, with $\|\cdot\|_{\rm W}$ denoting the Weyl norm. Then for every finite adelic point $g$ and every $\sigma\in\operatorname{Aut}(\mathbb C)$ we have
\[
 \bigl\|\sigma(F_{i,c,h}(g))\bigr\|_{\rm W}^2
 \le n_{\rm aut}^2 e^A\|\zeta\|_\sigma^2.
\]
\end{lemma}

\begin{proof}
Put $u=(h,h^\circ_c)h_i$. Let $v$ be the Cartan product of $\phi_i''(h)$ and $\zeta_{i,c}$, and let $\Gamma$ be the rational unitary group of $V_j$, with finite level $K_j$ and level character $\chi$ for the trivial twist. If $g$ lies in the specified double coset, the $\gamma\in\Gamma$ satisfying $u^{-1}\gamma g\in K_j$ form one left orbit of $\Gamma\cap u K_j u^{-1}$, with $|\Gamma\cap uK_j u^{-1}|$ elements. The supported form at $g$ is then the sum of the corresponding $\chi(u^{-1}\gamma g)\,\rho(\gamma^{-1})v$, with $\rho$ the Weyl representation. Its value is zero outside the double coset. Since $\chi$ takes root-of-unity values and the rational unitary action preserves the Weyl norm under each complex automorphism $\sigma\in\operatorname{Aut}(\mathbb C)$, the termwise triangle inequality gives
\[
 \|\sigma(F_{i,c,h}(g))\|_{\rm W}
 \le |\Gamma\cap uK_j u^{-1}|\,\|\sigma(v)\|_{\rm W}
 \le n_{\rm aut}\,\|\sigma(v)\|_{\rm W}.
\]
The last step uses that $K_j$ is a subgroup of the standard integral level and $\operatorname{rk}(V_j)\le2n_m$, so the stabilizer order divides the chosen $n_{\rm aut}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/PAdicGauge.lean\#L280}{Norm of a form supported on one double coset}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftChains.lean\#L548}{Divisibility of the stabilizer order}.}

In this decomposition each Young diagram meets the column height bound for its block. The Cartan product commutes with $\sigma$, and its Weyl norm is the tensor product norm of the two factors. More precisely, the mixed Cartan embedding is isometric in the Weyl metric and sends the product to the pure tensor of the two factors in the enlarged alphabets. The alphabet coordinate embeddings are isometric as well, so
\[
 \|\sigma(v)\|_{\rm W}^2
 =\|\sigma(\phi_i''(h))\|_{\rm W}^2
  \,\|\sigma(\zeta_{i,c})\|_{\rm W}^2.
\]
For the trivial twist, the squared norm of the uniformly normalized first factor is at most $e^A$, and that of the other factor is a nonnegative term of $\|\zeta\|_\sigma^2$. Multiply the two bounds to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L136}{Column height bounds for the two weights}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GLn/Dual.lean\#L781}{Cartan product and field embeddings}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GLn/Dual.lean\#L911}{Weyl norm of the Cartan product}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/FirstFactors.lean\#L657}{Uniform normalization of the first factor}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{644}.}
\begin{lemma}[Denominator and class number budgets for gluing]
\label{lem:c-gluing-norm-budget}
\emitthmsource
Fix admissible data and the trivial twist at step $j$. Let $\lambda$ be the exponent used to clear denominators by $M^\lambda$ before gluing, $J$ the number of pairs of gluing choices and principal congruence classes for $V^\circ$, and $n_{\rm aut}$ a common multiple of the stabilizer orders. Let $A=fmb(\log b)^2$. Then
\[
 M^{2\lambda} e^b (J e^b n_{\rm aut})^2\le e^A.
\]
\end{lemma}

\begin{proof}
Write $b_0=xb/x_1$, $\Delta=2r_0^8$, $s_+=r_0+9m+1$, and $s_\flat=6m+1$. The last three denote the weight difference, rank of $V''$, and rank of the auxiliary unitary space used to select rows. The Weyl weights give at most $b+b_0+(m+1)\Delta$ counted columns of positive weight at each archimedean place and at most $\Delta$ columns of negative weight at each height, with $\operatorname{rk}(V^\circ)\le t=5r_0$. For the denominator exponent each positive column can contribute at most $3m$ powers of $M$, the number of divided directions. For the negative weight one counts up to $t$ directions per column, giving\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluedForms.lean\#L450}{Exponent for clearing denominators}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/LineCoordinates.lean\#L396}{Number of columns of positive weight}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L574}{Number of columns of negative weight and ranks}.}
\[
 \lambda\le f\bigl(3m[b+b_0+(m+1)\Delta]+t^2\Delta\bigr).
\]

Let $\varpi$ generate the chosen level ideal. Then $M=\varpi\overline\varpi$, so $(M^2)\subseteq(\varpi^2)$. By $[E:\mathbb Q]=2f$ we have $|\mathcal O_E/(\varpi^2)|\le M^{4f}$. Each gluing choice consists of a $3m\times s_+$ matrix over this residue ring, a principal congruence class of the auxiliary unitary space, and at most $\Delta/2$ row selection lists at each archimedean place, each choosing $2m$ ordered indices from $s_\flat$ rows. The other component of the pair is a principal congruence class of $V^\circ$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ExchangeData.lean\#L191}{Row selections and auxiliary classes}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ExchangeData.lean\#L294}{Gluing choices}.}

The unitary spaces above have rank at most $2n_m$, and their principal congruence levels contain the principal congruence level modulo the rational integer $M^2$. Thus each class number is at most $\exp(x^{29}(1+2\log M))$. The same bound holds throughout this rank range for any finite level containing the principal congruence level modulo $\varpi^2$. Combining $M\le b^{22}$, $b\ge x^{10^{12}}$, $x\ge2$, and $\ell=\log b\le\sqrt b$ gives
\[
 x^{29}(1+2\log M)
 \le 45x^{29}\sqrt b\le b,
\]
where we used $45x^{29}\le x^{35}\le \sqrt b$. Consequently\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Size/Estimates.lean\#L248}{Class number bound for standard definite unitary groups}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L629}{Class number modulo $\varpi^2$}.}
\[
 J\le M^{4f(3m)s_+}e^{2b}s_\flat^{\,f(\Delta/2)(2m)} .
\]

For the numerical budget, admissibility of the scales gives $b_0\le b$, $\ell\ge10^6$, $m\le2x$, and $r_0\le3x^5$. It follows that $s_+\le22x^5$ and $s_\flat\le13x$, and also
\[
 (m+1)\Delta\le x^{57},\qquad
 t^2\Delta\le x^{72},\qquad
 \Delta s_\flat\le x^{59}.
\]
The three right-hand sides follow by increasing $3\cdot2\cdot3^8$, $15^2\cdot2\cdot3^8$, and $13\cdot2\cdot3^8$ respectively to $x^{16}$, $x^{22}$, and $x^{18}$. Each term is at most $b$, so $\lambda\le10fmb$. The logarithm of the matrix count satisfies $4f(3m)s_+\log M\le 5808fm x^5\ell\le fmb$ since $5808x^5\le x^{18}\le\sqrt b$. The logarithm of the count of row lists is at most $fm\Delta\log s_\flat\le fmb$. Thus if $J>0$ then $\log J\le2b+2fmb\le4fmb$. Also $\log n_{\rm aut}\le x^{32}\le b$, so taking the logarithm of the left-hand side of the desired inequality gives
\[
 2\lambda\log M+b+2(\log J+b+\log n_{\rm aut})
 \le (440\ell+13)fmb
 \le A .
\]
When $J=0$ the original left-hand side is zero, which also gives the bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L102}{Scales and ranks of the admissible data}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/Magnitudes.lean\#L508}{Size of the principal level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftChains.lean\#L603}{Logarithmic bound for the common multiple of stabilizer orders}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{751}.}
\begin{lemma}[Norm of the gluing map for the trivial twist]
\label{lem:c-gluing-norm}
\emitthmsource
Fix admissible data and step $j$. Let $G_1$ be the gluing map from tuples of forms on $V^\circ$ to forms on $V_j$ for the trivial twist, and let $A=fmb(\log b)^2$. For every tuple $\zeta$ and every $\sigma\in\operatorname{Aut}(\mathbb C)$ we have
\[
  \|G_1\zeta\|_\sigma^2\le e^{2A}\|\zeta\|_\sigma^2,
\]
Here the squared norm of a tuple is the sum of the squared Weyl norms of its conjugate components. The squared target norm sums the squared Weyl norms of the point values, weighted by the reciprocals of the double coset stabilizer orders.
\end{lemma}

\begin{proof}
Let $J$ be the number of tuple components, $\lambda$ the denominator exponent, and $n_{\rm aut}$ the common multiple of the stabilizer orders. For each gluing choice $i$ let $\mathcal H_i$ be a set of double coset representatives for $V''$ at its finite level $K_i$. For a principal congruence class $c$ of $V^\circ$ let $F_{i,c,h}$ be the product form of \statementref{Lemma}{lem:c-gluing-product-value} and define
\[
 v(g)=\sum_{i,c}\sum_{h\in\mathcal H_i}F_{i,c,h}(g),
 \qquad
 (G_1\zeta)(g)=M^\lambda v(g).
\]
The double coset stabilizer of every $K_i$ is trivial, so the inner class sum is an ordinary sum with no stabilizer denominators.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L199}{Trivial stabilizers at the gluing level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L350}{Definition of the gluing map}.}

Let $K_j$ be the finite level of the trivial twist on $V_j$ and $\mathcal H$ its double coset representatives. Since each $K_i$ and $K_j$ contains the principal congruence level modulo $\varpi^2$ in its respective space, and the ranks are at most $2n_m$, the class number bound in the proof of \statementref{Lemma}{lem:c-gluing-norm-budget} gives $|\mathcal H_i|\le e^b$ and $|\mathcal H|\le e^b$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L638}{Principal congruence level contained in the first-factor level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L744}{Principal congruence level contained in the target level}.}

Fix $g$. The pointwise estimate bounds the Weyl norm of each $\sigma(F_{i,c,h}(g))$ by $n_{\rm aut} e^{A/2}\|\zeta\|_\sigma$, where $\|\zeta\|_\sigma$ is the nonnegative square root of the squared norm of the tuple. The triangle inequality gives
\[
 \|\sigma(v(g))\|_{\rm W}
 \le J e^b n_{\rm aut} e^{A/2}\|\zeta\|_\sigma .
\]
Since $M$ is a positive integer, $\sigma(M^\lambda)=M^\lambda$. The weights in the target norm are reciprocals of positive integers and hence at most $1$. Squaring term by term and summing gives
\[
 \|G_1\zeta\|_\sigma^2
 \le M^{2\lambda}e^b(J e^b n_{\rm aut})^2 e^A\|\zeta\|_\sigma^2
 \le e^{2A}\|\zeta\|_\sigma^2,
\]
where the last step applies \statementref{Lemma}{lem:c-gluing-norm-budget}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/PAdicGauge.lean\#L666}{Class sum for the target norm}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{548}.}
\begin{lemma}[Finite-place integrality of the gluing map]
\label{lem:c-gluing-integrality}
\emitthmsource
Fix step $j$ and twist $\vartheta$, and let $Q_\vartheta$ be the twisting part of its finite modulus. Suppose the prime $p$ is coprime to $\operatorname N Q_\vartheta$ and $\iota\colon\mathbb C\hookrightarrow\mathbb C_p$ is a $p$-adic place. If a tuple $\zeta$ of forms on $V^\circ$ is integral at $\iota$, then $G_\vartheta\zeta$ is integral at $\iota$. Integrality of the tuple means the contravariant Weyl gauge of each conjugate component at the conjugate place is at most $1$.
\end{lemma}

\begin{proof}
Retain $\lambda$ for the exponent that clears the gluing denominators. The selected principal level ideal is $(\varpi)$ and $M=\varpi\overline\varpi\in(\varpi)$. Fix the gluing choice $i$, small- and large-block class representatives $h^\circ_c$ and $h$, and corresponding glued basis matrix $h_i$. Let $v$ be the Cartan product of the first factor $\phi_{\vartheta,i}''(h)$ and $\zeta_{i,c}$, and put $u=(h,h^\circ_c)h_i$. The local bound for the glued lattice gives
\[
 \operatorname{gauge}_{\iota,u}(v)\le
  |M|_p^{-\lambda}
  \operatorname{gauge}_{\iota,h}(\phi_{\vartheta,i}''(h))
  \operatorname{gauge}_{\bar\iota,h^\circ_c}(\overline{\zeta_{i,c}}).
\]
The second block acts by inverse transpose, so the right-hand side uses the conjugate prime place and conjugate vector. For the denominator bound, only the divided directions contribute $M$ for the large block. All directions can contribute for the small block. This columnwise bound is exactly the definition of $\lambda$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluedForms.lean\#L450}{Denominator exponent}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluedForms.lean\#L573}{Local gauge bound for the Cartan product}.}

If $p$ is coprime to the twist modulus norm, the first factor is integral at $\iota$. The second factor is integral by the tuple hypothesis. Thus the right-hand side is at most $|M|_p^{-\lambda}$. Extending $v$ to a form supported on the double coset of $u$ uses left translation by rational points, right translation by the finite integral level, and multiplication by level character values. The translations preserve the gauges at the relevant points, and multiplication by the root-of-unity values does not increase them. The ultrametric inequality bounds the gauge of the supported form by $|M|_p^{-\lambda}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L329}{Integrality of the first factor}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/PAdicGauge.lean\#L252}{Local gauge of the supported form}.}

The double coset stabilizers at the first-factor level are trivial, so all inner class sum weights are $1$. Multiplying each term by $M^\lambda$ multiplies its gauge by $|M|_p^\lambda$, clearing the denominator in the bound. Each term is therefore integral at each target point. By the ultrametric inequality $G_\vartheta\zeta$ is integral at $\iota$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L552}{Integrality of the gluing map}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ThreeExchanges.lean}{741}.}
\begin{lemma}[Uniform normalization of the three kernel exchanges]
\label{lem:c-third-exchange}
\emitthmsource
Fix step $j$. Let $\mathcal T_{\vartheta,i}(g)$ be the double class sum on the left of the third exchange and $F_i(g)$ the carrier period, with gluing choice $i$, $g\in \Ugrp(W_j)(\mathbb A)$, and $F_i$ independent of the twist. Let $\mathcal E_j(\vartheta)$ be the Hecke value product for the three exchanges. Then there are a constant $C$ independent of the twist and a scalar $c_\vartheta$ for each twist $\vartheta$ such that
\[
 |c_\vartheta|^2=\frac{C}{\mathcal E_j(\vartheta)},
 \qquad
 c_\vartheta\mathcal T_{\vartheta,i}(g)=F_i(g)
 \quad\text{for all }i,g .
\]
\end{lemma}

\begin{proof}
Let $S$ be the carrier space of signature difference $(2m,m)$ and $I_{3m}$ the standard positive definite space of rank $3m$, and write
\[
 W'=W_j\oplus(E^j)^-\oplus E^{3m-j}\oplus W^\flat ,
 \qquad \operatorname{rk}W^\flat=6m+1 .
\]
The third exchange takes place among $I_{3m}\oplus W'$, $V''$, and $S$. Let $\alpha=\chi_M^j\vartheta$ be the weight-zero character, $\gamma_j$ the twist-independent carrier character, and $\upsilon$ the splitting character on the rank-one unitary group. The source and target characters are $\alpha\gamma_j$ and $\nu''_\vartheta$, satisfying $\alpha\gamma_j=\nu''_\vartheta\upsilon^m$. The tame part of the source character is given by $\alpha$ with modulus $\mathfrak m_\vartheta=(\varpi^2)Q_\vartheta$. Its weight at $\tau$ is $m-d_\tau$, where $d_\tau$ is the number of positive-block determinants in the exchange polynomial. This is the weight required by the exchange formula. The corresponding rank condition is
\[
 \operatorname{rk}V''=3m+2z_*,
 \qquad z_*=7(m/2)+k/2,
 \qquad 2m+2\le\operatorname{rk}(I_{3m}\oplus W').
\]
The exchange formula therefore gives a scalar $c_3(\vartheta)$ of squared modulus $C_3/L_*(\vartheta)$, where $L_*(\vartheta)$ is the normalized Hecke product for character $(\alpha\gamma_j)^{-1}\upsilon^{3m+z_*}$ and endpoint $z_*$. Let $S_\vartheta$ be the union of the selected and twisting places. For character $\nu$ and endpoint $z_0$, the normalized product is $\prod_{w\in S_\vartheta}(\mathrm Nw)^{z_0^2}\prod_{1\le z\le z_0}|L^{S_\vartheta}(z,\nu)|^2$, where the partial $L$-values omit the Euler factors at $S_\vartheta$ and the conjugate places.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L650}{Character relation for the third exchange}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L664}{Archimedean weight and tame part}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Exchange/ExplicitMatching.lean\#L788}{Exchange formula with a Hecke factor}.}

For the matrix $\Lambda_i$ attached to gluing choice $i$, let $\psi_i$ be the additive trace character it defines. Put $\mathcal R=\mathcal O_E/(\varpi^2)$ and take the invariant datum
\[
 \Psi_i^{\rm inv}(X)
   =\sum_{v\in\mathrm{GL}_{3m}(\mathcal R)}
       \psi_i(X_0v) ,
\]
Here $X_0$ denotes reduction of the matrix from modulus $\mathfrak m_\vartheta$ to modulus $\varpi^2$. Right multiplication by an invertible matrix permutes the summation index $v$, so the datum is right invariant. Let $\chi$ be the residue character induced by $\alpha$ modulo $\mathfrak m_\vartheta$. For the matrix $(X',X'')$ on the left of the third exchange, use datum $\chi(\det X'')\Psi_i^{\rm inv}((X'')^{-1}X')$, with value zero when $X''$ is singular. The matching datum on the right takes value $\chi(\det Y')\Psi_i^{\rm inv}(Y'')$ on the block column $(Y';Y'')$. When $Y'$ is invertible, the right factor $-(Y')^{-1}$ is absorbed by right invariance of $\Psi_i^{\rm inv}$. This verifies the matching formula.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L607}{Trace datum invariance}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/OneExchange.lean\#L192}{Matching block matrix data}.}

The matching polynomial for gluing choice $i$ uses only the variables of $W'$. It is a product of two factors, the product of minors from $W_j$ and the padding rows and columns, and the product of determinants on $W^\flat$ with rows chosen by $i$. The kernel on the right thus factors by $I_{3m}\oplus W'$. For a fixed $I_{3m}$-class representative $h'$, the exchange formula expresses the class sum over $V''$ multiplied by $c_3(\vartheta)$ as
\[
 \int_{[\Ugrp(S)]}
  K_{S,I_{3m}}^{\vartheta}(x,h')\,
  K_{S,W'}^{\rm inv}(x,g_i)\,dx ,
\]
Here $g_i=(g,1,1,h_i^\flat)$. The first kernel has character $(\upsilon^m,\alpha)$, datum $\chi\circ\det$, and polynomial $1$. The second has character $(\upsilon^m,\gamma_j)$, datum $\Psi_i^{\rm inv}$, and the polynomial given by the two factors above.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L686}{Block factorization of the matching polynomial}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/OneExchange.lean\#L268}{Factoring the kernel and interchanging class sums}.}

Write $A_\vartheta(h')$ for the large-block coefficient of the double class sum. The first two exchanges give a scalar $c_{12}(\vartheta)$ satisfying
\[
 c_{12}(\vartheta)\sum_{h'}^{\rm cl} A_\vartheta(h')
 K_{S,I_{3m}}^{\vartheta}(x,h')=\phi^\circ(x),
\]
where $|c_{12}(\vartheta)|^2=C_{12}/(L_+(\vartheta)L_-(\vartheta))$, with factors for character $\alpha^{-1}\upsilon^m$ at endpoint $m$ and character $\alpha\upsilon^{m/2}$ at endpoint $m/2$. The class sums are finite and the exchange integrals converge absolutely. Combining the first two exchanges with the third gives
\[
 c_3(\vartheta)c_{12}(\vartheta)\mathcal T_{\vartheta,i}(g)
 =\int_{[\Ugrp(S)]}\phi^\circ(x)K_{S,W'}^{\rm inv}(x,g_i)\,dx.
\]
Expand $\Psi_i^{\rm inv}$. The carrier is invariant under the integral level. Right translation and invariance of the quotient measure give integral $F_i(g)$ for each translated term. Let $B=|\mathrm{GL}_{3m}(\mathcal R)|$. Then the integral is exactly $BF_i(g)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L284}{Carrier identity from the first two exchanges}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L722}{Carrier integral for the invariant trace datum}.}

Finally, put $\nu_+=(\upsilon^{m})^{-1}\chi_M^j$ and $\nu_-=(\upsilon^{m/2})^{-1}\chi_M^{-j}$ and write $\nu_* =\mu_j^0\upsilon^{j+\lfloor(t-11m-1)/2\rfloor}$ for the third pair's character, where $\mu_j^0$ is the single-step character for the trivial twist. Substitution shows that the three characters are $(\nu_+\vartheta)^{-1}$, $(\nu_-\vartheta^{-1})^{-1}$, and $(\nu_*\vartheta)^{-1}$, respectively, so $L_+L_-L_*=\mathcal E_j(\vartheta)$. The Euler factors are omitted at the same sets of places and the powers of the place norms agree. Set $c_\vartheta=c_3(\vartheta)c_{12}(\vartheta)/B$ and $C=C_3C_{12}/B^2$ for the two formulas.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L528}{Character comparison for the three exchanges}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L181}{Product of the three Hecke value factors}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{1045}.}
\begin{lemma}[The twist-independent period lift]
\label{lem:c-period-adjoint}
\emitthmsource
Fix step $j$. Let $u_\vartheta$ be the single-step lift of good forms and $G_\vartheta$ the gluing map. Let $\Xi_{\vartheta,i}$ be the first-block theta pairing for gluing choice $i$ and $F_i$ the corresponding carrier period function. Choose the scalar $c_\vartheta$ from the three kernel exchanges so that $c_\vartheta\Xi_{\vartheta,i}=c''F_i$ for all $i$, with $c''\ne0$ the uniform first-block normalization constant. Write $P^\circ$ for the period lift (\emph{period lift}). Then for each twist $\vartheta$ we have
\[
 c_\vartheta G_\vartheta^*u_\vartheta=P^\circ,
 \qquad P^\circ=c_1G_1^*u_1 .
\]
\end{lemma}

\begin{proof}
Write $[\Ugrp(W_j)]=\Ugrp(W_j)(\mathbb Q)\backslash \Ugrp(W_j)(\mathbb A)$ and use the quotient measure for the lift on it. For tuple $\zeta_i$ on the small block, in position $i$, let $K^\circ(\zeta_i;g)$ be its pairing with the theta kernel for $W_j,V^\circ$. The pairing is conjugate-linear in $\zeta_i$. Let $\lambda$ be the gluing denominator exponent, $w_i$ the glued lattice Weil scalar for gluing choice $i$, and $\mathcal J^1$ the finite group of invertible matrices modulo $\varpi^2$ reducing to the identity modulo $\varpi$. These data are independent of the twist. Let $\widetilde v$ denote the finite translation representatives for $v\in\mathcal J^1$.

The theta integral formula for $u_\vartheta$ gives $\langle\zeta,G_\vartheta^*u_\vartheta y\rangle$ as the integral of $y$ against the conjugate of the normalized descent of the glued form. Expand this descent along the two blocks. Its conjugate at $g$ is
\[
 \sum_i M^\lambda w_i\sum_{v\in\mathcal J^1}
 \Xi_{\vartheta,i}(g\widetilde v)
 K^\circ(\zeta_i;g\widetilde v).
\]
The inner product is linear in its second variable. Each term in the expansion is a product of a first-block pairing and a small-block kernel pairing. The translations come from the two-block decomposition of the glued lattice.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L460}{The theta integral for the adjoint pairing}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L418}{Two-block expansion of the descended glued form}.}

Since the good form $y$ is fixed by the principal congruence level, $y(g\widetilde v)=y(g)$. The integrand is rapidly decreasing and the quotient measure is right invariant. Thus every $v\in\mathcal J^1$ gives the same integral, so
\[
 \langle\zeta,G_\vartheta^*u_\vartheta y\rangle
 =\sum_i M^\lambda w_i|\mathcal J^1|
  \int_{[\Ugrp(W_j)]} y(g)\Xi_{\vartheta,i}(g)K^\circ(\zeta_i;g)\,dg .
\]
The first-block pairing gives $\Xi_{\vartheta,i}=c''\mathcal T_{\vartheta,i}$, where $\mathcal T_{\vartheta,i}$ is the left side of the exchange in \statementref{Lemma}{lem:c-third-exchange}. The lemma then gives $c_\vartheta\Xi_{\vartheta,i}=c''F_i$. Substituting in the preceding formula gives
\[
 \langle\zeta,c_\vartheta G_\vartheta^*u_\vartheta y\rangle
 =\sum_i a_i
  \int_{[\Ugrp(W_j)]} y(g)F_i(g)K^\circ(\zeta_i;g)\,dg,
 \qquad a_i=M^\lambda w_i|\mathcal J^1|c''.
\]
The right-hand side is independent of the twist $\vartheta$ and is precisely $\langle\zeta,P^\circ y\rangle$. Nondegeneracy of the inner product gives the operator identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L397}{Invariance under the principal congruence level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L499}{Right translation in the integral}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L748}{Three kernel exchanges}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L317}{Normalization of the first-block pairing}.}
\end{proof}

\section{Peak estimates and injectivity of the period lift}
\label{sec:c-period-injective}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{90}.}
\begin{lemma}[Triangular factorization along an isotropic vector]
\label{lem:c-peak-triangular-factor}
\emitthmsource
Let $J=\operatorname{diag}(s_i)$ and $s_i=\pm1$, and let $o$ be a total order on the coordinate set. Suppose $v^*Jv=0$ and $t\in\mathbb C$, and write $x_i=s_i|v_i|^2$ and $\lambda=2\operatorname{Re}t$. If all prefix quantities defined by the order $o$
\[
 p_i^-=1-\lambda\sum_{j<i}x_j,\qquad
 p_i^+=1-\lambda\sum_{j\le i}x_j
\]
are positive, then $M=1-tv v^*J$ factors as $M=hb$, where $h^*Jh=J$ and $b$ is invertible upper triangular with diagonal entries $b_{ii}=\sqrt{p_i^+/p_i^-}$.
\end{lemma}

\begin{proof}
Expanding with $v^*Jv=0$ gives $M^*JM=J-\lambda J v v^*J$. Set $r_i=(p_i^-p_i^+)^{-1/2}$ and $\beta_i=s_i\bar v_i r_i$ and construct the upper triangular matrix $c$ as follows.
\[
 c_{ji}=
 \begin{cases}
        \lambda v_j\beta_i,&j<i,\\
        r_i p_i^-,&j=i,\\
        0,&j>i.
 \end{cases}
\]
Its diagonal entries are positive, so it is invertible. For each column $i$, component $i$ of $v^*Jc$ is $(\lambda\sum_{j<i}x_j+p_i^-)\beta_i=\beta_i$. Thus
\[
       (Mc)^*J(Mc)=c^*J(c-\lambda v\beta),
\]
Here $v\beta$ denotes the outer product of a column and a row. Since $c-\lambda v\beta$ is lower triangular with diagonal $r_i(p_i^--\lambda x_i)=r_i p_i^+$, $c^*J(c-\lambda v\beta)$ is both lower triangular and Hermitian and is therefore diagonal. Its diagonal entry $i$ is $(r_i p_i^-)s_i(r_i p_i^+)=s_i$. Hence $h=Mc$ preserves $J$. Take $b=c^{-1}$, which has diagonal entries $(r_i p_i^-)^{-1}=\sqrt{p_i^+/p_i^-}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L76}{Gram matrix of the rank-one transformation}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L94}{Explicit triangular factorization}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{244}.}
\begin{lemma}[The weight of the triangular factor]
\label{lem:c-peak-triangular-weight}
\emitthmsource
Suppose $J=\operatorname{diag}(s_i)$, the order places positive signs first, and $v^*Jv=0$. Let $u$ be an integral weight such that each negative-sign entry exceeds each positive-sign entry by at least $1$, and $|u_i|\le B$ ($B\ge2$). If real numbers $y>1$ and $0<\eta\le1/2$ and complex number $t$ satisfy $1-\operatorname{Re}t\,\|v\|^2=y-\eta$, then there is a factorization $1-tv v^*J=hb$ with $h$ preserving $J$ and $b$ invertible upper triangular, and
\[
           |b^u|=\left|\prod_i b_{ii}^{u_i}\right|
                      \le \frac{e^{2B\eta}}{\sqrt y}.
\]
\end{lemma}

\begin{proof}
Keep $x_i=s_i|v_i|^2$ and $\lambda=2\operatorname{Re}t$. Isotropy gives $\sum_i x_i=0$ and $\sum_{s_i=1}x_i=\|v\|^2/2$. With the positive signs first, the prefix sums are first nondecreasing and then nonincreasing, with values between $0$ and $\|v\|^2/2$. Thus every prefix quantity $1-\lambda\sum_{j\le i}x_j$ lies between $1$ and $y-\eta$, so all are positive. Apply \statementref{Lemma}{lem:c-peak-triangular-factor} to factor and put $L_i=\log(p_i^+/p_i^-)$. Then
\[
 \log|b^u|=\tfrac12\sum_i u_iL_i,\qquad
 \sum_i L_i=0,\qquad
 \sum_{s_i=1}L_i=\log(y-\eta),
\]
The last two identities telescope over all coordinates and over the initial positive-sign block, respectively.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L224}{Sums of differences of prefix logarithms}.}

When $\lambda\le0$, $L_i$ and $s_i$ have the same sign. Choose an integer $a$ so that the positive-sign weights are at most $a-1$ and the negative-sign weights are at least $a$. Multiply in each block by the corresponding $L_i$ and sum to obtain $\sum_i u_iL_i\le a\sum_i L_i-\sum_{s_i=1}L_i=-\log(y-\eta)$. When $\lambda>0$, $L_i$ and $s_i$ have opposite signs. Use $u_i\ge-B$ on the positive block and $u_i\le B$ on the negative block to obtain $\sum_i u_iL_i\le-2B\log(y-\eta)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L165}{Logarithmic sum from the weight gap}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L183}{Logarithmic sum from the absolute weight bound}.}

By $y-\eta\ge1/2$ we have $y\le(y-\eta)(1+2\eta)$, so $\log y-\log(y-\eta)\le\log(1+2\eta)\le2\eta$. Hence $\log|b^u|\le\eta-\frac12\log y\le2B\eta-\frac12\log y$ when $\lambda\le0$ and $\log|b^u|\le2B\eta-B\log y\le2B\eta-\frac12\log y$ when $\lambda>0$, using $y>1$ in the latter case. Exponentiating proves the bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L250}{Uniform triangular weight bound}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{326}.}
\begin{lemma}[Triangular weight bounds for complexified transvections on the upper half-plane]
\label{lem:c-peak-triangular-upper}
\emitthmsource
Suppose $J=\operatorname{diag}(s_i)$, with positive signs first, and $v^*Jv=0$. Let $u$ be an integral weight whose negative-sign entries exceed its positive-sign entries by at least $1$ and whose entries have absolute value at most $A\ge2$. Choose a purely imaginary $a$ and suppose $\eta=\operatorname{Im}(a)\|v\|^2\in(0,1/2]$. Then for each $z$ in the upper half-plane,
\[
 1-a(z-i)v v^*J=hb,\qquad h^*Jh=J,\qquad
             |b^u|\le\frac{e^{2A\eta}}{\sqrt{1+\eta\operatorname{Im}z}},
\]
with $b$ invertible upper triangular.
\end{lemma}

\begin{proof}
Put $t=a(z-i)$ and $y=1+\eta\operatorname{Im}z>1$. Since $a$ is purely imaginary, $\operatorname{Re}t=\operatorname{Im}(a)(1-\operatorname{Im}z)$ and hence $1-\operatorname{Re}t\,\|v\|^2=y-\eta$. Substitute into \statementref{Lemma}{lem:c-peak-triangular-weight}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L331}{Substitution of the upper half-plane parameter}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{345}.}
\begin{lemma}[A cusp Schwarz bound for periodic holomorphic functions]
\label{lem:c-peak-schwarz}
\emitthmsource
Let $f$ be holomorphic on the upper half-plane with period $1$ and suppose $|f|\le M$. If $f(z)\to0$ as $\operatorname{Im}z\to+\infty$, then
\[
                       |f(i)|\le M e^{-2\pi}.
\]
\end{lemma}

\begin{proof}
By periodicity, the substitution $q=e^{2\pi i z}$ descends $f$ to a holomorphic function $\varphi(q)$ on the punctured unit disk. Since $\varphi$ is bounded, the singularity at $q=0$ is removable and the cusp limit gives $\varphi(0)=0$. If $M=0$ the conclusion follows directly. If $M>0$, Schwarz's lemma applied to $\varphi/M$ gives $|\varphi(q)|\le M|q|$. Evaluate at $q=e^{-2\pi}$, corresponding to $z=i$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L347}{Schwarz's lemma in the cusp coordinate}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{421}.}
\begin{lemma}[Bound at the identity for a holomorphic function invariant under a unitary transvection]
\label{lem:c-peak-transvection-bound}
\emitthmsource
Let $F$ be holomorphic of weight $u$ on the product of the archimedean unitary groups and satisfy the uniform bound $|F|\le C$ ($C>0$). Place the positive signs first, with the negative-sign weights exceeding the positive-sign weights by at least $1$ at each place, and let $|u_{\tau,i}|\le A$ ($A\ge2$). At each archimedean place choose an isotropic vector $v_\tau$ for the standard Hermitian form $J$ and a purely imaginary $a_\tau$. Suppose
\[
 \eta_\tau=\operatorname{Im}(a_\tau)\,\|v_\tau\|^2>0,
 \qquad A\sum_\tau\eta_\tau\le1 .
\]
If left translation by the unitary point $T=(1-a_\tau v_\tau v_\tau^*J)_\tau$ fixes $F$, then $|F(1)|\le C e^{2-2\pi}$.
\end{lemma}

\begin{proof}
For $\operatorname{Im}z>0$ put $X_\tau(z)=1-a_\tau(z-i)v_\tau v_\tau^*J$. By $v_\tau^*Jv_\tau=0$ we have $(v_\tau v_\tau^*J)^2=0$, so $X(i)=1$ and $X(z+1)=TX(z)$. Since $\eta_\tau\le1/A\le1/2$, \statementref{Lemma}{lem:c-peak-triangular-upper} gives a factorization $X_\tau(z)=h_\tau(z)b_\tau(z)$ at each archimedean place, with $h_\tau(z)$ unitary and $b_\tau(z)$ invertible upper triangular, satisfying
\[
      |b_\tau(z)^{u_\tau}|
      \le \frac{e^{2A\eta_\tau}}{\sqrt{1+\eta_\tau\operatorname{Im}z}} .
\]
Here $b^u$ denotes the weight character on the diagonal of the triangular matrix.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L319}{Addition law for rank-one transvections}.}

The holomorphic weight transformation law gives the analytic extension $\widetilde F$ on products of unitary and upper triangular matrices. Since $X$ is affine in $z$ and factors as above at every point, $f(z)=\widetilde F(X(z))$ is holomorphic on the upper half-plane. The transformation law gives
\[
 f(z)=F(h(z))\prod_\tau b_\tau(z)^{u_\tau},\qquad f(i)=F(1).
\]
At $z+1$ we can use the unitary factor $Th(z)$ with the same triangular factor. Thus $F(Th(z))=F(h(z))$ implies $f(z+1)=f(z)$. Taking absolute values gives
\[
 |f(z)|\le C\exp\!\left(2A\sum_\tau\eta_\tau\right)
       \prod_\tau(1+\eta_\tau\operatorname{Im}z)^{-1/2}
       \le C e^2.
\]
Since each $\eta_\tau>0$, we have $f(z)\to0$ as $\operatorname{Im}z\to+\infty$. Apply \statementref{Lemma}{lem:c-peak-schwarz} to obtain $|F(1)|=|f(i)|\le C e^2 e^{-2\pi}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L433}{Archimedean holomorphic extension and periodicity}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean}{547}.}
\begin{lemma}[First minimum of the translated lattice at a peak]
\label{lem:c-peak-first-minimum}
\emitthmsource
Let $V$ be a nonzero-rank Hermitian space over the CM field $E$, with standard signs $s$ at the archimedean places and total order $o$ placing positive signs first. On $\Ugrp(V)(\mathbb A)$ let $F$ be left rational-invariant and right invariant under principal congruence level modulo $p\in\mathcal O_E$. Suppose every one of its archimedean translates is holomorphic of weight $u$. At each archimedean place suppose the negative-sign weight entries exceed the positive-sign entries by at least $1$ and all entries have absolute value at most $A\ge2$. Suppose also $\bar p=-p$ and $0<\operatorname{Im}\tau(p)\le A'$ for every chosen archimedean embedding $\tau$ ($A'\ge1$). If $g$ is a peak of $F$, meaning that $F$ is bounded and $|F(g)|>\tfrac12\sup|F|$, then the first minimum of the lattice translated at $g$ satisfies
\[
       \lambda_1(V_g)\ge(AA')^{-1/2}.
\]
The first minimum is truncated at $1$, and vector length is the square root of the sum of the squared standard coordinates over the archimedean places.
\end{lemma}

\begin{proof}
Let $C=\sup|F|>0$. If the lower bound fails, $(AA')^{-1/2}\le1$ gives a nonzero vector $y\in E^{\operatorname{rk}V}$ in the translated lattice whose standard adelic coordinates $Y$ satisfy
\[
 \sum_\tau\|Y_\tau\|^2<(AA')^{-1},\qquad
         Y_f\in\widehat{\mathcal O}_E^{\operatorname{rk}V}.
\]
Let $J_V$ be the matrix of the rational Hermitian form. At every finite place $y^*J_Vy$ is the standard pairing of integral coordinate vectors, hence it is an algebraic integer. Each archimedean conjugate has absolute value at most $\|Y_\tau\|^2<1$. The norm of an algebraic integer then forces $y^*J_Vy=0$, so the standard coordinate vectors $Y$ are isotropic at every place.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/Reduction/FirstMinimumShortBases.lean\#L563}{Isotropy of a short lattice vector}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L574}{Choosing a short vector at the peak}.}

In the standard coordinates for the translated lattice, let $J$ be the standard Hermitian form and put $T=1-pYY^*J$, taking the adelic image of $p$. Expanding with $(YY^*J)^2=0$ and $p+\bar p=0$ gives $T^*JT=J$. Denote by $(T_\infty,T_f)$ the unitary point given by $T$. Let $x$ take the original standard coordinates to the rational coordinates. Then $Y=(xg)^{-1}y$ and $J=(xg)^*J_V(xg)$, hence $(xg)T(xg)^{-1}=1-pyy^*J_V$, so $gTg^{-1}$ is rational in the original standard coordinates. Since $Y_f$ are integral, $T_f$ and its inverse are integral, and $T_f$ is the identity modulo $p$. Left and right invariance of $F$ give, for every real point $h$,\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L511}{Rationality of the unitary transvection}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L529}{Principal congruence level of the finite part}.}
\[
 \begin{aligned}
 F(g(T_\infty h,1))
 &=F\bigl((gTg^{-1})\,g(h,1)(1,T_f^{-1})\bigr)\\
 &=F(g(h,1)).
 \end{aligned}
\]

At every archimedean place put $\eta_\tau=\operatorname{Im}\tau(p)\|Y_\tau\|^2$. As $Y_\tau$ is obtained from a nonzero rational vector by embedding and an invertible matrix, $Y_\tau\ne0$. Thus $\eta_\tau>0$ and
\[
       A\sum_\tau\eta_\tau
       \le AA'\sum_\tau\|Y_\tau\|^2<1 .
\]
Apply \statementref{Lemma}{lem:c-peak-transvection-bound} to $h\mapsto F(g(h,1))$ to obtain $|F(g)|\le C e^{2-2\pi}<C/2$, contradicting that $g$ is a peak.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L556}{First minimum at a peak}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{359}.}
\begin{lemma}[Lattice bound at a peak of the carrier form]
\label{lem:c-peak-carrier}
\emitthmsource
Let $S$ be the carrier space with signature difference $(2m,m)$ and $\phi^\circ$ the carrier form lifted from the constant $1$ on a negative definite space of rank $m$. Suppose $\phi^\circ$ is rapidly decreasing at every principal congruence level and holomorphic of weight $(0;3m)$ at the archimedean places in the order with positive signs first. Then there is a peak $g_1$ such that
\[
       \lambda_1(S_{g_1})\ge(5b\sqrt b)^{-1/2},
\]
where $b$ is the scale of the admissible data and the first minimum is truncated at $1$.
\end{lemma}

\begin{proof}
The carrier form $\phi^\circ$ is nonzero and bounded by rapid decay. Write $C=\sup|\phi^\circ|>0$, and choose $g_1$ with $|\phi^\circ(g_1)|>C/2$. At each archimedean place the positive-sign weight is $0$ and the negative-sign weight $3m$. The gap is at least $1$ and every weight entry has absolute value at most $5b$. Take the modulus generator $p=\sqrt{-d}$. The carrier form is invariant under its principal congruence level. This generator is purely imaginary, with imaginary part $\sqrt d\le\sqrt b$ at each chosen archimedean place. Since $5b\ge2$ and $\sqrt b\ge1$, apply \statementref{Lemma}{lem:c-peak-first-minimum} with $A=5b$ and $A'=\sqrt b$ to get the lattice bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L403}{A peak of a nonzero rapidly decreasing form}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L366}{Modulus generator and weight of the carrier form}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/SiegelWeil/Reproduction.lean}{387}.}
\begin{lemma}[Finite theta-kernel reproduction for holomorphic real convolution]
\label{lem:c-theta-kernel-reproduction}
\emitthmsource
Let $S$ be a Hermitian space over the CM field $E$ and $T$ a standard positive definite space, with $\operatorname{rk}T>2\operatorname{rk}S$. Choose a principal modulus $\mathfrak m=(N)$ divisible by at least one prime and construct the theta kernel with a prescribed-weight character $c,b$ whose tame part is trivial. Suppose $u$ is dominant within each sign block with positive signs first, and its quotient of principal minors $m_u$ is integrable. Let $Q_0$ be a nonzero polynomial whose Fock vector is holomorphic of weight $u$ on the $S$ side for the specified character. Suppose that for each principal congruence class $p$ of $T$, the span of the Fock vectors of the finite family $Q_{p,i}$ contains every real translate under $T$ of the Fock vector of $Q_0$. Write $K_{p,i}(g)$ for the value at the class representative $p$ of $T$ of the kernel formed from the Fock vector of $Q_{p,i}$ and the indicator of the standard inclusion matrix modulo $\mathfrak m$. Then for each $x\in \Ugrp(S)(\mathbb A)$ there are coefficients $a_{p,i}(x)$ independent of $\psi$ such that every rapidly decreasing automorphic function $\psi$ at the principal congruence level satisfies
\[
 \int_{\Ugrp(S)_\infty}\psi(x(h,1))\,m_u(h)\,dh
 =\sum_{p,i}a_{p,i}(x)\int_{[\Ugrp(S)]}\psi(g)K_{p,i}(g)\,dg .
\]
\end{lemma}

\begin{proof}
Regard the integrals on the right as linear functionals $L_{p,i}$, and write $\Lambda_x$ for the left side. Suppose $\psi$ lies in the common kernel of all $L_{p,i}$. Any adelic point of $T$ can be brought to the relevant class representative $p$ using a rational point, a level element, and a real point. Automorphy absorbs the rational point, and the level element fixes the standard inclusion indicator and its character. Thus the theta lift of $Q_0$ at any point is computed at $p$ with the corresponding real translate of the $Q_0$ vector. This translate lies in the span of $Q_{p,i}$, so the lift is a linear combination of $L_{p,i}(\psi)$ and vanishes identically.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L343}{Spanning in each class forces the lift to vanish everywhere}.}

Let $v_0$ be the Fock vector of $Q_0$. Its real matrix coefficient $\langle v_0,\omega(h)v_0\rangle$ is holomorphic on the $S$ side and becomes its complex conjugate upon inversion. The principal minor formula for the holomorphic weight identifies it with $\|v_0\|^2 m_u(h)$. The finite datum is the indicator of the standard inclusion matrix, which has an integral left inverse, so the sharp finite-place condition for convolution with the squared kernel holds. The convolution vanishing criterion in the stable range $\operatorname{rk}T>2\operatorname{rk}S$ therefore passes vanishing of the lift of $Q_0$ to vanishing of convolution with $\langle v_0,\omega(h)v_0\rangle$. Dividing by $\|v_0\|^2>0$ gives $\Lambda_x(\psi)=0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L295}{Vanishing of the lift implies vanishing of convolution with the minor quotient}.}

Thus $\Lambda_x$ vanishes on the kernel of $\psi\mapsto(L_{p,i}(\psi))_{p,i}$ and factors through its image. Extend the linear functional to the finite-dimensional coordinate space to obtain the coefficients $a_{p,i}(x)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L401}{Kernel inclusion and linear representation}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{401}.}
\begin{lemma}[A finite spanning set for the real carrier integral]
\label{lem:c-kernel-carrier-span}
\emitthmsource
Let $S$ be the carrier space of signature difference $(2m,m)$, $\phi^\circ$ its carrier form (\emph{carrier form}), and $\widetilde W=W_j\oplus(E^j)^-\oplus E^{3m-j}$ the padding space. Write $P$ for the product of minors used on $S,\widetilde W$ in constructing the carrier period. Suppose $\phi^\circ$ is rapidly decreasing at all principal congruence levels and $m_1$ is the integrable quotient of principal minors of weight $(-\Delta';6m+1)$, where $\Delta'=r_0^8-(t+1)/2$. Then for any $g_1\in \Ugrp(S)(\mathbb A)$ and any finite matrix datum $\Psi$ modulo $\varpi^2$, there are coefficients $c_i$ independent of $g$ such that for each $g\in \Ugrp(W_j)(\mathbb A)$ we have
\[
 \sum_i c_iF_i(g)=
 \int_{\Ugrp(S)_\infty}
 \phi^\circ(g_1(h,1))\,\Theta_{\Psi,P}(g_1(h,1),g\oplus1)\,m_1(h)\,dh ,
\]
where $\Theta_{\Psi,P}$ is the theta kernel of $S,\widetilde W$, with the carrier unitary characters on both sides.
\end{lemma}

\begin{proof}
Let $W^\flat$ be the standard positive definite space of rank $6m+1>2\operatorname{rk}S=6m$. Choose the standard coordinate embedding $e:E^{3m}\hookrightarrow W^\flat$ and let $\mathbf 1_e$ be the indicator of its matrix modulo $\varpi^2$. Index the principal congruence classes of $W^\flat$ and the row selections by $q$. At each archimedean place the polynomial $Q_q$ for index $q$ is the product of $\Delta'$ minors formed using the $2m$ selected rows from a short basis for the class. Write $\Theta_q$ for the $S,W^\flat$ kernel at the class representative with finite datum $\mathbf 1_e$, polynomial $Q_q$, and unitary character $(\upsilon^m,1)$.

Apply \statementref{Lemma}{lem:c-theta-kernel-reproduction} to $S,W^\flat$, taking the highest weight polynomial to be the product over archimedean places of the $\Delta'$-th powers of the positive-sign column minors specified by $e$. This is nonzero and holomorphic of weight $(-\Delta';6m+1)$ on the $S$ side. At each class, real translations act by linear substitution on the row variables. Since the short basis is invertible, Cauchy--Binet expresses each translated minor as a linear combination of minors of the short basis rows. Expanding products places every translate in the span of $Q_q$. Thus for fixed $g_1$ there are coefficients $a_q$ such that every rapidly decreasing automorphic function $H$ of principal congruence level modulo $\varpi^2$ satisfies\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L201}{Span of the row minors}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L401}{Kernel reproduction formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L459}{Reproduction formula in this setting}.}
\[
 \int_{\Ugrp(S)_\infty} H(g_1(h,1))m_1(h)\,dh
 =\sum_q a_q\int_{[\Ugrp(S)]}H(x)\Theta_q(x)\,dx .
\]

Take $H(x)=\phi^\circ(x)\Theta_{\Psi,P}(x,g\oplus1)$. Rapid decay of the carrier form and the level and growth bounds for the theta kernel ensure that $H$ satisfies the reproduction hypotheses. The product $\Theta_{\Psi,P}(x,g\oplus1)\Theta_q(x)$ is exactly the kernel of $S,\widetilde W\oplus W^\flat$, with Fock polynomial $P Q_q$ in the two separate blocks of row variables, and finite datum
\[
 (X_1,X_2)\longmapsto\Psi(X_1)\mathbf 1_e(X_2).
\]
On the matrix space modulo $\varpi^2$, the primitive additive character paired with the matrix trace gives the full family of Fourier characters $\psi_\Lambda$. Expand the finite datum as $\sum_\Lambda b_\Lambda\psi_\Lambda$. The kernel is linear in the datum. By definition, forming the kernel from $\psi_\Lambda$ on the composite space and integrating against $\phi^\circ$ gives the carrier period $F_{(\Lambda,q)}(g)$. Integrability of each term allows the finite Fourier sum inside the integral, which gives
\[
 \sum_q a_q\int_{[\Ugrp(S)]}H(x)\Theta_q(x)\,dx
 =\sum_{q,\Lambda} a_q b_\Lambda F_{(\Lambda,q)}(g).
\]
The coefficients $a_q$ depend only on the fixed $g_1$, and $b_\Lambda$ depend only on the fixed finite datum. Take $c_{(\Lambda,q)}=a_qb_\Lambda$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L476}{Product kernel and Fourier expansion}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L491}{Rapid decay and interchanging the sum and integral}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean}{483}.}
\begin{lemma}[Isolating Weil matrix coefficients by a finite character average]
\label{lem:c-kernel-sparse-average}
\emitthmsource
Let $V,V'$ be two nonzero Hermitian spaces over the CM field $E$, $g,g'$ respective adelic unitary points, and $\mathfrak m$ a finite modulus. Translate $H=\operatorname{Hom}(V,V')$ by $(g,g')$, and let $L_H$ be the translated rational lattice with integral coordinates at the finite places. Let $\lambda_H$ be its first minimum truncated at $1$ (\emph{first minimum}). The Weil data fix a purely imaginary element $\jmath{}$ and a finite idèle $\alpha$. Suppose $c\in E^\times$ satisfies
\[
 c\alpha z\in\widehat{\mathcal O}_E
 \qquad\text{for all }z\in\widehat{\mathcal O}_E
                  \text{ and }z\equiv0\pmod{\mathfrak m},
\]
and $R>0$ satisfies $R|\tau(c)|\le (2\pi\operatorname{Im}\tau(\jmath{}))^{1/2}\lambda_H$ at every archimedean place $\tau$. Let $Q$ be a homogeneous Fock polynomial of degree $d$, $v$ its Fock vector, $N_0$ the number of complex variables, and $q>N_0$ an integer. Use unitary characters of the prescribed archimedean weights and finite residue characters on both sides. Let $\Omega$ be the corresponding real Weil action and put $c_Q(h,h')=\langle v,\Omega(h,h')v\rangle$. Then there is a finite matrix datum $\Psi$ modulo $\mathfrak m$ such that for every pair $h,h'$ of real unitary points,
\[
 \left|\Theta_{\Psi,Q}(g(h,1),g'(h',1))-c_Q(h,h')\right|
 \le
 \left(\frac{100(d+2q)}{R^2}\right)^q
 (\|h\|_{\mathrm{op}}\|h'\|_{\mathrm{op}})^{3q}|c_Q(1,1)|.
\]
\end{lemma}

\begin{proof}
Let $\psi_\Lambda$ be the character modulo $\mathfrak m$ given by pairing the primitive additive character with the matrix trace. Let $\mathbb E_\Lambda$ be the arithmetic mean over all indices and take
\[
 \Psi=\mathbb E_\Lambda\,
          \overline{\Theta_{\psi_\Lambda,Q}(g,g')}\,\psi_\Lambda .
\]
The kernel is linear in its finite datum. Translation by the two real points takes $v$ to $w=\Omega(h,h')v$. The unit phases of the two unitary characters at the base point cancel against their conjugates. Thus the kernel for $\Psi$ is the average of the products of two theta values with archimedean data $w$ and $v$, the second conjugated. By the theta product identity for the Weil representation, the average is a series $\sum_y A(y)$ over rational vectors $y\in H(E)$. Its term $A(y)$ averages the inner products of Heisenberg translates of $y$ over $\Lambda$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L449}{Theta expression for the character average}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Construction/AdelicRepresentation.lean\#L1065}{Theta product identity}.}

In the translated coordinates, let $x(y)$ be the adelic vector of $y$ and $\xi(y)$ its real Fock coordinates, with archimedean entries given by $x(y)_\tau$ times $(2\pi\operatorname{Im}\tau(\jmath{}))^{1/2}$. The finite vacuum vanishes unless $\alpha^{-1}x(y)_f$ is integral, so only integral vectors need be considered. Orthogonality of the primitive finite characters gives
\[
 \mathbb E_\Lambda\psi_\Lambda(\alpha^{-1}x(y)_f)=
 \mathbf 1_{\alpha^{-1}x(y)_f\equiv0\ (\mathfrak m)} .
\]
Thus $A(y)$ contributes only when the finite coordinates are zero modulo $\mathfrak m$. There it equals $\langle v,\rho(\xi(y))w\rangle$ times a finite Weil phase of modulus $1$. The integrality condition on $c$ gives $cy\in L_H$ for each such $y$. In particular, when $y=0$ the finite phase is $1$ and the Heisenberg translation is the identity, so $A(0)=c_Q(h,h')$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L412}{Finite character orthogonality and lattice support}.}

If $y\ne z$ and $cy,cz\in L_H$, then $c(y-z)$ is a nonzero lattice vector of archimedean length at least $\lambda_H$ by the first-minimum bound. Using the placewise upper bound for $R|\tau(c)|$ gives $\|\xi(y)-\xi(z)\|\ge R$. Taking $z=0$ also shows that all nonzero terms satisfy $\|\xi(y)\|\ge R$. The real dimension $2N_0$ satisfies $2N_0+2\le 2q$. Counting points in balls in this $R$-separated set gives the absolute convergence estimate\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L367}{Ball-counting bound for a sum of negative powers}.}
\[
 \sum_{\substack{cy\in L_H\\y\ne0}}
       \|\xi(y)\|^{-2q}\le (5/R)^{2q}.
\]

Let $\sigma$ be the real linear unitary action of $(h,h')$ on $H$, and take the maximum of its archimedean operator norms. The bound for Heisenberg matrix coefficients of homogeneous Fock vectors gives, for each term on the support,
\[
 |A(y)|\le
  \|\sigma\|^{N_0+2q}|c_Q(1,1)|
        \bigl(4(d+N_0+q)\bigr)^q\|\xi(y)\|^{-2q}
 \qquad (y\ne0).
\]
The action on $H$ is the composition of left action and inverse right action. A unitary matrix and its inverse have the same operator norm, so $1\le\|\sigma\|\le\|h\|_{\mathrm{op}}\|h'\|_{\mathrm{op}}$. Take $N_0\le q$, sum over $y\ne0$, and use $4^q(5/R)^{2q}=(100/R^2)^q$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L86}{Termwise Fock decay}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L300}{Norm on the Hom space}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L500}{Approximation by the character average}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{101}.}
\begin{lemma}[Sparse theta-kernel bounds away from the cusps]
\label{lem:c-kernel-sparse-specialization}
\emitthmsource
Fix admissible data. Let $V,V'$ be Hermitian spaces of ranks between $1$ and $t$ with unitary characters of prescribed archimedean weights and finite residue characters. Let $Q$ be a homogeneous Fock polynomial of degree $d_Q\le b\sqrt b$. If the adelic points $g,g'$ satisfy $\lambda_1(g)\lambda_1(g')\ge b^{-13}$, where $\lambda_1$ denotes the first minimum of a translated lattice truncated at $1$, then there is a finite datum $\Psi$ modulo $\varpi^2$ such that for all real unitary points $h,h'$,
\[
 \left|\Theta_{\Psi,Q}(g(h,1),g'(h',1))-c_Q(h,h')\right|
 \le b^{-20n_*}
 (\|h\|_{\mathrm{op}}\|h'\|_{\mathrm{op}})^{6n_*}
 |c_Q(1,1)| .
\]
\end{lemma}

\begin{proof}
Take $c=q_1/\varpi^2$. For any integral finite adele $z\equiv0\pmod{\varpi^2}$, write it as $z=\varpi^2 z_0$ with $z_0$ integral, so $c\alpha z=(q_1\alpha)z_0$ is integral as well. By $\varpi\overline\varpi=M$, at each archimedean place we also have $|\tau(c)|=q_1/M$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/WeilData.lean\#L326}{Integrality of $q_1\alpha$}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L126}{Clearing the denominator}.}

Let $N_E$ be the cyclotomic conductor of $E$, which belongs to the difference-product ideal, and set $A_E=6N_E(ft)^2t^2$. The first minimum of the translated $H=\operatorname{Hom}(V,V')$ satisfies
\[
 \lambda_H\ge
 \frac{\lambda_1(g)\lambda_1(g')}{A_E}
 \ge \frac{b^{-13}}{A_E}.
\]
Any nonzero integral homomorphism takes a short basis vector of the source to a nonzero target vector. When the two ranks are $n,n'$, a short source basis can be chosen with lengths at most $6N_E(fn)^2/\lambda_1(g)$, and the length estimate for matrix action introduces the factor $n'n$. Increasing the bound using $n,n'\le t$ gives the displayed inequality.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L197}{First minimum of the Hom lattice}.}

The Weil data here satisfy $\operatorname{Im}\tau(\jmath{})=1/\sqrt d$, where $\mathbb Q(\sqrt{-d})$ is the underlying imaginary quadratic field. Admissibility gives $M\ge b^{20}$ and $A_E q_1d^{1/4}\le b\sqrt{2\pi}$, so
\[
 b^6|\tau(c)|=\frac{b^6q_1}{M}
 \le q_1b^{-14}
 \le \sqrt{2\pi\operatorname{Im}\tau(\jmath{})}
        \frac{b^{-13}}{A_E}
 \le \sqrt{2\pi\operatorname{Im}\tau(\jmath{})}\lambda_H ,
\]
We may therefore take $R=b^6$ in \statementref{Lemma}{lem:c-kernel-sparse-average}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/WeilData.lean\#L435}{Archimedean Weil parameter}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/Magnitudes.lean\#L508}{Size of the level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L141}{Comparison of separation scales}.}

Set $q=2n_*$, strictly greater than the number $fnn'\le ft^2$ of complex variables. By $d_Q\le b\sqrt b$ and the admissible-scale estimate $100(b\sqrt b+4n_*)\le b^2$, we have
\[
 \left(\frac{100(d_Q+2q)}{R^2}\right)^q
 \le(b^{-10})^{2n_*}=b^{-20n_*},
 \qquad 3q=6n_* .
\]
Substitute in the character-average approximation of \statementref{Lemma}{lem:c-kernel-sparse-average}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L157}{Dimension and scale of the error}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean}{798}.}
\begin{lemma}[Weighted integrals of minor quotients with a large weight gap]
\label{lem:c-kernel-weighted-integral}
\emitthmsource
Fix admissible data. Let $G_\infty$ be the product of the archimedean unitary groups, of common rank $n$ satisfying $1\le n\le t$. Let the total order $o$ place positive signs first. Suppose the weight $u,u'$ is dominant within each sign block and every negative-sign entry exceeds every positive-sign entry by at least $300n_*$, where $n_*=2ft^3$. Suppose the entries of $u$ have absolute values at most $5b$. Write $m_v$ for the quotient of principal minors of weight $v$ and $\|h\|_{\mathrm{op}}$ for the maximum of the placewise operator norms. Then
\[
  I_u:=\int_{G_\infty}|m_u(h)|^2\,dh>0,
  \qquad
  \int_{G_\infty}|m_{u'}(h)|\,\|h\|_{\mathrm{op}}^{6n_*}\,dh
       \le b^{n_*}I_u,
\]
and the second integral converges absolutely.
\end{lemma}

\begin{proof}
At each archimedean place $\tau$ put $\ell_\tau=2u_\tau+2\rho$, with component $a$ of $2\rho$ defined as the number of indices following $a$ minus the number preceding $a$ in the order $o$. Apply the same definition to $u'$ to get $\ell'_\tau$. By $2n^3\le n_*$ and $n\ge1$,
\[
 500n^3+8n_*+n+1<300n_*.
\]
The weight gap and dominance within the blocks give the large-gap condition of $500n^3+8n_*$ for both sets of parameters. At one archimedean place the minor quotient is precisely a matrix coefficient of the corresponding holomorphic discrete series. Let $d_\tau>0$ be the formal degree of $\ell_\tau$. With the original Haar measure, the squared norm of the matrix coefficient at an archimedean place is $d_\tau^{-1}$, hence\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L686}{From weights to discrete series parameters}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L775}{Formal degree and squared integral}.}
\[
   I_u=\left(\prod_\tau d_\tau\right)^{-1}>0 .
\]

For $h=(h_\tau)_\tau$ choose an index $a$ such that $\|h_a\|=\|h\|_{\mathrm{op}}$. Use decay with exponent $10n^3+6n_*$ at $a$ and exponent $10n^3$ at all other places, both within the range of the large-gap bound. Write $T(g)=(2/\|g\|)^{10n^3}$. Then
\[
 \begin{aligned}
 |m_{u'}(h)|\,\|h\|_{\mathrm{op}}^{6n_*}
 &\le \bigl(2/\|h_a\|\bigr)^{6n_*}
               \|h_a\|^{6n_*}\prod_\tau T(h_\tau)\\
 &=2^{6n_*}\prod_\tau T(h_\tau).
 \end{aligned}
\]
Since $10n^3>8n^2$, each factor $T$ is integrable, so the product on the right is integrable over $G_\infty$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability.lean\#L297}{Decay of discrete series coefficients}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability.lean\#L509}{Integrating negative powers on the unitary group}.}

To compare the bound with $I_u$, put $L=2\lfloor5b\rfloor+n$. By $|2\rho_a|\le n$ all entries of $\ell_\tau$ have absolute value at most $L$. The product of the formal degree and the tail integral satisfies
\[
 \int d_\tau T(g)\,dg
 \le 8\bigl(2000(n+L+1)^6\bigr)^{2n^2}\,2^{10n^3}
 \le 2^{13t^3}b^{14t^2},
\]
where the last step uses $n\le t$, $L\le10b+t$, and the admissible-data bound $2000(n+L+1)^6\le b^7$. Rewrite $\prod_\tau T(h_\tau)=I_u\prod_\tau d_\tau T(h_\tau)$ and integrate to obtain the upper bound
\[
   I_u\,2^{6n_*}(2^{13t^3}b^{14t^2})^f
   = I_u\,(2^{25})^{ft^3} b^{14ft^2}
   \le I_u b^{2ft^3}=I_u b^{n_*},
\]
where the final step uses $b\ge2^{25}$ and $t\ge14$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability.lean\#L945}{Bounding the formal degree times the tail integral}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L634}{Simplification using the scales}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L805}{Weighted integral bound}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{593}.}
\begin{lemma}[Uniform approximation of the carrier period away from the cusps]
\label{lem:c-kernel-choice-approx}
\emitthmsource
Fix admissible data and step $j$. Write $n_*=2ft^3$, where $f$ is the number of archimedean places, and $\|h\|_{\mathrm{op}}$ for the maximum of the archimedean operator norms. Then there is a bounded function $F_0$ on $\Ugrp(W_j)_\infty$ satisfying $F_0(1)\ne0$ and the following property. If the lattice obtained by translating $W_j$ by $g\in \Ugrp(W_j)(\mathbb A)$ has first minimum at least $(5b^{24})^{-1/2}$, there are complex numbers $c_i$ such that for every $h\in \Ugrp(W_j)_\infty$,
\[
 \left|\sum_i c_i F_i(g(h,1))-F_0(h)\right|
 \le 2b^{-19n_*}|F_0(1)|\,\|h\|_{\mathrm{op}}^{6n_*}.
\]
\end{lemma}

\begin{proof}
Take the carrier space $S$ of signature difference $(2m,m)$, whose nonzero carrier form $\phi^\circ$ is holomorphic of weight $(0;3m)$ at the archimedean places and rapidly decreasing at all principal congruence levels. By \statementref{Lemma}{lem:c-peak-carrier} choose a peak $g_1$ so that the first minimum of the shifted $S$ is at least $(5b\sqrt b)^{-1/2}$, with all first minima here truncated at $1$. Put $\widetilde W=W_j\oplus(E^j)^-\oplus E^{3m-j}$ and write $\widetilde h=h\oplus1$ for $h\in \Ugrp(W_j)_\infty$. The two unit padding blocks are definite with standard lattices of first minimum at least $1$. Padding preserves the lower bound. Since the ranks of $S$ and $\widetilde W$ are both at most $t$, the product of the two shifted lattice minima satisfies
\[
 (5b\sqrt b)^{-1/2}(5b^{24})^{-1/2}
 =\frac{1}{5b^{51/4}}\ge b^{-13},
\]
where the last step uses $b^{1/4}\ge5$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L366}{A peak of the carrier form}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L517}{Lower bound for the minima}.}

Let $P$ be the fixed product of padding minors on $S,\widetilde W$ and $c_P(h',\widetilde h)$ the real Weil matrix coefficient of the corresponding Fock vector. The first unitary character has weight $m$ and the second has weight $m-d_\tau$ at archimedean place $\tau$, where $d_\tau$ is the number of columns in the positive-weight diagram for the descent pair. Since $P$ is nonzero, $c_P(1,1)\ne0$. The real Weil action is unitary, so Cauchy--Schwarz bounds $c_P$ uniformly. Let $m_i$ be the quotient of principal minors for the following carrier weight.
\[
 \begin{aligned}
 u_1&=(-\Delta';6m+1), \\
 u_{2,\tau}&=(\Delta';d_\tau+r_0+2m), \\
 u_{3,\tau}&=(0;d_\tau+r_0+11m+1),
 \end{aligned}
\]
In each pair the two entries give the positive- and negative-sign weights in order. Computation of the coefficient of the padding minors gives
\[
 c_P(h',1)=c_P(1,1)m_2(h')\overline{m_3(h')},
\]
The three sets of weights also satisfy $u_3=(0;3m)+u_1+u_2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L194}{Boundedness and nonvanishing of the coefficient}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L284}{Factorization at the identity}.}

Write $\phi_1(h')=\phi^\circ(g_1(h',1))$ and let
\[
 J=\int_{\Ugrp(S)_\infty}|m_3(h')|^2\,dh',
 \qquad
 F_0(h)=\int_{\Ugrp(S)_\infty}\phi_1(h')c_P(h',\widetilde h)m_1(h')\,dh'.
\]
Since $u_1,u_3$ are dominant in both sign blocks with a gap of at least $300n_*$, and $|u_3|\le 5b$, we have $J>0$ and
\[
 \int_{\Ugrp(S)_\infty}|m_1(h')|\,\|h'\|_{\mathrm{op}}^{6n_*}\,dh'
 \le b^{n_*}J .
\]
Thus if a continuous function $A$ satisfies $|A(h')|\le C\|h'\|_{\mathrm{op}}^{6n_*}$, the estimate $|\phi_1(h')|\le2|\phi^\circ(g_1)|$ at the peak gives
\[
 \left|\int_{\Ugrp(S)_\infty}\phi_1(h')A(h')m_1(h')\,dh'\right|
 \le2|\phi^\circ(g_1)|C b^{n_*}J .
\]
Taking $A=c_P(\cdot,\widetilde h)$ shows that $F_0$ is bounded. By the weight identities above, $\phi_1m_1m_2$ is holomorphic of weight $u_3$. Combining \statementref{Lemma}{lem:c-kernel-weighted-integral} on the weighted integral of the minor quotient with the reproduction formula gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L331}{Quantitative conditions on the weights}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L549}{Reproducing the value at the identity}.}
\[
 F_0(1)=c_P(1,1)\int_{\Ugrp(S)_\infty}\phi_1m_1m_2\overline{m_3}
       =c_P(1,1)J\phi^\circ(g_1)\ne0.
\]

Fix a point $g$ satisfying the first-minimum bound. The polynomial $P$ is homogeneous of degree at most $b\sqrt b$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L221}{Homogeneity and degree of the padding polynomial}.} The lower bound for the product of first minima and the sparse kernel bound of \statementref{Lemma}{lem:c-kernel-sparse-specialization} allow us to choose a finite datum $\Psi$ modulo $\varpi^2$ such that for all $h',h$,
\[
 \begin{aligned}
 &\left|\Theta_{\Psi,P}(g_1(h',1),(g\oplus1)(\widetilde h,1))
       -c_P(h',\widetilde h)\right|\\
 &\hspace{2em}\le b^{-20n_*}|c_P(1,1)|
          \|h'\|_{\mathrm{op}}^{6n_*}\|h\|_{\mathrm{op}}^{6n_*},
 \end{aligned}
\]
The unit padding here gives $\|\widetilde h\|_{\mathrm{op}}\le \|h\|_{\mathrm{op}}$. By \statementref{Lemma}{lem:c-kernel-carrier-span}, replacing $c_P$ in the integral over $F_0$ by this kernel produces a function of the form $\sum_i c_iF_i(g(h,1))$. Use the error term above as $A$ in the integral estimate and apply $|F_0(1)|=J|\phi^\circ(g_1)||c_P(1,1)|$ to bound the error by
\[
 2b^{-20n_*}b^{n_*}|F_0(1)|\,\|h\|_{\mathrm{op}}^{6n_*}
 =2b^{-19n_*}|F_0(1)|\,\|h\|_{\mathrm{op}}^{6n_*}.
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{768}.}
\begin{lemma}[From vanishing of quotient kernel pairings to vanishing on the real group]
\label{lem:c-kernel-real-vanishing}
\emitthmsource
Fix step $j$. Let $F$ be a good form on $W_j$, $F_i$ the carrier period, and $V^\circ$ the small-block positive definite space. Let $u^\circ$ be the weight on the $W_j$ side of the theta kernel of $W_j,V^\circ$, and $m_{u^\circ}$ the corresponding quotient of principal minors. Suppose $m_{u^\circ}$ is integrable and that for every $i$ and every small-block tuple $\zeta$,
\[
  \int_{[\Ugrp(W_j)]} F(x) F_i(x) K^\circ(\zeta;x)\,dx=0,
\]
Then for any family of complex numbers $c_i$ and each $g\in \Ugrp(W_j)(\mathbb A)$ we have
\[
  \int_{\Ugrp(W_j)_\infty}
     F(g(h,1))\Bigl(\sum_i c_i F_i(g(h,1))\Bigr)m_{u^\circ}(h)\,dh=0.
\]
\end{lemma}

\begin{proof}
On the $W_j$ side place positive signs first. The kernel uses the indicator of the standard inclusion from $W_j$ into $V^\circ$ modulo $\varpi^2$ and the two unitary characters $\upsilon^{m-j}$ and $\upsilon^{m/2-j}$. The positive definite space $V^\circ$ has rank $t-9m-1$. By $t=5r_0$ and $100m+9<k\le r_0$,
\[
   \operatorname{rk}V^\circ=t-9m-1>2r_0=2\operatorname{rk}W_j .
\]
Substitute the small-block Weyl basis polynomials in the negative-sign variables of $W_j$, and denote the resulting family of Fock polynomials by $Q_\alpha$. The polynomial for the highest weight vector is nonzero. The descent pair parameters and highest weight formula make it holomorphic of weight $u^\circ$ on the $W_j$ side. The real definite group acts by linear substitutions of the Fock variables, so all its translates of the highest weight vector lie in the span of $Q_\alpha$. The weight $u^\circ$ is dominant within each sign block, so \statementref{Lemma}{lem:c-theta-kernel-reproduction} applies.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L789}{Parameter check and basis polynomials}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/SiegelWeil/Reproduction.lean\#L401}{Kernel reproduction formula}.}

Index the classes of $V^\circ$ at principal congruence level modulo $\varpi^2$ by $c$. Let $K_{c,\alpha}$ be the kernel from the representative of class $c$ and the polynomial $Q_\alpha$. For fixed $g$ the reproduction formula gives constants $a_{c,\alpha}(g)$ such that every automorphic function $\psi$ rapidly decreasing at level $\varpi^2$ satisfies
\[
 \int_{\Ugrp(W_j)_\infty}\psi(g(h,1))m_{u^\circ}(h)\,dh
 =\sum_{c,\alpha}a_{c,\alpha}(g)
    \int_{[\Ugrp(W_j)]}\psi(x)K_{c,\alpha}(x)\,dx .
\]
Take the Weyl coordinate vector $v_\alpha$ for the basis polynomial $Q_\alpha$, and let the tuple $\zeta$ take value $\overline{v_\alpha}$ at class $c$ and zero elsewhere. By conjugate linearity of $K^\circ$ in the tuple, $K^\circ(\zeta;x)=K_{c,\alpha}(x)$. The hypothesis thus gives $\int F(x)F_i(x)K_{c,\alpha}(x)\,dx=0$ for all $i,c,\alpha$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L717}{Small-block pairing formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L813}{A tuple supported on one class}.}

Each product $FF_i$ is rapidly decreasing at level $\varpi^2$ and is integrable on the quotient after multiplication by each $K_{c,\alpha}$. Take $\psi=F\sum_i c_iF_i$ and move the finite sum outside the integrals. Every term on the right of the reproduction formula vanishes, proving vanishing of the real group integral.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L999}{Level and decay of the product}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L832}{Interchanging the sum and integral, and integrability}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean}{966}.}
\begin{lemma}[A circle-average bound at peaks]
\label{lem:c-kernel-peak-mean}
\emitthmsource
Write $G_\infty$ for the product of the archimedean unitary groups and $\|h\|_{\mathrm{op}}$ for the maximum of their operator norms. Suppose the rank lies between $1$ and $t$ and the total order $o$ puts positive signs first. Let $u,u'$ be dominant in both sign blocks, with every negative-sign entry exceeding every positive-sign entry by at least $300n_*$, and every entry of $u$ of absolute value at most $5b$. Let $m_v$ be the quotient of principal minors of weight $v$ normalized by $m_v(1)=1$.

Let $Y$ be a continuous bounded function on the adelic group, each archimedean translate holomorphic of weight $u$, and let $z$ be a peak, meaning $|Y(z)|>\frac12\sup|Y|$. Let $K_0$ be bounded on $G_\infty$, with $\delta\ge0$. Suppose that at every peak $x$ of $Y$ there is a holomorphic function $K_x$ of weight $u-u'$ satisfying
\[
 |K_x(h)-K_0(h)|\le\delta\|h\|_{\mathrm{op}}^{6n_*}
 \quad\text{and}\quad
 \int_{G_\infty}\overline{Y(x(h,1))}\,K_x(h)m_{u'}(h)\,dh=0 ,
\]
Then $|K_0(1)|\le(4b^{n_*}+1)\delta$.
\end{lemma}

\begin{proof}
Write $I=\int_{G_\infty}|m_u(h)|^2\,dh$. The gap, rank, and absolute weight bound allow \statementref{Lemma}{lem:c-kernel-weighted-integral} on weighted integrals of minor quotients to give $I>0$ and the integrability estimate
\[
 \int_{G_\infty}\|h\|_{\mathrm{op}}^{6n_*}|m_{u'}(h)|\,dh
 \le b^{n_*} I .
\]

With circle coordinate $\omega\in S^1$ let $r_\omega$ be $\operatorname{diag}(\omega^{o(a)})_a$ at every archimedean place and set $\chi_u(\omega)=\prod_{\tau,a}(\omega^{o(a)})^{u_{\tau,a}}$. The weight transformation law gives $Y(z(r_\omega,1))=\chi_u(\omega)Y(z)$, so $z(r_\omega,1)$ is also a peak. Let $K_\omega$ be the function for this peak and put
\[
 W_\omega(h)=\overline{\chi_u(\omega)^{-1}Y(z(r_\omega h,1))},
\]
Then $|W_\omega(h)|\le2|Y(z)|$ and $\int W_\omega K_\omega m_{u'}=0$. Write $K_1$ for the function for the original peak $z$. The sum of the two approximation errors bounds $|K_1-K_\omega|$, so for each $\omega\in S^1$,
\[
 \left|\int_{G_\infty}W_\omega(h)K_1(h)m_{u'}(h)\,dh\right|
 \le 4\delta |Y(z)|b^{n_*}I .
\]
This integral converges absolutely since $K_0$ is bounded, $\|h\|_{\mathrm{op}}\ge1$, and $K_1$ and $K_\omega$ satisfy the growth estimate from the approximation.

Give the circle $S^1$ Haar measure of total mass $1$. Because $W_\omega(h)K_1(h)m_{u'}(h)$ is continuous in $(\omega,h)$ and bounded by a constant times the integrable function just used, interchange the integrals. The circle average formula for weight $u$ gives
\[
 \int_{S^1}W_\omega(h)\,d\omega=\overline{Y(z)m_u(h)} .
\]
The product $K_1m_{u'}$ is holomorphic of weight $u$. Integrability and $m_{u'}(1)=1$ give the real group reproduction identity
\[
 \int_{G_\infty}K_1(h)m_{u'}(h)\overline{m_u(h)}\,dh=I K_1(1).
\]
This gives $I|Y(z)|\,|K_1(1)|\le4\delta|Y(z)|b^{n_*}I$. Cancel the positive factor $I|Y(z)|$ and use the error at the identity $|K_1(1)-K_0(1)|\le\delta$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/ModelFunction.lean\#L190}{Circle average formula}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/ModelFunction.lean\#L239}{Real group reproduction}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThetaKernelEstimates.lean\#L981}{Estimate at the peak}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/ProductsSpan.lean}{844}.}
\begin{lemma}[Products of theta kernels separate good forms]
\label{lem:c-kernel-separation}
\emitthmsource
Fix admissible data and step $j$. Let $F_i$ be the carrier period for gluing choice $i$, and $K^\circ(\zeta;g)$ the pairing of the small-block theta kernel of $W_j,V^\circ$ with the Weyl form $\zeta$ on $V^\circ$ at principal congruence level modulo $\varpi^2$. Let $F$ be a good form on $W_j$. Suppose that for every $i$ and every $\zeta$,
\[
 \int_{[\Ugrp(W_j)]}F(g)F_i(g)K^\circ(\zeta;g)\,dg=0,
\]
Then $F=0$.
\end{lemma}

\begin{proof}
Suppose for a contradiction that $F\ne0$. Write $Y=\bar F$, let $u$ be its archimedean holomorphic weight and $u^\circ$ the weight of the small-block theta kernel on the $W_j$ side, and put $n_*=2ft^3$. First, every archimedean right translate of $Y$ is holomorphic of weight $u$. Indeed, the full principal-level lift $L$ for the trivial twist is injective, so $L^*L$ is positive definite and invertible on the finite-dimensional source. Thus $F$ is the normalized descent of some lift. The conjugate descent is a finite sum of theta kernels whose highest weight Fock polynomial is a product of joint harmonics. Equivariance gives holomorphy for every Weyl vector.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L735}{Archimedean holomorphy of the conjugate good form}.}

The weights $u,u^\circ$ are dominant within each sign block, with every negative-block entry exceeding every positive-block entry by at least $300n_*$. The entries of $u$ have absolute values at most $5b$. Every archimedean translate of the carrier period $F_i$ is holomorphic of weight $u-u^\circ$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ExchangeData.lean\#L551}{Weight size, block dominance, and gap between the signs}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ThreeExchanges.lean\#L1013}{Holomorphic weight of the carrier period}.}

By $\varpi\overline{\varpi}=M$, the function $Y$ is rapidly decreasing and invariant under principal congruence level modulo $p=M\sqrt{-d}$. Since $Y$ is nonzero and bounded, it has a peak, where its modulus is greater than half its supremum. Apply \statementref{Lemma}{lem:c-peak-first-minimum} at any peak $g$. If the weight gap is at least $1$, the absolute weight bound is $A\ge2$, and the imaginary part of the purely imaginary modulus generator belongs to $(0,A']$ under every selected complex embedding, then the first minimum at $g$ truncated at $1$ is at least $(AA')^{-1/2}$. By $M\le b^{22}$ and $\sqrt d\le b$, we can take $A=5b$ and $A'=b^{23}$. The first minimum is thus at least $(5b^{24})^{-1/2}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp.lean\#L556}{The first minimum at a peak}.}

By \statementref{Lemma}{lem:c-kernel-choice-approx} there is a bounded function $F_0$ satisfying $F_0(1)\ne0$, and for each peak $g$ there is a linear combination $K_g(h)=\sum_i c_iF_i(g(h,1))$ such that
\[
 |K_g(h)-F_0(h)|\le \delta\,\|h\|_{\mathrm{op}}^{6n_*},
 \qquad \delta=2b^{-19n_*}|F_0(1)|.
\]
The function $K_g$ is holomorphic of weight $u-u^\circ$. The assumed vanishing of the pairings and \statementref{Lemma}{lem:c-kernel-real-vanishing} give
\[
 \int_{\Ugrp(W_j)_\infty}
  \overline{Y(g(h,1))}K_g(h)m_{u^\circ}(h)\,dh=0,
\]
where $m_{u^\circ}$ is the quotient of principal minors of the corresponding weight, integrable by the weight gap. Thus all conditions of \statementref{Lemma}{lem:c-kernel-peak-mean} hold and we get
\[
 |F_0(1)|\le(4b^{n_*}+1)\delta
      =2(4b^{n_*}+1)b^{-19n_*}|F_0(1)|.
\]
Put $B=b^{n_*}>10$. Then $2(4B+1)<B^2\le B^{19}$, so the coefficient on the right is strictly less than $1$, contradicting $F_0(1)\ne0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{1067}.}
\begin{lemma}[Injectivity of the period lift]
\label{lem:c-period-injective}
\emitthmsource
For each step $j$ the common period lift $P^\circ$ is injective on the good forms of $W_j$.
\end{lemma}

\begin{proof}
Suppose $P^\circ y=0$ and choose a gluing choice $i$. Put any $V^\circ$ form $\xi$ in component $i$ of a test tuple and set the other components to zero. The pairing expansion of the period lift and conjugate linearity of the small-block kernel pairing give
\[
 0=a_i\int_{[\Ugrp(W_j)]} y(g)F_i(g)K^\circ(\xi;g)\,dg ,
\]
Here $a_i=M^\lambda w_i|\mathcal J^1|c''\ne0$ since $M>0$, the Weil scalar of the glued lattice is nonzero, $\mathcal J^1$ contains the identity, and $c''\ne0$. Thus the integrals vanish for every gluing choice $i$ and every $\xi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L1003}{Nonzero coefficients for the gluing choices}.}

Apply \statementref{Lemma}{lem:c-kernel-separation}. For the given principal congruence level and good-part projector, if the good form $y$ makes all these integrals vanish then $y=0$. Here $F_i$ is the lemma's carrier period and the finite datum for $K^\circ$ is the indicator of the standard inclusion modulo $\varpi^2$. These integrals give all the test pairings of the lemma. Hence $P^\circ$ has zero kernel.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{1082}.}
\begin{lemma}[Nonvanishing of the twist normalization coefficient]
\label{lem:c-period-factor}
\emitthmsource
For each step $j$ and twist $\vartheta$, the coefficient $c_\vartheta$ normalizing the first-block theta pairing is nonzero.
\end{lemma}

\begin{proof}
The dimension of the good forms at step $j$ is the common target dimension, which is positive. If $c_\vartheta=0$, the identity $c_\vartheta G_\vartheta^*u_\vartheta=P^\circ$ forces $P^\circ$ to vanish on this space, contrary to injectivity of $P^\circ$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Multiplicities/EqualMultiplicities.lean\#L406}{Equal dimensions of the spaces of good forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/SecondMoment/SpanningTheorem.lean\#L307}{Positive target dimension}.}
\end{proof}

\section{Hyperbolic descent and orthogonality to false lifts}
\label{sec:c-false-orthogonality}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{794}.}
\begin{lemma}[Hyperplane sums vanish on the good part]
\label{lem:c-false-hyperplane}
\emitthmsource
Fix step $j$ and twist $\vartheta$. Write $\eta_w$ for the residue character of the descent pair at the selected finite places $w$ and $\mathcal A_\vartheta$ for the action of the group algebra of their residue linear groups on the forms of $V_j$. For $v_w\in\mathbf k_w^{r_0}$ define the hyperplane sum (\emph{hyperplane sum})
\[
 H_w(v_w)=
 \sum_{\substack{h\in\mathrm{GL}_{r_0}(\mathbf k_w)\\
                  h=I+u v_w^{\mathsf t}\ \text{for some }u}}
     \eta_w(\det h)^{-1}[h] .
\]
If $\Xi\in\operatorname{im}\mathcal A_\vartheta(e_0)$ and at least one selected place $w_0$ satisfies $v_{w_0}\ne0$, then
\[
 \mathcal A_\vartheta\left(\bigotimes_w H_w(v_w)\right)\Xi=0 .
\]
\end{lemma}

\begin{proof}
The twist modulus avoids the support of $\varpi$, so the tame residue character of $\vartheta$ is trivial at the selected places. Thus $\eta_{w_0}$ is the $j$-th power of the principal-level residue character, and $\eta_{w_0}^{q_2}=1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/ChosenPlaces.lean\#L191}{Order of the principal-level residue character}.}

Expand $e_0$ as the sum of the central projectors for the good labels. Each is a tensor product of local label projectors. At $w_0$ the good label polynomial has no $q_2$-th root of unity as a root, whereas the element corresponding to the multiplicative character $\eta_{w_0}$ is a $q_2$-th root of unity in $\mathbf k_{w_0}^\times$. The local hyperplane sum theorem therefore applies, and $H_{w_0}(v_{w_0})$ times the label projector is zero. The tensor product thus gives zero against every good label projector, yielding\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/LocalGL/Green/LabelCharacters.lean\#L399}{The local hyperplane sum kills a label projector}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LabelsAndIndexTypes.lean\#L409}{Tensor products of good labels in the group algebra}.}
\[
 \left(\bigotimes_w H_w(v_w)\right)e_0=0.
\]

Since some $\Xi_0$ satisfies $\Xi=\mathcal A_\vartheta(e_0)\Xi_0$, multiplicativity of the group algebra action gives the claim.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{76}.}
\begin{lemma}[From joint harmonics to polynomial data at the bottom of the tower]
\label{lem:c-false-bottom-polynomials}
\emitthmsource
Suppose the descent pair of the nonzero-rank space $W$ and the standard positive definite space $I_n$ has matching archimedean parameters, and the normalized descent of $\Xi$ vanishes. Let $Y$ be the conjugate of the matrix coefficient of $\Xi$ at the highest weight vector and fix the finite block datum $\Psi_{\rm bl}$ of the descent pair. Then for every Fock polynomial $P$ the theta descent of $Y$ with datum $v_P\otimes\Psi_{\rm bl}$ vanishes. Use the descent pair's unitary character on the $W$ side. On the $I_n$ side one may use the trivial character.
\end{lemma}

\begin{proof}
Let $v_{\rm harm}$ be the joint-harmonic vector for the highest weight vector of the descent pair, and $a_W,a_V$ the two descent characters. The normalized descent is the conjugate of the theta descent of $Y$ with datum $v_{\rm harm}\otimes\Psi_{\rm bl}$ times a fixed nonzero scalar. Hence the unnormalized descent also vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L86}{Normalized descent and joint-harmonic kernel}.}

The matching parameters show that $v_{\rm harm}$ realizes the Weil edge from the conjugate $I_n$ type to the conjugate $W$ type. The conjugate of the highest weight matrix coefficient transforms under the conjugate Weyl representation at the archimedean places, so it belongs to the input type. For any polynomial $P$, the change-of-datum formula on this edge gives a continuous compactly supported function $\alpha_P$ on the real unitary group. The descent with $v_P\otimes\Psi_{\rm bl}$ is the real convolution of the descent with $v_{\rm harm}\otimes\Psi_{\rm bl}$ and $\alpha_P$, and therefore vanishes. Finally, replacing the unitary character $a_V$ on the $I_n$ side by the trivial character simply removes a nonzero determinant character factor at the evaluation point on the $W$ side. The function still vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Lift.lean\#L376}{Convolution formula for matching archimedean types}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L99}{Changing the archimedean datum and unitary characters}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/BottomOfTower.lean}{1457}.}
\begin{lemma}[Extending the finite Weil data at the bottom of the tower]
\label{lem:c-false-bottom-finite}
\emitthmsource
Let $Y$ be the conjugate of the matrix coefficient of the form $\Xi$ for the descent pair $(W,I_n)$ at any complex linear functional. Suppose the residue characters at the twisting places are nontrivial and the hyperplane sums at the selected places annihilate $\Xi$. If for each Fock polynomial $P$ the descent of $v_P$ with the finite block datum $\Psi_{\rm bl}$ vanishes, then the descent from $Y$ to $W$ vanishes for every datum with vacuum outside $\Sigma$. Here $\Sigma$ is the union of the selected and twisting places and their conjugates. Use the descent pair's unitary character for $W$ and the trivial character for $I_n$.
\end{lemma}

\begin{proof}
Using the Schrödinger model at the level places and density of archimedean Fock polynomials, fix the evaluation points on $P$ and $W$ and show that any finite Schwartz--Bruhat datum pairs to zero in the descent of $Y$. It suffices to show this for the indicators of sufficiently small compact open congruence classes about each center $Z$, which span the locally constant compactly supported functions. The classes modulo $(i!)$ form a neighborhood basis as $i$ increases.

At each level place write $Z$ in blocks, the specified square submatrix $Z'$ and the remaining rows $Z''$. First suppose each $Z'$ is invertible and $Z''(Z')^{-1}$ are all integral and reduce to zero in the residue fields at the selected places. Translate locally on the source side by $(Z')^{-1}$ to put $Z$ in the support of the translated block datum. This support is a single orbit under the finite level action and contains a sufficiently small congruence class of $Z$. Average that class indicator over its finite level orbit. Its pairing with $Y$ is unchanged, and the average is level invariant and supported on the translated block. Hence it is a scalar multiple of the translated block datum. The block descent vanishes, and moving the source translation from the datum to the evaluation point on $W$ introduces only a nonzero character factor. The congruence class therefore pairs to zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/BottomOfTower.lean\#L1226}{Finite-level averaging when the block ratios are integral}.}

If some level place fails these conditions, there is an integral row vector $\lambda$ annihilating $Z$, with nonzero reduction on the specified square block and, at a twisting place, zero reduction on the remaining rows. For every invertible residue matrix of the form $s=1+u\lambda'$, where $\lambda'$ is the reduction of that specified component, lift $s$ to an integral row operation fixing $Z$. It preserves the congruence class of $Z$ and acts on the form by a summand of the hyperplane operator with its residue determinant character. Thus the pairing with $\Xi$ after this action equals the pairing of the class with $\Xi$. At a selected place the sum of the terms kills $\Xi$ by the hyperplane hypothesis. At a twisting place $\det(1+u\lambda')$ ranges uniformly over the nonzero residue values, so the nontrivial residue character sums to zero. In either case the order of the group times the original pairing is zero. The order is nonzero in the complex numbers, so the pairing vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/BottomOfTower.lean\#L1356}{Character cancellation at the twisting places}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/BottomOfTower.lean\#L1437}{Hyperplane sums when a block ratio fails integrality}.}

Every congruence class therefore pairs to zero upon sufficient refinement. A Schwartz--Bruhat function is a finite linear combination of such indicators. Continuity extends vanishing from polynomial data to every admissible datum.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/BottomOfTower.lean\#L1466}{From local congruence classes to arbitrary data}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean}{261}.}
\begin{lemma}[A bound for the theta kernel after removing the hyperbolic zero term]
\label{lem:c-false-zero-term-bound}
\emitthmsource
Suppose $W'$ has splitting $W'=W\oplus\mathbb H$. Let $k$ be the chosen isotropic vector in the hyperbolic plane $\mathbb H$ and $V$ the standard positive definite space. Let the set $A$ of finite places be disjoint from its conjugate. Take datum $\phi=v_P\otimes\Psi\otimes\mathrm{vac}$, with Fock polynomial $P$ and Schwartz--Bruhat datum $\Psi$ on $A$. Let $\theta_0$ be the zero term given by the zero-coordinate slice of $\operatorname{Hom}(W',V)$ along $k$, and fix the unitary character $\chi$. Then there is a constant $C$ such that for every $g\in \Ugrp(W')(\mathbb A)$ there is a rational unitary point $\gamma$ satisfying, for every $h\in \Ugrp(V)(\mathbb A)$,
\[
  |(\theta-\theta_0)(\omega_\chi(\gamma g,h)\phi)|\le C.
\]
\end{lemma}

\begin{proof}
Let $\mathcal D=\theta-\theta_0$ and write $H(g)$ for the reciprocal of the translated lattice's first minimum truncated at $1$. Averaging over the compact adelic additive quotient along the isotropic frame gives $\theta_0$. Thus for any Weil-translated datum, $\mathcal D$ is the average of the original theta value minus its Heisenberg translates. Heisenberg translation preserves the datum norm and is covariant under the Weil action. Moderate growth of theta gives a fixed integer $a\ge0$ and constant $C_a$ such that for any datum $f$,
\[
 |\mathcal D(\omega_\chi(\gamma g,h)f)|
   \le C_a\|f\|\bigl(H(g)H_V(h)\bigr)^a .
\]
Rational translations disappear in theta, so the height term still depends only on $g$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L158}{The zero term as a translation average}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L289}{Uniform moderate growth bound}.}

When $H(g)>2$ the translated lattice has a nonzero isotropic vector of length at most $2/H(g)$. By Witt's extension theorem there is a rational unitary transformation $\gamma$ taking it to $k$. On the $V$ side choose a short basis $(d_i)$ of bounded length in the translated lattice. Along translations by the isotropic subspace spanned by $d_i\langle k,\cdot\rangle$, the function $\mathcal D$ is invariant under rational translations and averages to zero modulo rational points. Invariance follows from that of theta and the slice formula for the zero term. The average vanishes because the short basis spans the target, so the translation average of theta is exactly the zero term that was subtracted.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L174}{Invariance under rational translations}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L194}{A short vector after Witt extension}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L220}{Zero average over an isotropic subspace}.}

Apply these two properties and the length bounds for the short basis and $k$ to the decay bound for the Weil action on Schrödinger data. When $H(g)>2$, decay from the short vector cancels the factor $H(g)^a$ above. When $H(g)\le2$, use moderate growth directly. Taking the desired power of the height to be zero gives
\[
 |\mathcal D(\omega_\chi(\gamma g,h)\phi)|
      \,\le\, C'_a\,\mathcal M_a(v_P)\,H_V(h)^{2a},
\]
Here $\mathcal M_a(v_P)$ is a moment of the fixed Fock vector, finite since $P$ is a polynomial. The translated lattice of the standard positive definite space has truncated first minimum $1$ for every $h$. Thus $H_V(h)=1$, and the constant is independent of $g,h$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L267}{Applying the decay bound and the target height}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean}{429}.}
\begin{lemma}[A Hecke vanishing criterion in the hyperbolic tower]
\label{lem:c-false-tower-step}
\emitthmsource
Let $W$ have rank $r$ and let $I_n$ be standard positive definite. Let $W_s$ be obtained by adjoining $s$ hyperbolic planes to $W$ using a splitting adapted to the standard integral lattice. Suppose $A$ and $\bar A$ are disjoint, let $\Sigma=A\cup\bar A$, and let $Y$ be automorphic on $I_n$. Suppose the descent of $Y$ along $W$ with character $a$ vanishes for every datum with vacuum outside $\Sigma$. Suppose $Y$ is spherical at a split place $w$ outside $\Sigma$, its Hecke polynomial at $X$ annihilates $Y$, and the base change of $a$ is unramified at $\bar w$. If $2r+2s+3<n$, $q=|\kappa(w)|$, and $|X|=q^{1-n+r/2}$, then the descent of $Y$ along $W_s$ with character $a\upsilon^s$ also vanishes for all data with the same vacuum condition.
\end{lemma}

\begin{proof}
Induct on $s$. For $s=0$ the mixed Weil model's slice is the whole kernel and the claim is the initial condition. For the induction step it suffices to prove vanishing for data of the form $v_P\otimes\Psi\otimes\mathrm{vac}$, where $P$ is an archimedean Fock polynomial and $\Psi$ an arbitrary Schwartz--Bruhat function on $A$. The span of these data is dense, and descent is continuous. Split $W_s$ as the sum of $W_{s-1}$ and a hyperbolic plane. The zero-coordinate term of the mixed model is the theta integral one level below, zero by induction. For the other terms, reduction theory translates every point of $W_s$ by a rational group element so that the kernel difference $\theta-\theta_0$ is uniformly bounded. Since $I_n$ is definite, the quotient is compact and $Y$ is bounded. The integral gives a bounded descent function $F$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L267}{Kernel bound after removal of the zero term}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L325}{Boundedness from vanishing one level below}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L437}{Induction along the hyperbolic tower}.}

Let the current rank be $m'=r+2s$, the rank difference $k'=n-m'$, and current character $\chi=a\upsilon^s$. Its base change remains unramified at $\bar w$, and the datum at $\bar w$ is the vacuum. Hecke transfer makes $F$ spherical at $w$ and transfers the equation to
\[
 \left(\prod_{i=0}^{k'-1}(1-q^i X_0)\right)P_{w,m'}(X')F=0,
 \qquad
 X_0=\chi_{m'}(\bar w)X,\qquad
 X'=q^{k'}\frac{\chi_{m'}(\bar w)}{1_n(\bar w)}X ,
\]
Here $P_{w,m'}$ is the Hecke polynomial at this level. The normalized Frobenius values for the corresponding characters, including rank factors, are $\chi_{m'}(\bar w)$ and $1_n(\bar w)$ of moduli $q^{m'/2}$ and $q^{n/2}$. Thus $|X_0|=q^{m'/2}|X|$ and $|X'|=q^{k'/2}|X|$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L366}{Moduli of the Frobenius values}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L385}{The transferred Hecke equation}.}

Let $D_0=2n-r-2$. Then $|X|=q^{-D_0/2}$. From $s\ge1$ we get $m'+2k'=2n-m'\le D_0$ and from $2r+2s+3<n$ we get $2(m'+1)+k'=n+m'+2\le D_0$, so $q^{k'}|X_0|\le1$ and $q^{m'+1}|X'|\le1$. The first inequality ensures that each factor in the product is nonzero, hence $P_{w,m'}(X')F=0$. The second forces the bounded spherical function $F$ to vanish. Indeed, expanding over residue-field subspaces, the zero-subspace term has coefficient $1$, while the sum of all coefficient moduli satisfies
\[
 \prod_{i=0}^{m'-1}(1+q^i|X'|)
 \le \exp\!\left(|X'|\sum_{i=0}^{m'-1}q^i\right)
 \le e^{1/2}<2 .
\]
The total absolute weight of the other terms is therefore strictly less than $1$. Bound the other translates by the supremum of $F$ and take the supremum over the group to obtain $\sup|F|=0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L64}{A supremum bound for a small Hecke root}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/HyperbolicPlaneStep.lean\#L371}{Nonvanishing of the product}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{113}.}
\begin{lemma}[Descent of false lifts vanishes along the hyperbolic tower]
\label{lem:c-false-hyperbolic-tower}
\emitthmsource
Let $(W,I_n)$ be a descent pair, with $W$ of rank $r\ge1$, $I_n$ standard positive definite of rank $n$, and matching archimedean parameters. Let $A$ be the set of selected and twisting places, put $\Sigma=A\cup\bar A$, and suppose all residue characters at the twisting places are nontrivial. Suppose $\Xi$ is annihilated by the hyperplane operators at the selected places, normalized theta descent to $W$, and the Hecke polynomial of a split place $w$ outside the level evaluated at the lift root $X_w$. If $2r+2N+3<n$, then for every Weyl vector $\zeta$,
\[
     Y_\zeta=\overline{\operatorname{coeff}_\zeta(\Xi)}
\]
all theta descents along $W\oplus\mathbb H^N$ vanish, using unitary character $a_W\upsilon^N$ on the tower side and the trivial character on the $I_n$ side, with Weil data vacuum outside $\Sigma$.
\end{lemma}

\begin{proof}
First take a highest weight vector $\zeta_0$ for the descent pair. Since normalized descent vanishes, \statementref{Lemma}{lem:c-false-bottom-polynomials} makes descent of $Y_{\zeta_0}$ zero for the fixed finite block datum and any Fock polynomial. By nontriviality of the residue characters at the twisting places and vanishing of hyperplane sums at the selected ones, \statementref{Lemma}{lem:c-false-bottom-finite} extends vanishing to every datum vacuum outside $\Sigma$. This verifies the initial condition of \statementref{Lemma}{lem:c-false-tower-step} on $W$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/BottomOfTower.lean\#L1466}{Hyperplane sums and descent at the bottom of the tower}.}

Because $w$ lies outside $\Sigma$, the vector $\Xi$ is spherical at $w$, so $Y_{\zeta_0}$ has the same invariance. Taking the conjugate matrix coefficient is a conjugate-linear operation commuting with finite right translation. Thus the Hecke equation for $\Xi$ at $X_w$ becomes the equation for $Y_{\zeta_0}$ at $\overline{X_w}$. Let $q$ be the residue field size at $w$. By definition of the lift root,
\[
       |\overline{X_w}|=(q^{r/2}q^{n-r-1})^{-1}
                         =q^{1-n+r/2}.
\]
The selected and twisting places are disjoint from their conjugates, and the base change of $a_W$ is unramified at $\bar w$. Applying the hyperbolic tower lemma to $Y_{\zeta_0}$ gives vanishing at the top.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L144}{Sphericity, the lift root, and the Hecke equation}.}

Let $\rho$ be the conjugate Weyl representation on $I_n$. Invariance of the Weyl inner product gives $Y_{\rho(k)\zeta_0}(h)=Y_{\zeta_0}(h(k,1))$ for each archimedean unitary point $k$. Changing variables in the descent integral moves the real translation to the Weil datum and preserves the vacuum condition outside $\Sigma$. Thus the descents of these coefficients to the top of the tower also vanish. Regularity of the parameters makes $\rho(k)\zeta_0$ span the Weyl module. For each fixed datum and evaluation point at the top, descent is a linear functional of $\zeta$ and hence vanishes for all $\zeta$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Adelic/AutomorphicForms/SmoothAlgebraicForms.lean\#L362}{Spanning by translates of a highest weight vector}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L165}{From the highest weight vector to the full representation}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/Weil/Periods/DescentVanishing.lean}{916}.}
\begin{lemma}[Vanishing of hyperbolic descent forces the block periods to vanish]
\label{lem:c-false-fourier-block-period}
\emitthmsource
Decompose the standard positive definite space $I_n$ as $I_N\oplus I_l$ and let $B$ be the block inclusion. Let $Y$ be a continuous left rational-invariant function on $\Ugrp(I_n)(\mathbb A)$, right invariant under the standard integral level supported at the set $T$ of finite places and their conjugates. Suppose the descent of $Y$ to the rank-$2N$ hyperbolic space $\mathbb H^N$ vanishes for every datum with vacuum at $T$ and their conjugates, using character $\upsilon^N$ on the hyperbolic side and the trivial character on the $I_n$ side. Then for each $h_1\in \Ugrp(I_N)(\mathbb A)$,
\[
       \int_{[\Ugrp(I_l)]}Y(B(h_1,h_2))\,dh_2=0 .
\]
\end{lemma}

\begin{proof}
Let $o_1$ be the standard frame of $I_N$, put $g_0=B(h_1,1)$, and write
\[
 x(g)=(g_0^{-1}g)^{-1}o_1,\qquad
 I(g)=\int_{[\Ugrp(I_l)]}Y(B(h_1,h_2)g_0^{-1}g)\,dh_2 .
\]
The quotient $[\Ugrp(I_l)]$ is compact and $Y$ is bounded on $[\Ugrp(I_n)]$, so $I$ is continuous. Write $\omega(x)$ for the nonnegative squared modulus of the vacuum adapted to the hyperbolic slice. For each adelic matrix $u$, let $\psi_u(x)$ be the standard additive character paired with $u,x$, with the components at $T$ and their conjugates omitted and normalized by the idèle of the inverse difference-product ideal.

Take the Fourier coefficient of the hyperbolic descent along the central unipotent group with frequency given by the Gram matrix of the standard frame. This frequency is nondegenerate and the stabilizer of the chosen frame orbit is exactly the second block $\Ugrp(I_l)$. For any $u$ use as test datum a Heisenberg translate of the vacuum along the adapted isotropic subspace, with translation zero at $T$ and the conjugate places. It gives $\psi_u(x)\omega(x)$ times a nonzero constant on the slice. Cancel the constant and integrate first over the rational quotient of the stabilizer to obtain
\[
 \int_{\Ugrp(I_l)(\mathbb A)\backslash \Ugrp(I_n)(\mathbb A)}
           \psi_u(x(g))\omega(x(g))I(g)\,dg=0 .
\]
The integrals converge absolutely. Boundedness on the definite quotient and the growth bounds for the theta terms give integrability of the unfolded expression. Decomposing the measure along the stabilizer gives the formula.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L623}{Absolute convergence of the unfolding}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L643}{Characters and squared vacuum on the slice}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L759}{Integrating over the second block first}.}

At $\omega(x(g))\ne0$ the frame $x(g)$ has unitary representatives arbitrary at the archimedean places and integral at the finite places. On these representatives $I$ depends only on the frame's character values. Indeed, nondegeneracy of the additive pairing makes two frames with the same character values agree away from $T$ and their conjugates. At the other places the representative can be adjusted by the standard integral level without changing the period. Representatives of the same frame differ by the second block, which fixes the standard frame, and a change of variables leaves the period invariant. Compactness of the integral representative set lets $\bar I$ descend to a continuous function on the character image and extend to the compact product of circles containing that image.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L523}{Characters separate frame components}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L804}{Character fibers on the integral level}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L839}{Extension of the continuous function}.}

The coordinate character functions generate an algebra containing the constants, closed under conjugation, and separating points of the product of circles. Stone--Weierstrass gives uniform approximation of the extension by this algebra. Since the weighted function $\omega(x(g))I(g)$ is integrable, pass to the limit inside the integral to get
\[
 \int_{\Ugrp(I_l)(\mathbb A)\backslash \Ugrp(I_n)(\mathbb A)}
              \omega(x(g))|I(g)|^2\,dg=0 .
\]
The integrand is continuous and nonnegative and the quotient Haar measure has full support, so it vanishes everywhere. At $g=g_0$, we have $x(g_0)=o_1$ and the vacuum weight is nonzero. Hence $I(g_0)=0$, the desired period.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L880}{Stone--Weierstrass approximation by characters}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L922}{The nonnegative integral and the standard frame}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{212}.}
\begin{lemma}[Vanishing of periods of false lifts against small-block theta kernels]
\label{lem:c-false-kernel-period}
\emitthmsource
Use the descent pair and conditions on false lifts from \statementref{Lemma}{lem:c-false-hyperbolic-tower}. Decompose $I_n$ orthogonally as $I_N\oplus I_l$ with $2r+2N+3<n$, and let $B(h_1,h_2)$ be the block inclusion. Take a Weyl vector $\zeta$, unitary character $b_2$, and points $g\in \Ugrp(W)(\mathbb A)$ and $h_1\in \Ugrp(I_N)(\mathbb A)$. Suppose the finite point $\gamma$ is supported on $A$ and the small-block kernel datum $\phi_2$ is vacuum outside $\Sigma$. Then
\[
 \int_{[\Ugrp(I_l)]} \overline{\Theta^{W,I_l}_{a_W,b_2}(\phi_2;g,h_2)}
    \operatorname{coeff}_\zeta(\Xi)\bigl(B(h_1,h_2)(1,\gamma)\bigr)\,dh_2=0 .
\]
\end{lemma}

\begin{proof}
Put $Y=\overline{\operatorname{coeff}_\zeta(\Xi)}$ and $Y_1(h)=Y(h(1,\gamma))$. The hyperbolic tower lemma makes all admissible descents of $Y$ to $W\oplus\mathbb H^N$ vanish. The right translation $\gamma$ is the identity outside $\Sigma$, so moving it to the Weil datum preserves the vacuum condition. The same descents of $Y_1$ therefore vanish.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L75}{Descent and finite right translation}.}

Choose a large-block datum $\phi_1$ vacuum outside $\Sigma$ such that $C_1=\Theta^{W,I_N}_{a_W,b_2^{-1}}(\phi_1;g,h_1)\ne0$. The Weil operator at $(g,h_1)$ takes the vacuum to a nonzero vector, which is nonzero at some purely archimedean vector. Translate by this vector in the Heisenberg action and pull the translation back through $(g,h_1)$. The theta value is the nonzero value just chosen. The pulled-back translation is still zero at all finite places, preserving the vacuum condition.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L194}{A nonzero auxiliary kernel at the given point}.}

Let $\Phi=\phi_1\boxtimes\phi_2$ be the tensor datum for the target blocks and put $\theta(h)=\Theta^{W,I_n}_{a_W,1}(\Phi;g,h)$. By $b_2^{-1}b_2=1$ the second characters for the two blocks cancel. The function $Y_2=\theta Y_1$ is continuous, left rational-invariant, and right invariant under the standard integral level outside $\Sigma$. The vacuum data at those places make the kernel level invariant, $\Xi$ is fixed by that level, and the level elements commute with $\gamma$ by disjoint supports.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L251}{The level of the product function}.}

Take an admissible kernel datum $\Phi'$ on $\mathbb H^N$ and tensor $\Phi'$ with $\Phi$ on the source side. The hyperbolic-space unitary characters $\upsilon^N$ and $a_W$ multiply to the character on $W\oplus\mathbb H^N$. The source-side kernel product formula identifies the descent of $Y_2$ to $\mathbb H^N$ with the top descent of $Y_1$ using these tensor data, hence it vanishes. Thus all descents of $Y_2$ to $\mathbb H^N$ vanish. The block period criterion for hyperbolic descent gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L275}{Product kernel on the source side}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Periods/DescentVanishing.lean\#L922}{From hyperbolic descent to a block period}.}
\[
 \int_{[\Ugrp(I_l)]}Y_2(B(h_1,h_2))\,dh_2=0 .
\]

At the block point, the target-side product formula gives $\theta(B(h_1,h_2))=C_1\Theta^{W,I_l}_{a_W,b_2}(\phi_2;g,h_2)$. Take the nonzero constant $C_1$ outside the integral and conjugate to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L297}{Target-side factorization and cancellation of the nonzero factor}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{311}.}
\begin{lemma}[Vanishing of finite weighted periods for small-block Weyl pairings]
\label{lem:c-false-class-period}
\emitthmsource
Use the descent pair and false lift conditions of \statementref{Lemma}{lem:c-false-hyperbolic-tower}, with $I_n=I_N\oplus I_l$ and $2r+2N+3<n$. Take $x\in \Ugrp(I_n)(\mathbb A_f)$ and $h_1\in \Ugrp(I_N)(\mathbb A_f)$ supported on $A$. Write $\rho_l$ for the small-block conjugate Weyl representation and $\rho_n$ for the conjugate Weyl representation on the larger space containing $\Xi$. Let $C$ be a conjugate-linear map from the small-block Weyl module to the larger one satisfying
\[
 \rho_n(B(1,u))Cz=C\rho_l(u)z
 \qquad (u\in \Ugrp(I_l)_\infty).
\]
Let $\vartheta(h)$ be a Weyl-vector-valued function on the small block ($h\in \Ugrp(I_l)(\mathbb A_f)$). Suppose that in a fixed basis each coordinate of $\rho_l(u^{-1})\vartheta(h)$ is a constant times a conjugate theta kernel of $W,I_l$ evaluated at $(g,u,h)$. The coordinates may use different $g$, unitary characters, and data, all vacuum outside $\Sigma$. Then the function
\[
 f(h)=\langle C\vartheta(h),\Xi(B(h_1,h)x)\rangle_{\rm W}
\]
is left rational-invariant. For every subgroup $K$ of the standard level that fixes $f$ on the right, we have $\operatorname{ClSum}_{K}f=0$, where the class sum is weighted by reciprocal stabilizer orders.
\end{lemma}

\begin{proof}
Write $(e_i)$ for the small-block basis and $v_i(u,h)=c_i\overline{\Theta_i(g_i,u,h)}$ for the given coordinates. Apply the real action of $B(1,u^{-1})$ to the large-block value $\Xi$ and that of $u^{-1}$ to the small-block vector. Equivariance of $C$ and invariance of the Weyl inner product give
\[
 f(h)=\left\langle
   C\rho_l(u^{-1})\vartheta(h),
   \rho_n(B(1,u^{-1}))\Xi(B(h_1,h)x)
 \right\rangle_{\rm W}.
\]
By conjugate linearity of $C$ and of the inner product in its first variable, expansion gives
\[
 f(h)=\sum_i c_i\overline{\Theta_i(g_i,u,h)}
       \operatorname{coeff}_{C(e_i)}(\Xi)
          \bigl(B((1,h_1),(u,h))(1,x)\bigr).
\]
Each term is continuous and left rational-invariant on $\Ugrp(I_l)$. The theta kernel is left rational-invariant in the small-block variable and $B(1,\delta)$ maps rational points of the small block to rational points of the larger space, so the matrix coefficient is left rational-invariant as well. The formula also shows that the sum is independent of $u$, so $f$ is left rational-invariant.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L346}{Expanding the period in a Weyl basis}.}

Since $I_l$ is definite, each term is integrable on the compact quotient, and its quotient integral vanishes by \statementref{Lemma}{lem:c-false-kernel-period}. Right invariance of $f$ under $K$ makes the quotient integral equal to $\operatorname{ClSum}_K f$ times the reciprocal of the finite index of $K$ in the standard level. The factor is nonzero, so the weighted class sum vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L378}{From a quotient integral to a finite class sum}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{601}.}
\begin{lemma}[Vanishing of finite periods of false lifts against point forms]
\label{lem:c-false-point-period}
\emitthmsource
Use the descent pair and false lift conditions of \statementref{Lemma}{lem:c-false-hyperbolic-tower}, with $I_n=I_N\oplus I_l$ and $2r+2N+3<n$. At each selected place $v$ give a full-column-rank residue matrix $Y_v$ and in the first block give a row inclusion $e'$ of rank $r$. Let $A_0$ be the integral unitary point for the point form. At the selected places it maps the standard columns of the descent pair to $Y_v$. At the twisting places it matches the rows selected by $e'$ to the standard rows of the pair. It is the identity outside $A$. Let $x$ be supported at the selected places and $h_1$ be a finite unitary point of the first block.

Take a small-block kernel vector $\vartheta(h)$ with coordinates given by conjugate theta kernels of $W,I_l$ modulo $\mathfrak m$ with datum $\Psi$, where $\mathfrak m$ is supported inside $A$, and a conjugate-linear map $C$ equivariant for the small-block real unitary group. Let $K$ be a subgroup of the small-block standard level such that for each $k\in K$, $\Psi$ is invariant under left multiplication by $k^{-1}$ modulo $\mathfrak m$, and $x^{-1}B(1,k)x$ is integral and fixes $Y_v$ at each selected place. Then the point form $\mathcal P_h$ with value $C\vartheta(h)$ at $B(h_1,h)xA_0$ satisfies
\[
    \operatorname{ClSum}_{K}\bigl(h\mapsto
             \langle\mathcal P_h,\Xi\rangle\bigr)=0 .
\]
\end{lemma}

\begin{proof}
The evaluation formula for the point form writes this pairing as
\[
 \langle\mathcal P_h,\Xi\rangle=
 \left\langle C\vartheta(h),\Xi\bigl(B(h_1,h)xA_0\bigr)\right\rangle_{\rm W},
\]
Here $xA_0$ is still supported on $A$. In the standard Weyl basis, the finite datum in small-block coordinate $i$ is exactly $\Psi$ and the real datum is basis polynomial $i$. The modulus support gives the vacuum condition outside $\Sigma$. The real Weil action on the alphabet polynomials is the corresponding Weyl action, so translating the coordinates of the kernel vector agrees with translating the real point of the theta kernel. The conditions of \statementref{Lemma}{lem:c-false-class-period} hold except for right invariance under $K$, which we now check.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L402}{The Weyl kernel vector and its real translates}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L646}{Evaluation formula for the point form}.}

Take $k\in K$. Right translation of the kernel changes $\Psi(T)$ to $\Psi(k^{-1}T)$ and fixes the kernel vector. Put $Q=x^{-1}B(1,k)x$. At each selected place $Q$ fixes $Y_v$ and $A_0$ maps the standard columns to $Y_v$, so $A_0^{-1}QA_0$ fixes the standard columns. At each twisting place $x=1$ and $Q$ is block diagonal with identity in the first block. It fixes the rows specified by $e'$, hence its conjugate by $A_0$ fixes the standard rows of the descent pair. The column and row conditions together ensure that $A_0^{-1}QA_0$ fixes $\Xi$, so $h\mapsto hk$ leaves the second pairing term unchanged. Right invariance under $K$ gives vanishing of the weighted class sum.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L558}{Stability of the standard columns and rows}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L619}{Vanishing of the point-form period}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean}{705}.}
\begin{lemma}[Vanishing of periods of Cartan product forms on split lattices]
\label{lem:c-false-divided-period}
\emitthmsource
Use the descent pair and false lift conditions of \statementref{Lemma}{lem:c-false-hyperbolic-tower}. Take a splitting $I_n=I_N\oplus I_l$ satisfying $2r+2N+3<n$ and suppose the standard columns of the descent pair lie in the first block. Give the split lattice $L$ at finite point $\gamma_L$. Let $\mathfrak m$ be the square of the chosen level ideal and $K$ the principal congruence level of $\Ugrp(I_l)$ modulo $\mathfrak m$. Take a large-block finite point $h_1$ and positive-weight Weyl vector $y$. Let $\vartheta(h)$ be the negative-weight conjugate theta kernel vector of $W,I_l$ modulo $\mathfrak m$ with arbitrary finite datum and small-block unitary character. Then the product form $\mathcal F_h$ supported on the class of $B(h_1,h)\gamma_L$ and taking value $y\cdot\overline{\vartheta(h)}$ there satisfies
\[
    \operatorname{ClSum}_K\bigl(h\mapsto
             \langle\mathcal F_h,\Xi\rangle\bigr)=0 ,
\]
where $\cdot$ denotes the Cartan product.
\end{lemma}

\begin{proof}
Define $C(z)=y\cdot\bar z$. For a real small-block unitary point $u$ the conjugate Weyl representation on the larger space acts by $\overline{B(1,u)}$. The Cartan product formula splits the action between the positive- and negative-weight Schur factors. The positive-weight factor only uses the first-block columns, so it fixes $y$. The negative-weight factor uses the second-block columns of the inverse transpose. By $u^{-1}=u^*$ we have $(\bar u)^{-\mathsf T}=u$, so the action on $\bar z$ is the conjugate of the small-block conjugate Weyl action on $z$. Hence
\[
     \rho_n(B(1,u))C(z)=C(\rho_l(u)z),
\]
The columns in the head and tail are the positive- and negative-weight columns specified by the splitting.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L738}{Archimedean equivariance of the Cartan product}.}

At the finite places $\gamma_L$ is supported at the selected places. For any $k\in K$, $B(1,k)$ is the identity modulo the square of the chosen level, fixing the kernel datum modulo $\mathfrak m$. The split-lattice condition makes $\gamma_L^{-1}B(1,k)\gamma_L$ integral and the identity modulo the chosen level. At the twisting places $\gamma_L=1$, so this conjugate still fixes the first-block standard rows. Stability of the columns and rows ensures that it fixes $\Xi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L675}{Conjugation stability on the split lattice}.}

The pairing with the product form equals $\langle C\vartheta(h),\Xi(B(h_1,h)\gamma_L)\rangle_{\rm W}$, which is fixed by $K$. The kernel Weyl coordinates satisfy the vacuum and real translation conditions of \statementref{Lemma}{lem:c-false-class-period}, so the weighted class sum vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L402}{Coordinate check and right level invariance}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L718}{The split-lattice period}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{903}.}
\begin{lemma}[Vanishing of theta slices for false lifts]
\label{lem:c-false-slice}
\emitthmsource
Fix step $j$, twist $\vartheta$, and a split place $w$ outside the level, so $w$ lies outside the selected and twisting places and their conjugates. Let $\Xi$ be a false lift at $w$. Thus it belongs to the image of the good-part projector $e_0$, is orthogonal to the single-step good-form lift, and is annihilated by the Hecke polynomial operator at $w$ evaluated at the lift root.
Write $V_j=V''\oplus V^\circ$. Take a split lattice (\emph{divided lattice}) defined by a finite unitary point $h_L$ that is the identity outside the selected places and their conjugates. At the selected places the lattice lies between $\varpi$ times the standard lattice and the standard lattice. Give $h\in \Ugrp(V'')(\mathbb A_f)$, a positive-weight Weyl vector $y$, a point $g\in \Ugrp(W_j)(\mathbb A)$, and arbitrary small-block theta data $\Psi$ modulo $\varpi^2$ with small-block character $b_1$. Let $k(g,h^\circ)$ be the conjugate theta kernel vector formed using the negative-weight Weyl basis polynomials, and put $\Theta_{g,c}=\overline{k(g,h_c^\circ)}$, where $h_c^\circ$ represents the class $c$ of $V^\circ$ at principal congruence level modulo $\varpi^2$. Then
\[
 \sum_c
 \bigl\langle y\cdot\Theta_{g,c},\,
      \Xi\bigl((h,h_c^\circ)h_L\bigr)\bigr\rangle_{\rm W}=0 ,
\]
where $(h,h_c^\circ)$ is the block diagonal point, $\cdot$ the Cartan product, and $\langle\ ,\ \rangle_{\rm W}$ the Weyl inner product.
\end{lemma}

\begin{proof}
First check the descent conditions. Since $e_0$ is a self-adjoint idempotent, $e_0\Xi=\Xi$. Let $u_\vartheta^{\rm full}$ be the lift from the full principal-level space to $V_j$. For any source form $z$ at this level, compatibility of $e_0$ with the lift puts $e_0u_\vartheta^{\rm full}z$ in the image of the good-form lift. Hence
\[
 \langle u_\vartheta^{\rm full}z,\Xi\rangle
 =\langle e_0u_\vartheta^{\rm full}z,\Xi\rangle=0.
\]
These pairings test normalized theta descent, so descent of $\Xi$ vanishes. Hyperplane sums vanish by \statementref{Lemma}{lem:c-false-hyperplane}. The Hecke condition is part of the false-lift definition. Nontriviality of each twisting residue character follows from the definition of the twist modulus.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Norms/AdjointThetaLift.lean\#L884}{Adjoint criterion for vanishing of descent}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L829}{The good-part projector, orthogonality, and descent}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L846}{Residue characters at the twisting places}.}

\statementref{Lemma}{lem:c-false-fourier-block-period} requires $2r_0+2\operatorname{rk}(V'')+3<\operatorname{rk}(V_j)$. By $\operatorname{rk}(V'')=r_0+9m+1$ and $\operatorname{rk}(V_j)=6r_0$ it suffices to show $18m+5<2r_0$, which follows from $100m+9<k\le r_0$. The three vanishing conditions above allow \statementref{Lemma}{lem:c-false-hyperbolic-tower} to propagate vanishing along the hyperbolic tower (\emph{hyperbolic theta tower}) to $W_j$ with $\operatorname{rk}(V'')$ hyperbolic planes adjoined. Multiplying by the small-block theta kernel and applying \statementref{Lemma}{lem:c-false-fourier-block-period} then gives vanishing of the block periods.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ExchangeData.lean\#L442}{Ranks and scales}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L127}{Propagation of vanishing along the hyperbolic tower}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L222}{From descent to vanishing of block periods}.}

Apply \statementref{Lemma}{lem:c-false-divided-period} to $h_L$, the small-block kernel modulo $\varpi^2$, and the conjugate-linear map $z\mapsto y\cdot\bar z$. Its archimedean equivariance follows from the Cartan product action, with the identity on the large block and inverse transpose, hence conjugation on the unitary group, on the small block. At the finite places the small-block kernel is invariant under principal congruence level modulo $\varpi^2$. Block conjugation by $h_L$ takes this level to one fixing $\Xi$. Outside the selected places and their conjugates the kernel data are integral vacuum and $h_L$ is the identity. Hence the weighted class sum of $h_c^\circ\mapsto\langle y\cdot\Theta_{g,c},\Xi((h,h_c^\circ)h_L)\rangle_{\rm W}$ vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/FalseLifts/PeriodsOfFalseLifts.lean\#L718}{Period on the split lattice and principal congruence level}.}

The small-block principal congruence level modulo $\varpi^2$ is contained in the kernel of the level at the selected places and the small-block rank is at most $t\le2n_m$. Thus every stabilizer in the class sum is trivial. The pairing of a product form supported on one class with $\Xi$ is the Weyl inner product at that class, so the weighted class sum is the ordinary sum in the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftChains.lean\#L535}{Trivial stabilizers in the kernel at the selected places}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L935}{Writing the period as a sum of slices}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{949}.}
\begin{lemma}[Vanishing of the pairing of the gluing adjoint of a false lift with the small-block kernel]
\label{lem:c-false-theta-pairing}
\emitthmsource
Fix step $j$, twist $\vartheta$, and split place $w$ outside the level. If $\Xi$ is a false lift at $w$, then for every gluing choice $i$ and every $g\in \Ugrp(W_j)(\mathbb A)$,
\[
 K^\circ\bigl((G_\vartheta^*\Xi)_i;g\bigr)=0 ,
\]
where $K^\circ$ is the small-block theta pairing in the common period lift.
\end{lemma}

\begin{proof}
Fix $i,g$. Let $\Theta_{g,c}$ be the Weyl vector for the small-block pairing, with finite datum the indicator of the standard inclusion modulo $\varpi^2$ and small-block character $\upsilon^{m/2-j}$. Form the tuple $\eta$ with value $\eta_{i,c}=\Theta_{g,c}$ in component $i$ and zero in the other components. The small-block theta pairing is conjugate-linear in the tuple. Expanding the kernel in the negative-weight Weyl basis gives\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/ProductsSpan.lean\#L709}{Definition of the small-block kernel pairing}.}
\[
 \overline{K^\circ((G_\vartheta^*\Xi)_i;g)}
 =\sum_c\langle\Theta_{g,c},(G_\vartheta^*\Xi)_{i,c}\rangle_{\rm W}
 =\langle\eta,G_\vartheta^*\Xi\rangle .
\]

Expand the right side of the gluing adjoint formula and sum first over the small-block level classes $c$. For a fixed large-block representative $h$, the inner sum for component $i$ is
\[
 \sum_c
 \bigl\langle \phi''_{\vartheta,i}(h)\cdot\Theta_{g,c},
       \Xi((h,h_c^\circ)h_i)\bigr\rangle_{\rm W},
\]
Here $h_i$ is the glued lattice basis matrix. Apply \statementref{Lemma}{lem:c-false-slice} with positive-weight vector $\phi''_{\vartheta,i}(h)$ and the split lattice of gluing choice $i$. The inner sum vanishes, and the other components contribute zero because $\eta$ is zero there. Thus the whole adjoint pairing vanishes. Conjugating gives the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L370}{Class-sum expansion of the gluing adjoint}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/ComparisonOperator/GluingMaps.lean}{1053}.}
\begin{lemma}[The glued period lift is orthogonal to false lifts]
\label{lem:c-false-orthogonality}
\emitthmsource
Fix step $j$ and twist $\vartheta$. For each good form $y$ on $W_j$, the glued period lift $G_\vartheta P^\circ y$ is orthogonal to the false lift space at every split place outside the level.
\end{lemma}

\begin{proof}
Fix a split place $w$ outside the level and a false lift $\Xi$ there. Use $G_\vartheta^*\Xi$ as the test tuple in the period-lift pairing formula to obtain
\[
 \begin{aligned}
 \langle\Xi,G_\vartheta P^\circ y\rangle
 &=\langle G_\vartheta^*\Xi,P^\circ y\rangle\\
 &=\sum_i a_i\int_{[\Ugrp(W_j)]}
    y(g)F_i(g)K^\circ\bigl((G_\vartheta^*\Xi)_i;g\bigr)\,dg .
 \end{aligned}
\]
By \statementref{Lemma}{lem:c-false-theta-pairing} the small-block kernel pairing in the integrand vanishes at each point $g$, so the inner product is zero. This holds for every split place $w$ outside the level and all its false lifts.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L1038}{Pairing formula for the common period lift}.}
\end{proof}

\section{The comparison operator, orthogonal compression, and single-step heights}
\label{sec:c-compression}

Equation~\eqref{eq:c-compression} uses orthogonal compression to reduce the determinant of the lift to a determinant of the comparison operator on the target. Finite-place denominators and archimedean norms enter the same height estimate through this formula.

\thmsource{Lean source: \leansourcelink{src/New/OneLift/LiftVolumeHeight.lean}{544}.}
\begin{lemma}[Pairing identity, integrality, and norm of the comparison operator]
\label{lem:c-comparison-operator}
\emitthmsource
Fix the lift at step $j$. Let $u_\vartheta$ be the single-step lift of good forms with twist $\vartheta$, $G_\vartheta$ its gluing map, $n_{\rm aut}$ the common multiple of the stabilizer orders, and $h_-$ the hook-length product for the negative weight, and put
\[
 U_\vartheta=n_{\rm aut}h_-^2G_\vartheta G_\vartheta^*,
 \qquad
 \rho_\vartheta=\frac{\mathcal E_j(\vartheta)}{\mathcal E_j(1)},
 \qquad A=fmb\ell^2 .
\]
Then all $\rho_\vartheta$ are nonzero and there is a positive definite operator $U^\circ$ independent of the twist, satisfying $u_\vartheta^*U_\vartheta u_\vartheta=\rho_\vartheta U^\circ$. Also, $U_\vartheta$ maps the lift image into the orthogonal complement of the false lifts and preserves integrality at each finite place not dividing the twisted level norm. For each complex automorphism $\sigma$ we have
\[
 \|U_1 z\|_\sigma^2\le e^{6A}\|z\|_\sigma^2 .
\]
Here a false lift is a form orthogonal to the lift image and satisfying the same good-part projection and test Hecke polynomial conditions.
\end{lemma}
\begin{proof}
\emph{Pairing identity.}
Let $c_\vartheta$ be the gluing normalization factor, nonzero by \statementref{Lemma}{lem:c-period-factor}, and $P^\circ$ the common period lift. \statementref{Lemma}{lem:c-period-adjoint} and the formula for the modulus of the normalization factor give
\[
 G_\vartheta^*u_\vartheta=c_\vartheta^{-1}P^\circ,
 \qquad
 \rho_\vartheta=|c_1|^2/|c_\vartheta|^2 ,
\]
and hence
\[
 u_\vartheta^*U_\vartheta u_\vartheta
  =\frac{n_{\rm aut}h_-^2}{|c_\vartheta|^2}(P^\circ)^*P^\circ
  =\rho_\vartheta U^\circ,\qquad
 U^\circ=\frac{n_{\rm aut}h_-^2}{|c_1|^2}(P^\circ)^*P^\circ .
\]
By \statementref{Lemma}{lem:c-period-injective}, every nonzero $y$ satisfies $\langle y,U^\circ y\rangle>0$. By $U_\vartheta u_\vartheta y=n_{\rm aut}h_-^2 c_\vartheta^{-1}G_\vartheta P^\circ y$ and \statementref{Lemma}{lem:c-false-orthogonality}, the image is orthogonal to the false lifts.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/LiftVolumeHeight.lean\#L218}{Adjoint gluing identity}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/ComparisonOperator/GluingMaps.lean\#L1056}{Orthogonality of the period lift to false lifts}.}

\emph{Finite-place integrality.}
Choose a tight frame $(e_a)_a$ for tuples of forms on the small space, satisfying $\sum_a\langle e_a,v\rangle e_a=h_-^2v$. Put $x_a=G_\vartheta e_a$. For any $\phi$,
\[
 U_\vartheta\phi=\sum_a n_{\rm aut}\langle x_a,\phi\rangle x_a .
\]
Fix a twist $\vartheta$ with level norm coprime to $p$. Choose class representatives integral above $p$ and take the corresponding tight frame, whose Weyl coordinates are integral. \statementref{Lemma}{lem:c-gluing-integrality} gives integrality of the gluing map, so $x_a$ is integral at $\iota$ and the conjugate place $\bar\iota$. For a form $\phi$ integral at $\iota$, compute the inner product by its class sum. The factor $n_{\rm aut}$ clears the stabilizer weight denominators. The left vector is integral at $\bar\iota$ and the right at $\iota$, so each pairing coefficient $n_{\rm aut}\langle x_a,\phi\rangle$ is integral at $\iota$. Thus the right side is an integral linear combination of integral vectors.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/LiftVolumeHeight.lean\#L349}{The tight frame and finite-place integrality}.}

\emph{Conjugate norms.}
Take the unshifted tight frame, in which the squared tuple norm of each $e_a$ under $\sigma$ is at most $h_-^2$. \statementref{Lemma}{lem:c-gluing-norm} gives $\|G_1v\|_\sigma^2\le e^{2A}\|v\|_\sigma^2$ for any tuple $v$. Let $C$ count the frame indices and $N$ the coordinate blocks of a tuple. The normalized class number and hook-length bounds give $N(Cn_{\rm aut}h_-^2)^2\le e^{2A}$. Put $c_a=n_{\rm aut}\langle G_1e_a,\phi\rangle$ and write $\sigma^\#=c\circ\sigma\circ c$, with $c$ denoting complex conjugation. Cauchy--Schwarz for the Weyl norm and the gluing bounds under all conjugations give
\[
 |\sigma(c_a)|\le n_{\rm aut}\|G_1e_a\|_{\sigma^\#}\|\phi\|_\sigma
             \le n_{\rm aut}h_-e^A\|\phi\|_\sigma .
\]
The frame norm in each coordinate block is at most $h_-$, so the norm of $\sum_a c_a e_a$ in each block is at most $Cn_{\rm aut}h_-^2e^A\|\phi\|_\sigma$. Square and sum over the $N$ blocks to get $\|\sum_a c_a e_a\|_\sigma^2\le e^{4A}\|\phi\|_\sigma^2$. Then use $U_1\phi=G_1(\sum_a c_a e_a)$ and apply the gluing bound again.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/LiftVolumeHeight.lean\#L438}{Class number, hook-length, and gluing norm bounds}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/LiftVolumeHeight.lean}{618}.}
\begin{lemma}[The Gram determinant and compression of the comparison operator]
\label{lem:c-compression-identity}
\emitthmsource
Suppose $U_\vartheta$ satisfies the comparison operator conditions. Write $Z_j(\vartheta)=\det(u_\vartheta^*u_\vartheta)$, let $\pi_\vartheta$ be orthogonal projection onto $\operatorname{im}u_\vartheta$, and let $D_\vartheta=\pi_\vartheta U_\vartheta|_{\operatorname{im}u_\vartheta}$ and $\Delta(\vartheta)=\det D_\vartheta$. If $r$ is the dimension of the good-form space, there is a nonzero constant $c$ such that
\begin{equation}
 Z_j(\vartheta)\Delta(\vartheta)=c\,\rho_\vartheta^r
 \qquad\text{for each }\vartheta .
\label{eq:c-compression}
\end{equation}
\end{lemma}
\begin{proof}
Injectivity of $u=u_\vartheta$ gives an isomorphism $e$ onto its image. Since $u^*$ is zero on the orthogonal complement of $\operatorname{im}u$, we have $u^*=u^*\pi_\vartheta$. Using the range condition on $u$ gives
\[
 u^*U_\vartheta u=(u^*u)\,e^{-1}D_\vartheta e .
\]
Take determinants. Invariance under conjugation makes the determinant on the left exactly $Z_j(\vartheta)\Delta(\vartheta)$. The comparison operator pairing identity also identifies the left side with $\rho_\vartheta U^\circ$. Positive definiteness of $U^\circ$ makes its kernel zero, so take $c=\det U^\circ\ne0$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/OneLift/LiftVolumeHeight.lean}{722}.}
\begin{lemma}[Height of the ratio of single-step Gram determinants]
\label{lem:c-single-volume-height}
\emitthmsource
If $(\vartheta_\iota)_\iota$ is a regular $m$-tuple family of twists, then for each $1\le j\le m$,
\begin{equation}
 \operatorname{ht}\left(\left(\frac{Z_j(1)}{Z_j(\vartheta_\iota)}\right)_\iota\right)
 \le rk(\ell B_0-\mathcal D),
\label{eq:c-single-volume}
\end{equation}
where $Z_j(\vartheta_\iota)$ is the Gram determinant at step $j$ using $\vartheta_\iota^j$.
\end{lemma}
\begin{proof}
Take the comparison operator of \statementref{Lemma}{lem:c-comparison-operator} and keep the notation $\Delta(\vartheta)$ of \statementref{Lemma}{lem:c-compression-identity}, using a single-step twist as parameter. The good-form spaces at every step have dimension $r$. Write $A=fmb\ell^2$ and fix $j$. \statementref{Definition}{def:regular-twist-family} gives logarithmic budgets $(\beta_p)_p$ such that $\sum_p\beta_p\le B_0$ on every finite set of primes, with the projection denominator condition at $\iota$ for the single-step twist $\vartheta=\vartheta_\iota^j$ holding with $\beta_p$.

\emph{Determinant of the compression at finite places.}
Fix $p$ and $\iota$. The projection denominator condition gives an operator $\Lambda$ on the lift image satisfying $|\iota(\det\Lambda)|_p\ge e^{-rr_0\beta_p}$, by the first projection bound of \statementref{Lemma}{lem:c-local-twist}, which uses the determinant estimate of \statementref{Lemma}{lem:c-clearing-determinant}. On lifted vectors integral at $\iota$, the operator $U_\vartheta$ preserves integrality and puts them in the orthogonal complement of the false lifts. Thus $\Lambda D_\vartheta$ takes integral lifts to integral lifts. Let $\alpha$ be an eigenvalue of $\Lambda D_\vartheta$ and $z$ a nonzero eigenvector. Scale $z$ to have $p$-adic Weyl gauge exactly one, using class representatives integral above $p$ and normalizing the maximum coordinate absolute value to $1$. These coordinates test integrality, so integrality of $\alpha z$ in the same coordinates implies $|\iota(\alpha)|_p\le1$. Multiplying the eigenvalues with multiplicities gives $|\iota(\det(\Lambda D_\vartheta))|_p\le1$. Dividing by $\det\Lambda$ yields
\[
 |\iota(\Delta(\vartheta_\iota^j))|_p\le e^{rr_0\beta_p}.
\]

\emph{The determinant for the trivial twist at infinity.}
Let $\alpha$ be an eigenvalue of $D_1$ and $z$ a nonzero eigenvector. Since $U_1 z$ is orthogonal to the false lifts, projecting it onto the genuine lift image is contractive for the squared norm under every $\sigma$. Thus
\[
 |\sigma(\alpha)|^2\|z\|_\sigma^2
   =\|\pi_1 U_1 z\|_\sigma^2\le\|U_1 z\|_\sigma^2
   \le e^{6A}\|z\|_\sigma^2 ,
\]
Contractivity under conjugation follows from the good-part projector and the characterization of admissible lift directions by the Hecke polynomials at split places outside the level.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/LiftVolumeHeight.lean\#L581}{Contractivity of the conjugate projection}.}
Use $\|z\|_\sigma^2>0$ and multiply over all eigenvalues to obtain $|\sigma(\Delta(1))|\le e^{3rA}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/LiftVolumeHeight.lean\#L652}{The two determinant bounds}.}

By \statementref{Lemma}{lem:c-compression-identity} all $\Delta(\vartheta)$ are nonzero. Use $\Delta(1)$ as common multiplier, $3rA$ as archimedean budget, and $rr_0\max(\beta_p,0)/\log p$ as finite-place budget for each prime $p$. The sum of $\max(\beta_p,0)$ on a finite set of primes equals the sum of $\beta_p$ over its nonnegative subset, and so is at most $B_0$. Hence the family $\Delta(\vartheta_\iota^j)/\Delta(1)$ has height at most $r(3A+r_0 B_0)$.

By $\rho_1=1$, dividing the two instances of the compression identity gives
\[
 \frac{Z_j(1)}{Z_j(\vartheta_\iota)}
   =\frac{\Delta(\vartheta_\iota^j)}{\Delta(1)}
       \left(\rho_{\vartheta_\iota^j}^{-1}\right)^r .
\]
\statementref{Lemma}{lem:c-hecke-product-height} bounds the height of the inverse Hecke value ratio, so the displayed expression has height at most
\[
 r\bigl(3A+r_0 B_0+10mx_1+k(6B_0-\mathcal D)\bigr).
\]
Finally substitute the admissible-scale inequality $3A+(r_0+6k)B_0+10mx_1\le k\ell B_0$ to get $rk(\ell B_0-\mathcal D)$.
\end{proof}

\chapter{Selmer Twists and Congruence Denominators}
\label{chap:congruences}

\begin{chapterguide}
To compare the Gram determinants step by step in \statementlink{thm:long-forms}{Theorem~C}, the first $m$ powers of one twist must control the inverse Hecke value ratios and both kinds of projection denominators. This chapter first chooses twists using Selmer conditions with finite coefficients and specialization at roots of unity. It then constructs denominator-clearing operators using Hecke trace relations at auxiliary places and Ribet elements.
\end{chapterguide}

\section{Crystalline conditions and regularity}
\label{sec:c-regularity}

\thmsource{Lean source: \leansourcelink{src/New/Determinant/Twist/FitTwists.lean}{229}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GaloisRep/Main/SelmerModules.lean\#L143}{Definition of the Selmer module}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/LocalLoss/Basic.lean\#L518}{Crystalline linear relations}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/Twist/FitTwists.lean\#L182}{Denominator conditions for the two projections}.}
\begin{definition}[Crystalline Selmer modules and regular families of twists]
\label{def:regular-twist-family}
\emitthmsource
Given a lattice in an $\ell$-adic Galois representation and a coefficient module, impose the prescribed unramified and vanishing conditions and the crystalline linear relations above $\ell$ on the locally constant Galois $1$-cocycles. The resulting submodule is the crystalline Selmer module (\emph{crystalline Selmer module}). The crystalline relations come from integral crystalline cocycles on the corresponding decomposition groups. For the local cohomological setting, see Bloch--Kato~\cite[\S~3]{BlochKato1990}.
A family $(\theta_\iota)$ is a regular family of twists (\emph{regular family of twists}) if for each prime $\ell$ and $\ell$-adic isomorphism $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_\ell$ it specifies an $m$-fold twist $\theta_\iota$ with the following properties.
\begin{itemize}
\item The modulus norm of each $\theta_\iota$ is coprime to the corresponding $\ell$. For fixed $1\le j\le m$, ramified critical pair $p$, and sign $s=\pm1$, the inverse ratio $\bigl(\operatorname{ratio}_p(\theta_\iota^j,s)^{-1}\bigr)_\iota$ of partial $L$-values has height at most $x_1$.
\item For every $1\le j\le m$ there are local logarithmic budgets $(\gamma_\ell)_\ell$ satisfying $\sum_{\ell\in T}\gamma_\ell\le B/(mk)$ on every finite set $T$ of primes. At each $\iota$, with budget $\gamma_\ell$, the twist $\theta_\iota^j$ satisfies the two denominator conditions in \statementref{Lemma}{lem:c-local-twist}: the determinant bound for a denominator-clearing operator on the single-step image of good forms and the projection pairing bound for test forms on the rank-one lift line of a main critical pair.
\end{itemize}
\end{definition}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/TwistingTheorem.lean}{185}.}
\begin{lemma}[From the abstract Selmer length bound to crystalline conditions]
\label{lem:c-selmer-base-change}
\emitthmsource
Fix admissible data $D$, prime $\ell$, and the absolute Galois group $G_E$ of $E$. Write $S_\ell$, $S_M$, and $S_0$ for the sets of places above $\ell$, $M=p_0p_1$, and $\ell MN$, respectively.
Let $T$ be a Selmer datum (\emph{Selmer datum}) for $S_0$. Its $\mathcal O$-lattice gives a model $\rho_T$ of the representation $R$, the unramified condition excludes exactly the set $S_\ell\cup S_M$, and the local test relations are the crystalline relations of $\rho_T$ on $S_\ell$. Write $\gamma$ for the inertia element used in the vanishing condition for $T$, with $\rho_T(\gamma)=\zeta I$ and $\zeta-1$ a unit.
Let $Q$ be an auxiliary set for $S_0$, so each place has prime norm, $Q$ and $\bar Q$ are disjoint, and both avoid $S_0$.
Suppose $\psi$ is induced via $x\mapsto x/\bar x$ by an idèle class character modulo $Q$ and is trivial on the decomposition groups at places of $S_\ell$. Suppose the normalized length of the abstract twisted Selmer module $\mathrm{Sel}_Q(T,\psi;\mathcal O')$ is at most $b$ over every sufficiently large coefficient ring $\mathcal O'\supseteq\mathcal O$. Then for every sufficiently large $\mathcal O'$ there is a lattice in $\psi R$ on which $\gamma$ still acts by $\zeta I$, and the crystalline Selmer module (\emph{crystalline Selmer module}) with coefficients $\operatorname{Frac}(\mathcal O')/\mathcal O'$ has normalized length at most $b$. This module is unramified outside $S_\ell\cup S_M\cup Q\cup\bar Q$, satisfies the crystalline relations on $S_\ell$, and vanishes at $\gamma$. Lengths are normalized so that $\mathcal O'/\ell$ has length $1$.
\end{lemma}
\begin{proof}
Take $\mathcal O'$ as in the hypotheses, extend coefficients of $\rho_T$ to $\mathcal O'$, and twist by $\psi$. Write $\rho'$ for the resulting lattice representation.
The element $\gamma$ lies in the inertia group of a place of $S_0$ outside $Q\cup\bar Q$. Thus $\psi(\gamma)=1$ and $\rho'(\gamma)=\zeta I$, and $\zeta-1$ remains a unit after extending coefficients.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L170}{Action of the distinguished inertia element}.}

Compare the crystalline relations. Fix $w\mid\ell$. Since $\psi$ is trivial on the decomposition group at $w$, there $\rho'$ is just the scalar extension of $\rho_T$. For every $\mathcal O$-linear functional $L\colon\mathcal O'\to\mathcal O$, the coordinatewise map $L$ is equivariant. Equivariant linear maps preserve crystalline local cocycles. Thus if $z$ is a crystalline cocycle for $\rho'$ and $R_0$ is a crystalline relation for $\rho_T$, the scalar-extended relation $R_0'$ evaluated on $z$ satisfies
\[
 L\bigl(R_0'(z)\bigr)=R_0(L\circ z)=0
\]
in every coordinate. Because $\mathcal O'$ is a finitely generated torsion-free module over the discrete valuation ring $\mathcal O$, $\mathcal O'$ is finite free over $\mathcal O$. The functionals therefore separate vectors and give $R_0'(z)=0$. The scalar extensions of the original crystalline relations belong to the new set of crystalline relations, and the vanishing relation $z(\gamma)=0$ is preserved by extension.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L73}{Scalar extension of the crystalline relations}.}

Both Selmer modules use the same exceptional set $S_\ell\cup S_M\cup Q\cup\bar Q$ and divisible coefficients. The crystalline Selmer module satisfies all relations imposed on the abstract twisted Selmer module. It is thus a submodule and its normalized length is at most $b$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L153}{Selmer module relations and monotonicity of length}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/TwistingTheorem.lean}{239}.}
\begin{lemma}[Valuation budget for ratios at the chosen prime]
\label{lem:c-selmer-level-prime-loss}
\emitthmsource
Fix admissible data and a prime $\ell$. Let $G_0$ be the product of $|\mathrm{GL}_{r_0t}(\mathbf k_w)|$ at the selected places $w$ and $f$ the number of archimedean places. Put
\[
 c=(4f+3)r_0 v_\ell(G_0),\qquad e_\ell=c+2^{-\ell}.
\]
Normalize valuations of positive integers by $v_\ell(\ell)=1$. Then for each of the two principal-level primes $p_i$,
\[
 4v_\ell(p_i-1)+2^{-\ell}\le e_\ell .
\]
\end{lemma}
\begin{proof}
Choose a selected place $w$ above $p_i$, with residue field $\mathbf k_w$ of size $p_i$. Embed $\mathbf k_w^\times$ in $\mathrm{GL}_{r_0t}(\mathbf k_w)$ as diagonal matrices that act by multiplication on the first coordinate alone. By Lagrange's theorem $p_i-1$ divides the group order and hence $G_0$. Also $f,r_0\ge1$ gives $4\le(4f+3)r_0$. Take $\ell$-adic valuations, multiply by $4$, and add $2^{-\ell}$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/GaloisRepresentations/AttachedRepresentations.lean\#L217}{Valuation bound for a power of a principal-level prime minus one}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/TwistingTheorem.lean}{291}.}
\begin{lemma}[Common coefficient ring for Selmer lattices]
\label{lem:c-selmer-torsion-level}
\emitthmsource
Fix $D,\ell,\iota\colon\mathbb C\simeq\overline{\mathbb Q}_\ell$ and a finite family of representations $(R_i)_i$ satisfying the main-summand conditions, of ranks $n_i\le r_0$. Write $S_\ell,S_M,S_0$ for the sets of places above $\ell$, $M$, and $\ell MN$, respectively. Choose a selected place $w_0$ in $S_M\setminus S_\ell$ and let $g_0$ be a tame inertia generator there. Write
\[
 c=(4f+3)r_0v_\ell(G_0).
\]
There is a common coefficient ring $\mathcal O$ such that each $R_i$ has a Selmer lattice for $(S_0,g_0)$, with ramification allowed at $S_\ell\cup S_M$, crystalline local relations on $S_\ell$, and normalized error satisfying $\beta_i\le c$. Moreover, with $a=\operatorname{length}_{\mathcal O}(\mathcal O/\ell)$,
\[
 \beta_i+1<c+2,\qquad
 \#\mathbf k_{\mathcal O}>2n_i(c+2)a+1
 \quad\hbox{for every }i.
\]
\end{lemma}
\begin{proof}
For each fixed $R_i$, the main-summand lattice theorem gives the desired Selmer datum over every sufficiently large $\mathcal O$. The coefficient rings are integer rings of finite Galois extensions in $\overline{\mathbb Q}_\ell$ ordered by inclusion. The error in the theorem has a global term, local terms for the places in $S_M\setminus S_\ell$, and two determinant terms for $g_0$ and the inverse of its complex conjugate.
The global term is at most $n_i v_\ell(G_0)$. There are at most $4f$ local terms each at most $n_i v_\ell(G_0)$, and each determinant term has the same bound. Thus
\[
 \beta_i\le (4f+3)n_i v_\ell(G_0)\le c .
\]
The inertia element used for vanishing can differ from the first auxiliary input $g_0$. It acts by a scalar in inertia at the principal level away from $\ell$, and the square of the scalar differs from $1$ by a unit.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/MainSummands.lean\#L155}{Global term}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/MainSummands.lean\#L237}{Local terms and the determinant term at the first place}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/MainSummands.lean\#L294}{Constructing the lattice and its crystalline local conditions}.}

Since the index set is finite, choose a lower bound on the coefficient ring so all lattices can be constructed over it. Then enlarge the unramified degree, for example by composing with an unramified extension of sufficiently large degree. Keep the absolute ramification index $a$ fixed and make the residue field size greater than $2r_0(c+2)a+1$. By $n_i\le r_0$ and
$\operatorname{length}_{\mathcal O}(\mathcal O/\ell^{c+2})=(c+2)a$, the resulting $\mathcal O$ satisfies all residue-field conditions. Finally $\beta_i\le c$ gives $\beta_i+1<c+2$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/LargeResidueField.lean\#L125}{Arbitrarily large residue fields}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/LValueSystems.lean}{384}.}
\begin{lemma}[Bounding ratios of critical values by Stickelberger specialization]
\label{lem:c-selmer-ratio-transfer}
\emitthmsource
Fix admissible data, a prime $\ell$, and $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_\ell$. Let $w_0$ be a selected place away from $\ell$, $g_0$ a tame inertia generator there, and $S_0$ the places above $\ell MN$. Let $p=(\nu,z)$ be a ramified critical pair (\emph{ramified critical pair}), with $s=\pm1$. There is a Stickelberger system (\emph{Stickelberger system}) for $(S_0,g_0)$. Write $\Theta_Q$ for its group ring elements at the various moduli and $\beta_Y$ for its error. It has the following property.
Let $Q$ be an auxiliary set of places for $S_0$ and $\xi$ a twist modulo $Q$. Suppose the Galois character $\psi$ attached to $\xi^{-1}$ is induced via $x\mapsto x/\bar x$ by an idèle class character modulo $Q$ and is trivial on the decomposition groups at the places above $\ell$. Then for any $c\in[0,\infty]$,
\[
 v_\ell^+(\psi(\Theta_Q))\le\beta_Y+c
 \quad\Longrightarrow\quad
 v_\ell^+\bigl(\iota(\operatorname{ratio}_{p}(\xi,s))\bigr)
 \le4v_\ell(\mathrm Nw_0-1)+c .
\]
where $v_\ell^+(x)=\max\{0,v_\ell(x)\}$ and we use the convention $v_\ell^+(0)=+\infty$. The ratio is the partial $L$-value version of $|L(z,(\nu\xi^s)^{-1})|/|L(z,\nu^{-1})|$. The numerator omits the Euler factors at the selected places, $Q$, and their conjugates. The denominator omits those at the selected places and their conjugates.
\end{lemma}
\begin{proof}
Take the integral twisting measure of the ramified critical pair. When $z=1$ its set of Euler exponents is $\{0,1\}$, denoted $m_0=1$. Otherwise it is $\{z\}$, denoted $m_0=0$. The value of the measure at the twist $\xi^s$ equals its nonzero value at the trivial character times $\mathrm N(Q)^{m_0}\operatorname{ratio}_p(\xi,s)^{m_0+1}$.
After applying $\iota$, use Fourier expansion on the finite class group modulo $Q$ to realize the character values as evaluations of the group ring element $\Theta_Q$. Integrality of the measure gives integral coefficients for $\Theta_Q$. The measure relation upon adjoining an auxiliary place gives the Euler norm relation in the group ring. The character is the $\ell$-adic Galois realization of the base change of $\nu^{-s}$, written $\omega$. This gives the Stickelberger system.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/ClassSums.lean\#L369}{The integral twisting measure for a ramified critical pair}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/LValueSystems.lean\#L185}{Realizing the character values in the group ring}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/LValueSystems.lean\#L255}{Euler relation upon adjoining a modulus place}.}

Write $x_0=1(\Theta_\varnothing)$, $x=\psi(\Theta_Q)$, and $u=\iota(\operatorname{ratio}_p(\xi,s))$. Then $x_0$ is nonzero and integral. The auxiliary modulus avoids the places above $\ell$, so $\mathrm N(Q)$ is an $\ell$-adic unit and
\[
 |x|_\ell=|x_0|_\ell |u|_\ell^{m_0+1}.
\]
Since $\omega(g_0)$ is a nontrivial $(\mathrm Nw_0-1)$-th root of unity, $v_\ell^+(\omega(g_0)-1)\le v_\ell(\mathrm Nw_0-1)$. Indeed, the polynomial $1+X+\cdots+X^{a-1}$, where $a=\mathrm Nw_0-1$, vanishes at $X=\omega(g_0)$ and takes the value $a$ at $X=1$. The difference of these values is divisible by $\omega(g_0)-1$. The system error is $v_\ell(x_0)$ plus $2v_\ell^+(\omega(g_0)-1)$ from each Euler exponent. There are at most two such exponents, so\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/LValueSystems.lean\#L236}{Distance of the first character value from one}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/LValueSystems.lean\#L312}{System error and absolute value of the specialization}.}
\[
 \beta_Y\le v_\ell(x_0)+4v_\ell(\mathrm Nw_0-1).
\]

If $|u|_\ell\ge1$ then $v_\ell^+(u)=0$ and the bound holds. Otherwise $u$ is integral, and the equality of absolute values gives $v_\ell^+(x)=v_\ell(x_0)+(m_0+1)v_\ell^+(u)$ in the extended reals when $u=0$. Apply the hypothesis, cancel the finite quantity $v_\ell(x_0)$, and use $m_0+1\ge1$.
\end{proof}

\section{Specialization at roots of unity and Gauss valuations}
\label{sec:c-gauss-valuation}

Fix a prime $\ell$ and let $\mathcal O$ be the valuation ring of $\overline{\mathbb Q}_\ell$. Normalize by $v(\ell)=1$ and put $v(0)=+\infty$. Define the Gauss valuation (\emph{Gauss valuation}) of a polynomial $g(Y)=\sum_i b_iY^i$ and rational radius $\rho\ge0$ by~\cite{BGR1984}
\[
 w_\rho(g)=\min_i\bigl(v(b_i)+i\rho\bigr).
\]
For $h\ge1$ put $\rho_h=1/\varphi(\ell^h)$. In characteristic $\ell$ we have $X^{\ell^h}-1=(X-1)^{\ell^h}$, so a primitive $\ell^h$-th root of unity $\zeta$ reduces to $1$ in the residue field.
If $a$ is coprime to $\ell$, the reduction of $(1-\zeta^a)/(1-\zeta)$ is $a$, so it is a unit. The $v(\zeta-1)$ for all primitive $\ell^h$-th roots of unity are therefore equal. Using $\Phi_{\ell^h}(1)=\ell$ gives $v(\zeta-1)=\rho_h$, and $\varphi(\ell^h)=(\ell-1)\ell^{h-1}$ shows that the $\rho_h$ are distinct and tend to zero.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean\#L38}{Valuation for a primitive root}.}

\thmsource{Lean source: \leansourcelink{src/Lib/General/NumberTheory/GaussValuation.lean}{358}.}
\begin{lemma}[Decomposing the Gauss valuation over the roots]
\label{lem:c-gauss-valuation-roots}
\emitthmsource
Let $g$ be a nonzero polynomial in $\mathcal O[Y]$ and let $w_\rho$ denote the Gauss valuation (\emph{Gauss valuation}). Sum over all integral roots $\alpha$ of $g$ with multiplicity. Then
\[
 w_\rho(g)=w_0(g)+\sum_{\alpha\ \text{integral}}\min\bigl(v(\alpha),\rho\bigr).
\]
For an integral element $y$ we also have
\[
 v(g(y))=w_0(g)+\sum_{\alpha\ \text{integral}}v(y-\alpha).
\]
\end{lemma}
\begin{proof}
First choose $t\in\overline{\mathbb Q}_\ell$ with $v(t)=\rho$. Then $w_\rho(g)$ is exactly the minimum valuation of the coefficients of $g(tY)$.
Divide each of two nonzero polynomials by one of its coefficients of minimum valuation. The resulting integral polynomials have nonzero reductions, whose product remains nonzero. Thus minimum coefficient valuation is additive on products, and so is $w_\rho$.
Factor $g$ as $g=a\prod_\alpha(Y-\alpha)$ in the algebraically closed field to get $w_\rho(g)=v(a)+\sum_\alpha\min(v(\alpha),\rho)$.
If $v(\alpha)<0$, the root contributes $v(\alpha)$ for every $\rho\ge0$, including $\rho=0$. The other, integral roots contribute zero to $\rho=0$. This proves the first formula.
For integral $y$, each nonintegral root satisfies $v(y-\alpha)=v(\alpha)$. Substitute into $v(g(y))=v(a)+\sum_\alpha v(y-\alpha)$ for the second formula. When $g(y)=0$ both sides equal $+\infty$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/GaussValuation.lean\#L361}{Gauss valuation decomposed over the integral roots}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/RootsOfUnity.lean}{201}.}
\begin{lemma}[Bounding root multiplicities at cyclotomic radii]
\label{lem:c-root-radius-count}
\emitthmsource
Let $g\in\mathcal O[Y]$ be a nonzero polynomial. For a rational $\rho>0$ and integer $h_0\ge1$, put $\mathcal H=\{h:1\le h\le h_0,\ \rho_h\le\rho\}$.
Suppose $\delta>0$ and $B\ge0$ satisfy $B<\delta\sum_{h\in\mathcal H}(h+1)^{-1}$.
If $w_\rho(g)\le B$, there is $h\in\mathcal H$ such that the total multiplicity $n_h$ of roots of $g$ of valuation $\rho_h$ satisfies
\[
 n_h\rho_h\le\frac{\delta}{h+1}.
\]
\end{lemma}
\begin{proof}
An integral root's valuation equals at most one $\rho_h$. If the valuation equals $\rho_h$ for some $h\in\mathcal H$, its contribution to the Gauss valuation is exactly $\rho_h$.
\statementref{Lemma}{lem:c-gauss-valuation-roots} therefore gives $\sum_{h\in\mathcal H}n_h\rho_h\le w_\rho(g)\le B$.
If every $h\in\mathcal H$ satisfied $n_h\rho_h>\delta/(h+1)$, summation over $h$ would contradict the hypothesis.
Since $\rho_h\to0$, for fixed $\rho>0$ and $h_0\to\infty$ the set $\mathcal H$ contains an entire tail of the harmonic series in the limit. Thus for any given $B$ and $\delta>0$ there is $h_0$ satisfying the initial condition.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean\#L97}{Choosing an order bound independently of the polynomial}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/RootsOfUnity.lean}{294}.}
\begin{lemma}[Evaluating a one-variable polynomial at a root of unity]
\label{lem:c-root-one-variable}
\emitthmsource
Use the hypotheses of \statementref{Lemma}{lem:c-root-radius-count} and suppose $\delta<1$.
There exist $h\in\mathcal H$ and a primitive $\ell^h$-th root of unity $\zeta$ such that
\[
 v(g(\zeta-1))\le w_{\rho_h}(g)+\delta.
\]
\end{lemma}
\begin{proof}
Choose $h$ by \statementref{Lemma}{lem:c-root-radius-count} and let $R_h$ be the multiset of roots in $g$ of valuation $\rho_h$. For each $\alpha\in R_h$ the element $1+\alpha$ is a unit. Consider the monic polynomial
\[
 F_\alpha(Y)=(1+\alpha+Y)^{\ell^h}-1 .
\]
The linear coefficient has valuation $h$, so $w_1(F_\alpha)\le h+1$.
The translates $\zeta-1-\alpha$ of all primitive $\ell^h$-th roots of unity are distinct integral roots of $F_\alpha$.
\statementref{Lemma}{lem:c-gauss-valuation-roots} and nonnegativity of the summands give
\[
 \sum_{\zeta\ \text{primitive}}\min\bigl(v(\zeta-1-\alpha),1\bigr)\le h+1.
\]
Sum over $\alpha\in R_h$ and divide by the number $\varphi(\ell^h)=\rho_h^{-1}$ of primitive roots. Some primitive root $\zeta$ satisfies
\[
 \sum_{\alpha\in R_h}\min\bigl(v(\zeta-1-\alpha),1\bigr)
 \le n_h\rho_h(h+1)\le\delta.
\]
Because $\delta<1$, the actual valuation of each truncated term in the sum is less than $1$ and the truncation may be removed.
Put $y=\zeta-1$. Then $v(y)=\rho_h$.
For any root $\alpha$ satisfying $v(\alpha)\ne\rho_h$, the ultrametric equality gives $v(y-\alpha)=\min(v(\alpha),\rho_h)$, so its contributions to $v(g(y))$ and $w_{\rho_h}(g)$ agree. The difference from the other roots is at most the sum above. Use the decomposition over integral roots in \statementref{Lemma}{lem:c-gauss-valuation-roots} to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean\#L222}{The linear coefficient bounds the sum of truncated valuations}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean\#L146}{Only the roots of matching radius affect the evaluation error}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/RootsOfUnity.lean}{370}.}
\begin{lemma}[Choosing a common coordinate for a finite family of polynomials]
\label{lem:c-root-one-coordinate}
\emitthmsource
Let $P_i$ be a finite family of integral polynomials and $x_i$ a tuple of integral points.
Given coordinate indices $j$ and $\rho>0$, suppose $v(x_{ij})\ge\rho$ for every $i$.
Suppose $\sum_i v(P_i(x_i))\le B$ and $\delta,h_0$ satisfy the conditions of \statementref{Lemma}{lem:c-root-one-variable}.
Then coordinate $j$ of each $x_i$ can be replaced by the same $\zeta-1$, with $\zeta^{\ell^{h_0}}=1$ and $v(\zeta-1)\le\rho$, so that the new points $y_i$ satisfy
\[
 \begin{aligned}
 v(P_i(y_i))&\le v(P_i(x_i))+\delta &&\text{for every }i,\\
 \sum_i v(P_i(y_i))&\le\sum_i v(P_i(x_i))+\delta.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Substitute all coordinates of each $x_i$ except coordinate $j$ into $P_i$ to get the one-variable polynomial $g_i(Y)$.
By $v(x_{ij})\ge\rho$ and the ultrametric inequality, $w_\rho(g_i)\le v(P_i(x_i))$.
Additivity of Gauss valuations on products gives $w_\rho(\prod_i g_i)=\sum_i w_\rho(g_i)\le B$. Apply \statementref{Lemma}{lem:c-root-one-variable} to the product to choose a root of unity $\zeta$ with $v(\zeta-1)=\rho_h\le\rho$. Expanding the valuation of the product gives
\[
 \sum_i v(g_i(\zeta-1))\le\sum_i w_{\rho_h}(g_i)+\delta.
\]
On the other hand, for every $i$ we have $v(g_i(\zeta-1))\ge w_{\rho_h}(g_i)$ and $w_{\rho_h}(g_i)\le w_\rho(g_i)\le v(P_i(x_i))$.
The finite total bound makes every evaluation finite and allows termwise subtraction. The nonnegative differences sum to at most $\delta$, so each is at most $\delta$.
This gives the individual and total estimates. Since $\ell^h\mid\ell^{h_0}$, the claim follows.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/RootsOfUnity.lean}{469}.}
\begin{lemma}[Simultaneous specialization of a finite polynomial family at roots of unity]
\label{lem:c-root-simultaneous}
\emitthmsource
Fix a bound $s_0$ on the number of variables, a rational radius $\rho>0$, a total valuation bound $B\ge0$, and $\varepsilon>0$.
There exists $h_0$ depending only on these data and $\ell$ with the following property.
Given a finite family of integral polynomials $(P_i)_i$ in at most $s_0$ variables and their respective integral points $x_i$, suppose the coordinates have valuations at least $\rho$ and $\sum_i v(P_i(x_i))\le B$. Then there is one tuple of roots of unity $(\zeta_j)_j$ for all the polynomials, with orders dividing $\ell^{h_0}$, satisfying $v(\zeta_j-1)\le\rho$ and
\[
 v\bigl(P_i((\zeta_j-1)_j)\bigr)\le v(P_i(x_i))+\varepsilon\qquad\text{for every }i .
\]
\end{lemma}
\begin{proof}
Take $\delta=\min(1,\varepsilon)/(s_0+2)$, so $0<\delta<1$.
Divergence of the harmonic series allows $h_0$ to be chosen in advance with $B+1<\delta\sum_{1\le h\le h_0,\,\rho_h\le\rho}(h+1)^{-1}$.
Apply \statementref{Lemma}{lem:c-root-one-coordinate} one coordinate at a time in any order.
At each step the coordinates still to be replaced retain their initial values, with valuation at least $\rho$. After $a$ steps the total valuation of all polynomial values is at most $B+a\delta\le B+1$. Thus each step uses the same $h_0$ and leaves the coordinates already replaced fixed.
For any $i$ the total loss is at most $s_0\delta\le\varepsilon$.
With no variables, take the empty tuple.
\end{proof}

\section{Selmer conditions with finite coefficients and simultaneous twisting}
\label{sec:c-selmer-synch}

We first write the Selmer conditions at finite coefficient level as linear equations. Valuations of matrix minors bound the lengths of the solution modules. This allows simultaneous specialization of these minors and of Stickelberger group ring elements by the preceding section.

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/Line.lean}{81}.}
\begin{lemma}[Bounding the Selmer module with divisible coefficients by a torsion layer]
\label{lem:c-selmer-torsion-to-divisible}
\emitthmsource
Let $O'$ be a discrete valuation ring with fraction field $F'$ and uniformizer $\pi$.
Fix a lattice representation and a system of linear local Selmer conditions.
For nonzero $a\in O'$ write $S_a$ and $S_{\rm div}$ for the locally constant Selmer cocycles with coefficients in $O'/(a)$ and $F'/O'$, respectively.
If $\operatorname{len}_{O'}S_a<\operatorname{ord}_\pi(a)$ then $\operatorname{len}_{O'}S_{\rm div}\le\operatorname{len}_{O'}S_a$.
\end{lemma}
\begin{proof}
The map $x\mapsto x/a$ gives the isomorphism $O'/(a)\to (F'/O')[a]$.
It commutes coordinatewise with the representation action, cocycle equations, and local conditions, so it induces the isomorphism $S_a\simeq S_{\rm div}[a]$.
Every cocycle in $S_{\rm div}$ is locally constant on the compact Galois group, hence takes finitely many values. The coordinates have a common denominator, so the cocycle is annihilated by a power of $\pi$.
If a cocycle had exact order $\pi^b$ with $b>\operatorname{ord}_\pi(a)$, its product with $\pi^{b-\operatorname{ord}_\pi(a)}$ would generate a cyclic submodule of length $\operatorname{ord}_\pi(a)$ in $S_{\rm div}[a]$, contrary to the length bound.
Thus $a$ annihilates all of $S_{\rm div}$, giving $S_{\rm div}=S_{\rm div}[a]$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Line.lean\#L65}{Common denominators of cocycles and the torsion-layer embedding}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/OneSystem.lean}{300}.}
\begin{lemma}[A common finite Galois quotient for the torsion-layer Selmer equations]
\label{lem:c-selmer-finite-quotient}
\emitthmsource
Let $G_E$ be the absolute Galois group of a number field $E$, $H$ an open subgroup, and $S$ a finite set of prime places. Let $m\ge1$.
Fix a coefficient ring $\Lambda$, a matrix function $\rho(g)$, and a set of linear Selmer relations.
There is a matrix $A$ with entries in $\Lambda$ and finitely many columns with the following property for every specialization $e:\Lambda\to O'$ and every $O'$-module $B$ annihilated by $m$.
If $e(\rho)$ acts trivially on $B^n$ over $H$, the locally constant cocycles with coefficients in $B^n$ that are unramified outside $S$ and satisfy the linear relations are isomorphic to the kernel of $e(A)$ on $B$-coordinate vectors.
\end{lemma}
\begin{proof}
For any such cocycle $z$, triviality of the action of $H$ makes $z|_H$ an additive homomorphism.
Let $E_H$ be the fixed field of $H$ and $S_H$ the set of places above $S$.
Composing $z|_H$ with any additive homomorphism $\chi:B^n\to\mathbb Z/m$ gives a continuous homomorphism from $H$ to $\mathbb Z/m$ unramified outside $S_H$.
Class field theory makes this collection finite. At the places where ramification is allowed the local unit groups modulo $m$-th powers are finite, and the ideal class group is finite.
Intersect the kernels of all these homomorphisms and take the normal core in $G_E$. This gives an open normal subgroup $H_0\subseteq H$ depending only on $H,m,S$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean\#L273}{A common open normal subgroup annihilated by all cocycles}.}

Homomorphisms to $\mathbb Z/m$ separate points in any abelian group killed by $m$. Embed the cyclic subgroup generated by a nonzero element in $\mathbb Q/\mathbb Z$ and use injectivity of divisible groups to extend the map to the full group. Its image lies in $(\mathbb Q/\mathbb Z)[m]$.
Apply this to $z(h)$. For every $h\in H_0$ we get $z(h)=0$.
The cocycle identity then gives $z(gh)=z(g)$, so every such cocycle is a vector-valued function on the finite quotient $G_E/H_0$.

Take $(gH_0,i)$ with $1\le i\le n$ as the column indices. The matrix rows are the coordinate equations for the cocycle condition $z(gu)-z(g)-\rho(g)z(u)=0$, the unramified conditions $z(g)=0$, and the specified linear relations.
The resulting matrix may have infinitely many rows, each involving only these finitely many column coordinates.
After any specialization $e$ the kernel of $e(A)$ is cut out by exactly these relations.
Pulling a kernel vector back to $G_E$ gives a locally constant cocycle. Taking its coset values gives the inverse. Both maps are linear.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean\#L306}{The common equation matrix and its kernel}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/Lib/General/Algebra/SharpMinors.lean}{258}.}
\begin{lemma}[Maximal minors compute the kernel length on a quotient module]
\label{lem:c-selmer-minors-length}
\emitthmsource
Let $A$ be a matrix over $\Lambda$ with $k$ columns and possibly infinitely many rows, and let $a\in\Lambda$.
Append the rows of $a I_k$ to $A$ and take all $k$-rowed minors of the augmented matrix.
For a specialization $e$ into a discrete valuation ring $O'$ with $e(a)\ne0$, the kernel length of $e(A)$ on $(O'/e(a))^k$ is the minimum valuation of these minors.
\end{lemma}
\begin{proof}
Over $O'$ let $L$ be the span of the augmented rows and put $M=O'^k/L$.
Since the rows of $e(a)I_k$ belong to $L$, the module $M$ is annihilated by $e(a)$.
Regard a column vector as a linear functional. The matrix equations require it to vanish on $L$, so the kernel is isomorphic to $\operatorname{Hom}_{O'}(M,O'/(e(a)))$.
Let $\pi$ be a uniformizer of $O'$ and write $b=\operatorname{ord}_\pi(e(a))$.
For the finite direct sum decomposition $M\simeq\bigoplus_i O'/(\pi^{d_i})$ we have $0\le d_i\le b$ and the length of $\operatorname{Hom}_{O'}(O'/(\pi^{d_i}),O'/(\pi^b))\simeq(O'/\pi^b)[\pi^{d_i}]$ is $d_i$.
Thus the kernel length is $\operatorname{len}_{O'} M$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/Algebra/SharpMinors.lean\#L263}{Kernel length as the minimum valuation of the maximal minors}.}

Since $O'^k$ is Noetherian, finitely many augmented rows generate $L$.
In Smith normal form the nonzero diagonal entries of this finite matrix are $\pi^{d_i}$ times units.
The ideal of the $k$-rowed minors is invariant under invertible row and column operations, and in Smith normal form it is generated by $\prod_i\pi^{d_i}$.
By multilinearity of determinants, adding the remaining rows leaves the ideal unchanged because they are linear combinations of the chosen rows.
Thus the ideal has valuation $\sum_i d_i$, exactly the kernel length.
When $k=0$, the empty minor is $1$ and the kernel length is zero.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/OneSystem.lean}{453}.}
\begin{lemma}[A polynomial realizing the Selmer length at a specified point]
\label{lem:c-selmer-sharp-polynomial}
\emitthmsource
Suppose $\rho$ is locally constant modulo $\ell^{m_0}$ and $\lambda_j:G_E\to\mathbb Z/q$ is a finite family of locally constant homomorphisms.
Suppose the allowed ramification set is finite and prescribe linear local relations.
Use the twist matrix $\prod_j(1+X_j)^{\lambda_j(g)}\rho(g)$ in variables $(X_j)_j$ with exponents represented by elements of $0,\ldots,q-1$.
For each integral point $x$ and coefficient specialization into a characteristic-zero discrete valuation ring $O'$, let $S(x)$ be the corresponding torsion-layer Selmer solution module with coefficients $O'/\ell^{m_0}$.
Given a specialization and a point $x_0$, there is an integral polynomial $P$ satisfying
\[
 v(P(x_0))=\operatorname{len}S(x_0),
 \qquad
 \operatorname{len}S(x)\le v(P(x))\quad\text{at all other specializations and integral points.}.
\]
Valuations and lengths are measured in units of the uniformizer of the corresponding discrete valuation ring.
\end{lemma}
\begin{proof}
Intersect the kernels of the $\lambda_j$ and of $\rho$ modulo $\ell^{m_0}$.
The intersection is an open subgroup, on which the universal twist matrix acts trivially on every specialized $O'/\ell^{m_0}$-coordinate module.
By \statementref{Lemma}{lem:c-selmer-finite-quotient} one polynomial matrix $A$ works for all $S(x)$. Each $S(x)$ is the kernel of $A(x)$ on the torsion coefficients.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean\#L405}{The common specialization of the universal twist matrix}.}

Append the rows of $\ell^{m_0}I$ to $A$ to obtain a family of integral polynomial minors.
Characteristic zero of each specialization ring makes $\ell^{m_0}$ nonzero in it.
By \statementref{Lemma}{lem:c-selmer-minors-length}, $\operatorname{len}S(x)$ is the minimum valuation of the minors at $x$.
Take a minor attaining the minimum at $x_0$ as $P$. At any other point its valuation is at least that point's minimum. This gives both claims.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean\#L440}{A minor attaining the bound at the specified point}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/Untied.lean}{491}.}
\begin{lemma}[Selmer length loss from removing the auxiliary-place ties]
\label{lem:c-selmer-untied-length}
\emitthmsource
Use parameter $y$ on the auxiliary-place line, with coordinate $y$ at the first place $w_0$ and coordinates $a_wy$ at the other places. Extend coefficients through $O\to O'$ to a discrete valuation ring and consider twisted cocycles in the $O'/\ell^M O'$-torsion layer. Suppose the original representation $T$ is trivial modulo $\ell^M$ on inertia at the auxiliary places and their conjugates, and when $a_w\ne0$ it is also trivial modulo $\ell^M$ on the corresponding Frobenius elements. Suppose that whenever $y\mid u-1$ the geometric sum $\sum_{i<\ell^N}u^i$ is zero on the torsion layer. Let $\mathcal S$ be the torsion Selmer module for the original local conditions and linear relations. Let $\mathcal S_0$ be its submodule cut out by the additional tie conditions at each $w\ne w_0$ and its conjugate.
\[
 z(\gamma_w)=a_w z(\phi_w)
\]
Then
\[
 \operatorname{relLength}(\mathcal S,\mathcal S_0)
 \le v\!\left(\prod_w\det\bigl((1+y)T(\phi_w)-I\bigr)\right).
\]
where the right-hand side uses the length normalization of the discrete valuation ring. At conjugate places use conjugate-inverse Frobenius elements and tame inertia generators.
\end{lemma}

\begin{proof}
With the auxiliary-place ties, the twisting character has value $1+a_wy$ at $\gamma_w$ and $1+y$ at $\phi_w$. Write $\Phi_w=(1+y)T(\phi_w)$, with the matrix coefficients mapped into $O'$. The tame relation $\phi_w\gamma_w\phi_w^{-1}=\gamma_w^{q_w}$ and the cocycle formula give
\[
 (\Phi_w-I)z(\gamma_w)=a_w y\,z(\phi_w).
\]
The additional $\ell^N$-term sum from the exponent on the right vanishes by $\ell^N\mid q_w-1$ and the geometric sum hypothesis. At the conjugate inverse, the relation follows by the cocycle formula for inversion. When $a_w=0$ we have $a_w(\Phi_w-I)z(\phi_w)=a_wy\,z(\phi_w)=0$. When $a_w\ne0$ the same equality follows from $T(\phi_w)\equiv I\bmod\ell^M$. Subtracting shows that $z(\gamma_w)-a_wz(\phi_w)$ is in the kernel of $\Phi_w-I$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Untied.lean\#L378}{The error in the tie relation lies in the Frobenius kernel}.}

Assemble the differences into a linear map with kernel in $\mathcal S$ equal to $\mathcal S_0$. Thus the relative length is at most the sum of the lengths of the Frobenius kernels. With Smith diagonal entries $d_i$ for $\Phi_w-I$, the kernel length is $\sum_i\min(v(d_i),v(\ell^M))$, at most $v(\det(\Phi_w-I))$, using $+\infty$ when the determinant vanishes. Sum over the places.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Untied.lean\#L447}{The difference map and relative length}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Untied.lean\#L505}{Product of Frobenius determinants}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/Line.lean}{273}.}
\begin{lemma}[Restricting the torsion-length polynomial to the auxiliary-place line]
\label{lem:c-selmer-line-divisibility}
\emitthmsource
Let $T$ be a rank-$d$ Selmer lattice and $J$ the chosen set of tied auxiliary places with first place $w_0$.
Let $\lambda_w$ denote the corresponding Galois characters modulo $\ell^N$ at the places, and $a_w$ the line slope for lattice $T$, where $a_{w_0}=1$.
At an auxiliary place $w\ne w_0$ the tie condition (\emph{tied local condition}) sets the cocycle value at tame inertia generator $\gamma_w$ to $a_w$ times the value at Frobenius $\phi_w$. There is a corresponding equation at the conjugate place.
Let the initial torsion depth be $m_0$. Suppose the Selmer length of $T$ modulo $\ell^{m_0}$ is at most $\beta$ with the ties retained at all other auxiliary places. Length is normalized by $v(\ell)=1$, that is, $\operatorname{len}(O/\ell)=1$.
Under the residual representation conditions for the tied auxiliary places, if $0<r\le1$ and $m_0\le Nr$ then there is an integral one-variable polynomial $A$ satisfying $v(A(0))\le\beta$ and having the following property.
For each $y$ with $v(y)\ge r$ there is a polynomial $P$ at $x=(a_wy)_{w\in J}$, which bounds the length of the untied torsion Selmer module at all integral points and satisfies
\[
 P(x)\mid A(y)B(y),\qquad
 B(Y)=\prod_{g}\det\bigl((1+Y)T(g)-I\bigr),
\]
where $g$ ranges over Frobenius elements at $w\in J\setminus\{w_0\}$ and their conjugate inverses.
\end{lemma}
\begin{proof}
Let $L$ be the original local conditions and $L_0$ the conditions with the ties added.
Apply \statementref{Lemma}{lem:c-selmer-sharp-polynomial} to the torsion equations for $L_0$. Choose $F$ attaining the length at the origin. Then $F$ bounds the corresponding torsion length at every integral point.
Put $A(Y)=F((a_wY)_w)$. The length at the origin is the untwisted length with ties, giving $v(A(0))\le\beta$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean\#L459}{The exact-length polynomial for the torsion equations}.}

Fix $y$, adjoin $y$ to the coefficient ring, and take the exact-length polynomial $P$ for the untied torsion equations, attaining the length at $x=(a_wy)_w$.
The torsion equations twisted by $(1+X_w)^{\lambda_w(g)}$ still define Selmer solution modules when the integral parameter has yet to be specialized at a root of unity.
The relevant geometric sum for the inertia order is $\sum_{i=0}^{\ell^N-1}u^i$, with $y\mid u-1$. By $v(y)\ge r$ and $r\le1$ its valuation is at least $Nr$, so it vanishes modulo $\ell^{m_0}$.
By \statementref{Lemma}{lem:c-selmer-untied-length} intersecting the untied module $S_L(x)$ with $S_{L_0}(x)$ loses length at most $v(B(y))$. This uses the Frobenius equations at the auxiliary places and their conjugates, adding the valuations of the corresponding determinants.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/CoefficientInclusion.lean\#L87}{The inertia geometric sum}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Untied.lean\#L505}{Local length loss from removing ties}.}

The intersection has length at most the length of $S_{L_0}(x)$, which is bounded by $v(F(x))=v(A(y))$.
Adding the two bounds gives
\[
 v(P(x))=\operatorname{len}S_L(x)\le v(A(y))+v(B(y)).
\]
Length and valuation scale by the same positive factor on extension of discrete valuation rings. Thus this inequality is the desired divisibility and passes to $\mathcal O$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/Line.lean}{372}.}
\begin{lemma}[A common point of low valuation on the line]
\label{lem:c-selmer-line-point}
\emitthmsource
Use the hypotheses of \statementref{Lemma}{lem:c-selmer-line-divisibility}.
If $2d|J|\le s_0$, there is a polynomial $P$ bounding the untied torsion length and an integral point $x$ such that every coordinate of $x$ has valuation at least $r$ and $v(P(x))\le\beta+s_0 r$.
\end{lemma}
\begin{proof}
Let $A,B$ be the two one-variable polynomials given by \statementref{Lemma}{lem:c-selmer-line-divisibility}.
The constant term gives $w_r(A)\le v(A(0))\le\beta$.
Each determinant factor of $B$ is a polynomial of degree $d$ with leading coefficient the determinant of $T(g)$, a unit. Its Gauss valuation is therefore at most $dr$.
There are $2|J\setminus\{w_0\}|$ factors altogether, so additivity on products gives $w_r(B)\le s_0r$.

Choose $t$ with $v(t)=r$. Divide $A(tY)$ and $B(tY)$ by respective coefficients of minimum valuation. Both resulting polynomials have nonzero reductions.
Over the infinite residue field, avoid zero and all roots of both reductions. Take an integral lift $b$ of such a residue and put $y=tb$. Then $v(y)=r$, with $v(A(y))=w_r(A)$ and $v(B(y))=w_r(B)$.
This $y$ lies in a sufficiently large finite coefficient field, so the preceding lemma applies.
Since the slopes $a_w$ are integral, every coordinate of $x_w=a_wy$ has valuation at least $r$. At this point we have\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/GaussValuation.lean\#L245}{Attaining both Gauss valuations at a common parameter}.}
\[
 v(P(x))\le v(A(y))+v(B(y))\le\beta+s_0r .
\]
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/Line.lean}{629}.}
\begin{lemma}[A common construction of auxiliary-place polynomials]
\label{lem:c-selmer-twist-polynomials}
\emitthmsource
Let $(T_i)_i$ and $(Y_k)_k$ be finite families of Selmer lattices and Stickelberger systems. Write $\beta_i,\beta'_k$ for their respective length or valuation budgets.
Fix a set $S_0$ of bad places and an inertia element $g_0$ at a place in it not above $\ell$.
Choose torsion depth $m_0$ so that $m_0>\beta_i+1$ for every $i$ and the coefficient residue field has size greater than $2\,\operatorname{rk}(T_i)\operatorname{len}_O(O/\ell^{m_0})+1$.
There is $s_0\ge1$ such that for every rational $r$ satisfying $0<r$ and $s_0r<1$, and every sufficiently large $N$, the following choices are possible.
Choose an auxiliary set $J$ of prime places for $S_0$ with $2|J|\le s_0$. Each $w\in J$ has an anticyclotomic character (\emph{anticyclotomic character}) $\lambda_w$ with values in $\mathbb Z/\ell^N$, ramified only possibly at $w,\bar w$, trivial on the decomposition groups above $\ell$, and surjective on inertia at $w$.
For each lattice and system there are an integral polynomial $P$ with variable set $J$ and an integral point $x$ with coordinate valuations at least $r$ satisfying $v(P(x))\le\beta+s_0r$, where $\beta$ is its budget.
For a tuple of roots of unity satisfying $\zeta_w^{\ell^N}=1$, put $\psi=\prod_w\zeta_w^{\lambda_w}$. Each system polynomial evaluated at $(\zeta_w-1)_w$ gives exactly the evaluation of its group ring element by $\psi$. If the valuation of a lattice polynomial there is less than $\beta_i+1$, it bounds the divisible-coefficient Selmer length of the twisted lattice.
\end{lemma}
\begin{proof}
Choose an integer $c\ge1$ bounding all lattice ranks and lengths of the Euler exponent lists. Choose an integer $m_1$ such that $m_1>\beta'_k+1$ for every $k$.
The representations of $T_i$ are locally constant modulo $\ell^{m_0}$ and the characters of the systems are continuous. Thus there is a common neighborhood $W$ of $g_0$ such that for each $g$ in it, $g$ and its conjugate inverse act on these representations as $g_0$ and its conjugate inverse do. The difference of the character values of each system at $g$ and $g_0$ has valuation at least $m_1$.

The descent theorem with tied auxiliary places uses this neighborhood and the residue field size bound to give an upper bound $s$ on the number of prime places independent of $N$.
For each $N>m_0$, choose a set $J$ of at most $s$ prime places, with first place $w_0$ whose Frobenius lies in $W$. The torsion-layer Selmer length with the ties is controlled by the global and local terms.
Removing the tie at the first place costs at most the part of the budget reserved for $g_0$. The resulting length is at most $\beta_i$.
The characters $\lambda_w$ at the auxiliary places have the required moduli, anticyclotomic property, and surjectivity on inertia.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Descent.lean\#L672}{Simultaneous descent and the number of auxiliary places}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Line.lean\#L247}{Length after removing the first tie}.}

Put $s_0=2c(1+s)$. Fix $r$, then take $N$ large enough for $Nr\ge\max(m_0,m_1)$.
By $2\operatorname{rk}(T_i)|J|\le s_0$ we may apply \statementref{Lemma}{lem:c-selmer-line-point} to every $T_i$.
For a Stickelberger system $Y_k$, evaluation of the group ring element at the universal character $\lambda_w\mapsto (1+X_w)^{\lambda_w}$ gives an integral polynomial. Congruence of the first Frobenius gives the bound on the system's value, so budget $\beta'_k+s_0r$ is attained at an integral point within radius $r$.
Substituting $X_w=\zeta_w-1$ in the universal evaluation gives evaluation of the group ring element at character $\psi$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/StickelbergerLine.lean\#L483}{A low-valuation point for the group ring polynomial}.}

At a root-of-unity point, the lattice torsion equations are those for the twist $T_i\psi$ modulo $\ell^{m_0}$, so the polynomial value bounds the length.
If its valuation is less than $\beta_i+1<m_0$, \statementref{Lemma}{lem:c-selmer-torsion-to-divisible} applies.
The normalized length comparison holds over every coefficient ring large enough to contain all the roots of unity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Line.lean\#L441}{Divisible-coefficient length at the root-of-unity point}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/GeneralTheorem.lean}{367}.}
\begin{lemma}[Simultaneous twisting of Selmer data and group ring values]
\label{lem:c-selmer-general-twist}
\emitthmsource
Let $E$ be a CM field and $S_0$ a finite set containing the places above $\ell$. Let $g_0$ be an inertia element at a place in $S_0$ away from $\ell$. Given finite families of Selmer data $T_i$ for $(S_0,g_0)$ and Stickelberger systems $Y_k$, write $\beta_i,\beta_k'$ for their finite errors. Here $\beta_i$ is the sum of the global term, local terms away from $\ell$, and determinant terms from $g_0$ and its conjugate inverse. Normalize length so that the $\mathcal O/\ell$-length of the coefficient ring $\mathcal O$ is $1$. Write $\omega_k$ for the system's character. Its error $\beta_k'$ is the valuation at the trivial specialization plus $2v_\ell^+(\omega_k(g_0)-1)$ for each Euler exponent. Suppose a positive integer $L$ satisfies $L>\beta_i+1$ and
\[
 \#\mathbf k_{\mathcal O}>2\operatorname{rk}(T_i)\operatorname{length}_{\mathcal O}(\mathcal O/\ell^L)+1
 \quad\hbox{for every }i ,
\]
where the quotient-module length is unnormalized. For any given integers $m\ge1$ and $\varepsilon>0$ there are a set $Q$ of auxiliary places for $S_0$ and a Galois character $\psi$ of $\ell$-power order such that for every $1\le j\le m$ the character $\chi=\psi^j$ has the following properties.

\begin{itemize}
\item The character $\chi$ is induced via $x\mapsto x/\bar x$ by an idèle class character modulo $Q$, trivial on the decomposition groups above $\ell$, and ramified at every $w\in Q$.
\item Over every sufficiently large coefficient ring and for each $i$, the twisted divisible-coefficient Selmer module of $T_i$ has normalized length at most $\beta_i+\varepsilon$.
\item For each $k$, write $\Theta_{k,Q}$ for the system's element modulo $Q$. Then $v_\ell^+(\chi(\Theta_{k,Q}))\le\beta_k'+\varepsilon$.
\item For any tame inertia generators $\gamma_w$ above the places $w\in Q\cup\bar Q$,
$\sum_{w\in Q\cup\bar Q}v_\ell^+(\chi(\gamma_w)-1)\le\varepsilon$.
\end{itemize}
\end{lemma}

\begin{proof}
If $\varepsilon\ge1$, the conclusion for $1/2$ suffices, so assume $0<\varepsilon<1$.
\statementref{Lemma}{lem:c-selmer-twist-polynomials} gives an integer $s_0\ge1$. Choose a rational $r>0$ with $s_0r\le\varepsilon/2$. For all sufficiently large integers $N_0$ the construction gives a set $Q$ of auxiliary places with $2|Q|\le s_0$ and a character $\lambda_w$ modulo $\ell^{N_0}$ for each $w\in Q$. The character $\lambda_w$ is induced via $x\mapsto x/\bar x$ by an idèle class character modulo $w$, trivial on the decomposition groups above $\ell$, and surjective on inertia at $w$. For each datum or system $u$ we obtain an integral polynomial $P_u$ and test point $x_u$. Set $\beta_u$ equal to $\beta_i$ or $\beta_k'$ as appropriate. Then
\[
 v_\ell^+(x_{u,w})\ge r,\qquad
 v_\ell^+(P_u(x_u))\le\beta_u+s_0r.
\]
For any tuple $(\xi_w)_w$ of $\ell^{N_0}$-th roots of unity, put $\chi_\xi=\prod_w \xi_w^{\lambda_w}$. If $u$ is a system, then
$P_u((\xi_w-1)_w)=\chi_\xi(\Theta_{u,Q})$. For a Selmer datum $u$, if the polynomial value has valuation less than $\beta_u+1$, this valuation bounds its twisted Selmer length.

We now treat the first $m$ powers of $\chi_\xi$ together. For each pair $(u,j)$ consider the polynomial
\[
 P_{u,j}(X)=P_u(((1+X_w)^j-1)_w).
\]
For each coordinate $x=x_{u,w}$, choose $y$ satisfying $(1+y)^j=1+x$ and $v_\ell^+(y)\ge r/m$ as follows. When $x=0$ take $y=0$. Otherwise write all roots of $Z^j-(1+x)$ as $1+y_a$ and compare the factorization at $Z=1$ to get $v_\ell(x)=\sum_a v_\ell(y_a)$. All roots are units, so every $y_a$ is integral and at least one satisfies $v_\ell(y_a)\ge r/j\ge r/m$.
These coordinate choices give the test point $y_{u,j}$ with $P_{u,j}(y_{u,j})=P_u(x_u)$, and the sum of all evaluation valuations is at most $\sum_{u,j}(\beta_u+1)$.

Apply \statementref{Lemma}{lem:c-root-simultaneous} with coordinate radius $r/m$, error $\varepsilon/2$, variable count bound $s_0$, and the finite total bound just obtained. Its order bound $\ell^{h_0}$ depends only on these parameters, so take $N_0$ larger than $h_0$ in the construction of twist polynomials and interpolate all $P_{u,j}$ simultaneously. We obtain roots of unity $\zeta_w$ of order dividing $\ell^{h_0}$, satisfying\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/GaussValuation.lean\#L385}{A test point for the power equation}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/GeneralTheorem.lean\#L325}{Simultaneous interpolation for all powers}.}
\[
 v_\ell^+(\zeta_w-1)\le r/m,\qquad
 v_\ell^+(P_u((\zeta_w^j-1)_w))
 \le v_\ell^+(P_u(x_u))+\varepsilon/2
 \le\beta_u+\varepsilon.
\]

Set $\psi=\prod_{w\in Q}\zeta_w^{\lambda_w}$. Its $j$-th power corresponds to specializing $\zeta_w^j$. The valuation bound gives the group ring evaluation and the Selmer length bound, using $\beta_i+\varepsilon<\beta_i+1$ in the latter case.

Finally check the ramification bound. Let $\zeta_w$ have exact order $\ell^h$. Then
$v_\ell(\zeta_w-1)=1/((\ell-1)\ell^{h-1})$. Since the valuation is finite, $h\ge1$. If $\ell^h\mid j$, then
$jv_\ell(\zeta_w-1)\ge\ell/(\ell-1)>1$, contradicting $jv_\ell(\zeta_w-1)\le r<1$. Otherwise
\[
 v_\ell(\zeta_w^j-1)
  =\ell^{v_\ell(j)}v_\ell(\zeta_w-1)\le r .
\]
Thus each $\zeta_w^j$ is nontrivial. On inertia at $w$, only $\lambda_w$ can be nontrivial and it is surjective there, so each $\psi^j$ ramifies at $w$. Since the auxiliary places lie away from $\ell$, wild inertia acts trivially on the $\ell$-power quotient. The image of any tame inertia generator has exponent coprime to $\ell$, so the valuation is that of $\zeta_w^j-1$. The same holds at $\bar w$ because anticyclotomicity inverts the character value on conjugate inertia. The sum of ramification valuations is at most $2|Q|r\le s_0r\le\varepsilon$. The idèle class and decomposition group conditions for the $\lambda_w$ are preserved by products and powers.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/NumberTheory/GaussValuation.lean\#L475}{Valuations for powers of roots of unity}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/GeneralTheorem.lean\#L197}{Character values on inertia}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/GeneralTheorem.lean\#L260}{Sum of ramification valuations}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/Selmer/TwistingTheorem.lean}{346}.}
\begin{lemma}[Simultaneous Selmer twisting for admissible data]
\label{lem:c-selmer-simultaneous-twist}
\emitthmsource
Fix admissible data $D$, prime $\ell$, isomorphism $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_\ell$, and a finite family $(R_i)_i$ of representations satisfying the main-summand conditions. Let $S_\ell,S_M,S_0$ denote the places above $\ell$, $M=p_0p_1$, and $\ell MN$, respectively. Let $G_0$ be the product of $|\mathrm{GL}_{r_0t}(\mathbf k_w)|$ over the selected places $w$. Put
\[
 c=(4f+3)r_0v_\ell(G_0),\qquad
 \varepsilon=2^{-\ell},\qquad e_\ell=c+\varepsilon.
\]
There is an $m$-fold tame twist $\tau$ of archimedean weight zero. Its first $m$ positive powers have nontrivial residue characters at each place of its modulus. Let $Q$ be the common set of modulus places. For each $1\le j\le m$ put $\xi=\tau^j$ and let $\psi_j$ be the $\ell$-adic Galois character attached to $\xi^{-1}$. Then the following hold.

\begin{itemize}
\item The set $Q$ is auxiliary for $S_0$. The character $\psi_j$ is induced via $x\mapsto x/\bar x$ by an idèle class character modulo $Q$ and trivial on decomposition groups at places of $S_\ell$. For each $w\in Q$ we can choose a tame inertia generator $\gamma_w$ with
$\sum_{w\in Q}v_\ell^+(\psi_j(\gamma_w)-1)\le e_\ell$.
\item For each $i$ there are an inertia element $\gamma_i$ away from $\ell$ and a scalar $\zeta_i$ such that over every sufficiently large coefficient ring $\mathcal O'$ there is a lattice in $\psi_jR_i$ with $\gamma_i$ acting by $\zeta_i I$ and $\zeta_i-1$ a unit. The Selmer module of this lattice with coefficients $\operatorname{Frac}(\mathcal O')/\mathcal O'$ is unramified outside $S_\ell\cup S_M\cup Q\cup\bar Q$, crystalline on $S_\ell$, and zero at $\gamma_i$. Its normalized length is at most $e_\ell$.
\item For every ramified critical pair $p=(\nu,z)$ and sign $s=\pm1$ we have
$v_\ell^+(\iota(\operatorname{ratio}_p(\xi,s)))\le e_\ell$.
where $1\le z\le t$, the negative weight of $\nu$ at each archimedean place lies between $z$ and $4b$, and its tame residue character is nontrivial exactly at the selected places.
\end{itemize}
\end{lemma}

\begin{proof}
The $p_0,p_1$ are distinct, so at least one differs from $\ell$. Choose a selected place $w_0$ above it. The principal-level primes split completely in $E$, so $\mathrm Nw_0=p_{i_0}$. Let $g_0$ be a tame inertia generator of $w_0$ and take it as the first inertia input in $S_0\setminus S_\ell$. \statementref{Lemma}{lem:c-selmer-torsion-level} gives the Selmer lattices for all $R_i$, the common coefficient ring and the torsion layer $c+2$. Let $\beta_i\le c$ be the normalized errors.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/GaloisRepresentations/AttachedRepresentations.lean\#L246}{A selected place away from $\ell$}.}

Apply \statementref{Lemma}{lem:c-selmer-ratio-transfer} for each ramified critical pair and sign $s$ to form Stickelberger systems with common first input $g_0$. There are only finitely many systems. The integer $z$ and all negative archimedean weights are bounded, and the selected residue fields are finite. For fixed such data, the remaining character choices differ by characters of a finite class group.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Derivatives/Field/ChosenPlaces.lean\#L307}{Finiteness of the critical pairs}.}

Apply \statementref{Lemma}{lem:c-selmer-general-twist} jointly to the lattices and systems with loss $\varepsilon=2^{-\ell}$. This gives auxiliary places $Q$ and character $\psi$ such that each $\psi^j$ satisfies the lemma. By Artin reciprocity there is a weight-zero tame character $\tau$ of modulus $Q$ with $\psi$ corresponding to its inverse $\tau^{-1}$. Restrict the idèle class character for $x/\bar x$ to $\Ugrp(1)$, transport by $\iota^{-1}$, and invert. This restriction factors through the finite class group modulo $Q$. Multiplicativity of reciprocity gives the correspondence of $\psi^j$ with $(\tau^j)^{-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/ClassSums.lean\#L437}{Constructing a tame character from its Galois realization}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L260}{Galois realization and powers}.}

For each $w\in Q$, if the residue character of $\tau^j$ at $w$ is trivial, then $\bar w\notin Q$ makes its base change trivial on the local units at $w$. Local Artin reciprocity then makes the Galois realization trivial on inertia at $w$, contrary to ramification of $\psi^j$ at $w$. Thus $\tau$ is an $m$-fold twist and its powers share the set $Q$ of modulus places. \statementref{Lemma}{lem:c-selmer-general-twist} also bounds the ramification valuation sum over $Q\cup\bar Q$ by $\varepsilon$. Discarding the nonnegative terms on $\bar Q$ gives the first bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L273}{Ramification of the Galois realization gives tame ramification}.}

For lattice $i$, \statementref{Lemma}{lem:c-selmer-general-twist} gives abstract length bound $\beta_i+\varepsilon\le c+\varepsilon$. Apply \statementref{Lemma}{lem:c-selmer-base-change} for each $j$ to pass to the crystalline conditions in the statement, preserving the scalar action of the inertia element used in the vanishing condition.
Finally, for each ramified critical pair and sign $s$ the group ring specialization valuation is at most the system error plus $\varepsilon$. \statementref{Lemma}{lem:c-selmer-ratio-transfer} turns this into
\[
 v_\ell^+(\iota(\operatorname{ratio}_p(\tau^j,s)))
 \le4v_\ell(p_{i_0}-1)+\varepsilon\le e_\ell,
\]
where the last step is \statementref{Lemma}{lem:c-selmer-level-prime-loss}.
\end{proof}

\section{Hecke trace relations and Ribet elements}
\label{sec:c-ribet}

Ribet~\cite{Ribet1976} constructs Galois extension classes from automorphic congruences. Here Hecke trace relations at auxiliary level give a common Ribet element whose leading coefficient controls the projection denominators.

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{642}.}
\begin{lemma}[One Hecke polynomial annihilates all weak lifts at the base level]
\label{lem:c-weak-lift-hecke-root}
\emitthmsource
Fix prime $\ell$, an $\ell$-adic isomorphism $\iota$, and a descent pair with source and target ranks $r'$ and $n'$ and rank difference $t'=n'-r'>0$.
Fix its base level. Let $N_\lambda$ be the normalized Galois representation of a Hecke eigensystem (\emph{Hecke eigensystem}) $\lambda$. Suppose that for every Galois element $g$,
\[
 \det(1-N_\lambda(g))=0 ,
\]
Then $\lambda$ is called a weak lift. There is a split place $w$ away from the level and its conjugate such that every form in a weak lift eigensystem at the base level is annihilated by $T_w=P_w(\upsilon_w^{-1}q_w^{-(t'-1)})$.
Here $P_w(X)$ is the Hecke polynomial operator, $q_w$ the residue field size, and $\upsilon_w$ the Frobenius value at $w$ of the lower-rank character.
\end{lemma}
\begin{proof}
There are infinitely many split places outside the level and only finitely many where local-global compatibility at the base level fails.
Choose a split place $w$ away from $\ell$ satisfying compatibility at the base level, independently of $\lambda$.
For a nonzero $\lambda$-eigenform $v$ at the base level, its unreversed local Hecke polynomial $H_{\lambda,w}(X)$ and the scalar $P_{\lambda,w}(X)$ by which the expanded $P_w(X)$ acts on $v$ satisfy
\[
 H_{\lambda,w}(X)=X^{n'}P_{\lambda,w}(1/X)
 \qquad (X\ne0).
\]
Local-global compatibility makes $H_{\lambda,w}$ annihilate the unnormalized action of geometric Frobenius.
Since the normalized representation has eigenvalue $1$ at this element, we have $H_{\lambda,w}(\upsilon_w)=0$.
Since $|\upsilon_w|^2 q_w^{t'}=q_w^{n'}$, the root-string theorem for spherical unitary representations gives $\upsilon_w q_w^e$ as roots for all $0\le e<t'$.
Take $e=t'-1$. The root is nonzero, so $P_{\lambda,w}(\upsilon_w^{-1}q_w^{-(t'-1)})=0$.
The operator $T_w$ acts on $v$ by this scalar, proving the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L286}{The weak lift condition and roots of the unreversed polynomial}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{684}.}
\begin{lemma}[The type projection on the orthogonal complement of false lifts]
\label{lem:c-type-projection-false}
\emitthmsource
Let $V$ be the target space of forms for a descent pair and $C$ the orthogonal projector onto a residue type, with $\operatorname{im}C\subseteq\operatorname{im}e$, where $e$ is the chosen group algebra operator.
Let $Z\subseteq V$ be invariant under $C$ and all Hecke polynomial operators at split places outside the level. Let $\Pi_Z$ be the orthogonal projection onto $Z$.
For each split place $w$ outside the level let $T_w$ be the Hecke polynomial operator evaluated at the lift root. Call a form in $\operatorname{im}e\cap Z^\perp\cap\ker T_w$ a false lift at $w$ (\emph{false lift}).
Suppose $y$ is orthogonal to the false lifts at every $w$. Fix a place $w$ and a subspace $M\subseteq V$. If every nonzero Hecke eigenvector $v$ in $\operatorname{im}C$ outside $M$ is killed by $T_w$, then
\[
 C(y-\Pi_Zy)\in M .
\]
\end{lemma}
\begin{proof}
Put $U=\operatorname{im}C\cap Z^\perp$ and $K=U\cap\ker T_w$.
The type projection commutes with the Hecke operators outside the level. Those polynomial operators commute, and their adjoints also preserve the invariant spaces. Thus $U$, $K$, and $U\cap K^\perp$ are invariant.
In particular, $U\cap K^\perp$ is spanned by nonzero Hecke eigenvectors.
If a nonzero eigenvector $v$ of this space is outside $M$, the hypothesis gives $T_wv=0$, hence $v\in K\cap K^\perp$, contrary to $v\ne0$. Thus $U\cap K^\perp\subseteq M$.
Self-adjointness of $C$ and invariance of $Z$ make $Z^\perp$ invariant too, so $C(y-\Pi_Zy)\in U$. For every $z\in K$ we have $Cz=z$, and $\operatorname{im}C\subseteq\operatorname{im}e$ makes $z$ a false lift at $w$. Hence
\[
 \langle z,C(y-\Pi_Zy)\rangle
  =\langle Cz,y-\Pi_Zy\rangle
  =\langle z,y\rangle-\langle z,\Pi_Zy\rangle=0 .
\]
This proves $C(y-\Pi_Zy)\in U\cap K^\perp$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L718}{Spectral decomposition and the orthogonal complement of the false lifts}.}
\end{proof}

Fix a set $(w_j)_{j\in J}$ of auxiliary places away from the base level.
Put $\Gamma_j=\mathrm{GL}_{n'}(\mathbf k_{w_j})$ and $\Gamma=\prod_j\Gamma_j$. Let $\rho$ be the residue group action at the auxiliary level, $\mathcal R$ the ring of operators preserving the $\ell$-adic integral lattice, and $G_0$ a common multiple of the stabilizer orders at the base level. Put
\[
 \mathcal N_j=\sum_{g\in\Gamma_j}\rho(g),\qquad
 \mathcal N=\sum_{g\in\Gamma}\rho(g)=\prod_{j\in J}\mathcal N_j .
\]
in which $\Gamma_j$ is embedded naturally in the product group $\Gamma$ in $\mathcal N_j$. The Hecke algebra $\mathbb T$ at auxiliary level acts on the forms and commutes with $\rho$. We use the same notation for a Hecke element and its action.

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}{305}.}
\begin{lemma}[Moving between the base and auxiliary levels by the residue group norm]
\label{lem:c-auxiliary-norm}
\emitthmsource
There is an operator $\Psi\in\mathcal R$ such that every base-level form $l$ satisfies $\mathcal N\Psi l=G_0 l$.
\end{lemma}
\begin{proof}
Decompose the auxiliary-level classes into orbits of the residue group $\Gamma$. In each orbit assign weight $G_0/|\Gamma_x|$ at one representative and zero elsewhere, where $\Gamma_x$ is its stabilizer.
The stabilizer of the orbit point is the auxiliary reduction of a subgroup of a base-level class stabilizer. Its order divides $G_0$, so the weight is an integer.
Sum all translates of the weight under $\Gamma$ at a point $y$. If $y$ is in the chosen orbit, the elements taking the representative to $y$ form a coset of size $|\Gamma_x|$, so the weight sum is exactly $G_0$.
Make this choice on every orbit and define $\Psi$ by pointwise multiplication by the weights.
The weights are functions on the classes, invariant under the level components outside the auxiliary reduction. Multiplication preserves the auxiliary-level form conditions. Integer values make $\Psi$ preserve the integral lattice.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GaloisRep/TaylorWiles.lean\#L778}{An auxiliary-level operator from integral orbit weights}.}

Evaluating the conjugate operators pointwise gives the identity $\sum_{g\in\Gamma}\rho(g)^{-1}\Psi\rho(g)=G_0 I$.
Base-level forms are invariant under every $\rho(g)$. Substituting into the identity gives $\mathcal N\Psi l=G_0 l$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L309}{The norm identity on base-level forms}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}{118}.}
\begin{lemma}[Trace relations and local derivative operators at one auxiliary place]
\label{lem:c-auxiliary-local-tie}
\emitthmsource
Suppose all auxiliary places lie outside the base level and the normalizing character is trivial on their tame inertia generators. Fix a place $w_j$ of residue field size $q$, and let $G_j=\mathrm{GL}_n(\mathbb F_{w_j})$ and $\tau,\phi$ be its tame inertia generator and Frobenius. Suppose at every base-level eigensystem where the Hecke element $\delta$ is nonzero, the normalized Hecke polynomial contains the entire string $1,q,\dots,q^{t-1}$, with $t>0$, and its remaining factor divides $H$. Write $\mathrm{Nm}_j$ for the sum of translations at $G_j$, $\mathrm{Nm}$ for the sum over all auxiliary places, and $c$ for a common multiple of stabilizer orders. Then there is an integral operator $\partial_j$ generated by translations at $w_j$ such that for every Galois element $g$,
\[
 \begin{aligned}
 \mathrm{Nm}_j\,\operatorname{tr}((\tau-1)g)&=0,\\
 \partial_j\,\operatorname{tr}((\tau-1)g)
 &\equiv \mathrm{Nm}_j\,\operatorname{tr}((\phi-1)H(\phi)g).
 \end{aligned}
\]
Moreover, for each $k\in G_j$ there is an integral operator $Z_k$ satisfying $c\partial_j(k-1)\equiv\mathrm{Nm}_jZ_k$ and $\delta\,\mathrm{Nm}\,Z_k=0$. The traces here are Hecke operators from the family of normalized Galois representations. Congruences are taken modulo $\ell^\nu$ with an allowed precision loss $2n!$.
\end{lemma}

\begin{proof}
The first formula follows because the image of $\mathrm{Nm}_j$ has base-level invariant vectors at this place, so $\tau$ acts as $1$ in the corresponding Galois representations. Take the line stabilizer $K_j\subset G_j$ and let $P(X)=(X-q^{t-1})H(X)$. Apply $P$ to the Hecke operators indexed by lines to form the sum $B$ weighted by the line logarithms. Let $\mathrm{Tr}$ be the line coset sum and $\mathrm{Tr}'$ the inverse coset sum, and set $\partial_j=-\mathrm{Tr}\,B\,\mathrm{Tr}'$. All these sums consist of integral operators at the place.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L130}{Constructing the local derivative}.}

By the trace formula indexed by lines, the Hecke action of $P$ reduces to applying $P$ to Frobenius. Summing over the lines and their cosets changes the line logarithm to the determinant logarithm. Tame inertia corresponds to the diamond operator. The discrete difference of the determinant logarithm, multiplied by this diamond operator minus $1$, gives the full norm with a minus sign, which cancels the sign of $\partial_j$. By $q\equiv1$, $P(\phi)$ becomes $(\phi-1)H(\phi)$ in the reduced trace. This gives the second formula.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L166}{From line logarithms to the full norm}.}

The equal-weight sum $B(1)$ is stabilizer invariant. Using the integral lift of the stabilizer sum writes $c$ times the derivative difference as $\mathrm{Nm}_j Z_k$. The remaining-factor condition on the root string gives $\delta\,\mathrm{Nm}\,B(1)=0$, and $\delta\,\mathrm{Nm}$ is translation invariant, so the construction also gives $\delta\,\mathrm{Nm}\,Z_k=0$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L192}{Integral lifts and norms annihilated by the Hecke element}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}{231}.}
\begin{lemma}[A family of norm operators with auxiliary-place parameters]
\label{lem:c-deformed-norm}
\emitthmsource
For each $j\in J$, let $\gamma_j,\phi_j$ be the tame inertia element and geometric Frobenius at that auxiliary place, respectively, and let $H_j$ be a prescribed integral polynomial.
For each auxiliary-level eigensystem $\lambda$ take its normalized representation $N_\lambda$ and require the normalizing character to take value $1$ at $\gamma_j$.
In the polynomial ring $\mathbb T[X_j:j\in J]$ with central variables $(X_j)_j$, let $\mathfrak a$ be the trace ideal generated by
\[
 \ell^\nu\operatorname{tr}(N_\lambda(g)),
 \qquad T_{jg}-X_j R_{jg}
\]
where
\[
\begin{aligned}
 T_{jg}(\lambda)&=\operatorname{tr}\bigl((N_\lambda(\gamma_j)-I)N_\lambda(g)\bigr),\\
 R_{jg}(\lambda)&=\operatorname{tr}\bigl((N_\lambda(\phi_j)-I)
 H_j(N_\lambda(\phi_j))N_\lambda(g)\bigr).
\end{aligned}
\]
Suppose the nonzero support of $\delta'\in\mathbb T$ at the base level satisfies the root-string condition at the auxiliary places. The normalized Hecke polynomial contains the nonempty root string $1,q_j,\ldots,q_j^{t'-1}$ and its remaining factor divides $H_j$.
Put $\delta=G_0^2\delta'$. Write $\equiv$ for equality after a reduction map that kills every operator whose product with $2n'!$ lies in $\ell^\nu\mathcal R$.
Then for each subset $S\subseteq J$ there is an operator $D_S,Y_S$ in $\mathcal R$ satisfying $D_\varnothing=\mathcal N$. All $D_S$ commute with the Hecke action and satisfy
\[
 \sum_{S\subseteq J}D_{J\setminus S}F_S\equiv0\quad(F\in\mathfrak a),
 \qquad
 \delta^{|J|}D_S\equiv Y_S\mathcal N,\qquad
 Y_\varnothing=\delta^{|J|}.
\]
where $F_S$ denotes the coefficient of $\prod_{j\in S}X_j$ in $F$.
\end{lemma}
\begin{proof}
\statementref{Lemma}{lem:c-auxiliary-local-tie} gives an operator $\partial_j\in\mathcal R$ generated by translations at $w_j$, satisfying
\[
 \mathcal N_jT_{jg}=0,\qquad
 \partial_jT_{jg}\equiv\mathcal N_jR_{jg},
\]
and for every $k\in\Gamma_j$ there is an integral operator $Z$ with $G_0\partial_j(\rho(k)-1)\equiv\mathcal N_j Z$ and $\delta'\mathcal N Z=0$.
The single-place relations use the value $1$ of the normalizing character at tame inertia, together with the root-string and remaining-factor conditions on the support of $\delta'$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L130}{Trace and norm operator relations at one auxiliary place}.}

Define $D_S$ to be the coefficient of $\prod_{j\in S}X_j$ in $\prod_j(\mathcal N_j+X_j\partial_j)$.
Translations at distinct places commute with each other and with the Hecke action, so this is independent of the index order, and $D_\varnothing=\mathcal N$.
For the first claim, it suffices to check every polynomial multiple of each generator of the trace ideal.
Multiples of $\ell^\nu$ clearly vanish after taking the image.
For $F=B(T_{jg}-X_jR_{jg})$ pair each subset $S$ omitting $j$ with $S\cup\{j\}$. Let $b,b'$ be the coefficients associated with $B$. Their common factor $D'$ only involves operators at other places. The paired contribution is
\[
 D'\left(\partial_j T_{jg}b
        +\mathcal N_j(T_{jg}b'-R_{jg}b)\right)\equiv 0.
\]
By linearity the sum of coefficients for the entire trace ideal vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/OnePrime.lean\#L274}{Pairing coefficients by the presence of a variable}.}

We now induct on $|S|$ to show that for every $i\ge |S|$ there is $Y\in\mathcal R$ with $\delta^iD_S\equiv Y\mathcal N$.
When $S=\varnothing$ use $Y=\delta^i$.
Otherwise put $A=G_0\delta'\delta^{i-1}D_S$.
For any $j\notin S$, the $j$-th factor of $D_S$ is $\mathcal N_j$, so $A(\rho(k)-1)=0$. For $j\in S$, replacing $\partial_j$ by $\mathcal N_j$ gives exactly $D_{S\setminus\{j\}}$.
Combining the single-place relation with the induction hypothesis gives
\[
 A(\rho(k)-1)
 \equiv\delta'\delta^{i-1}D_{S\setminus\{j\}}Z
 \equiv Y'\delta'\mathcal N Z=0 .
\]
where the second congruence commutes $\delta'$ past $D_{S\setminus\{j\}}$ and $\mathcal N$ to the right of $Y'$.
Thus $A\rho(k)\equiv A$ for every $k\in\Gamma$.
Take the conjugation average operator $\Psi$ from the proof of \statementref{Lemma}{lem:c-auxiliary-norm} and multiply the conjugation average identity on the left by $A$ to obtain
\[
 G_0 A=\sum_{k\in\Gamma}A\rho(k)^{-1}\Psi\rho(k)
       \equiv A\Psi\mathcal N.
\]
Since $G_0 A=\delta^iD_S$, this completes the induction step. Take $i=|J|$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/OnePrime.lean\#L311}{Returning from the deformed norm to the ordinary norm one place at a time}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}{434}.}
\begin{lemma}[Clearing denominators by the top coefficient of a trace ideal element]
\label{lem:c-integral-top-coefficient}
\emitthmsource
With the notation of \statementref{Lemma}{lem:c-deformed-norm}, take $A,\delta_0\in\mathbb T$, set $\delta'=A\delta_0$, and choose an $\ell$-adic integral scalar $b_0$. Write $i=|J|$ and $n_1=b_0G_0^2$.
Suppose $2n'! n_1^{i+1}\mid\ell^\nu$, so $n_1\ne0$.
Let $F\in\mathbb T[X_j:j\in J]$ satisfy $(\delta_0-b_0)F\in\mathfrak a$ and let two base-level forms $l,z$ satisfy
\[
 d l\text{ integral},\qquad
 A\delta_0 l=b_0 A z,\qquad \delta_0 z=b_0 z,
 \qquad F_S z=0\quad(S\ne J)
\]
where $d$ is a positive integer.
Then $dG_0 A^{i+1}F_J z$ is integral.
\end{lemma}
\begin{proof}
Put $\delta=G_0^2 A\delta_0$ and use the reduction map $\sigma:\mathcal R\to\mathcal R/\mu\mathcal R$, with $\mu=\ell^\nu/(2n'!)=n_1^{i+1}\mu'$ and $\mu'$ integral.
Because $\mathcal R$ has no integer torsion, $2n'! T\in\ell^\nu\mathcal R$ implies $T\in\mu\mathcal R$. Thus $\sigma$ satisfies the reduction condition of \statementref{Lemma}{lem:c-deformed-norm}.
Put $G=\sum_S D_{J\setminus S}F_S$. In the commutative Hecke algebra, $\delta-n_1 A=G_0^2 A(\delta_0-b_0)$ gives divisibility of $\delta^{i+1}-n_1^{i+1}A^{i+1}$ by $\delta_0-b_0$.
Apply the trace ideal coefficient cancellation and then the norm decomposition to obtain
\[
 n_1^{i+1}A^{i+1}G
   \equiv \delta^{i+1}G
   \equiv G'=\sum_{S\subseteq J}Y_{J\setminus S}\mathcal N\,\delta F_S
       \pmod{\mu\mathcal R}.
\]
Thus there is $W\in\mathcal R$ with $n_1^{i+1}A^{i+1}G-G'=n_1^{i+1}\mu' W$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/OnePrime.lean\#L67}{Reduction of the operator ring modulo a central integer}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L329}{Difference of powers and the trace ideal}.}

Put $u=\Psi(d l)$. By \statementref{Lemma}{lem:c-auxiliary-norm}, $\mathcal N u=dG_0 l$ and $u$ is integral.
Since Hecke elements commute with $\mathcal N$, we have
\[
 \mathcal N\delta F_S u
  = dG_0G_0^2 F_S A\delta_0 l
  = n_1dG_0 A F_S z .
\]
When $S\ne J$ the term vanishes. For the one remaining term $S=J$ we have $Y_\varnothing=\delta^i$, and $\delta$ and $n_1 A$ agree on the Hecke orbit of $z$, so $G'u=n_1^{i+1}dG_0 A^{i+1}F_Jz$.
Cancel the nonzero scalar $n_1^{i+1}$ in the complex space of forms to obtain
\[
 dG_0 A^{i+1}F_J z=(A^{i+1}G-\mu'W)u .
\]
An integral operator acts on an integral form on the right, so the result is integral.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L397}{Vanishing lower coefficients and the top coefficient}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}{552}.}
\begin{lemma}[Extracting a Ribet polynomial in the Hecke algebra from trace functions]
\label{lem:c-hecke-ribet-polynomial}
\emitthmsource
Use the auxiliary-level Hecke algebra $\mathbb T$ and its trace ideal $\mathfrak a$.
Let $\Sigma$ be the auxiliary-level eigensystems and $\mathcal X\subseteq\Sigma$ the lift eigensystems. Fix $\lambda_0\in\mathcal X$.
Given a family of functions $\delta_g$, suppose the common Ribet element theorem (\emph{common Ribet element}) applies to every function algebra containing the variables and the characteristic polynomial coefficients of all normalized representations, and to every submodule containing the trace generators for $\mathfrak a$.
Specifically, $\delta_g$ belongs to the algebra as a constant polynomial and vanishes on $\mathcal X$. There is a polynomial family whose product with each $\delta_g$ belongs to the submodule. On $\mathcal X$ its coefficients at proper divisors of $\prod_jX_j$ vanish, and its $\prod_jX_j$ coefficient $d$ at $\lambda_0$ satisfies $v_\ell(a d)\le L$ with $a,L$ fixed.
Then each $\delta_g$ comes from $\mathbb T$, and a common $F\in\mathbb T[X_j:j\in J]$ realizes the vanishing, multiplication into $\mathfrak a$, and valuation conditions.
\end{lemma}
\begin{proof}
Evaluate polynomial coefficients on each eigensystem to obtain the homomorphism
\[
 \epsilon:\mathbb T[X_j:j\in J]\longrightarrow
     \prod_{\lambda\in\Sigma}\overline{\mathbb Q}_\ell[X_j:j\in J].
\]
Because $\mathbb T$ is a subalgebra of functions on $\Sigma$, if $\epsilon(F)=0$ then every coefficient function of $F$ vanishes. Thus $\epsilon$ is injective.
Take the image of $\epsilon$ as the function algebra and $\epsilon(\mathfrak a)$ as the trace submodule. Since $\mathfrak a$ is an ideal, $\epsilon(\mathfrak a)$ contains both kinds of trace generators and is a module over the image algebra.
The coefficients of the characteristic polynomials of the normalized representations are Hecke functions. The image algebra therefore contains the variables and coefficients required for the common Ribet element theorem.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L589}{The trace submodule in the image of the Hecke algebra}.}

Apply the hypothesis to this image algebra. The resulting polynomial family has preimage $F\in\mathbb T[X_j:j\in J]$.
The preimage of each constant family $\delta_g$ can be taken as the constant term $\beta_g\in\mathbb T$ of its polynomial preimage since evaluation commutes with taking constant terms.
Then $\epsilon(\beta_gF)\in\epsilon(\mathfrak a)$ and injectivity of $\epsilon$ imply $\beta_gF\in\mathfrak a$.
Since evaluation is coefficientwise, vanishing of the coefficients at proper divisors and the valuation bound at $\lambda_0$ pass directly to $F$. The same $F$ thus works for every $g$.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/RibetElement.lean}{105}.}
\begin{lemma}[Combining the local and separation errors for a Ribet coefficient]
\label{lem:c-ribet-valuation-budget}
\emitthmsource
Write $g_\ell=v_\ell(G_0)$ and $h_*=r_0^8$, and suppose $0\le h\le g_\ell$, $a_*=h_*h$, and $L_*=h_*^{22}h$.
Let $k,n_{\rm T},n_{\rm D}$ count the auxiliary places, the test points, and the detection points respectively, with
\[
 (k+n_{\rm T})a_*\le L_*,
 \qquad n_{\rm D}\le2(k+n_{\rm T}).
\]
Let $t'\le t$, let $\mathrm{loc}$ be the total local defect budget for the main summand and $t'$ Tate characters, $S_\ell$ the Selmer length bound, and $R_\ell$ the ramification budget.
Write $A_{\rm odd}$ for the integer in the odd class bound and $\mathrm{err}_\ell$ as defined in the proof of regular twisting.
\[
 \mathrm{err}_\ell=t\,v_\ell(A_{\rm odd})+
   \bigl(8ft+2+(4t+1)h_*^{22}+h_*\bigr)g_\ell.
\]
If the coefficient $d$ satisfies the normalized valuation bound
\[
 v_\ell(d)\le S_\ell+\mathrm{loc}
      +t'v_\ell(A_{\rm odd})
      +t'\bigl(2R_\ell+8f g_\ell+2n_{\rm D}a_*\bigr)
      +(k+1)a_* .
\]
then $v_\ell(d)+2g_\ell\le S_\ell+2t' R_\ell+\mathrm{loc}+\mathrm{err}_\ell$.
\end{lemma}
\begin{proof}
When lengths are measured in units of the coefficient-ring uniformizer, multiply by $v_\ell(\pi)$ to convert to the normalized valuation, by $v_\ell(\ell)=1$.
The local and Selmer losses enter $\mathrm{loc}$ and $S_\ell$ respectively. Each odd class term is at most $v_\ell(A_{\rm odd})$.
For the separation error we have
\[
 \begin{aligned}
 2t'n_{\rm D}a_*+(k+1)a_*
 &\le4t'(k+n_{\rm T})a_*+(k+n_{\rm T})a_*+a_*\\
 &\le(4t'+1)L_*+a_*\\
 &\le\bigl((4t+1)h_*^{22}+h_*\bigr)g_\ell .
 \end{aligned}
\]
Increase $8ft' g_\ell$ to $8ft g_\ell$, replace the $t'$ odd class terms by $t$ terms, and include $2g_\ell$. This gives all coefficients of the error term.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TraceRelations.lean\#L106}{Definition of the congruence error}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/RibetLemma.lean}{522}.}
\begin{lemma}[A common Ribet element over a discrete valuation ring]
\label{lem:c-abstract-ribet-element}
\emitthmsource
Let $O$ be a discrete valuation ring and $(u_x)$ a finite family of integral matrix representations. Over $\mathcal X$ it decomposes into a main block $\rho_x$ and $t$ characters $\xi_e$, where $\xi_0=1$. Fix $\pi\in\mathcal X$ and suppose $\rho_\pi(G)$ spans the full matrix space. For each $x\in\mathcal X$ there is $\gamma_x$ acting on the main block by a scalar differing from $1$ by a unit and on the characters by $1$. Let $S$ be the family algebra containing $X_j$ and the characteristic polynomial coefficients of $u_x(g)$. The trace submodule $\mathcal J$ contains the traces of $\varpi g$ and the traces of the following elements multiplied by arbitrary $g$.
\[
  \tau_{j,b}-1-X_j(\phi_{j,b}-1)\varepsilon_j(\phi_{j,b}),
  \qquad b\in\{0,1\}.
\]
Here $\varpi$ is nonzero and integral and $\varepsilon_j(\xi_e(\phi_{j,b}))\equiv1\bmod\varpi$. Suppose the product $\prod_{e'\ne e}(\xi_e(a)-\xi_{e'}(a))$ of character differences at $a$ divides $C$ and the character types indexed by $j$ are monotone. Use the following length budgets.
\begin{itemize}
\item The module of cocycles in the main block with values in $\operatorname{Frac}(O)/O$ satisfying the linear relations of the family $u_x(g)-1$ and vanishing at $\gamma_\pi,\tau_{j,b}$ has length at most $b_0$.
\item On the old-place elements $\delta_v$ the characters are trivial and each $u_x(\delta_v)$ is killed by $o_v(X)(X-1)$. The corresponding character cocycles modulo $\varpi$ satisfy the family relations and vanish at $\delta_v$. Once they vanish at $\gamma_\pi$ they also satisfy $(\xi_e(g)-1)z(a)=0$. The finite set $s$ detects these cocycles and the prime triangle of type $e$ gives a cost bound $b_e$.
\end{itemize}
Then every $D_\omega(x)=\det(\sum_g\omega_g(u_x(g)-I))$ belongs to $S$ and vanishes on $\mathcal X$, and there is a common multiplier $F\in S$ with $F D_\omega\in\mathcal J$. Put $X_\ast=\prod_j X_j$. On $\mathcal X$ all monomial coefficients of $F$ at proper divisors of $X_\ast$ vanish, and $[X_\ast]F(\pi)$ comes from $d\in O$ satisfying
\[
 v(d)\le b_0+\sum_e b_e+
 t\left(\sum_v v(o_v(1))+2|s|\,v(C)\right)+(|J|+1)v(C).
\]
\end{lemma}

\begin{proof}
The triangle cost is the budget for eliminating differences between paired tame inertia values in order. First impose vanishing at a set of elements in the character cocycle module. In this submodule, for term $j$ of type $e$, suppose all preceding tame inertia values agree in pairs and all preceding Frobenius values of this type also agree in pairs. Then $C$ annihilates the tame inertia difference for term $j$. The cost of the first vanishing conditions, plus the length after removing $C$-torsion from any submodule with all tame inertia values zero and paired Frobenius values equal for the type, totals at most $b_e$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L522}{Hypotheses on the character cocycles and the cost of the triangle}.}

Choose a finite generating set for the finite family $u_x(g)-I$ to record coordinates. A group algebra row satisfies the tie condition if the sum of its actions on these generators lies in the left ideal defining the trace relations. The main-block cocycle length bound gives a row matrix $B_0$ satisfying the ties. After its action on main block $\rho_\pi$ and taking $X_j=0$, the determinant valuation is at most $b_0$. The triangle costs and detection conditions for the characters give character row matrices and weighted sums of their determinants. For each type $e$ the sum contains the factor $\prod_{\operatorname{type}(j)=e} X_j$ in every squarefree monomial under consideration, that is, all factors of $X_\ast$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L600}{Row matrices for the main block and the characters}.}

Construct a group algebra projector $k$ that vanishes on the main block and acts by $1$ on every character. From the differences at $a$ construct a separator acting by $C$ on the specified character and zero on the others. For each character row matrix $B_i$, combine the rows using $(1-k)B_0+kB_i$ to obtain a multiplier in the trace ideal for all determinants $D_\omega$. Then take the weighted sum with the coefficients of the character row matrices. On $\mathcal X$ the resulting multiplier is the product of $C c_0^t$, the main-block determinant $D(x)$, and the character determinant sums, where $c_0=\prod_v o_v(1) C^{|s|}$. The determinant of $D_\omega\in S$ uses only the characteristic polynomial coefficients of the family. The trivial character $\xi_0$ makes it have a zero block on $\mathcal X$, so it vanishes on $\mathcal X$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L218}{Combining the tied rows to obtain a common multiplier}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L622}{Block factorization of the multiplier}.}

The monomial factors for the types multiply to $X_\ast$. All corrections lie in the corresponding monomial quotient ideal, so the other coefficients to be read vanish. Hence $d$ is the product of $C c_0^t$, the constant coefficient of $D(\pi)$, and the remaining character multiplier's constant coefficient. Their valuation bounds are $v(C)+t\,v(c_0)$, $b_0$, and $\sum_e b_e+(|J|+t|s|)v(C)$ respectively. Expand $v(c_0)$ and add the bounds to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L379}{Valuation of the character multiplier's constant coefficient}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L667}{Top coefficient and total valuation}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/RibetElement.lean}{268}.}
\begin{lemma}[A Ribet element for conjugate self-dual representations]
\label{lem:c-ribet-columns}
\emitthmsource
Fix a descent pair, a type compatible with twist $\vartheta$, the rank difference $t'>0$, and the source rank $r'$.
Suppose the auxiliary modulus and ramification budget of the anticyclotomic character $\psi$ satisfy the first-order denominator estimate conditions.
Take an auxiliary prime triangle of depth $\nu$ with separation budget $h_* h$ and test budget $h_*^{22}h$ satisfying $h\le g_\ell$.
Let $(N_\lambda)_\lambda$ be a finite family of normalized representations with conjugate self-duality, inertia labels, weight conditions, and quadratic twisting inertia relations prescribed by the same type. On the lift systems $\mathcal X$ its traces split into the traces of a twisted main summand $\psi R_\lambda$ and $\chi_\ell^{-e}$ ($0\le e<t'$).
Suppose each main summand has a twisted lattice on which some inertia element acts as a scalar differing from $1$ by a unit. At the specified eigensystem $\lambda_0\in\mathcal X$ its Selmer length has finite upper bound $S_\ell$.
Suppose the coefficient ring and trace submodule contain the $\ell^\nu$ multiples of traces and the trace relations from the auxiliary prime triangle, where $H_j(1)=1$.
Under these conditions there is a common Ribet element for $\delta_g(\lambda)=\det(I-N_\lambda(g))$. Each $\delta_g$ belongs to the coefficient algebra and vanishes on $\mathcal X$, and its product with the element lies in the trace submodule. On $\mathcal X$ the coefficients at all proper divisors of $\prod_j X_j$ vanish, and the $\prod_j X_j$ coefficient $d$ at $\lambda_0$ satisfies
\[
 v_\ell(d)+2g_\ell\le
 S_\ell+2t'R_\ell+r'\mathrm{loc}_\ell+\mathrm{err}_\ell .
\]
\end{lemma}
\begin{proof}
Choose a common finite coefficient field and let $O$ be its integer ring.
For sufficiently large $O$, each $H_j$ has an integral model still satisfying $H_j(1)=1$.
For $\lambda\in\mathcal X$ choose a block diagonal lattice for $N_\lambda$ with first block the twisted lattice of $\psi R_\lambda$ and remaining blocks $\chi_\ell^{-e}$. The trace decomposition, identification of semisimple blocks in the given dimensions, and lattice theorem give this choice, using the lattice with the established Selmer length bound at $\lambda_0$.
Take integral models for the other $N_\lambda$ as well. The model results for local defects and odd class bounds hold over sufficiently large $O$. Finiteness allows a common $O$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetElement.lean\#L155}{Block decomposition and a common coefficient ring}.}

Since $\psi$ is trivial on the decomposition groups above $\ell$, the twisted main summand at $\lambda_0$ and the untwisted lattice have the same local types above $\ell$.
Comparing crystalline relations at these local types gives an upper bound for the main-summand cocycle length of $S_\ell$ plus its local defect. Apply the local length comparison to the cocycles modulo $\ell^a$ to bound the colength of the additional relations. Then vary $a$ over the positive integers to get the bound with divisible coefficients.
The normalized sum of the defect of the main summand and the crystalline colengths of the Tate characters is at most $r'\mathrm{loc}_\ell$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetElement.lean\#L214}{Main-block cocycle length and local defects of the blocks}.}

The auxiliary prime triangle gives an element $g_0$ separating the $\chi_\ell^{-e}$, with valuation of the product of differences at most $a_*=h_*h$. The test points together with $g_0$ detect the allowed Tate cocycles.
Combining the test points with the inertia elements and their conjugate inverses gives at most $2(k+n_{\rm T})$ detection points, satisfying $(k+n_{\rm T})a_*\le h_*^{22}h$.
At an auxiliary place $\ell^\nu\mid(q_w-1)$, the Tate characters at the corresponding Frobenius are $1$ modulo $\ell^\nu$. By $H_j(1)=1$ the value of $H_j$ at each character value is also $1$ modulo $\ell^\nu$.
Conjugate self-duality transfers the original trace relations to the conjugate inverses. The quadratic relations at the twist modulus give the remaining tame relations, with normalized loss at most $2R_\ell+8f g_\ell$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TraceRelations.lean\#L576}{The triangle cost for Tate cocycles}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetElement.lean\#L395}{Adding the conjugate-inverse trace relations}.}

Apply \statementref{Lemma}{lem:c-abstract-ribet-element} to these integral matrix models, using the block diagonal trace decomposition, main-block cocycle length, detection of the Tate characters, and trace relations. This gives the common polynomial and top coefficient $d$.
The error consists of the main-summand Selmer length, all local defects, the odd class term for each Tate character, its tame ramification and detection-point costs, and the separation cost of $(k+1)a_*$. These terms give the bound in \statementref{Lemma}{lem:c-ribet-valuation-budget}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetLemma.lean\#L551}{The general Ribet element and its top coefficient bound}.}

\statementref{Lemma}{lem:c-abstract-ribet-element} bounds the determinant of any integral sum $\sum_g b_g(N_\lambda(g)-I)$. Take the combination with coefficient $-1$ at just one $g$ to obtain the claim for $\delta_g$ with the same polynomial.
Returning to the original representations uses matrix conjugation for each lattice, preserving determinants and traces. The same element works for the original coefficient algebra.
Finally combine the costs by \statementref{Lemma}{lem:c-ribet-valuation-budget} to get the claimed inequality.
\end{proof}

\section{Prime triangles and Frobenius root strings}
\label{sec:c-prime-triangle}

This section follows Taylor--Wiles~\cite{TaylorWiles1995} in choosing auxiliary primes. To control even Selmer cocycles and base-level weak lifts at arbitrary congruence depth, choose auxiliary places in succession with the prescribed Frobenius conditions. The triangular relations on Kummer evaluations control each step's loss. For the Galois cohomology, see Neukirch, Schmidt, and Wingberg~\cite{NSW2008}.

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/TrianglePrimes.lean}{72}.}
\begin{lemma}[Divisibility budget for differences of cyclotomic powers]
\label{lem:c-triangle-power-differences}
\emitthmsource
Suppose $u\in\mathbb Z_\ell^\times$ and $t+2\le y$, and that $u^a-1\mid\ell^h$ for every $0<a<t$. Then for any $0\le e<t$ and $m\in\mathbb Z_\ell$ with $m\mid\ell^{3h}$,
\[
 m\prod_{\substack{0\le k<t\\k\ne e}}(u^e-u^k)\mid\ell^{yh}.
\]
\end{lemma}
\begin{proof}
For each $k\ne e$ we have $u^e-u^k=\pm u^{\min(e,k)}(u^{|e-k|}-1)$. The first factor is a unit, and $0<|e-k|<t$, so this difference divides $\ell^h$. Multiply the $t-1$ divisibilities with $m\mid\ell^{3h}$ to see that the left side divides $\ell^{(t+2)h}$, and apply $t+2\le y$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L75}{Factorization and divisibility of power differences}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/TrianglePrimes.lean}{200}.}
\begin{lemma}[Separating Kummer maps of different exponents]
\label{lem:c-triangle-separate-kummer}
\emitthmsource
Suppose $G=\operatorname{Gal}(\overline{\mathbb Q}/E)$, $R=\mathbb Z/\ell^\nu\mathbb Z$ ($\nu>0$), and $G_\nu=\ker(\chi_\ell\bmod\ell^\nu)$. Fix $\gamma\in G$ and write $u$ for the image of $\chi_\ell(\gamma)$ in $R$.
Given a finite family of Kummer maps $\psi_i$ of exponents $d_i\in\{0,\ldots,t-1\}$, take another map $\psi_0$ of exponent $e\in\{0,\ldots,t-1\}$. Suppose the $\psi_i$ of exponent $e$ are linearly independent on $G_\nu$ modulo $\ell$ and the reduction of $\psi_0$ is outside their span. Then there is $b\in G_\nu$ such that
\[
  \psi_i(b)=0\quad\text{for every }i,\qquad
  \psi_0(b)=\prod_{\substack{0\le k<t\\k\ne e}}(u^e-u^k).
\]
\end{lemma}
\begin{proof}
Kummer maps restrict to additive homomorphisms on $G_\nu$. Combine $\psi_0$ with the existing maps of exponent $e$ into a joint evaluation to $R^s$, where $s$ is the number of maps. Since scalars of $R$ are represented by integers, the image $B$ is a $R$-submodule. A proper image modulo $\ell$ would be annihilated by a nonzero functional, giving a linear relation excluded by hypothesis. Thus $R^s=B+\ell R^s$. In the quotient $R^s/B$ apply $R^s/B=\ell(R^s/B)$ a total of $\nu$ times to obtain $B=R^s$. Choose $b_0\in G_\nu$ so that $\psi_0(b_0)=1$ and every other map of the same exponent vanishes.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L112}{Surjectivity of the joint evaluation map}.}

For each $a\ne e$ replace $b_0$, or the current $b'\in G_\nu$, by
\[
  (\gamma b'\gamma^{-1})^{[u^{-1}]}(b')^{[-u^a]},
\]
Here $[\cdot]$ denotes the least nonnegative integer representative of an element of $R$. Normality of $G_\nu$ keeps the replacement in $G_\nu$. For any map $\psi$ of exponent $d$, we have $\psi(\gamma b'\gamma^{-1})=u^{d+1}\psi(b')$, hence the new value is $(u^d-u^a)\psi(b')$. Apply this operation for all $0\le a<t$ with $a\ne e$. Maps of exponent different from $e$ vanish at some step, the same-exponent maps that already vanished still vanish, and $\psi_0$ takes the desired product value.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L176}{Eliminating one exponent at a time}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/TrianglePrimes.lean}{404}.}
\begin{lemma}[Extending a prefix of the prime triangle]
\label{lem:c-triangle-next-prime}
\emitthmsource
Let the CM field $E$ contain a primitive $5040$-th root of unity and have at least four archimedean places. Let $E^+$ be its maximal totally real subfield and use $G,R,G_\nu$ from \statementref{Lemma}{lem:c-triangle-separate-kummer}. Let $(w_i,\phi_i,\psi_i,T_i,d_i)$ be finite existing data with the $w_i$ lying over distinct places under $E^+$, and with $w_i\nmid\ell$ and $\phi_i\in G_\nu$. Let $\psi_i$ be the Kummer maps of exponents $d_i$ with excluded sets $T_i$. For the new exponent $e$ suppose the reductions of the existing maps of that exponent are linearly independent. Give $g\in\ker\chi_\ell$, an allowed set $W$, and the parameters of \statementref{Lemma}{lem:c-triangle-power-differences}, with $u=\chi_\ell(\gamma)$ and $4\mid\ell^{3h}$. Assume that for each $s\in G$ there is $\delta\in\ker\chi_\ell$ such that $W$ belongs to the Frobenius filter at $\delta^{\ell^\nu}s$.

One can adjoin a new place $w$, its Frobenius $\phi\in G_\nu$, Kummer map $\psi_0$, and excluded set $T_0$. The new place lies over a place under $E^+$ distinct from $T_0$, all $T_i$, and all existing places. The new map has exponent $e$, satisfies the local conditions at the earlier places of the same exponent, and has reduction outside the span of their maps. Its Frobenius data lie in $W$ and satisfy
\[
 \psi_i(\phi)=0\quad\text{for every }i,\qquad
 2\psi_0(\phi)\mid\ell^{yh}\quad\text{in }R\text{ in},\qquad
 z(\phi)=2z(g)
\]
where the last equality holds for every even Selmer cocycle $z$ of exponent $e$ unramified outside $\ell$.
\end{lemma}
\begin{proof}
Let $s_e$ count the existing places of the same exponent. The Kummer dimension theorem gives a finite set $T_0$ containing the places above $\ell$ and all places above the images of the existing places under $E^+$. The reductions of the Kummer maps with these local conditions and unramified outside $T_0$ span a space of dimension greater than $s_e$. Choose $\psi_0$ in this family whose reduction is outside the span of the existing same-exponent maps. \statementref{Lemma}{lem:c-triangle-separate-kummer} gives $b\in G_\nu$ with $\psi_i(b)=0$ and $\psi_0(b)$ equal to the corresponding product of power differences.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L153}{Choosing the new Kummer map by a dimension bound}.}

Write $\bar a=cac^{-1}$ with $c$ complex conjugation. In the hypothesis on $W$ take $s=g\bar g(b/\bar b)$ to obtain $\delta$ and put $\sigma=\delta^{\ell^\nu}s\in G_\nu$. For every Kummer map, additivity on $G_\nu$ and oddness under conjugation give
\[
 \psi(\sigma)=\ell^\nu\psi(\delta)+\psi(g)-\psi(g)
                  +\psi(b)+\psi(b)=2\psi(b).
\]
For even cocycles the same computation on $G_\nu$ gives $z(\sigma)=2z(g)$. With $\nu$ fixed, there are only finitely many unramified cocycles valued in $R(-e)$ and each is locally constant at $\sigma$. Choose a common neighborhood. To verify the identity over any coefficient ring, map its coefficients modulo $\ell^\nu$ to $R$. These additive maps separate points and commute with the scalar action of the Tate twist. Thus $z(\phi)=2z(g)$ holds over every coefficient ring on the same neighborhood. Shrink it into $G_\nu$ and require every map in the finite Kummer family to retain its value at $\sigma$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L274}{Local constancy of the odd maps}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L291}{A common neighborhood for the even cocycles}.}

Chebotarev density makes the Frobenius filter proper. Intersect the neighborhood condition, $W$, and avoidance of $\ell$ and the preceding finite set to obtain $w$ and $\phi$. Then $2\psi_0(\phi)=4\psi_0(b)$. By \statementref{Lemma}{lem:c-triangle-power-differences}, $4$ times the corresponding $\ell$-adic product of power differences divides $\ell^{yh}$. Reducing to $R$ gives the claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L417}{Constructing the new place and map together}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/TrianglePrimes.lean}{543}.}
\begin{lemma}[Annihilating one tame inertia value under the earlier conditions]
\label{lem:c-triangle-tame}
\emitthmsource
Repeat the extension of \statementref{Lemma}{lem:c-triangle-next-prime} along a finite total order $J$. Let $\tau_i$ be the tame inertia generator chosen at $w_i$. Let $z$ be an even Selmer cocycle of exponent $d_j$ allowed additional ramification at each $w_i$ and its conjugate. If
\[
 z(\tau_i)=0\quad(i<j),\qquad
 z(\phi_i)=0\quad(i<j,\ d_i=d_j),
\]
then $\ell^{yh}z(\tau_j)=0$.
\end{lemma}
\begin{proof}
The twist is trivial on inertia outside $\ell$, so the restriction of $z$ is additive. If the place has residue characteristic $p_w\ne\ell$, wild inertia is pro-$p_w$, and its continuous image in the coefficient module killed by $\ell^\nu$ is zero. The $\ell$-part of tame inertia is topologically generated by $\tau_i$. Thus $z(\tau_i)=0$ makes $z$ unramified at $w_i$ and, by evenness under complex conjugation, at $\overline{w_i}$ as well.

Apply Kummer reciprocity to map $\psi_j$ at index $j$. Earlier places of the same exponent satisfy $z(\phi_i)=0$, the required local conditions. All places satisfying $i\ge j$ are outside $T_j$ and have distinct images under $E^+$. Let $\eta_i$ be the tame inertia generators normalized by the convention of $E^+$. Reciprocity gives
\[
 \sum_{i\ge j}2\psi_j(\phi_i)z(\eta_i)=0.
\]
Each later place has Frobenius on which the existing map $\psi_j$ vanishes. Only term $i=j$ remains in the sum. Using $2\psi_j(\phi_j)\mid\ell^{yh}$ gives $\ell^{yh}z(\eta_j)=0$. Because $z$ factors through a cyclic tame inertia quotient at the place, $z(\tau_j)$ is an integer multiple of $z(\eta_j)$. The same factor $\ell^{yh}$ therefore annihilates $z(\tau_j)$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/KummerMaps.lean\#L692}{The single-term reciprocity relation and change of generator}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L551}{Removing ramification at the earlier places}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/TrianglePrimes.lean}{624}.}
\begin{theorem}[A prime triangle with prescribed Frobenius conditions]
\label{thm:c-prime-triangle}
\emitthmsource
Under the preceding CM field hypotheses, suppose further that $E\subseteq\mathbb Q(\mu_N)$, $N>0$, and $N+t<y$. Let $\gamma$ topologically generate $G/\ker\chi_\ell$ and put $u=\chi_\ell(\gamma)$. Assume $u^a-1\mid\ell^h$ for all $0<a<t$, and $\ell\le y^2$ or $h=0$. If for each $\nu>0$ the set $W$ satisfies the Frobenius filter condition of \statementref{Lemma}{lem:c-triangle-next-prime}, there are a finite total order $J$ and nondecreasing positive exponents $d_j<t$ independent of $\nu$. For each $\nu>0$ choose Taylor--Wiles places in $W$ indexed by $J$, with norms satisfying $q_{w_j}\equiv1\pmod{\ell^\nu}$. They form a prime triangle with base element $\gamma^{-1}$, single-step loss $yh$, and total loss $y^{22}h$.
\end{theorem}
\begin{proof}
Choose a finite set $S\subset\ker\chi_\ell$ so that $\gamma^{-1}$ and $S$ detect Tate-twisted cocycles unramified outside $\ell$, with $\#S\le y^{20}$ when $\ell\le y^2$. To obtain it from a finite detection set over the cyclotomic field, write each original point as $g_0 b$ with $g_0\in\ker\chi_\ell$ and $b$ in the closed subgroup generated by powers of $\gamma^{-1}$. The zero set of a cocycle is a closed subgroup, so vanishing at $\gamma^{-1}$ and the new points $g_0$ implies vanishing at all original points. Each original point gives at most one new point.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Cyclotomic/OddSha.lean\#L264}{A common finite detection set in the cyclotomic kernel}.}

Choose a total order on $S$, order $J=\{1,\ldots,t-1\}\times S$ lexicographically, and put $d_{(e,g)}=e$. Since $E$ contains fourth roots of unity we have $4\mid u^e-1$ in $\mathbb Z_\ell$. As soon as there is a positive exponent, $4\mid\ell^h$ and hence $4(u^e-1)^2\mid\ell^{3h}$. Also $N+t<y$ yields $t+2\le y$. For given depth $\nu$ apply \statementref{Lemma}{lem:c-triangle-next-prime} along $J$, taking the corresponding $g\in S$ at each step. The independence of each new reduction preserves independence of the same-exponent family. Since places have distinct images under $E^+$ and Frobenius fixes the $\ell^\nu$-th roots of unity, the places and their conjugates are all distinct and satisfy $\ell^\nu\mid q_{w_j}-1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L497}{Recursive selection along the total order}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L606}{Norm congruence from fixing roots of unity}.}

For each $(e,g)\in J$ the associated $\phi_j$ makes every unramified even cocycle of exponent $e$ satisfy $z(\phi_j)=2z(g)$. \statementref{Lemma}{lem:c-triangle-tame} gives one step of annihilation. Divisibility of the separation product of power differences follows from \statementref{Lemma}{lem:c-triangle-power-differences} with $m=1$. The other divisibility $4(u^e-1)^2\mid\ell^{yh}$ uses the bound $3h$ and $y\ge3$. For base element $\gamma^{-1}$ the inverse cyclotomic powers have values $u^e$. Finally, when $h=0$ the total loss is zero. Otherwise $\ell\le y^2$, and
\[
 (\#J+\#S+1)yh\le (t+2)y^{20}yh\le y^{22}h.
\]
This verifies all the prime triangle conditions.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TrianglePrimes.lean\#L643}{The prime triangle and its total loss}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/HeckeStrings.lean}{155}.}
\begin{lemma}[Canceling a monic factor and normalizing the remaining factor integrally]
\label{lem:c-hecke-chain-integral-normalization}
\emitthmsource
Suppose $A,A',B,C\in\overline{\mathbb Q}_\ell[X]$ with $B$ monic and $C$ integral. If $AB\equiv C\equiv A'B$ holds coefficientwise modulo the maximal ideal, and $|A'(1)|_\ell\ge1$, then there is an integral polynomial $E_0$ with $A\mid E_0$ and $E_0(1)=1$.
\end{lemma}
\begin{proof}
For nonzero polynomials $F$, let $i$ be the largest index at which a coefficient of $F$ has maximal absolute value, and $j$ the corresponding index for $B$. The term $F_i B_j$ is the only term in $(FB)_{i+j}$ with absolute value equal to the product of the two maxima. Every other term has either $F$ index greater than $i$ or $B$ index greater than $j$. Thus the maximum coefficient absolute value is multiplicative. As $B$ is monic its maximum is at least $1$, so $\|F\|\le\|FB\|$, where $\|\cdot\|$ denotes the maximum coefficient absolute value.

By $AB\equiv C$ and integrality of $C$ we have $\|AB\|\le1$ and therefore $\|A\|\le1$. Subtract the two congruences to get $\|(A-A')B\|<1$, which gives $|A(1)-A'(1)|_\ell<1$ and hence $|A(1)|_\ell=|A'(1)|_\ell\ge1$. Take $E_0=A/A(1)$ for integrality and $E_0(1)=1$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L158}{Monic factor cancellation and construction of the integral polynomial}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/HeckeStrings.lean}{345}.}
\begin{lemma}[The full root string at Frobenius]
\label{lem:c-hecke-local-root-chain}
\emitthmsource
Suppose the normalized representation $N_x$ of a base-level eigensystem $x$ has integral characteristic polynomial, with root $1$ for every $g$. Let $d$ be the rank difference of the Hermitian spaces and $\alpha(\phi)$ the value of the $\ell$-adic normalizing character. For almost all Frobenius data $(w,\phi)$, if
\[
 \operatorname{charpol}(N_x(\phi))\equiv S(X)\prod_{i=0}^{d-1}(X-\chi_\ell(\phi)^{-i}),
 \qquad |S(1)|_\ell\ge1 ,
\]
then the complex Hecke polynomial $H_{x,w}$ with variable scaled by $\alpha(\phi)^{-1}$ contains the full root string $\prod_{i<d}(X-q_w^i)$. The remaining factor divides the complex image of an $\ell$-adic integral polynomial taking value $1$ at $1$.
\end{lemma}
\begin{proof}
The Hecke polynomial is associated with the Galois representation at almost all places. For weak lifts the root-string divisibility already proved gives normalized complex Hecke polynomial $B_w T_w$ with $B_w=\prod_{i<d}(X-q_w^i)$. Fix isomorphism $\iota\colon\mathbb C\simeq\overline{\mathbb Q}_\ell$. At geometric Frobenius $\chi_\ell(\phi)^{-1}=q_w$ we have $\iota(B_w)=B=\prod_{i<d}(X-\chi_\ell(\phi)^{-i})$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L326}{Divisibility by the root string for weak lifts}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L355}{Association with the Galois representation at almost all places}.}

Let $n$ be the degree of the Hecke polynomial. Multiplying the matrix by $\alpha=\alpha(\phi)$ transforms the characteristic polynomial by $P(X)\mapsto\alpha^n P(\alpha^{-1}X)$. Since $|\alpha|_\ell=1$, this scales the coefficients by units. The coefficientwise congruence from the association becomes
\[
 \alpha^n\iota(T_w)B\equiv\operatorname{charpol}(N_x(\phi))\equiv S B .
\]
Use $A=\alpha^n\iota(T_w)$ and $A'=S$ in \statementref{Lemma}{lem:c-hecke-chain-integral-normalization} to obtain an integral polynomial $E_0$ satisfying $A\mid E_0$ and $E_0(1)=1$. Since $\alpha^n$ is a unit, we also have $\iota(T_w)\mid E_0$. Transport back through $\iota^{-1}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L374}{Root-string factorization and scaling of the Hecke congruence}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{205}.}
\begin{lemma}[A neighborhood avoiding the root $1$ and a set of allowed places]
\label{lem:c-hecke-allowed-frobenii}
\emitthmsource
Let $T=\vartheta^{-1}R$ be the auxiliary twist of the main summand. Take base-level data for the lifts and integral normalized characteristic polynomials. Let $W$ consist of the Frobenius data whose places avoid the bad places and the base level, at which all weak lifts have the full root string whenever the congruence of \statementref{Lemma}{lem:c-hecke-local-root-chain} holds, and with main summand satisfying $|\det(I-T(\phi))|_\ell\ge1$. Then for any $\nu$ and $g$ there is $\delta$ satisfying $\chi_\ell(\delta)=1$ such that $W$ belongs to the Frobenius filter at $\delta^{\ell^\nu}g$.
\end{lemma}
\begin{proof}
The main-summand conditions give inertia element $\gamma$ at some level prime acting on $R$ by scalar $y$. Put $u=y^{\ell^\nu}$. Then $|u^j-1|_\ell=1$ for $1\le j\le4r'+2$, where $r'$ is the rank of $R$. The level prime differs from $\ell$ and the auxiliary twist is unramified there. Thus $\chi_\ell(\gamma)=\vartheta^{-1}(\gamma)=1$, and
\[
 T((\gamma^i)^{\ell^\nu}g)=u^i T(g).
\]
Fix an eigenvalue $\mu$ of $T(g)$. For $0\le i<j\le r'$, if $u^i\mu$ and $u^j\mu$ are both congruent to $1$, then $|u^i\mu|_\ell=1$ and
$|u^i\mu(u^{j-i}-1)|_\ell<1$, contrary to $|u^{j-i}-1|_\ell=1$. Thus each eigenvalue excludes at most one index $i$. There are at most $r'$ eigenvalues, so one of the $r'+1$ indices, say $i$, satisfies
\[
 |\det(I-u^iT(g))|_\ell=\prod_\mu |1-u^i\mu|_\ell\ge1.
\]
The determinant and the representation are continuous, and the $\ell$-adic open unit ball is also closed. Thus the bound persists in a neighborhood of $\delta^{\ell^\nu}g$, where $\delta=\gamma^i$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L242}{Inertia scalar and triviality of the twist}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L224}{A locally uniform determinant bound}.}

Avoiding the bad places and base level excludes finitely many places. There are only finitely many base-level eigensystems, so take the finite intersection of the almost-everywhere assertions of \statementref{Lemma}{lem:c-hecke-local-root-chain} in the Frobenius filter. Intersect with the determinant bound to get $W$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L265}{Intersecting the conditions in the Frobenius filter}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{279}.}
\begin{lemma}[A Taylor--Wiles prime triangle with full root strings]
\label{lem:c-hecke-root-chain-triangle}
\emitthmsource
In the setting of \statementref{Lemma}{lem:c-hecke-allowed-frobenii} and the main-summand trace decomposition, let $g_1$ be a topological generator modulo the cyclotomic kernel, put $u=\chi_\ell(g_1)$, and suppose $u^a-1\mid\ell^h$ for all $0<a<t$. Let $d$ be the rank difference and $y$ the given half-gap, and suppose $\ell\le y^2$ or $h=0$. Then there are an index set $J$ and positive exponents $d_j<d$ such that at every depth $\nu>0$ there is a prime triangle avoiding the bad places and base level, with single-step loss $yh$ and total loss $y^{22}h$. For each $j\in J$ there is also an integral polynomial $H_j$, independent of the eigensystem, with $H_j(1)=1$. Every base-level weak lift residually congruent to the designated lift $x_0$ in characteristic polynomials has normalized Hecke polynomial at $w_j$ containing the root string $\prod_{i<d}(X-q_{w_j}^i)$, with remaining factor dividing the complex image of $H_j$.
\end{lemma}
\begin{proof}
Use the allowed set $W$ from \statementref{Lemma}{lem:c-hecke-allowed-frobenii}. The rank bound gives $d\le t$, and the half-gap bound gives $N+d<y$, where $N$ is the cyclotomic conductor. Apply \statementref{Theorem}{thm:c-prime-triangle} with $d$ in place of $t$ to get the prime triangle, with all selected places in $W$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L342}{The rank difference and cyclotomic conductor in the half-gap bound}.}

Write $S_0(g,X)=\operatorname{charpol}(T(g))$. The trace decomposition applied to $g^k$ identifies the trace of $N_{x_0}(g)^k$ with that of $T(g)^k$ plus those of $d$ powers $k$ of the cyclotomic character. Newton's identities give
\[
 \operatorname{charpol}(N_{x_0}(g))=S_0(g,X)\prod_{i<d}(X-\chi_\ell(g)^{-i}).
\]
At $w_j$, the last condition of $W$ gives $|S_0(\phi_j,1)|_\ell\ge1$. For every weak lift $x$ congruent to $x_0$ use $S_0(\phi_j,X)$ in \statementref{Lemma}{lem:c-hecke-local-root-chain} to obtain an integral polynomial $H_{j,x}$. There are finitely many base-level weak lift eigensystems, so take $H_j=\prod_x H_{j,x}$, with empty product $1$. Each factor has value $1$ at $1$. The remaining factor of every weak lift divides the complex image of $H_j$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L351}{The trace decomposition and a common multiple of the local remaining factors}.}
\end{proof}

\section{A common denominator operator and regular families of twists}
\label{sec:c-denominator}

We first use the Ribet coefficient to correct individual lift generators and combine the resulting operators into a common denominator-clearing operator on the image of the good forms. Summing the losses over primes gives a common budget. \statementref{Lemma}{lem:c-main-pair-height} uses the bound for the rank-one projection, and \statementref{Lemma}{lem:c-single-volume-height} uses the bound for the projection onto the good lift image. \statementref{Lemma}{lem:c-good-twists-volume} uses the regular family constructed here for all steps at once.

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{519}.}
\begin{lemma}[The first-order denominator estimate at the base level]
\label{lem:c-base-denominator}
\emitthmsource
Fix an auxiliary twist $\xi$, compatible residue types, and the base level for the type. Suppose that after adding any finite auxiliary level outside the bad places, the normalized Galois representations $N_\lambda$ of the eigensystems $\lambda$ satisfy the type's conjugate self-duality, inertia labels, and weight conditions. On inertia above the twist modulus and its conjugate suppose they satisfy
\[
 (N_\lambda(g)-\psi_\xi(g)I)(N_\lambda(g)-I)=0 .
\]
where $\psi_\xi$ is the Galois character attached to $\xi^{-1}$. Let $\mathcal X$ be a family of lift eigensystems. For each $\lambda\in\mathcal X$ suppose the normalized trace is the sum of that of its twisted main summand and the first $t'$ inverse cyclotomic characters. Suppose the twisted main summand has the lattice needed for the descent theorem. Fix a base-level system $\lambda_0\in\mathcal X$ and suppose its main summand has finite Selmer length bound $S_\ell$. Use $R_\ell,r',t',\mathrm{loc}_\ell,\mathrm{err}_\ell$ for the ramification budget, source rank, rank difference, and two losses, respectively, and let $L_\ell=S_\ell+2t'R_\ell+r'\mathrm{loc}_\ell+\mathrm{err}_\ell$. Then there is an auxiliary level and a spectral weight $s$ on it satisfying
\[
 v_\ell(G_0^2s(\lambda_0))\le L_\ell.
\]
Moreover, suppose base-level forms $l,z$ satisfy integrality of $G_0l$, spectral support of $z$ in $\mathcal X$, and equality of the values of $l,z$ at each base-level weak lift eigensystem. Then $G_0^2D_s z$ is integral, where $D_s$ multiplies the $\lambda$ component by $\iota^{-1}(s(\lambda))$.
\end{lemma}
\begin{proof}
Put $\delta_g(\lambda)=\det(I-N_\lambda(g))$. Continuity of normalized representations and compactness of the Galois group bound the positive and negative powers of $N_\lambda(g)$ for fixed $g$. If some eigenvalue $\alpha$ had modulus different from $1$, iterating the positive or negative powers on an eigenvector would contradict boundedness. Thus every eigenvalue is a unit and the characteristic coefficients are integral. In particular $\delta_g(\lambda)$ is integral.

For each base-level eigensystem $k$ that is not a weak lift choose $g_k$ with $b_k=\delta_{g_k}(k)\ne0$. There are finitely many base-level systems, so the following elements are defined.
\[
 \delta_0(\lambda)=\prod_k \bigl(b_k-\delta_{g_k}(\lambda)\bigr),
 \qquad b_0=\prod_k b_k\ne0 .
\]
For every base-level system that is not a weak lift, the corresponding factor in the product vanishes. At a lift eigensystem the normalized trace contains the zeroth inverse cyclotomic power, so the characteristic polynomial has root $1$ by recovery from the traces of powers. Thus $\delta_g(\lambda)=0$ for all $g$, and $\delta_0(\lambda)=b_0$.

Use the cyclotomic character to choose $g_1$ so that its $a$-th power value minus $1$ divides $\ell^h$ for every $0<a<t$, where $h\le v_\ell(G_0)$. When $\ell>r_0^{16}$ we may take $h=0$. The auxiliary prime triangle fixes its index set $J$ before allowing any positive integral depth. Choose $\nu>0$ sufficiently large that
\[
 2n'!\,(b_0G_0^2)^{|J|+1}\mid \ell^\nu
\]
holds in the $\ell$-adic integer ring. Such a depth exists because the left side is nonzero and integral. \statementref{Lemma}{lem:c-hecke-root-chain-triangle} gives auxiliary places $(w_j)_{j\in J}$ at depth $\nu$. They avoid the bad places and base level. Each base-level weak lift congruent to $\lambda_0$ modulo the $\ell$-adic maximal ideal has normalized Hecke polynomial at $w_j$ containing the full root string $\prod_{e=0}^{t'-1}(X-q_{w_j}^{\,e})$, and its remaining factor divides an integral polynomial $H_j$ independent of the system and satisfying $H_j(1)=1$. This applies to every base-level system with $\delta_0(\lambda)\ne0$, since such a system is a weak lift.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L124}{The cyclotomic element and separation depth}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L297}{An auxiliary prime triangle controlling the root strings}.}

Apply \statementref{Lemma}{lem:c-ribet-columns} on the auxiliary-level trace ideal, using the types and quadratic inertia relations of all systems, the twisted lattices for $\mathcal X$, and the Selmer length bound at $\lambda_0$. The common Ribet element on $\mathcal X$ has no monomials at proper divisors of $\prod_{j\in J}X_j$, and its $\prod_j X_j$ coefficient $d$ at $\lambda_0$ satisfies $v_\ell(G_0^2d)\le L_\ell$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L479}{Top coefficient bound for the Ribet element}.}

\statementref{Lemma}{lem:c-hecke-ribet-polynomial} realizes the Ribet element as a polynomial $F$ over the auxiliary-level Hecke algebra. Choose a Hecke weight $A$ with value $1$ on systems congruent to $\lambda_0$ and $0$ on the others, and define the spectral weight
\[
 s(\lambda)=A(\lambda)^{|J|+1}\,[\textstyle\prod_j X_j]F(\lambda).
\]
At $\lambda_0$ we have $s(\lambda_0)=d$. For integrality, $\delta_0-b_0$ lies in the ideal generated by the $\delta_{g_k}$, so $(\delta_0-b_0)F$ lies in the ideal relating traces and auxiliary-place operators. Denote the action of the Hecke weight $u$ by $D_u$. For forms $l,z$ in the hypotheses, $D_{\delta_0}z=b_0z$, and equality of the weak-lift components gives $D_{A\delta_0}l=D_{A\delta_0}z=b_0D_Az$. Since $z$ is supported on $\mathcal X$, every lower coefficient of $F$ acts by zero on $z$. This verifies the conditions of \statementref{Lemma}{lem:c-integral-top-coefficient}: the root strings control all systems with $A\delta_0\ne0$, the depth gives the divisibility, and the lower coefficients vanish on $z$. Thus the output $d_0G_0 D_s z$ is integral, where $d_0$ is a positive integer making $d_0l$ integral. Take $d_0=G_0$ to conclude.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean\#L641}{The integral top-coefficient operator from the trace ideal}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{1021}.}
\begin{lemma}[A denominator-clearing operator for one lift generator]
\label{lem:c-one-generator-denominator}
\emitthmsource
Keep the descent spaces, prime $\ell$, isomorphism $\iota$, group algebra operator $e$, and auxiliary twist $\xi$. Let $R_\ell$ be the ramification budget, $r'$ the source rank, and $t'$ the rank difference.
Suppose $Z\subseteq V$ is spanned by lift generators compatible with the twist. Such a generator belongs to $Z$ and is in the image of a suitable type projector, contained in $\operatorname{im}e$. Its lift Hecke system has the corresponding main Galois summand and twisted lattice.
For a fixed nonzero generator $v_0$ suppose the twisted main summand has finite divisible-coefficient Selmer length bound $S_\ell$. Write
\[
 L_\ell=S_\ell+2t'R_\ell+r'\mathrm{loc}_\ell+\mathrm{err}_\ell ,
\]
where $\mathrm{loc}_\ell$ is the local defect per unit of source rank and $\mathrm{err}_\ell$ the congruence error.
There is a linear map $G$ from $V$ to its underlying algebraic space of forms such that every lift generator $v$ satisfies $Gv=\mu_v v^{\mathrm{alg}}$ and $v_\ell(\iota(\mu_{v_0}))\le L_\ell$.
If $y\in V$ is integral at $\iota$ and orthogonal to all false lifts, the target form with underlying algebraic form $G(\Pi_Zy)$ is integral at $\iota$.
\end{lemma}
\begin{proof}
Choose a type projector $C$ containing $v_0$ in its image. Each generator has a Hecke eigensystem away from the level. The projector $C$ either annihilates it or preserves its eigensystem and fixes the vector.
Let $\mathcal X$ be the set of eigensystems of these generators and $\lambda_0$ the system of $v_0$.
Take the base level of $C(V)$. Compatibility of the type with the descent pair gives the required Galois types and quadratic twisting inertia relations. When $y$ is integral, $G_0(Cy)^{\mathrm{alg}}$ has integral coordinates, with $G_0$ the product of the orders of the selected residue linear groups.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L1053}{Choosing the type, base level, and main system}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L960}{Twisted lattices for the eigensystems and the specified Selmer length}.}

\statementref{Lemma}{lem:c-base-denominator} gives a spectral weight $s(\lambda)$ at an auxiliary level. Write $D_s$ for the diagonal operator multiplying the $\lambda$ eigenspace by $\iota^{-1}(s(\lambda))$.
The lemma gives two conclusions. First,
\[
 v_\ell(G_0^2s(\lambda_0))\le L_\ell .
\]
Second, let $l,z$ be base-level algebraic forms. If $G_0l$ is integral, the spectral support of $z$ is in $\mathcal X$, and $l,z$ agrees at every base-level weak-lift eigensystem, then $G_0^2 D_s z$ has integral coordinates. The first-order estimate needs bounded Selmer length only at $\lambda_0$ and requires a twisted lattice for each other system in $\mathcal X$.

Define $Gv=G_0^2D_s(Cv)^{\mathrm{alg}}$. The projector $C$ kills or fixes each generator, so $G$ acts by the indicated scalar on each. In particular the coefficient at $v_0$ is $G_0^2\iota^{-1}(s(\lambda_0))$, with the required valuation bound.

For $y$ integral at $\iota$ and orthogonal to the false lifts, set $l=(Cy)^{\mathrm{alg}}$ and $z=(C\Pi_Zy)^{\mathrm{alg}}$. Then $G_0l$ is integral. The vector $\Pi_Zy$ is a combination of generators and $C$ preserves their eigensystems, so the spectral support of $z$ is in $\mathcal X$. For the weak-lift condition let $M\subseteq V$ be the intersection of the kernels of all $D_u\circ(\cdot)^{\mathrm{alg}}$ with spectral weights $u$ supported only on weak lifts. Weights outside the base level do not affect $C(V)$. Every eigenvector in $C(V)$ outside $M$ belongs to a weak lift eigensystem, so \statementref{Lemma}{lem:c-weak-lift-hecke-root} gives one operator at $w$ killing them all. Since the generators of $Z$ are simultaneous eigenvectors, $Z$ is invariant under $C$ and the Hecke operators outside the level. \statementref{Lemma}{lem:c-type-projection-false} now gives $C(y-\Pi_Zy)\in M$, so $l$ and $z$ agree on their weak-lift components. The base-level estimate makes $G(\Pi_Zy)=G_0^2D_s z$ integral. Integrality of all coordinates at points integral above $\ell$ is equivalent to $\iota$-norm at most $1$ everywhere. Thus the target form is integral at $\iota$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L940}{Integrality of algebraic coordinates and the target lattice}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{1145}.}
\begin{lemma}[A common denominator operator for all lift generators]
\label{lem:c-common-denominator}
\emitthmsource
Use the setting of \statementref{Lemma}{lem:c-one-generator-denominator}.
If $Z$ is spanned by lift generators of Selmer length at most $S_\ell<\infty$, there is an operator $\Lambda\in\operatorname{End}_{\mathbb C}(Z)$ preserving each eigenspace of each Hecke polynomial operator at split places outside the level. Its eigenvalues $\mu$ satisfy $v_\ell(\iota(\mu))\le L_\ell$.
Moreover, for each $y$ integral at $\iota$ and orthogonal to all false lifts, $\Lambda\Pi_Zy$ is integral at $\iota$.
\end{lemma}
\begin{proof}
Choose a basis $(v_i)_{i=1}^d$ of $Z$ from the lift generators.
For each $v_k$ apply \statementref{Lemma}{lem:c-one-generator-denominator} to get $G_k$. Write $a_{ki}$ for the scalar coefficient of $G_kv_i$ relative to $v_i^{\mathrm{alg}}$.
On $Z$ define $A_k$ by $A_kv_i=a_{ki}v_i$. The underlying algebraic forms of $A_k$ and $G_k$ agree on all of $Z$.
Thus $A_k$ sends every qualifying $\Pi_Zy$ into the integral lattice and satisfies $v_\ell(\iota(a_{kk}))\le L_\ell$.

For each column $i$ divide the linear form $\sum_k\iota(a_{ki})X_k$ by its coefficient $\iota(a_{ki})$ of largest absolute value.
The resulting linear form has integral coefficients and by $\iota(a_{ii})\ne0$ has nonzero reduction over $\overline{\mathbb F}_\ell$.
The product of finitely many such linear forms takes a nonzero value over the infinite field $\overline{\mathbb F}_\ell$. Choose an integral lift $(d_k)$ of the point, giving
\[
 \left|\sum_k d_k\iota(a_{ki})\right|_\ell\ge |\iota(a_{ii})|_\ell .
\]
Thus every eigenvalue of $\Lambda=\sum_k\iota^{-1}(d_k)A_k$ satisfies the valuation bound. Integral linear combinations preserve the required projection integrality.
Each Hecke polynomial operator outside the level is diagonal in the same basis, so commutes with $\Lambda$ and its eigenspaces are invariant under $\Lambda$. When $Z=0$ take the identity.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/HeckeStrings.lean\#L80}{An integral linear combination giving the common diagonal operator}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FirstOrder/DenominatorBound.lean}{1236}.}
\begin{lemma}[Determinant and integral pairings for the denominator operator]
\label{lem:c-clearing-determinant}
\emitthmsource
Use the preceding notation and put
\begin{equation}
 c_\ell=\mathrm{loc}_\ell+(1+2t)e_\ell+\mathrm{err}_\ell+v_\ell(G_0),
 \qquad e_\ell=(4f+3)r_0v_\ell(G_0)+2^{-\ell}.
\label{eq:c-clearing-determinant}
\end{equation}
Suppose both the ramification budget of the auxiliary twist and the Selmer length bound for the generators are $e_\ell$.
There exists $\Lambda_\ell\in\operatorname{End}_{\mathbb C}(Z)$ satisfying
\[
 |\iota(\det\Lambda_\ell)|_\ell
 \ge\exp\bigl(-\dim_{\mathbb C}Z\;r'c_\ell\log\ell\bigr).
\]
If $y'$ is integral at $\iota$ and orthogonal to all the false lifts, then $\Lambda_\ell\Pi_Zy'$ is integral at $\iota$.
If $y$ is integral at each $\ell$-adic place above $\ell$, the pairing $\langle y,\Lambda_\ell\Pi_Zy'\rangle$ is also integral at $\iota$.
\end{lemma}
\begin{proof}
When $Z=0$ take the identity. Its determinant is $1$ and both the resulting form and pairing are zero.
Otherwise the type conditions of a nonzero generator give $1\le r'\le r_0$ and $t'\le t$, and all class stabilizer orders at the level divide $G_0$.
\statementref{Lemma}{lem:c-common-denominator} gives $\Lambda$. Set $\Lambda_\ell=G_0\Lambda$, which preserves the required projection integrality and has eigenvalue valuations at most
\[
 e_\ell+2t'e_\ell+r'\mathrm{loc}_\ell+\mathrm{err}_\ell+v_\ell(G_0)
 \le r'c_\ell .
\]
Count each eigenvalue with algebraic multiplicity in the determinant and use $|\ell|_\ell=\ell^{-1}$ to obtain the lower bound.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/TraceRelations.lean\#L140}{Denominator-clearing budget per unit of source rank}.}

Distribute $G_0$ into each summand of the class-sum pairing.
The local pairing for each class is integral at $\iota$. The first input $y$ is integral at all places above $\ell$, including the conjugate places, and the second $\Lambda\Pi_Zy'$ is integral at $\iota$.
Since the weights are reciprocal stabilizer orders, $G_0$ clears all their denominators.
The sum of the integral terms is integral, proving the pairing claim.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean\#L1300}{Integral pairings in the class sum}.}
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FitTwistsExist.lean}{475}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L495}{Denominator bounds on the lift of the good forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L507}{Projection pairing bound for a main critical pair}.}
\begin{lemma}[Controlling twist denominators at a finite place]
\label{lem:c-local-twist}
\emitthmsource
Fix admissible data $D$, a prime $\ell$, and an isomorphism $\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell$.
Write $G_0=\prod_w|\mathrm{GL}_{r_0t}(\mathbf k_w)|$ for the product of the orders of the linear groups at the selected finite places and $h_1$ for the number of double cosets of $\Ugrp(1)$ at the selected level. Let $c_\ell$ be the clearing exponent in the common denominator estimate, with its terms given in the proof of \statementref{Lemma}{lem:c-regular-family}. Put
\[
 e_\ell=(4f+3)r_0v_\ell(G_0)+2^{-\ell},\qquad
 B_\ell=\bigl(c_\ell+v_\ell(h_1)\bigr)\log\ell .
\]
Then there is an $m$-fold twist $\tau$ whose modulus norm is coprime to $\ell$ and for which the following hold simultaneously for all $1\le j\le m$, writing $\xi=\tau^j$. First, for each ramified critical pair $p=(\nu,z)$ and sign $s=\pm1$,
\[
 \bigl|\iota\bigl(\operatorname{ratio}_p(\xi,s)^{-1}\bigr)\bigr|_\ell
 \le \ell^{e_\ell},
\]
where $\operatorname{ratio}_p(\xi,s)$ is the ratio of absolute values of the corresponding partial Hecke $L$-values.
Second, both projection denominator bounds use budget $B_\ell$. Let $Z$ be the image of the twisted lift of good forms at step $j$ and $P_Z$ its orthogonal projector. Then there is $\Lambda\in\operatorname{End}_{\mathbb C}(Z)$ satisfying
\[
 |\iota(\det\Lambda)|_\ell\ge \exp(-\dim_{\mathbb C}Z\ r_0 B_\ell),
\]
and for every form $y$ integral at $\iota$ and orthogonal to the relevant false lifts, $\Lambda P_Z y$ is integral at $\iota$. Moreover, for each main critical pair (\emph{main pair}) at step $j$ and test forms $\Xi,\Xi'$, their orthogonal projections onto the line $Z_1$ spanned by the rank-one lift of the constant form satisfy
\[
 \bigl|\iota(\langle P_{Z_1}\Xi,P_{Z_1}\Xi'\rangle)\bigr|_\ell\le e^{B_\ell}.
\]
A test form (\emph{test form}) is integral at every $\ell$-adic place and orthogonal to the specified false lifts in the descent kernel.
\end{lemma}
\begin{proof}
\emph{Choosing the twist for all steps at once.}
Let $\mathcal S$ be the Hecke eigensystems in the good forms on the final definite space $W_m$. Distinct nonzero simultaneous eigenspaces form a direct sum in a finite-dimensional space, so $\mathcal S$ is finite.
For each pair $(j,q)$ ($q\in\mathcal S$), take the rank-$r_0$ main summand $R_{j,q}$ of the untwisted lift at step $j$. For each main critical pair $p$ at step $j$, take also the rank-one main summand $R_{p,j}^{(1)}$ from the trivial eigensystem on $\Ugrp(1)$.
The main-summand conditions include conjugate self-duality, Hodge--Tate jumps, and inertia at the level. They describe the Galois trace of each twisted lift as that of this summand plus a string of characters.
Both index sets are finite. For the main critical pairs, $z$, the archimedean weights, and the residue characters at finite level have finite ranges.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/GaloisRepresentations/RowsFromEigensystems.lean\#L480}{Main summand of an eigensystem}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L297}{Main summand of a main critical pair}.}

Combine the two families of summands into a finite disjoint union and apply \statementref{Lemma}{lem:c-selmer-simultaneous-twist} to get one twist $\tau$. Each power $\xi=\tau^j$ ramifies at every modulus place, and those places avoid all places above $\ell p_0p_1N$ and their conjugates. The inverse Galois character $\psi_\xi$ for each power has total ramification cost at most $e_\ell$ at the twisting places. Each twisted main summand has divisible-coefficient Selmer length at most $e_\ell$.
The Selmer conditions here are unramified outside the places above $\ell M$, the twisting places, and their conjugates, crystalline above $\ell$, and zero at the specified inertia element. That element acts on the lattice by a scalar differing from $1$ by a unit.
The lemma also bounds valuations of the ratios for all ramified critical pairs by $v_\ell\bigl(\iota(\operatorname{ratio}_p(\xi,s))\bigr)\le e_\ell$. Converting by $|\ell|_\ell=\ell^{-1}$ bounds the absolute values of the inverse ratios. The modulus norm is coprime to $\ell$ because the auxiliary modulus avoids the places above $\ell$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/TwistingTheorem.lean\#L370}{Simultaneous twisting of finitely many main summands}.}

\emph{Verifying the spanning conditions for the denominator theorem.}
Fix $j$ and put $\xi=\tau^j$. The space $Z$ is spanned by the lifts of good Hecke eigenforms of each type.
For a nonzero generator its source eigensystem $q$ also occurs in $W_m$, since the multiplicities in the good parts of the inner forms are equal.
The vector is in the image of the type projector at the selected places. Its type contains at least one primitive label over each level prime. After twisting by $\xi$ the relevant labels do not have the root $1$ and the type projection has image in that of the good idempotent $e_0$.
Its Hecke polynomial at a split place outside the level is the lift polynomial of $q$.
Together with $R_{j,q}$ and its Selmer length bound, this verifies the denominator theorem's conditions for the generators. On the two sides of the twist, the $\Ugrp(1)$ characters of the descent pair differ by $\xi$.
For the main critical pair take label $X-1$ and generate $Z_1$ by the lift of the constant function. The trivial eigensystem and $R_{p,j}^{(1)}$ verify the same conditions.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L326}{Types and eigensystems of the good lifts}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L415}{Generators for both spaces}.}

\emph{A common denominator from the generators.}
\statementref{Lemma}{lem:c-clearing-determinant} gives a common denominator operator on the rank-$r_0$ lift space. It sends $P_Zy$ into the lattice integral at $\iota$ and has determinant of $\ell$-adic absolute value at least $\exp(-\dim Z\ r_0 c_\ell\log\ell)$.
The generators satisfy the type and lift eigensystem conditions by the preceding argument, and \statementref{Lemma}{lem:c-selmer-simultaneous-twist} gives the ramification and Selmer length budgets.
By $B_\ell\ge c_\ell\log\ell$ this lower bound gives the claim for $Z$.
\statementref{Lemma}{lem:c-clearing-determinant} also applies to the line $Z_1$ for the main critical pair. The source rank is $1$, so the denominator operator is a scalar and comes with the integral pairing bound.

\emph{The line pairing for a main critical pair.}
Let $\phi$ be the lift of the constant form and put $P=P_{Z_1}$. If $\phi=0$, the pairing vanishes.
Suppose $\phi\ne0$ and write $T(a)$ for normalized central translation with the central character factor.
The selected level of $\Ugrp(1)$ is torsion-free, so choose class representatives $a_c$ integral above $\ell$ and put $\Xi''=\sum_c T(a_c)^{-1}\Xi'$.
Each translation preserves integrality and fixes $\phi$, so $P\Xi''=h_1P\Xi'$.
If $u$ is a false lift in $\phi^\perp$ at a split place outside the level, then $T(a_c)$ preserves the image of the type projector and the kernel of the Hecke polynomial. Its sum of forward translates is killed by descent. Indeed, pointwise the sum of the descent kernels at the $h_1$ class representatives is $\phi$ since the level is torsion-free, so the descent value is $\langle\phi,u\rangle=0$.
Thus $\Xi'$ is orthogonal to $\sum_c T(a_c)u$, hence $\Xi''$ is orthogonal to $u$. It follows that $\Xi''$ satisfies the input conditions of the line denominator theorem.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/OneLift/HeckeValues/CentralAction.lean\#L170}{Central translations, descent, and test forms}.}

The common operator on the line is scalar $\mu$, satisfying $|\iota(\mu)|_\ell\ge\exp(-c_\ell\log\ell)$.
Apply the integral pairing bound to $\Xi$ and $\mu P\Xi''$ to get
\[
 |\iota(\mu h_1\langle\Xi,P\Xi'\rangle)|_\ell\le1 .
\]
Then $\langle\Xi,P\Xi'\rangle=\langle P\Xi,P\Xi'\rangle$ and $|\iota(h_1)|_\ell=\ell^{-v_\ell(h_1)}$ give the bound $e^{B_\ell}$.
Thus the same $\tau$ satisfies both denominator conditions at every step.
\end{proof}

\thmsource{Lean source: \leansourcelink{src/New/Congruences/FitTwistsExist.lean}{517}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L531}{Summing the budgets over finite sets of primes}.}
\begin{lemma}[Existence of regular families of twists]
\label{lem:c-regular-family}
\emitthmsource
Fix admissible data $D$. For every finite-place isomorphism $\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell$ choose an $m$-fold twist $\theta_\iota$ whose modulus norm is coprime to $\ell$ and which satisfies the following two properties.
First, for every $1\le j\le m$, ramified critical pair $p$, and sign $s=\pm1$, the family $\bigl(\operatorname{ratio}_p(\theta_\iota^j,s)^{-1}\bigr)_\iota$ has height at most $x_1$.
Second, for each $j$ there is a family of nonnegative reals $B_\ell$ such that at each isomorphism $\iota$ above $\ell$, the twist $\theta_\iota^j$ satisfies both projection denominator bounds of \statementref{Lemma}{lem:c-local-twist} with budget $B_\ell$, and for every finite set $T$ of primes,
\[
 \sum_{\ell\in T}B_\ell
 \le B_0.
\]
\end{lemma}
\begin{proof}
Choose the twist $\theta_\iota$ for each $\iota$ by \statementref{Lemma}{lem:c-local-twist}. Its local conclusions hold simultaneously for all $j,p,s$.
Retain the lemma's notation $e_\ell,B_\ell,G_0,h_1$. These budgets depend only on the prime $\ell$, so they apply to every isomorphism above $\ell$.
We estimate the inverse ratio heights and the logarithmic projection denominator budgets in turn.

For any positive integer $n$, prime factorization gives $\sum_{\ell\in T}v_\ell(n)\log\ell\le\log n$.
In addition, using $\log\ell\le\ell$ we have
\[
 \sum_{\ell\in T}2^{-\ell}\log\ell
 \le \sum_{n=1}^{\infty} n 2^{-n}=2.
\]
so the local twist errors satisfy
\[
 \sum_{\ell\in T}e_\ell\log\ell
 \le (4f+3)r_0\log G_0+2\le x^{999}\le x_1 .
\]
where the middle step uses the admissible-data scale bound on the selected level group orders.
For any given $j,p,s$ use common multiplier $1$, archimedean budget $0$, and finite-place budget $e_\ell$ in the height definition. The local inverse ratio bound and the weighted sum above give the required height.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L65}{Sums of valuations and geometric series}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L176}{Sum of the twist errors}.}

To estimate $B_\ell$, expand the clearing exponent as
\[
 c_\ell
 =\mathrm{loc}_\ell+(1+2t)e_\ell+\mathrm{err}_\ell+v_\ell(G_0).
\]
where $\mathrm{loc}_\ell$ is the local defect term and $\mathrm{err}_\ell$ the first-order congruence error.
First sum the local defects. Write $h=r_0^8$ and $b_0=b$, and set
\[
 \Pi=\prod_{\max(0,b_0-30h^3)<n\le b_0+30h^3}n .
\]
Then $\mathrm{loc}_\ell$ is defined by
\[
 \mathrm{loc}_\ell
 =4f\,10^6\,\frac{m}{k}
  \bigl(b_0v_\ell(M)+v_\ell((2b_0)!\Pi^{h^3})\bigr).
\]
The product has at most $60h^3$ factors, each at most $b_0+30h^3$, so $\Pi^{h^3}\le(b_0+30h^3)^{60h^6}$.
Prime factorization and the scale conditions give\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L90}{Sum of the local defect terms}.}
\begin{align*}
 \sum_{\ell\in T}\mathrm{loc}_\ell\log\ell
 &\le 4f\,10^6\,\frac{m}{k}
    \bigl(b_0\log M+\log((2b_0)!(b_0+30h^3)^{60h^6})\bigr)\\
 &\le 4\cdot10^6 e^{180} f\frac{m}{k}b\log b .
\end{align*}

The error is $\mathrm{err}_\ell=t\,v_\ell(A_{\mathrm{odd}})+c\,v_\ell(G_0)$, where $A_{\mathrm{odd}}$ is the positive integer for the odd character class length bound, and
\[
 c=8ft+2+(4t+1)h^{22}+h.
\]
The odd class bound gives $A_{\mathrm{odd}}\le 2^{4(q_1d+t+3)^{27}}h_E$, with $h_E$ the ideal class number of $E$.
Using $\log h_E\le x^{30}$ and the scale bound gives $\log A_{\mathrm{odd}}\le x^{2000}$, and hence
\[
 \sum_{\ell\in T}\mathrm{err}_\ell\log\ell
 \le t\,x^{2000}+c\log G_0\le x^{4000}.
\]
Likewise $h_1\le\exp(x^{30})$ gives $\sum_{\ell\in T}v_\ell(h_1)\log\ell\le x^{30}$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L158}{The odd class bound, error, and class number term}.}

Substitute all the bounds into $B_\ell$ to obtain
\[
 \sum_{\ell\in T} B_\ell
 \le 4\cdot10^6 e^{180} f\frac{m}{k}b\log b
 +(1+2t)x^{999}+x^{4000}+\log G_0+x^{30}
 \le \frac{fa(\log b)^3}{mk}.
\]
The last inequality is the admissible-data bound for the denominator budget, where $\frac{fa(\log b)^3}{mk}=B_0$. This family $B_\ell$ works at every step, so $(\theta_\iota)_\iota$ is a regular family of \statementref{Definition}{def:regular-twist-family}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FitTwistsExist.lean\#L232}{The denominator budget}.}
\end{proof}

\chapter{Large-Gap Discrete Series and Periods at the Real Place}
\label{chap:discrete-series}
\label{chap:appendix-ds}

\begin{chapterguide}
This chapter gives a quantitative lower bound for the absolute value of a discrete series period integral on a real unitary group. The proof combines the Gaussian approximation of Flensted--Jensen matrix coefficients near the identity, their rapid decay in operator norm away from the identity, and a volume comparison for operator-norm balls on the unitary group. The final section applies the period bound to the Bessel test in \statementlink{thm:enough-forms}{Theorem~B} and to the spanning by auxiliary forms in \statementlink{thm:long-forms}{Theorem~C}.
\end{chapterguide}

\section{Discrete series coefficients and steep parameters}
\label{sec:ch8-steep-params}

Let $I$ be a nonempty finite index set and $\varepsilon\colon I\to\{1,-1\}$ a sign function. Write $D_\varepsilon=\operatorname{diag}(\varepsilon)$ and set
\[
\Ugrp(\varepsilon)=\bigl\{g\in\operatorname{GL}(\CC^I)\mid g^*D_\varepsilon g=D_\varepsilon\bigr\},
\qquad
K_\varepsilon=\Ugrp(\varepsilon)\cap \Ugrp(|I|).
\]
We take Haar measure of total mass $1$ on the maximal compact subgroup $K_\varepsilon$. In this chapter $g^*$ denotes conjugate transpose, $\|\cdot\|_{\mathrm{op}}$ the operator norm for the standard positive definite Hermitian inner product, and $\|\cdot\|_{\mathrm F}$ the Frobenius norm.

\thmsource{Lean source: \leansourcelink{src/Lib/DiscreteSeries/FlenstedJensen/Defs.lean}{159}.}
\begin{definition}[Doubled parameters and large gaps]
\label{def:ch8-large-gap}
\emitthmsource
Let $n=|I|$ and $l=2\lambda\in\ZZ^I$, and let $h$ be a nonnegative integer. Suppose that the entries of $l$ are distinct, each has the parity of $n-1$, and
\[
 |\lambda_i-\lambda_j|\ge 500n^3+h
 \qquad(\varepsilon_i\ne\varepsilon_j),
\]
Then $l$ is said to have large gaps with margin $h$. Let $\rho_l$ be the half-sum of the positive roots $e_i-e_j$ selected by $l_i>l_j$, and let $\rho_{\mathrm c,l}$ be the half-sum of the compact positive roots among them, those with $\varepsilon_i=\varepsilon_j$. The highest weight of the corresponding lowest $K_\varepsilon$-type is $\mu_l=\lambda+\rho_l-2\rho_{\mathrm c,l}$.
\end{definition}

Write $c_l$ for the normalized Flensted--Jensen matrix coefficient for the parameter $l$. Flensted--Jensen~\cite{FlenstedJensen1980} originally introduced these explicit functions for semisimple symmetric spaces and the lowest $K$-types of discrete series. For an integral weight vector $w$, define $M_w(A)$ as the product of the principal minors $\det A_{\{i:w_i\ge t\},\{i:w_i\ge t\}}$ over all positive integer thresholds $t$, multiplied by the product over all thresholds $t\le0$ of the corresponding principal minor divided by $\det A$. The minor of the empty index set is $1$. If $A$ is invertible, only finitely many factors can differ from $1$. Write $a$ for the block-diagonal part of $g$ obtained by retaining its same-sign blocks and put $z=a^{-1}g$. The identity $g^*D_\varepsilon g=D_\varepsilon$ gives $a_{\pm\pm}^*a_{\pm\pm}=1+g_{\mp\pm}^*g_{\mp\pm}$ for each same-sign block $a_{\pm\pm}$, so $a$ is invertible. The integral expression for the matrix coefficient is
\begin{equation}
\label{eq:ch8-dscoeff}
c_l(g)=
\frac{
 \displaystyle\int_{K_\varepsilon}
 \frac{M_{\mu_l}(au)\,\overline{M_{\mu_l}(u)}}
 {M_{-\lambda-\rho_l}(u^*zu)}\,du
}{
 \displaystyle\int_{K_\varepsilon}|M_{\mu_l}(u)|^2\,du
}.
\end{equation}
For $g=1$ we have $a=z=1$, and the product of principal minors $M_{-\lambda-\rho_l}(u^*zu)$ is identically $1$. The numerator and denominator then agree, and the denominator integrand is strictly positive near the identity, so $c_l(1)=1$. The decay and local approximation estimates below use this normalization. Their proofs use quantitative estimates for the principal minors in~\eqref{eq:ch8-dscoeff}. We cite the corresponding Lean input at each use.\leanfn{Lean source: \leansourcelink{src/Lib/DiscreteSeries/FlenstedJensen/Defs.lean}{180}.}

Let $J$ be another nonempty finite index set, with $m=|J|$ and sign function $\eta\colon J\to\{1,-1\}$. Let $k$ be the doubled parameter for $\Ugrp(\eta)$, and write $\mu=\mu_l$ and $\mu'=\mu_k$. Let $S$ be a group with a topology and its Borel $\sigma$-algebra, with measurable multiplication. Consider a homomorphism
\[
j\colon S\longrightarrow \Ugrp(\varepsilon)\times \Ugrp(\eta),\qquad
s\longmapsto (g_s,g'_s).
\]
The following definition describes the phase matching of the two discrete series matrix coefficients.

\thmsource{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/SteepParameters.lean}{101}.}
\begin{definition}[Laplace data]
\label{def:ch8-laplace-datum}
\emitthmsource
Let $X$ be a finite set, $e\colon X\sqcup\{0,\ldots,M-1\}\xrightarrow{\sim} I$ a bijection, $\tau\colon X\to J$ a map, and $B$ a real number. Laplace data satisfy the following four conditions.
\begin{enumerate}
\item The parameter $l$ is steep with respect to $e$ and $B$. On indices corresponding to $X$ the signs are all $+1$ and $\mu$ has value $0$. On the remaining indices the signs alternate as $(-1)^i$, and $\mu$ decreases strictly with $i$ and lies in $[-3B,-B]$.
\item For every $x\in X$, we have $\eta_{\tau(x)}=1$ and $\mu'_{\tau(x)}=0$. All $\mu'_i$ are nonnegative, and $\mu'_i\le 3B$ whenever there exists an $i'$ such that $\eta_i\ne\eta_{i'}$.
\item We have $\operatorname{tr}(g_s-1)=\operatorname{tr}(g'_s-1)$, and the phase function
\begin{equation}
\label{eq:ch8-phase}
\varphi(s)=\operatorname{tr}\bigl(\operatorname{diag}(\mu)(g_s-1)\bigr)
           -\operatorname{tr}\bigl(\operatorname{diag}(\mu')(g'_s-1)\bigr)
\end{equation}
takes values on the imaginary axis $i\RR$ and satisfies $\varphi(st)=\varphi(s)+\varphi(t)$.
\item Let $I_e\colon\CC^X\to\CC^I$ and $I_\tau\colon\CC^X\to\CC^J$ be the linear embeddings sending the standard basis vector indexed by $x$ to the standard basis vectors indexed by $e(x)$ and $\tau(x)$, respectively. For every $u\in \Ugrp(|X|)$ there exists $s\in S$ such that
\[
 g_s-1=I_e(u-1)I_e^*,\qquad
 g'_s-1=I_\tau(u-1)I_\tau^* .
\]
\end{enumerate}
\end{definition}

Given Laplace data, define the period integrand by
\begin{equation}
\label{eq:ch8-integrand}
  \theta(s)=c_l(g_s)\,\overline{c_k(g'_s)}\,\exp(-\varphi(s)).
\end{equation}
Since $\varphi(s)$ is purely imaginary, $|\theta(s)|=|c_l(g_s)|\,|c_k(g'_s)|$. The additivity of the phase also enters the localization and the logarithmic phase identity in the next section.

\section{Localization and Gaussian approximation}
\label{sec:ch8-gaussian}

Suppose $l,k$ both have large gaps with margin $h$ and their entries have absolute values at most the integer $L$. Choose $\beta\ge 3$ with $n+m+L\le\beta$ and set
\[
Q=(n+m)^2,\qquad T=Q\log\beta,\qquad
r=10^{-13}/T,\qquad t_0=\exp(-100T).
\]
In this section assume $B\ge1$ and $h\ge10^{30}T^3$. For $g\in \Ugrp(\varepsilon)$, let $g_{\mathrm{nc}}$ denote its noncompact part, obtained by keeping only the entries joining indices of opposite signs. Define $g'_{\mathrm{nc}}$ similarly.

\begin{lemma}[Real-part and decay bounds for the integrand]
\label{lem:ch8-pointwise}
Write $J_s=g_s\oplus g'_s$ and $G(s)=(2/\|J_s\|_{\mathrm{op}})^{9Q}$. Then for every $s\in S$,
\begin{align}
|\theta(s)|&\le 2\operatorname{Re}\theta(s)+12t_0,
\label{eq:ch8-cone-bound}\\
|\theta(s)|&\le G(s),&
|\theta(s)|&\le 2\operatorname{Re}\theta(s)+6\beta^{-50Q}G(s).
\label{eq:ch8-decay}
\end{align}
\end{lemma}
\begin{proof}
We first prove~\eqref{eq:ch8-cone-bound}. If $\|(g_s)_{\mathrm{nc}}\|_{\mathrm F}^2+\|(g'_s)_{\mathrm{nc}}\|_{\mathrm F}^2\ge r^2$, apply the fourth-power estimate for Flensted--Jensen coefficients to each matrix coefficient to obtain
\[
 |\theta(s)|^4
 \le \bigl((1+\|(g_s)_{\mathrm{nc}}\|_{\mathrm F}^2)
           (1+\|(g'_s)_{\mathrm{nc}}\|_{\mathrm F}^2)\bigr)^{-h}
 \le (1+r^2)^{-h}.
\]
Since $T\ge1$, we have $r^2\le1$ and $\log(1+r^2)\ge r^2/2$, so $h\log(1+r^2)\ge 5000T$. Thus $|\theta(s)|\le t_0$ and immediately $|\theta(s)|-2\operatorname{Re}\theta(s)\le3t_0$.\leanfn{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/Periods.lean}{163}.}

If the sum of the squared norms of the noncompact parts is at most $r^2$, the localization lemma gives $s_1\in S$ such that $\theta(s)=\theta(s_1)$ and the Frobenius distances of $g_{s_1}$ and $g'_{s_1}$ to the identity are both at most $4r$. In this neighborhood the logarithmic phase identity for the Laplace data allows us to replace the matrix differences in~\eqref{eq:ch8-phase} by matrix logarithms without changing the phase $\varphi(s_1)$. Each logarithm lies in the corresponding unitary Lie algebra, so its diagonal entries and weighted trace are purely imaginary. Remove the logarithmic phase from each of the matrix coefficients in~\eqref{eq:ch8-integrand}. Write $u$ for the resulting first term and $v$ for the conjugate of the second. The phase identity gives $\theta(s_1)=uv$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/Periods.lean\#L293}{Cancellation of the logarithmic phase}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/Localization.lean\#L317}{The logarithmic phase identity}.}

In this application $4rT\le10^{-12}$, and $d^2\le T$ and $d^2\log(d+L+1)\le T$ hold for both $d\in\{n,m\}$. Thus the Gaussian approximation lemma gives $a_1,a_2\in[0,1]$ with $|u-a_1|\le a_1/10+t_0$ and $|v-a_2|\le a_2/10+t_0$. Expanding $uv-a_1a_2$ and using $t_0\le1$ gives
\[
 |uv-a_1a_2|\le \frac{21}{100}a_1a_2+4t_0.
\]
Since $a_1a_2\ge0$, we obtain
\[
 |uv|-2\operatorname{Re}(uv)
 \le -a_1a_2+3|uv-a_1a_2|\le12t_0,
\]
This completes the proof of~\eqref{eq:ch8-cone-bound}.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/Localization.lean\#L664}{Localization lemma}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/GaussianShape.lean\#L332}{Gaussian approximation lemma}.}

Finally, decay in operator norm gives $|\theta(s)|\le (2/\|J_s\|_{\mathrm{op}})^c$ for each integer $0\le c\le h$. Since $h\ge18Q$, taking $c=9Q$ and $c=18Q$ gives $|\theta(s)|\le G(s)$ and $|\theta(s)|\le G(s)^2$, respectively. Put $\Delta=\max\bigl(0,|\theta(s)|-2\operatorname{Re}\theta(s)\bigr)$. Combining~\eqref{eq:ch8-cone-bound} with $|\operatorname{Re}\theta(s)|\le|\theta(s)|$ gives
\[
 0\le\Delta\le12t_0,\qquad \Delta\le3G(s)^2.
\]
Multiplying the two inequalities and taking square roots gives $\Delta\le6t_0^{1/2}G(s)=6\beta^{-50Q}G(s)$, which is~\eqref{eq:ch8-decay}.\leanfn{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/Periods.lean}{358}.}
\end{proof}

\section{A lower bound for the absolute value of the period}
\label{sec:ch8-laplace-theorem}

\thmsource{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/Periods.lean}{493}.}
\begin{theorem}[Quantitative Laplace period estimate]
\label{thm:ch8-laplace}
\emitthmsource
Take Laplace data as in \statementref{Definition}{def:ch8-laplace-datum}. Suppose $B\ge1$ and both $l,k$ have large gaps with margin $h$ and entries of absolute value at most a nonnegative integer $L$. Assume the parameters satisfy
\[
 \beta\ge10^{12},\qquad n+m+L\le\beta,\qquad
 h\ge10^{30}\bigl((n+m)^2\log\beta\bigr)^3.
\]
Let $s\mapsto g_s$ be proper and $s\mapsto g'_s$ continuous. Let $\nu$ be a right-invariant Borel measure on $S$, finite on compact sets. Then the integrand~\eqref{eq:ch8-integrand} is integrable on $S$ with respect to $\nu$. For the set
\[
 \mathcal A=\bigl\{s\in S\mid \|g_s\|_{\mathrm{op}}\le\beta+1,\
                           \|g'_s\|_{\mathrm{op}}\le\beta+1\bigr\}
\]
the absolute value of the period satisfies
\begin{equation}
\label{eq:ch8-laplace-lower}
  \nu(\mathcal A)\le
  \beta^{20(n+m)^2}\left|\int_S\theta(s)\,d\nu(s)\right|.
\end{equation}
\end{theorem}

\begin{proof}
Retain the notation $Q=(n+m)^2$ and $J_s=g_s\oplus g'_s$. The operator norm of the direct sum is the larger of the norms of its two blocks, so $\mathcal A=\{s\in S:\|J_s\|_{\mathrm{op}}\le\beta+1\}$. The map $s\mapsto J_s$ is continuous, and the inverse image of any compact set is a closed subset of the inverse image of its compact first projection. It is therefore proper. Put
\[
 \mathcal N=\bigl\{s\in S:\|J_s-1\|_{\mathrm{op}}\le(200\beta^5)^{-1}\bigr\},
 \qquad
 \mathcal U=\bigl\{s\in S:\|J_s-1\|_{\mathrm{op}}\le1\bigr\}.
\]
Since the unitary group is closed in the matrix space, all three sets are compact. The triangle inequality gives $\mathcal U\subseteq\mathcal A$.

Applying the volume covering estimate for operator-norm balls in the unitary group and its corollary on integration over shells to this proper homomorphism and right-invariant measure gives, respectively,
\begin{equation}
\label{eq:ch8-cover}
 \nu(\mathcal A)\le\beta^{16Q}\nu(\mathcal N),\qquad
 \int_S G(s)\,d\nu(s)\le16^{9Q}\nu(\mathcal U).
\end{equation}
The decay exponent $9Q$ in the second formula is strictly above the threshold $8Q$ for shell integration. By~\eqref{eq:ch8-decay}, $\theta$ is dominated by the integrable function $G$. The matrix coefficients are continuous, and~\eqref{eq:ch8-phase} gives continuity of the phase. Hence $\theta$ is integrable on $S$.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/Periods.lean\#L470}{Covering comparison for the large and small balls}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/DiscreteSeries/Haar/TotalMass.lean\#L427}{Integration of the decay bound over shells}.}

On the small ball $\mathcal N$ the operator-norm distance from each block to the identity is at most $(200\beta^5)^{-1}$. The lower bound for coefficients on the small ball about the identity gives an absolute value of at least $1/2$ for each matrix coefficient, so~\eqref{eq:ch8-integrand} gives $|\theta(s)|\ge1/4$. Integrate the real-part estimate~\eqref{eq:ch8-decay} over all of $S$ and use~\eqref{eq:ch8-cover} to obtain\leanfn{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/Periods.lean}{235}.}
\[
 \frac{\nu(\mathcal N)}4
 \le 2\left|\int_S\theta\,d\nu\right|
     +6\beta^{-50Q}16^{9Q}\nu(\mathcal A).
\]
Write $V=\nu(\mathcal A)$ and $P=\bigl|\int_S\theta\,d\nu\bigr|$. Combining the preceding inequality with the first formula in~\eqref{eq:ch8-cover} gives
\[
 V\le 8\beta^{16Q}P
    +24\beta^{-34Q}16^{9Q}V.
\]
By $\beta\ge16$ and $Q\ge1$, the coefficient of the second term on the right satisfies $24\beta^{-34Q}16^{9Q}\le 24\beta^{-25Q}\le 1/2$. Rearranging and using $16\beta^{16Q}\le\beta^{20Q}$ gives~\eqref{eq:ch8-laplace-lower}.
\end{proof}

\begin{remark}
It follows from~\eqref{eq:ch8-laplace-lower} that $\int_S\theta\,d\nu\ne0$ whenever $\nu(\mathcal A)>0$. In applications with nonzero Haar measure on the position group, $\mathcal A$ contains an open neighborhood of the identity and hence has positive volume. The theorem retains the quantitative form~\eqref{eq:ch8-laplace-lower} for a general right-invariant measure, which may be zero.
\end{remark}

\section{Stationary position groups and applications}
\label{sec:ch8-stationary-position}

Suppose the ranks of the two unitary groups differ by $2d+1$. Choose linearly independent vectors $v_1,\ldots,v_{d+1}\in\CC^I$ whose pairings for the sign form $D_\varepsilon$ are all zero except for the self-pairing of $v_{d+1}$, which is $\pm1$. Choose also an isometric embedding $i_0\colon(\CC^J,D_\eta)\to(\CC^I,D_\varepsilon)$ whose image is orthogonal to these vectors. Let $A_j=\operatorname{span}(v_1,\ldots,v_j)$, with $A_0=0$. Define the position group by
\[
 R=\bigl\{g\in \Ugrp(\varepsilon)\mid (g-1)A_j\subseteq A_{j-1},\
                   1\le j\le d+1\bigr\}.
\]
Let $\sigma(g)$ be the sum over $1\le a\le d$ of the coefficients of $v_a$ in $(g-1)v_{a+1}$. The linear independence of $v_1,\ldots,v_{d+1}$ makes the coefficients unique. In expanding $g_1g_2-1$, the cross term $(g_1-1)(g_2-1)$ lowers the flag by at least two steps, so $\sigma$ is an additive homomorphism.\leanfn{Lean source: \leansourcelink{src/New/Appendix/DiscreteSeries/PositionGroup.lean}{91}.}

The stationary condition further requires $\operatorname{diag}(\mu)v_a=v_{a+1}$ for $1\le a\le d$, and $i_0^\dagger\operatorname{diag}(\mu)i_0=\operatorname{diag}(\mu')$. It also requires $i_0$ to be the identity embedding on coordinates indexed by the common set $X$. Here $i_0^\dagger=D_\eta^{-1}i_0^*D_\varepsilon$ is the adjoint for the two sign forms. The group $R$ acts naturally on the quotient $A_d^\perp/A_d$, and the subspace corresponding to $i_0$ is stable under this action. In the $i_0$ coordinates the homomorphism is $g\mapsto g'=i_0^\dagger g i_0\in \Ugrp(\eta)$. The stationary data lemma shows that under the weight conditions of \statementref{Definition}{def:ch8-laplace-datum} the phase function corresponding to $j(g)=(g,g')$ is exactly
\begin{equation}
\label{eq:ch8-stationary-phase}
 \varphi(g)=\sigma(g)-\overline{\sigma(g)},
\end{equation}
It also verifies the trace condition and the diagonal embedding condition for the common compact unitary group. The weighted trace identity uses the action of $g-1$ and $g^{-1}-1$ on the flag together with the shift relation for the lowest-type weights.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/Positions.lean\#L76}{Definition of a stationary position}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/PositionGroup.lean\#L309}{Stationary data lemma}.}

\phantomsection\label{use:ch8-stationary-period}On the position group $R$, substitute~\eqref{eq:ch8-stationary-phase} into~\eqref{eq:ch8-integrand} to get the stationary period integrand. The inclusion of the closed subgroup $R$ in $\Ugrp(\varepsilon)$ is proper, and the induced homomorphism in the second component is continuous. These maps satisfy the hypotheses of \statementref{Theorem}{thm:ch8-laplace}. Another common case has the first component a proper surjection from $S$ onto $R$, with the second component and coefficients determined by the image point. Push $\nu$ forward along the surjection. For each $r\in R$, take a preimage $s\in S$. Invariance under right translation by $r$ follows from invariance under right translation by $s$, and properness makes the pushforward finite on compact sets. The integrand and norm constraint pull back from $R$, so~\eqref{eq:ch8-laplace-lower} also holds for the original period integral.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/PositionGroup.lean\#L373}{Periods on the position group}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/PositionGroup.lean\#L426}{Period estimate under a proper surjection}.}

The period estimate has two direct applications in the main proof.
\begin{itemize}
\item \phantomsection\label{use:ch8-bessel}\emph{The Bessel test in \statementlink{thm:enough-forms}{Theorem~B}.} The Petersson expansion in \statementref{Lemma}{lem:b-amplitude-blocks} uses test functions normalized with the following period estimate. Choose a real-place frame of controlled size and map the Bessel graph group to the corresponding position group by its first component. The second component lies in the compact unitary group. The subset where the first component is at distance at most $1$ from the identity is contained in the large ball used in~\eqref{eq:ch8-laplace-lower}. The period estimate for a proper surjection thus gives the local lower bound for the test.\leanfn{Lean source: \leansourcelink{src/New/Spanning/Bessel/LargeFunction.lean}{427}.}
\item \phantomsection\label{use:ch8-restriction}\emph{Spanning by auxiliary forms in \statementlink{thm:long-forms}{Theorem~C}.} \statementref{Lemma}{lem:c-auxiliary-forms} uses the following spanning criterion derived from the restriction period for rank difference $1$. When $d=0$, the position group fixes $v_1$, its action on the orthogonal complement identifies it with the smaller unitary group, and the phase~\eqref{eq:ch8-stationary-phase} is identically zero. At each infinite place the Lean proof uses this case to choose a point giving a lower bound for the pairing of real-place matrix coefficients. The points at all infinite places combine into a real adelic translate $g$. The identity-coset approximation to the deep-level Poincaré period gives the spanning criterion: a form of principal congruence level on $Y_0$ that is Petersson orthogonal to all restrictions $x\mapsto\phi((x\oplus1)g)$ must vanish, where $\phi$ ranges over forms on $Y_0\oplus\langle1\rangle$ of the prescribed type and deep level.\leanfn{See \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Appendix/DiscreteSeries/PositionGroup.lean\#L678}{Restriction period for rank difference one}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/AuxiliaryForms/DeepLevelVanishing.lean\#L694}{Restriction of auxiliary forms}, \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod.lean\#L634}{Approximation by the identity coset}.}
\end{itemize}

\appendix
\chapter{Background Theory}
\label{app:lib-overview}

The readable edition contains the background theory for the proof in \texttt{src/Lib/}. This appendix gives a topical account of the main inputs used in the book, cites the corresponding classical literature, and links to the Lean declarations in footnotes. The linked declarations specify the exact hypotheses and scope of each result.

\section{Adelic unitary groups and trace formulas}

The finite level and the archimedean discrete series type of the unitary group determine the space of automorphic forms used in \chapref{chap:spanning}. Given a cuspidal test function and a large-gap archimedean parameter, the simple trace formula compares traces on unitary groups of different signatures. It gives equality of dimensions and multiplicities for spaces of good forms on inner forms. For the simple trace formula and base change for unitary groups, see Arthur and Clozel~\cite{ArthurClozel1989}, Harris and Labesse~\cite{HarrisLabesse2004}, and Labesse~\cite{Labesse2011}.\leanfn{Lean source: \leansourcelink{src/Lib/Adelic/TraceFormula/TraceComparison.lean}{665}.}

\section{Analytic number theory}

Poisson summation gives the modulus inversion formula for the Dirichlet character theta series used in the final analytic argument~\cite{Davenport2000,IwaniecKowalski2004,MontgomeryVaughan2007}. See Heath-Brown~\cite{HeathBrown1995} for zero-density estimates for quadratic twists and mean-value estimates for character sums. Titchmarsh~\cite{Titchmarsh1986} gives classical background on the distribution of the zeros of $\zeta(s)$ and $L$-functions.\leanfn{Lean source: \leansourcelink{src/Lib/Analytic/DirichletTheta.lean}{1}; \leansourcelink{src/Lib/Analytic/PrimeNumberTheorem/Tauberian.lean}{319}.} \chapref{chap:reduction} also uses the error term in the prime number theorem for arithmetic progressions with a fixed modulus~\cite{MontgomeryVaughan2007} to bound the remainder at the second scale $x_1$. The accompanying Tauberian estimate compares bounds on Taylor coefficients of the Laplace transform with averages of the remainder against a Gamma density.

\section{Complex multiplication and formal groups}

The readable edition develops the theory of periods of CM elliptic curves, normalized theta functions, and the integrality of local formal parameters. The Chowla--Selberg formula~\cite{SelbergChowla1967} normalizes the CM period. Local formal groups of Lubin--Tate type~\cite{LubinTate1965} and the calculation of exponents in the $p$-adic power series of algebraic theta functions~\cite{BannaiKobayashi2010} support the higher jet divisibility estimates of \chapref{chap:derivatives}.\leanfn{Lean source: \leansourcelink{src/Lib/CM/ChowlaSelberg.lean}{1}; \leansourcelink{src/New/Derivatives/FormalGroup/Exponent.lean}{1}.}

\section{Class field theory and counting cocycles}

The local congruence conditions in \chapref{chap:congruences} are expressed using Hecke characters and Galois cocycles. When the selected split places satisfy the Frobenius detection conditions and suitable central elements exist, a Greenberg--Wiles arithmetic duality formula controls the number of cocycles subject to local triviality conditions. For global class field theory and duality in Galois cohomology, see Serre~\cite{Serre1997} and Neukirch, Schmidt, and Wingberg~\cite{NSW2008}.\leanfn{Lean source: \leansourcelink{src/Lib/ClassField/GreenbergWiles/CocycleCounts.lean}{707}.}

\section{Estimates for the odd part over cyclotomic fields}

The bound for the length of the module of odd cocycles uses Stickelberger elements over cyclotomic fields and a Kolyvagin Euler-system argument. Classical sources are Mazur and Wiles~\cite{MazurWiles1984} and Rubin~\cite{Rubin2000}. Before using the bound to control congruence errors, \chapref{chap:congruences} verifies the required ramification and coprimality conditions.\leanfn{Lean source: \leansourcelink{src/Lib/Cyclotomic/OddSha.lean}{645}.}

\section{Cohomology of functors of points and fixed-point formulas}

The background library constructs cohomology of functors of points for Galois representations~\cite{Milne1980} and proves a Woods Hole trace formula for varieties with charts, following Atiyah and Bott~\cite{AtiyahBott1968}. The proof uses a vanishing consequence. If a linear combination of the correspondence maps acts by zero on a specified Hodge--Tate component, then the local terms of the corresponding weight at the coincidence points sum to zero.\leanfn{Lean source: \leansourcelink{src/Lib/Cohomology/WoodsHole.lean}{214}.}

\section{Integral Shimura models and Galois representations}

The background library constructs integral models of the relevant unitary Shimura varieties and establishes congruence relations at split places. The $\ell$-adic Galois representations attached to algebraic automorphic forms on definite unitary groups satisfy local compatibility at spherical places. See Shin~\cite{Shin2011}, Chenevier and Harris~\cite{ChenevierHarris2013}, and Barnet-Lamb, Gee, Geraghty, and Taylor~\cite{BLGGT2014} for the classical constructions. The hypotheses for attaching these representations in \chapref{chap:congruences} are given by the formal definitions in the readable edition.\leanfn{Lean source: \leansourcelink{src/Lib/GaloisRep/Main/AllRanks.lean}{465}.}

\section{Period rings and Breuil--Kisin modules}

The quantitative analysis of local crystalline conditions uses $p$-adic period rings and Breuil--Kisin comparison theory~\cite{Kisin2006,BhattScholze2023}. The frame theorem gives nine structural properties of selected lattices on Kummer charts. These are used to lift crystalline extension classes and control local losses in the maximal-weight case.\leanfn{Lean source: \leansourcelink{src/Lib/PadicHodge/Kisin/FrameTheorem.lean}{735}.}

\section{The Weil representation and theta inner product formulas}

The adelic Weil representation~\cite{Weil1964,Howe1989} gives the group action used to construct theta kernels. When the target rank is strictly greater than twice the source rank and the test data satisfy the sharpness conditions, the readable edition proves a Rallis-type formula for the relevant Petersson pairing. For the classical versions, see Li~\cite{Li1992}, Kudla and Rallis~\cite{KudlaRallis1994}, and Gan, Qiu, and Takeda~\cite{GQT2014}. If the source data satisfy the appropriate edge conditions, the same result gives injectivity of the theta lift on the specified type space.\leanfn{Lean source: \leansourcelink{src/Lib/SiegelWeil/RallisInner/SharpData.lean}{367}.}

\chapter{The Readable and Compact Editions}
\label{app:edition-comparison}

The upstream repository's
\href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh}{readable edition \texttt{grh/}}
and
\href{https://github.com/lsernau/grh-lean/tree/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact}{compact edition \texttt{grh-compact/}}
formalize and prove the same five public theorems. Table~\ref{tab:app-editions} lists the main objects with corresponding roles in the two editions. Their exact definitions appear in the respective Lean sources.

\begin{table}[htbp]
\centering
\caption{Notation and proof steps in the readable and compact editions}
\label{tab:app-editions}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}
                  >{\raggedright\arraybackslash}p{0.31\textwidth}
                  >{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
\toprule
Object & Readable edition & Compact edition\\
\midrule
Basic and cyclotomic moduli & $q_0,q_1$ & $N_0,N_1$\\
Selected sets of infinite places & \hyperref[def:a-places]{$\Phi_a$}, \hyperref[def:admissible-data]{$\Phi_b$}
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Data/AdmissibleData.lean\#L127}{tops},
   \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Data/AdmissibleData.lean\#L26}{thick}\\
Source and target forms
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean\#L760}{SourceForm},
   \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Rows.lean\#L296}{targetForms}
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Columns/ColumnDefs.lean\#L71}{Column},
   \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Trace/GoodIdempotent.lean\#L118}{rows}\\
Main amount and total two-scale remainder
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/PrimeSums.lean\#L62}{mainAmount},
   \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/PrimeSums.lean\#L73}{totalRemainder}
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Endgame/ShortAndEnough.lean\#L32}{mainHeight},
   \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Endgame/ShortAndEnough.lean\#L42}{remainder}\\
Error unit
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/AdmissibleData.lean\#L255}{errorUnit}
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Data/AdmissibleData.lean\#L143}{budget}\\
Weighted prime remainder
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Zeros/PrimeError.lean\#L65}{primeRemainder}
 & \leanlink{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Endgame/PrimeError.lean\#L38}{primeError}\\
Second-scale error & Prime number theorem in progressions of fixed modulus & One-sided Laplace transform estimate in a specified window\\
\bottomrule
\end{tabular}
\end{table}

The two editions decouple the two-scale remainder in slightly different ways. The readable edition chooses a second scale $x_1$ satisfying the scale constraints and directly applies the prime number theorem in arithmetic progressions for a fixed modulus there. See \secref{sec:one-sided-bound}. The compact edition uses a window lemma to choose $\log x_1$ in $[t,t^2]$, so that the difference of the two relevant remainders is bounded above uniformly by $e^{-t}$.\leanfn{Lean source: \leansourcelink{src/New/Reduction/OneSidedBound.lean}{1}. See also \href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh-compact/src/New/Main.lean\#L149}{The one-sided bound in the compact edition}.}

\chapter{From Hardy's Sums of Squares to the Siegel--Weil Formula and GRH}
\label{app:hardy-theta-intro}

\begin{chapterguide}
This appendix serves as a self-contained historical and conceptual guide to the monograph. Starting from the classical sum-of-squares identities in Lectures~IX, X, and~XII of G.~H.~Hardy's \emph{Ramanujan}, it traces the progression through higher-degree Siegel theta series, the Siegel--Weil formula with a full two-sided verification of $\rho_{24}(1)=16/691$, and the bridge from Ramanujan's $\tau(n)$ to the finite-field Weil conjectures and Stepanov's method, showing how classical quadratic forms extend naturally to the iterated theta lift chains used in \chapref{chap:reduction} to \chapref{chap:congruences} to prove the generalized Riemann hypothesis (GRH). Worked local-density and genus-weight calculations for eight squares and discriminant $-23$ conclude the appendix.
\end{chapterguide}

In 1940, G.~H.~Hardy published his twelve Cambridge lectures on \emph{Ramanujan}~\cite{Hardy1940}. Opening Lecture~IX, ``The representation of numbers as sums of squares,'' he summarized the history of this classical problem:\footnote{All verbatim passages and numbered equations from Hardy below are drawn from~\cite[Lecture~IX, \S\S\,9.1--9.17, pp.~132--155]{Hardy1940} unless otherwise noted.}
\begin{quote}
\itshape
The problem of the representation of an integer $n$ as the sum of a given number $k$ of integral squares is one of the most celebrated in the theory of numbers. Its history may be traced back to Diophantus, but begins effectively with Girard's (or Fermat's) theorem that a prime $4m+1$ is the sum of two squares. Almost every arithmetician of note since Fermat has contributed to the solution of the problem, and it has its puzzles for us still.
\end{quote}

Write $r_k(n)$ for the number of representations of a positive integer $n$ as a sum of $k$ integer squares, $x_1^2+x_2^2+\cdots+x_k^2=n$, counting both order and signs. When $k=2s$ is even, Jacobi gave complete formulas for $2s=2,4,6,8$. How did he convert a purely arithmetic counting problem into explicit divisor sums? Hardy states the answer at the start of \S\,9.2:
\begin{quote}
\itshape
Jacobi found his formulae from the theory of the elliptic theta-functions.
\end{quote}

Specifically, one introduces the elliptic theta series
\begin{equation*}\tag{9.2.1}
\vartheta(x)=1+2x+2x^4+\cdots=\sum_{n=-\infty}^{\infty}x^{n^2},
\end{equation*}
and raises it to the $2s$-th power, so that the coefficient of $x^n$ in $\vartheta^{2s}(x)=1+\sum_{n=1}^{\infty}r_{2s}(n)x^n$ records $r_{2s}(n)$ directly. Within the theory of elliptic functions, Jacobi proved the Lambert-series identities
\begin{equation*}\tag{9.2.2}
\vartheta^2(x)=1+4\left(\frac{x}{1-x}-\frac{x^3}{1-x^3}+\frac{x^5}{1-x^5}-\frac{x^7}{1-x^7}+\cdots\right),
\end{equation*}
\begin{equation*}\tag{9.2.3}
\vartheta^4(x)=1+8\left(\frac{x}{1-x}+\frac{2x^2}{1+x^2}+\frac{3x^3}{1-x^3}+\frac{4x^4}{1+x^4}+\cdots\right).
\end{equation*}
Expanding both sides in powers of $x$ and comparing coefficients yields the classical formulas for two and four squares (Hardy's~(9.1.1)--(9.1.3)): $r_2(n)=4\{d_1(n)-d_3(n)\}$ (four times the excess of divisors of $n$ congruent to $1\pmod 4$ over those congruent to $3\pmod 4$), while $r_4(n)$ equals $8\sigma(n)$ for odd $n$ and $24\sigma^o(n)$ (twenty-four times the sum of odd divisors) for even $n$. For six and eight squares as well, theta functions express $r_{2s}(n)$ purely in terms of divisor functions.

Once the number of squares $2s$ exceeds $8$, however, this simplicity breaks down. As Hardy observes in \S\,9.3, beginning with Liouville and Eisenstein for $2s=10,12$, $r_{2s}(n)$ is no longer a pure divisor function; instead it splits into a dominant divisor-function main term $\delta_{2s}(n)$ and a smaller supplementary term $e_{2s}(n)$:
\[
r_{2s}(n)=\delta_{2s}(n)+e_{2s}(n).
\]
In Lecture~IX, Hardy analyzes two emblematic cases in full detail: $2s=8$ and $2s=24$. For eight squares, he uses modular-function arguments to prove that $r_8(n)$ agrees everywhere with the circle-method ``singular series'' $\rho_8(n)$. Turning immediately to twenty-four squares, exact agreement fails. At the opening of \S\,9.16, Hardy writes:
\begin{quote}
\itshape
If $\vartheta^{-24}\Theta_{24}$ were bounded in $D_3$, it would follow that $\vartheta^{24}=\Theta_{24}$ and $r_{24}(n)=\rho_{24}(n)$; but this is untrue.
\end{quote}

Here $D_3$ is a fundamental domain for Hardy's modular subgroup $\Gamma_3$, $\vartheta^{24}(x)=1+\sum_{n=1}^{\infty}r_{24}(n)x^n$ is the generating series for representations by twenty-four squares, and $\Theta_{24}(x)=1+\sum_{n=1}^{\infty}\rho_{24}(n)x^n$ is the generating series of the singular series. Even the very first coefficient $n=1$ exposes a dramatic discrepancy.

On the one hand, to write $1$ as a sum of twenty-four squares, one chooses one of the twenty-four coordinates to be $\pm 1$ and sets the rest to $0$, giving the obvious integer count $r_{24}(1)=48$. On the other hand, Hardy's formula~(9.9.4) for the singular series is
\begin{equation*}\tag{9.9.4}
\rho_{24}(n)=\frac{16}{691}\sigma_{11}^*(n),
\end{equation*}
where $\sigma_{11}^*(n)$ is the sum of the $11$-th powers of all positive divisors of $n$ when $n$ is odd (and the sum over even divisors minus the sum over odd divisors when $n$ is even), with the prime $691$ coming from the Bernoulli number $B_6=691/2730$ in Hardy's indexing. Setting $n=1$ produces a fraction strictly smaller than $1$: $\rho_{24}(1)=16/691$.

Where does the gap $48-\frac{16}{691}=\frac{33152}{691}$ come from? In equations~(9.16.1)--(9.16.2), Hardy records Ramanujan's exact identity:
\begin{equation*}\tag{9.16.1}
\vartheta^{24}(x)=\Theta_{24}(x)-\frac{33152}{691}g(-x)-\frac{65536}{691}g(x^2),
\end{equation*}
\begin{equation*}\tag{9.16.2}
g(x)=x\bigl\{(1-x)(1-x^2)(1-x^3)\cdots\bigr\}^{24}=\sum_{n=1}^{\infty}\tau(n)x^n.
\end{equation*}
Equating coefficients yields Ramanujan's celebrated formula in \S\,9.17 (with the convention $\tau(y)=0$ for nonintegral $y$):
\begin{equation*}\tag{9.17.1}
r_{24}(n)=\frac{16}{691}\sigma_{11}^*(n)+e_{24}(n),
\end{equation*}
\begin{equation*}\tag{9.17.2}
e_{24}(n)=\frac{128}{691}\bigl\{(-1)^{n-1}259\,\tau(n)-512\,\tau(\tfrac12 n)\bigr\}.
\end{equation*}
At $n=1$, $\tau(1)=1$ and $\tau(\tfrac12)=0$, so $e_{24}(1)=\frac{128\times 259}{691}=\frac{33152}{691}$, and adding $\frac{16}{691}$ restores $\frac{33168}{691}=48$.

Yet this sharpens the underlying puzzle: \textbf{$r_{24}(1)=48$ counts the unit vectors in the standard lattice $\ZZ^{24}$; what, then, is the fraction $\rho_{24}(1)=16/691$, built out of a real volume and congruence counts modulo prime powers, actually counting?}

C.~L.~Siegel gave the first fundamental answer~\cite{Siegel1935}: $\rho_{24}(1)=16/691$ is not the count for a single lattice, but a \textbf{weighted average over all integral isometry classes in the entire genus} of $\ZZ^{24}$; only when the genus contains a single class (as in eight squares) does the average coincide with the representation number of a single lattice. Thirty years later, A.~Weil rewrote this finite weighted average as a \textbf{theta integral} on an adelic orthogonal quotient, elevating Siegel's counting theorem into the \textbf{Siegel--Weil formula} in the theory of automorphic forms~\cite{Weil1964,Weil1965}. Replacing the constant function $1$ inside Weil's integral by a general automorphic form on the source group yields the \textbf{theta lift}---an integral transform that links quadratic forms, modular forms, and $L$-functions, and that serves, in the form of iterated lift chains, as the central engine of the Alpöge--Claude proof of GRH presented in this monograph.

Below we trace this trajectory step by step from Hardy's classical formulas to the architecture of the main text.

\section{The singular series, Eisenstein series, and a two-dimensional lattice}

A brief note on conventions: in Lecture~IX (\S\,9.11), because Hardy reserves $q$ for denominators of rational points $e^{2p\pi i/q}$, he sets $x=e^{\pi i\tau}$ ($\ImPart\tau>0$) in~(9.2.1); in Lecture~XII, he returns to Ramanujan's $q=e^{\pi i\tau}$ and $\phi(q)=\vartheta_3(0,\tau)$. Modern modular-form conventions usually take $q=e^{2\pi i\tau}$, so Hardy's upper-half-plane variable $\tau_H$ satisfies $\tau_H=2\tau$.

Returning to $\vartheta^{2s}(x)=1+\sum_{n=1}^{\infty}r_{2s}(n)x^n$, Hardy follows the Hardy--Littlewood circle method in \S\,9.8: he isolates the principal singularity of $\vartheta^{2s}(x)$ near each rational point $e^{2p\pi i/q}$ on the unit circle, sums these local principal parts to form $\Theta_{2s}(x)=1+\sum_{n=1}^{\infty}\rho_{2s}(n)x^n$, and obtains the \textbf{singular series} in~(9.8.4)--(9.8.5):
\begin{equation*}\tag{9.8.4}
\rho_{2s}(n)=\frac{\pi^s}{\Gamma(s)}n^{s-1}\sum_{q=1}^{\infty}A_q(n),
\end{equation*}
where $A_1(n)=1$, and for $q>1$ (with $p\,(q)$ denoting a reduced residue system modulo $q$),
\begin{equation*}\tag{9.8.2,\,9.8.5}
A_q(n)=q^{-2s}\sum_{p\,(q)}S_{p,q}^{2s}\,e^{-2np\pi i/q},
\qquad
S_{p,q}=\sum_{j=1}^{q}e^{2j^2p\pi i/q}.
\end{equation*}
The geometric and arithmetic structure of~(9.8.4) is transparent. The outer factor $\alpha_\infty(n)=\pi^s n^{s-1}/\Gamma(s)$ is the derivative at $t=n$ of the volume $\pi^s t^s/\Gamma(s+1)$ of the $2s$-dimensional Euclidean ball $\sum_{j=1}^{2s}u_j^2\le t$, measuring the solution density at the \textbf{real place}. By multiplicativity of $A_q(n)$, whenever $2s\ge 6$ the sum $\sum_{q=1}^{\infty}A_q(n)$ converges absolutely and factors as an Euler product $\prod_p\alpha_p(n)$, where $\alpha_p(n)=\sum_{r\ge 0}A_{p^r}(n)=\lim_{k\to\infty}p^{-k(2s-1)}N_{p^k}(n)$ is the stabilized normalized count of solutions modulo $p^k$.

When $2s\equiv 0\pmod 8$, the $2s$-th power of the Gauss sum simplifies dramatically. Using Ramanujan sums in \S\,9.9, Hardy evaluates the entire singular series in closed form in~(9.9.2):
\begin{equation*}\tag{9.9.2}
\rho_{2s}(n)=\frac{\pi^s}{\Gamma(s)(1-2^{-s})\zeta(s)}\sigma_{s-1}^*(n).
\end{equation*}
For $2s=8$, substituting $(1-2^{-4})\zeta(4)=\pi^4/96$ gives~(9.9.3):
\begin{equation*}\tag{9.9.3}
\rho_8(n)=16\sigma_3^*(n),
\end{equation*}
and the modular-function argument in \S\S\,9.13--9.15 establishes $r_8(n)=\rho_8(n)$. At $n=2$ one can verify three completely different computations by hand:
\begin{itemize}
\item \emph{Direct counting.} To write $2$ as a sum of eight squares, choose $2$ of the $8$ coordinates and assign each $\pm 1$, giving $r_8(2)=4\binom{8}{2}=112$.
\item \emph{Hardy's formula~(9.9.3).} The even divisor of $2$ is $2$ and the odd divisor is $1$, so $\sigma_3^*(2)=2^3-1^3=7$ and $\rho_8(2)=16\times 7=112$.
\item \emph{Product of local densities.} The real density is $\alpha_\infty(2)=4\pi^4/3$, the $2$-adic density is $\alpha_2(2)=7/8$, and the product over odd primes is $\prod_{p>2}(1-p^{-4})=96/\pi^4$ (verified in full in \secref{sec:appC-calculations}), yielding
\[
\frac{4\pi^4}{3}\cdot\frac{7}{8}\cdot\frac{96}{\pi^4}=112.
\]
\end{itemize}

Equally revealing is Hardy's method in \S\,9.14 for showing that $\vartheta^{-2s}\Theta_{2s}$ is invariant under $\Gamma_3$: he rewrites the generating series $\Theta_{2s}$ directly as a double lattice sum---a classical \textbf{Eisenstein series}. Writing $\eta(s)=(1-2^{-s})\zeta(s)$, equation~(9.14.8) reads:
\begin{equation*}\tag{9.14.8}
\eta(s)\Theta_{2s}=\frac{1}{2}\sum_{p+q\equiv 1\pmod 2}\frac{1}{(p-q\tau)^s},
\end{equation*}
summed over all integer pairs $(p,q)$ with $p+q$ odd. Thus, long before the adelic Siegel--Weil theory took shape, the direct equality between singular series and Eisenstein series already stood in Hardy's lectures.

To handle several lattice vectors transparently, we step down from $\ZZ^8$ to a small two-dimensional lattice from Hardy's Lecture~XII~\cite[\S\,12.2 and \S\,12.10, pp.~213, 220]{Hardy1940}. From here on we adopt the modern convention $q=e^{2\pi i\tau}$ (as a formal power series in $q$, this agrees identically with Hardy's $\phi(q)=1+2q+2q^4+\cdots$ at $q=e^{\pi i\tau_H}$, with $\tau_H=2\tau$). Take $L=\ZZ^2$ with the positive definite quadratic form $Q(u,v)=u^2+3v^2$. Its degree-$1$ theta series is the product of two one-dimensional theta series:
\[
\Theta_L^{(1)}(\tau)=\sum_{(u,v)\in L}q^{Q(u,v)}=\phi(q)\phi(q^3).
\]
In \S\,12.10, equation~(12.10.2), Hardy cites a Lambert-series identity from Ramanujan's notebooks (parallel to Jacobi's~(9.2.2)--(9.2.3), with signs periodic modulo $6$ and multiples of $3$ omitted):
\begin{equation*}\tag{12.10.2}
\phi(q)\phi(q^3)=1+2\left(\frac{q}{1-q}-\frac{q^2}{1+q^2}+\frac{q^4}{1+q^4}-\frac{q^5}{1-q^5}+\cdots\right).
\end{equation*}
For instance, $Q(u,v)=u^2+3v^2=4$ has $6$ integer solutions: $(\pm 2,0)$ and $(\pm 1,\pm 1)$. On the right-hand side of~(12.10.2), only the first three fractions contribute to $q^4$: $\frac{q}{1-q}=q+\cdots+q^4+\cdots$, $-\frac{q^2}{1+q^2}=-q^2+q^4-\cdots$, and $+\frac{q^4}{1+q^4}=q^4-\cdots$, each contributing $+1$, giving $2(1+1+1)=6$. Rewriting $\frac{q^d}{1+q^d}=\frac{q^d}{1-q^d}-\frac{2q^{2d}}{1-q^{2d}}$ shows that the right-hand side of~(12.10.2) is likewise a linear combination of weight-$1$ Eisenstein series ($2E_{\chi_{-3}}(q)+4E_{\chi_{-3}}(q^4)$). The reason a single lattice $u^2+3v^2$ equals an Eisenstein series with no cusp-form error is the same as for eight squares: primitive reduced forms of discriminant $-12$ form a single class.

\section{Multiple vectors at once: Gram matrices and higher-degree Siegel theta series}

The classical theta series $\Theta_L^{(1)}$ picks a \textbf{single} vector $x\in L$ at a time and records its squared length $Q(x)$. A natural question arises in quadratic-form theory: if we select an ordered $d$-tuple of vectors $\mathbf x=(x_1,\ldots,x_d)\in L^d$ simultaneously, and want to record not only their individual lengths but also their mutual angles and relative geometry, how must the generating series be modified?

Test this on the two-dimensional lattice $L=\ZZ^2$ with $Q(u,v)=u^2+3v^2$ and associated symmetric bilinear form
\[
b\bigl((u,v),(u',v')\bigr)=uu'+3vv',
\]
so that $b(x,x)=Q(x)$. Pick two vectors $x_1,x_2\in L$ with $Q(x_1)=1$ and $Q(x_2)=4$. Looking at lengths alone, there are $2$ choices for $x_1$, namely $(\pm 1,0)$, and $6$ choices for $x_2$, namely $(\pm 2,0)$ and $(\pm 1,\pm 1)$, making $2\times 6=12$ ordered pairs in all.

Geometrically, however, these $12$ pairs fall into distinct configurations: some are collinear, while others form acute or obtuse angles. To retain relative position, we record the inner product $a=b(x_1,x_2)$ in the $2\times 2$ \textbf{Gram matrix}
\[
G_{(x_1,x_2)}=\begin{pmatrix} Q(x_1) & b(x_1,x_2) \\ b(x_2,x_1) & Q(x_2) \end{pmatrix}=\begin{pmatrix} 1 & a \\ a & 4 \end{pmatrix}.
\]
Writing $x_1=(\varepsilon,0)$ ($\varepsilon=\pm 1$) and $x_2=(u,v)$, we have $a=\varepsilon u$. Grouping the $12$ pairs by $a$ yields four classes, listed in Table~\ref{tab:appC-gram-pairs}. Notice that for $(u,v)=(\pm 1,\pm 1)$, the sign of $v$ does not affect $a=\varepsilon u$, so $a=\pm 1$ each account for $4$ pairs, preserving the total $2+2+4+4=12$.

\begin{table}[htbp]
\centering
\caption{Classification by inner product of pairs $(x_1,x_2)$ in $Q(u,v)=u^2+3v^2$ with $Q(x_1)=1$ and $Q(x_2)=4$}
\label{tab:appC-gram-pairs}
\small
\begin{tabular}{@{}clc@{}}
\toprule
Off-diagonal entry $a=b(x_1,x_2)$ & Ordered pairs $(x_1,x_2)$ & Count \\
\midrule
$a=2$ & $\bigl((1,0),(2,0)\bigr),\ \bigl((-1,0),(-2,0)\bigr)$ & $2$ \\
$a=-2$ & $\bigl((1,0),(-2,0)\bigr),\ \bigl((-1,0),(2,0)\bigr)$ & $2$ \\
$a=1$ & $\bigl((1,0),(1,\pm 1)\bigr),\ \bigl((-1,0),(-1,\pm 1)\bigr)$ & $4$ \\
$a=-1$ & $\bigl((1,0),(-1,\pm 1)\bigr),\ \bigl((-1,0),(1,\pm 1)\bigr)$ & $4$ \\
\bottomrule
\end{tabular}
\end{table}

In general, for any positive definite lattice $(L,Q)$ with symmetric bilinear form $b(x,x)=Q(x)$, the Gram matrix $G_{\mathbf x}=\bigl(b(x_i,x_j)\bigr)_{1\le i,j\le d}$ of a $d$-tuple $\mathbf x=(x_1,\ldots,x_d)\in L^d$ encodes the induced $d$-variable quadratic form:
\[
Q\!\left(\sum_{i=1}^{d} t_i x_i\right)=t^{\mathsf T}G_{\mathbf x}t.
\]
To assign distinct Fourier modes to distinct Gram matrices $G$, a single complex variable $\tau$ is no longer enough: one pairs $G$ with a $d\times d$ complex symmetric matrix $Z=X+iY$ whose imaginary part $Y$ is positive definite (an element of the \textbf{Siegel upper half-space} $\mathbb H_d$ of degree $d$). This defines the \textbf{degree-$d$ Siegel theta series}~\cite[Definition~2.1.1]{Li2023}:
\[
\Theta_L^{(d)}(Z)=\sum_{\mathbf x\in L^d}e^{2\pi i\tr(G_{\mathbf x}Z)}.
\]
The $d=2$ example makes the role of the matrix variable clear. For $G=\bigl(\begin{smallmatrix}1&a\\a&4\end{smallmatrix}\bigr)$ and $Z=\bigl(\begin{smallmatrix}z_{11}&z_{12}\\z_{12}&z_{22}\end{smallmatrix}\bigr)$, the trace expands as
\[
\tr(GZ)=z_{11}+4z_{22}+2az_{12}.
\]
The diagonal entries $z_{11},z_{22}$ track the squared lengths $1$ and $4$, while the off-diagonal entry $z_{12}$ distinguishes the inner product $a$ with coefficient $2a$ (from the two symmetric off-diagonal positions). Setting $z_{12}=0$ erases the off-diagonal information: $\Theta_L^{(2)}\!\bigl(\begin{smallmatrix}z_{11}&0\\0&z_{22}\end{smallmatrix}\bigr)$ collapses to $\Theta_L^{(1)}(z_{11})\Theta_L^{(1)}(z_{22})$, merging the four distinct Fourier terms back into the single coefficient $2+2+4+4=12$. In short, \textbf{the degree $d$ specifies how many vectors are chosen simultaneously, while the off-diagonal entries of $Z$ resolve their relative geometry.} (In Hardy's and Siegel's 1935 normalization $Z_H=2Z$, the exponent reads $\pi i\tr(G_{\mathbf x}Z_H)$; in Chao Li~\cite{Li2023}, the polarized bilinear form is twice our $b$ and the Fourier index is half the polarized Gram matrix.)

\section{From the singular series to the Siegel--Weil formula}

We now return to the opening puzzle: why does $r_8(n)=\rho_8(n)$ hold identically for eight squares, whereas for twenty-four squares we find $r_{24}(1)=48\ne 16/691=\rho_{24}(1)$?

Hardy himself recorded the explanation in the Notes to Lecture~IX (\S\,9.3, pp.~158--159), citing Siegel's landmark 1935 paper~\cite{Siegel1935,Hardy1940}:
\begin{quote}
\itshape
In order that $e_{2s}(n)=0$ for all $n$, it is necessary and sufficient that $2s\le 8$. In these cases only $r_{2s}(n)$ is a `divisor function', represented by the `singular series' of \S\,9.8. The `reasons' for this have been shown in a new light recently by Siegel, \textup{Annals of Math.} (2), \textbf{36} (1935), 527--606.

If the discriminant is $1$, then $x_1^2+x_2^2+\cdots+x_k^2$ is a representative of a class in the principal genus. In order that there should be only one such class, it is necessary and sufficient that $k\le 8$. In this case only is $r_k(n)$ the sum of the singular series.
\end{quote}

This brings forward the central pair of notions in the arithmetic of quadratic forms: the \textbf{genus} and the \textbf{integral isometry class}.\footnote{Here \emph{genus} is the Gauss--Siegel local-isometry genus of quadratic forms and lattices, not the topological genus of an algebraic curve.} Two positive definite integral lattices belong to the same \textbf{genus} $\mathcal G$ if they are isometric over $\RR$ and over $\ZZ_p$ for every prime $p$; they belong to the same integral isometry class $[M]$ if they are globally isometric over $\ZZ$. Every genus contains only finitely many integral isometry classes.

The limitation of local data explains the discrepancy at once. Because the singular series $\alpha_\infty(n)\prod_p\alpha_p(n)$ is assembled solely from solution densities over $\RR$ and over each $\ZZ_p$, it cannot distinguish two lattices that are locally isometric everywhere yet globally inequivalent; it can only capture an average over the entire genus $\mathcal G$. Siegel proved that if each class $[M]\in\mathcal G$ is weighted by the reciprocal of the order of its integral automorphism group, $1/|\mathrm O(M)|$, yielding the \textbf{genus theta series}~\cite[(2.1.3.1)]{Li2023}
\[
\overline{\Theta}_{\mathcal G}^{(d)}(Z)
=\frac{\displaystyle\sum_{[M]\in\mathcal G}\frac{1}{|\mathrm O(M)|}\,\Theta_M^{(d)}(Z)}
      {\displaystyle\sum_{[M]\in\mathcal G}\frac{1}{|\mathrm O(M)|}},
\]
then in degree $d=1$ the representation numbers $r_M(n)=\#\{x\in M:Q(x)=n\}$ ($n>0$) satisfy Siegel's exact representation formula~\cite{Siegel1935,Li2023}:
\[
\frac{\displaystyle\sum_{[M]\in\mathcal G} r_M(n)/|\mathrm O(M)|}
     {\displaystyle\sum_{[M]\in\mathcal G} 1/|\mathrm O(M)|}
=\alpha_\infty(n)\prod_p\alpha_p(n).
\]

Returning to sums of squares, the contrast becomes clear:
\begin{itemize}
\item \emph{Eight squares ($I_8=\ZZ^8$).} The genus of $I_8$ consists of \textbf{a single class} (note that the $E_8$ lattice also has determinant $1$, but its norms over $\ZZ_2$ are all even, so it lies in a different genus). With one class in the genus, the weighted average collapses to the single lattice, giving $r_8(n)=\rho_8(n)=16\sigma_3^*(n)$ identically.
\item \emph{Twenty-four squares ($I_{24}=\ZZ^{24}$).} The genus of $I_{24}$ is far larger, containing many inequivalent $24$-dimensional unimodular lattices. Because inner products in any lattice of this genus are integers, the Cauchy--Schwarz inequality forces any two distinct pairs $\{\pm u\}$ of unit vectors to be orthogonal; as soon as $24$ orthogonal pairs are present, they span a full-rank sublattice of determinant $1$, forcing the entire lattice to be isometric to $I_{24}$. Every other lattice in the genus therefore has strictly fewer than $48$ unit vectors (and most have none at all), pulling the genus average down from $r_{24}(1)=48$ to $\rho_{24}(1)=16/691$---a fact we verify completely from both sides of the Siegel--Weil formula below.
\end{itemize}

For a concrete two-dimensional illustration, Hardy's Lecture~XII (\S\,12.22, p.~229) discusses singular moduli of discriminant $-n$ and notes that at $n=23$ there is $N=1$ genus containing $r=3$ proper equivalence classes ($\SL_2(\ZZ)$-class number $h=Nr=3$), explaining why the singular-modulus invariant $F_{23}$ satisfies the cubic equation
\[
F^3-F-1=0.
\]
The three reduced proper classes are $Q_A(x,y)=x^2+xy+6y^2$ and $Q_B^\pm(x,y)=2x^2\pm xy+3y^2$. Under full integral isometries $\GL_2(\ZZ)$, the reflection $(x,y)\mapsto(x,-y)$ identifies $Q_B^+$ with $Q_B^-$, leaving two integral isometry classes $[Q_A]$ and $[Q_B]$ in the genus. As verified in \secref{sec:appC-calculations}, they lie in the same genus and have automorphism group orders $|\mathrm O(Q_A)|=4$ and $|\mathrm O(Q_B)|=2$, giving normalized weights $\frac{1/4}{1/4+1/2}=\frac{1}{3}$ and $\frac{1/2}{1/4+1/2}=\frac{2}{3}$. Thus the genus theta series is
\[
\overline{\Theta}_{\mathcal G}^{(1)}=\frac{1}{3}\Theta_A+\frac{2}{3}\Theta_B.
\]
Compare coefficients of $q^1$: $Q_A$ represents $1$ twice via $(\pm 1,0)$, whereas the minimum positive value of $Q_B$ is $2$, so $Q_B$ cannot represent $1$ at all. The genus average at $n=1$ is therefore $\frac{1}{3}\cdot 2+\frac{2}{3}\cdot 0=\frac{2}{3}$, a miniature two-dimensional analogue of $r_{24}(1)=48$ versus $\rho_{24}(1)=16/691$.

\subsection{Weil's perspective: precise statement of the Siegel--Weil formula}

Siegel's formula is a striking finite sum, yet two deeper questions remain: why do the weights $1/|\mathrm O(M)|$ appear, and why does this weighted average always equal an Eisenstein series? In 1964--1965, André Weil answered both questions uniformly within the framework of adelic groups and representation theory~\cite{Weil1964,Weil1965,Li2023}.

Let $V$ be a nondegenerate rational quadratic space of even rank $r$ (for a classical positive definite lattice $L$, take $V=L\otimes\QQ$), write $G=\mathrm O(V)$ for its orthogonal group, and introduce the symplectic group $H=\mathrm{Sp}_{2d}$ as the target group; $(G,H)$ forms a \textbf{reductive dual pair}~\cite{Howe1979,Howe1989}. The adele ring $\AAA=\RR\times\AAf$ combines the real and all $p$-adic completions into a single framework. The central representation-theoretic object is the \textbf{Weil representation} $\omega(g,h)$, through which $g\in G(\AAA)$ and $h\in H(\AAA)$ act jointly on Schwartz test functions $\varphi\in\mathcal S(V(\AAA)^d)$. Summing over rational $d$-tuples $\mathbf x\in V(\QQ)^d$ defines the two-variable \textbf{theta kernel} $\theta_\varphi(g,h)$, and integrating against an automorphic form $f(g)$ on the source quotient defines the \textbf{theta lift} $\mathcal T_\varphi f$~\cite[pp.~334--337]{Li2023}:
\[
\begin{aligned}
\theta_\varphi(g,h)&=\sum_{\mathbf x\in V(\QQ)^d}\bigl(\omega(g,h)\varphi\bigr)(\mathbf x),\\
(\mathcal T_\varphi f)(h)&=\int_{G(\QQ)\backslash G(\AAA)}\theta_\varphi(g,h)\,f(g)\,dg.
\end{aligned}
\]

To state the Siegel--Weil formula, we also specify the \textbf{Siegel Eisenstein series} on the right-hand side. Let $P\subset\mathrm{Sp}_{2d}$ be the \textbf{Siegel parabolic subgroup} stabilizing a maximal isotropic subspace of $\QQ^{2d}$ (when $d=1$, $\mathrm{Sp}_2=\SL_2$ and $P=B$ is the upper-triangular Borel subgroup). Evaluating at the origin $\mathbf 0\in V(\AAA)^d$ defines the \textbf{Siegel--Weil section} at the special point $s_0=\frac{r-d-1}{2}$,
\[
f_\varphi(h,s_0)=\bigl(\omega(1,h)\varphi\bigr)(\mathbf 0),
\]
extended to a standard section $f_\varphi(h,s)$ for $s\in\CC$ via the Iwasawa decomposition. For $\RePart s$ sufficiently large, summing over $P(\QQ)\backslash\mathrm{Sp}_{2d}(\QQ)$ defines the \textbf{Siegel Eisenstein series}:
\[
E(h,s,\varphi)=\sum_{\gamma\in P(\QQ)\backslash\mathrm{Sp}_{2d}(\QQ)}f_\varphi(\gamma h,s).
\]

\begin{theorem}[Siegel--Weil formula~\cite{Weil1965,Li2023}]
Let $\alpha$ be the Witt index of $V$ (the dimension of a maximal isotropic subspace). Under \emph{Weil's convergence condition}---that is, either $V$ is anisotropic (in particular $\alpha=0$ when $V$ is positive definite) or $r-\alpha>d+1$---both the theta integral on the left and the Eisenstein series on the right converge at $s_0=\frac{r-d-1}{2}$ (understood by analytic continuation at boundary values). Normalizing the Tamagawa measure $dg$ on $G(\QQ)\backslash G(\AAA)$ to have total volume $1$, we have
\[
\kappa\int_{\mathrm O(V)(\QQ)\backslash\mathrm O(V)(\AAA)}\theta_\varphi(g,h)\,dg
=E(h,s_0,\varphi),
\qquad
s_0=\frac{r-d-1}{2},
\qquad
\kappa=\begin{cases} 1, & r>d+1,\\ 2, & r\le d+1. \end{cases}
\]
\end{theorem}

Now specialize this formula to a positive definite lattice $L$ of even rank $r$ ($V=L\otimes\QQ$). Choose $\varphi=\varphi_\infty\otimes\bigotimes_p\varphi_p$ where $\varphi_p=\mathbf 1_{L_p^d}$ is the characteristic function of $L_p^d$ ($L_p=L\otimes\ZZ_p$) at each finite prime $p$, and $\varphi_\infty(\mathbf x)=e^{-2\pi\tr(G_{\mathbf x})}$ is the Gaussian at the real place; in the target group take $h_Z\in\mathrm{Sp}_{2d}(\RR)$ (scaling by $Y^{1/2}$ then translating by $X$) at $\infty$ and $1$ at all finite places. Separating the roles of $h_Z$ and $g$ in the theta integral recovers Siegel's genus average directly:
\begin{enumerate}
\item \emph{Fixing $g=1$ and varying $h_Z$.} The finite-place characteristic functions $\mathbf 1_{L_p^d}$ restrict $\mathbf x\in V(\QQ)^d$ to the integral lattice $L^d$. At the real place, scaling turns the Gaussian into $(\det Y)^{r/4}e^{-2\pi\tr(G_{\mathbf x}Y)}$ and translation multiplies by the phase $e^{2\pi i\tr(G_{\mathbf x}X)}$. Dividing out $(\det Y)^{r/4}$ gives precisely the Siegel theta series $\Theta_L^{(d)}(Z)=\sum_{\mathbf x\in L^d}e^{2\pi i\tr(G_{\mathbf x}Z)}$.
\item \emph{Integrating over $g\in G(\QQ)\backslash G(\AAA)$.} At each finite prime $p$, $g_p$ transports $L_p$ to $g_p L_p$, so the global lattice $M=V(\QQ)\cap\prod_p g_p L_p$ ranges over the entire genus $\mathcal G$ of $L$. Decomposing $G(\QQ)\backslash G(\AAA)$ into double cosets with respect to the compact open stabilizer $K_L$ of the local lattices yields one double coset for each class $[M]\in\mathcal G$, whose quotient volume is the fixed volume of $K_L$ divided by the order of the finite stabilizer $\mathrm O(M)$---hence naturally proportional to $1/|\mathrm O(M)|$.
\end{enumerate}

Dividing both sides of the Siegel--Weil formula by $\kappa(\det Y)^{r/4}$ and letting $E_{\mathcal G}^{(d)}(Z)$ denote the normalized Siegel Eisenstein series $\kappa^{-1}(\det Y)^{-r/4}E(h_Z,s_0,\varphi)$ (with constant term $1$), we arrive at the classical three-way identity~\cite[Theorems~2.1.3 and~2.2.9]{Li2023}:
\[
\underbrace{(\det Y)^{-r/4}(\mathcal T_\varphi 1)(h_Z)}_{\text{Weil's theta integral}}
=\underbrace{\overline{\Theta}_{\mathcal G}^{(d)}(Z)}_{\text{Siegel's weighted genus theta series}}
=\underbrace{E_{\mathcal G}^{(d)}(Z)}_{\text{normalized Siegel Eisenstein series}}.
\]
Hardy's singular series (including the Eisenstein expression~(9.14.8)), Siegel's genus average, and Weil's theta integral of the constant function $1$ are thus three faces of a single object.

\subsection{Back to the beginning: a full verification of \texorpdfstring{$\rho_{24}(1)=16/691$}{rho\_24(1) = 16/691} via Siegel--Weil}

With the Siegel--Weil formula explicitly in hand, we can test the opening identity $\rho_{24}(1)=16/691$ on both sides and link them directly.

Take $V=\QQ^{24}$, $L=I_{24}=\ZZ^{24}$, and $d=1$ (so $\mathrm{Sp}_2=\SL_2$ and $P=B$ is the upper-triangular Borel subgroup). Then $r=24>d+1=2$, whence $\kappa=1$ and $s_0=\frac{24-1-1}{2}=11$. With $\varphi=e^{-2\pi Q(x)}\otimes\mathbf 1_{\widehat{I_{24}}}$ and $h_\tau\in\SL_2(\RR)$ ($\tau=X+iY\in\mathbb H_1$, $q=e^{2\pi i\tau}=e^{\pi i\tau_H}$, $\tau_H=2\tau$), dividing by $Y^{r/4}=Y^6$ specializes the Siegel--Weil formula to
\[
\underbrace{Y^{-6}\int_{\mathrm O(V)(\QQ)\backslash\mathrm O(V)(\AAA)}\theta_\varphi(g,h_\tau)\,dg}_{\text{LHS: genus theta series }\overline{\Theta}_{\mathcal G(I_{24})}^{(1)}(\tau)}
\;=\;
\underbrace{Y^{-6}\sum_{\gamma\in B(\QQ)\backslash\SL_2(\QQ)}\bigl(\omega(1,\gamma h_\tau)\varphi\bigr)(0)}_{\text{RHS: Siegel Eisenstein series }Y^{-6}E(h_\tau,11,\varphi)}.
\]
We compute the $q^1$-coefficient $16/691$ independently on the right-hand side and on the left-hand side, and then explain directly why the two sides coincide.

\paragraph{Step 1: The right-hand side---$Y^{-6}E(h_\tau,11,\varphi)$ is Hardy's $\Theta_{24}$, with $q^1$-coefficient $16/691$.}
The coset space $B(\QQ)\backslash\SL_2(\QQ)$ consists of the identity coset ($c=0$, contributing $1$) together with all coprime bottom rows $(c,d)$ with $c\ge 1$. For $\gamma=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\SL_2(\ZZ)$ ($c\ge 1$), the Bruhat decomposition
\[
\begin{pmatrix}a&b\\c&d\end{pmatrix}
=\begin{pmatrix}1&a/c\\0&1\end{pmatrix}
 \begin{pmatrix}c^{-1}&0\\0&c\end{pmatrix}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}
 \begin{pmatrix}1&d/c\\0&1\end{pmatrix}
\]
lets us evaluate $\bigl(\omega(1,\gamma h_\tau)\varphi\bigr)(0)$ place by place:
\begin{itemize}
\item \emph{Real place.} Removing $Y^6$ produces the classical weight-$12$ automorphy factor $(c\tau+d)^{-12}$.
\item \emph{Finite places.} For the polarized bilinear form $B(x,y)=2\sum_{j=1}^{24}x_j y_j$, the self-dual Haar measure satisfies $\vol(\ZZ_p^{24})=1$ for $p>2$ and $\vol(\ZZ_2^{24})=2^{-12}$ for $p=2$. Multiplying $\bigl(\omega_p(1,\gamma)\mathbf 1_{\ZZ_p^{24}}\bigr)(0)$ over all finite primes (the product of local Weil indices equals $1$ since $8\mid 24$), the Chinese remainder theorem yields the $24$-th power of the normalized Gauss sum:
\[
\bigl(\omega_f(1,\gamma)\mathbf 1_{\widehat{I_{24}}}\bigr)(0)
=2^{-12}\frac{S_{-d,c}^{24}}{c^{12}}
=2^{-12}\epsilon_c,
\]
where $\epsilon_c=1$ for $c$ odd, $\epsilon_c=0$ for $c\equiv 2\pmod 4$, and $\epsilon_c=2^{12}$ for $4\mid c$---matching Hardy's $\epsilon_q$ in \S\,9.9 exactly.
\end{itemize}
Substituting $\tau_H=2\tau$ into $2^{12}(c\tau+d)^{12}=(2d+c\tau_H)^{12}$ and setting $p=-d$ (using that $12$ is even), Weil's Siegel Eisenstein series matches \textbf{Hardy's Lecture~IX formula~(9.14.4)} term for term~\cite[p.~150]{Hardy1940}:
\[
Y^{-6}E(h_\tau,11,\varphi)
=1+\sum_{\substack{c\ge 1,\ \gcd(c,d)=1}}\frac{2^{-12}\epsilon_c}{(c\tau+d)^{12}}
=1+\sum_{\substack{c\ge 1,\ \gcd(p,c)=1}}\frac{\epsilon_c}{(2p-c\tau_H)^{12}}
=\Theta_{24}(q).
\]
By the Fourier expansion of \S\S\,9.8 and~9.14 (equivalently, the local Whittaker integrals of the adelic Eisenstein series), the $q^n$-coefficient of $Y^{-6}E(h_\tau,11,\varphi)$ is the product of local representation densities $\alpha_\infty(n)\prod_p\alpha_p(n)=\rho_{24}(n)$. Evaluating each place at $n=1$:
\begin{itemize}
\item \emph{Real place.} The volume of the $24$-dimensional Euclidean ball $\sum_{j=1}^{24}x_j^2\le t$ is $\dfrac{\pi^{12}}{\Gamma(13)}t^{12}=\dfrac{\pi^{12}}{12!}t^{12}$; differentiating at $t=1$ gives $\alpha_\infty(1)=\dfrac{\pi^{12}}{11!}$.
\item \emph{Odd primes $p>2$.} As in \secref{sec:appC-calculations}, let $S(u)=\sum_{x\bmod p}e_p(ux^2)$. For $u\not\equiv 0\pmod p$ we have $S(u)^2=\chi_p(-1)p$, so $S(u)^{24}=p^{12}$. By orthogonality of additive characters and $\sum_{u=1}^{p-1}e_p(-u)=-1$,
\[
N_p(1)=\frac{1}{p}\sum_{u\bmod p}e_p(-u)S(u)^{24}=\frac{p^{24}-p^{12}}{p}=p^{23}-p^{11}.
\]
Because $1\not\equiv 0\pmod p$, every solution modulo $p$ has a nonzero coordinate, so Hensel lifting gives $p^{23}$ lifts at each step and $\alpha_p(1)=p^{-23}N_p(1)=1-p^{-12}$. Taking the product over all odd primes,
\[
\prod_{p>2}\alpha_p(1)=\prod_{p>2}(1-p^{-12})=\frac{1}{(1-2^{-12})\zeta(12)}.
\]
\item \emph{The prime $p=2$.} Consider $\sum_{j=1}^{24}x_j^2\equiv 1\pmod 8$. Odd squares are $1\pmod 8$ and even squares are $0$ or $4\pmod 8$, so the number of odd coordinates must be congruent to $1\pmod 4$ (i.e.\ $1,5,9,13,17,21$). Filtering with fourth roots of unity gives
\[
\sum_{k\equiv 1\pmod 4}\binom{24}{k}=\frac{1}{4}\Bigl((1+1)^{24}+(1-1)^{24}-i(1+i)^{24}+i(1-i)^{24}\Bigr)=\frac{2^{24}}{4}=2^{22}
\]
(since $(1+i)^{24}=(2i)^{12}=2^{12}=(1-i)^{24}$). Once the parity pattern is fixed, each coordinate has $4$ residue classes modulo $8$, giving $4^{24}=2^{48}$ tuples; as at least $3$ coordinates are even, adding $2$ to one even coordinate shifts its square by $4\pmod 8$ and bijects ``sum $\equiv 1$'' with ``sum $\equiv 5\pmod 8$,'' leaving exactly half:
\[
N_8(1)=\frac{1}{2}\cdot 2^{22}\cdot 2^{48}=2^{69}=8^{23},\qquad \frac{N_8(1)}{8^{23}}=1.
\]
For $k\ge 3$, adding $2^{k-1}$ to the first odd coordinate of a solution modulo $2^k$ preserves the congruence modulo $2^k$ while flipping the sum of squares by $2^k\pmod{2^{k+1}}$; thus exactly half the solutions lift (each in all $2^{24}$ ways), keeping $2^{-23k}N_{2^k}(1)=1$ and hence $\alpha_2(1)=1$. (Alternatively, in Hardy \S\,9.9, $c_{2^a}(1)=\mu(2^a)=0$ for $a\ge 2$, so $\alpha_2(1)=A_1(1)=1$.)
\end{itemize}
Multiplying the three factors and substituting Euler's formula $\zeta(12)=\dfrac{2^{11}\pi^{12}}{12!}|B_{12}|$ (where $|B_{12}|=\dfrac{691}{2730}$, Hardy's $B_6$):
\[
\begin{aligned}
a_1\bigl(Y^{-6}E(h_\tau,11,\varphi)\bigr)
&=\alpha_\infty(1)\,\alpha_2(1)\prod_{p>2}\alpha_p(1)\\
&=\frac{\pi^{12}}{11!}\cdot 1\cdot\frac{12!}{(1-2^{-12})2^{11}\pi^{12}\cdot\frac{691}{2730}}
=\frac{12\cdot 2730}{(4095/2)\cdot 691}
=\frac{16}{691}.
\end{aligned}
\]
Both $\pi^{12}$ and $11!$ cancel cleanly and $2730/4095=2/3$, reproducing the $q^1$-coefficient $\rho_{24}(1)=16/691$ on the Eisenstein side.

\paragraph{Step 2: The left-hand side---the genus average equals $\mathrm{mass}(\mathcal G_{23})/\mathrm{mass}(\mathcal G(I_{24}))=16/691$.}
We now evaluate the $q^1$-coefficient of $\overline{\Theta}_{\mathcal G(I_{24})}^{(1)}(\tau)$ independently, namely the weighted genus average $\dfrac{\sum_{[M]\in\mathcal G(I_{24})} r_M(1)/|\mathrm O(M)|}{\sum_{[M]\in\mathcal G(I_{24})} 1/|\mathrm O(M)|}$.

For any $M\in\mathcal G(I_{24})$ and any unit vector $u\in R_M(1)=\{x\in M:Q(x)=1\}$, unimodularity of $M$ and $b(u,u)=1$ allow every $x\in M$ to be decomposed as $b(x,u)u+(x-b(x,u)u)$, giving an exact orthogonal splitting
\[
M=\ZZ u\oplus N,\qquad N=u^\perp,
\]
where $N$ is a $23$-dimensional positive definite unimodular lattice. Conversely, for any $23$-dimensional positive definite unimodular lattice $N$, the direct sum $\ZZ e\oplus N$ lies in $\mathcal G(I_{24})$; moreover, since even unimodular lattices occur only in ranks divisible by $8$, all $23$-dimensional positive definite unimodular lattices form a single genus $\mathcal G_{23}$. The assignment $[(M,u)]\mapsto [u^\perp]$ therefore gives a bijection between isomorphism classes of pointed lattices $[(M,u)]$ (note that $+u$ and $-u$ lie in the same $\mathrm O(M)$-orbit via the reflection $u\mapsto -u$) and classes $[N]\in\mathcal G_{23}$, with stabilizer $\operatorname{Stab}_{\mathrm O(M)}(u)\cong\mathrm O(N)$. By the orbit--stabilizer theorem, summing over all orbits gives
\[
\sum_{[M]\in\mathcal G(I_{24})}\frac{r_M(1)}{|\mathrm O(M)|}
=\sum_{[M]\in\mathcal G(I_{24})}\sum_{[u]\in\mathrm O(M)\backslash R_M(1)}\frac{1}{|\operatorname{Stab}_{\mathrm O(M)}(u)|}
=\sum_{[N]\in\mathcal G_{23}}\frac{1}{|\mathrm O(N)|}
=\mathrm{mass}(\mathcal G_{23}).
\]
Geometrically, the $q^1$-coefficient on the left-hand side of Siegel--Weil is therefore the \textbf{mass ratio of two adjacent unimodular genera}:
\[
a_1\bigl(\overline{\Theta}_{\mathcal G(I_{24})}^{(1)}\bigr)
=\frac{\displaystyle\sum_{[M]\in\mathcal G(I_{24})} r_M(1)/|\mathrm O(M)|}
      {\displaystyle\sum_{[M]\in\mathcal G(I_{24})} 1/|\mathrm O(M)|}
=\frac{\mathrm{mass}(\mathcal G_{23})}{\mathrm{mass}\bigl(\mathcal G(I_{24})\bigr)}.
\]

Now substitute the general \textbf{Smith--Minkowski--Siegel mass formula}~\cite{Siegel1935,ConwaySloane1988,ConwaySloane1999}: for any positive definite integral lattice $L$ of rank $n\ge 2$ with Gram matrix $A=\bigl(b(e_i,e_j)\bigr)$ (satisfying $Q(x)=x^{\mathsf T}Ax$), define the local automorphism density at a prime $p$ by
\[
\alpha_p(A)=\frac{1}{2}\lim_{k\to\infty}p^{-k\,n(n-1)/2}\,\#\bigl\{X\in M_n(\ZZ/p^k\ZZ):X^{\mathsf T}AX\equiv A\pmod{p^k}\bigr\}
\]
(the factor $\frac{1}{2}$ cancels the factor $2$ in the order of finite orthogonal groups so that the Euler product converges), and define the real automorphism density by $\alpha_\infty(A)=\pi^{n(n+1)/4}\allowbreak\bigl(\prod_{j=1}^{n}\Gamma(\tfrac{j}{2})\bigr)^{-1}\allowbreak(\det A)^{-(n+1)/2}$. Then the mass of the genus $\mathcal G(L)$ is given exactly by
\[
\begin{aligned}
\mathrm{mass}\bigl(\mathcal G(L)\bigr)
=\sum_{[M]\in\mathcal G(L)}\frac{1}{|\mathrm O(M)|}
&=2\,\pi^{-n(n+1)/4}\left(\prod_{j=1}^{n}\Gamma\!\left(\frac{j}{2}\right)\right)(\det A)^{(n+1)/2}\prod_{p}\alpha_p(A)^{-1}\\
&=2\,\alpha_\infty(A)^{-1}\prod_{p}\alpha_p(A)^{-1},
\end{aligned}
\]
where the leading factor $2$ is precisely the Tamagawa number $\tau(\mathrm{SO}(V))=2$ appearing in Step~3 below.

For the standard lattices $I_{2s-1}$ and $I_{2s}$ with $2s\equiv 0\pmod 8$ ($\det A=1$), the orders of finite orthogonal groups at odd primes give $\alpha_p(I_{2s-1})=\prod_{j=1}^{s-1}(1-p^{-2j})$ and $\alpha_p(I_{2s})=(1-p^{-s})\prod_{j=1}^{s-1}(1-p^{-2j})$. Combining these with the real Gamma factors, Euler's formula $\zeta(2j)=\frac{2^{2j-1}\pi^{2j}}{(2j)!}|B_{2j}|$, and the $2$-adic equality $\alpha_2(I_{2s})=\alpha_2(I_{2s-1})$, the general mass formula reduces to explicit products of Bernoulli numbers~\cite{ConwaySloane1988,ConwaySloane1999}:
\[
\mathrm{mass}(\mathcal G_{2s-1})
=\frac{2^{s-1}+1}{2}\prod_{j=1}^{s-1}\frac{|B_{2j}|}{4j},
\qquad
\mathrm{mass}\bigl(\mathcal G(I_{2s})\bigr)
=\frac{(2^s-1)(2^{s-1}+1)}{2}\cdot\frac{|B_s|}{2s}\prod_{j=1}^{s-1}\frac{|B_{2j}|}{4j}.
\]
Taking the quotient cancels the entire common product $\frac{2^{s-1}+1}{2}\prod_{j=1}^{s-1}\frac{|B_{2j}|}{4j}$ (equivalently, from the general mass formula, the quotient is simply the ratio of local automorphism densities $\frac{\alpha_\infty(I_{2s})}{\alpha_\infty(I_{2s-1})}\prod_p\frac{\alpha_p(I_{2s})}{\alpha_p(I_{2s-1})}=\frac{\pi^s}{\Gamma(s)}\prod_{p>2}(1-p^{-s})$), yielding the unified mass-ratio formula
\[
\frac{\mathrm{mass}(\mathcal G_{2s-1})}{\mathrm{mass}\bigl(\mathcal G(I_{2s})\bigr)}
=\frac{2s}{(2^s-1)|B_s|}.
\]
For $2s=8$ ($|B_4|=1/30$) this gives $16=\rho_8(1)$; for $2s=16$ ($|B_8|=1/30$) it gives $\frac{32}{17}=\rho_{16}(1)$ (where $\mathcal G_{15}$ has only $5$ classes and $\mathcal G(I_{16})$ has only $6$, allowing direct class-by-class checking); and for $2s=24$ ($|B_{12}|=691/2730$) it independently evaluates the left-hand side to
\[
\frac{\mathrm{mass}(\mathcal G_{23})}{\mathrm{mass}\bigl(\mathcal G(I_{24})\bigr)}
=\frac{24}{(2^{12}-1)\cdot\frac{691}{2730}}
=\frac{16}{691}.
\]

This identity also explains quantitatively why $16/691$ is so much smaller than $r_{24}(1)=48$. Whenever a lattice contains a unit vector $u$, it also contains $-u$, so $r_M(1)\ge 2$. Consequently, the total mass carried by all lattices in $\mathcal G(I_{24})$ that possess at least one unit vector is at most
\[
\sum_{\substack{[M]\in\mathcal G(I_{24})\\ r_M(1)>0}}\frac{1}{|\mathrm O(M)|}
\le \frac{1}{2}\sum_{[M]\in\mathcal G(I_{24})}\frac{r_M(1)}{|\mathrm O(M)|}
=\frac{8}{691}\,\mathrm{mass}\bigl(\mathcal G(I_{24})\bigr)
\approx 1.16\%\,\mathrm{mass}\bigl(\mathcal G(I_{24})\bigr).
\]
Thus, within the total genus mass $\mathrm{mass}(\mathcal G(I_{24}))\approx 3.33\times 10^{-8}$, \textbf{more than $98.8\%$ of the weight belongs to $24$-dimensional odd unimodular lattices with no unit vectors at all ($r_M(1)=0$)}. As for $I_{24}$ itself, its automorphism group has order $|\mathrm O(I_{24})|=2^{24}\cdot 24!$, so its share of the genus mass is roughly $2.89\times 10^{-24}$. Although $I_{24}$ has $48$ unit vectors, its weight in the genus average is negligible, pulling the average down to $16/691$.

\paragraph{Step 3: Direct bridge between the two sides---adelic unfolding and Tamagawa numbers.}
Finally, rather than comparing the two sides only after computing $16/691$ twice, one can see directly at the $q^1$-coefficient why the left-hand side of Siegel--Weil must equal the local-density product on the right~\cite{Weil1965,Weil1982}.

Put $e_1=(1,0,\ldots,0)\in V(\QQ)$ and $V'=e_1^\perp\cong\QQ^{23}$, and pass to the special orthogonal groups $G=\mathrm{SO}(V)$ and $H=\mathrm{SO}(V')$. (In the $\mathrm{SO}$-quotient, a lattice $M$ admitting a reflection contributes one $\mathrm{SO}$-class of weight $1/|\mathrm{SO}(M)|=2/|\mathrm O(M)|$, whereas a lattice without reflections splits into two $\mathrm{SO}$-classes whose weights still sum to $2/|\mathrm O(M)|$; the common factor $2$ cancels in the normalized quotient.)

Extracting the $q^1$-coefficient of $Y^{-6}(\mathcal T_\varphi 1)(h_\tau)$ replaces the theta kernel by the sum over the rational unit sphere $X_1=\{x\in V:Q(x)=1\}$, namely $\sum_{x\in X_1(\QQ)}\varphi_f(g_f^{-1}x)$. By \textbf{Witt's theorem} (since $\dim V'=23\ge 1$), $G(\QQ)$ acts transitively on $X_1(\QQ)$ with stabilizer $H(\QQ)$, so $X_1(\QQ)\cong G(\QQ)/H(\QQ)$. Using the Tamagawa measures $\mathrm d\omega_G,\mathrm d\omega_H$ on $G,H$ and the Gelfand--Leray form $\omega_{X_1}$ determined by $\mathrm dQ\wedge\omega_{X_1}=\mathrm dx_1\wedge\cdots\wedge\mathrm dx_{24}$, \textbf{unfolding} the integral gives
\[
\begin{aligned}
\int_{G(\QQ)\backslash G(\AAA)}\sum_{x\in X_1(\QQ)}\varphi_f(g_f^{-1}x)\,\mathrm d\omega_G(g)
&=\int_{H(\QQ)\backslash G(\AAA)}\varphi_f(g_f^{-1}e_1)\,\mathrm d\omega_G(g)\\
&=\vol_{\omega_H}\bigl(H(\QQ)\backslash H(\AAA)\bigr)
  \int_{X_1(\AAA)}\varphi_f(x_f)\,\mathrm d\omega_{X_1}(x).
\end{aligned}
\]
Dividing both sides by $\vol_{\omega_G}\bigl(G(\QQ)\backslash G(\AAA)\bigr)$:
\begin{itemize}
\item the left-hand side is precisely the $q^1$-coefficient of $\overline{\Theta}_{\mathcal G(I_{24})}^{(1)}$;
\item the prefactor on the right is the ratio of Tamagawa numbers of the two special orthogonal groups---which both equal $2$ for quadratic spaces of dimension at least $3$~\cite{Weil1982}---so $\dfrac{\tau(\mathrm{SO}(V'))}{\tau(\mathrm{SO}(V))}=\dfrac{2}{2}=1$;
\item the adelic orbital integral factors over all places into local Gelfand--Leray integrals: at $\infty$ this is $\int_{X_1(\RR)}\mathrm d\omega_{X_1,\infty}=\alpha_\infty(1)$, and at each finite prime $p$ it is $\int_{X_1(\ZZ_p)}\mathrm d\omega_{X_1,p}=\lim_{k\to\infty}p^{-23k}N_{p^k}(1)=\alpha_p(1)$, recovering the Eisenstein $q^1$-coefficient $\alpha_\infty(1)\prod_p\alpha_p(1)=\frac{16}{691}$ from Step~1.
\end{itemize}
This completes the two-sided verification of the Siegel--Weil formula at $q^1$ for $I_{24}$.

Returning to Weil's integral formulation, the calculation above uses only the constant automorphic function $f\equiv 1$. More generally, \textbf{what happens if we replace $f\equiv 1$ by a nontrivial automorphic form $f$ on the source group?} Then $\mathcal T_\varphi$ is no longer a mere genus average, but an integral operator sending automorphic forms on the source group to automorphic forms on the target group---the \textbf{theta lift}---capable of transferring divisibility, periods, and $L$-function data from one group to another.

\section{From \texorpdfstring{$\tau(n)$}{tau(n)} and theta lift chains to the Alpöge--Claude proof of GRH}

In the twenty-four-squares formula~(9.17.1)--(9.17.2), the main term $\frac{16}{691}\sigma_{11}^*(n)$ is now fully explained by the Siegel--Weil formula. The error term, however, leaves behind an enigmatic function $\tau(n)$---defined merely as the $x^n$-coefficient of the infinite product $g(x)=x\prod_{m=1}^{\infty}(1-x^m)^{24}$, with no elementary closed formula. Hardy was well aware how obscure it looks at first sight; opening the very next lecture of \emph{Ramanujan}, \textbf{Lecture~X} (``Ramanujan's function $\tau(n)$,'' \S\,10.1, p.~161), he wrote~\cite{Hardy1940}:
\begin{quote}
\itshape
We may seem to be straying into one of the backwaters of mathematics, but the genesis of $\tau(n)$ as a coefficient in so fundamental a function compels us to treat it with respect.
\end{quote}

Lecture~X then lays out what $\tau(n)$ does and why it matters. First, Ramanujan conjectured and Mordell proved that $\tau(n)$ is \textbf{multiplicative} (equation~(10.2.1): $\tau(nn')=\tau(n)\tau(n')$ for $\gcd(n,n')=1$), so its Dirichlet series admits an \textbf{Euler product} analogous to Riemann's $\zeta(s)$ (\S\,10.3, equation~(10.3.8), p.~164):
\begin{equation*}\tag{10.3.8}
F(s)=\sum_{n=1}^{\infty}\frac{\tau(n)}{n^s}=\prod_{p}\frac{1}{1-\tau(p)p^{-s}+p^{11-2s}}.
\end{equation*}
Second, the size of $\tau(n)$ governs how closely the singular series $\rho_{24}(n)$ approximates $r_{24}(n)$. In \S\,10.7 (p.~169), Hardy calls this ``the most fundamental of the unsolved problems'' about $\tau(n)$ and states \textbf{Ramanujan's conjecture} (equation~(10.7.1)): for every prime $p$,
\begin{equation*}\tag{10.7.1}
|\tau(p)|\le 2p^{11/2},
\end{equation*}
meaning that the two complex roots of the local quadratic polynomial $X^2-\tau(p)X+p^{11}$ both have absolute value $p^{11/2}$.

Later mathematics confirmed Hardy's instinct completely: far from being a backwater, $\tau(n)$ led straight to the \textbf{Weil conjectures} (roughly, the \textbf{Riemann hypothesis over finite fields}). Between 1969 and 1974, Pierre Deligne constructed an $\ell$-adic Galois representation attached to the weight-$12$ cusp form $\Delta$ inside the $11$-th étale cohomology of a Kuga--Sato variety~\cite{Deligne1971}, so that the characteristic polynomial of Frobenius at $p\ne\ell$ is $X^2-\tau(p)X+p^{11}$; he then proved the Weil conjectures (purity of Frobenius eigenvalues) for higher-dimensional varieties over finite fields~\cite{Deligne1974}, establishing~(10.7.1) in full.

To keep the logical distinction sharp: Deligne's proof via the Weil conjectures bounds Frobenius eigenvalues at individual primes and does not directly locate the zeros of global Dirichlet $L$-functions $L(s,\chi)$ over number fields (number-field GRH). Yet the two main bodies of technique created around the Riemann hypothesis over finite fields reconverge in the Alpöge--Claude proof of number-field GRH~\cite{Alpoge2026} presented in this monograph. Alongside the cohomological proof of Weil, Grothendieck, and Deligne, the Riemann hypothesis for curves over finite fields also admits the \textbf{elementary auxiliary-function method introduced by Stepanov (1969)~\cite{Stepanov1969} and systematically developed by Bombieri (1974)~\cite{Bombieri1974}}. Following the October 2026 proof uniformly excluding Landau--Siegel zeros, Terence Tao remarked in his blog commentary on the close connection between that proof and Stepanov's polynomial method for the Weil conjectures, explicitly pointing to the possibility of developing ``some sort of adelic version of Stepanov's method''~\cite{Tao2026SiegelComment} (see also~\cite{SIYZ2026}). The following month, Alpöge and Claude carried this program all the way to full GRH.

Recall Stepanov's principle on a curve $C/\FF_q$ (see also the \hyperref[par:stepanov-method]{preface}): if a nonzero rational function $F$ vanishes to order at least $e$ at every point of a set $U\subseteq C(\FF_q)$ and has pole degree at most $d$, then $e|U|\le\deg((F)_0)=\deg((F)_\infty)\le d$, so dividing by the high multiplicity $e$ forces down the upper bound on $|U|$. For primes over number fields there is no ready-made polynomial vanishing order; the key idea of the Alpöge--Claude proof is to \textbf{replace the high multiplicity $e$ by an iterated chain of $m\asymp\sqrt{x}$ theta lifts}. Each step along the chain adds another increment of local $p$-adic divisibility gain, amplifying the total gain by a factor of $m$, while the covolume lower bound for the lattice spanned by the lifted images is controlled by the Rallis inner product formula---a direct descendant of the Siegel--Weil formula (with twist congruence denominators controlled via integral models of unitary Shimura varieties and $\ell$-adic Galois representations descending from Deligne's program). Comparing the norm upper bound with the covolume lower bound cancels the huge common main amount, and dividing by $m\asymp\sqrt{x}$ yields a \textbf{square-root saving} in the prime-power remainder, from which GRH follows.

The four subsections below map these mechanisms directly onto the main chapters of this book.

\subsection{Single-step unitary lifts and finite class sums}

Replacing the rational quadratic spaces above by a pair of Hermitian spaces $(S,T)$ over a CM field $E$, the source and target groups become the unitary groups $\Ugrp(S)$ and $\Ugrp(T)$ (with rational points $\Gamma_S,\Gamma_T$). The adelic theta lift in \secref{sec:theta-lifts} (equation~\eqref{eq:adelic-theta-integral}) has the exact same integral shape as Weil's formula above:\leanfn{Lean source: \leansourcelink{src/Lib/Weil/DualPair/ThetaLiftConvergence.lean}{291}, \leansourcelink{src/Lib/Weil/CompactLift/ThetaKernelDefs.lean}{186}, and \leansourcelink{src/Lib/Adelic/Hecke/ClassSums.lean}{169}.}
\[
(\operatorname{lift}_K(\varphi,y))(h)
=\int_{\Gamma_S\backslash \Ugrp(S)(\AAA)}
  \theta\bigl(\omega(g,h)\varphi\bigr)\,y(g)\,dg.
\]
In the algebraic version on definite unitary groups (equation~\eqref{eq:finite-theta-sum}), the parallel with Siegel is even more visible: when the integrand is right-invariant under a compact open level subgroup $K\le G_f$, choosing double-coset representatives $g_i$ for $\Gamma\backslash G_f/K$ (normalized by $\vol(K)=1$) reduces the adelic integral to a finite weighted class sum:
\[
\sum_i \frac{\operatorname{jetMap}\bigl(\omega(g_i,h)\Phi\bigr)\bigl(\varphi(g_i)\bigr)}{|\Gamma\cap g_i K g_i^{-1}|}.
\]
Here $\Phi$ is the test data, $\varphi$ is an algebraic automorphic form on the definite source group, $\operatorname{jetMap}$ encodes higher archimedean derivatives in Taylor coefficients, and the stabilizer denominator $|\Gamma\cap g_i K g_i^{-1}|$ plays the exact same role as the automorphism weight $1/|\mathrm O(M)|$ in Siegel's genus average.

\subsection{The two lift chains and the seesaw identity}

The proof arranges two chains of length $m$ between unitary groups: a \textbf{definite upper chain} $X_0\to X_1\to\cdots\to X_m\xrightarrow{\operatorname{res}}Y_m$, in which every step is a definite algebraic lift whose higher derivatives on CM elliptic curves (\chapref{chap:derivatives}) accumulate $p$-adic divisibility gains at inert primes (tallied by a weighted prime-power sum); and a \textbf{lower chain} $Y_0\to Y_1\to\cdots\to Y_m$ passing from indefinite to definite groups, which lands in the good target space $W$ where covolumes can be computed.

To transfer the divisibility gains from the upper chain to the lower chain, the proof uses a Kudla-style \textbf{seesaw identity}~\cite{Kudla1984} (\chapref{chap:upperbound}, equation~\eqref{eq:a-seesaw}). For $\phi$ in the source space $U$, let $\mathcal P$ be the Poincaré map between the starting spaces, $T_\vartheta$ the composite lower-chain lift with twist character $\vartheta$, and $\operatorname{Comp}_{\vartheta,\Psi_\vartheta}$ the composite upper-chain lift with glued test data $\Psi_\vartheta$ followed by restriction to $Y_m$. The seesaw identity provides a nonzero constant $c_{\mathrm{ss}}\in\CC^\times$, independent of both $\phi$ and $\vartheta$, such that\leanfn{Lean source: \leansourcelink{src/New/UpperBound/Objects/Columns.lean}{987}, \leansourcelink{src/New/UpperBound/Objects/RowChain.lean}{170}, and \leansourcelink{src/New/UpperBound/Seesaw/SeesawIdentity.lean}{624}.}
\[
T_\vartheta(\mathcal P\phi)=c_{\mathrm{ss}}\,\operatorname{Comp}_{\vartheta,\Psi_\vartheta}(\phi)
\qquad (\phi\in U).
\]
Through this identity, the local divisibility gains of the upper chain become norm upper bounds on the lower-chain images. Adopting the notation of \chapref{chap:reduction}, write $S$ for the two-scale weighted prime-power total remainder (distinct from the Hermitian space $S$ of the previous subsection), $H$ for the common main amount, $L$ for the error budget, and $\Theta_\vartheta$ for the restriction of the lower chain to the good space $W$. After rational normalization, there exists a spanning family of short integral source forms in $U$ whose images at the trivial twist have squared norm bounded by $\exp(H-mS+L)$ under every complex conjugate $\sigma$.

\subsection[Rallis inner product and Gram determinants]{The Rallis inner product formula and Gram determinants of automorphic forms}

An upper bound alone is vacuous if the lifted images collapse or become too small; one also needs a lower bound on the covolume of the lattice they span.

Here the \textbf{Siegel--Weil formula} enters a second time. For Hermitian spaces $S,T$ in the Weil convergence range $2\rk S<\rk T$, applying the Siegel--Weil formula to the doubled space $S\oplus S^-$ rewrites the integral of a product of two theta kernels on $\Ugrp(T)$ as a sum over $\Gamma_S$ of matrix coefficients of the Weil representation. Integrating against two rapidly decaying source forms $y,y'$ and unfolding $\Gamma_S$ yields the explicit \textbf{Rallis inner product formula}~\cite{Li1992,KudlaRallis1994,GQT2014}:\leanfn{Lean source: \leansourcelink{src/Lib/SiegelWeil/RallisInner/Doubling.lean}{527} (\lean{inner\_product\_formula}) and \leansourcelink{src/Lib/SiegelWeil/RallisInner/SharpData.lean}{367} (\lean{exists\_petersson\_formLift\_eq\_rallisSeries}).}
\[
\bigl\langle \Theta_{\varphi'}y',\,\Theta_\varphi y\bigr\rangle_{\Ugrp(T)}
=\vol\bigl([\Ugrp(T)]\bigr)
 \int_{\Ugrp(S)(\AAA)}
   \bigl\langle \varphi',\,\omega(g,1)\varphi\bigr\rangle\,
   \bigl\langle y',\,R(g)y\bigr\rangle_{\Ugrp(S)}\,dg,
\]
where $\Theta_\varphi y=\operatorname{lift}_K(\varphi,y)$, $\langle\cdot,\cdot\rangle_{\Ugrp(T)}$ and $\langle\cdot,\cdot\rangle_{\Ugrp(S)}$ are the Petersson inner products on target and source, $R(g)$ is right translation $(R(g)y)(x)=y(xg)$, and $\langle\varphi',\omega(g,1)\varphi\rangle$ is the matrix coefficient of the Weil representation. For sharp test data, the right-hand side becomes a nonzero scalar multiple of $\langle y',\mathcal R\,y\rangle_{\Ugrp(S)}$, where the Rallis operator $\mathcal R$ encodes special values of automorphic $L$-functions and local pairings.

Transporting the single-step Rallis operators $S_j(\vartheta)$ along the commutative diagram of the lower chain to the good space $W$ factors the composite operator into a product over steps, whose determinant $Z(\vartheta)$ is the squared volume of the lattice spanned by the lifted images (\chapref{chap:determinant}):\leanfn{Lean source: \leansourcelink{src/New/Determinant/Chain/NormOfChain.lean}{303} and \leansourcelink{src/New/Determinant/Twist/LongForms.lean}{214}.}
\[
\Theta_\vartheta^*\Theta_\vartheta
=c(\vartheta)\,c_Q(\vartheta)^m\,S_1(\vartheta)\cdots S_m(\vartheta),
\qquad
Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta).
\]
Recall the second section of this appendix: whereas $G_{\mathbf x}$ was the $d\times d$ Gram matrix of lattice vectors, $\Theta_\vartheta^*\Theta_\vartheta$ is the Gram matrix of \textbf{automorphic forms} with respect to the Petersson inner product. Taking determinants and forming the ratio against the trivial twist $\vartheta=1$ cancels global constants that are hard to estimate directly, factoring the full-chain determinant ratio into single-step ratios, level norms $N_\vartheta$, and Hecke value ratios $Q_{ij}(\vartheta)$ (with $r=\dim_{\CC}W$, equation~\eqref{eq:c-chain-ratio}):
\[
\frac{Z(1)}{Z(\vartheta)}
=\left(N_\vartheta^{e/2}\prod_{1\le i<j\le m}Q_{ij}(\vartheta)\right)^{-r}
 \prod_{j=1}^{m}\frac{Z_j(1)}{Z_j(\vartheta)}.
\]
At each finite place one constructs a regular anticyclotomic twist $\vartheta$---controlling its congruence denominators via integral models of unitary Shimura varieties and their attached $\ell$-adic Galois representations, matching Hecke characteristic polynomials with geometric Frobenius at split places~\cite{Shin2011,ChenevierHarris2013,BLGGT2014} (see \chapref{chap:congruences} and \appref{app:lib-overview})---and combines the local comparisons in the global product formula to obtain a covolume lower bound of order $\exp\bigl(r(H-3L)\bigr)$ at the trivial twist.

\subsection{The main inequality and zeros on the critical line}

Finally, the upper and lower bounds meet. Using the spanning theorem for finite Poincaré translates (\chapref{chap:spanning}), one extracts a linearly independent family $y_1,\ldots,y_n$ ($n\approx r$) of short integral forms. On the one hand, Hadamard's inequality gives the Gram determinant upper bound
\[
|\det G_\sigma|\le\prod_{i=1}^{n}\|\Theta_1 y_i\|_\sigma^2\le e^{n(H-mS+L)}.
\]
On the other hand, the covolume lower bound supplies a lower estimate of order $e^{r(H-3L)}$ (accounting for the local lattice-index budget). Taking logarithms cancels the massive common main amount $rH$, leaving the monograph's central \textbf{main inequality}~\eqref{eq:ch1-star}:\leanfn{Lean source: \leansourcelink{src/New/Reduction/MainInequality.lean}{82}, \leansourcelink{src/New/Reduction/OneSidedBound.lean}{1}, and \leansourcelink{src/Main.lean}{9}.}
\[
mS\le fa(\log b)^5.
\]
Here $S$ is the two-scale weighted prime-power total remainder aggregated over infinite places, $m\asymp\sqrt{x}$ is the number of lift steps, $f$ is the number of infinite places of the CM field $E$, and $a,b$ are scale parameters of the admissible data. Dividing both sides by $m$ converts the lift chain directly into a one-sided square-root saving $R_{d,q_0}(y)\le y^{-1/2+\varepsilon}$ for the prime-power remainder. A Landau-type analytic nonvanishing criterion then excludes zeros in the right half $\RePart s>1/2$ of the critical strip, and the functional equation $\Lambda(1-s,\psi^{-1})=M^{s-1/2}\varepsilon(\psi^{-1})\Lambda(s,\psi)$ for primitive Dirichlet characters reflects the zero-free region across the critical line (\secref{sec:public-theorems}), proving the generalized Riemann hypothesis for every Dirichlet character $\chi$:
\[
L(s,\chi)=0,\quad 0<\RePart s<1
\quad\Longrightarrow\quad
\RePart s=\frac{1}{2}.
\]

Looking back across nearly two centuries of development: counting sums of squares with $\vartheta(x)=\sum x^{n^2}$ began with Jacobi, and Hardy's dissection in Lectures~IX and~X of \emph{Ramanujan} of both the main term $16/691$ and the error term $\tau(n)$ in Ramanujan's twenty-four-squares identity opened two far-reaching paths. The main term led through higher-degree Gram matrices, Siegel's genus averages, and Weil's adelic theta integrals to the Siegel--Weil formula and iterated theta lift chains; the error term $\tau(n)$ led through Ramanujan's conjecture to the Weil conjectures over finite fields and $\ell$-adic Galois representations of automorphic forms. Together with Stepanov's finite-field method, those two lines now converge in a proof of the generalized Riemann hypothesis for Dirichlet $L$-functions.

\section{Worked calculations}
\label{sec:appC-calculations}

\subsection{Local densities for eight squares at \texorpdfstring{$n=2$}{n = 2}}

Let $N_{p^k}$ be the number of ordered $8$-tuples satisfying $\sum_{j=1}^{8}x_j^2\equiv 2\pmod{p^k}$, with local density $\alpha_p(2)=\lim_{k\to\infty}p^{-7k}N_{p^k}$.

\begin{itemize}
\item \emph{Odd primes $p$.} Put $e_p(t)=e^{2\pi it/p}$ and $S(u)=\sum_{x\bmod p}e_p(ux^2)$. By orthogonality of additive characters,
\[
N_p=\frac{1}{p}\sum_{u\bmod p}e_p(-2u)S(u)^8.
\]
For $u\not\equiv 0\pmod p$, the invertible change of variables $v=x-y$, $w=x+y$ gives $|S(u)|^2=\sum_{x,y}e_p(u(x^2-y^2))=\sum_{v,w}e_p(uvw)=p$. Grouping by quadratic residues shows $S(u)=\sum_{t\bmod p}\chi_p(t)e_p(ut)$ (where $\chi_p$ is the Legendre symbol), so $\overline{S(u)}=S(-u)=\chi_p(-1)S(u)$; multiplying by $S(u)$ yields $S(u)^2=\chi_p(-1)p$ and hence $S(u)^8=p^4$. Since $p\nmid 2$, $\sum_{u=1}^{p-1}e_p(-2u)=-1$, so
\[
N_p=\frac{1}{p}\bigl(p^8-p^4\bigr)=p^7-p^3.
\]
Since $2\not\equiv 0\pmod p$, every solution modulo $p$ has a nonzero coordinate and hence a nonzero gradient modulo $p$. By Hensel's lemma, lifting from modulo $p^k$ to modulo $p^{k+1}$ imposes one nontrivial linear congruence, giving exactly $p^7$ lifts per solution. Thus $p^{-7k}N_{p^k}=p^{-7}N_p=1-p^{-4}$ for all $k\ge 1$, i.e.\ $\alpha_p(2)=1-p^{-4}$. Multiplying over all odd primes,
\[
\prod_{p>2}(1-p^{-4})=\frac{1}{(1-2^{-4})\zeta(4)}=\frac{1}{\frac{15}{16}\cdot\frac{\pi^4}{90}}=\frac{96}{\pi^4}.
\]

\item \emph{The prime $p=2$.} Modulo $8$, odd squares equal $1$ and even squares equal $0$ or $4$. For a sum of eight squares to be $2\pmod 8$, the number of odd coordinates must be $2\pmod 4$, hence either $2$ or $6$ (giving $\binom{8}{2}+\binom{8}{6}=56$ parity patterns). Fixing the pattern leaves $4$ residue classes modulo $8$ per coordinate ($4^8$ tuples); as at least $2$ coordinates are even, adding $2$ to one even coordinate shifts its square by $4\pmod 8$ and bijects ``sum $\equiv 2\pmod 8$'' with ``sum $\equiv 6\pmod 8$.'' Thus
\[
N_8=\frac{1}{2}\left(\binom{8}{2}+\binom{8}{6}\right)4^8=56\cdot 2^{15}, \qquad \frac{N_8}{8^7}=\frac{56\cdot 2^{15}}{2^{21}}=\frac{7}{8}.
\]
For $k\ge 3$, every lift $\mathbf x+2^k\mathbf t$ of a solution $\mathbf x\pmod{2^k}$ satisfies $\sum(x_j+2^k t_j)^2\equiv\sum x_j^2\pmod{2^{k+1}}$, so either all $2^8$ lifts succeed or none do. Adding $2^{k-1}$ to the first odd coordinate keeps $\mathbf x$ a solution modulo $2^k$ (as $2k-2\ge k+1$) while shifting the sum of squares by $2^k\pmod{2^{k+1}}$. Hence exactly half the solutions modulo $2^k$ lift, giving $N_{2^{k+1}}=\tfrac{1}{2}N_{2^k}\cdot 2^8=2^7 N_{2^k}$ and $\alpha_2(2)=7/8$. (This agrees with Hardy \S\,9.9: $A_1(2)=1$, $A_2(2)=0$, $A_4(2)=16\cdot 4^{-4}c_4(2)=-1/8$, and $A_{2^a}(2)=0$ for $a\ge 3$, summing to $7/8$.)

\item \emph{Real place and product.} The $8$-dimensional ball $\sum_{j=1}^{8}x_j^2\le t$ has volume $\pi^4 t^4/24$; differentiating at $t=2$ gives $\alpha_\infty(2)=4\pi^4/3$. Multiplying all places together yields
\[
\alpha_\infty(2)\,\alpha_2(2)\prod_{p>2}\alpha_p(2)=\frac{4\pi^4}{3}\cdot\frac{7}{8}\cdot\frac{96}{\pi^4}=112=r_8(2).
\]
\end{itemize}

\subsection{Discriminant \texorpdfstring{$-23$}{-23}: reduced classes, genus equivalence, and weights}

\begin{itemize}
\item \emph{Reduced classes.} A positive definite binary quadratic form $Q(x,y)=ax^2+bxy+cy^2$ is reduced if $|b|\le a\le c$ (with $b\ge 0$ when $|b|=a$ or $a=c$). From $4ac-b^2=23$ we get $3a^2\le 23$, so $a\in\{1,2\}$ and $b$ is odd. When $a=1$, $|b|\le 1$ and the boundary rule give $b=1,c=6$, i.e.\ $Q_A=x^2+xy+6y^2$. When $a=2$, $|b|\le 2$ gives $b=\pm 1,c=3$, i.e.\ $2x^2\pm xy+3y^2$. There are $3$ proper ($\SL_2(\ZZ)$) classes; allowing the reflection $(x,y)\mapsto(x,-y)$ merges the last two into one class represented by $Q_B=2x^2+xy+3y^2$.

\item \emph{Verifying that $Q_A$ and $Q_B$ lie in the same genus.} Over \emph{$\RR$ and $\ZZ_p$ for every odd prime $p$}, direct expansion verifies
\[
Q_A\!\left(\frac{u-3v}{2},\frac{u+v}{2}\right)=\frac{(u-3v)^2+(u-3v)(u+v)+6(u+v)^2}{4}=2u^2+uv+3v^2=Q_B(u,v).
\]
The transition matrix $\frac{1}{2}\bigl(\begin{smallmatrix}1&-3\\1&1\end{smallmatrix}\bigr)$ has determinant $1$ and denominator $2$, so it is invertible over $\RR$ and over $\ZZ_p$ for all $p>2$. At \emph{$p=2$}, $Q_A(x,1)=x^2+x+6$ has the simple root $x\equiv 0\pmod 2$ and $Q_B(x,1)=2x^2+x+3$ has the simple root $x\equiv 1\pmod 2$ (both have derivative $1\pmod 2$). By Hensel's lemma, each form possesses a primitive isotropic vector $e\in\ZZ_2^2$ ($Q(e)=0$). Both polarized matrices $\bigl(\begin{smallmatrix}2a&b\\b&2c\end{smallmatrix}\bigr)$ have determinant $23\in\ZZ_2^\times$, so the polarized pairing $B(v,w)=Q(v+w)-Q(v)-Q(w)$ is unimodular over $\ZZ_2$; choose $f\in\ZZ_2^2$ with $B(e,f)=1$ and replace $f$ by $f'=f-Q(f)e$. Then $Q(e)=Q(f')=0$ and $B(e,f')=1$, so both forms become the hyperbolic plane $uv$ in the $\ZZ_2$-basis $\{e,f'\}$, proving isometry over $\ZZ_2$ as well.

\item \emph{Automorphism groups and genus weights.} Completing the square gives
\[
Q(x,y)=a\left(x+\frac{b}{2a}y\right)^2+\frac{23}{4a}y^2.
\]
For $Q_A$ ($a=1$), $y\ne 0$ implies $Q_A\ge 23/4>1$; for $Q_B$ ($a=2$), $y\ne 0$ implies $Q_B\ge 23/8>2$. Hence in both lattices the shortest nonzero vectors are solely $\pm(1,0)$. Every integral isometry must send $(1,0)$ to $\pm(1,0)$, and the real isometries fixing $(1,0)$ are the identity and the reflection across $(1,0)^\perp$,
\[
(x,y)\longmapsto\left(x+\frac{b}{a}y,-y\right).
\]
For $Q_A$ we have $b/a=1$, so this reflection is integral; for $Q_B$ we have $b/a=1/2$, so it is not. Combining with $-I$ yields $|\mathrm O(Q_A)|=4$ and $|\mathrm O(Q_B)|=2$, giving normalized genus weights $\frac{1/4}{1/4+1/2}=\frac{1}{3}$ and $\frac{1/2}{1/4+1/2}=\frac{2}{3}$.
\end{itemize}

\end{document}